\documentclass[11pt,letterpaper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{colonequals}
\usepackage{lmodern,amssymb,booktabs,array,microtype}
\usepackage[left=.9in,right=.9in,top=.93in,bottom=.81in,footskip=25pt]{geometry}
\usepackage{needspace,enumitem,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{cellone}{HTML}{87CCC0}
\definecolor{celltwo}{HTML}{9EBDE7}
\definecolor{cellthree}{HTML}{F6C57C}
\definecolor{cellfour}{HTML}{DE93AC}
\definecolor{cutred}{HTML}{9A3152}
\definecolor{heat}{HTML}{073C47}
\renewcommand{\epsilon}{\varepsilon}
\newcommand{\figtext}[2]{%
  \par\begingroup\refstepcounter{figure}\label{fig:#1}%
  \small\leftskip=1.3em\rightskip=1.3em
  \noindent\textbf{Figure~\thefigure.} #2\par\endgroup\smallskip}
\definecolor{lake}{HTML}{075963}
\definecolor{ink}{HTML}{183337}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=lake,citecolor=lake,urlcolor=lake,
  pdfdisplaydoctitle=true,hypertexnames=false,bookmarksnumbered=true,
  pdftitle={Sharp Hardness for MAX-k-CUT},
  pdfauthor={Steven Heilman},
  pdfkeywords={MAX-k-CUT, hardness of approximation, Gaussian noise stability, Standard Simplex Conjecture},
  pdfsubject={Gaussian partitions, approximation ratios and stability}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1,depth=3}
\setlist{topsep=4pt,itemsep=2pt,parsep=2pt,partopsep=0pt}
\setlist[itemize]{leftmargin=1.6em,label=\(\bullet\)}
\setlist[enumerate]{leftmargin=2em}
\allowdisplaybreaks[2]
\AddToHook{cmd/subsubsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/paragraph/before}{\Needspace{4\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-2.4ex plus .5ex minus .3ex}{1.4ex plus .2ex}
  {\normalfont\large\scshape\centering\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-2.2ex plus .4ex minus .2ex}{1ex plus .2ex}
  {\normalfont\large\bfseries\raggedright\color{lake}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}
  {-2ex plus .4ex minus .2ex}{.75ex plus .2ex}
  {\normalfont\normalsize\bfseries\raggedright\color{ink}}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}
  {-1.75ex plus .4ex minus .2ex}{.6ex plus .2ex}
  {\normalfont\normalsize\itshape\raggedright\color{ink}}}
\renewcommand{\subparagraph}{\@startsection{subparagraph}{5}{\z@}
  {-1.2ex plus .25ex minus .2ex}{-.7em}{\normalfont\bfseries}}
\renewcommand{\l@section}{\@tocline{1}{2.5pt}{0pt}{2em}{\bfseries}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2em}{2.8em}{}}

\g@addto@macro\@setauthors{%
  {\centering\small Department of Mathematics, University of Southern California,
    Los Angeles, CA 90089\par}}
\makeatother

\title[Sharp hardness for MAX-$k$-CUT]{\large Sharp Hardness for MAX-$k$-CUT}
\author{Steven Heilman}
\subjclass[2020]{68Q17, 68W25, 60E15, 05C85}
\thanks{Supported by NSF Grant CCF AF 2448108.}
\thanks{Email\enspace\href{mailto:stevenmheilman@gmail.com}{\texttt{stevenmheilman@gmail.com}}}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\opt}{\operatorname{OPT}}

\newcommand{\dd}{\,d}
\newcommand{\dg}{\,d\gamma_1}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\RR}{\mathbb R}
\newcommand{\1}{\mathbf1}
\newcommand{\ph}{\varphi}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ch}{\mathcal D}
\newcommand{\pp}{\mathsf p}
\newcommand{\qq}{\mathsf Q}
\newcommand{\bb}{\mathsf B}

\newcommand{\vnorm}[1]{\lVert #1\rVert}
\newcommand{\file}[1]{\mbox{\ttfamily\detokenize{#1}}}
\newcommand{\ga}{\gamma}
\newcommand{\Ncdf}{\Phi_{\mathrm N}}
\newcommand{\He}{\operatorname{He}}
\newcommand{\Prob}{\mathbb P}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}

\newcommand{\ellipseHeat}{%
\fill[heat!1] (3.3798,0)
..controls(3.3798,0.2212)and(3.3466,0.4426)..(3.2663,0.6765) ..controls(3.186,0.9103)and(3.0598,1.1588)..(2.8355,1.4178) ..controls(2.6112,1.6768)and(2.2784,1.9501)..(1.7902,2.161) ..controls(1.3021,2.3719)and(0.656,2.5058)..(0,2.5058)
..controls(-0.656,2.5058)and(-1.3021,2.3719)..(-1.7902,2.161) ..controls(-2.2784,1.9501)and(-2.6112,1.6768)..(-2.8355,1.4178) ..controls(-3.0598,1.1588)and(-3.186,0.9103)..(-3.2663,0.6765) ..controls(-3.3466,0.4426)and(-3.3798,0.2212)..(-3.3798,0)
..controls(-3.3798,-0.2212)and(-3.3466,-0.4426)..(-3.2663,-0.6765) ..controls(-3.186,-0.9103)and(-3.0598,-1.1588)..(-2.8355,-1.4178) ..controls(-2.6112,-1.6768)and(-2.2784,-1.9501)..(-1.7902,-2.161) ..controls(-1.3021,-2.3719)and(-0.656,-2.5058)..(0,-2.5058)
..controls(0.656,-2.5058)and(1.3021,-2.3719)..(1.7902,-2.161) ..controls(2.2784,-1.9501)and(2.6112,-1.6768)..(2.8355,-1.4178) ..controls(3.0598,-1.1588)and(3.186,-0.9103)..(3.2663,-0.6765) ..controls(3.3466,-0.4426)and(3.3798,-0.2212)..(3.3798,0) --cycle;
\fill[heat!2] (3.1232,0)
..controls(3.1232,0.2044)and(3.0911,0.4091)..(3.0139,0.6242) ..controls(2.9368,0.8393)and(2.8153,1.067)..(2.6025,1.3012) ..controls(2.3896,1.5355)and(2.0755,1.7786)..(1.6261,1.9628) ..controls(1.1767,2.1471)and(0.592,2.2613)..(0,2.2613)
..controls(-0.592,2.2613)and(-1.1767,2.1471)..(-1.6261,1.9628) ..controls(-2.0755,1.7786)and(-2.3896,1.5355)..(-2.6025,1.3012) ..controls(-2.8153,1.067)and(-2.9368,0.8393)..(-3.0139,0.6242) ..controls(-3.0911,0.4091)and(-3.1232,0.2044)..(-3.1232,0)
..controls(-3.1232,-0.2044)and(-3.0911,-0.4091)..(-3.0139,-0.6242) ..controls(-2.9368,-0.8393)and(-2.8153,-1.067)..(-2.6025,-1.3012) ..controls(-2.3896,-1.5355)and(-2.0755,-1.7786)..(-1.6261,-1.9628) ..controls(-1.1767,-2.1471)and(-0.592,-2.2613)..(0,-2.2613)
..controls(0.592,-2.2613)and(1.1767,-2.1471)..(1.6261,-1.9628) ..controls(2.0755,-1.7786)and(2.3896,-1.5355)..(2.6025,-1.3012) ..controls(2.8153,-1.067)and(2.9368,-0.8393)..(3.0139,-0.6242) ..controls(3.0911,-0.4091)and(3.1232,-0.2044)..(3.1232,0) --cycle;
\fill[heat!3] (2.9892,0)
..controls(2.9892,0.1956)and(2.9577,0.3916)..(2.8821,0.5969) ..controls(2.8065,0.8023)and(2.6875,1.019)..(2.4807,1.2403) ..controls(2.2739,1.4617)and(1.9697,1.6891)..(1.5406,1.8597) ..controls(1.1115,2.0303)and(0.5588,2.1346)..(0,2.1346)
..controls(-0.5588,2.1346)and(-1.1115,2.0303)..(-1.5406,1.8597) ..controls(-1.9697,1.6891)and(-2.2739,1.4617)..(-2.4807,1.2403) ..controls(-2.6875,1.019)and(-2.8065,0.8023)..(-2.8821,0.5969) ..controls(-2.9577,0.3916)and(-2.9892,0.1956)..(-2.9892,0)
..controls(-2.9892,-0.1956)and(-2.9577,-0.3916)..(-2.8821,-0.5969) ..controls(-2.8065,-0.8023)and(-2.6875,-1.019)..(-2.4807,-1.2403) ..controls(-2.2739,-1.4617)and(-1.9697,-1.6891)..(-1.5406,-1.8597) ..controls(-1.1115,-2.0303)and(-0.5588,-2.1346)..(0,-2.1346)
..controls(0.5588,-2.1346)and(1.1115,-2.0303)..(1.5406,-1.8597) ..controls(1.9697,-1.6891)and(2.2739,-1.4617)..(2.4807,-1.2403) ..controls(2.6875,-1.019)and(2.8065,-0.8023)..(2.8821,-0.5969) ..controls(2.9577,-0.3916)and(2.9892,-0.1956)..(2.9892,0) --cycle;
\fill[heat!4] (2.8943,0)
..controls(2.8943,0.1894)and(2.8632,0.3791)..(2.7887,0.5776) ..controls(2.7142,0.776)and(2.5969,0.985)..(2.3944,1.1972) ..controls(2.1918,1.4093)and(1.8948,1.6257)..(1.4802,1.7867) ..controls(1.0656,1.9478)and(0.5355,2.0454)..(0,2.0454)
..controls(-0.5355,2.0454)and(-1.0656,1.9478)..(-1.4802,1.7867) ..controls(-1.8948,1.6257)and(-2.1918,1.4093)..(-2.3944,1.1972) ..controls(-2.5969,0.985)and(-2.7142,0.776)..(-2.7887,0.5776) ..controls(-2.8632,0.3791)and(-2.8943,0.1894)..(-2.8943,0)
..controls(-2.8943,-0.1894)and(-2.8632,-0.3791)..(-2.7887,-0.5776) ..controls(-2.7142,-0.776)and(-2.5969,-0.985)..(-2.3944,-1.1972) ..controls(-2.1918,-1.4093)and(-1.8948,-1.6257)..(-1.4802,-1.7867) ..controls(-1.0656,-1.9478)and(-0.5355,-2.0454)..(0,-2.0454)
..controls(0.5355,-2.0454)and(1.0656,-1.9478)..(1.4802,-1.7867) ..controls(1.8948,-1.6257)and(2.1918,-1.4093)..(2.3944,-1.1972) ..controls(2.5969,-0.985)and(2.7142,-0.776)..(2.7887,-0.5776) ..controls(2.8632,-0.3791)and(2.8943,-0.1894)..(2.8943,0) --cycle;
\fill[heat!5] (2.8193,0)
..controls(2.8193,0.1845)and(2.7885,0.3693)..(2.7149,0.5623) ..controls(2.6412,0.7552)and(2.5253,0.9581)..(2.3261,1.163) ..controls(2.1269,1.3679)and(1.8356,1.5755)..(1.4325,1.7292) ..controls(1.0294,1.8828)and(0.5171,1.9751)..(0,1.9751)
..controls(-0.5171,1.9751)and(-1.0294,1.8828)..(-1.4325,1.7292) ..controls(-1.8356,1.5755)and(-2.1269,1.3679)..(-2.3261,1.163) ..controls(-2.5253,0.9581)and(-2.6412,0.7552)..(-2.7149,0.5623) ..controls(-2.7885,0.3693)and(-2.8193,0.1845)..(-2.8193,0)
..controls(-2.8193,-0.1845)and(-2.7885,-0.3693)..(-2.7149,-0.5623) ..controls(-2.6412,-0.7552)and(-2.5253,-0.9581)..(-2.3261,-1.163) ..controls(-2.1269,-1.3679)and(-1.8356,-1.5755)..(-1.4325,-1.7292) ..controls(-1.0294,-1.8828)and(-0.5171,-1.9751)..(0,-1.9751)
..controls(0.5171,-1.9751)and(1.0294,-1.8828)..(1.4325,-1.7292) ..controls(1.8356,-1.5755)and(2.1269,-1.3679)..(2.3261,-1.163) ..controls(2.5253,-0.9581)and(2.6412,-0.7552)..(2.7149,-0.5623) ..controls(2.7885,-0.3693)and(2.8193,-0.1845)..(2.8193,0) --cycle;
\fill[heat!6] (2.7565,0)
..controls(2.7565,0.1804)and(2.7259,0.3611)..(2.653,0.5494) ..controls(2.5801,0.7378)and(2.4652,0.9356)..(2.2689,1.1344) ..controls(2.0725,1.3333)and(1.786,1.5336)..(1.3926,1.681) ..controls(0.9992,1.8285)and(0.5017,1.9165)..(0,1.9165)
..controls(-0.5017,1.9165)and(-0.9992,1.8285)..(-1.3926,1.681) ..controls(-1.786,1.5336)and(-2.0725,1.3333)..(-2.2689,1.1344) ..controls(-2.4652,0.9356)and(-2.5801,0.7378)..(-2.653,0.5494) ..controls(-2.7259,0.3611)and(-2.7565,0.1804)..(-2.7565,0)
..controls(-2.7565,-0.1804)and(-2.7259,-0.3611)..(-2.653,-0.5494) ..controls(-2.5801,-0.7378)and(-2.4652,-0.9356)..(-2.2689,-1.1344) ..controls(-2.0725,-1.3333)and(-1.786,-1.5336)..(-1.3926,-1.681) ..controls(-0.9992,-1.8285)and(-0.5017,-1.9165)..(0,-1.9165)
..controls(0.5017,-1.9165)and(0.9992,-1.8285)..(1.3926,-1.681) ..controls(1.786,-1.5336)and(2.0725,-1.3333)..(2.2689,-1.1344) ..controls(2.4652,-0.9356)and(2.5801,-0.7378)..(2.653,-0.5494) ..controls(2.7259,-0.3611)and(2.7565,-0.1804)..(2.7565,0) --cycle;
\fill[heat!7] (2.7019,0)
..controls(2.7019,0.1768)and(2.6715,0.354)..(2.5992,0.5383) ..controls(2.527,0.7227)and(2.413,0.916)..(2.2192,1.1096) ..controls(2.0253,1.3031)and(1.7431,1.4971)..(1.358,1.6393) ..controls(0.973,1.7815)and(0.4885,1.8658)..(0,1.8658)
..controls(-0.4885,1.8658)and(-0.973,1.7815)..(-1.358,1.6393) ..controls(-1.7431,1.4971)and(-2.0253,1.3031)..(-2.2192,1.1096) ..controls(-2.413,0.916)and(-2.527,0.7227)..(-2.5992,0.5383) ..controls(-2.6715,0.354)and(-2.7019,0.1768)..(-2.7019,0)
..controls(-2.7019,-0.1768)and(-2.6715,-0.354)..(-2.5992,-0.5383) ..controls(-2.527,-0.7227)and(-2.413,-0.916)..(-2.2192,-1.1096) ..controls(-2.0253,-1.3031)and(-1.7431,-1.4971)..(-1.358,-1.6393) ..controls(-0.973,-1.7815)and(-0.4885,-1.8658)..(0,-1.8658)
..controls(0.4885,-1.8658)and(0.973,-1.7815)..(1.358,-1.6393) ..controls(1.7431,-1.4971)and(2.0253,-1.3031)..(2.2192,-1.1096) ..controls(2.413,-0.916)and(2.527,-0.7227)..(2.5992,-0.5383) ..controls(2.6715,-0.354)and(2.7019,-0.1768)..(2.7019,0) --cycle;
\fill[heat!8] (2.6534,0)
..controls(2.6534,0.1737)and(2.6231,0.3476)..(2.5514,0.5284) ..controls(2.4797,0.7092)and(2.3666,0.8986)..(2.1749,1.0875) ..controls(1.9833,1.2763)and(1.7048,1.4647)..(1.3273,1.6022) ..controls(0.9498,1.7397)and(0.4767,1.8208)..(0,1.8208)
..controls(-0.4767,1.8208)and(-0.9498,1.7397)..(-1.3273,1.6022) ..controls(-1.7048,1.4647)and(-1.9833,1.2763)..(-2.1749,1.0875) ..controls(-2.3666,0.8986)and(-2.4797,0.7092)..(-2.5514,0.5284) ..controls(-2.6231,0.3476)and(-2.6534,0.1737)..(-2.6534,0)
..controls(-2.6534,-0.1737)and(-2.6231,-0.3476)..(-2.5514,-0.5284) ..controls(-2.4797,-0.7092)and(-2.3666,-0.8986)..(-2.1749,-1.0875) ..controls(-1.9833,-1.2763)and(-1.7048,-1.4647)..(-1.3273,-1.6022) ..controls(-0.9498,-1.7397)and(-0.4767,-1.8208)..(0,-1.8208)
..controls(0.4767,-1.8208)and(0.9498,-1.7397)..(1.3273,-1.6022) ..controls(1.7048,-1.4647)and(1.9833,-1.2763)..(2.1749,-1.0875) ..controls(2.3666,-0.8986)and(2.4797,-0.7092)..(2.5514,-0.5284) ..controls(2.6231,-0.3476)and(2.6534,-0.1737)..(2.6534,0) --cycle;
\fill[heat!9] (2.6094,0)
..controls(2.6094,0.1708)and(2.5793,0.3419)..(2.5081,0.5194) ..controls(2.4369,0.697)and(2.3245,0.8828)..(2.1349,1.0674) ..controls(1.9452,1.2521)and(1.6703,1.4354)..(1.2996,1.5687) ..controls(0.9288,1.702)and(0.466,1.7802)..(0,1.7802)
..controls(-0.466,1.7802)and(-0.9288,1.702)..(-1.2996,1.5687) ..controls(-1.6703,1.4354)and(-1.9452,1.2521)..(-2.1349,1.0674) ..controls(-2.3245,0.8828)and(-2.4369,0.697)..(-2.5081,0.5194) ..controls(-2.5793,0.3419)and(-2.6094,0.1708)..(-2.6094,0)
..controls(-2.6094,-0.1708)and(-2.5793,-0.3419)..(-2.5081,-0.5194) ..controls(-2.4369,-0.697)and(-2.3245,-0.8828)..(-2.1349,-1.0674) ..controls(-1.9452,-1.2521)and(-1.6703,-1.4354)..(-1.2996,-1.5687) ..controls(-0.9288,-1.702)and(-0.466,-1.7802)..(0,-1.7802)
..controls(0.466,-1.7802)and(0.9288,-1.702)..(1.2996,-1.5687) ..controls(1.6703,-1.4354)and(1.9452,-1.2521)..(2.1349,-1.0674) ..controls(2.3245,-0.8828)and(2.4369,-0.697)..(2.5081,-0.5194) ..controls(2.5793,-0.3419)and(2.6094,-0.1708)..(2.6094,0) --cycle;
\fill[heat!10] (2.569,0)
..controls(2.569,0.1681)and(2.5391,0.3366)..(2.4683,0.5112) ..controls(2.3975,0.6858)and(2.2858,0.8683)..(2.0981,1.049) ..controls(1.9103,1.2298)and(1.6385,1.4085)..(1.2741,1.538) ..controls(0.9096,1.6674)and(0.4563,1.743)..(0,1.743)
..controls(-0.4563,1.743)and(-0.9096,1.6674)..(-1.2741,1.538) ..controls(-1.6385,1.4085)and(-1.9103,1.2298)..(-2.0981,1.049) ..controls(-2.2858,0.8683)and(-2.3975,0.6858)..(-2.4683,0.5112) ..controls(-2.5391,0.3366)and(-2.569,0.1681)..(-2.569,0)
..controls(-2.569,-0.1681)and(-2.5391,-0.3366)..(-2.4683,-0.5112) ..controls(-2.3975,-0.6858)and(-2.2858,-0.8683)..(-2.0981,-1.049) ..controls(-1.9103,-1.2298)and(-1.6385,-1.4085)..(-1.2741,-1.538) ..controls(-0.9096,-1.6674)and(-0.4563,-1.743)..(0,-1.743)
..controls(0.4563,-1.743)and(0.9096,-1.6674)..(1.2741,-1.538) ..controls(1.6385,-1.4085)and(1.9103,-1.2298)..(2.0981,-1.049) ..controls(2.2858,-0.8683)and(2.3975,-0.6858)..(2.4683,-0.5112) ..controls(2.5391,-0.3366)and(2.569,-0.1681)..(2.569,0) --cycle;
\fill[heat!11] (2.5315,0)
..controls(2.5315,0.1657)and(2.5017,0.3317)..(2.4314,0.5035) ..controls(2.361,0.6754)and(2.2499,0.8548)..(2.0639,1.0319) ..controls(1.8779,1.2091)and(1.6091,1.3835)..(1.2505,1.5095) ..controls(0.8919,1.6354)and(0.4473,1.7086)..(0,1.7086)
..controls(-0.4473,1.7086)and(-0.8919,1.6354)..(-1.2505,1.5095) ..controls(-1.6091,1.3835)and(-1.8779,1.2091)..(-2.0639,1.0319) ..controls(-2.2499,0.8548)and(-2.361,0.6754)..(-2.4314,0.5035) ..controls(-2.5017,0.3317)and(-2.5315,0.1657)..(-2.5315,0)
..controls(-2.5315,-0.1657)and(-2.5017,-0.3317)..(-2.4314,-0.5035) ..controls(-2.361,-0.6754)and(-2.2499,-0.8548)..(-2.0639,-1.0319) ..controls(-1.8779,-1.2091)and(-1.6091,-1.3835)..(-1.2505,-1.5095) ..controls(-0.8919,-1.6354)and(-0.4473,-1.7086)..(0,-1.7086)
..controls(0.4473,-1.7086)and(0.8919,-1.6354)..(1.2505,-1.5095) ..controls(1.6091,-1.3835)and(1.8779,-1.2091)..(2.0639,-1.0319) ..controls(2.2499,-0.8548)and(2.361,-0.6754)..(2.4314,-0.5035) ..controls(2.5017,-0.3317)and(2.5315,-0.1657)..(2.5315,0) --cycle;
\fill[heat!12] (2.4964,0)
..controls(2.4964,0.1634)and(2.4668,0.3271)..(2.3968,0.4964) ..controls(2.3268,0.6657)and(2.2163,0.8422)..(2.0319,1.016) ..controls(1.8475,1.1897)and(1.5816,1.3601)..(1.2284,1.4828) ..controls(0.8753,1.6055)and(0.4389,1.6765)..(0,1.6765)
..controls(-0.4389,1.6765)and(-0.8753,1.6055)..(-1.2284,1.4828) ..controls(-1.5816,1.3601)and(-1.8475,1.1897)..(-2.0319,1.016) ..controls(-2.2163,0.8422)and(-2.3268,0.6657)..(-2.3968,0.4964) ..controls(-2.4668,0.3271)and(-2.4964,0.1634)..(-2.4964,0)
..controls(-2.4964,-0.1634)and(-2.4668,-0.3271)..(-2.3968,-0.4964) ..controls(-2.3268,-0.6657)and(-2.2163,-0.8422)..(-2.0319,-1.016) ..controls(-1.8475,-1.1897)and(-1.5816,-1.3601)..(-1.2284,-1.4828) ..controls(-0.8753,-1.6055)and(-0.4389,-1.6765)..(0,-1.6765)
..controls(0.4389,-1.6765)and(0.8753,-1.6055)..(1.2284,-1.4828) ..controls(1.5816,-1.3601)and(1.8475,-1.1897)..(2.0319,-1.016) ..controls(2.2163,-0.8422)and(2.3268,-0.6657)..(2.3968,-0.4964) ..controls(2.4668,-0.3271)and(2.4964,-0.1634)..(2.4964,0) --cycle;
\fill[heat!13] (2.4634,0)
..controls(2.4634,0.1612)and(2.4338,0.3228)..(2.3642,0.4896) ..controls(2.2946,0.6565)and(2.1846,0.8303)..(2.0018,1.0009) ..controls(1.8189,1.1715)and(1.5557,1.3381)..(1.2077,1.4578) ..controls(0.8597,1.5774)and(0.431,1.6463)..(0,1.6463)
..controls(-0.431,1.6463)and(-0.8597,1.5774)..(-1.2077,1.4578) ..controls(-1.5557,1.3381)and(-1.8189,1.1715)..(-2.0018,1.0009) ..controls(-2.1846,0.8303)and(-2.2946,0.6565)..(-2.3642,0.4896) ..controls(-2.4338,0.3228)and(-2.4634,0.1612)..(-2.4634,0)
..controls(-2.4634,-0.1612)and(-2.4338,-0.3228)..(-2.3642,-0.4896) ..controls(-2.2946,-0.6565)and(-2.1846,-0.8303)..(-2.0018,-1.0009) ..controls(-1.8189,-1.1715)and(-1.5557,-1.3381)..(-1.2077,-1.4578) ..controls(-0.8597,-1.5774)and(-0.431,-1.6463)..(0,-1.6463)
..controls(0.431,-1.6463)and(0.8597,-1.5774)..(1.2077,-1.4578) ..controls(1.5557,-1.3381)and(1.8189,-1.1715)..(2.0018,-1.0009) ..controls(2.1846,-0.8303)and(2.2946,-0.6565)..(2.3642,-0.4896) ..controls(2.4338,-0.3228)and(2.4634,-0.1612)..(2.4634,0) --cycle;
\fill[heat!14] (2.432,0)
..controls(2.432,0.1592)and(2.4025,0.3187)..(2.3333,0.4832) ..controls(2.264,0.6478)and(2.1546,0.819)..(1.9732,0.9866) ..controls(1.7918,1.1542)and(1.5311,1.3173)..(1.188,1.434) ..controls(0.8449,1.5508)and(0.4235,1.6178)..(0,1.6178)
..controls(-0.4235,1.6178)and(-0.8449,1.5508)..(-1.188,1.434) ..controls(-1.5311,1.3173)and(-1.7918,1.1542)..(-1.9732,0.9866) ..controls(-2.1546,0.819)and(-2.264,0.6478)..(-2.3333,0.4832) ..controls(-2.4025,0.3187)and(-2.432,0.1592)..(-2.432,0)
..controls(-2.432,-0.1592)and(-2.4025,-0.3187)..(-2.3333,-0.4832) ..controls(-2.264,-0.6478)and(-2.1546,-0.819)..(-1.9732,-0.9866) ..controls(-1.7918,-1.1542)and(-1.5311,-1.3173)..(-1.188,-1.434) ..controls(-0.8449,-1.5508)and(-0.4235,-1.6178)..(0,-1.6178)
..controls(0.4235,-1.6178)and(0.8449,-1.5508)..(1.188,-1.434) ..controls(1.5311,-1.3173)and(1.7918,-1.1542)..(1.9732,-0.9866) ..controls(2.1546,-0.819)and(2.264,-0.6478)..(2.3333,-0.4832) ..controls(2.4025,-0.3187)and(2.432,-0.1592)..(2.432,0) --cycle;
\fill[heat!15] (2.4021,0)
..controls(2.4021,0.1572)and(2.3727,0.3148)..(2.3038,0.4771) ..controls(2.2348,0.6395)and(2.1259,0.8082)..(1.9459,0.973) ..controls(1.7659,1.1377)and(1.5077,1.2974)..(1.1693,1.4114) ..controls(0.8308,1.5255)and(0.4164,1.5906)..(0,1.5906)
..controls(-0.4164,1.5906)and(-0.8308,1.5255)..(-1.1693,1.4114) ..controls(-1.5077,1.2974)and(-1.7659,1.1377)..(-1.9459,0.973) ..controls(-2.1259,0.8082)and(-2.2348,0.6395)..(-2.3038,0.4771) ..controls(-2.3727,0.3148)and(-2.4021,0.1572)..(-2.4021,0)
..controls(-2.4021,-0.1572)and(-2.3727,-0.3148)..(-2.3038,-0.4771) ..controls(-2.2348,-0.6395)and(-2.1259,-0.8082)..(-1.9459,-0.973) ..controls(-1.7659,-1.1377)and(-1.5077,-1.2974)..(-1.1693,-1.4114) ..controls(-0.8308,-1.5255)and(-0.4164,-1.5906)..(0,-1.5906)
..controls(0.4164,-1.5906)and(0.8308,-1.5255)..(1.1693,-1.4114) ..controls(1.5077,-1.2974)and(1.7659,-1.1377)..(1.9459,-0.973) ..controls(2.1259,-0.8082)and(2.2348,-0.6395)..(2.3038,-0.4771) ..controls(2.3727,-0.3148)and(2.4021,-0.1572)..(2.4021,0) --cycle;
\fill[heat!16] (2.3735,0)
..controls(2.3735,0.1553)and(2.3442,0.311)..(2.2756,0.4713) ..controls(2.2069,0.6316)and(2.0985,0.7979)..(1.9198,0.9599) ..controls(1.7412,1.1219)and(1.4853,1.2784)..(1.1514,1.3898) ..controls(0.8174,1.5013)and(0.4096,1.5647)..(0,1.5647)
..controls(-0.4096,1.5647)and(-0.8174,1.5013)..(-1.1514,1.3898) ..controls(-1.4853,1.2784)and(-1.7412,1.1219)..(-1.9198,0.9599) ..controls(-2.0985,0.7979)and(-2.2069,0.6316)..(-2.2756,0.4713) ..controls(-2.3442,0.311)and(-2.3735,0.1553)..(-2.3735,0)
..controls(-2.3735,-0.1553)and(-2.3442,-0.311)..(-2.2756,-0.4713) ..controls(-2.2069,-0.6316)and(-2.0985,-0.7979)..(-1.9198,-0.9599) ..controls(-1.7412,-1.1219)and(-1.4853,-1.2784)..(-1.1514,-1.3898) ..controls(-0.8174,-1.5013)and(-0.4096,-1.5647)..(0,-1.5647)
..controls(0.4096,-1.5647)and(0.8174,-1.5013)..(1.1514,-1.3898) ..controls(1.4853,-1.2784)and(1.7412,-1.1219)..(1.9198,-0.9599) ..controls(2.0985,-0.7979)and(2.2069,-0.6316)..(2.2756,-0.4713) ..controls(2.3442,-0.311)and(2.3735,-0.1553)..(2.3735,0) --cycle;
\fill[heat!17] (2.346,0)
..controls(2.346,0.1535)and(2.3168,0.3074)..(2.2484,0.4657) ..controls(2.1801,0.6239)and(2.0721,0.788)..(1.8948,0.9474) ..controls(1.7174,1.1067)and(1.4639,1.2601)..(1.1342,1.3691) ..controls(0.8046,1.4781)and(0.4032,1.5399)..(0,1.5399)
..controls(-0.4032,1.5399)and(-0.8046,1.4781)..(-1.1342,1.3691) ..controls(-1.4639,1.2601)and(-1.7174,1.1067)..(-1.8948,0.9474) ..controls(-2.0721,0.788)and(-2.1801,0.6239)..(-2.2484,0.4657) ..controls(-2.3168,0.3074)and(-2.346,0.1535)..(-2.346,0)
..controls(-2.346,-0.1535)and(-2.3168,-0.3074)..(-2.2484,-0.4657) ..controls(-2.1801,-0.6239)and(-2.0721,-0.788)..(-1.8948,-0.9474) ..controls(-1.7174,-1.1067)and(-1.4639,-1.2601)..(-1.1342,-1.3691) ..controls(-0.8046,-1.4781)and(-0.4032,-1.5399)..(0,-1.5399)
..controls(0.4032,-1.5399)and(0.8046,-1.4781)..(1.1342,-1.3691) ..controls(1.4639,-1.2601)and(1.7174,-1.1067)..(1.8948,-0.9474) ..controls(2.0721,-0.788)and(2.1801,-0.6239)..(2.2484,-0.4657) ..controls(2.3168,-0.3074)and(2.346,-0.1535)..(2.346,0) --cycle;
\fill[heat!18] (2.3194,0)
..controls(2.3194,0.1518)and(2.2903,0.3039)..(2.2223,0.4602) ..controls(2.1542,0.6166)and(2.0467,0.7785)..(1.8706,0.9353) ..controls(1.6945,1.0921)and(1.4432,1.2426)..(1.1177,1.3492) ..controls(0.7922,1.4558)and(0.3969,1.5161)..(0,1.5161)
..controls(-0.3969,1.5161)and(-0.7922,1.4558)..(-1.1177,1.3492) ..controls(-1.4432,1.2426)and(-1.6945,1.0921)..(-1.8706,0.9353) ..controls(-2.0467,0.7785)and(-2.1542,0.6166)..(-2.2223,0.4602) ..controls(-2.2903,0.3039)and(-2.3194,0.1518)..(-2.3194,0)
..controls(-2.3194,-0.1518)and(-2.2903,-0.3039)..(-2.2223,-0.4602) ..controls(-2.1542,-0.6166)and(-2.0467,-0.7785)..(-1.8706,-0.9353) ..controls(-1.6945,-1.0921)and(-1.4432,-1.2426)..(-1.1177,-1.3492) ..controls(-0.7922,-1.4558)and(-0.3969,-1.5161)..(0,-1.5161)
..controls(0.3969,-1.5161)and(0.7922,-1.4558)..(1.1177,-1.3492) ..controls(1.4432,-1.2426)and(1.6945,-1.0921)..(1.8706,-0.9353) ..controls(2.0467,-0.7785)and(2.1542,-0.6166)..(2.2223,-0.4602) ..controls(2.2903,-0.3039)and(2.3194,-0.1518)..(2.3194,0) --cycle;
\fill[heat!19] (2.2938,0)
..controls(2.2938,0.1501)and(2.2648,0.3006)..(2.197,0.455) ..controls(2.1292,0.6094)and(2.0221,0.7692)..(1.8472,0.9236) ..controls(1.6723,1.078)and(1.4232,1.2256)..(1.1017,1.3299) ..controls(0.7803,1.4343)and(0.3909,1.493)..(0,1.493)
..controls(-0.3909,1.493)and(-0.7803,1.4343)..(-1.1017,1.3299) ..controls(-1.4232,1.2256)and(-1.6723,1.078)..(-1.8472,0.9236) ..controls(-2.0221,0.7692)and(-2.1292,0.6094)..(-2.197,0.455) ..controls(-2.2648,0.3006)and(-2.2938,0.1501)..(-2.2938,0)
..controls(-2.2938,-0.1501)and(-2.2648,-0.3006)..(-2.197,-0.455) ..controls(-2.1292,-0.6094)and(-2.0221,-0.7692)..(-1.8472,-0.9236) ..controls(-1.6723,-1.078)and(-1.4232,-1.2256)..(-1.1017,-1.3299) ..controls(-0.7803,-1.4343)and(-0.3909,-1.493)..(0,-1.493)
..controls(0.3909,-1.493)and(0.7803,-1.4343)..(1.1017,-1.3299) ..controls(1.4232,-1.2256)and(1.6723,-1.078)..(1.8472,-0.9236) ..controls(2.0221,-0.7692)and(2.1292,-0.6094)..(2.197,-0.455) ..controls(2.2648,-0.3006)and(2.2938,-0.1501)..(2.2938,0) --cycle;
\fill[heat!20] (2.2689,0)
..controls(2.2689,0.1485)and(2.24,0.2973)..(2.1724,0.4499) ..controls(2.1049,0.6025)and(1.9982,0.7603)..(1.8245,0.9123) ..controls(1.6508,1.0643)and(1.4038,1.2091)..(1.0863,1.3113) ..controls(0.7687,1.4134)and(0.3851,1.4708)..(0,1.4708)
..controls(-0.3851,1.4708)and(-0.7687,1.4134)..(-1.0863,1.3113) ..controls(-1.4038,1.2091)and(-1.6508,1.0643)..(-1.8245,0.9123) ..controls(-1.9982,0.7603)and(-2.1049,0.6025)..(-2.1724,0.4499) ..controls(-2.24,0.2973)and(-2.2689,0.1485)..(-2.2689,0)
..controls(-2.2689,-0.1485)and(-2.24,-0.2973)..(-2.1724,-0.4499) ..controls(-2.1049,-0.6025)and(-1.9982,-0.7603)..(-1.8245,-0.9123) ..controls(-1.6508,-1.0643)and(-1.4038,-1.2091)..(-1.0863,-1.3113) ..controls(-0.7687,-1.4134)and(-0.3851,-1.4708)..(0,-1.4708)
..controls(0.3851,-1.4708)and(0.7687,-1.4134)..(1.0863,-1.3113) ..controls(1.4038,-1.2091)and(1.6508,-1.0643)..(1.8245,-0.9123) ..controls(1.9982,-0.7603)and(2.1049,-0.6025)..(2.1724,-0.4499) ..controls(2.24,-0.2973)and(2.2689,-0.1485)..(2.2689,0) --cycle;
\fill[heat!21] (2.2447,0)
..controls(2.2447,0.1469)and(2.2159,0.2942)..(2.1486,0.445) ..controls(2.0813,0.5958)and(1.975,0.7516)..(1.8025,0.9013) ..controls(1.63,1.0509)and(1.385,1.1931)..(1.0713,1.2932) ..controls(0.7576,1.3932)and(0.3794,1.4492)..(0,1.4492)
..controls(-0.3794,1.4492)and(-0.7576,1.3932)..(-1.0713,1.2932) ..controls(-1.385,1.1931)and(-1.63,1.0509)..(-1.8025,0.9013) ..controls(-1.975,0.7516)and(-2.0813,0.5958)..(-2.1486,0.445) ..controls(-2.2159,0.2942)and(-2.2447,0.1469)..(-2.2447,0)
..controls(-2.2447,-0.1469)and(-2.2159,-0.2942)..(-2.1486,-0.445) ..controls(-2.0813,-0.5958)and(-1.975,-0.7516)..(-1.8025,-0.9013) ..controls(-1.63,-1.0509)and(-1.385,-1.1931)..(-1.0713,-1.2932) ..controls(-0.7576,-1.3932)and(-0.3794,-1.4492)..(0,-1.4492)
..controls(0.3794,-1.4492)and(0.7576,-1.3932)..(1.0713,-1.2932) ..controls(1.385,-1.1931)and(1.63,-1.0509)..(1.8025,-0.9013) ..controls(1.975,-0.7516)and(2.0813,-0.5958)..(2.1486,-0.445) ..controls(2.2159,-0.2942)and(2.2447,-0.1469)..(2.2447,0) --cycle;
\fill[heat!22] (2.2212,0)
..controls(2.2212,0.1454)and(2.1924,0.2911)..(2.1253,0.4402) ..controls(2.0583,0.5893)and(1.9524,0.7431)..(1.781,0.8905) ..controls(1.6096,1.038)and(1.3667,1.1775)..(1.0567,1.2756) ..controls(0.7467,1.3736)and(0.3739,1.4282)..(0,1.4282)
..controls(-0.3739,1.4282)and(-0.7467,1.3736)..(-1.0567,1.2756) ..controls(-1.3667,1.1775)and(-1.6096,1.038)..(-1.781,0.8905) ..controls(-1.9524,0.7431)and(-2.0583,0.5893)..(-2.1253,0.4402) ..controls(-2.1924,0.2911)and(-2.2212,0.1454)..(-2.2212,0)
..controls(-2.2212,-0.1454)and(-2.1924,-0.2911)..(-2.1253,-0.4402) ..controls(-2.0583,-0.5893)and(-1.9524,-0.7431)..(-1.781,-0.8905) ..controls(-1.6096,-1.038)and(-1.3667,-1.1775)..(-1.0567,-1.2756) ..controls(-0.7467,-1.3736)and(-0.3739,-1.4282)..(0,-1.4282)
..controls(0.3739,-1.4282)and(0.7467,-1.3736)..(1.0567,-1.2756) ..controls(1.3667,-1.1775)and(1.6096,-1.038)..(1.781,-0.8905) ..controls(1.9524,-0.7431)and(2.0583,-0.5893)..(2.1253,-0.4402) ..controls(2.1924,-0.2911)and(2.2212,-0.1454)..(2.2212,0) --cycle;
\fill[heat!23] (2.1982,0)
..controls(2.1982,0.1439)and(2.1694,0.2881)..(2.1026,0.4355) ..controls(2.0358,0.5829)and(1.9304,0.7348)..(1.7601,0.88) ..controls(1.5898,1.0253)and(1.3489,1.1624)..(1.0425,1.2584) ..controls(0.7361,1.3545)and(0.3686,1.4078)..(0,1.4078)
..controls(-0.3686,1.4078)and(-0.7361,1.3545)..(-1.0425,1.2584) ..controls(-1.3489,1.1624)and(-1.5898,1.0253)..(-1.7601,0.88) ..controls(-1.9304,0.7348)and(-2.0358,0.5829)..(-2.1026,0.4355) ..controls(-2.1694,0.2881)and(-2.1982,0.1439)..(-2.1982,0)
..controls(-2.1982,-0.1439)and(-2.1694,-0.2881)..(-2.1026,-0.4355) ..controls(-2.0358,-0.5829)and(-1.9304,-0.7348)..(-1.7601,-0.88) ..controls(-1.5898,-1.0253)and(-1.3489,-1.1624)..(-1.0425,-1.2584) ..controls(-0.7361,-1.3545)and(-0.3686,-1.4078)..(0,-1.4078)
..controls(0.3686,-1.4078)and(0.7361,-1.3545)..(1.0425,-1.2584) ..controls(1.3489,-1.1624)and(1.5898,-1.0253)..(1.7601,-0.88) ..controls(1.9304,-0.7348)and(2.0358,-0.5829)..(2.1026,-0.4355) ..controls(2.1694,-0.2881)and(2.1982,-0.1439)..(2.1982,0) --cycle;
\fill[heat!24] (2.1757,0)
..controls(2.1757,0.1424)and(2.147,0.2851)..(2.0804,0.4309) ..controls(2.0139,0.5766)and(1.9088,0.7267)..(1.7396,0.8698) ..controls(1.5704,1.0129)and(1.3315,1.1475)..(1.0286,1.2417) ..controls(0.7258,1.3358)and(0.3634,1.3879)..(0,1.3879)
..controls(-0.3634,1.3879)and(-0.7258,1.3358)..(-1.0286,1.2417) ..controls(-1.3315,1.1475)and(-1.5704,1.0129)..(-1.7396,0.8698) ..controls(-1.9088,0.7267)and(-2.0139,0.5766)..(-2.0804,0.4309) ..controls(-2.147,0.2851)and(-2.1757,0.1424)..(-2.1757,0)
..controls(-2.1757,-0.1424)and(-2.147,-0.2851)..(-2.0804,-0.4309) ..controls(-2.0139,-0.5766)and(-1.9088,-0.7267)..(-1.7396,-0.8698) ..controls(-1.5704,-1.0129)and(-1.3315,-1.1475)..(-1.0286,-1.2417) ..controls(-0.7258,-1.3358)and(-0.3634,-1.3879)..(0,-1.3879)
..controls(0.3634,-1.3879)and(0.7258,-1.3358)..(1.0286,-1.2417) ..controls(1.3315,-1.1475)and(1.5704,-1.0129)..(1.7396,-0.8698) ..controls(1.9088,-0.7267)and(2.0139,-0.5766)..(2.0804,-0.4309) ..controls(2.147,-0.2851)and(2.1757,-0.1424)..(2.1757,0) --cycle;
\fill[heat!25] (2.1536,0)
..controls(2.1536,0.141)and(2.125,0.2822)..(2.0587,0.4264) ..controls(1.9924,0.5705)and(1.8876,0.7187)..(1.7195,0.8598) ..controls(1.5514,1.0008)and(1.3144,1.133)..(1.0151,1.2253) ..controls(0.7157,1.3176)and(0.3583,1.3685)..(0,1.3685)
..controls(-0.3583,1.3685)and(-0.7157,1.3176)..(-1.0151,1.2253) ..controls(-1.3144,1.133)and(-1.5514,1.0008)..(-1.7195,0.8598) ..controls(-1.8876,0.7187)and(-1.9924,0.5705)..(-2.0587,0.4264) ..controls(-2.125,0.2822)and(-2.1536,0.141)..(-2.1536,0)
..controls(-2.1536,-0.141)and(-2.125,-0.2822)..(-2.0587,-0.4264) ..controls(-1.9924,-0.5705)and(-1.8876,-0.7187)..(-1.7195,-0.8598) ..controls(-1.5514,-1.0008)and(-1.3144,-1.133)..(-1.0151,-1.2253) ..controls(-0.7157,-1.3176)and(-0.3583,-1.3685)..(0,-1.3685)
..controls(0.3583,-1.3685)and(0.7157,-1.3176)..(1.0151,-1.2253) ..controls(1.3144,-1.133)and(1.5514,-1.0008)..(1.7195,-0.8598) ..controls(1.8876,-0.7187)and(1.9924,-0.5705)..(2.0587,-0.4264) ..controls(2.125,-0.2822)and(2.1536,-0.141)..(2.1536,0) --cycle;
\fill[heat!26] (2.132,0)
..controls(2.132,0.1395)and(2.1034,0.2794)..(2.0373,0.4219) ..controls(1.9713,0.5645)and(1.8669,0.7109)..(1.6998,0.8499) ..controls(1.5328,0.9889)and(1.2977,1.1188)..(1.0018,1.2092) ..controls(0.7058,1.2997)and(0.3533,1.3495)..(0,1.3495)
..controls(-0.3533,1.3495)and(-0.7058,1.2997)..(-1.0018,1.2092) ..controls(-1.2977,1.1188)and(-1.5328,0.9889)..(-1.6998,0.8499) ..controls(-1.8669,0.7109)and(-1.9713,0.5645)..(-2.0373,0.4219) ..controls(-2.1034,0.2794)and(-2.132,0.1395)..(-2.132,0)
..controls(-2.132,-0.1395)and(-2.1034,-0.2794)..(-2.0373,-0.4219) ..controls(-1.9713,-0.5645)and(-1.8669,-0.7109)..(-1.6998,-0.8499) ..controls(-1.5328,-0.9889)and(-1.2977,-1.1188)..(-1.0018,-1.2092) ..controls(-0.7058,-1.2997)and(-0.3533,-1.3495)..(0,-1.3495)
..controls(0.3533,-1.3495)and(0.7058,-1.2997)..(1.0018,-1.2092) ..controls(1.2977,-1.1188)and(1.5328,-0.9889)..(1.6998,-0.8499) ..controls(1.8669,-0.7109)and(1.9713,-0.5645)..(2.0373,-0.4219) ..controls(2.1034,-0.2794)and(2.132,-0.1395)..(2.132,0) --cycle;
\fill[heat!27] (2.1107,0)
..controls(2.1107,0.1381)and(2.0822,0.2766)..(2.0164,0.4176) ..controls(1.9505,0.5586)and(1.8465,0.7033)..(1.6805,0.8402) ..controls(1.5145,0.9772)and(1.2813,1.1048)..(0.9887,1.1935) ..controls(0.6961,1.2822)and(0.3484,1.3308)..(0,1.3308)
..controls(-0.3484,1.3308)and(-0.6961,1.2822)..(-0.9887,1.1935) ..controls(-1.2813,1.1048)and(-1.5145,0.9772)..(-1.6805,0.8402) ..controls(-1.8465,0.7033)and(-1.9505,0.5586)..(-2.0164,0.4176) ..controls(-2.0822,0.2766)and(-2.1107,0.1381)..(-2.1107,0)
..controls(-2.1107,-0.1381)and(-2.0822,-0.2766)..(-2.0164,-0.4176) ..controls(-1.9505,-0.5586)and(-1.8465,-0.7033)..(-1.6805,-0.8402) ..controls(-1.5145,-0.9772)and(-1.2813,-1.1048)..(-0.9887,-1.1935) ..controls(-0.6961,-1.2822)and(-0.3484,-1.3308)..(0,-1.3308)
..controls(0.3484,-1.3308)and(0.6961,-1.2822)..(0.9887,-1.1935) ..controls(1.2813,-1.1048)and(1.5145,-0.9772)..(1.6805,-0.8402) ..controls(1.8465,-0.7033)and(1.9505,-0.5586)..(2.0164,-0.4176) ..controls(2.0822,-0.2766)and(2.1107,-0.1381)..(2.1107,0) --cycle;
\fill[heat!28] (2.0898,0)
..controls(2.0898,0.1368)and(2.0614,0.2739)..(1.9957,0.4133) ..controls(1.9301,0.5528)and(1.8264,0.6957)..(1.6614,0.8307) ..controls(1.4965,0.9657)and(1.2652,1.0911)..(0.9759,1.178) ..controls(0.6866,1.265)and(0.3436,1.3126)..(0,1.3126)
..controls(-0.3436,1.3126)and(-0.6866,1.265)..(-0.9759,1.178) ..controls(-1.2652,1.0911)and(-1.4965,0.9657)..(-1.6614,0.8307) ..controls(-1.8264,0.6957)and(-1.9301,0.5528)..(-1.9957,0.4133) ..controls(-2.0614,0.2739)and(-2.0898,0.1368)..(-2.0898,0)
..controls(-2.0898,-0.1368)and(-2.0614,-0.2739)..(-1.9957,-0.4133) ..controls(-1.9301,-0.5528)and(-1.8264,-0.6957)..(-1.6614,-0.8307) ..controls(-1.4965,-0.9657)and(-1.2652,-1.0911)..(-0.9759,-1.178) ..controls(-0.6866,-1.265)and(-0.3436,-1.3126)..(0,-1.3126)
..controls(0.3436,-1.3126)and(0.6866,-1.265)..(0.9759,-1.178) ..controls(1.2652,-1.0911)and(1.4965,-0.9657)..(1.6614,-0.8307) ..controls(1.8264,-0.6957)and(1.9301,-0.5528)..(1.9957,-0.4133) ..controls(2.0614,-0.2739)and(2.0898,-0.1368)..(2.0898,0) --cycle;
\fill[heat!29] (2.0692,0)
..controls(2.0692,0.1354)and(2.0408,0.2712)..(1.9754,0.4091) ..controls(1.91,0.547)and(1.8066,0.6883)..(1.6427,0.8213) ..controls(1.4788,0.9544)and(1.2493,1.0776)..(0.9633,1.1628) ..controls(0.6773,1.2481)and(0.3389,1.2946)..(0,1.2946)
..controls(-0.3389,1.2946)and(-0.6773,1.2481)..(-0.9633,1.1628) ..controls(-1.2493,1.0776)and(-1.4788,0.9544)..(-1.6427,0.8213) ..controls(-1.8066,0.6883)and(-1.91,0.547)..(-1.9754,0.4091) ..controls(-2.0408,0.2712)and(-2.0692,0.1354)..(-2.0692,0)
..controls(-2.0692,-0.1354)and(-2.0408,-0.2712)..(-1.9754,-0.4091) ..controls(-1.91,-0.547)and(-1.8066,-0.6883)..(-1.6427,-0.8213) ..controls(-1.4788,-0.9544)and(-1.2493,-1.0776)..(-0.9633,-1.1628) ..controls(-0.6773,-1.2481)and(-0.3389,-1.2946)..(0,-1.2946)
..controls(0.3389,-1.2946)and(0.6773,-1.2481)..(0.9633,-1.1628) ..controls(1.2493,-1.0776)and(1.4788,-0.9544)..(1.6427,-0.8213) ..controls(1.8066,-0.6883)and(1.91,-0.547)..(1.9754,-0.4091) ..controls(2.0408,-0.2712)and(2.0692,-0.1354)..(2.0692,0) --cycle;
\fill[heat!30] (2.0488,0)
..controls(2.0488,0.1341)and(2.0205,0.2685)..(1.9553,0.405) ..controls(1.8901,0.5414)and(1.7871,0.6809)..(1.6242,0.8121) ..controls(1.4613,0.9433)and(1.2337,1.0642)..(0.9509,1.1478) ..controls(0.6681,1.2315)and(0.3343,1.2769)..(0,1.2769)
..controls(-0.3343,1.2769)and(-0.6681,1.2315)..(-0.9509,1.1478) ..controls(-1.2337,1.0642)and(-1.4613,0.9433)..(-1.6242,0.8121) ..controls(-1.7871,0.6809)and(-1.8901,0.5414)..(-1.9553,0.405) ..controls(-2.0205,0.2685)and(-2.0488,0.1341)..(-2.0488,0)
..controls(-2.0488,-0.1341)and(-2.0205,-0.2685)..(-1.9553,-0.405) ..controls(-1.8901,-0.5414)and(-1.7871,-0.6809)..(-1.6242,-0.8121) ..controls(-1.4613,-0.9433)and(-1.2337,-1.0642)..(-0.9509,-1.1478) ..controls(-0.6681,-1.2315)and(-0.3343,-1.2769)..(0,-1.2769)
..controls(0.3343,-1.2769)and(0.6681,-1.2315)..(0.9509,-1.1478) ..controls(1.2337,-1.0642)and(1.4613,-0.9433)..(1.6242,-0.8121) ..controls(1.7871,-0.6809)and(1.8901,-0.5414)..(1.9553,-0.405) ..controls(2.0205,-0.2685)and(2.0488,-0.1341)..(2.0488,0) --cycle;
\fill[heat!31] (2.0287,0)
..controls(2.0287,0.1328)and(2.0005,0.2659)..(1.9355,0.4009) ..controls(1.8705,0.5358)and(1.7678,0.6737)..(1.6059,0.803) ..controls(1.4441,0.9322)and(1.2183,1.0511)..(0.9387,1.1331) ..controls(0.6591,1.2151)and(0.3297,1.2595)..(0,1.2595)
..controls(-0.3297,1.2595)and(-0.6591,1.2151)..(-0.9387,1.1331) ..controls(-1.2183,1.0511)and(-1.4441,0.9322)..(-1.6059,0.803) ..controls(-1.7678,0.6737)and(-1.8705,0.5358)..(-1.9355,0.4009) ..controls(-2.0005,0.2659)and(-2.0287,0.1328)..(-2.0287,0)
..controls(-2.0287,-0.1328)and(-2.0005,-0.2659)..(-1.9355,-0.4009) ..controls(-1.8705,-0.5358)and(-1.7678,-0.6737)..(-1.6059,-0.803) ..controls(-1.4441,-0.9322)and(-1.2183,-1.0511)..(-0.9387,-1.1331) ..controls(-0.6591,-1.2151)and(-0.3297,-1.2595)..(0,-1.2595)
..controls(0.3297,-1.2595)and(0.6591,-1.2151)..(0.9387,-1.1331) ..controls(1.2183,-1.0511)and(1.4441,-0.9322)..(1.6059,-0.803) ..controls(1.7678,-0.6737)and(1.8705,-0.5358)..(1.9355,-0.4009) ..controls(2.0005,-0.2659)and(2.0287,-0.1328)..(2.0287,0) --cycle;
\fill[heat!32] (2.0089,0)
..controls(2.0089,0.1315)and(1.9807,0.2633)..(1.9159,0.3968) ..controls(1.8511,0.5303)and(1.7488,0.6665)..(1.5879,0.7939) ..controls(1.427,0.9214)and(1.2031,1.0381)..(0.9266,1.1185) ..controls(0.6502,1.1989)and(0.3253,1.2424)..(0,1.2424)
..controls(-0.3253,1.2424)and(-0.6502,1.1989)..(-0.9266,1.1185) ..controls(-1.2031,1.0381)and(-1.427,0.9214)..(-1.5879,0.7939) ..controls(-1.7488,0.6665)and(-1.8511,0.5303)..(-1.9159,0.3968) ..controls(-1.9807,0.2633)and(-2.0089,0.1315)..(-2.0089,0)
..controls(-2.0089,-0.1315)and(-1.9807,-0.2633)..(-1.9159,-0.3968) ..controls(-1.8511,-0.5303)and(-1.7488,-0.6665)..(-1.5879,-0.7939) ..controls(-1.427,-0.9214)and(-1.2031,-1.0381)..(-0.9266,-1.1185) ..controls(-0.6502,-1.1989)and(-0.3253,-1.2424)..(0,-1.2424)
..controls(0.3253,-1.2424)and(0.6502,-1.1989)..(0.9266,-1.1185) ..controls(1.2031,-1.0381)and(1.427,-0.9214)..(1.5879,-0.7939) ..controls(1.7488,-0.6665)and(1.8511,-0.5303)..(1.9159,-0.3968) ..controls(1.9807,-0.2633)and(2.0089,-0.1315)..(2.0089,0) --cycle;
\fill[heat!33] (1.9892,0)
..controls(1.9892,0.1302)and(1.961,0.2607)..(1.8965,0.3928) ..controls(1.8319,0.5248)and(1.7299,0.6594)..(1.57,0.785) ..controls(1.4101,0.9106)and(1.188,1.0253)..(0.9147,1.1041) ..controls(0.6414,1.183)and(0.3208,1.2255)..(0,1.2255)
..controls(-0.3208,1.2255)and(-0.6414,1.183)..(-0.9147,1.1041) ..controls(-1.188,1.0253)and(-1.4101,0.9106)..(-1.57,0.785) ..controls(-1.7299,0.6594)and(-1.8319,0.5248)..(-1.8965,0.3928) ..controls(-1.961,0.2607)and(-1.9892,0.1302)..(-1.9892,0)
..controls(-1.9892,-0.1302)and(-1.961,-0.2607)..(-1.8965,-0.3928) ..controls(-1.8319,-0.5248)and(-1.7299,-0.6594)..(-1.57,-0.785) ..controls(-1.4101,-0.9106)and(-1.188,-1.0253)..(-0.9147,-1.1041) ..controls(-0.6414,-1.183)and(-0.3208,-1.2255)..(0,-1.2255)
..controls(0.3208,-1.2255)and(0.6414,-1.183)..(0.9147,-1.1041) ..controls(1.188,-1.0253)and(1.4101,-0.9106)..(1.57,-0.785) ..controls(1.7299,-0.6594)and(1.8319,-0.5248)..(1.8965,-0.3928) ..controls(1.961,-0.2607)and(1.9892,-0.1302)..(1.9892,0) --cycle;
\fill[heat!34] (1.9697,0)
..controls(1.9697,0.1289)and(1.9416,0.2582)..(1.8772,0.3888) ..controls(1.8128,0.5194)and(1.7112,0.6524)..(1.5523,0.7762) ..controls(1.3935,0.8999)and(1.1731,1.0126)..(0.9029,1.0899) ..controls(0.6327,1.1672)and(0.3165,1.2088)..(0,1.2088)
..controls(-0.3165,1.2088)and(-0.6327,1.1672)..(-0.9029,1.0899) ..controls(-1.1731,1.0126)and(-1.3935,0.8999)..(-1.5523,0.7762) ..controls(-1.7112,0.6524)and(-1.8128,0.5194)..(-1.8772,0.3888) ..controls(-1.9416,0.2582)and(-1.9697,0.1289)..(-1.9697,0)
..controls(-1.9697,-0.1289)and(-1.9416,-0.2582)..(-1.8772,-0.3888) ..controls(-1.8128,-0.5194)and(-1.7112,-0.6524)..(-1.5523,-0.7762) ..controls(-1.3935,-0.8999)and(-1.1731,-1.0126)..(-0.9029,-1.0899) ..controls(-0.6327,-1.1672)and(-0.3165,-1.2088)..(0,-1.2088)
..controls(0.3165,-1.2088)and(0.6327,-1.1672)..(0.9029,-1.0899) ..controls(1.1731,-1.0126)and(1.3935,-0.8999)..(1.5523,-0.7762) ..controls(1.7112,-0.6524)and(1.8128,-0.5194)..(1.8772,-0.3888) ..controls(1.9416,-0.2582)and(1.9697,-0.1289)..(1.9697,0) --cycle;
\fill[heat!35] (1.9504,0)
..controls(1.9504,0.1277)and(1.9223,0.2556)..(1.8581,0.3848) ..controls(1.794,0.514)and(1.6926,0.6454)..(1.5348,0.7674) ..controls(1.3769,0.8893)and(1.1584,1)..(0.8912,1.0758) ..controls(0.6241,1.1516)and(0.3121,1.1922)..(0,1.1922)
..controls(-0.3121,1.1922)and(-0.6241,1.1516)..(-0.8912,1.0758) ..controls(-1.1584,1)and(-1.3769,0.8893)..(-1.5348,0.7674) ..controls(-1.6926,0.6454)and(-1.794,0.514)..(-1.8581,0.3848) ..controls(-1.9223,0.2556)and(-1.9504,0.1277)..(-1.9504,0)
..controls(-1.9504,-0.1277)and(-1.9223,-0.2556)..(-1.8581,-0.3848) ..controls(-1.794,-0.514)and(-1.6926,-0.6454)..(-1.5348,-0.7674) ..controls(-1.3769,-0.8893)and(-1.1584,-1)..(-0.8912,-1.0758) ..controls(-0.6241,-1.1516)and(-0.3121,-1.1922)..(0,-1.1922)
..controls(0.3121,-1.1922)and(0.6241,-1.1516)..(0.8912,-1.0758) ..controls(1.1584,-1)and(1.3769,-0.8893)..(1.5348,-0.7674) ..controls(1.6926,-0.6454)and(1.794,-0.514)..(1.8581,-0.3848) ..controls(1.9223,-0.2556)and(1.9504,-0.1277)..(1.9504,0) --cycle;
\fill[heat!36] (1.9312,0)
..controls(1.9312,0.1264)and(1.9031,0.2531)..(1.8392,0.3809) ..controls(1.7752,0.5087)and(1.6742,0.6385)..(1.5173,0.7587) ..controls(1.3605,0.8789)and(1.1438,0.9876)..(0.8797,1.0619) ..controls(0.6156,1.1362)and(0.3078,1.1759)..(0,1.1759)
..controls(-0.3078,1.1759)and(-0.6156,1.1362)..(-0.8797,1.0619) ..controls(-1.1438,0.9876)and(-1.3605,0.8789)..(-1.5173,0.7587) ..controls(-1.6742,0.6385)and(-1.7752,0.5087)..(-1.8392,0.3809) ..controls(-1.9031,0.2531)and(-1.9312,0.1264)..(-1.9312,0)
..controls(-1.9312,-0.1264)and(-1.9031,-0.2531)..(-1.8392,-0.3809) ..controls(-1.7752,-0.5087)and(-1.6742,-0.6385)..(-1.5173,-0.7587) ..controls(-1.3605,-0.8789)and(-1.1438,-0.9876)..(-0.8797,-1.0619) ..controls(-0.6156,-1.1362)and(-0.3078,-1.1759)..(0,-1.1759)
..controls(0.3078,-1.1759)and(0.6156,-1.1362)..(0.8797,-1.0619) ..controls(1.1438,-0.9876)and(1.3605,-0.8789)..(1.5173,-0.7587) ..controls(1.6742,-0.6385)and(1.7752,-0.5087)..(1.8392,-0.3809) ..controls(1.9031,-0.2531)and(1.9312,-0.1264)..(1.9312,0) --cycle;
\fill[heat!37] (1.9121,0)
..controls(1.9121,0.1251)and(1.8841,0.2506)..(1.8203,0.377) ..controls(1.7566,0.5034)and(1.6559,0.6316)..(1.5,0.75) ..controls(1.3442,0.8685)and(1.1293,0.9752)..(0.8682,1.048) ..controls(0.6071,1.1209)and(0.3036,1.1597)..(0,1.1597)
..controls(-0.3036,1.1597)and(-0.6071,1.1209)..(-0.8682,1.048) ..controls(-1.1293,0.9752)and(-1.3442,0.8685)..(-1.5,0.75) ..controls(-1.6559,0.6316)and(-1.7566,0.5034)..(-1.8203,0.377) ..controls(-1.8841,0.2506)and(-1.9121,0.1251)..(-1.9121,0)
..controls(-1.9121,-0.1251)and(-1.8841,-0.2506)..(-1.8203,-0.377) ..controls(-1.7566,-0.5034)and(-1.6559,-0.6316)..(-1.5,-0.75) ..controls(-1.3442,-0.8685)and(-1.1293,-0.9752)..(-0.8682,-1.048) ..controls(-0.6071,-1.1209)and(-0.3036,-1.1597)..(0,-1.1597)
..controls(0.3036,-1.1597)and(0.6071,-1.1209)..(0.8682,-1.048) ..controls(1.1293,-0.9752)and(1.3442,-0.8685)..(1.5,-0.75) ..controls(1.6559,-0.6316)and(1.7566,-0.5034)..(1.8203,-0.377) ..controls(1.8841,-0.2506)and(1.9121,-0.1251)..(1.9121,0) --cycle;
\fill[heat!38] (1.8931,0)
..controls(1.8931,0.1239)and(1.8652,0.2481)..(1.8016,0.3731) ..controls(1.738,0.4981)and(1.6377,0.6247)..(1.4828,0.7414) ..controls(1.328,0.8581)and(1.1149,0.9629)..(0.8569,1.0343) ..controls(0.5988,1.1057)and(0.2994,1.1437)..(0,1.1437)
..controls(-0.2994,1.1437)and(-0.5988,1.1057)..(-0.8569,1.0343) ..controls(-1.1149,0.9629)and(-1.328,0.8581)..(-1.4828,0.7414) ..controls(-1.6377,0.6247)and(-1.738,0.4981)..(-1.8016,0.3731) ..controls(-1.8652,0.2481)and(-1.8931,0.1239)..(-1.8931,0)
..controls(-1.8931,-0.1239)and(-1.8652,-0.2481)..(-1.8016,-0.3731) ..controls(-1.738,-0.4981)and(-1.6377,-0.6247)..(-1.4828,-0.7414) ..controls(-1.328,-0.8581)and(-1.1149,-0.9629)..(-0.8569,-1.0343) ..controls(-0.5988,-1.1057)and(-0.2994,-1.1437)..(0,-1.1437)
..controls(0.2994,-1.1437)and(0.5988,-1.1057)..(0.8569,-1.0343) ..controls(1.1149,-0.9629)and(1.328,-0.8581)..(1.4828,-0.7414) ..controls(1.6377,-0.6247)and(1.738,-0.4981)..(1.8016,-0.3731) ..controls(1.8652,-0.2481)and(1.8931,-0.1239)..(1.8931,0) --cycle;
\fill[heat!39] (1.8742,0)
..controls(1.8742,0.1227)and(1.8463,0.2457)..(1.783,0.3693) ..controls(1.7196,0.4929)and(1.6196,0.6179)..(1.4657,0.7329) ..controls(1.3119,0.8478)and(1.1006,0.9507)..(0.8456,1.0207) ..controls(0.5905,1.0907)and(0.2952,1.1278)..(0,1.1278)
..controls(-0.2952,1.1278)and(-0.5905,1.0907)..(-0.8456,1.0207) ..controls(-1.1006,0.9507)and(-1.3119,0.8478)..(-1.4657,0.7329) ..controls(-1.6196,0.6179)and(-1.7196,0.4929)..(-1.783,0.3693) ..controls(-1.8463,0.2457)and(-1.8742,0.1227)..(-1.8742,0)
..controls(-1.8742,-0.1227)and(-1.8463,-0.2457)..(-1.783,-0.3693) ..controls(-1.7196,-0.4929)and(-1.6196,-0.6179)..(-1.4657,-0.7329) ..controls(-1.3119,-0.8478)and(-1.1006,-0.9507)..(-0.8456,-1.0207) ..controls(-0.5905,-1.0907)and(-0.2952,-1.1278)..(0,-1.1278)
..controls(0.2952,-1.1278)and(0.5905,-1.0907)..(0.8456,-1.0207) ..controls(1.1006,-0.9507)and(1.3119,-0.8478)..(1.4657,-0.7329) ..controls(1.6196,-0.6179)and(1.7196,-0.4929)..(1.783,-0.3693) ..controls(1.8463,-0.2457)and(1.8742,-0.1227)..(1.8742,0) --cycle;
\fill[heat!40] (1.8554,0)
..controls(1.8554,0.1214)and(1.8275,0.2432)..(1.7644,0.3654) ..controls(1.7012,0.4876)and(1.6015,0.6111)..(1.4487,0.7243) ..controls(1.2958,0.8376)and(1.0864,0.9386)..(0.8343,1.0071) ..controls(0.5823,1.0757)and(0.2911,1.112)..(0,1.112)
..controls(-0.2911,1.112)and(-0.5823,1.0757)..(-0.8343,1.0071) ..controls(-1.0864,0.9386)and(-1.2958,0.8376)..(-1.4487,0.7243) ..controls(-1.6015,0.6111)and(-1.7012,0.4876)..(-1.7644,0.3654) ..controls(-1.8275,0.2432)and(-1.8554,0.1214)..(-1.8554,0)
..controls(-1.8554,-0.1214)and(-1.8275,-0.2432)..(-1.7644,-0.3654) ..controls(-1.7012,-0.4876)and(-1.6015,-0.6111)..(-1.4487,-0.7243) ..controls(-1.2958,-0.8376)and(-1.0864,-0.9386)..(-0.8343,-1.0071) ..controls(-0.5823,-1.0757)and(-0.2911,-1.112)..(0,-1.112)
..controls(0.2911,-1.112)and(0.5823,-1.0757)..(0.8343,-1.0071) ..controls(1.0864,-0.9386)and(1.2958,-0.8376)..(1.4487,-0.7243) ..controls(1.6015,-0.6111)and(1.7012,-0.4876)..(1.7644,-0.3654) ..controls(1.8275,-0.2432)and(1.8554,-0.1214)..(1.8554,0) --cycle;
\fill[heat!41] (1.8366,0)
..controls(1.8366,0.1202)and(1.8088,0.2407)..(1.7458,0.3616) ..controls(1.6829,0.4824)and(1.5835,0.6044)..(1.4317,0.7159) ..controls(1.2799,0.8273)and(1.0723,0.9265)..(0.8232,0.9937) ..controls(0.5741,1.0609)and(0.287,1.0963)..(0,1.0963)
..controls(-0.287,1.0963)and(-0.5741,1.0609)..(-0.8232,0.9937) ..controls(-1.0723,0.9265)and(-1.2799,0.8273)..(-1.4317,0.7159) ..controls(-1.5835,0.6044)and(-1.6829,0.4824)..(-1.7458,0.3616) ..controls(-1.8088,0.2407)and(-1.8366,0.1202)..(-1.8366,0)
..controls(-1.8366,-0.1202)and(-1.8088,-0.2407)..(-1.7458,-0.3616) ..controls(-1.6829,-0.4824)and(-1.5835,-0.6044)..(-1.4317,-0.7159) ..controls(-1.2799,-0.8273)and(-1.0723,-0.9265)..(-0.8232,-0.9937) ..controls(-0.5741,-1.0609)and(-0.287,-1.0963)..(0,-1.0963)
..controls(0.287,-1.0963)and(0.5741,-1.0609)..(0.8232,-0.9937) ..controls(1.0723,-0.9265)and(1.2799,-0.8273)..(1.4317,-0.7159) ..controls(1.5835,-0.6044)and(1.6829,-0.4824)..(1.7458,-0.3616) ..controls(1.8088,-0.2407)and(1.8366,-0.1202)..(1.8366,0) --cycle;
\fill[heat!42] (1.8178,0)
..controls(1.8178,0.119)and(1.7901,0.2383)..(1.7273,0.3577) ..controls(1.6646,0.4772)and(1.5656,0.5976)..(1.4148,0.7074) ..controls(1.2639,0.8172)and(1.0582,0.9144)..(0.8121,0.9803) ..controls(0.5659,1.0461)and(0.2829,1.0807)..(0,1.0807)
..controls(-0.2829,1.0807)and(-0.5659,1.0461)..(-0.8121,0.9803) ..controls(-1.0582,0.9144)and(-1.2639,0.8172)..(-1.4148,0.7074) ..controls(-1.5656,0.5976)and(-1.6646,0.4772)..(-1.7273,0.3577) ..controls(-1.7901,0.2383)and(-1.8178,0.119)..(-1.8178,0)
..controls(-1.8178,-0.119)and(-1.7901,-0.2383)..(-1.7273,-0.3577) ..controls(-1.6646,-0.4772)and(-1.5656,-0.5976)..(-1.4148,-0.7074) ..controls(-1.2639,-0.8172)and(-1.0582,-0.9144)..(-0.8121,-0.9803) ..controls(-0.5659,-1.0461)and(-0.2829,-1.0807)..(0,-1.0807)
..controls(0.2829,-1.0807)and(0.5659,-1.0461)..(0.8121,-0.9803) ..controls(1.0582,-0.9144)and(1.2639,-0.8172)..(1.4148,-0.7074) ..controls(1.5656,-0.5976)and(1.6646,-0.4772)..(1.7273,-0.3577) ..controls(1.7901,-0.2383)and(1.8178,-0.119)..(1.8178,0) --cycle;
\fill[heat!43] (1.7991,0)
..controls(1.7991,0.1178)and(1.7714,0.2358)..(1.7088,0.3539) ..controls(1.6463,0.472)and(1.5476,0.5908)..(1.3978,0.6989) ..controls(1.2481,0.807)and(1.0442,0.9024)..(0.801,0.9669) ..controls(0.5579,1.0314)and(0.2789,1.0651)..(0,1.0651)
..controls(-0.2789,1.0651)and(-0.5579,1.0314)..(-0.801,0.9669) ..controls(-1.0442,0.9024)and(-1.2481,0.807)..(-1.3978,0.6989) ..controls(-1.5476,0.5908)and(-1.6463,0.472)..(-1.7088,0.3539) ..controls(-1.7714,0.2358)and(-1.7991,0.1178)..(-1.7991,0)
..controls(-1.7991,-0.1178)and(-1.7714,-0.2358)..(-1.7088,-0.3539) ..controls(-1.6463,-0.472)and(-1.5476,-0.5908)..(-1.3978,-0.6989) ..controls(-1.2481,-0.807)and(-1.0442,-0.9024)..(-0.801,-0.9669) ..controls(-0.5579,-1.0314)and(-0.2789,-1.0651)..(0,-1.0651)
..controls(0.2789,-1.0651)and(0.5579,-1.0314)..(0.801,-0.9669) ..controls(1.0442,-0.9024)and(1.2481,-0.807)..(1.3978,-0.6989) ..controls(1.5476,-0.5908)and(1.6463,-0.472)..(1.7088,-0.3539) ..controls(1.7714,-0.2358)and(1.7991,-0.1178)..(1.7991,0) --cycle;
\fill[heat!44] (1.7804,0)
..controls(1.7804,0.1165)and(1.7527,0.2334)..(1.6904,0.3501) ..controls(1.628,0.4668)and(1.5297,0.5841)..(1.381,0.6905) ..controls(1.2322,0.7969)and(1.0302,0.8905)..(0.79,0.9536) ..controls(0.5498,1.0167)and(0.2748,1.0497)..(0,1.0497)
..controls(-0.2748,1.0497)and(-0.5498,1.0167)..(-0.79,0.9536) ..controls(-1.0302,0.8905)and(-1.2322,0.7969)..(-1.381,0.6905) ..controls(-1.5297,0.5841)and(-1.628,0.4668)..(-1.6904,0.3501) ..controls(-1.7527,0.2334)and(-1.7804,0.1165)..(-1.7804,0)
..controls(-1.7804,-0.1165)and(-1.7527,-0.2334)..(-1.6904,-0.3501) ..controls(-1.628,-0.4668)and(-1.5297,-0.5841)..(-1.381,-0.6905) ..controls(-1.2322,-0.7969)and(-1.0302,-0.8905)..(-0.79,-0.9536) ..controls(-0.5498,-1.0167)and(-0.2748,-1.0497)..(0,-1.0497)
..controls(0.2748,-1.0497)and(0.5498,-1.0167)..(0.79,-0.9536) ..controls(1.0302,-0.8905)and(1.2322,-0.7969)..(1.381,-0.6905) ..controls(1.5297,-0.5841)and(1.628,-0.4668)..(1.6904,-0.3501) ..controls(1.7527,-0.2334)and(1.7804,-0.1165)..(1.7804,0) --cycle;
\fill[heat!45] (1.7616,0)
..controls(1.7616,0.1153)and(1.734,0.2309)..(1.6719,0.3463) ..controls(1.6097,0.4616)and(1.5118,0.5773)..(1.3641,0.682) ..controls(1.2163,0.7867)and(1.0162,0.8785)..(0.779,0.9403) ..controls(0.5418,1.0021)and(0.2708,1.0343)..(0,1.0343)
..controls(-0.2708,1.0343)and(-0.5418,1.0021)..(-0.779,0.9403) ..controls(-1.0162,0.8785)and(-1.2163,0.7867)..(-1.3641,0.682) ..controls(-1.5118,0.5773)and(-1.6097,0.4616)..(-1.6719,0.3463) ..controls(-1.734,0.2309)and(-1.7616,0.1153)..(-1.7616,0)
..controls(-1.7616,-0.1153)and(-1.734,-0.2309)..(-1.6719,-0.3463) ..controls(-1.6097,-0.4616)and(-1.5118,-0.5773)..(-1.3641,-0.682) ..controls(-1.2163,-0.7867)and(-1.0162,-0.8785)..(-0.779,-0.9403) ..controls(-0.5418,-1.0021)and(-0.2708,-1.0343)..(0,-1.0343)
..controls(0.2708,-1.0343)and(0.5418,-1.0021)..(0.779,-0.9403) ..controls(1.0162,-0.8785)and(1.2163,-0.7867)..(1.3641,-0.682) ..controls(1.5118,-0.5773)and(1.6097,-0.4616)..(1.6719,-0.3463) ..controls(1.734,-0.2309)and(1.7616,-0.1153)..(1.7616,0) --cycle;
\fill[heat!46] (1.7429,0)
..controls(1.7429,0.1141)and(1.7153,0.2285)..(1.6534,0.3424) ..controls(1.5914,0.4564)and(1.4938,0.5706)..(1.3472,0.6736) ..controls(1.2005,0.7766)and(1.0022,0.8666)..(0.768,0.927) ..controls(0.5338,0.9875)and(0.2668,1.0189)..(0,1.0189)
..controls(-0.2668,1.0189)and(-0.5338,0.9875)..(-0.768,0.927) ..controls(-1.0022,0.8666)and(-1.2005,0.7766)..(-1.3472,0.6736) ..controls(-1.4938,0.5706)and(-1.5914,0.4564)..(-1.6534,0.3424) ..controls(-1.7153,0.2285)and(-1.7429,0.1141)..(-1.7429,0)
..controls(-1.7429,-0.1141)and(-1.7153,-0.2285)..(-1.6534,-0.3424) ..controls(-1.5914,-0.4564)and(-1.4938,-0.5706)..(-1.3472,-0.6736) ..controls(-1.2005,-0.7766)and(-1.0022,-0.8666)..(-0.768,-0.927) ..controls(-0.5338,-0.9875)and(-0.2668,-1.0189)..(0,-1.0189)
..controls(0.2668,-1.0189)and(0.5338,-0.9875)..(0.768,-0.927) ..controls(1.0022,-0.8666)and(1.2005,-0.7766)..(1.3472,-0.6736) ..controls(1.4938,-0.5706)and(1.5914,-0.4564)..(1.6534,-0.3424) ..controls(1.7153,-0.2285)and(1.7429,-0.1141)..(1.7429,0) --cycle;
\fill[heat!47] (1.7241,0)
..controls(1.7241,0.1128)and(1.6966,0.226)..(1.6348,0.3386) ..controls(1.5731,0.4512)and(1.4758,0.5638)..(1.3302,0.6651) ..controls(1.1846,0.7664)and(0.9883,0.8546)..(0.757,0.9138) ..controls(0.5258,0.973)and(0.2627,1.0036)..(0,1.0036)
..controls(-0.2627,1.0036)and(-0.5258,0.973)..(-0.757,0.9138) ..controls(-0.9883,0.8546)and(-1.1846,0.7664)..(-1.3302,0.6651) ..controls(-1.4758,0.5638)and(-1.5731,0.4512)..(-1.6348,0.3386) ..controls(-1.6966,0.226)and(-1.7241,0.1128)..(-1.7241,0)
..controls(-1.7241,-0.1128)and(-1.6966,-0.226)..(-1.6348,-0.3386) ..controls(-1.5731,-0.4512)and(-1.4758,-0.5638)..(-1.3302,-0.6651) ..controls(-1.1846,-0.7664)and(-0.9883,-0.8546)..(-0.757,-0.9138) ..controls(-0.5258,-0.973)and(-0.2627,-1.0036)..(0,-1.0036)
..controls(0.2627,-1.0036)and(0.5258,-0.973)..(0.757,-0.9138) ..controls(0.9883,-0.8546)and(1.1846,-0.7664)..(1.3302,-0.6651) ..controls(1.4758,-0.5638)and(1.5731,-0.4512)..(1.6348,-0.3386) ..controls(1.6966,-0.226)and(1.7241,-0.1128)..(1.7241,0) --cycle;
\fill[heat!48] (1.7052,0)
..controls(1.7052,0.1116)and(1.6777,0.2235)..(1.6162,0.3347) ..controls(1.5547,0.4459)and(1.4578,0.557)..(1.3133,0.6566) ..controls(1.1688,0.7563)and(0.9743,0.8427)..(0.7461,0.9006) ..controls(0.5178,0.9585)and(0.2587,0.9883)..(0,0.9883)
..controls(-0.2587,0.9883)and(-0.5178,0.9585)..(-0.7461,0.9006) ..controls(-0.9743,0.8427)and(-1.1688,0.7563)..(-1.3133,0.6566) ..controls(-1.4578,0.557)and(-1.5547,0.4459)..(-1.6162,0.3347) ..controls(-1.6777,0.2235)and(-1.7052,0.1116)..(-1.7052,0)
..controls(-1.7052,-0.1116)and(-1.6777,-0.2235)..(-1.6162,-0.3347) ..controls(-1.5547,-0.4459)and(-1.4578,-0.557)..(-1.3133,-0.6566) ..controls(-1.1688,-0.7563)and(-0.9743,-0.8427)..(-0.7461,-0.9006) ..controls(-0.5178,-0.9585)and(-0.2587,-0.9883)..(0,-0.9883)
..controls(0.2587,-0.9883)and(0.5178,-0.9585)..(0.7461,-0.9006) ..controls(0.9743,-0.8427)and(1.1688,-0.7563)..(1.3133,-0.6566) ..controls(1.4578,-0.557)and(1.5547,-0.4459)..(1.6162,-0.3347) ..controls(1.6777,-0.2235)and(1.7052,-0.1116)..(1.7052,0) --cycle;
\fill[heat!49] (1.6863,0)
..controls(1.6863,0.1104)and(1.6588,0.2211)..(1.5975,0.3309) ..controls(1.5363,0.4407)and(1.4397,0.5502)..(1.2963,0.6481) ..controls(1.1528,0.7461)and(0.9603,0.8307)..(0.7351,0.8873) ..controls(0.5098,0.9439)and(0.2547,0.9731)..(0,0.9731)
..controls(-0.2547,0.9731)and(-0.5098,0.9439)..(-0.7351,0.8873) ..controls(-0.9603,0.8307)and(-1.1528,0.7461)..(-1.2963,0.6481) ..controls(-1.4397,0.5502)and(-1.5363,0.4407)..(-1.5975,0.3309) ..controls(-1.6588,0.2211)and(-1.6863,0.1104)..(-1.6863,0)
..controls(-1.6863,-0.1104)and(-1.6588,-0.2211)..(-1.5975,-0.3309) ..controls(-1.5363,-0.4407)and(-1.4397,-0.5502)..(-1.2963,-0.6481) ..controls(-1.1528,-0.7461)and(-0.9603,-0.8307)..(-0.7351,-0.8873) ..controls(-0.5098,-0.9439)and(-0.2547,-0.9731)..(0,-0.9731)
..controls(0.2547,-0.9731)and(0.5098,-0.9439)..(0.7351,-0.8873) ..controls(0.9603,-0.8307)and(1.1528,-0.7461)..(1.2963,-0.6481) ..controls(1.4397,-0.5502)and(1.5363,-0.4407)..(1.5975,-0.3309) ..controls(1.6588,-0.2211)and(1.6863,-0.1104)..(1.6863,0) --cycle;
\fill[heat!50] (1.6672,0)
..controls(1.6672,0.1091)and(1.6399,0.2186)..(1.5788,0.327) ..controls(1.5177,0.4354)and(1.4216,0.5433)..(1.2792,0.6396) ..controls(1.1369,0.7359)and(0.9463,0.8187)..(0.7241,0.8741) ..controls(0.5019,0.9294)and(0.2508,0.9578)..(0,0.9578)
..controls(-0.2508,0.9578)and(-0.5019,0.9294)..(-0.7241,0.8741) ..controls(-0.9463,0.8187)and(-1.1369,0.7359)..(-1.2792,0.6396) ..controls(-1.4216,0.5433)and(-1.5177,0.4354)..(-1.5788,0.327) ..controls(-1.6399,0.2186)and(-1.6672,0.1091)..(-1.6672,0)
..controls(-1.6672,-0.1091)and(-1.6399,-0.2186)..(-1.5788,-0.327) ..controls(-1.5177,-0.4354)and(-1.4216,-0.5433)..(-1.2792,-0.6396) ..controls(-1.1369,-0.7359)and(-0.9463,-0.8187)..(-0.7241,-0.8741) ..controls(-0.5019,-0.9294)and(-0.2508,-0.9578)..(0,-0.9578)
..controls(0.2508,-0.9578)and(0.5019,-0.9294)..(0.7241,-0.8741) ..controls(0.9463,-0.8187)and(1.1369,-0.7359)..(1.2792,-0.6396) ..controls(1.4216,-0.5433)and(1.5177,-0.4354)..(1.5788,-0.327) ..controls(1.6399,-0.2186)and(1.6672,-0.1091)..(1.6672,0) --cycle;
\fill[heat!51] (1.6481,0)
..controls(1.6481,0.1079)and(1.6208,0.2161)..(1.5599,0.3231) ..controls(1.4991,0.4301)and(1.4033,0.5364)..(1.2621,0.631) ..controls(1.1209,0.7256)and(0.9323,0.8067)..(0.7131,0.8608) ..controls(0.4939,0.9149)and(0.2468,0.9425)..(0,0.9425)
..controls(-0.2468,0.9425)and(-0.4939,0.9149)..(-0.7131,0.8608) ..controls(-0.9323,0.8067)and(-1.1209,0.7256)..(-1.2621,0.631) ..controls(-1.4033,0.5364)and(-1.4991,0.4301)..(-1.5599,0.3231) ..controls(-1.6208,0.2161)and(-1.6481,0.1079)..(-1.6481,0)
..controls(-1.6481,-0.1079)and(-1.6208,-0.2161)..(-1.5599,-0.3231) ..controls(-1.4991,-0.4301)and(-1.4033,-0.5364)..(-1.2621,-0.631) ..controls(-1.1209,-0.7256)and(-0.9323,-0.8067)..(-0.7131,-0.8608) ..controls(-0.4939,-0.9149)and(-0.2468,-0.9425)..(0,-0.9425)
..controls(0.2468,-0.9425)and(0.4939,-0.9149)..(0.7131,-0.8608) ..controls(0.9323,-0.8067)and(1.1209,-0.7256)..(1.2621,-0.631) ..controls(1.4033,-0.5364)and(1.4991,-0.4301)..(1.5599,-0.3231) ..controls(1.6208,-0.2161)and(1.6481,-0.1079)..(1.6481,0) --cycle;
\fill[heat!52] (1.6289,0)
..controls(1.6289,0.1066)and(1.6016,0.2135)..(1.5409,0.3191) ..controls(1.4803,0.4247)and(1.385,0.5295)..(1.2449,0.6224) ..controls(1.1048,0.7153)and(0.9182,0.7946)..(0.7021,0.8475) ..controls(0.4859,0.9003)and(0.2428,0.9272)..(0,0.9272)
..controls(-0.2428,0.9272)and(-0.4859,0.9003)..(-0.7021,0.8475) ..controls(-0.9182,0.7946)and(-1.1048,0.7153)..(-1.2449,0.6224) ..controls(-1.385,0.5295)and(-1.4803,0.4247)..(-1.5409,0.3191) ..controls(-1.6016,0.2135)and(-1.6289,0.1066)..(-1.6289,0)
..controls(-1.6289,-0.1066)and(-1.6016,-0.2135)..(-1.5409,-0.3191) ..controls(-1.4803,-0.4247)and(-1.385,-0.5295)..(-1.2449,-0.6224) ..controls(-1.1048,-0.7153)and(-0.9182,-0.7946)..(-0.7021,-0.8475) ..controls(-0.4859,-0.9003)and(-0.2428,-0.9272)..(0,-0.9272)
..controls(0.2428,-0.9272)and(0.4859,-0.9003)..(0.7021,-0.8475) ..controls(0.9182,-0.7946)and(1.1048,-0.7153)..(1.2449,-0.6224) ..controls(1.385,-0.5295)and(1.4803,-0.4247)..(1.5409,-0.3191) ..controls(1.6016,-0.2135)and(1.6289,-0.1066)..(1.6289,0) --cycle;
\fill[heat!53] (1.6095,0)
..controls(1.6095,0.1053)and(1.5822,0.211)..(1.5218,0.3152) ..controls(1.4614,0.4194)and(1.3665,0.5225)..(1.2275,0.6138) ..controls(1.0886,0.705)and(0.9041,0.7825)..(0.691,0.8341) ..controls(0.4779,0.8857)and(0.2387,0.9119)..(0,0.9119)
..controls(-0.2387,0.9119)and(-0.4779,0.8857)..(-0.691,0.8341) ..controls(-0.9041,0.7825)and(-1.0886,0.705)..(-1.2275,0.6138) ..controls(-1.3665,0.5225)and(-1.4614,0.4194)..(-1.5218,0.3152) ..controls(-1.5822,0.211)and(-1.6095,0.1053)..(-1.6095,0)
..controls(-1.6095,-0.1053)and(-1.5822,-0.211)..(-1.5218,-0.3152) ..controls(-1.4614,-0.4194)and(-1.3665,-0.5225)..(-1.2275,-0.6138) ..controls(-1.0886,-0.705)and(-0.9041,-0.7825)..(-0.691,-0.8341) ..controls(-0.4779,-0.8857)and(-0.2387,-0.9119)..(0,-0.9119)
..controls(0.2387,-0.9119)and(0.4779,-0.8857)..(0.691,-0.8341) ..controls(0.9041,-0.7825)and(1.0886,-0.705)..(1.2275,-0.6138) ..controls(1.3665,-0.5225)and(1.4614,-0.4194)..(1.5218,-0.3152) ..controls(1.5822,-0.211)and(1.6095,-0.1053)..(1.6095,0) --cycle;
\fill[heat!54] (1.5899,0)
..controls(1.5899,0.1041)and(1.5627,0.2084)..(1.5026,0.3112) ..controls(1.4424,0.4139)and(1.3479,0.5155)..(1.2101,0.605) ..controls(1.0723,0.6946)and(0.8899,0.7704)..(0.6799,0.8207) ..controls(0.4699,0.871)and(0.2347,0.8966)..(0,0.8966)
..controls(-0.2347,0.8966)and(-0.4699,0.871)..(-0.6799,0.8207) ..controls(-0.8899,0.7704)and(-1.0723,0.6946)..(-1.2101,0.605) ..controls(-1.3479,0.5155)and(-1.4424,0.4139)..(-1.5026,0.3112) ..controls(-1.5627,0.2084)and(-1.5899,0.1041)..(-1.5899,0)
..controls(-1.5899,-0.1041)and(-1.5627,-0.2084)..(-1.5026,-0.3112) ..controls(-1.4424,-0.4139)and(-1.3479,-0.5155)..(-1.2101,-0.605) ..controls(-1.0723,-0.6946)and(-0.8899,-0.7704)..(-0.6799,-0.8207) ..controls(-0.4699,-0.871)and(-0.2347,-0.8966)..(0,-0.8966)
..controls(0.2347,-0.8966)and(0.4699,-0.871)..(0.6799,-0.8207) ..controls(0.8899,-0.7704)and(1.0723,-0.6946)..(1.2101,-0.605) ..controls(1.3479,-0.5155)and(1.4424,-0.4139)..(1.5026,-0.3112) ..controls(1.5627,-0.2084)and(1.5899,-0.1041)..(1.5899,0) --cycle;
\fill[heat!55] (1.5702,0)
..controls(1.5702,0.1028)and(1.5431,0.2059)..(1.4831,0.3072) ..controls(1.4232,0.4085)and(1.3291,0.5084)..(1.1925,0.5963) ..controls(1.056,0.6841)and(0.8757,0.7581)..(0.6687,0.8072) ..controls(0.4618,0.8563)and(0.2307,0.8812)..(0,0.8812)
..controls(-0.2307,0.8812)and(-0.4618,0.8563)..(-0.6687,0.8072) ..controls(-0.8757,0.7581)and(-1.056,0.6841)..(-1.1925,0.5963) ..controls(-1.3291,0.5084)and(-1.4232,0.4085)..(-1.4831,0.3072) ..controls(-1.5431,0.2059)and(-1.5702,0.1028)..(-1.5702,0)
..controls(-1.5702,-0.1028)and(-1.5431,-0.2059)..(-1.4831,-0.3072) ..controls(-1.4232,-0.4085)and(-1.3291,-0.5084)..(-1.1925,-0.5963) ..controls(-1.056,-0.6841)and(-0.8757,-0.7581)..(-0.6687,-0.8072) ..controls(-0.4618,-0.8563)and(-0.2307,-0.8812)..(0,-0.8812)
..controls(0.2307,-0.8812)and(0.4618,-0.8563)..(0.6687,-0.8072) ..controls(0.8757,-0.7581)and(1.056,-0.6841)..(1.1925,-0.5963) ..controls(1.3291,-0.5084)and(1.4232,-0.4085)..(1.4831,-0.3072) ..controls(1.5431,-0.2059)and(1.5702,-0.1028)..(1.5702,0) --cycle;
\fill[heat!56] (1.5503,0)
..controls(1.5503,0.1015)and(1.5232,0.2032)..(1.4635,0.3031) ..controls(1.4038,0.403)and(1.3101,0.5013)..(1.1748,0.5874) ..controls(1.0395,0.6735)and(0.8613,0.7458)..(0.6575,0.7937) ..controls(0.4537,0.8416)and(0.2266,0.8657)..(0,0.8657)
..controls(-0.2266,0.8657)and(-0.4537,0.8416)..(-0.6575,0.7937) ..controls(-0.8613,0.7458)and(-1.0395,0.6735)..(-1.1748,0.5874) ..controls(-1.3101,0.5013)and(-1.4038,0.403)..(-1.4635,0.3031) ..controls(-1.5232,0.2032)and(-1.5503,0.1015)..(-1.5503,0)
..controls(-1.5503,-0.1015)and(-1.5232,-0.2032)..(-1.4635,-0.3031) ..controls(-1.4038,-0.403)and(-1.3101,-0.5013)..(-1.1748,-0.5874) ..controls(-1.0395,-0.6735)and(-0.8613,-0.7458)..(-0.6575,-0.7937) ..controls(-0.4537,-0.8416)and(-0.2266,-0.8657)..(0,-0.8657)
..controls(0.2266,-0.8657)and(0.4537,-0.8416)..(0.6575,-0.7937) ..controls(0.8613,-0.7458)and(1.0395,-0.6735)..(1.1748,-0.5874) ..controls(1.3101,-0.5013)and(1.4038,-0.403)..(1.4635,-0.3031) ..controls(1.5232,-0.2032)and(1.5503,-0.1015)..(1.5503,0) --cycle;
\fill[heat!57] (1.5301,0)
..controls(1.5301,0.1001)and(1.5031,0.2006)..(1.4437,0.299) ..controls(1.3842,0.3974)and(1.291,0.4941)..(1.1569,0.5785) ..controls(1.0228,0.6629)and(0.8469,0.7334)..(0.6462,0.7801) ..controls(0.4456,0.8267)and(0.2226,0.8502)..(0,0.8502)
..controls(-0.2226,0.8502)and(-0.4456,0.8267)..(-0.6462,0.7801) ..controls(-0.8469,0.7334)and(-1.0228,0.6629)..(-1.1569,0.5785) ..controls(-1.291,0.4941)and(-1.3842,0.3974)..(-1.4437,0.299) ..controls(-1.5031,0.2006)and(-1.5301,0.1001)..(-1.5301,0)
..controls(-1.5301,-0.1001)and(-1.5031,-0.2006)..(-1.4437,-0.299) ..controls(-1.3842,-0.3974)and(-1.291,-0.4941)..(-1.1569,-0.5785) ..controls(-1.0228,-0.6629)and(-0.8469,-0.7334)..(-0.6462,-0.7801) ..controls(-0.4456,-0.8267)and(-0.2226,-0.8502)..(0,-0.8502)
..controls(0.2226,-0.8502)and(0.4456,-0.8267)..(0.6462,-0.7801) ..controls(0.8469,-0.7334)and(1.0228,-0.6629)..(1.1569,-0.5785) ..controls(1.291,-0.4941)and(1.3842,-0.3974)..(1.4437,-0.299) ..controls(1.5031,-0.2006)and(1.5301,-0.1001)..(1.5301,0) --cycle;
\fill[heat!58] (1.5097,0)
..controls(1.5097,0.0988)and(1.4828,0.1979)..(1.4236,0.2948) ..controls(1.3644,0.3917)and(1.2717,0.4868)..(1.1389,0.5694) ..controls(1.0061,0.6521)and(0.8323,0.7209)..(0.6349,0.7664) ..controls(0.4375,0.8118)and(0.2185,0.8346)..(0,0.8346)
..controls(-0.2185,0.8346)and(-0.4375,0.8118)..(-0.6349,0.7664) ..controls(-0.8323,0.7209)and(-1.0061,0.6521)..(-1.1389,0.5694) ..controls(-1.2717,0.4868)and(-1.3644,0.3917)..(-1.4236,0.2948) ..controls(-1.4828,0.1979)and(-1.5097,0.0988)..(-1.5097,0)
..controls(-1.5097,-0.0988)and(-1.4828,-0.1979)..(-1.4236,-0.2948) ..controls(-1.3644,-0.3917)and(-1.2717,-0.4868)..(-1.1389,-0.5694) ..controls(-1.0061,-0.6521)and(-0.8323,-0.7209)..(-0.6349,-0.7664) ..controls(-0.4375,-0.8118)and(-0.2185,-0.8346)..(0,-0.8346)
..controls(0.2185,-0.8346)and(0.4375,-0.8118)..(0.6349,-0.7664) ..controls(0.8323,-0.7209)and(1.0061,-0.6521)..(1.1389,-0.5694) ..controls(1.2717,-0.4868)and(1.3644,-0.3917)..(1.4236,-0.2948) ..controls(1.4828,-0.1979)and(1.5097,-0.0988)..(1.5097,0) --cycle;
\fill[heat!59] (1.4891,0)
..controls(1.4891,0.0975)and(1.4622,0.1952)..(1.4033,0.2906) ..controls(1.3444,0.386)and(1.2521,0.4794)..(1.1206,0.5603) ..controls(0.9891,0.6412)and(0.8176,0.7083)..(0.6234,0.7525) ..controls(0.4292,0.7968)and(0.2144,0.8189)..(0,0.8189)
..controls(-0.2144,0.8189)and(-0.4292,0.7968)..(-0.6234,0.7525) ..controls(-0.8176,0.7083)and(-0.9891,0.6412)..(-1.1206,0.5603) ..controls(-1.2521,0.4794)and(-1.3444,0.386)..(-1.4033,0.2906) ..controls(-1.4622,0.1952)and(-1.4891,0.0975)..(-1.4891,0)
..controls(-1.4891,-0.0975)and(-1.4622,-0.1952)..(-1.4033,-0.2906) ..controls(-1.3444,-0.386)and(-1.2521,-0.4794)..(-1.1206,-0.5603) ..controls(-0.9891,-0.6412)and(-0.8176,-0.7083)..(-0.6234,-0.7525) ..controls(-0.4292,-0.7968)and(-0.2144,-0.8189)..(0,-0.8189)
..controls(0.2144,-0.8189)and(0.4292,-0.7968)..(0.6234,-0.7525) ..controls(0.8176,-0.7083)and(0.9891,-0.6412)..(1.1206,-0.5603) ..controls(1.2521,-0.4794)and(1.3444,-0.386)..(1.4033,-0.2906) ..controls(1.4622,-0.1952)and(1.4891,-0.0975)..(1.4891,0) --cycle;
\fill[heat!60] (1.4682,0)
..controls(1.4682,0.0961)and(1.4413,0.1925)..(1.3827,0.2864) ..controls(1.324,0.3802)and(1.2323,0.4719)..(1.1021,0.5511) ..controls(0.972,0.6303)and(0.8028,0.6956)..(0.6119,0.7386) ..controls(0.421,0.7816)and(0.2102,0.803)..(0,0.803)
..controls(-0.2102,0.803)and(-0.421,0.7816)..(-0.6119,0.7386) ..controls(-0.8028,0.6956)and(-0.972,0.6303)..(-1.1021,0.5511) ..controls(-1.2323,0.4719)and(-1.324,0.3802)..(-1.3827,0.2864) ..controls(-1.4413,0.1925)and(-1.4682,0.0961)..(-1.4682,0)
..controls(-1.4682,-0.0961)and(-1.4413,-0.1925)..(-1.3827,-0.2864) ..controls(-1.324,-0.3802)and(-1.2323,-0.4719)..(-1.1021,-0.5511) ..controls(-0.972,-0.6303)and(-0.8028,-0.6956)..(-0.6119,-0.7386) ..controls(-0.421,-0.7816)and(-0.2102,-0.803)..(0,-0.803)
..controls(0.2102,-0.803)and(0.421,-0.7816)..(0.6119,-0.7386) ..controls(0.8028,-0.6956)and(0.972,-0.6303)..(1.1021,-0.5511) ..controls(1.2323,-0.4719)and(1.324,-0.3802)..(1.3827,-0.2864) ..controls(1.4413,-0.1925)and(1.4682,-0.0961)..(1.4682,0) --cycle;
\fill[heat!61] (1.4469,0)
..controls(1.4469,0.0947)and(1.4201,0.1897)..(1.3617,0.282) ..controls(1.3034,0.3744)and(1.2122,0.4643)..(1.0834,0.5417) ..controls(0.9546,0.6191)and(0.7878,0.6827)..(0.6002,0.7245) ..controls(0.4126,0.7663)and(0.2061,0.7871)..(0,0.7871)
..controls(-0.2061,0.7871)and(-0.4126,0.7663)..(-0.6002,0.7245) ..controls(-0.7878,0.6827)and(-0.9546,0.6191)..(-1.0834,0.5417) ..controls(-1.2122,0.4643)and(-1.3034,0.3744)..(-1.3617,0.282) ..controls(-1.4201,0.1897)and(-1.4469,0.0947)..(-1.4469,0)
..controls(-1.4469,-0.0947)and(-1.4201,-0.1897)..(-1.3617,-0.282) ..controls(-1.3034,-0.3744)and(-1.2122,-0.4643)..(-1.0834,-0.5417) ..controls(-0.9546,-0.6191)and(-0.7878,-0.6827)..(-0.6002,-0.7245) ..controls(-0.4126,-0.7663)and(-0.2061,-0.7871)..(0,-0.7871)
..controls(0.2061,-0.7871)and(0.4126,-0.7663)..(0.6002,-0.7245) ..controls(0.7878,-0.6827)and(0.9546,-0.6191)..(1.0834,-0.5417) ..controls(1.2122,-0.4643)and(1.3034,-0.3744)..(1.3617,-0.282) ..controls(1.4201,-0.1897)and(1.4469,-0.0947)..(1.4469,0) --cycle;
\fill[heat!62] (1.4253,0)
..controls(1.4253,0.0933)and(1.3985,0.1869)..(1.3405,0.2776) ..controls(1.2825,0.3684)and(1.1918,0.4566)..(1.0644,0.5322) ..controls(0.9371,0.6079)and(0.7727,0.6697)..(0.5884,0.7103) ..controls(0.4042,0.7509)and(0.2018,0.771)..(0,0.771)
..controls(-0.2018,0.771)and(-0.4042,0.7509)..(-0.5884,0.7103) ..controls(-0.7727,0.6697)and(-0.9371,0.6079)..(-1.0644,0.5322) ..controls(-1.1918,0.4566)and(-1.2825,0.3684)..(-1.3405,0.2776) ..controls(-1.3985,0.1869)and(-1.4253,0.0933)..(-1.4253,0)
..controls(-1.4253,-0.0933)and(-1.3985,-0.1869)..(-1.3405,-0.2776) ..controls(-1.2825,-0.3684)and(-1.1918,-0.4566)..(-1.0644,-0.5322) ..controls(-0.9371,-0.6079)and(-0.7727,-0.6697)..(-0.5884,-0.7103) ..controls(-0.4042,-0.7509)and(-0.2018,-0.771)..(0,-0.771)
..controls(0.2018,-0.771)and(0.4042,-0.7509)..(0.5884,-0.7103) ..controls(0.7727,-0.6697)and(0.9371,-0.6079)..(1.0644,-0.5322) ..controls(1.1918,-0.4566)and(1.2825,-0.3684)..(1.3405,-0.2776) ..controls(1.3985,-0.1869)and(1.4253,-0.0933)..(1.4253,0) --cycle;
\fill[heat!63] (1.4033,0)
..controls(1.4033,0.0918)and(1.3766,0.184)..(1.3189,0.2731) ..controls(1.2612,0.3623)and(1.171,0.4487)..(1.0451,0.5226) ..controls(0.9192,0.5964)and(0.7573,0.6565)..(0.5765,0.6959) ..controls(0.3957,0.7353)and(0.1976,0.7547)..(0,0.7547)
..controls(-0.1976,0.7547)and(-0.3957,0.7353)..(-0.5765,0.6959) ..controls(-0.7573,0.6565)and(-0.9192,0.5964)..(-1.0451,0.5226) ..controls(-1.171,0.4487)and(-1.2612,0.3623)..(-1.3189,0.2731) ..controls(-1.3766,0.184)and(-1.4033,0.0918)..(-1.4033,0)
..controls(-1.4033,-0.0918)and(-1.3766,-0.184)..(-1.3189,-0.2731) ..controls(-1.2612,-0.3623)and(-1.171,-0.4487)..(-1.0451,-0.5226) ..controls(-0.9192,-0.5964)and(-0.7573,-0.6565)..(-0.5765,-0.6959) ..controls(-0.3957,-0.7353)and(-0.1976,-0.7547)..(0,-0.7547)
..controls(0.1976,-0.7547)and(0.3957,-0.7353)..(0.5765,-0.6959) ..controls(0.7573,-0.6565)and(0.9192,-0.5964)..(1.0451,-0.5226) ..controls(1.171,-0.4487)and(1.2612,-0.3623)..(1.3189,-0.2731) ..controls(1.3766,-0.184)and(1.4033,-0.0918)..(1.4033,0) --cycle;
\fill[heat!64] (1.3809,0)
..controls(1.3809,0.0904)and(1.3542,0.181)..(1.2968,0.2686) ..controls(1.2395,0.3561)and(1.1499,0.4407)..(1.0255,0.5128) ..controls(0.9012,0.5848)and(0.7418,0.6432)..(0.5644,0.6813) ..controls(0.3871,0.7195)and(0.1933,0.7383)..(0,0.7383)
..controls(-0.1933,0.7383)and(-0.3871,0.7195)..(-0.5644,0.6813) ..controls(-0.7418,0.6432)and(-0.9012,0.5848)..(-1.0255,0.5128) ..controls(-1.1499,0.4407)and(-1.2395,0.3561)..(-1.2968,0.2686) ..controls(-1.3542,0.181)and(-1.3809,0.0904)..(-1.3809,0)
..controls(-1.3809,-0.0904)and(-1.3542,-0.181)..(-1.2968,-0.2686) ..controls(-1.2395,-0.3561)and(-1.1499,-0.4407)..(-1.0255,-0.5128) ..controls(-0.9012,-0.5848)and(-0.7418,-0.6432)..(-0.5644,-0.6813) ..controls(-0.3871,-0.7195)and(-0.1933,-0.7383)..(0,-0.7383)
..controls(0.1933,-0.7383)and(0.3871,-0.7195)..(0.5644,-0.6813) ..controls(0.7418,-0.6432)and(0.9012,-0.5848)..(1.0255,-0.5128) ..controls(1.1499,-0.4407)and(1.2395,-0.3561)..(1.2968,-0.2686) ..controls(1.3542,-0.181)and(1.3809,-0.0904)..(1.3809,0) --cycle;
\fill[heat!65] (1.358,0)
..controls(1.358,0.0889)and(1.3314,0.178)..(1.2744,0.2639) ..controls(1.2173,0.3498)and(1.1284,0.4326)..(1.0056,0.5028) ..controls(0.8828,0.573)and(0.726,0.6296)..(0.5522,0.6666) ..controls(0.3784,0.7036)and(0.1889,0.7217)..(0,0.7217)
..controls(-0.1889,0.7217)and(-0.3784,0.7036)..(-0.5522,0.6666) ..controls(-0.726,0.6296)and(-0.8828,0.573)..(-1.0056,0.5028) ..controls(-1.1284,0.4326)and(-1.2173,0.3498)..(-1.2744,0.2639) ..controls(-1.3314,0.178)and(-1.358,0.0889)..(-1.358,0)
..controls(-1.358,-0.0889)and(-1.3314,-0.178)..(-1.2744,-0.2639) ..controls(-1.2173,-0.3498)and(-1.1284,-0.4326)..(-1.0056,-0.5028) ..controls(-0.8828,-0.573)and(-0.726,-0.6296)..(-0.5522,-0.6666) ..controls(-0.3784,-0.7036)and(-0.1889,-0.7217)..(0,-0.7217)
..controls(0.1889,-0.7217)and(0.3784,-0.7036)..(0.5522,-0.6666) ..controls(0.726,-0.6296)and(0.8828,-0.573)..(1.0056,-0.5028) ..controls(1.1284,-0.4326)and(1.2173,-0.3498)..(1.2744,-0.2639) ..controls(1.3314,-0.178)and(1.358,-0.0889)..(1.358,0) --cycle;
\fill[heat!66] (1.3346,0)
..controls(1.3346,0.0873)and(1.3081,0.175)..(1.2514,0.2592) ..controls(1.1947,0.3434)and(1.1065,0.4243)..(0.9853,0.4927) ..controls(0.8641,0.561)and(0.71,0.6158)..(0.5398,0.6516) ..controls(0.3696,0.6874)and(0.1845,0.7049)..(0,0.7049)
..controls(-0.1845,0.7049)and(-0.3696,0.6874)..(-0.5398,0.6516) ..controls(-0.71,0.6158)and(-0.8641,0.561)..(-0.9853,0.4927) ..controls(-1.1065,0.4243)and(-1.1947,0.3434)..(-1.2514,0.2592) ..controls(-1.3081,0.175)and(-1.3346,0.0873)..(-1.3346,0)
..controls(-1.3346,-0.0873)and(-1.3081,-0.175)..(-1.2514,-0.2592) ..controls(-1.1947,-0.3434)and(-1.1065,-0.4243)..(-0.9853,-0.4927) ..controls(-0.8641,-0.561)and(-0.71,-0.6158)..(-0.5398,-0.6516) ..controls(-0.3696,-0.6874)and(-0.1845,-0.7049)..(0,-0.7049)
..controls(0.1845,-0.7049)and(0.3696,-0.6874)..(0.5398,-0.6516) ..controls(0.71,-0.6158)and(0.8641,-0.561)..(0.9853,-0.4927) ..controls(1.1065,-0.4243)and(1.1947,-0.3434)..(1.2514,-0.2592) ..controls(1.3081,-0.175)and(1.3346,-0.0873)..(1.3346,0) --cycle;
\fill[heat!67] (1.3107,0)
..controls(1.3107,0.0858)and(1.2842,0.1718)..(1.2279,0.2543) ..controls(1.1716,0.3368)and(1.0841,0.4158)..(0.9646,0.4823) ..controls(0.8451,0.5488)and(0.6938,0.6018)..(0.5272,0.6364) ..controls(0.3607,0.671)and(0.1801,0.6878)..(0,0.6878)
..controls(-0.1801,0.6878)and(-0.3607,0.671)..(-0.5272,0.6364) ..controls(-0.6938,0.6018)and(-0.8451,0.5488)..(-0.9646,0.4823) ..controls(-1.0841,0.4158)and(-1.1716,0.3368)..(-1.2279,0.2543) ..controls(-1.2842,0.1718)and(-1.3107,0.0858)..(-1.3107,0)
..controls(-1.3107,-0.0858)and(-1.2842,-0.1718)..(-1.2279,-0.2543) ..controls(-1.1716,-0.3368)and(-1.0841,-0.4158)..(-0.9646,-0.4823) ..controls(-0.8451,-0.5488)and(-0.6938,-0.6018)..(-0.5272,-0.6364) ..controls(-0.3607,-0.671)and(-0.1801,-0.6878)..(0,-0.6878)
..controls(0.1801,-0.6878)and(0.3607,-0.671)..(0.5272,-0.6364) ..controls(0.6938,-0.6018)and(0.8451,-0.5488)..(0.9646,-0.4823) ..controls(1.0841,-0.4158)and(1.1716,-0.3368)..(1.2279,-0.2543) ..controls(1.2842,-0.1718)and(1.3107,-0.0858)..(1.3107,0) --cycle;
\fill[heat!68] (1.2861,0)
..controls(1.2861,0.0842)and(1.2598,0.1686)..(1.2039,0.2493) ..controls(1.148,0.3301)and(1.0612,0.4071)..(0.9434,0.4717) ..controls(0.8257,0.5363)and(0.6772,0.5876)..(0.5144,0.6209) ..controls(0.3516,0.6543)and(0.1755,0.6705)..(0,0.6705)
..controls(-0.1755,0.6705)and(-0.3516,0.6543)..(-0.5144,0.6209) ..controls(-0.6772,0.5876)and(-0.8257,0.5363)..(-0.9434,0.4717) ..controls(-1.0612,0.4071)and(-1.148,0.3301)..(-1.2039,0.2493) ..controls(-1.2598,0.1686)and(-1.2861,0.0842)..(-1.2861,0)
..controls(-1.2861,-0.0842)and(-1.2598,-0.1686)..(-1.2039,-0.2493) ..controls(-1.148,-0.3301)and(-1.0612,-0.4071)..(-0.9434,-0.4717) ..controls(-0.8257,-0.5363)and(-0.6772,-0.5876)..(-0.5144,-0.6209) ..controls(-0.3516,-0.6543)and(-0.1755,-0.6705)..(0,-0.6705)
..controls(0.1755,-0.6705)and(0.3516,-0.6543)..(0.5144,-0.6209) ..controls(0.6772,-0.5876)and(0.8257,-0.5363)..(0.9434,-0.4717) ..controls(1.0612,-0.4071)and(1.148,-0.3301)..(1.2039,-0.2493) ..controls(1.2598,-0.1686)and(1.2861,-0.0842)..(1.2861,0) --cycle;
\fill[heat!69] (1.2609,0)
..controls(1.2609,0.0825)and(1.2347,0.1653)..(1.1792,0.2442) ..controls(1.1237,0.3231)and(1.0377,0.3982)..(0.9218,0.4609) ..controls(0.8058,0.5236)and(0.6603,0.573)..(0.5013,0.6052) ..controls(0.3424,0.6373)and(0.1709,0.6529)..(0,0.6529)
..controls(-0.1709,0.6529)and(-0.3424,0.6373)..(-0.5013,0.6052) ..controls(-0.6603,0.573)and(-0.8058,0.5236)..(-0.9218,0.4609) ..controls(-1.0377,0.3982)and(-1.1237,0.3231)..(-1.1792,0.2442) ..controls(-1.2347,0.1653)and(-1.2609,0.0825)..(-1.2609,0)
..controls(-1.2609,-0.0825)and(-1.2347,-0.1653)..(-1.1792,-0.2442) ..controls(-1.1237,-0.3231)and(-1.0377,-0.3982)..(-0.9218,-0.4609) ..controls(-0.8058,-0.5236)and(-0.6603,-0.573)..(-0.5013,-0.6052) ..controls(-0.3424,-0.6373)and(-0.1709,-0.6529)..(0,-0.6529)
..controls(0.1709,-0.6529)and(0.3424,-0.6373)..(0.5013,-0.6052) ..controls(0.6603,-0.573)and(0.8058,-0.5236)..(0.9218,-0.4609) ..controls(1.0377,-0.3982)and(1.1237,-0.3231)..(1.1792,-0.2442) ..controls(1.2347,-0.1653)and(1.2609,-0.0825)..(1.2609,0) --cycle;
\fill[heat!70] (1.2349,0)
..controls(1.2349,0.0808)and(1.2088,0.1619)..(1.1538,0.239) ..controls(1.0987,0.316)and(1.0136,0.389)..(0.8996,0.4498) ..controls(0.7855,0.5105)and(0.6431,0.5582)..(0.488,0.5891) ..controls(0.333,0.6201)and(0.1662,0.635)..(0,0.635)
..controls(-0.1662,0.635)and(-0.333,0.6201)..(-0.488,0.5891) ..controls(-0.6431,0.5582)and(-0.7855,0.5105)..(-0.8996,0.4498) ..controls(-1.0136,0.389)and(-1.0987,0.316)..(-1.1538,0.239) ..controls(-1.2088,0.1619)and(-1.2349,0.0808)..(-1.2349,0)
..controls(-1.2349,-0.0808)and(-1.2088,-0.1619)..(-1.1538,-0.239) ..controls(-1.0987,-0.316)and(-1.0136,-0.389)..(-0.8996,-0.4498) ..controls(-0.7855,-0.5105)and(-0.6431,-0.5582)..(-0.488,-0.5891) ..controls(-0.333,-0.6201)and(-0.1662,-0.635)..(0,-0.635)
..controls(0.1662,-0.635)and(0.333,-0.6201)..(0.488,-0.5891) ..controls(0.6431,-0.5582)and(0.7855,-0.5105)..(0.8996,-0.4498) ..controls(1.0136,-0.389)and(1.0987,-0.316)..(1.1538,-0.239) ..controls(1.2088,-0.1619)and(1.2349,-0.0808)..(1.2349,0) --cycle;
\fill[heat!71] (1.2081,0)
..controls(1.2081,0.0791)and(1.1821,0.1584)..(1.1276,0.2335) ..controls(1.0731,0.3087)and(0.9888,0.3796)..(0.8768,0.4384) ..controls(0.7647,0.4971)and(0.6254,0.5429)..(0.4744,0.5727) ..controls(0.3234,0.6024)and(0.1615,0.6168)..(0,0.6168)
..controls(-0.1615,0.6168)and(-0.3234,0.6024)..(-0.4744,0.5727) ..controls(-0.6254,0.5429)and(-0.7647,0.4971)..(-0.8768,0.4384) ..controls(-0.9888,0.3796)and(-1.0731,0.3087)..(-1.1276,0.2335) ..controls(-1.1821,0.1584)and(-1.2081,0.0791)..(-1.2081,0)
..controls(-1.2081,-0.0791)and(-1.1821,-0.1584)..(-1.1276,-0.2335) ..controls(-1.0731,-0.3087)and(-0.9888,-0.3796)..(-0.8768,-0.4384) ..controls(-0.7647,-0.4971)and(-0.6254,-0.5429)..(-0.4744,-0.5727) ..controls(-0.3234,-0.6024)and(-0.1615,-0.6168)..(0,-0.6168)
..controls(0.1615,-0.6168)and(0.3234,-0.6024)..(0.4744,-0.5727) ..controls(0.6254,-0.5429)and(0.7647,-0.4971)..(0.8768,-0.4384) ..controls(0.9888,-0.3796)and(1.0731,-0.3087)..(1.1276,-0.2335) ..controls(1.1821,-0.1584)and(1.2081,-0.0791)..(1.2081,0) --cycle;
\fill[heat!72] (1.1804,0)
..controls(1.1804,0.0773)and(1.1545,0.1547)..(1.1005,0.2279) ..controls(1.0465,0.3011)and(0.9633,0.3699)..(0.8533,0.4267) ..controls(0.7434,0.4834)and(0.6074,0.5274)..(0.4605,0.5559) ..controls(0.3136,0.5844)and(0.1566,0.5981)..(0,0.5981)
..controls(-0.1566,0.5981)and(-0.3136,0.5844)..(-0.4605,0.5559) ..controls(-0.6074,0.5274)and(-0.7434,0.4834)..(-0.8533,0.4267) ..controls(-0.9633,0.3699)and(-1.0465,0.3011)..(-1.1005,0.2279) ..controls(-1.1545,0.1547)and(-1.1804,0.0773)..(-1.1804,0)
..controls(-1.1804,-0.0773)and(-1.1545,-0.1547)..(-1.1005,-0.2279) ..controls(-1.0465,-0.3011)and(-0.9633,-0.3699)..(-0.8533,-0.4267) ..controls(-0.7434,-0.4834)and(-0.6074,-0.5274)..(-0.4605,-0.5559) ..controls(-0.3136,-0.5844)and(-0.1566,-0.5981)..(0,-0.5981)
..controls(0.1566,-0.5981)and(0.3136,-0.5844)..(0.4605,-0.5559) ..controls(0.6074,-0.5274)and(0.7434,-0.4834)..(0.8533,-0.4267) ..controls(0.9633,-0.3699)and(1.0465,-0.3011)..(1.1005,-0.2279) ..controls(1.1545,-0.1547)and(1.1804,-0.0773)..(1.1804,0) --cycle;
\fill[heat!73] (1.1517,0)
..controls(1.1517,0.0754)and(1.1259,0.151)..(1.0725,0.2221) ..controls(1.0191,0.2933)and(0.9369,0.3599)..(0.8291,0.4146) ..controls(0.7214,0.4692)and(0.5888,0.5114)..(0.4462,0.5386) ..controls(0.3036,0.5659)and(0.1516,0.579)..(0,0.579)
..controls(-0.1516,0.579)and(-0.3036,0.5659)..(-0.4462,0.5386) ..controls(-0.5888,0.5114)and(-0.7214,0.4692)..(-0.8291,0.4146) ..controls(-0.9369,0.3599)and(-1.0191,0.2933)..(-1.0725,0.2221) ..controls(-1.1259,0.151)and(-1.1517,0.0754)..(-1.1517,0)
..controls(-1.1517,-0.0754)and(-1.1259,-0.151)..(-1.0725,-0.2221) ..controls(-1.0191,-0.2933)and(-0.9369,-0.3599)..(-0.8291,-0.4146) ..controls(-0.7214,-0.4692)and(-0.5888,-0.5114)..(-0.4462,-0.5386) ..controls(-0.3036,-0.5659)and(-0.1516,-0.579)..(0,-0.579)
..controls(0.1516,-0.579)and(0.3036,-0.5659)..(0.4462,-0.5386) ..controls(0.5888,-0.5114)and(0.7214,-0.4692)..(0.8291,-0.4146) ..controls(0.9369,-0.3599)and(1.0191,-0.2933)..(1.0725,-0.2221) ..controls(1.1259,-0.151)and(1.1517,-0.0754)..(1.1517,0) --cycle;
\fill[heat!74] (1.1219,0)
..controls(1.1219,0.0734)and(1.0962,0.147)..(1.0434,0.2161) ..controls(0.9906,0.2852)and(0.9095,0.3495)..(0.8041,0.4021) ..controls(0.6987,0.4546)and(0.5698,0.4949)..(0.4316,0.5209) ..controls(0.2934,0.547)and(0.1465,0.5594)..(0,0.5594)
..controls(-0.1465,0.5594)and(-0.2934,0.547)..(-0.4316,0.5209) ..controls(-0.5698,0.4949)and(-0.6987,0.4546)..(-0.8041,0.4021) ..controls(-0.9095,0.3495)and(-0.9906,0.2852)..(-1.0434,0.2161) ..controls(-1.0962,0.147)and(-1.1219,0.0734)..(-1.1219,0)
..controls(-1.1219,-0.0734)and(-1.0962,-0.147)..(-1.0434,-0.2161) ..controls(-0.9906,-0.2852)and(-0.9095,-0.3495)..(-0.8041,-0.4021) ..controls(-0.6987,-0.4546)and(-0.5698,-0.4949)..(-0.4316,-0.5209) ..controls(-0.2934,-0.547)and(-0.1465,-0.5594)..(0,-0.5594)
..controls(0.1465,-0.5594)and(0.2934,-0.547)..(0.4316,-0.5209) ..controls(0.5698,-0.4949)and(0.6987,-0.4546)..(0.8041,-0.4021) ..controls(0.9095,-0.3495)and(0.9906,-0.2852)..(1.0434,-0.2161) ..controls(1.0962,-0.147)and(1.1219,-0.0734)..(1.1219,0) --cycle;
\fill[heat!75] (1.0907,0)
..controls(1.0907,0.0714)and(1.0652,0.1429)..(1.0131,0.2098) ..controls(0.961,0.2767)and(0.8812,0.3387)..(0.7782,0.3891) ..controls(0.6753,0.4395)and(0.5501,0.4779)..(0.4164,0.5027) ..controls(0.2828,0.5275)and(0.1412,0.5393)..(0,0.5393)
..controls(-0.1412,0.5393)and(-0.2828,0.5275)..(-0.4164,0.5027) ..controls(-0.5501,0.4779)and(-0.6753,0.4395)..(-0.7782,0.3891) ..controls(-0.8812,0.3387)and(-0.961,0.2767)..(-1.0131,0.2098) ..controls(-1.0652,0.1429)and(-1.0907,0.0714)..(-1.0907,0)
..controls(-1.0907,-0.0714)and(-1.0652,-0.1429)..(-1.0131,-0.2098) ..controls(-0.961,-0.2767)and(-0.8812,-0.3387)..(-0.7782,-0.3891) ..controls(-0.6753,-0.4395)and(-0.5501,-0.4779)..(-0.4164,-0.5027) ..controls(-0.2828,-0.5275)and(-0.1412,-0.5393)..(0,-0.5393)
..controls(0.1412,-0.5393)and(0.2828,-0.5275)..(0.4164,-0.5027) ..controls(0.5501,-0.4779)and(0.6753,-0.4395)..(0.7782,-0.3891) ..controls(0.8812,-0.3387)and(0.961,-0.2767)..(1.0131,-0.2098) ..controls(1.0652,-0.1429)and(1.0907,-0.0714)..(1.0907,0) --cycle;
\fill[heat!76] (1.0581,0)
..controls(1.0581,0.0693)and(1.0328,0.1386)..(0.9814,0.2033) ..controls(0.93,0.2679)and(0.8516,0.3275)..(0.7513,0.3757) ..controls(0.651,0.4238)and(0.5297,0.4603)..(0.4008,0.4838) ..controls(0.2719,0.5074)and(0.1358,0.5186)..(0,0.5186)
..controls(-0.1358,0.5186)and(-0.2719,0.5074)..(-0.4008,0.4838) ..controls(-0.5297,0.4603)and(-0.651,0.4238)..(-0.7513,0.3757) ..controls(-0.8516,0.3275)and(-0.93,0.2679)..(-0.9814,0.2033) ..controls(-1.0328,0.1386)and(-1.0581,0.0693)..(-1.0581,0)
..controls(-1.0581,-0.0693)and(-1.0328,-0.1386)..(-0.9814,-0.2033) ..controls(-0.93,-0.2679)and(-0.8516,-0.3275)..(-0.7513,-0.3757) ..controls(-0.651,-0.4238)and(-0.5297,-0.4603)..(-0.4008,-0.4838) ..controls(-0.2719,-0.5074)and(-0.1358,-0.5186)..(0,-0.5186)
..controls(0.1358,-0.5186)and(0.2719,-0.5074)..(0.4008,-0.4838) ..controls(0.5297,-0.4603)and(0.651,-0.4238)..(0.7513,-0.3757) ..controls(0.8516,-0.3275)and(0.93,-0.2679)..(0.9814,-0.2033) ..controls(1.0328,-0.1386)and(1.0581,-0.0693)..(1.0581,0) --cycle;
\fill[heat!77] (1.0238,0)
..controls(1.0238,0.067)and(0.9987,0.1341)..(0.9482,0.1964) ..controls(0.8976,0.2586)and(0.8207,0.3157)..(0.7232,0.3616) ..controls(0.6257,0.4075)and(0.5086,0.4421)..(0.3847,0.4643) ..controls(0.2607,0.4866)and(0.1302,0.4972)..(0,0.4972)
..controls(-0.1302,0.4972)and(-0.2607,0.4866)..(-0.3847,0.4643) ..controls(-0.5086,0.4421)and(-0.6257,0.4075)..(-0.7232,0.3616) ..controls(-0.8207,0.3157)and(-0.8976,0.2586)..(-0.9482,0.1964) ..controls(-0.9987,0.1341)and(-1.0238,0.067)..(-1.0238,0)
..controls(-1.0238,-0.067)and(-0.9987,-0.1341)..(-0.9482,-0.1964) ..controls(-0.8976,-0.2586)and(-0.8207,-0.3157)..(-0.7232,-0.3616) ..controls(-0.6257,-0.4075)and(-0.5086,-0.4421)..(-0.3847,-0.4643) ..controls(-0.2607,-0.4866)and(-0.1302,-0.4972)..(0,-0.4972)
..controls(0.1302,-0.4972)and(0.2607,-0.4866)..(0.3847,-0.4643) ..controls(0.5086,-0.4421)and(0.6257,-0.4075)..(0.7232,-0.3616) ..controls(0.8207,-0.3157)and(0.8976,-0.2586)..(0.9482,-0.1964) ..controls(0.9987,-0.1341)and(1.0238,-0.067)..(1.0238,0) --cycle;
\fill[heat!78] (0.9875,0)
..controls(0.9875,0.0646)and(0.9627,0.1294)..(0.9131,0.1891) ..controls(0.8635,0.2488)and(0.7882,0.3033)..(0.6938,0.3469) ..controls(0.5994,0.3905)and(0.4866,0.423)..(0.3678,0.444) ..controls(0.249,0.465)and(0.1243,0.475)..(0,0.475)
..controls(-0.1243,0.475)and(-0.249,0.465)..(-0.3678,0.444) ..controls(-0.4866,0.423)and(-0.5994,0.3905)..(-0.6938,0.3469) ..controls(-0.7882,0.3033)and(-0.8635,0.2488)..(-0.9131,0.1891) ..controls(-0.9627,0.1294)and(-0.9875,0.0646)..(-0.9875,0)
..controls(-0.9875,-0.0646)and(-0.9627,-0.1294)..(-0.9131,-0.1891) ..controls(-0.8635,-0.2488)and(-0.7882,-0.3033)..(-0.6938,-0.3469) ..controls(-0.5994,-0.3905)and(-0.4866,-0.423)..(-0.3678,-0.444) ..controls(-0.249,-0.465)and(-0.1243,-0.475)..(0,-0.475)
..controls(0.1243,-0.475)and(0.249,-0.465)..(0.3678,-0.444) ..controls(0.4866,-0.423)and(0.5994,-0.3905)..(0.6938,-0.3469) ..controls(0.7882,-0.3033)and(0.8635,-0.2488)..(0.9131,-0.1891) ..controls(0.9627,-0.1294)and(0.9875,-0.0646)..(0.9875,0) --cycle;
\fill[heat!79] (0.949,0)
..controls(0.949,0.0621)and(0.9246,0.1243)..(0.876,0.1814) ..controls(0.8274,0.2385)and(0.754,0.2902)..(0.6629,0.3314) ..controls(0.5717,0.3726)and(0.4637,0.4032)..(0.3503,0.4228) ..controls(0.2369,0.4425)and(0.1183,0.4518)..(0,0.4518)
..controls(-0.1183,0.4518)and(-0.2369,0.4425)..(-0.3503,0.4228) ..controls(-0.4637,0.4032)and(-0.5717,0.3726)..(-0.6629,0.3314) ..controls(-0.754,0.2902)and(-0.8274,0.2385)..(-0.876,0.1814) ..controls(-0.9246,0.1243)and(-0.949,0.0621)..(-0.949,0)
..controls(-0.949,-0.0621)and(-0.9246,-0.1243)..(-0.876,-0.1814) ..controls(-0.8274,-0.2385)and(-0.754,-0.2902)..(-0.6629,-0.3314) ..controls(-0.5717,-0.3726)and(-0.4637,-0.4032)..(-0.3503,-0.4228) ..controls(-0.2369,-0.4425)and(-0.1183,-0.4518)..(0,-0.4518)
..controls(0.1183,-0.4518)and(0.2369,-0.4425)..(0.3503,-0.4228) ..controls(0.4637,-0.4032)and(0.5717,-0.3726)..(0.6629,-0.3314) ..controls(0.754,-0.2902)and(0.8274,-0.2385)..(0.876,-0.1814) ..controls(0.9246,-0.1243)and(0.949,-0.0621)..(0.949,0) --cycle;
\fill[heat!80] (0.9078,0)
..controls(0.9078,0.0594)and(0.8837,0.1189)..(0.8363,0.1732) ..controls(0.7889,0.2275)and(0.7177,0.2764)..(0.6301,0.3151) ..controls(0.5426,0.3538)and(0.4395,0.3822)..(0.3319,0.4006) ..controls(0.2242,0.419)and(0.1119,0.4276)..(0,0.4276)
..controls(-0.1119,0.4276)and(-0.2242,0.419)..(-0.3319,0.4006) ..controls(-0.4395,0.3822)and(-0.5426,0.3538)..(-0.6301,0.3151) ..controls(-0.7177,0.2764)and(-0.7889,0.2275)..(-0.8363,0.1732) ..controls(-0.8837,0.1189)and(-0.9078,0.0594)..(-0.9078,0)
..controls(-0.9078,-0.0594)and(-0.8837,-0.1189)..(-0.8363,-0.1732) ..controls(-0.7889,-0.2275)and(-0.7177,-0.2764)..(-0.6301,-0.3151) ..controls(-0.5426,-0.3538)and(-0.4395,-0.3822)..(-0.3319,-0.4006) ..controls(-0.2242,-0.419)and(-0.1119,-0.4276)..(0,-0.4276)
..controls(0.1119,-0.4276)and(0.2242,-0.419)..(0.3319,-0.4006) ..controls(0.4395,-0.3822)and(0.5426,-0.3538)..(0.6301,-0.3151) ..controls(0.7177,-0.2764)and(0.7889,-0.2275)..(0.8363,-0.1732) ..controls(0.8837,-0.1189)and(0.9078,-0.0594)..(0.9078,0) --cycle;
\fill[heat!81] (0.8634,0)
..controls(0.8634,0.0565)and(0.8398,0.1131)..(0.7938,0.1644) ..controls(0.7477,0.2157)and(0.6789,0.2615)..(0.5953,0.2976) ..controls(0.5116,0.3337)and(0.414,0.3601)..(0.3124,0.3771) ..controls(0.2108,0.3941)and(0.1053,0.4021)..(0,0.4021)
..controls(-0.1053,0.4021)and(-0.2108,0.3941)..(-0.3124,0.3771) ..controls(-0.414,0.3601)and(-0.5116,0.3337)..(-0.5953,0.2976) ..controls(-0.6789,0.2615)and(-0.7477,0.2157)..(-0.7938,0.1644) ..controls(-0.8398,0.1131)and(-0.8634,0.0565)..(-0.8634,0)
..controls(-0.8634,-0.0565)and(-0.8398,-0.1131)..(-0.7938,-0.1644) ..controls(-0.7477,-0.2157)and(-0.6789,-0.2615)..(-0.5953,-0.2976) ..controls(-0.5116,-0.3337)and(-0.414,-0.3601)..(-0.3124,-0.3771) ..controls(-0.2108,-0.3941)and(-0.1053,-0.4021)..(0,-0.4021)
..controls(0.1053,-0.4021)and(0.2108,-0.3941)..(0.3124,-0.3771) ..controls(0.414,-0.3601)and(0.5116,-0.3337)..(0.5953,-0.2976) ..controls(0.6789,-0.2615)and(0.7477,-0.2157)..(0.7938,-0.1644) ..controls(0.8398,-0.1131)and(0.8634,-0.0565)..(0.8634,0) --cycle;
\fill[heat!82] (0.8151,0)
..controls(0.8151,0.0533)and(0.7921,0.1067)..(0.7476,0.1548) ..controls(0.7032,0.203)and(0.6372,0.2456)..(0.5579,0.279) ..controls(0.4786,0.3123)and(0.3868,0.3365)..(0.2917,0.3521) ..controls(0.1966,0.3677)and(0.0982,0.3751)..(0,0.3751)
..controls(-0.0982,0.3751)and(-0.1966,0.3677)..(-0.2917,0.3521) ..controls(-0.3868,0.3365)and(-0.4786,0.3123)..(-0.5579,0.279) ..controls(-0.6372,0.2456)and(-0.7032,0.203)..(-0.7476,0.1548) ..controls(-0.7921,0.1067)and(-0.8151,0.0533)..(-0.8151,0)
..controls(-0.8151,-0.0533)and(-0.7921,-0.1067)..(-0.7476,-0.1548) ..controls(-0.7032,-0.203)and(-0.6372,-0.2456)..(-0.5579,-0.279) ..controls(-0.4786,-0.3123)and(-0.3868,-0.3365)..(-0.2917,-0.3521) ..controls(-0.1966,-0.3677)and(-0.0982,-0.3751)..(0,-0.3751)
..controls(0.0982,-0.3751)and(0.1966,-0.3677)..(0.2917,-0.3521) ..controls(0.3868,-0.3365)and(0.4786,-0.3123)..(0.5579,-0.279) ..controls(0.6372,-0.2456)and(0.7032,-0.203)..(0.7476,-0.1548) ..controls(0.7921,-0.1067)and(0.8151,-0.0533)..(0.8151,0) --cycle;
\fill[heat!83] (0.7619,0)
..controls(0.7619,0.0499)and(0.7395,0.0997)..(0.697,0.1444) ..controls(0.6545,0.189)and(0.5918,0.2282)..(0.5174,0.2587) ..controls(0.4429,0.2892)and(0.3575,0.3112)..(0.2695,0.3253) ..controls(0.1814,0.3395)and(0.0906,0.3461)..(0,0.3461)
..controls(-0.0906,0.3461)and(-0.1814,0.3395)..(-0.2695,0.3253) ..controls(-0.3575,0.3112)and(-0.4429,0.2892)..(-0.5174,0.2587) ..controls(-0.5918,0.2282)and(-0.6545,0.189)..(-0.697,0.1444) ..controls(-0.7395,0.0997)and(-0.7619,0.0499)..(-0.7619,0)
..controls(-0.7619,-0.0499)and(-0.7395,-0.0997)..(-0.697,-0.1444) ..controls(-0.6545,-0.189)and(-0.5918,-0.2282)..(-0.5174,-0.2587) ..controls(-0.4429,-0.2892)and(-0.3575,-0.3112)..(-0.2695,-0.3253) ..controls(-0.1814,-0.3395)and(-0.0906,-0.3461)..(0,-0.3461)
..controls(0.0906,-0.3461)and(0.1814,-0.3395)..(0.2695,-0.3253) ..controls(0.3575,-0.3112)and(0.4429,-0.2892)..(0.5174,-0.2587) ..controls(0.5918,-0.2282)and(0.6545,-0.189)..(0.697,-0.1444) ..controls(0.7395,-0.0997)and(0.7619,-0.0499)..(0.7619,0) --cycle;
\fill[heat!84] (0.7023,0)
..controls(0.7023,0.046)and(0.6809,0.0919)..(0.6407,0.1327) ..controls(0.6005,0.1735)and(0.5417,0.2089)..(0.4728,0.2364) ..controls(0.4039,0.2639)and(0.3256,0.2835)..(0.2453,0.2961) ..controls(0.165,0.3088)and(0.0824,0.3147)..(0,0.3147)
..controls(-0.0824,0.3147)and(-0.165,0.3088)..(-0.2453,0.2961) ..controls(-0.3256,0.2835)and(-0.4039,0.2639)..(-0.4728,0.2364) ..controls(-0.5417,0.2089)and(-0.6005,0.1735)..(-0.6407,0.1327) ..controls(-0.6809,0.0919)and(-0.7023,0.046)..(-0.7023,0)
..controls(-0.7023,-0.046)and(-0.6809,-0.0919)..(-0.6407,-0.1327) ..controls(-0.6005,-0.1735)and(-0.5417,-0.2089)..(-0.4728,-0.2364) ..controls(-0.4039,-0.2639)and(-0.3256,-0.2835)..(-0.2453,-0.2961) ..controls(-0.165,-0.3088)and(-0.0824,-0.3147)..(0,-0.3147)
..controls(0.0824,-0.3147)and(0.165,-0.3088)..(0.2453,-0.2961) ..controls(0.3256,-0.2835)and(0.4039,-0.2639)..(0.4728,-0.2364) ..controls(0.5417,-0.2089)and(0.6005,-0.1735)..(0.6407,-0.1327) ..controls(0.6809,-0.0919)and(0.7023,-0.046)..(0.7023,0) --cycle;
\fill[heat!85] (0.6342,0)
..controls(0.6342,0.0415)and(0.614,0.0829)..(0.5767,0.1194) ..controls(0.5394,0.1559)and(0.4853,0.1873)..(0.4229,0.2114) ..controls(0.3605,0.2356)and(0.2902,0.2527)..(0.2185,0.2637) ..controls(0.1468,0.2748)and(0.0733,0.2799)..(0,0.2799)
..controls(-0.0733,0.2799)and(-0.1468,0.2748)..(-0.2185,0.2637) ..controls(-0.2902,0.2527)and(-0.3605,0.2356)..(-0.4229,0.2114) ..controls(-0.4853,0.1873)and(-0.5394,0.1559)..(-0.5767,0.1194) ..controls(-0.614,0.0829)and(-0.6342,0.0415)..(-0.6342,0)
..controls(-0.6342,-0.0415)and(-0.614,-0.0829)..(-0.5767,-0.1194) ..controls(-0.5394,-0.1559)and(-0.4853,-0.1873)..(-0.4229,-0.2114) ..controls(-0.3605,-0.2356)and(-0.2902,-0.2527)..(-0.2185,-0.2637) ..controls(-0.1468,-0.2748)and(-0.0733,-0.2799)..(0,-0.2799)
..controls(0.0733,-0.2799)and(0.1468,-0.2748)..(0.2185,-0.2637) ..controls(0.2902,-0.2527)and(0.3605,-0.2356)..(0.4229,-0.2114) ..controls(0.4853,-0.1873)and(0.5394,-0.1559)..(0.5767,-0.1194) ..controls(0.614,-0.0829)and(0.6342,-0.0415)..(0.6342,0) --cycle;
\fill[heat!86] (0.5537,0)
..controls(0.5537,0.0362)and(0.5352,0.0724)..(0.5016,0.1039) ..controls(0.468,0.1354)and(0.42,0.1622)..(0.3653,0.1827) ..controls(0.3106,0.2031)and(0.2498,0.2176)..(0.1879,0.2269) ..controls(0.1261,0.2362)and(0.063,0.2405)..(0,0.2405)
..controls(-0.063,0.2405)and(-0.1261,0.2362)..(-0.1879,0.2269) ..controls(-0.2498,0.2176)and(-0.3106,0.2031)..(-0.3653,0.1827) ..controls(-0.42,0.1622)and(-0.468,0.1354)..(-0.5016,0.1039) ..controls(-0.5352,0.0724)and(-0.5537,0.0362)..(-0.5537,0)
..controls(-0.5537,-0.0362)and(-0.5352,-0.0724)..(-0.5016,-0.1039) ..controls(-0.468,-0.1354)and(-0.42,-0.1622)..(-0.3653,-0.1827) ..controls(-0.3106,-0.2031)and(-0.2498,-0.2176)..(-0.1879,-0.2269) ..controls(-0.1261,-0.2362)and(-0.063,-0.2405)..(0,-0.2405)
..controls(0.063,-0.2405)and(0.1261,-0.2362)..(0.1879,-0.2269) ..controls(0.2498,-0.2176)and(0.3106,-0.2031)..(0.3653,-0.1827) ..controls(0.42,-0.1622)and(0.468,-0.1354)..(0.5016,-0.1039) ..controls(0.5352,-0.0724)and(0.5537,-0.0362)..(0.5537,0) --cycle;
\fill[heat!87] (0.4533,0)
..controls(0.4533,0.0297)and(0.4372,0.0592)..(0.4089,0.0847) ..controls(0.3805,0.1102)and(0.3404,0.1315)..(0.2955,0.1478) ..controls(0.2507,0.164)and(0.2013,0.1754)..(0.1514,0.1827) ..controls(0.1014,0.19)and(0.0506,0.1935)..(0,0.1935)
..controls(-0.0506,0.1935)and(-0.1014,0.19)..(-0.1514,0.1827) ..controls(-0.2013,0.1754)and(-0.2507,0.164)..(-0.2955,0.1478) ..controls(-0.3404,0.1315)and(-0.3805,0.1102)..(-0.4089,0.0847) ..controls(-0.4372,0.0592)and(-0.4533,0.0297)..(-0.4533,0)
..controls(-0.4533,-0.0297)and(-0.4372,-0.0592)..(-0.4089,-0.0847) ..controls(-0.3805,-0.1102)and(-0.3404,-0.1315)..(-0.2955,-0.1478) ..controls(-0.2507,-0.164)and(-0.2013,-0.1754)..(-0.1514,-0.1827) ..controls(-0.1014,-0.19)and(-0.0506,-0.1935)..(0,-0.1935)
..controls(0.0506,-0.1935)and(0.1014,-0.19)..(0.1514,-0.1827) ..controls(0.2013,-0.1754)and(0.2507,-0.164)..(0.2955,-0.1478) ..controls(0.3404,-0.1315)and(0.3805,-0.1102)..(0.4089,-0.0847) ..controls(0.4372,-0.0592)and(0.4533,-0.0297)..(0.4533,0) --cycle;
\fill[heat!88] (0.3125,0)
..controls(0.3125,0.0205)and(0.3007,0.0408)..(0.2805,0.0581) ..controls(0.2602,0.0754)and(0.232,0.0897)..(0.201,0.1005) ..controls(0.17,0.1113)and(0.1364,0.1188)..(0.1025,0.1237) ..controls(0.0685,0.1285)and(0.0342,0.1308)..(0,0.1308)
..controls(-0.0342,0.1308)and(-0.0685,0.1285)..(-0.1025,0.1237) ..controls(-0.1364,0.1188)and(-0.17,0.1113)..(-0.201,0.1005) ..controls(-0.232,0.0897)and(-0.2602,0.0754)..(-0.2805,0.0581) ..controls(-0.3007,0.0408)and(-0.3125,0.0205)..(-0.3125,0)
..controls(-0.3125,-0.0205)and(-0.3007,-0.0408)..(-0.2805,-0.0581) ..controls(-0.2602,-0.0754)and(-0.232,-0.0897)..(-0.201,-0.1005) ..controls(-0.17,-0.1113)and(-0.1364,-0.1188)..(-0.1025,-0.1237) ..controls(-0.0685,-0.1285)and(-0.0342,-0.1308)..(0,-0.1308)
..controls(0.0342,-0.1308)and(0.0685,-0.1285)..(0.1025,-0.1237) ..controls(0.1364,-0.1188)and(0.17,-0.1113)..(0.201,-0.1005) ..controls(0.232,-0.0897)and(0.2602,-0.0754)..(0.2805,-0.0581) ..controls(0.3007,-0.0408)and(0.3125,-0.0205)..(0.3125,0) --cycle;
}

\begin{document}
\setlength{\abovedisplayskip}{6.7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6.7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt minus 1pt}

\begin{abstract}
We prove sharp hardness of approximation of MAX-$k$-CUT for every integer $k\geq3$, resolving a conjecture of Khot-Kindler-Mossel-O'Donnell from 2004.  That is, for every fixed integer $k\ge 3$ and every $\varepsilon>0$, we show
that approximating MAX-$k$-CUT within a factor of $\alpha_k+\varepsilon$
is NP-hard, where $\alpha_k$ is the approximation ratio of the
Frieze--Jerrum algorithm. (The case $k=2$ was proven by Khot-Kindler-Mossel-O'Donnell in 2004, when combined with the Unique Games Theorem.)  This hardness result follows from the following statement: for all $k\ge3$ we prove the Standard Simplex Conjecture of Isaksson-Mossel from 2009 for all correlations in $[-1/(k-1),0]$, though only correlation $-1/(k-1)$ is needed for the hardness result. We obtain a similar result for positive correlations.
We also deduce the Plurality is Stablest conjecture for correlations in $[-1/(k-1),0]$ and the Borda Count is Stablest conjecture for correlations in $[-1/(k!-1),0]$.  The proof is computer-assisted and AI-generated.
\end{abstract}
\maketitle
\thispagestyle{plain}

\begingroup
\renewcommand{\thetheorem}{\arabic{theorem}}
\renewcommand{\theequation}{\arabic{equation}}
\setlength{\parskip}{3pt}
\section{Introduction}\label{intro:opening}
\noindent
The MAX-$k$-CUT problem asks us to color the vertices of a finite
undirected graph with $k$ colors so as to maximize the number of edges
whose endpoints have different colors.  (Such edges are called ``cut'' edges.)
If we color the vertices independently and uniformly at random, we
cut, on average, a fraction $1-1/k$ of the edges. How much better
than this can we do in polynomial time?

For $k=2$, MAX-$k$-CUT is called MAX-CUT. Goemans and Williamson
\cite{GW} obtained the approximation ratio
\begin{equation}\label{intro:gw}
 \alpha_2\colonequals\min_{-1\le t<1}\frac{2\arccos(t)}{\pi(1-t)}
       \approx .87856720578.
\end{equation}
Khot, Kindler, Mossel and O'Donnell \cite{KKMO} showed, assuming
the Unique Games Conjecture, that no approximation factor $\alpha_2+\varepsilon$ is possible in polynomial time for any $\varepsilon>0$ unless $\mathrm{P}=\mathrm{NP}$.
Together with the Unique Games Theorem \cite{UG}, this gives sharp
NP-hardness of approximation for MAX-CUT.

Let $C(j,k)\colonequals\max\{\sum_{(u,v)\in E}(1-\langle x_u,x_v\rangle)\colon x_v\in\R^j,\,\|x_{v}\|=1,\,\langle x_u,x_v\rangle\geq-1/(k-1),\,\forall\,u,v\in V\}$, where $G=(V,E)$ is a finite graph and $j\geq1,k\geq2$ are integers.  The Goemans-Williamson algorithm approximates $C(1,2)$ with $C(|V|,2)$, since the latter can be found in polynomial time.

When $k\ge3$, it was conjectured in \cite{KKMO,IM} that the Frieze-Jerrum semidefinite programming algorithm \cite{FJ} obtains the best possible polynomial time approximation for MAX-$k$-CUT.  The Frieze-Jerrum algorithm approximates $C(k-1,k)$ with $C(|V|,k)$, since the latter can be found in polynomial time.

Our main result verifies the conjecture of \cite{KKMO,IM}.

\begin{theorem}[Sharp hardness for MAX-$k$-CUT]\label{intro:sharp}
Fix an integer $k\ge2$ and $\varepsilon>0$. There is a deterministic
polynomial-time algorithm approximating MAX-$k$-CUT within a
multiplicative factor of $\alpha_k-\varepsilon$. It is NP-hard to
approximate MAX-$k$-CUT within a multiplicative factor of
$\alpha_k+\varepsilon$, even on simple unweighted graphs.
\end{theorem}

For $k=3$ we proved the hardness assertion in \cite{H} assuming
Khot's Unique Games Conjecture \cite{Kho}. Henry \cite{Henry4,Henry5}
reports the endpoint inequalities for $k=4,5$. Prajapati \cite{Pra26}
reports the corresponding result for all sufficiently large $k$.
See Section~\ref{secprev} for the precise comparisons.

The constants $\alpha_k$ can be computed explicitly.  Let $(X_1,Y_1),\ldots,(X_k,Y_k)$ be independent jointly Gaussian pairs of standard
Gaussian random variables, with $\E X_iY_i=t\in[-1,1]$. Define
%
\begin{equation}\label{intro:alpha}
 p_k(t)\colonequals \Pr\!\left(\arg\max_{1\le i\le k}X_i
=\arg\max_{1\le i\le k}Y_i\right),
\quad
 \boxed{\ \alpha_k\colonequals1-p_k(-1/(k-1))\ },\qquad k\ge3 .
\end{equation}
For example, $\alpha_3\approx .83600811464$,
$\alpha_4\approx .85748786575$ and $\alpha_5\approx .87660939507$.


\subsection{The approximation ratio and the hardness gap}\label{intro:rounding}
Why does the particular correlation $\rho_k\colonequals-1/(k-1)$ occur in
\eqref{intro:alpha}? Represent the $k$ colors by the vertices of a
regular simplex centered at the origin, each of length one.
Two distinct colors then have inner product $\rho_k$. In the
semidefinite program of Frieze and Jerrum \cite{FJ}, we assign to
each vertex $v$ a unit vector $z_v$, requiring $\langle z_v,z_w\rangle
\ge\rho_k$ for all $v,w$. An edge with inner product $t$ contributes
$(1-t)/(1-\rho_k)$ to the objective. To round the vectors, choose $k$
independent standard Gaussian vectors $g_1,\ldots,g_k$ and give $v$
the color $i$ for which $\langle g_i,z_v\rangle$ is largest.

For a fixed $i$, the two Gaussian scores at the endpoints have
correlation $t$. Thus the edge is cut with probability $1-p_k(t)$.
Consequently, the approximation ratio obtained from this analysis is
\begin{equation}\label{intro:minimum}
 \inf_{\rho_k\le t<1}\frac{k}{k-1}\frac{1-p_k(t)}{1-t}
      =1-p_k(\rho_k),\qquad k\ge3 .
\end{equation}
The equality in \eqref{intro:minimum}, anticipated by de Klerk,
Pasechnik and Warners \cite{dKPW}, was proved for all $k\ge3$ by
Garc\'ia-Soriano and Miyauchi \cite{GM}, who also proved tightness for
this rounding algorithm. See also \cite{GW3} for $k=3$ and \cite{MR}
for derandomization. The minimum in \eqref{intro:gw} occurs strictly
between $-1$ and $0$, which explains the exception for two colors.

\begin{center}
\phantomsection\label{intro:digits}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{c@{\qquad}l}\toprule
$k$&$L_k$ such that $L_k<\alpha_k<L_k+10^{-28}$\\\midrule
5 & 0.8766093950661197532529716009\\
6 & 0.8915341592043340879707530797\\
7 & 0.9032596074188365892745075852\\
8 & 0.9126649870337668651955240279\\
9 & 0.9203660609355608652433228447\\
\bottomrule\end{tabular}
\end{center}
Section~\ref{sec:Q} gives these enclosures independently of the computation
to $15$ decimal places for $4\le k\le51$ in Section~\ref{sec:R}.

Could another polynomial-time algorithm give a better approximation?
The hardness assertion of Theorem~\ref{intro:sharp} follows from the
following stronger result.
Write $\opt(G)$ for the maximum fraction of edges that can be cut,
and $\operatorname{SDP}(G)$ for the normalized optimum of the above
semidefinite program.

\begin{theorem}[Hardness gap and integrality gap]\label{intro:gap}
Let $k\ge3$ and $0<\delta<(1-\alpha_k)/2$. Given a simple
unweighted graph $G$ with at least one edge, it is NP-hard to distinguish between
\[
 \opt(G)\ge1-\delta\qquad\text{and}\qquad
 \opt(G)\le\alpha_k+\delta .
\]
Moreover, the infimum of $\opt(G)/\operatorname{SDP}(G)$ over all
simple unweighted graphs with at least one edge is $\alpha_k$.
\end{theorem}
Indeed, take $\delta$ small enough that
$(\alpha_k+\varepsilon)(1-\delta)>\alpha_k+\delta$.
The first assertion then gives the hardness in Theorem~\ref{intro:sharp}.
The second assertion uses no complexity assumption. Section~\ref{sec:R} proves
both assertions, as well as the corresponding results for nonnegative
rational edge weights, using the Gaussian inequality in Theorem~\ref{intro:ssc}.
For the integrality gap construction we use the game of Khot and
Vishnoi \cite{KV}.

We next compare the two cases in Theorem~\ref{intro:gap} with those
of the maximum $k$-colorable subgraph problem \cite{GS,AOTW}.

\subsection{Maximum \texorpdfstring{$k$}{k}-colorable subgraph}\label{intro:coloring}
Suppose we are given a graph which we know can be properly colored
with three colors, but we are not given such a coloring. Can we
efficiently find a three-coloring which properly colors, say, $95\%$
of the edges? By a result of Austrin, O'Donnell, Tan and Wright
\cite[Theorem 1.1]{AOTW}, the answer is no, assuming
$\mathrm P\ne\mathrm{NP}$. How does this result compare with
Theorem~\ref{intro:gap}?

Let $G=(V,E)$, $|E|>0$. For a coloring $\chi:V\to[k]$, keep only
the edges whose endpoints have different colors. Conversely, a proper
$k$-coloring of a subgraph cuts all of its edges and can be extended
arbitrarily to the remaining vertices. Thus
\[
 \opt(G)=\frac{1}{|E|}\max\big\{|F|: F\subseteq E,\ (V,F)
               \text{ is } k\text{-colorable}\big\}.
\]
In other words, MAX-$k$-CUT is the maximization version of $k$-Coloring
on arbitrary graphs. For weighted graphs we replace the two
cardinalities by the corresponding sums of edge weights.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
  vertex/.style={circle,inner sep=0pt,minimum size=15pt,draw=ink,
    line width=.55pt,font=\small\bfseries,text=ink}]
\foreach \s in {0,6.25}{
  \begin{scope}[xshift=\s cm]
  \coordinate (T) at (0,1.98);
  \coordinate (B) at (0,.44);
  \coordinate (L) at (-1.62,-.60);
  \coordinate (R) at (1.62,-.60);
  \draw[ink,line width=.9pt] (T)--(L)--(R)--cycle (L)--(B)--(R);
  \ifdim\s pt=0pt
    \draw[cutred,very thick,dash pattern=on 2.3pt off 2.1pt] (T)--(B);
  \fi
  \node[vertex,fill=cellone] at (T) {1};
  \node[vertex,fill=cellone] at (B) {1};
  \node[vertex,fill=celltwo] at (L) {2};
  \node[vertex,fill=cellthree] at (R) {3};
  \end{scope}
}
\draw[-{Stealth[length=5pt]},lake,line width=.8pt] (1.51,.89)--(4.74,.89)
    node[midway,above=3pt,ink,font=\small] {Delete one edge};
\node at (0,-1.16) {$K_4$};
\node at (6.25,-1.16) {$K_4-e$};
\end{tikzpicture}\par
\end{center}
\figtext{cutpicture}{A maximum $3$-cut of $K_4$. Two vertices must
receive the same color. Deleting their edge leaves a $3$-colorable
subgraph with five edges. Thus $\opt(K_4)=5/6$.}

\subsubsection{Previous NP-hardness results}
Kann, Khanna, Lagergren and Panconesi \cite{KKLP} obtained the
hardness factor $1-1/(34k)$ for MAX-$k$-CUT. For the problem with
a $3$-colorable graph, Guruswami and Sinop \cite{GS} obtained
$32/33$, improved to $16/17$ by \cite{AOTW}. In particular,
$16/17<.95$, answering the question above. The table compares hardness
factors, with the decimals rounded to six places. Add an arbitrary
$\varepsilon>0$ to each factor. For a given problem a smaller factor
gives a stronger hardness result.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}crrc@{}}\toprule
 &\multicolumn{2}{c}{Earlier NP-hardness results}&This paper\\
 \cmidrule(lr){2-3}\cmidrule(l){4-4}
 $k$&\multicolumn{1}{c}{$k$-colorable graphs}&\multicolumn{1}{c}{General graphs}&General graphs ($\alpha_k$)\\
 \midrule
 3 & $16/17\approx 0.941176$ & $27/29\approx 0.931034$ & $0.836008$\\
 4 & $82/85\approx 0.964706$ & $45/47\approx 0.957447$ & $0.857488$\\
 5 & $119/122\approx 0.975410$ & $33/34\approx 0.970588$ & $0.876609$\\
 6 & $53/54\approx 0.981481$ & $45/46\approx 0.978261$ & $0.891534$\\
 7 & $202/205\approx 0.985366$ & $117/119\approx 0.983193$ & $0.903260$\\
 \bottomrule
\end{tabular}
\end{center}
Apart from $16/17$, the fractions are from Ni's weighted graph
reductions \cite[Theorems 1.1--1.3]{Ni}. In the second column it is
NP-hard to distinguish $\opt(G)=1$ from $\opt(G)\le\beta+\varepsilon$,
where $\beta$ is the indicated fraction. The requirement $\opt(G)=1$
in the first case is called \emph{perfect completeness}.

In Theorem~\ref{intro:gap} the graph in the first case becomes
$k$-colorable upon deletion of at most $\delta |E|$ edges. Our reduction
takes a game of value $1-\eta$ and guarantees a cut of value at least
$1-2\eta$. We may take $\delta$ arbitrarily small, but this argument
does not give $\delta=0$. Thus the sharp factor for general graphs
does not settle the problem with the $k$-colorability promise.

\subsection{The Standard Simplex Conjecture}\label{intro:gaussian}

Isaksson and Mossel \cite[Theorem~1.13]{IM} showed how to deduce
hardness for MAX-$k$-CUT from the Unique Games Conjecture and a
Gaussian partition inequality. We now describe the latter.

Let $G,G'$ be jointly Gaussian standard random vectors in $\R^d$ with
$\E G(G')^T=\rho I_d$. The \emph{noise stability} of a partition $A_1,\ldots,A_k$
of $\R^d$ is the probability that $G,G'$ lie in the same set. More generally,
for a measurable $f=(f_1,\ldots,f_k)\colon\R^d\to\Delta_k$, where
$\Delta_k\colonequals\{u\in[0,1]^k\colon\sum_{i=1}^k u_i=1\}$, let
\[
 S_\rho(f)\colonequals\sum_{i=1}^k\E f_i(G) f_i(G'),\qquad
 \zeta\colonequals\|\E f(G)-\one/k\|^2,\qquad n\colonequals k-1 .
\]
We call $f$ a \emph{fuzzy partition}. It is \emph{balanced} if
$\E f_i(G)=1/k$ for every $1\leq i\leq k$. Taking $f_i\colonequals1_{A_i}$ gives the noise
stability of $A_1,\ldots,A_k$.

For $d\ge k-1$, a regular simplex in $\R^d$ centered at the origin with vertices $v_1,\ldots,v_k$
defines a \emph{standard simplex partition}
\[
 C_i\colonequals\{x\in\R^d:\langle x,v_i\rangle\ge\langle x,v_j\rangle
\text{ for all }1\le j\le k\},
\qquad\forall\,1\leq i\leq k.
\]
We break ties arbitrarily on the null set where the maximum is
attained more than once. Write $C=(C_1,\ldots,C_k)$ and identify
$C$ with its vector of indicator functions. To compute $S_\rho(C)$,
take $v_i=e_i-\one/k$ in $\one^\perp\subset\R^k$, where $e_i$ is the
$i$th coordinate vector and $\one=(1,\ldots,1)^T$. Subtract the
average of the $X_i$ from each $X_i$ in \eqref{intro:alpha}, and
do the same separately for the $Y_i$. Neither winner changes.
These two projections are standard Gaussian vectors on $\one^\perp$
with cross-covariance $\rho I$ on that space when $t=\rho$.
Their coordinates are precisely the scores against the $v_i$.
Thus $S_\rho(C)=p_k(\rho)$.

\begin{theorem}[Standard Simplex Conjecture]\label{intro:ssc}
Let $k\ge3$, $d\ge k-1$. For every fuzzy partition $f$,
\[
 \boxed{\quad S_\rho(f)\ge S_\rho(C)
                  \quad\text{if}\quad -\frac1{k-1}\le\rho\le0 .\quad}
\]
There is an $r_k>0$, depending only on $k$, such that every balanced $f$ satisfies
\[
 S_\rho(f)\le S_\rho(C)\qquad\text{if}\qquad 0\le\rho\le r_k ,
\]
where the numbers $r_k$ are given below.
For $\rho\ne0$, equality in either inequality holds only for a standard
simplex partition, up to an orthogonal transformation, relabeling and
measure zero changes.
\end{theorem}

For Theorem~\ref{intro:sharp} we need only the case
$\rho=-1/(k-1)$ of Theorem~\ref{intro:ssc}.

\phantomsection\label{intro:ranges}
For three, four and five sets, respectively, we may take
\[
 r_3=4/5,\qquad r_4=0.080,\qquad r_5=0.052 .
\]
For $6\le k\le15$ the remaining numerical values are
\[
\begin{aligned}
 (r_6,\ldots,r_{10})&=(0.039,\,0.035,\,0.029,\,0.024,\,0.0165),\\
 (r_{11},\ldots,r_{15})&=(0.0145,\,0.0125,\,0.0110,\,0.0100,\,0.0085).
\end{aligned}
\]
For $k\ge16$ we may take $r_k=\mu_k/(4(k-1)^2)$, where
$\mu=\mu_k\colonequals\E\max_{1\le i\le k}X_i$ for independent standard normals $X_i$.
Theorem~\ref{intro:stable} enlarges these intervals to $[-s_k^-,0]$ and
$[0,s_k^+]$. Both $s_k^-$ and $s_k^+$ are at least $(\log k)^{-B}$ for
an absolute constant $B>0$.

\subsubsection{Comparison with previous results}\label{secprev}
Isaksson and Mossel \cite[Conjecture~1.4]{IM} conjectured that the inequalities from Theorem \ref{intro:ssc} hold
on $[-1,0]$ and $[0,1]$, respectively. For $k=3$ sets we obtained
$[-1/2,0]$ and $[0,2/5]$ in \cite{H}. Mergen \cite{M} extended the
positive interval to $[0,29/50]$. For each fixed $k\ge4$ the comparisons
were known for sufficiently small $|\rho|$, independently of the
dimension \cite{SC,vR}.  Also, the case $k>e^{48}$ and $\rho\in[-1/(k-1),0]$ of Theorem \ref{intro:ssc} was proven in \cite{Pra26}.  A separate
note in the same repository proposes the larger negative interval
\[
 -k^{-7/8}(1+\log k)^{-2}\le\rho\le0
\]
for all sufficiently large $k$, with a quantitative stability estimate.

Independently, Henry \cite{Henry4,Henry5} reports the cases
$(k,\rho)=(4,-1/3)$ and $(5,-1/4)$. Theorem~\ref{intro:ssc}
gives the inequalities throughout $[-1/3,0]$ and $[-1/4,0]$, respectively.

Henry \cite{HenryP} also reports the Standard Simplex Conjecture for $k=4$ and $0<\rho\le3/20$. The upper endpoint $3/20=0.15$ exceeds
our explicit $r_4=0.080$ in Theorem~\ref{intro:ssc}. See \cite{Audit}
for the corresponding Gaussian comparison.

\subsection{The optimal partitions in two and three dimensions}\label{intro:pictures}

Below is a picture of the standard simplex partition in $\R^2$ (intersected with a disc), and in $\R^3$ (intersected with a sphere).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round]
\begin{scope}[shift={(-3.52,0)}]
\foreach \a/\c in {-30/cellone,90/celltwo,210/cellthree}{
 \fill[\c] (0,0)--(\a:1.93) arc (\a:\a+120:1.93)--cycle;
 \draw[ink,line width=.75pt] (0,0)--(\a:1.93);}
\draw[ink,line width=.68pt] (0,0) circle[radius=1.93];
\draw[ink,line width=.52pt] (90:.51) arc(90:210:.51);
\node at (150:1.04) {$120^\circ$};
\fill[ink] (0,0) circle[radius=1.1pt];
\node at (30:1.14) {$C_1$};
\node at (122:1.44) {$C_2$};
\node at (0,-1.18) {$C_3$};
\node[text height=1.7ex,text depth=.35ex] at (0,-2.37) {Three planar sectors};
\end{scope}
\begin{scope}[shift={(3.52,0)}]
\begin{scope}[scale=1.93]
\coordinate (A) at (0.06172,0.87292);
\coordinate (B) at (-0.91808,-0.10504);
\coordinate (C) at (0.67311,-0.01959);
\coordinate (H) at (0.18325,-0.74828);
\coordinate (BA) at (-0.82991,0.55790);
\coordinate (BH) at (-0.82500,-0.56514);
\coordinate (CA) at (0.50434,0.86351);
\coordinate (CH) at (0.70644,-0.70777);
\fill[cellone] (0,0) circle[radius=1];
\fill[celltwo] (B)
    .. controls (-0.95234,0.01247) and (-0.96219,0.13156) .. (-0.94706,0.24536)
    .. controls (-0.93192,0.35915) and (-0.89210,0.46538) .. (BA)
    arc[start angle=146.08949,end angle=214.41169,radius=1]
    .. controls (-0.91247,-0.43744) and (-0.94499,-0.27671) .. (B) --cycle;
\fill[cellthree] (B)
    .. controls (-0.94499,-0.27671) and (-0.91247,-0.43744) .. (BH)
    arc[start angle=214.41169,end angle=314.94608,radius=1]
    .. controls (0.77312,-0.64122) and (0.80518,-0.54239) .. (0.79932,-0.42144)
    .. controls (0.79346,-0.30049) and (0.74989,-0.16179) .. (C)
    .. controls (0.51557,-0.04493) and (0.31594,-0.06825) .. (0.10358,-0.08613)
    .. controls (-0.10878,-0.10400) and (-0.32264,-0.11549) .. (-0.50656,-0.11889)
    .. controls (-0.69047,-0.12230) and (-0.83472,-0.11744) .. (B) --cycle;
\fill[cellfour] (C)
    .. controls (0.74989,-0.16179) and (0.79346,-0.30049) .. (0.79932,-0.42144)
    .. controls (0.80518,-0.54239) and (0.77312,-0.64122) .. (CH)
    arc[start angle=314.94608,end angle=419.71256,radius=1]
    .. controls (0.61690,0.79776) and (0.69370,0.67726) .. (0.72397,0.51889)
    .. controls (0.75423,0.36052) and (0.73645,0.17223) .. (C) --cycle;
\shade[ball color=white,opacity=.23] (0,0) circle[radius=1];
\tikzset{rear/.style={draw=ink!83,line width=.92pt,dash pattern=on .12pt off 2.25pt},
         front/.style={draw=ink,line width=.90pt}}
\draw[rear] (BA)
    .. controls (-0.74153,0.68936) and (-0.61102,0.78864) .. (-0.45332,0.84436)
    .. controls (-0.29563,0.90007) and (-0.11713,0.90997) .. (A)
    .. controls (0.14386,0.90505) and (0.22426,0.92064) .. (0.29960,0.91904)
    .. controls (0.37493,0.91744) and (0.44414,0.89867) .. (CA);
\draw[rear] (BH)
    .. controls (-0.73278,-0.69976) and (-0.58439,-0.79050) .. (-0.40240,-0.82356)
    .. controls (-0.22041,-0.85662) and (-0.01477,-0.83019) .. (H)
    .. controls (0.29415,-0.78892) and (0.39819,-0.80632) .. (0.48842,-0.79934)
    .. controls (0.57865,-0.79235) and (0.65298,-0.76113) .. (CH);
\draw[rear] (A)
    .. controls (0.10801,0.76907) and (0.14883,0.60797) .. (0.17819,0.41333)
    .. controls (0.20754,0.21870) and (0.22388,0.00079) .. (0.22479,-0.20831)
    .. controls (0.22570,-0.41742) and (0.21114,-0.60669) .. (H);
\draw[front] (BA)
    .. controls (-0.89210,0.46538) and (-0.93192,0.35915) .. (-0.94706,0.24536)
    .. controls (-0.96219,0.13156) and (-0.95234,0.01247) .. (B)
    .. controls (-0.94499,-0.27671) and (-0.91247,-0.43744) .. (BH);
\draw[front] (CA)
    .. controls (0.61690,0.79776) and (0.69370,0.67726) .. (0.72397,0.51889)
    .. controls (0.75423,0.36052) and (0.73645,0.17223) .. (C)
    .. controls (0.74989,-0.16179) and (0.79346,-0.30049) .. (0.79932,-0.42144)
    .. controls (0.80518,-0.54239) and (0.77312,-0.64122) .. (CH);
\draw[front,preaction={draw=white,line width=1.98pt}] (B)
    .. controls (-0.83472,-0.11744) and (-0.69047,-0.12230) .. (-0.50656,-0.11889)
    .. controls (-0.32264,-0.11549) and (-0.10878,-0.10400) .. (0.10358,-0.08613)
    .. controls (0.31594,-0.06825) and (0.51557,-0.04493) .. (C);
\draw[ink,line width=.68pt] (0,0) circle[radius=1];
\foreach \j in {B,C}{\fill[ink] (\j) circle[radius=.021];}
\foreach \j in {A,H}{\fill[ink!83] (\j) circle[radius=.017];}
\node at (-.23,.415) {$C_1$};
\node at (-.23,-.53) {$C_3$};
\draw[ink,thin] (-.955,-.09)--(-1.17,-.22) node[left,inner sep=1.5pt] {$C_2$};
\draw[ink,thin] (.864,-.09)--(1.17,-.22) node[right,inner sep=1.5pt] {$C_4$};
\end{scope}
\node[text height=1.7ex,text depth=.35ex] at (0,-2.37) {Four cones on $S^2$};
\end{scope}
\end{tikzpicture}
\end{center}
\vspace{-5pt}
\figtext{simplexpic}{Three $120^\circ$ sectors in the plane and four congruent
spherical triangles on $S^2$. 
}

\subsubsection{Noise stability and the heat equation}

The noise stability of a set has a PDE interpretation, which we describe below.

Imagine heating a set $A\subseteq\R^d$ to temperature one and leaving
its complement at temperature zero. Let $u_A(t,y)$ be the temperature
at $y$ after time $t$, i.e., the solution of $\partial_t u_A=\Delta u_A$
with initial condition $1_A$. If $Z$ is a standard Gaussian vector
independent of $G$, then $u_A(t,y)=\Pr(y+\sqrt{2t}\,Z\in A)$.
Writing $G'=\rho G+\sqrt{1-\rho^2}\,Z$ gives
\[
 \Pr(G'\in A\mid G=x)=u_A\big((1-\rho^2)/2,\rho x\big).
\]

\vspace{-5pt}
\begin{center}
\begin{tikzpicture}[x=.88cm,y=.88cm,font=\small]
\begin{scope}[shift={(-4.23,0)}]
\fill[heat!95] (0,0) ellipse (2 and 1);
\draw[black,thick,dashed] (0,0) ellipse (2 and 1);
\fill[white] (1,0) circle[radius=1.65pt] node[above=1.7pt,white] {$x$};
\node at (0,-2.56) {Initial temperature $1_A$};
\end{scope}
\draw[-{Stealth[length=6pt]},ink,line width=.85pt] (-1.27,0)--(.42,0)
 node[above=2pt,midway] {$t=0.18$};
\begin{scope}[shift={(4.23,0)}]
\ellipseHeat
\draw[ink,semithick,dashed] (0,0) ellipse (2 and 1);
\fill[white] (.6,0) circle[radius=1.65pt] node[above=1.7pt,white] {$0.8x$};
\fill[ink] (-2.6,0) circle[radius=1.65pt] node[above=1.7pt,ink] {$-0.8x$};
\node at (0,-2.56) {Temperature $u_A(0.18,\cdot)$};
\end{scope}
\end{tikzpicture}
\end{center}
\vspace{-5pt}
\figtext{heatpic}{Heat flow in the plane, following \cite[Figure 2]{HeatTalk}.
Here $A=\{y:(y_1-1)^2/4+y_2^2\le1\}$ and $x=(2,0)$.
Darker shading indicates higher temperature. For $\rho=\pm4/5$ the
elapsed time is the same, but the two observation points differ.}


For a partition, integrate the temperature for each set
with respect to Gaussian measure on that set and add. Thus
\[
 S_\rho(A_1,\ldots,A_k)
   =\sum_{i=1}^k\int_{A_i}u_{A_i}\big((1-\rho^2)/2,\rho x\big)
                           \,d\gamma_d(x).
\]

\subsection{Plurality is Stablest}\label{intro:plurality}

In the range $-1/(k-1)\le\rho<1$, Isaksson and Mossel \cite{IM}
gave an equivalent discrete formulation of the Standard Simplex
Conjecture, called Plurality is Stablest.

Suppose $m$ people vote independently and uniformly for one of $k$
candidates. We would like to know the probability that the outcome
of the election changes if the votes are corrupted. To be precise,
let $U$ be uniform on $[k]^m$. Given $U$, choose the coordinates
of $V$ independently according to
\begin{equation}\label{intro:channel}
 \Pr(V_i=b\mid U_i=a)=\frac{1-\rho}{k}+\rho\,1_{\{a=b\}},
 \qquad a,b\in[k]\colonequals\{1,\ldots,k\}.
\end{equation}
These probabilities are nonnegative precisely when
$-1/(k-1)\le\rho\le1$. Let $F\colon[k]^m\to[k]$ be an election
method and write $S_\rho(F)=\Pr(F(U)=F(V))$. Its $i$th influence
is the probability that the outcome changes upon resampling the $i$th
vote independently. In a plurality election the candidate with the
largest number of votes wins. Break ties by any fixed rule.
The probability of a tie tends to zero as $m\to\infty$.

\begin{corollary}[Plurality is Stablest]\label{intro:plur}
Fix $k\ge3$, $\varepsilon>0$ and $\rho\in[-1/(k-1),r_k]$.
There is a $\tau>0$, independent of $m$, such that if all influences
of $F$ are at most $\tau$, then
\begin{align*}
 S_\rho(F)&\ge p_k(\rho)-\varepsilon &&\text{if }\rho\le0,\\
 S_\rho(F)&\le p_k(\rho)+\varepsilon &&\text{if }\rho\ge0
       \text{ and }\Pr(F(U)=i)=1/k\text{ for all }i .
\end{align*}
In both cases $p_k(\rho)$ is the limiting noise stability of
plurality as $m\to\infty$.
\end{corollary}
\begin{proof}
After centering and scaling, the two vectors of vote counts converge
in distribution to standard Gaussians on $\one^\perp$ with
cross-covariance $\rho I$ there, as in \cite{IM}. Indeed, the conditional mean of
the centered indicator vector of the second vote given the first
is $\rho$ times the centered indicator vector of the first.
This proves the assertion about plurality. By
\cite[Theorems~1.10 and~7.1]{IM}, if $\tau$ is sufficiently small,
we can replace the indicator vector of $F$ by a Gaussian fuzzy
partition with the same means and a change of at most $\varepsilon$
in noise stability. Apply Theorem~\ref{intro:ssc} to conclude the proof.
\end{proof}

\subsubsection{Why the left endpoint suffices}
When $\rho=\rho_k$, a corrupted vote is uniform on the $k-1$ candidates
different from the original choice. A dictator, i.e., a function
returning the vote of one particular person, therefore gives different
answers with probability one. Corollary~\ref{intro:plur} says that a
function with small influences gives different answers with probability
at most $1-p_k(\rho_k)+\varepsilon=\alpha_k+\varepsilon$.

To see how a graph enters the problem, put one vertex at each word
in $[k]^m$ and assign the pair $(u,v)$ the weight
$\Pr(U=u,V=v)$. The fraction of the weight cut by the coloring $F$
is exactly $1-S_{\rho_k}(F)$. Of course a dictator cuts every edge
of this graph. The difficulty is to retain this property for
consistent choices of dictators on many copies of the graph, while
making it hard to find any such choices.

This is accomplished by the Unique Games reduction of
\cite[Appendix A]{IM}. One tests two functions after permuting their
coordinates according to two constraints of the game.
Section~\ref{sec:R} shows how a cut of value greater than $\alpha_k+\varepsilon$
reveals influential coordinates from which a labeling satisfying a
positive fraction of the constraints can be recovered. The fraction
depends on $k,\varepsilon$, independently of the alphabet size.

In particular, no positive correlation enters this proof of hardness.
Also, the Gaussian comparison extends below $\rho_k$, whereas
\eqref{intro:channel} would assign a negative probability to the
event $V_i=U_i$ in that range.

\subsection{Borda Count is Stablest}\label{intro:borda}

Suppose now that each voter ranks all $k$ candidates. How stable
can a voting method be if no individual voter has much influence and
each candidate has the same probability of winning?
Corollary~\ref{intro:bordacor} answers this question for small
positive correlations. For negative correlations we obtain a lower
bound without the equal probability assumption.


For example, if there are three candidates,
give two points to each voter's first choice, one point to the second
choice and zero points to the last choice. The candidate with the
largest total number of points wins the election. This voting method
is known as \emph{Borda count}.

More generally, a vote $\pi\in S_k$ gives $\pi(j)-1$ points to
candidate $j$, where $\pi(j)>\pi(\ell)$ means that $j$ is preferred
to $\ell$. Let $B_m$ denote Borda count on $m$ votes, breaking ties
uniformly among the candidates with the largest score.
A candidate who loses every head-to-head election is called a
\emph{Condorcet loser}. Such a candidate receives fewer than
$m(k-1)/2$ points, since each opponent is ranked below this candidate
on fewer than $m/2$ ballots. The average score is $m(k-1)/2$.
Consequently, Borda count satisfies the Condorcet Loser Criterion.

Let $U$ consist of $m$ independent uniform rankings. Corrupt the
votes independently, using \eqref{intro:channel} with $q=k!$ in
place of $k$. For $\rho\ge0$ this means keeping each ballot with
probability $\rho$ and otherwise replacing it by an independent
uniform ranking. For a voting method $F\colon S_k^m\to\Delta_k$, put
\[
 S_\rho(F)=\E\langle F(U),F(V)\rangle,\qquad
 \operatorname{Inf}_i(F_j)=\tfrac12\E\big(F_j(U)-F_j(U^{(i)})\big)^2,
\]
where $V$ denotes the corrupted votes and $U^{(i)}$ resamples only
vote $i$. Thus $S_\rho(F)$ is the probability of the same winner,
using independent randomizations in the two elections.

\begin{corollary}[Borda Count is Stablest]\label{intro:bordacor}
Fix $k\ge3$, $\varepsilon>0$ and $-1/(k!-1)\le\rho\le s_k^+$.
There exists $\tau>0$ such that, for all $m\ge1$, if
$\operatorname{Inf}_i(F_j)\le\tau$ for all $i,j$, then
\begin{align*}
 S_\rho(F)&\le p_k(\rho)+\varepsilon
      &&\text{if }\rho\ge0\text{ and }\E F=\one/k,\\
 S_\rho(F)&\ge p_k(\rho)-\varepsilon
      &&\text{if }\rho\le0.
\end{align*}
In both cases $\lim_{m\to\infty} S_\rho(B_m)=p_k(\rho)$.
\end{corollary}
In particular, this proves \cite[Conjecture 4.3]{Borda} for $k\ge3$ and
$0\le\rho\le s_k^+$, even if the competing methods need not satisfy
the Condorcet Loser Criterion. For three candidates we obtain the
explicit interval $[-1/5,4/5]$. See also \cite{H0}.

\begin{proof}
Following \cite[Theorem 1.5]{Borda}, center the scores on one ballot
by putting $Z_j\colonequals\pi(j)-(k+1)/2$ for all $1\leq j\leq k$. Since $\sum_{j=1}^k Z_j=0$ and
$\E Z_j^2=(k^2-1)/12$, symmetry gives
\[
 \E ZZ^T=\frac{k(k+1)}{12}\left(I-\frac{\one\one^T}{k}\right).
\]
The corrupted score vector has conditional mean $\rho Z$. The
central limit theorem on $\one^\perp$ now gives the asserted limit,
as in Corollary~\ref{intro:plur}. By symmetry $\E B_m=\one/k$.
The tie convention of \cite[Definition 4.2]{Borda} gives the same
limit, since the probability of a tie tends to zero.
Changing one vote affects the
winner only when the two largest scores differ by at most $2(k-1)$,
an event of probability tending to zero by the same limit theorem.

Append $q-k$ zero coordinates to $F$ and apply
\cite[Theorem 7.1]{IM} with $q=k!$. The Gaussian partition has the
same means and stability within $\varepsilon$ of $S_\rho(F)$.
Its last $q-k$ coordinates are nonnegative with mean zero, so they
vanish almost surely. Apply Theorem~\ref{intro:stable}
to the remaining $k$ coordinates, using
$1/(k!-1)\le 1/(k-1)\le s_k^-$.
At zero the assertions follow from
$S_0(F)=\|\E F\|^2$.
\end{proof}

\subsection{Further related work}\label{intro:literature}
\subsubsection{Hardness of approximation}
The proof of sharp Unique Games hardness for MAX-CUT in \cite{KKMO}
uses the Majority is Stablest Theorem and the invariance principle
of Mossel, O'Donnell and Oleszkiewicz \cite{MOO}.  The corresponding integrality gap was
obtained by Feige and Schechtman \cite{FS}. See also the direct proof
of MAX-CUT hardness \cite{Direct} and the exposition \cite{Mos} of
the Unique Games Theorem. Hadfield \cite{Had} extends the direct
reduction to the full MAX-CUT approximation curve of O'Donnell and Wu.

For MAX-$k$-CUT, Khot, Kindler, Mossel and O'Donnell \cite{KKMO}
gave an asymptotically matching hardness result under the Unique Games
Conjecture. The factor, to the first
order beyond random coloring as $k\to\infty$, is
\[
 1-\frac1k+(2+o(1))\frac{\log k}{k^2}.
\]
The general theorem of Raghavendra \cite{Rag} gives an optimal
algorithm under the same hypothesis but leaves the evaluation of the
constant for an individual problem. Isaksson and Mossel \cite{IM}
identified the Gaussian comparison that would give the sharp constant
for MAX-$k$-CUT. Theorem~\ref{intro:ssc} supplies this comparison at
the minimizing correlation of \eqref{intro:minimum} for each fixed $k$.

For the comparison with earlier NP-hardness bounds see
page~\pageref{intro:coloring}. For $k\ge3$, Austrin, O'Donnell, Tan
and Wright \cite[Theorem 1.2]{AOTW} obtained, with perfect completeness,
the hardness factor
\[
  1-\frac{1}{17(k+c_k)+c_k}+\varepsilon,\qquad
  c_k\in\{0,1,2\},\quad c_k\equiv k\pmod 3 .
\]
For small $k$ see \cite{NRT,Ni}. For weighted MAX-$4$-CUT, Huang
et al.\ \cite[Section~5.4]{Epi} obtained the intermediate gadget
ratio $84931/86101$, improving on $195581/198140$ in \cite{NRT}.
The bound $45/47$ of \cite{Ni} is stronger. For all sufficiently large fixed
$k$, the reduction of Guruswami and Sinop \cite[Theorem 3.26]{GS},
together with \cite[Corollary 1.2]{Perfect}, gives NP-hardness of
distinguishing $k$-colorable graphs from graphs with
$\opt(G)\le 1-1/k+C(\log k)/k^2$ for an absolute constant $C$.

\subsubsection{Gaussian partitions}
For $k=2$ sets, the Standard Simplex Conjecture follows from Borell's
inequality \cite{Borell}. At $\rho=0$ we have $S_0(f)=1/k+\zeta$,
so every balanced partition gives equality. For $0<\rho<1$ the
equal measure assumption is essential, since assigning every point
to a single label gives stability one.

For $k=3$ sets, the positive correlation result for small $\rho$
in \cite{H14} depended on the dimension. Heilman and Tarter \cite{HT}
removed this dependence. In \cite{H0} we proved the conjecture on
$(-1/43,1/10)$. See page~\pageref{intro:ranges} for the larger intervals.
For three and
four sets see also \cite{Hy} for results under an additional variational
hypothesis. Prescribing unequal Gaussian measures in the positive
correlation problem introduces a different obstruction \cite{HMN}.

For fixed $k$, van Rijn \cite{vR} gives a quantitative comparison for
sufficiently small positive correlations. The notes \cite{SC} treat
both signs, allowing arbitrary measures for negative correlations.
For four sets and every fixed $0<\rho<1$, \cite{Tet} proves the
comparison locally, for balanced partitions sufficiently close to a
tetrahedral partition. Prajapati \cite{Pra26} also reports a local
result at $\rho=-1/3$ for pairs of partitions with matching masses,
in each fixed dimension. For a different question, consider the
probability that \emph{all} of several equicorrelated samples receive
the same label. For fixed $k\ge3$ and $0<\rho<1$, van Rijn
\cite{vRmany} shows that $k$ intervals of equal measure on one
coordinate outperform the simplex for sufficiently many samples.

Zhang \cite{Zhang4,Zhang} determined the largest derivative of noise
stability at $\rho=0$ among partitions into sets of equal Gaussian
measure.  The derivative of noise stability at $\rho=0$ is the sum of squares of lengths of Gaussian moments of the partition elements.  This problem is also a measure-constrained version of the Propeller Problem \cite{KN08}.
We explain the connection with Gaussian quantization and the
Propeller Problem on page~\pageref{intro:propeller}. For the role of
Gaussian maxima in our proof see \cite{product,max} and Section~\ref{sec:B}.

The survey \cite{Audit} also lists a spectral approach of Wu and Peng,
a claim of the full three-set comparison by Lu and a separate work
on negative correlations. We give the archive identifiers in
\cite{Deposits}. None of these reports is used in our proofs.

\subsection{Larger intervals and stability}\label{intro:extended}
How far can the correlation in Theorem~\ref{intro:ssc} be increased
in absolute value? For example, for three sets we can go strictly
beyond $-1/2$ on the negative side and $4/5$ on the positive side.
There is also a range for large $k$ which, for either sign, is larger
than any fixed inverse power of $k$ once $k$ is sufficiently large.

Let $\mathcal C$ be the family of all standard simplex partitions
in the given space, including all labelings. Put
\[
 d(f,\mathcal C)=\inf_{C'\in\mathcal C}
           \sum_{i=1}^k\E|f_i(G)-C'_i(G)|.
\]
For indicator partitions this is twice the least probability of
disagreement with a standard simplex partition.

\begin{theorem}[Quantitative Standard Simplex Theorem]\label{intro:stable}
There are absolute constants $c,\eta,B>0$ with the following property.
For $k\ge3$ and $d\ge k-1$, define, using natural logarithms,
\[
 s_k^-=\max\left\{\frac{1+\eta}{k-1},(\log k)^{-B}\right\},
 \qquad s_k^+=\max\left\{(1+\eta)r_k,(\log k)^{-B}\right\}.
\]
For every fuzzy partition $f$ and $0<s\le s_k^-$,
\[
 S_{-s}(f)-S_{-s}(C)\ \ge\ \frac{cs}{k^2}\,d(f,\mathcal C)^2 .
\]
For every balanced fuzzy partition $f$ and $0<s\le s_k^+$,
\[
 S_s(C)-S_s(f)\ \ge\ \frac{cs}{k^2}\,d(f,\mathcal C)^2 .
\]
\end{theorem}
The constants in this theorem are existential. In particular,
the numerical bounds on page~\pageref{intro:ranges} do not require
a choice of these constants. Corollary~\ref{intro:plur} holds with
$r_k$ replaced by $s_k^+$, by the same proof.

\begin{proof}[Deduction from the stability estimates]
For three sets use Theorems~\ref{C3:quant} and~\ref{C3:neg} of
Section~\ref{sec:C3}, taking $g=f$ in the latter. For $4\le k\le15$ use
Section~\ref{at:NC:6} and
Theorem~\ref{PC:thm}. For $k\ge16$ use Section~\ref{at:K:6}. In these last two ranges the estimates use a
particular simplex with winning label $w$. Its distance from $f$ is
$2\E[1-f_w(G)]$, an upper bound for $d(f,\mathcal C)$.
For the finitely many $k<16$, decrease $c,\eta$ to the common
positive minima allowed by these estimates. Since $\log 3>1$,
we may increase $B$ until $(\log k)^{-B}$ lies in both explicit
ranges for all these $k$. This proves the assertion.
\end{proof}

In a fixed dimension the family $\mathcal C$ is compact in $L^1$
since it is the orbit of one partition under rotations, reflections
and relabelings, and its boundaries have Gaussian measure zero.
Thus $d(f,\mathcal C)=0$ only for a standard simplex partition up
to null sets. This also proves the equality assertion of
Theorem~\ref{intro:ssc}.

\subsubsection{How to read the proof}
For an outline of the main arguments, see the \hyperref[intro:sketch]{sketch of the proof}.
For the approximation problem it suffices to read Section~\ref{sec:R} and the
endpoint comparison for the desired $k$. The guide on
pages~\pageref{intro:map}--\pageref{intro:positive} gives the estimates
for five through nine sets and explains the passage from the endpoint
to the other correlations.

\subsection{Relation to the Propeller Problem}\label{intro:propeller}
Let $\gamma_d$ denote standard Gaussian measure on $\R^d$. For a
measurable partition $A=(A_1,\ldots,A_k)$ of $\R^d$, put, as in
\cite{Prop},
\begin{equation}\label{intro:propdef}
 z_i\colonequals\int_{A_i}x\,d\gamma_d(x),\qquad
 p_i\colonequals\gamma_d(A_i),\qquad F(A)\colonequals\sum_{i=1}^k\|z_i\|^2 .
\end{equation}
How large can $F(A)$ be? Khot and Naor \cite{KN08,KN13} asked this
question in their study of kernel clustering. For $d\ge2$ and
$k\ge3$ the answer is
\begin{equation}\label{intro:prop}
 \sup_A F(A)=\frac{9}{8\pi}.
\end{equation}
Up to rotations, relabeling and measure zero changes, equality
occurs only for
\[
 (B_1\times\R^{d-2},B_2\times\R^{d-2},B_3\times\R^{d-2},
    \emptyset,\ldots,\emptyset),
\]
where $B_1,B_2,B_3$ are three $120^\circ$ sectors in the plane with
common vertex at the origin. This partition is called the
\emph{propeller}. For three and four sets see \cite{KN08,HJN}.
OpenAI \cite{OProp} proved \eqref{intro:prop} in all dimensions.
A simplified proof and the characterization of equality appear in
\cite[Theorem 1.1 and Remark 1.2]{Prop}.

What does this problem have to do with noise stability? The
constant and linear Hermite projections of $1_{A_i}$ are $p_i$ and
$\langle z_i,x\rangle$, respectively. Consequently,
\begin{equation}\label{intro:propslope}
 S_\rho(A)=\sum_{i=1}^k p_i^2+\rho F(A)+R_\rho,\qquad
 |R_\rho|\le \rho^2\Big(1-\sum_{i=1}^k p_i^2-F(A)\Big)
\end{equation}
by Parseval's identity. So the Propeller Problem asks us to maximize
the derivative of noise stability at $\rho=0$.

If $p_1=\cdots=p_k=1/k$, the first term in \eqref{intro:propslope}
is fixed. In this case the largest possible derivative is
$F(C)=\mu_k^2/(k-1)$ for $d\ge k-1$ \cite{Zhang}.
Indeed, in the independent score representation the matrix with
rows $z_i(C)^T$ is a multiple of $I-\one\one^T/k$ by symmetry.
Its trace is $\E\max_i X_i=\mu_k$. For $k=3$, $F(C)=\mu_3^2 / 2=9/(8\pi)$. For $k\ge4$ it is strictly smaller, by the
equality case of \eqref{intro:prop}. On the negative side the
measures are unrestricted. Even so, the propeller starts at
$S_0=1/3$, whereas the standard simplex partition starts at $1/k$.

A related problem asks for $k$ points $x_1,\ldots,x_k\in\R^d$
minimizing $\E\min_i\|G-x_i\|^2$. See Gou and Long \cite{GL26} for
three points and Jandhyala \cite{Jandhyala} for four points in
$\R^3$. For $d\ge k-1$, the recent preprints \cite{Tan,Nun} report
that a centered regular simplex at the optimal scale attains the
minimum $d-k\mu_k^2/(k-1)$, with uniqueness up to orthogonal maps
and relabeling in \cite{Nun}. To see the connection, take
$x_i=z_i/p_i$ for each cell of positive measure and choose
the other sites arbitrarily. Assigning each point to the nearest
site can only decrease the squared error. Hence
\[
 d-\frac{k\mu_k^2}{k-1}
 \le \E\min_i\|G-x_i\|^2
 \le \sum_i\int_{A_i}\|x-x_i\|^2\,d\gamma_d(x)
 =d-\sum_{p_i>0}\frac{\|z_i\|^2}{p_i}.
\]
For $p_i=1/k$ this recovers the bound on $F(A)$.
Our argument below also gives a quantitative estimate when the
measures vary.

\begin{corollary}\label{intro:momentgap}
There exist absolute constants $c,M>0$ such that for every $k\ge3$,
$d\ge k-1$ and every partition $A$,
\[
 F(A)+\frac{c}{k^2}d(A,\mathcal C)^2
 \le\frac{\mu_k^2}{k-1}
      +M(\log k)\sum_{i=1}^k(p_i-1/k)^2 .
\]
\end{corollary}
\begin{proof}
Write $\zeta=\sum_i(p_i-1/k)^2$. By \eqref{intro:propslope},
\[
 \lim_{s\downarrow0}\frac{S_s(C)-S_s(A)+\zeta}{s}=F(C)-F(A).
\]
For $k\ge16$ apply the positive correlation bound of Section~\ref{at:K:6} before taking the limit. For $3\le k\le15$
apply Section~\ref{sec:PU} with Theorem~\ref{intro:stable}, taking common
constants over these finitely many $k$. In both cases twice the
probability of disagreement with the chosen simplex is at least
$d(A,\mathcal C)$.
\end{proof}
The order $\log k$ is necessary. For even $k\ge6$ take a regular
partition into $k/2$ sets and append $k/2$ empty sets. Then
$\zeta=1/k$, whereas $F(A)-F(C)=(2+o(1))(\log k)/k$ as
$k\to\infty$, since $\mu_j\sim\sqrt{2\log j}$.

\subsection{Sketch of the proof}\label{intro:sketch}

\subsubsection{What replaces rearrangement on the circle?}
For three sets and positive correlation, dimension reduction
\cite{HT} allows us to study an optimal partition in the plane.
In \cite{H0,H} we sliced the plane into circles centered at the
origin. On a circle, spherical rearrangement \cite{BT} replaces
a set by an arc of the same length. Three arcs of length $2\pi/3$
can be arranged to partition the circle. A separate argument is
needed to control the lengths on different circles.

Already for four sets the analogous argument fails. A cap of area
$\pi$ on $S^2$ has angular radius $\pi/3$. Among four unit vectors
some two have inner product at least $-1/3$, as one sees by expanding
the squared norm of their sum. Their angle is at most
$\arccos(-1/3)<2\pi/3$, so the corresponding caps overlap in
positive area. Thus rearranging each set into a cap cannot give the
four spherical triangles in Figure~\ref{fig:simplexpic}.

There is a related comparison for the \emph{union} of caps.
Jin, Li, Tan and Wang \cite{JLTW} show that for $3\le k\le d+1$
and fixed angular radius, $k$ caps on $S^{d-1}$ cover the greatest
area when their centers form a regular simplex. This controls the
maximum of $k$ projections of a uniform point on the sphere. For
example, in Section~\ref{at:F:4} we estimate such a maximum on $S^3$
using intersections of five caps. Throughout this calculation the
sets of the competing partition remain fixed.

We now explain the main difficulty in Theorem~\ref{intro:ssc}.
Let $n=k-1$. Suppose, for example, that
$S_{-1/n}(f)\le S_{-1/n}(C)$. How can we show that $f$ is itself
a standard simplex partition? We do not know the measures of its
sets, or even which $n$ coordinates we should use to define the simplex.

\subsubsection{The first moments}
Put $p=\E f(G)$, $L=\E[f(G)G^T]$, $Q=LL^T$ and $P=I-\one\one^T/k$.
The $i$th row of $L$ is the transpose of the unnormalized first
moment $\E[G f_i(G)]$. Thus $Q$ is the Gram matrix of these moments.
The terms of degrees zero and one in the Hermite expansion of
$S_\rho(f)$ sum to $\|p\|^2+\rho\tr Q$. To see how to bound the second term, observe
that $Z=LG$ is Gaussian with covariance $Q$. For any $z\in\R^k$,
\[
 \tr Q=\E\sum_i f_i(G)(Z_i+z_i)-p\cdot z
       \le \E\max_i(Z_i+z_i)-p\cdot z .
\]
Denote the infimum of the right side over $z$ by $C_p(Q)$.
For fixed positive masses $p_i$, Section~\ref{at:B:7} shows that
$C_p$ is concave in $Q$. For example, if $p=\one/k$, permuting the rows and columns
of $Q$ simultaneously does not change $C_p(Q)$. Since $Q\one=0$,
the average of these matrices is $(\tr Q)P/n$. Consequently,
\[
 \tr Q\le C_p(Q)\le C_p\big((\tr Q)P/n\big)
       =\mu_k\sqrt{\tr Q/n},\qquad\text{so}\qquad
 \tr Q\le\mu_k^2/n .
\]
The equality in the display follows by symmetry, since $z=0$
minimizes the expression for the averaged matrix. This proves the
equal measure bound on the derivative in \hyperref[intro:propeller]{the discussion of the Propeller Problem}. At negative
correlations we must also estimate how much the first moment can
increase as the measures vary. We can afford some increase since
$\|p\|^2-1/k=\zeta$ contributes to $S_{-1/n}(f)-S_{-1/n}(C)$.

\subsubsection{Which simplex should we use?}
The first moments also tell us how to orient the comparison simplex.
Write $L=\sqrt Q\,U$ by polar decomposition. Since $d\ge k-1$ and
$\one^T L=0$, we can extend the partial isometry so that $UU^T=P$.
The rows $v_i^T$ of $U$ then satisfy
$\langle v_i,v_j\rangle=1_{\{i=j\}}-1/k$. Put $X=UG$, let $w$ be
the index of the largest score $X_i$, and take $C(G)=e_w$.

The sum of the singular values of $L$ is $\tr\sqrt Q$. It is the
largest expected score that $f$ can obtain by varying the orientation
of the simplex. Indeed,
\[
 \E\langle f(G),UG\rangle=\tr(LU^T)=\tr\sqrt Q .
\]
For another frame $V$ with $VV^T=P$, the matrix $UV^T$ is a
contraction, so $\tr(LV^T)=\tr(\sqrt Q\,UV^T)\le\tr\sqrt Q$.
Since $\E X_w=\mu_k$, the expected score lost by using $f$ in place
of the winning label is
\[
 \mu_k-\tr\sqrt Q=\E\sum_i f_i(G)(X_w-X_i)\ge0 .
\]
For example, let $\Gamma$ be the difference between the two largest
scores and put $a=\E[1-f_w(G)]$. For any $t>0$,
\[
 a\le\Pr(\Gamma\le t)+\frac{\mu_k-\tr\sqrt Q}{t}
   \le \binom{k}{2}\frac{t}{\sqrt\pi}+\frac{\mu_k-\tr\sqrt Q}{t}.
\]
Indeed, each $X_i-X_j$ for $i\ne j$ is a Gaussian of variance two.
Thus the loss of expected score is at least a constant depending on
$k$ times $a^2$. The difficulty is that changing a label close to
a common face can cost so little that even the higher Hermite terms
could undo this gain.

\subsubsection{The cost of changing a label}
Put $h=f-C$,
$q_i=\Pr(C(G')=e_i\mid G)$, where $G,G'$ have correlation $\rho$,
and let $\Pi_j$ denote Hermite projection of degree $j$. Expanding
$S_\rho(C+h)$ gives, for $\rho\ne0$,
\[
 \frac{S_\rho(C)-S_\rho(f)}{\rho}
 =2\E\sum_i f_i(G)\frac{q_w-q_i}{\rho}
     -\frac{\zeta}{\rho}
     -\sum_{j\ge1}\rho^{j-1}\|\Pi_j h\|_2^2 .
\]
Given $G$, we can generate the winning label at $G'$ by adding
independent centered Gaussians of variance $1-\rho^2$ to the scores
$\rho X_i$. Thus $(q_w-q_i)/\rho\ge0$ for either sign of $\rho$,
with equality when $X_w=X_i$. Integrating along lines perpendicular
to these hyperplanes, we bound the adverse terms by the cost of
moving mass between the sets. For $\rho<0$ the even degrees help.
For $\rho>0$ balance removes $\zeta$, but we must now bound the
second degree from above as well.

For example, take $k=4$. For $1\le i<j\le4$ put
\[
 a_{ij}=\ind_{\{w=i\}}f_j(G)-\ind_{\{w=j\}}f_i(G),
 \qquad u_{ij}=(X_i-X_j)/\sqrt2 .
\]
Here $a_{ij}$ is the signed amount transferred from label $i$ to
label $j$, and $u_{ij}$ is signed distance to the hyperplane
$X_i=X_j$. Grouping the terms by the winning and receiving labels gives
\[
 f(G)-C(G)=\sum_{i<j}a_{ij}(e_j-e_i),\qquad
 \mu_k-\tr\sqrt Q=\sqrt2\sum_{i<j}\E|u_{ij}a_{ij}|.
\]
For the second identity take the inner product of $C(G)-f(G)$ with
$X$ and use $u_{ij}a_{ij}\ge0$.

Fix all coordinates orthogonal to the normal direction $u_{ij}$.
On either half-line, for a given Gaussian mass of $|a_{ij}|$, the
integral of $|u_{ij}a_{ij}|$ is smallest when we fill from the
hyperplane outwards, starting where the other two scores first allow
$i$ or $j$ to win. This is the one-dimensional rearrangement used
here. Lemma~\ref{T:lem:capacity} applies the same principle to a
lower bound for the cost $(q_i-q_j)/\rho$ on the positive half-line
and its reflection on the other half-line. The quadratic terms
couple different pairs of labels. Section~\ref{T:sec:signedop}
estimates all six transfers together.

\subsubsection{Putting the estimates together}
For example, let $k=8$ and $\rho=-1/7$. Put
$D=(\mu_k/n)(\mu_k-\tr\sqrt Q)$. The estimates on Gaussian maxima
and Hermite coefficients in Section~\ref{sec:F8} imply that any competitor
with $S_\rho(f)\le S_\rho(C)$ has $D<.000227942$.
The estimate along the faces in Section~\ref{sec:L} gives $S_\rho(f)>S_\rho(C)$
whenever $0<D\le .000397$. The two ranges overlap. Hence $D=0$,
and uniqueness of the winning score gives $f=C$ almost surely.
For five, six and seven sets we need a further argument between
the two estimates. The table on page~\pageref{intro:map} gives the
corresponding bounds. For three and four sets we use the geometry
of three sectors and of the regular tetrahedron, respectively.
Sections~\ref{sec:E} and \ref{sec:B} treat $10\le k\le15$ and $k\ge16$,
respectively.

How can we use the endpoint to treat correlations closer to zero?
Write $\Delta(x)=S_{-x/n}(f)-S_{-x/n}(C)$, $0<x<1$. Since
$\Delta(1)\ge0$, we have
\[
 \Delta(x)\ge\Delta(x)-x^3\Delta(1).
\]
The term of degree three on the right vanishes identically.
This cancellation allows us to retain the gain from the second
degree while estimating the remaining odd degrees. Pages~\pageref{intro:interior}--\pageref{intro:positive}
explain how to obtain a bound in terms of the distance to the simplex
and how to handle positive correlations. For large $k$, Section~\ref{sec:K}
estimates an increasing number of Hermite coefficients and uses
Gaussian smoothing to bound the rest. This gives the inverse powers
of $\log k$ in Theorem~\ref{intro:stable}.

\subsubsection{Why the approximation ratio is sharp}
For $k\ge3$ write $a_j=\|\Pi_j C\|_2^2$. By Parseval's identity,
\[
 \frac{1-p_k(t)}{1-t}=\sum_{j\ge1}a_j(1+t+\cdots+t^{j-1}).
\]
Each pair $t^{2i-1}+t^{2i}$ is nondecreasing on $[-1/2,1)$, as is
any unpaired odd power. Since $\rho_k\ge-1/2$, the worst ratio in
\eqref{intro:minimum} occurs at $t=\rho_k$. We derandomize the
rounding by discretizing the Gaussian entries and fixing them one
at a time by conditional expectation.

At this same correlation two corresponding symbols in
\hyperref[intro:plurality]{the cut test} always differ. Hence two dictators reading the same
coordinate after the constraint permutations always pass the test.

Averaging the permuted colorings over the neighbors of a vertex
$v$ in the Unique Games instance gives a fractional coloring
$g_v$. The probability that the test rejects is $\E_v S_{\rho_k}(g_v)$.
By \cite{IM} and Theorem~\ref{intro:ssc}, acceptance exceeding
$1-p_k(\rho_k)+\varepsilon$ forces an influential coordinate for
a positive fraction of the vertices. These coordinates give a labeling
satisfying a positive fraction of the constraints. The Unique Games
Theorem \cite{UG} now gives the hardness bound. Applying the same
test to the games of Khot and Vishnoi \cite{KV} gives graphs with
SDP value tending to one and cut value tending to $\alpha_k$.
This proves the matching integrality gap. See Section~\ref{sec:R} for both arguments.

\subsection{Future directions}\label{intro:future}

Theorem~\ref{intro:ssc} leaves part of the correlation range conjectured in
\cite{IM} unproven. A related question arises for
\mbox{MAX-2-LIN$(k)$}, in which we wish to satisfy as many equations
$x_v-x_u=b_{uv}$ modulo $k$ as possible.

\noindent\textbf{Question.}
Can a version of the Standard Simplex Conjecture with a more general
(complex) correlation prove sharp hardness of approximation for
\mbox{MAX-2-LIN$(k)$} for every $k\ge3$? In particular, is the
Goemans--Williamson ratio $.793733\ldots$ \cite{GW3} optimal for
\mbox{MAX-2-LIN$(3)$}?

For $k=3$, the answer appears to be ``yes,'' but the $k>3$ case remains unclear.

In the test of \cite{KKMO}, two functions are queried on correlated
words after their coordinates have been permuted according to the
game constraints. The test accepts if the two returned labels agree.
Under \eqref{intro:channel}, consistent dictators agree with
probability $\rho+(1-\rho)/k$. For small influences the corresponding
Gaussian upper bound on agreement is $p_k(\rho)$, provided the
positive comparison holds at $\rho$ and the answers are balanced.

For $k=3$, Theorem~\ref{intro:ssc}
and the argument of \cite{H} give the hardness factor
\[
 \min_{0\le\rho\le4/5}\frac{3p_3(\rho)}{1+2\rho}
       \approx .7964165642,\qquad \rho\approx .6150543765.
\]

What happens if a corrupted vote can only change from $j$ to $j+1$
modulo three?  Write $\omega=e^{2\pi i/3}$ and represent candidate $j$
by $\omega^j$.  If a vote $U$ is unchanged with probability $t$, the
new vote $V$ satisfies
\[
 \E[\omega^V\mid U]=z(t)\omega^U,\qquad z(t):=t+(1-t)\omega .
\]
For $0<t<1$ the conditional mean is rotated as well as contracted.

Let $X,Z$ be independent standard complex Gaussian vectors in
$\mathbb C^d$. All real and imaginary coordinates are independent
with variance $1/2$. For $|z|\le1$ and a fuzzy partition
$f\colon\mathbb C^d\to\Delta_3$, put
\[
 Y\colonequals zX+\sqrt{1-|z|^2}\,Z,\qquad
 Q_z(f)\colonequals\sum_{j=0}^2\E f_j(X)f_j(Y).
\]
Let $C_j$ consist of those $x$ for which $\omega^j$ is the cube root
of unity closest to $x_1$.  These are three sectors of angle $2\pi/3$
in the first complex coordinate.  In particular $Q_\rho(C)=p_3(\rho)$
for real $\rho$.

Why this rotation?  After shifting one endpoint's labels by the prescribed
difference, the semidefinite program of \cite{GW3} gives a correlation
$z=t+a\omega+b\omega^2$, where $t,a,b\ge0$ and $t+a+b=1$.
The equation contributes $t$ to the relaxation and the rounding
satisfies it with probability $Q_z(C)$.  For fixed $t$ the sector
formula of \cite{GW3} gives the minimum at $z(t)$ and its conjugate.
Let $t_*$ minimize
$Q_{z(t)}(C)/t$ over $0<t\le1$.  Numerically,
\[
 t_*\approx .7287587190,\qquad
 z_*:=z(t_*)\approx .5931380785+.2349018399\,i .
\]
\noindent\textbf{Question.}
If $f_{j+1}(\omega x)=f_j(x)$ a.e.\ for all $j$ modulo three, do we
have, for every $d\ge1$,
\[
 \boxed{\quad Q_{z_*}(f)\le Q_{z_*}(C)\ ?\quad}
\]
This symmetry implies balance and corresponds to \emph{folding}
in \cite{KKMO}.  Adding one to every vote adds one to the answer.
Using one variable per orbit turns agreement into an equation with
a prescribed difference.  Consistent dictators agree with probability $t_*$.
For $U$ uniform modulo three and $t=t_*$ we have
$\E[\overline{\omega^U}\omega^V]=z_*$ and $\E[\omega^U\omega^V]=0$.
To see how the Gaussian pair arises, use the two independent
choices of a constraint at a left vertex as in Section~\ref{at:R:2}.
Averaging the permuted answer vectors over these choices gives a
single folded function on the words. Conditional on the two words,
the acceptance probability is the inner product of its two values.

On the two nonconstant characters the transition has eigenvalues
$z_*$ and $\overline{z_*}$. Thus on degree $j$ its operator norm is
$|z_*|^j$. Multiplying the degree $j$ part of the averaged function
by $(1-\delta)^j$ changes agreement by at most
$\sup_{j\ge1}|z_*|^j(1-(1-\delta)^{2j})$, which tends to zero with
$\delta$. For fixed $\delta>0$ and sufficiently small low-degree
influences, apply \cite[Theorem~3.6]{IM} to the two smoothed answers,
using each pair of votes as one ensemble. The test function is the
inner product after nearest-point projection of each answer onto
$\Delta_3$, hence is Lipschitz. The matching Gaussian variables have
the law of $(X,Y)$ above, and smoothing and projection preserve
the cyclic symmetry. An affirmative answer at $z_*$ would therefore
bound agreement by $Q_{z_*}(C)+o(1)$. Decoding influential coordinates
as in Section~\ref{at:R:2} and applying \cite{UG} would give sharp
NP-hardness at the ratio $Q_{z_*}(C)/t_*\approx .7937330405$.

For general $k$, add an independent random shift to each vote, with
law $m$ on $\mathbb Z/k\mathbb Z$.  The Gaussian cross-covariance on
$\one^\perp$ is now the restriction of the circulant matrix
$(m_{j-i})_{i,j=0}^{k-1}$.  Write $Q_m(C)$ for the agreement probability
of the standard simplex partition for this Gaussian pair.  Dictators
agree with probability $m_0$.  Which laws minimize $Q_m(C)/m_0$ among
those with $m_0>0$?  At such a law, does the simplex maximize agreement
among fractional partitions for which cyclically shifting the coordinates
in every copy of $\one^\perp$ cyclically shifts the answer?

\subsection*{Code availability}\label{intro:code}
The code and data are at \url{https://github.com/sheilman77/maxkcut}.
Unless otherwise indicated, paths are relative to
\path{MAX_k_CUT_computations/}. Its \texttt{README.md} lists the
programs by section and explains how to run them.

\medskip
\subsection{AI use disclosure}\label{intro:aiuse}
The author used OpenAI's ChatGPT extensively over several months
in obtaining Theorem~\ref{intro:sharp}. Some prompts focused on
improving the constants. We identified a promising spectral argument
similar to the one used for $k=3$, combining spherical harmonics in
the angular variables, Laguerre polynomials in the radial variable
and inequalities for the eigenvalues. ChatGPT generalized this
approach to larger $k$. Other prompts, motivated by \cite{Pra26},
focused on reducing the threshold in the large-$k$ argument.
In our work this threshold fell below $1000$, then later $100$ and then later below $20$.
ChatGPT developed arguments for the Gaussian
inequality underlying the hardness result, including the endpoint
estimates for $5\le k\le9$. It also wrote and revised code for the
finite calculations and drafted and edited substantial portions of
the manuscript. The numerical checks concern individual inequalities.
The analytic reductions, error bounds and coverage of the parameter
ranges require independent review.

\medskip
\subsection{Acknowledgments}\label{intro:ack}
Thanks to Elchanan Mossel for introducing me to the Plurality is Stablest Problem at MSRI (now SLMath) in 2011, and for helpful conversations over the years.  Thanks to Assaf Naor for helpful conversations over the years.  The author thanks OpenAI for providing a ChatGPT account free of charge.
\endgroup

\begingroup
\fontsize{9.5pt}{10.45pt}\selectfont
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup

\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{6pt}
\section{Guide to the proofs}
\subsection{The cut endpoints for five through nine sets}\label{intro:map}
Set $\rho=-1/n$. Every proof starts with a competitor satisfying
$S_\rho(f)\le S_\rho(C)$. The global estimate confines it to a region
where the local and intermediate arguments give the opposite
inequality, strictly unless $f$ is regular.

\subsubsection{Aligning the simplex}
Let $L=\E[f(G)G^T]$, $B=\sqrt{LL^T}$ and $P=I-\one\one^T/k$.
Since $\one^TL=0$, polar decomposition gives $L=BU$,
$UU^T=P$, after extending the partial isometry in unused dimensions
if necessary. Let $X=UG$, $w=\arg\max_i X_i$, $C=e_w$ and
$\mu=\E X_w$. The two measures of deviation are
\[
 D=\frac{\mu}{n}(\mu-\tr B),\qquad
 N=\left\|B-\frac{\tr B}{n}P\right\|_F .
\]
Indeed $\E\langle f,X\rangle=\tr B$, so $D$ is a scaled loss of
expected score and is nonnegative. It vanishes only if $f=C$
almost surely, since the winning score is unique almost surely.
Here $\Pi_j$ denotes Hermite projection of total degree $j$.
The quantity $N$ measures how far $B$ is from a scalar on the
centered subspace. These quantities separate the two contributions
to the first Hermite energy. Writing $b=\tr B$, we have
\[
 \|\Pi_1 f\|_2^2=\|L\|_F^2=\tr B^2=b^2/n+N^2 .
\]
This follows by orthogonally projecting $B$ onto the span of $P$.
Thus a bound on the total energy alone does not control the trace.
The seven-label proof first bounds the spectrum of a normalized
Gram matrix and then estimates $N$ directly.

\subsubsection{Where the estimates meet}

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{ccllc}\toprule
$k$&$\rho$&Global consequence&Covered range&Section\\\midrule
5&$-1/4$&$D<.01654$&$D\le .01654$&\ref{sec:F}, \ref{sec:F5}\\
6&$-1/5$&$D\le .01243720024$&$D\le .01270$&\ref{sec:F67}\\
7&$-1/6$&$N<.1067$&$N\le .10735$&\ref{sec:F67}\\
8&$-1/7$&$D<.000227942$&$D\le .000397$&\ref{sec:F8}\\
9&$-1/8$&$D<.000152375$&$D\le .000274$&\ref{sec:F9}\\
\bottomrule\end{tabular}
\end{center}
For five labels the spherical cap argument in Section~\ref{sec:F} supplies the global
bound. Sections~\ref{sec:L} and \ref{sec:A} cover $D\le .001300$, and Section~\ref{sec:F5} covers
$.001300\le D\le .01654$. For six and seven labels Section~\ref{sec:F67} uses the
tilted rectangle estimate in Section~\ref{sec:F8}. The local result in Section~\ref{sec:L} suffices
directly once the eight- and nine-label bounds are known.

\subsubsection{Shared inputs}
Start with Section~\ref{sec:D} for signed Hermite bounds and Section~\ref{sec:L} for
local transfers. Section~\ref{sec:E} gives the common moment estimates and
proves the cases $10\le k\le15$. Sections~\ref{sec:F9} and \ref{sec:F8}
modify those estimates. Section~\ref{sec:B} supplies the Gaussian assignment
bounds and proves the endpoint for $k\ge16$. For $k=4$ use Section~\ref{sec:T}.
The two cross-references between Sections~\ref{sec:D} and \ref{sec:B}
are independent. The tilt estimate in Section~\ref{at:B:2} enters
Section~\ref{at:D:3}. The odd-energy bound in Section~\ref{at:D:2}
enters Section~\ref{at:B:18}. Neither uses the other.
\subsection{From the endpoint to the interior}\label{intro:interior}
For $5\le k\le15$ write $x=-n\rho$, $0<x<1$. Let $\Pi_j$ be the
projection onto total Hermite degree $j$ and
$d_j=\|\Pi_j f\|_2^2-\|\Pi_j C\|_2^2$, so $d_0=\zeta$.
To keep track of the gain for unequal masses set
\[
 H_x=\frac{n^3}{x}\big(S_{-x/n}(f)-S_{-x/n}(C)-(1-x)^2\zeta\big).
\]
The endpoint comparison gives $H_1\ge0$. If
$H_x\le10^{-20}n^3(1-x)$, then for $b=2,3$,
\begin{align*}
 \frac{H_x-x^bH_1}{1-x^b}
 &=\Big(1+\frac1{1+\cdots+x^{b-1}}\Big)n^3\zeta\\
 &\quad+\sum_{j\ge1}(-1)^jn^{3-j}
      \frac{x^{j-1}-x^b}{1-x^b}d_j
 \ <\ 10^{-16}.
\end{align*}
Taking $b=2$ cancels the cubic term. Taking $b=3$ cancels the quartic
and is useful at the second stage for ten through fifteen labels.
These subtractions use the endpoint inequality as an input, so
the bounds they give cannot be used to prove the endpoint itself.

\subsubsection{Recovering a distance term}
Write $a=\E[1-f_w(G)]$, with $w$ as on page~\pageref{intro:map}.
This is the probability of a different label if we draw the
output conditionally according to $f$. Since $a\le1$, the case
$H_x>10^{-20}n^3(1-x)$ already gives the following bound. In the other
case, the estimates above force the competitor into the local range.
Sections~\ref{sec:NL} and \ref{sec:NG} then give
\[
 S_{-x/n}(f)-S_{-x/n}(C)\ge
 (1-x)^2\zeta+10^{-20}x(1-x)a^2
 \qquad (5\le k\le15).
\]
Section~\ref{sec:NG} lists the actual bounds on $D$ and $N$ in the interior.
Section~\ref{sec:N4} treats four labels directly by interpolating the costs
of the six transfers between pairs of cells.

\subsubsection{Continuation}
Sections~\ref{sec:NC} and \ref{sec:K} give absolute $c,\epsilon>0$ such that for $k\ge4$,
\[
 S_{-x/n}(f)-S_{-x/n}(C)\ge
 (1-x)^2\zeta+c\,\frac{x}{k^3}a^2
 \qquad (0\le x\le1+\epsilon).
\]
Here the distance coefficient remains positive at $x=1$.
For fixed $k$, sequences of competitors can live in growing
dimensions. Taking limits degree by degree introduces independent
Gaussian variables of effective correlation $\rho^d$ for integers
$d\ge1$. Conditioning on shared observations handles even powers.
Additional smoothing of ordinary $\rho$-correlated inputs handles
odd powers. Endpoint rigidity then forces near minimizers into the
local range. Truncation in the centroid coordinates preserves a
positive fraction of the local cost as $\rho$ changes. The separate
large-$k$ estimate in Section~\ref{sec:K} makes a common $\epsilon$ possible.
\subsection{Positive correlations and equal masses}\label{intro:positive}
What changes when the correlation becomes positive? For a balanced
partition $f$ the constant terms in the Hermite expansions of
$S_\rho(f)$ and $S_\rho(C)$ agree. If $d_j$ is the difference
of the degree-$j$ energies, as on page~\pageref{intro:interior}, then
\[
 S_\rho(C)-S_\rho(f)
       =\rho(-d_1)-\rho^2d_2-\sum_{j\ge3}\rho^j d_j .
\]
The sharp first moment inequality gives $-d_1\ge0$.
Even if it is strict for each nonregular partition, this by itself
does not give a common interval of positive correlations. Indeed,
the first term can be arbitrarily small for a partition close to a
regular one. We need to estimate the remaining terms in relation
to the first. The resulting bounds for $r_k$ are on
page~\pageref{intro:ranges}.

\subsubsection{Three and four labels}
For three labels, dimension reduction and circular rearrangement
give a problem on radial profiles. The proof retains the cost of
unequal arc lengths at each radius and separates the first angular
harmonic.

There is a separate negative result in Section~\ref{sec:C3}. For two
three-label assignments with matching masses it bounds their
agreement deficit at $\rho=-r$ below by
$c_0(\zeta+r\,d_2^2)$, for $0<r\le 1/2+\epsilon_1$ and some
$c_0,\epsilon_1>0$. Here $d_2$ is their least total $L^1$ distance
to the same sector partition. This argument uses the planar
bilinear comparisons cited in Section~\ref{sec:C3} and the construction of limiting
Gaussian variables in Section~\ref{sec:NC}.

For four labels we reuse the tetrahedral coordinates and
transfer estimates from the negative argument, with a different
matrix bound because the even and odd terms now have the same sign.

\subsubsection{Five through fifteen labels}
Here a positive $d_2$ helps a competitor. Sections~\ref{sec:P2} and \ref{sec:PR}
control that degree by conditional moments and by the radial
coordinate. The ensuing global estimates reduce the comparison
to the region in Section~\ref{sec:PL}. Sections~\ref{sec:PC} and \ref{sec:PU} explain
stability, continuation and how much must be paid for unequal masses.

\subsubsection{Sixteen or more labels}
Section~\ref{sec:K} treats both signs of correlation. In addition to the
explicit ranges it gives, for absolute $A,M,c_0>0$, all sufficiently
large $k$ and $0<|\rho|\le(\log k)^{-A}$,
\[
 \frac{S_\rho(C)-S_\rho(f)+\zeta}{\rho}
       +M(\log k)\zeta\ \ge\ c_0\,\frac{a^2}{k^2}.
\]
The last inequality allows arbitrary masses. The proof estimates
Hermite tensors up to order $\lceil\log k/\log\log k\rceil$
and uses smoothing to control the tail. Both the exponent and
the threshold for $k$ are existential.

\par\endgroup

\clearpage
\section{The cut threshold}\label{sec:topic:R}
\subsection{Rounding, hardness and the SDP gap}\label{sec:R}

\subsubsection{The endpoint suffices}\label{at:R:1}
Use \(k\ge3\), \(\rho=-1/(k-1)\) and \(\alpha_k=1-S_\rho(C)\) as in \eqref{intro:alpha}.
For a loopless graph with nonnegative rational edge weights
summing to one, let $\opt$ be the largest weight of edges joining
distinct colors in a $k$-coloring.

\begin{theorem}\label{R:th:sharp}
Suppose $S_\rho(f)\ge S_\rho(C)$ for every indicator partition
in every finite dimension, with no restriction on the masses.
For each fixed $\varepsilon>0$ there is a deterministic
polynomial-time $(\alpha_k-\varepsilon)$-approximation to MAX-$k$-CUT.
If $1-\varepsilon>\alpha_k+\varepsilon$ it is Unique Games hard
to distinguish $\opt\ge1-\varepsilon$ from $\opt\le\alpha_k+\varepsilon$,
even on simple unweighted graphs. The external Unique Games theorem
\cite[Theorem 1.1]{UG} gives NP-hardness of this distinction.
\end{theorem}
Only soundness and the matching SDP gap use the Gaussian endpoint
comparison. For $k=3$ it follows from \cite{H}.

\subparagraph*{Rounding.}
The monotonicity argument for simplex rounding in \cite{GM} extends
to each measurable partition separately. Write $a_j=\|\Pi_j A\|_2^2$ for the Hermite energy of an indicator partition $A$ at total degree $j$. Parseval gives $\sum_j a_j=1$. For $-1/2\le t<1$ we have
\[
 \frac{1-S_t(A)}{1-t}=\sum_{j\ge1} a_j\sum_{i=0}^{j-1}t^i .
\]
In each inner sum the derivative of the pair
$t^{2l-1}+t^{2l}$ is $t^{2l-2}(2l-1+2lt)\ge0$ for $l\ge1$.
An unpaired last odd power also has nonnegative derivative. Thus
each finite sum is increasing in the weak sense, and so is the
pointwise limit. 

The Frieze--Jerrum SDP \cite{FJ} assigns unit vectors $z_v$
to the graph vertices with all pairwise inner products at least
$\rho$, maximizing the weighted mean of $(1-z_v\cdot z_w)/(1-\rho)$
over edges. Assigning regular simplex vertices to colors shows that
the SDP optimum is at least $\opt$. For a fixed labeling $A$ on
$\R^m$, round using $v\mapsto A(Gz_v)$ with an $m$-row standard
Gaussian matrix. For an edge with $t=z_v\cdot z_w<1$, the ratio of
the expected cut value to its SDP value is
\[
 (1-\rho)\frac{1-S_t(A)}{1-t}\ge 1-S_\rho(A).
\]
At $t=1$ the SDP contribution is zero.

Taking $A=C$ proves the guarantee in expectation for an exact
SDP solution.

\subparagraph*{Deterministic rounding.}
Let $0<\varepsilon<1$ and choose a rational $\xi$ between
$\varepsilon/200$ and $\varepsilon/100$.
For $n$ vertices, standard polynomial-time SDP optimization
gives a feasible rational Gram matrix to within additive $\xi$ of
the optimum. For clarity, on the affine space of symmetric matrices
of unit diagonal the identity is the center of a feasible Frobenius
ball of radius $|\rho|/2$, and the feasible set lies in a concentric
ball of radius $2n$. Separation is by a linear constraint or a
negative quadratic form, computable by rational symmetric elimination.
These are the hypotheses for weak optimization by the ellipsoid method
\cite{GLS}. If using an approximate feasibility guarantee, a convex
mixture with the identity restores exact feasibility with arbitrarily
small controlled loss. We may similarly arrange a least eigenvalue
of order $\xi$ at an additional cost at most $\xi$. A factorization
can then be computed to any required polynomial bit precision, for
example by rational $LDL^\top$ factorization followed by scalar
square roots. We denote the exact rows of a factor by $z_v\in\R^n$.

Use $k$ independent Gaussian rows. At a fixed vertex the
difference of any two distinct scores has law $N(0,2)$. Put
$\delta=\xi/(8k^2)$. The probability that some pair of scores
at either endpoint of a given edge is within $2\delta$ is at
most $\xi$ by a union bound. Outside this event, changes of size
at most $\delta$ in every score preserve both winners.
Choose integers
$H\ge\sqrt{kn/\xi}$ and $Q>n(H+2)/\delta$, taking the least such
integers. The probability of any of the $kn$ Gaussian matrix entries
falling outside $[-H,H]$ is at most $\xi$. On this interval round
each entry to a multiple of $1/Q$ and send both tails to zero.
Also approximate all components of $z_v$ by multiples of $1/Q$ with
error at most $1/Q$. On the untruncated event each score error is at
most $n(H+2)/Q<\delta$. Replace the rounded entry law by a rational
table within total variation $\xi/(kn)$, independently over entries.
Such a table is computable in polynomial time in $H,Q,k,n,1/\xi$.
For instance, subdivide each rounding interval with rational endpoints,
use the bound one on the derivative of the normal density to make
the total quadrature error at most $\xi/(4kn)$, and evaluate the
density to the remaining accuracy by rational bounds for the exponential
and $\pi$. Round masses down to a sufficiently fine common denominator
and assign the leftover probability to zero. A coupling costs at most
another $\xi$. Thus the expected normalized cut has lost at most
$3\xi$ from finite precision.

Fix matrix entries one at a time to maximize the conditional expected
normalized cut. For each edge, each row separately contributes a
pair of sums of independent integers after multiplication by $Q^2$.
Their range is contained in
$[-n(H+1)(Q+1)^2,n(H+1)(Q+1)^2]^2$.
Compute the exact distribution by two-dimensional successive convolution,
using the already fixed entries as deterministic shifts. Combine the $k$ independent rows to evaluate the probability of
different winners, with a fixed tie rule. There are polynomially many
states for fixed $k$, and the joint denominator divides the $kn$-th
power of the common entry denominator. Trying each possible next
entry and summing the weighted edge contributions is therefore
polynomial in the input length. The conditional expectation never
decreases. Since $\opt\ge1-1/k$ by random coloring, the total
additive loss of $5\xi$ is smaller than $\varepsilon\opt$.

\subsubsection{The hardness gap}\label{at:R:2}

We give the Isaksson--Mossel test \cite[Lemmas A.7 and A.8]{IM}
for a bipartite game with alphabet $[L]$ and any finite distribution
on its constraints. This form handles both the simple graph in the
Unique Games theorem \cite[Theorem 1.1]{UG} and the parallel
constraints in the SDP example below.

Sample a left vertex $v$ from the marginal, then two independent
edges from the law conditional on $v$. A constraint $e=(v,w)$
sends left indices to right indices by $\pi_e$. To query the words
at the two right vertices, draw independent coordinate pairs uniform
on ordered pairs of distinct symbols from $[k]$ and send each word
through its edge permutation. Accept if the colors differ.
If the labeling satisfies weight $1-\eta$, the corresponding
dictators pass with probability at least $1-2\eta$, since
satisfaction of both edges makes them read the same left index.
For a simple game the query graph has no loops. Two edges to the
same neighbor then have identical permutations and the words differ.

For a coloring $F_w:[k]^L\to\{e_1,\ldots,e_k\}$ in standard basis
vectors put
\[
 g_v(x)=\E_{e\mid v} F_w\big((x_{\pi_e^{-1}(j)})_{j=1}^L\big).
\]
Conditional independence gives rejection probability
$\E_v S_\rho(g_v)$ for product noise on $[k]^L$. The Gaussian
infimum in \cite[Lemma A.8]{IM} is $1-\alpha_k$ by the endpoint
comparison and attainment in $k-1$ dimensions.

Define $I_i^{\le l}(g)$ to be the sum of squares of all coefficients
in a product orthonormal basis involving $i$ and at most $l$ nonconstant
coordinates, summed over vector components. If acceptance is larger
than $\alpha_k+\delta$, a set of $v$ of probability at least $\delta/2$
has $S_\rho(g_v)<1-\alpha_k-\delta/2$, since all rejection probabilities
are in $[0,1]$. The low-influence Gaussian comparison in the proof of
\cite[Lemma A.8]{IM} gives an integer $l\ge1$ and $\tau>0$, depending
only on $k,\delta$, such that on this set some
$I_i^{\le l}(g_v)\ge\tau$.

Choose a maximizing $i=i(v)$ on the left. On the right choose
label $j$ with probability at least $I_j^{\le l}(F_w)/l$. This is
possible by Parseval since the sum of the influences is at most
$l\|F_w\|_2^2=l$. By convexity of the squared projection norm,
\[
 \E_{e\mid v} I_{\pi_e(i)}^{\le l}(F_w)
 \ge I_i^{\le l}(g_v).
\]
So the resulting expected game value is at least
$\delta\tau/(2l)$. Some deterministic labeling achieves that value.
Taking soundness below this number proves the claim, for any
constraint law. The completeness loss and soundness can be set before
choosing the alphabet by \cite[Theorem 1.1]{UG}.

There are polynomially many queries for the fixed alphabet. For games
with rational constraint weights, including unweighted games, the
query graph has rational edge weights. Choosing the two losses
sufficiently small gives the claimed gap with any desired slack.
For a proposed ratio $\lambda>\alpha_k$, take the slack so
small that $\lambda(1-\varepsilon)>\alpha_k+\varepsilon$.
Such a guarantee would distinguish the two cases.

\subparagraph*{Simple unweighted graphs.}
Merge parallel edges and let $w_e$ be the normalized weights
on $m$ edges. Fix a small rational $\tau\in(0,1)$. Choose a prime
$p>\max(m/\tau,\tau^{-2})$ of polynomial size by Bertrand's
postulate and trial division. Put $h_e=\lfloor p w_e\rfloor$.
Replacing weights by $h_e/\sum h_e$ changes the mean of any
$[0,1]$-valued edge statistic by at most $m/p$. Indeed the
original distribution is a mixture of the new distribution
and the discarded mass of total weight at most $m/p$.

Replace each vertex by a copy of $\mathbb F_p^2$. Give each edge
an orientation. Between the two corresponding copies join $(a,b)$
to $(c,d)$ exactly when $ac+b+d$ belongs to a fixed set of size
$h_e$ in $\mathbb F_p$. The graph is simple. A nonempty block has
degree $ph_e$ on each side, so its share of all edges is
$h_e/\sum h_e$. For one fixed value of $ac+b+d$ let $M$ be the
incidence matrix. Distinct rows have one common neighbor if their
first coordinates differ and none otherwise. Thus, with $J_m$
the $m$ by $m$ all-ones matrix,
\[
 MM^\top=pI+J_{p^2}-I_p\otimes J_p .
\]
On the orthogonal complement of the constants the operator norm
of $M$ is at most $\sqrt p$. By summation the corresponding
bound for a block is $h_e\sqrt p$.

For any coloring let $u_i,v_i$ be the two color indicators on
one nonempty block. The difference between agreement on a uniform
block edge and agreement for independent uniform vertices depends
only on the centered indicators, by regularity. Centering lowers
the norms, so by Cauchy--Schwarz the absolute difference is at most
\[
 \frac{h_e\sqrt p}{p^3h_e}
 \left(\sum_i\|u_i\|_2^2\sum_i\|v_i\|_2^2\right)^{1/2}
 =p^{-1/2}.
\]
Here the norms use counting measure and $p^3h_e$ counts the block
edges. Independent sampling of one vertex from each copy gives a
random coloring of the original graph. Conversely, every original
coloring lifts to a coloring constant on each copy. Hence the
two optima differ by at most $m/p+p^{-1/2}<2\tau$. Starting with
smaller slack proves the simple graph claim.

\subsubsection{The matching SDP gap}\label{at:R:3}
This argument uses the Gaussian endpoint comparison and the
low-influence theorem but no complexity assumption. For every $k\ge3$,
\[
 \inf_G \frac{\opt(G)}{\operatorname{SDP}(G)}=\alpha_k ,
\]
where $G$ ranges over nonempty simple unweighted graphs and
the SDP includes the constraints on nonedges. The same holds
for nonnegative rational weights of positive total mass.

The Gaussian rounding argument gives the lower bound. For the opposite direction we compose the
Hadamard quotient of Khot and Vishnoi \cite{KV} with the test in
\cite{IM}. We include the details because the tensor square in the
vectors below enforces the constraints even on nonedges.

Fix a rational $0<\eta<1/2$. For $L=2^j$ use the group
$\mathcal X=\{-1,1\}^{L}$ under coordinatewise multiplication, with
coordinates indexed by $\mathbb F_2^j$. Its subgroup
$\mathcal H$ consists of the $L$ Walsh characters
$h_a(b)=(-1)^{a\cdot b}$. Put the cosets of $\mathcal H$ on each
side of a bipartite game. A label at a coset is one of its elements.
Choose a uniform left coset $A$ and a random string $w$ of independent
signs of mean $\vartheta=1-2\eta$. Its right neighbor is $Aw$ with
constraint $x\mapsto xw$ for $x\in A$. This describes a rational
distribution on constraints, possibly with more than one constraint
between two vertices.

For a fixed game labeling let $f,g$ indicate the chosen representatives
on the left and right. Both have mean $1/L$. By the
Bonami--Beckner inequality on the sign cube \cite{Bon,Beck} the success probability is
\[
 L\,\E_{x,w} f(x)g(xw)
 \le L\|f\|_{1+\vartheta}\|g\|_{1+\vartheta}
 =L^{-(1-\vartheta)/(1+\vartheta)}.
\]
Here $x$ is uniform on $\mathcal X$, and we factor the noise
operator at $\vartheta$ as the square of that at $\sqrt\vartheta$
and use the $L^{1+\vartheta}$ to $L^2$ inequality.
Thus for fixed $\eta$ the game value tends to zero.

The query graph has vertices $(B,\sigma)$ for each right
coset $B$ and word $\sigma:B\to[k]$. Sample $A$ as above and take
two independent noises $w,w'$. On $B=Aw,B'=Aw'$ take words
$\sigma,\sigma'$ such that for each $x\in A$ the pair
$(\sigma(xw),\sigma'(xw'))$ is uniform on unequal symbols,
independently over $x$. This is precisely the two-neighbor test.
By the soundness argument above the cut value is at most
$\alpha_k+\delta$ for any fixed $\delta>0$ and all sufficiently
large $L$. Here the two noises are independent given $A$ and the
conditional edge law is the law of $w$, exactly as allowed in the
decoding argument.

For $b\in\mathcal X$ write $u_b=b/\sqrt L$. Each coset gives an
orthonormal basis of $\R^L$. With $e_1,\dots,e_k$ the unit regular
simplex vectors having mutual inner products $\rho$, put
\[
 z_{B,\sigma}=\frac1{\sqrt L}\sum_{b\in B}
           u_b\otimes u_b\otimes e_{\sigma(b)} .
\]
These are unit vectors. For any two vertices their inner product is a
weighted average of the simplex inner products, with nonnegative
weights $\langle u_b,u_{b'}\rangle^2/L$ summing to one by Parseval.
In the normalized SDP objective each term contributes its weight if
the two symbols differ and zero otherwise. In particular the matched
pairs give an expected contribution at least
\[
 \E_{w,w'}\frac1L\sum_{x\in A}
  \langle u_{xw},u_{xw'}\rangle^2
 =\E_{w,w'}\left(\frac1L\sum_{i=1}^L w_iw'_i\right)^2
 \ge\vartheta^4 .
\]
Loops have contribution zero, so their mass is at most $1-\vartheta^4$.
Deleting them and renormalizing leaves SDP value at least $\vartheta^4$
and cut value at most $(\alpha_k+\delta)/\vartheta^4$.
Merge parallel edges and apply the preceding simple graph
conversion. Copy the vector of each vertex to its whole copy of
$\mathbb F_p^2$. The pair constraints are preserved and the SDP
objective loses at most $m/p$ by the reweighting estimate.
Letting $\eta,\delta,\tau$ tend to zero gives the infimum.

\subsubsection{Certified values of the Frieze--Jerrum integral}\label{at:R:4}
\label{R:sec:fj-table}

The entries satisfy \(L_k<\alpha_k<L_k+10^{-15}\).
Computing these values requires only the regular partition.
\begin{center}
\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\hline
\(k\)&\(L_k\)&\(k\)&\(L_k\)&\(k\)&\(L_k\)\\ \hline
4 & 0.857487865748646 & 20 & 0.959056097203894 & 36 & 0.975716829162101 \\
5 & 0.876609395066119 & 21 & 0.960758285680549 & 37 & 0.976313496706553 \\
6 & 0.891534159204334 & 22 & 0.962321531262043 & 38 & 0.976881101071868 \\
7 & 0.903259607418836 & 23 & 0.963762375051416 & 39 & 0.977421733942075 \\
8 & 0.912664987033766 & 24 & 0.965094814763905 & 40 & 0.977937289819138 \\
9 & 0.920366060935560 & 25 & 0.966330777535723 & 41 & 0.978429488818502 \\
10 & 0.926786378316279 & 26 & 0.967480490772860 & 42 & 0.978899896364211 \\
11 & 0.932222137981467 & 27 & 0.968552775837589 & 43 & 0.979349940265780 \\
12 & 0.936885351852977 & 28 & 0.969555282705423 & 44 & 0.979780925575014 \\
13 & 0.940931335826031 & 29 & 0.970494679009881 & 45 & 0.980194047553107 \\
14 & 0.944476329886714 & 30 & 0.971376803513273 & 46 & 0.980590403023250 \\
15 & 0.947609015159774 & 31 & 0.972206791591157 & 47 & 0.980971000339030 \\
16 & 0.950398214809505 & 32 & 0.972989178520923 & 48 & 0.981336768162037 \\
17 & 0.952898160487713 & 33 & 0.973727985033278 & 49 & 0.981688563211759 \\
18 & 0.955152170961402 & 34 & 0.974426788588875 & 50 & 0.982027177125782 \\
19 & 0.957195272223820 & 35 & 0.975088783089757 & 51 & 0.982353342547460 \\
\hline
\end{tabular}
\end{center}

\subparagraph*{Integration on a lattice.}
Here we allow either sign of \(\rho\), with \(r=|\rho|<1\)
and \(n=k-1\), so the error bounds apply also in Section~\ref{sec:F5}.
Write \(\Sigma\) for the covariance matrix
of a standard normal pair of correlation \(\rho\), and
\(\phi_\rho,\Phi_\rho\) for its density and distribution function.
With \((X_i,Y_i)\), \(1\le i\le k\), independent copies of this pair,
let \(E\) denote the event that the winning index is the same in
both lists, and \(M=(\max_i X_i,\max_i Y_i)\).
The measure \(\Pr(M\in dz,E)\) has density
\[
 f(z)=k\phi_\rho(z)\Phi_\rho(z)^n,\qquad
 1-S_\rho(C)=1-\int_{\mathbb R^2} f(z)\,dz .
\]
The pair of sample means has covariance \(\Sigma/k\) and is
independent of the centered sample. The event \(E\) and the
difference between \(M\) and the pair of sample means depend only
on that centered sample. Therefore the Fourier transform with
phase \(\exp(-i t^\top z)\) satisfies
\[
 |\widehat f(t)|\le \exp(-t^\top\Sigma t/(2k)).
\]
The function \(f\) is Schwartz, since the distribution function and
all its derivatives are bounded and the density decays as a Gaussian.
For an integer \(N>0\), let \(h=1/N\) and
\(q=\exp(-2\pi^2N^2(1-r)/k)\).
Poisson summation and the smallest eigenvalue \(1-r\) give
\[
 \left|h^2\sum_{j\in\mathbb Z^2} f(hj)-\int f\right|
 \le \sum_{j\ne0} q^{\|j\|^2}
 \le \left(1+\frac{2q}{1-q}\right)^2-1
 =\frac{4q}{(1-q)^2}.
\]

For the truncation put \(R=12,\ v=1+r,\ c=k/(2\pi\sqrt{1-r^2})\).
Then \(f(z)\le c\exp(-\|z\|^2/(2v))\). The one-dimensional
sum \(h\sum_j\exp(-(hj)^2/(2v))\) is at most \(h+\sqrt{2\pi v}\)
by integral comparison. Its part with \(|hj|>R\) is at most
\(2v\exp(-R^2/(2v))/R\) by the same comparison and the normal tail bound.
The error from restricting to \([-R,R]^2\) is thus at most
\[
 2c\big(h+\sqrt{2\pi v}\big)\frac{2v}{R}e^{-R^2/(2v)} .
\]

\subparagraph*{Evaluation at each node.}
Let \(\phi,\Phi\) denote the standard normal density and distribution
function. The Hermite expansion of
\(\mathbf 1_{(-\infty,x]}\) and its analogue at \(y\) give
\[
 \Phi_\rho(x,y)=\Phi(x)\Phi(y)+
 \phi(x)\phi(y)\sum_{j=1}^D\frac{\rho^j}{j!}\,
 \mathrm{He}_{j-1}(x)\mathrm{He}_{j-1}(y)+\epsilon_D,\qquad
 |\epsilon_D|\le r^{D+1}/4 .
\]
Indeed the integral of the probabilists' Hermite polynomial
\(\mathrm{He}_j\) against \(\phi\) up to \(x\) is
\(-\phi(x)\mathrm{He}_{j-1}(x)\) for \(j\ge1\).
Use Mehler's identity and apply Cauchy--Schwarz to the omitted terms,
with each centered indicator of squared norm at most \(1/4\).

At the cut endpoint \(r=1/n\), the script \path{base/ratios/ratios.py}
in the \hyperref[intro:code]{computational supplement} uses the least positive integers \(N,D\)
such that \(2N^2(k-2)\ge5k(k-1)\) and \(n^{D+1}\ge10^{26}\).
It uses 152-bit Arb arithmetic, adds the Hermite error at each node
before taking the power \(n\), and adds the lattice and truncation errors
to the final sum. In \path{base/ratios/}, run \texttt{python3 ratios.py}
with \texttt{python-flint} 0.9.0 and assertions enabled. Compare its
output with \texttt{ratios.csv} in the same directory. The assertions check that each resulting ball
lies strictly between the displayed value and the next multiple of
\(10^{-15}\).

\Needspace{9\baselineskip}
\subsection{Independent quadrature for five through nine labels}\label{sec:Q}

For $5\le k\le9$ put $t=-1/(k-1)$. Write $p_t,F_t$ for the
density and distribution function $\phi_t,\Phi_t$ of Section~\ref{at:R:4}. We evaluate its integral $1-\alpha_k=\int k p_t F_t^{k-1}$
by Gauss--Legendre quadrature, independently of the lattice and
Hermite estimates. This gives the intervals on page~\pageref{intro:digits}.

\subparagraph*{One-dimensional error.}
Let $Q_m$ be Gauss--Legendre quadrature with $m$ nodes on an
interval of length $L$. Suppose an integrand $g$ is analytic on
and inside the image of the Bernstein ellipse of parameter $b>1$
under the affine map from $[-1,1]$ to that interval, with
modulus at most $M$. Then
\[
 \left|\int g-Q_m(g)\right|
 \le E(m,L,b,M)\colonequals4LM b^{1-2m}/(b-1).
\]
Indeed, after rescaling, substitution of $(z+z^{-1})/2$ gives
a Laurent series on $b^{-1}<|z|<b$. Its coefficients at orders
$j,-j$ are equal and have modulus at most $Mb^{-j}$ for $j\ge0$
by Cauchy's formula. Truncating at orders $\pm(2m-1)$ gives a
polynomial of degree at most $2m-1$ in the interval variable,
with uniform error at most $2Mb^{1-2m}/(b-1)$ there. Use polynomial
exactness and positivity of the weights, which sum to $L$.

\subparagraph*{The distribution function.}
For real $x,y$ and standard normal distribution function $\Phi$,
\[
 F_t(x,y)=\Phi(x)\Phi(y)+t\int_0^1 p_{ut}(x,y)\,du,\qquad
 p_z(x,y)=\frac{\exp\!\left(-\frac{(x+y)^2}{4(1+z)}
                           -\frac{(x-y)^2}{4(1-z)}\right)}
      {2\pi\sqrt{1-z^2}} .
\]
This follows by differentiating the density to obtain
$\partial_z p_z=\partial_x\partial_y p_z$ and integrating over
a lower rectangle for real $z$ between $t$ and zero.
Use the square root positive at zero. On the ellipse for $[0,1]$
with $b=8$ we have
\[
 |ut|\le |t|\left(\tfrac12+\tfrac{8+1/8}4\right)<2/3 .
\]
Both reciprocals $1/(1\pm ut)$ have positive real part.
Thus $|p_{ut}|\le1$ throughout the ellipse.
The program uses 22 nodes and adds the error $|t|E(22,1,8,1)$
to each enclosure for $F_t$ before raising it to the power $k-1$.
\subparagraph*{The outer integral.}
Restrict the integral of $g=k p_t F_t^{k-1}$ to $[-R,R]^2$
with $R=12$. Since $F_t\le1$, the omitted part is at most
$4k\varphi(R)/R$ by the Gaussian tail bound, where $\varphi$
is the standard normal density.

For fixed real $y$ the analytic continuation in $x$ is given by
\[
 F_t(x,y)=\int_{u,v\ge0} p_t(x-u,y-v)\,du\,dv .
\]
This integral converges locally uniformly by an integrable
Gaussian majorant on compact sets. Taking absolute values
inside and writing $x=x_0+ix_1$ gives
\[
 |F_t(x,y)|
 \le e^{x_1^2/(2(1-t^2))}F_t(x_0,y)
 \le e^{x_1^2/(2(1-t^2))}.
\]
The same exponential factor bounds the density after division
by $p_t(0,0)$. Interchange the two variables for the other
coordinate.

On the ellipse of parameter $b=4/3$ for $[-R,R]$ the imaginary
part is at most $H=R(b-b^{-1})/2=7/2$ in absolute value.
Thus in either coordinate, with the other real, we may take
\[
 M=k p_t(0,0)\exp\!\left(\frac{kH^2}{2(1-t^2)}\right).
\]
Write $I$ for the integral on the interval and $Q=Q_{260}$.
The identity
\[
 I\otimes I-Q\otimes Q=(I-Q)\otimes I+Q\otimes(I-Q)
\]
gives an error of at most $4R\,E(260,2R,4/3,M)$ for the
quadrature on the square. In each term the variable that
is integrated or averaged exactly stays real. This explains
why the bound for a single complex argument suffices.

\subparagraph*{Numerical enclosure.}
The script \path{verification/independent_ratios.py} uses
Arb ball arithmetic at 175-bit working precision, with enclosed
Gauss--Legendre nodes and weights. The symmetry in $x,y$
allows computation on one triangle. The script adds the errors
for truncation and outer quadrature, subtracts from one, and
checks that the resulting enclosure lies strictly inside one
decimal interval of length $10^{-28}$.
It also checks containment in the earlier 15-place interval
from Section~\ref{sec:R}. Those earlier bounds enter only at this last
comparison.

For the command and the stored output see
\path{verification/independent_ratios.md} and \path{verification/ratios28.csv}
in the \hyperref[intro:code]{computational supplement}. From
\path{MAX_k_CUT_computations/}, \texttt{bash verify.sh summary}
recomputes both tables of cut ratios and checks the global comparisons
using some saved inputs.

\clearpage
\section{Cut endpoints for five through fifteen labels}\label{sec:topic:D}
\subsection{Signed Hermite bounds and Gaussian widths}\label{sec:D}

\subsubsection{Centroids and the selected score}\label{at:D:1}
Let $k\ge5$, $n=k-1$, $r=1/n$ and $S=S_{-r}$.
We give the signed comparison for Sections~\ref{sec:F}, \ref{sec:F5} and \ref{sec:F67},
then the scalar reduction for six labels. The odd-energy estimate
in Section~\ref{at:D:2} also applies in Section~\ref{sec:B} for larger $k$.
Put $p_i=\EE f_i$, $\ell_i=\nn{\EE X f_i(X)}$, and choose a unit
vector $u_i$ along each centroid, arbitrarily for zero centroids.
Choose the $u_i$ in an $n$-dimensional space containing all centroids,
padding by independent coordinates if needed. This is possible because
the centroids sum to zero. Write the projection of $X$ onto the space
as $R\theta$, with $R\sim\chi_n$ independent of uniform $\theta$
on $S^{n-1}$. Put $z_i=\langle u_i,\theta\rangle$, $y_i=Rz_i$ and
choose a random label $I$ with conditional probabilities $f_i(X)$.
For independent standard normals $Z_1,\dots,Z_k$ and their average
$\overline Z$ let
\begin{gather*}
 M=\max_i Z_i,\qquad \mu=\EE M,\qquad s=\sqrt{k/n},\qquad
 Y_*=s(M-\overline Z),\\
 m=s\mu,\qquad v=m/k,\qquad m_2=s^2(\EE M^2-1/k).
\end{gather*}
By independence of $\overline Z$ and the centered scores, $m,m_2$
are the first two raw moments of $Y_*$. Mulgund's comparison
\cite[Theorem 1.1]{max} gives $y_I\le_{\rm st}Y_*$, since
$y_I\le\max y_i$. In particular
\begin{equation}\label{D:widthzero}
 \sum_i\ell_i-m\le0 .
\end{equation}

\subsubsection{The Hermite tests}\label{at:D:2}
Let $E_j$ be the total squared norm of the degree $j$ Hermite
projections of the $f_i$. For $r<t<1$ put
$e=\sqrt{(1-t)/(1+t)}$ and
$z=\Phi^{-1}(1/k)$, where $\Phi,\ph$ are the standard Gaussian
distribution function and density. Put
\begin{align*}
 H&=\frac{k}{4\pi}\int_{-\arcsin t}^{\arcsin t}
     \exp\left(-\frac{z^2}{1+\sin u}\right)\,du,\quad
 K=k(\Phi(ez)-\Phi(z/e)-H),\\
 A&=1-r^2/t^2,\qquad B=n-r^2K/t^3,\qquad C=-r^2 H/t^3 .
\end{align*}
We assume $K>0$ and $B>0$, as verified in the applications.
Define $\mathcal J=\{2,4,5,6,7,9,11,13,15\}$.
For $d\in\mathcal J$ put $w_d=r^{d-1}$ for even $d$ and
$w_d=r^2(t^{d-3}-r^{d-3})$ for odd $d$. The signed estimate is
\begin{equation}\label{D:signed}
 n(S-1/k)\ge C-A\sum_i\ell_i^2+B\sum_i(p_i-1/k)^2+
                     \sum_{d\in\mathcal J}w_d E_d.
\end{equation}
Indeed let $J_\rho(p)$ be the bivariate Gaussian lower-orthant
probability with both marginal probabilities $p$ and correlation
$\rho$. Set $h=(J_t-J_{-t})/2$. Borell's inequality \cite{Borell} gives
$\sum_{d\ {\rm odd}}t^d E_d\le\sum_i h(p_i)$ by subtraction of
the two estimates, using reflection and complementation for the
negative correlation. For fractional events use two distinct
auxiliary normal coordinates, one for each input, to randomize the
two membership tests. The auxiliary uniforms are independent while
the enlarged Gaussian pair retains the same cross-covariance.
Differentiating the orthant integral in the correlation gives
$H=k h(1/k)$. With $x=\Phi^{-1}(p)$,
\[
 h'(p)=\Phi(ex)-\Phi(x/e),\qquad
 h''(p)=e\exp(tx^2/(1+t))-e^{-1}\exp(-tx^2/(1-t)).
\]
The second derivative decreases up to $1/2$, so the Taylor remainder
at $1/k$ divided by $(p-1/k)^2$ is largest at $p=0$ on $[0,1/2]$.
That quotient there equals $K$. Since $K,h'(1/k)>0$, reflection
gives the same upper estimate on the remaining interval. Summation
cancels the linear term. In particular, since $E_1=\sum_i\ell_i^2$,
\[
 -r^2E_3\ge
 -\frac{r^2}{t^3}\left(H+K\sum_i(p_i-1/k)^2\right)
 +\frac{r^2}{t^2} E_1
 +r^2\sum_{\substack{d\ge5\\d\ {\rm odd}}}t^{d-3}E_d .
\]
Substituting this in the Hermite expansion of $nS$ and dropping
nonnegative terms gives \eqref{D:signed}.

For $d\in\mathcal J\setminus\{2\}$ and $0\le j\le\lfloor d/2\rfloor$
write $g=(n-1)/2$, $a=d-2j$, $y=Rz'$ and define
\[
 P_{dj}(R,z')=\frac{\mathrm{He}_a(y)}{\sqrt{a!}}
     \sqrt{\frac{j!}{(g)_j}}\,
     L_j^{g-1}\left(\frac{R^2-y^2}{2}\right).
\]
Here $(g)_j$ is the rising factorial, $\mathrm{He}$ the probabilists'
Hermite polynomial and $L_j^{g-1}$ the generalized Laguerre polynomial
with leading coefficient $(-1)^j/j!$.
At $z'=z_i$ these are orthonormal pure Hermite modes. Indeed $y_i$
is standard normal and the squared perpendicular radius divided by two
is independently gamma with shape $g$ and scale one. Its Laguerre
polynomials have squared norms $(g)_j/j!$ by Rodrigues' formula.
The radial factor has pure degree $2j$ since the spherical average of
every polynomial of degree less than $2j$ is a polynomial of degree
less than $j$ in the squared radius. For any coefficients $h_{dj}$
and $q>0$ use
\begin{align*}
 P(R,z')&=\sum_{d,j}2w_d h_{dj}P_{dj}(R,z'),&
 L(R)&=(R^2-n)/\sqrt{2n},\\
 T&=\frac{k(n-1)q^2}{2rn}+k\sum_{d,j}w_d h_{dj}^2.
\end{align*}
Completing squares for the tests $P(R,z_i)+q(y_i^2-R^2/n)+w'_i L(R)$
gives
\begin{equation}\label{D:prices}
 \sum_{d\in\mathcal J}w_d E_d\ge
 \sum_i\EE f_i\big[P(R,z_i)+q(y_i^2-R^2/n)+w'_iL(R)\big]
              -T-\sum_i\frac{(w'_i)^2}{4r}.
\end{equation}
The two quadratic modes have squared norms $2(n-1)/n$ and $1$
before their coefficients and are orthogonal.

\subsubsection{A rescaling inequality}\label{at:D:3}
For each label choose a scale $b\ge0$ and a real price $\pi_b$.
The same scale may occur with different prices. Write
$\sigma_b^2=(1+n b^2)/k$ and define
\begin{align*}
 q_0(x)&=\ph(x)/\Phi(x),\quad V(x)=x+q_0(x),\\
 \Lambda(V(x))&=\log\Phi(x)+q_0(x)^2/2,\quad
 \mathcal B(V(x))=-\Lambda''(V(x))=\frac{q_0(x)V(x)}{1-q_0(x)V(x)} .
\end{align*}
By Section~\ref{at:B:2}, $V$ increases from zero to infinity,
$V'=1-q_0V>0$, $\Lambda'=q_0\circ V^{-1}$ and $\mathcal B$ decreases.
Let $G_i=b_i y_i/s+Z_0/\sqrt k$, with $Z_0$ an independent standard
normal. For $x\ge x_0$ with $V(x_0)+\pi_{b_i}>0$ for each $i$,
the tilt lemma there gives
\begin{equation}\label{D:prod}
 \log\PP\{G_i\le x+\pi_{b_i}\ \forall i\}
 \ge\sum_i\Lambda((V(x)+\pi_{b_i})/\sigma_{b_i})-k q_0(x)^2/2.
\end{equation}
Indeed the marginal deviations are $\sigma_{b_i}$, and shifting
$Z_0$ by $\sqrt k\,q_0(x)$ realizes the required common shift at
squared cost $kq_0(x)^2$, even for a singular covariance.

Take $x_1>x_0$ and an upper bound $\epsilon_b$ on the integrated
upper tail $\int_{x_1}^\infty \PP(G_i>x+\pi_b)\,dx$
when $b_i=b$. Set
\begin{align*}
 T_0&=\int_{-\infty}^{x_0}\Phi(x)^k\,dx,\\
 J_b&=-\frac{\mu+\pi_b+T_0}{k}-\epsilon_b
 +\int_{x_0}^{x_1}\Phi(x)^k
 \left[\Lambda((V(x)+\pi_b)/\sigma_b)-\Lambda(V(x))\right]\,dx .
\end{align*}
Then
\begin{equation}\label{D:width}
 \sum_i \left[\frac{b_i}s\ell_i+J_{b_i}
                -\pi_{b_i}(p_i-1/k)\right]\le 0 .
\end{equation}
Indeed the selected score has expectation
$\sum_i(b_i\ell_i/s-\pi_{b_i}p_i)\le\EE M'$ for
$M'=\max_i(G_i-\pi_{b_i})$. Express $\mu-\EE M'$ as the integral
of $\PP(M'\le x)-\Phi(x)^k$. Below $x_0$ the integral is at least
$-T_0$, and above $x_1$ it is at least $-\sum_i\epsilon_{b_i}$
by a union bound. On the middle interval subtract $k\log\Phi(x)$
in \eqref{D:prod} and use $\exp(u)\ge1+u$. This gives the sum of
the integral terms in $J_b$ and proves \eqref{D:width}.

\subsubsection{Comparison with the simplex and a residual integral}\label{at:D:4}
Choose parameters $\eta,\gamma$ with $0<\eta<2Av$ and
$0\le\gamma<1$. Set $d=2Av-\eta$, $h=d/(2q)$.
The function
\[
 G_*(y)=dy-q(y^2-1)+q(y-h)_+^2
\]
is increasing up to $h$ and then constant. Thus
\begin{align*}
 \EE G_*(y_I)&\le \EE G_*(Y_*)\le\mathcal E,\\
 \mathcal E&=dm-q(m_2-1)+kq\left[(1+h^2)\Phi(-h)-h\ph(h)\right].
\end{align*}
The last inequality bounds the positive part by summing over
$k$ standard normal marginals.

With $y=Rz'$ and a parameter $0<c_*<1$, define
\begin{align*}
 U_0(R,z')&=(1-\gamma)[dy-q(y^2-R^2/n)]-P(R,z'),\\
 U(R,z')&=U_0(R,z')-\gamma q(y-h)_+^2,\qquad
 J(R)=U_0(R,c_*),\\
 \mathcal I(g,u,w)&=\EE[U(R,z_i)+g y_i-u-wL(R)-J(R)]_+ .
\end{align*}
The integral is independent of $i$. The price $J(R)$ cancels when
the assignment fractions sum to one. More precisely,
\begin{align*}
 &\EE[dy_I-q(y_I^2-R^2/n)-P(R,z_I)]
     =\gamma\EE G_*(y_I)+\EE U(R,z_I),\\
 &\EE U(R,z_I)\le \EE J(R)
 +\sum_i[\mathcal I(g_i,u'_i,w'_i)-g_i\ell_i+u'_i p_i+
   w'_i\EE f_iL(R)] .
\end{align*}
The first identity uses $\EE R^2=n$, the second line uses
$0\le f_i\le1$. Here $u'_i$ is a scalar distinct from the unit
vector $u_i$.

Choose $0\le\rho<2$ and let
\[
 C_0=C+Akv^2-T-\eta m-\gamma\mathcal E-\EE J(R)-10^{-14}.
\]
For $\ell=\ell_i$ and independently chosen scalar parameters
$(g,u,w,b)$ for that cell put
\begin{align}
 F(\ell;g,u,w,b)
 &= C_0/k-A(\ell-v)^2-\eta(\ell-v)+(g+\rho b/s)\ell
       -u/k \notag\\[-2pt]
 &\quad -\frac{(u+\rho\pi_b)^2}{4B}
       -\frac{w^2}{4r}-\mathcal I(g,u,w)+\rho J_b. \label{D:percell}
\end{align}
Then $n(S-1/k)\ge\sum_i F(\ell_i;g_i,u'_i,w'_i,b_i)$.
Indeed expand $-A\ell_i^2=Av^2-2Av\ell_i-A(\ell_i-v)^2$ in
\eqref{D:signed}. Apply \eqref{D:prices} and the preceding inequalities.
Add $\rho$ times the nonpositive left side of \eqref{D:width}
and minimize the quadratic in $p_i-1/k$ over the real line.
The allowance $10^{-14}$ covers the omitted radial tails below.

\subsubsection{Enclosing the residual integral}\label{at:D:5}
The \hyperref[intro:code]{computational supplement} groups the checks for
Section~\ref{sec:topic:D} under \path{endpoints/}. Here and below,
\path{prior/}, \path{six/}, \path{seven/}, \path{eight/} and
\path{nine/} are subdirectories of \path{endpoints/}.
We describe the six-label calculation in \path{six/}. In \texttt{fields6.json} the key \texttt{harm} lists
$h_{dj}$ by degree with $j$ starting at zero, \texttt{cap} gives
$c_*$, and \texttt{support} lists $(\eta,\gamma)$ pairs with their
candidate triples $(g,u,w)$. All are free choices subject to the
stated inequalities. The one-dimensional integrals use complex ball
quadrature. For $\mu,\EE M^2,T_0$ the Gaussian tails outside
$[-14,14]$ are smaller than $10^{-27}$ by integration by parts
and $\Phi(-x)\le\ph(x)/x$ for $x>0$.

\paragraph*{Integration with positive polynomial bases}
The densities of $R$ and $z_i$ are
\[
 \frac{R^{n-1}\exp(-R^2/2)}{2^{n/2-1}\Gamma(n/2)},
 \qquad \frac{\Gamma(n/2)(1-z_i^2)^{(n-3)/2}}
              {\sqrt\pi\,\Gamma((n-1)/2)}.
\]
Integrate on $[0,14]\times[-1,1]$. For the omitted part let $M_{ij}$
be the coefficient of $R^i(z')^j$ in $P$. Define
$D_j=\int_{14}^\infty R^{j+1}\exp(-R^2/2)\,dR$. Use $D_0=\exp(-98)$,
$D_1\le D_2$ and $D_j=14^j D_0+jD_{j-2}$ for $j\ge2$.
The program checks
\[
 \sum_{i,j}|M_{ij}|D_{i+n-2}+1000D_n<10^{-18}.
\]
The coefficient of the radial density is at most one. All terms
other than $P$ in $U_0$, $U$ and the linear prices have combined
absolute value less than $1000R^2$ for $R\ge14$ since
$|g|,|u|,|w|\le3$, $0<q<1$, $d<1$ and $h>0$.
Hence the omitted cost of $\EE J+k\max\mathcal I$ is at most
$(1+2k)10^{-18}$.

In \texttt{radgrid.py}, divide the radial intervals with vertices
$0,.8,4.2,6.5,14$ into $5,38,12,6$ equal pieces respectively.
Use angular vertices $-1,.1,.4,.6,1$ with counts $10,12,20,12$.
On a piece $[a,b]$ expand in Bernstein polynomials of degree $D=15$.
The coefficient with index $i$ for the monomial $x^j$ is
\[
 \binom Dj^{-1}\sum_{l=0}^j\binom il\binom{D-i}{j-l}a^{j-l}b^l .
\]
This follows by expansion of $(a(1-t)+bt)^j$ multiplied by
$((1-t)+t)^{D-j}$. The tensor products of the two bases are
nonnegative and sum to one. Thus the integral of the positive part
of a polynomial is at most the sum of positive parts of its
coefficients times the corresponding basis integrals.
The basis integrals are evaluated by expanding in powers and using
integration by parts for both densities. For example, the angular
antiderivatives $I_j$ before normalization satisfy
\[
 (j+n-2)I_j=(j-1)I_{j-2}-z^{j-1}(1-z^2)^{(n-1)/2},\quad j\ge2 .
\]
For $I_0$ integrate powers of $\sqrt{1-z^2}$ starting from
$z$ and $\arcsin z$. For $I_1$ use $-(1-z^2)^{(n-1)/2}/(n-1)$.

\paragraph*{Rounding and the clipped quadratic}
Here are details of the arithmetic in \texttt{measure.cpp}.
Absorb each radial basis integral into its polynomial coefficients.
Set $S_0=10^{13}$, $P_0=10^7$. Round weighted coefficients of
$1,L,y,y^2-R^2/n,P$ down in units $1/S_0$, and the angular basis
integrals up in units $10^{-15}$. Similarly use lower integers
$a,b,c$ for $(1-\gamma)d,(1-\gamma)q,\gamma q$ and an upper
integer $x$ for $h$ in units $1/P_0$. Each directed conversion
to an integer differs by at most two units, since the scaled ball
radius is checked to be less than $.25$.
If $Y,Q,H'$ are the stored weighted coefficients of
$y,y^2-R^2/n,P$, the expression
$aY-bQ-P_0H'$ represents $U_0$ in units $1/(P_0S_0)$.
Its error in those units is at most
$6P_0+2|Y|+2|Q|+8$, by the two-unit errors in $a,b,Y,Q,H'$.
Use the same bound at $c_*$ for both sides of the price $J$.
In particular the upper bound for $\EE J$ is a sum of upper
radial coefficients.

Section~\ref{at:F67:6.3} smooths the clip before integration. Both the original squared positive
part and its Gaussian average are nonnegative convex functions of $y$.
Lower the prefactor $\gamma q$ to $c/P_0$ before replacing the
function by an affine minorant. Subtraction gives a polynomial
upper bound on the residual.
Subtract the lower bound on the price and
round the resulting upper coefficient up in units $1/S_0$.
The triples $(g,u,w)$ are exact multiples of $1/P_0$. For their
linear combination of stored coefficients allow a further
$2(|g|+|u|+|w|)$ units of $1/S_0$ and round up. Multiply positive
parts by the upper angular weights to obtain the bounds for
$\mathcal I$ in units $10^{-28}$. The test and clip calculations
use signed 128-bit products. The input bounds give absolute values
below $10^{37}$ for those products and the summands before
accumulation. Rounded coefficients have magnitude at most $10^{18}$,
angular integer weights total less than $2\cdot10^{15}$ and fewer
than $5000$ radial entries give total magnitude below $10^{37}$.

\paragraph*{Length panels}
For every cell $0\le\ell_i\le\EE(y_i)_+=\ph(0)<.4$.
On a closed panel $[j/N,(j+1)/N]$ with $N=20000$ and $0\le j<8000$,
choose any admissible $(g,u,w,b,\pi_b)$. The quadratic
\eqref{D:percell} is concave in $\ell$, so its minimum is attained
at one of the endpoints. For the polynomial in $N\ell$ round the
constant and linear terms down to multiples of $10^{-11}$ and
round $A$ up to a multiple of $10^{-8}$. This preserves a lower
bound since $\ell\ge0$.

\Needspace{9\baselineskip}
\subsection{Local comparison for five through fifteen labels}\label{sec:L}

\subsubsection{Statement and reduction}\label{at:L:1}
Use the polar frame on page~\pageref{intro:map}. Thus $X$ is standard on $E=P\R^k$,
$P=I-\one\one^T/k$, and the remaining independent coordinates $Z$
satisfy $\E fZ^T=0$. Write
\[
 n=k-1,\quad m=k-2,\quad r=1/n,\quad
 \sigma=\sqrt{1-r^2},\quad\theta=r^2/\sigma^2=1/(km),\quad s=\sqrt{k/n}.
\]
Here $S=S_{-r}$. For the maximum $M$ of $k$ independent standard
normals put $\mu=\E M$, $\nu=\E M^2$, $\alpha=\mu/n$ and
$\gamma=k(\nu-1)\sqrt\theta/(m\mu)$. The centroid matrices are
$\E f X^T=B$ and $\E C X^T=\alpha P$ by symmetry and the trace.
Thus $D=\alpha\delta$ with
$\delta=\mu-\tr B=\E[\max_i X_i-\sum_i f_i X_i]\ge0$.

\begin{theorem}\label{L:thm}
For the values in Table~\ref{L:tab}, if $D\le D_0$ then $S(f)\ge S(C)$.
Equality in this range forces $f=C$ almost everywhere in the chosen
polar coordinates. There are no restrictions on the cell masses.
\end{theorem}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrrrr}
\toprule
$k$&$10^6D_0$&$N_*$&$c$&$q$&$v$&$\epsilon$&$10^6 C_3$&$\rho$ (approx.)\\
\midrule
5&718&.040&.490&.120&.80&.037&338469&.98811\\
6&975&.052&.302&.142&.84&.033&235493&.97111\\
7&616&.044&.225&.124&.86&.030&186724&.93308\\
8&397&.037&.181&.104&.88&.026&156616&.92714\\
9&274&.032&.155&.091&.88&.024&136062&.94026\\
10&196&.028&.136&.080&.89&.021&121077&.95536\\
11&136&.024&.122&.068&.89&.019&109623&.96273\\
12&99&.021&.111&.061&.89&.017&100550&.97332\\
13&69&.018&.103&.052&.89&.016&93147&.97779\\
14&46&.015&.097&.043&.89&.015&86978&.97716\\
15&33&.013&.092&.038&.89&.013&81742&.99221\\
\bottomrule
\end{tabular}
\caption{Loss radii and parameters. The last column describes the
sum of the low-degree bounds in \eqref{L:eq:dual}. The proof tests
strict inequalities on unrounded values.}\label{L:tab}
\end{table}

Section~\ref{sec:A} increases the five-label radius to $.001300$. We give the
cubic estimate in a form that also covers this improvement and the
intermediate tests of Sections~\ref{sec:F5} and \ref{sec:F67}.

\subparagraph*{Transfers.}
Write $h=f-C$, $\Lambda=\langle h,T_{-r}C\rangle/r$.
For each unordered edge $i<j$ define
\[
 u=(X_i-X_j)/\sqrt2,\qquad w=(X_i+X_j)/2,\qquad
 g_e=C_i f_j-C_j f_i,\qquad G_e=T_{-r}(C_j-C_i)/r.
\]
Thus $h=\sum_e(e_j-e_i)g_e$, $ug_e\ge0$,
$\delta=\sqrt2\sum_e\E u g_e$ and $\Lambda=\sum_e\E G_e g_e$.
We use the bound
\begin{equation}\label{L:eq:score}
 \operatorname{sign}G_e=\operatorname{sign}u,\qquad
 |G_e|\ge\frac{\sqrt2\alpha}{\sigma}|u|
       \exp(-\theta |X|^2/2-\gamma w).
\end{equation}
For completeness take $a_e=(e_i-e_j)/\sqrt2$, $y=X-u a_e$.
Under a standard Gaussian $Y$ on $E$ write $V=Y\cdot a_e$.
Shifting its density and reflecting in $V=0$ gives
\[
 G_e=\frac2r e^{-\theta|X|^2/2}
 \E C_i(Y)e^{-\sqrt\theta\, y\cdot Y}\sinh(\sqrt\theta\,u V).
\]
Here $\E V C_i=\alpha/\sqrt2$ and
\[
 \E C_i(YY^T-P)=\frac{k(\nu-1)}{nm}
 \big[(Pe_i)(Pe_i)^T-P/k\big].
\]
Indeed the matrix commutes with permutations fixing $i$ and has trace
zero by the radial independence of $C_i$. Adding back the independent
common mean gives its $ii$ entry $(\nu-1)/k$. The formula follows,
so the mean of $y\cdot Y$ under density proportional to $V C_i$ is
$k(\nu-1)w/(m\mu)$. Use $\sinh t\ge t$ for $t\ge0$ and Jensen's
inequality to obtain \eqref{L:eq:score}. In particular $\Lambda>0$
unless $f=C$ almost everywhere.

Let $E_d=\sum_i\|\Pi_d h_i\|_2^2$ where $\Pi_d$ projects to homogeneous
Gaussian chaos of order $d$. Write $H=B-(\tr B)P/n$, $N=\|H\|_F$.
Then $E_1=N^2+\delta^2/n$. Hermite diagonalization gives
\begin{equation}\label{L:eq:reduce}
 \frac{S(f)-S(C)}r\ge 2\Lambda+nE_0-N^2-\delta^2/n+rE_2
              -\sum_{\substack{d\ge3\\d\text{ odd}}} r^{d-1} E_d .
\end{equation}
For $D\le D_0$ and $\Lambda>0$ we prove
\begin{align}
 \delta^2/n+\sum_{\substack{d\ge3\\d\text{ odd}}}r^{d-1}E_d
     &<2c\Lambda,\label{L:eq:high}\\
 N\le N_*,\qquad N^2-nE_0-rE_2-(1-c)2\Lambda
     &\le0.\label{L:eq:low}
\end{align}
Substitution proves Theorem~\ref{L:thm}.

\subsubsection{The trace and the odd levels}\label{at:L:2}
First, \eqref{L:eq:score} and H\"older give $D^5\le\Lambda^4 J$ where
\[
 J=\binom{k}{2}\,1.414214\,\alpha\cdot .8\,
 (1-4\theta)^{-k/2}\exp\left(\frac{4\gamma^2m}{k(1-4\theta)}\right).
\]
Indeed use measure $\sqrt2\alpha |u||g_e|$ times Gaussian measure summed
over edges, of total mass $D$. The integral of
$e^{-\theta |X|^2/2-\gamma w}$ is at most $\Lambda$. For the integral
of its inverse fourth power use $|g_e|\le1$, independence of $u$ and
$w$, $\mathrm{Var}(w)=m/(2k)$ and $\E|u|<.8$. Consequently
\begin{equation}\label{L:eq:trace}
 \delta^2/(2n\Lambda)\le (J D_0^3)^{1/4}/(2n\alpha^2).
\end{equation}

\subparagraph*{One line per cell.}
Temporarily use variables adapted to a single cell $i$ instead of an edge.
Take $u=sX_i$, $Y_j=X_j+X_i/n$ for $j\ne i$, $t=\max_j Y_j/s$.
Then $u$ is a standard normal independent of $Y$, which is standard
on a zero-sum space of dimension $m$. We have $t\ge0$, $C_i=\one_{u>t}$.
The gap to the largest other coordinate equals $s(u-t)$, and the pair
mean equals $((n-1)u/(ns)+st)/2$. Put
\[
 \lambda_0=\gamma(n-1)/(2ns),\quad \eta=\gamma s/2,\quad
 K=\alpha s/\sigma,\quad W(u)=e^{-\theta u^2/2-\lambda_0 u}.
\]
Define the sum of costs in the corresponding cell coordinates by
\begin{equation}\label{L:eq:cost}
 \ch=\sum_i\E |u-t| W(u)e^{-\theta |Y|^2/2-\eta t}|h_i|,
 \qquad K\ch\le 2\Lambda .
\end{equation}
For each incoming fraction at a losing cell, use \eqref{L:eq:score} with
the winner. At the winning cell every transfer costs at least as much as
the transfer to the runner-up, by the sign in \eqref{L:eq:score} applied to
the two possible recipients. This proves the inequality.

\paragraph{A scalar bound for the tail}\label{at:L:2.1}
We give an elementary estimate retaining the sign information
$h_i\ge0$ on $u<t$, $h_i\le0$ on $u>t$.

\begin{lemma}\label{L:ray}
If $\omega$ is a positive integrable log-concave continuous density
on $[0,\infty)$ and $0\le g\le1$, then
\[
 \left(\int_0^\infty g\omega\right)^2\le4\int_0^\infty xg(x)\omega(x)^2\dd x .
\]
\end{lemma}
\begin{proof}
Set $S(x)=\int_x^\infty\omega$, $a=S(0)$. The ratio $S/\omega$
is decreasing in the weak sense since $\omega(x+t)/\omega(x)$
is so for $t\ge0$. Integration of $(\log S)'$ now gives
$x\omega(x)\ge S(x)\log(a/S(x))$. Change variable to $y=S(x)/a$.
It suffices to lower bound the integral of $y\log(1/y)$ against
a density in $[0,1]$ of total mass $p$ on $[0,1]$ by $p^2/4$.
The minimum fills the smallest values first, by transferring mass.
Let $w$ be the increasing quantile function of $y\log(1/y)$ under
uniform $y$. Its distribution function is convex between zero
and the maximum. Indeed the lengths of superlevel intervals are
concave there by concavity of $y\log(1/y)$ and addition of intervals.
Thus $w$ is concave, $w(0)=0$, and
$\int_0^p w=p\int_0^1 w(py)\dd y\ge p^2\int_0^1w=p^2/4$.
\end{proof}

Use $v,\epsilon$ from Table~\ref{L:tab}. Define
\begin{align*}
 p&=1/(1+v),\quad q_0=vp+\theta,\qquad
 L_0=\frac{\phi(0)}{\sqrt{1-v^2}}\exp\left(\frac{\lambda_0^2}{2(p-q_0)}\right),\\
 A&=\frac{1+v^2}{4(1-v^2)}-\frac{\theta+\epsilon}4,\qquad
 B_0=\frac{v}{1-v^2},\\
 S_0&=\exp\left(\frac{\eta^2m}{2k\epsilon}\right)
 \left[2(1-v^2)(A+\sqrt{A^2-B_0^2/4})\right]^{-m/2}.
\end{align*}
Here $\phi,\Phi$ denote the standard normal density and cdf.
We have $p>q_0+\epsilon$ and $A>B_0/2$. We claim
\begin{equation}\label{L:eq:smooth}
 \sum_{d\ge0}v^d E_d=\langle h,T_v h\rangle\le4L_0 S_0\ch.
\end{equation}
To see this, first bound the operator in $(Y,Z)$. For any scalar $b$,
\[
 \langle b,T_v^{Y,Z} b\rangle
   \le S_0 \E b^2 e^{-\theta |Y|^2/2-\eta t}.
\]
Indeed $t\le\sqrt{m/k}|Y|$, so
$\eta t\le\epsilon |Y|^2/2+\eta^2m/(2k\epsilon)$.
Use contraction in $Z$. Conjugating the $Y$ operator from the
Gaussian norm weighted by $e^{-(\theta+\epsilon)|Y|^2/2}$
to Lebesgue measure gives the symmetric kernel
\[
 (2\pi)^{-m/2}(1-v^2)^{-m/2}
 \exp\big(-A(|y|^2+|y'|^2)+B_0 y\cdot y'\big).
\]
Schur's test with $\exp(-\sqrt{A^2-B_0^2/4}\,|y|^2)$ gives the
bracketed factor in $S_0$ by Gaussian integration.

Apply this operator bound to every coefficient of the Hermite expansion
in $u$, with the nonnegative weights $v^d$ for normal degree $d$.
Recombination leaves a one-dimensional $T_v$ quadratic form at each
$(Y,Z)$. Its kernel $K_v(u,u')$ relative to Gaussian measure is positive
and bounded above by $a(u)a(u')$ by positive semidefiniteness, where
\[
 a(u)=\sqrt{K_v(u,u)}=(1-v^2)^{-1/4}\exp(vu^2/(2(1+v))).
\]
Drop the nonpositive contributions between opposite sides of $t$.
On each ray the form is bounded by $(\int |h_i| a\phi)^2$.
Use Lemma~\ref{L:ray} with density $a\phi$ translated or reflected at
$t$ and $g=|h_i|$. Since $a^2\phi/W\le L_0$ by completing a square,
the two rays give at most $4L_0\int |u-t||h_i|W(u)\dg(u)$.
Here $\gamma_1$ is standard Gaussian measure. This proves
\eqref{L:eq:smooth}, using monotone convergence for the weighted
squares of coefficients.

The next section bounds $r^2(E_3+\gamma_*E_1)\le K\ch C_3$
with $\gamma_*\ge0$. Remove $vE_1+v^3 E_3$ from \eqref{L:eq:smooth}
and multiply by $r^4/v^5$ to bound the odd terms from degree five
onwards. Adding the cubic term and putting $u_0=1-r^2/v^2$ gives
\begin{equation}\label{L:eq:odd}
 \sum_{\substack{d\ge3\\d\ {\rm odd}}}r^{d-1}E_d
 +(u_0\gamma_*r^2+r^4/v^4)E_1
 \le K\ch\left(u_0 C_3+\frac{4L_0 S_0 r^4}{K v^5}\right).
\end{equation}
For Table~\ref{L:tab} take $\gamma_*=0$ and drop the first-level gain.
Since $K\ch\le2\Lambda$, adding the bracket to the bound
\eqref{L:eq:trace} proves \eqref{L:eq:high} as checked in
\texttt{cert/verify.py}.

\subsubsection{A four-moment estimate for the cubic level}\label{at:L:3}
Continue in single-cell coordinates. Put
\[
 \pp(u)=\big(1,u,(u^2-1)/\sqrt2,(u^3-3u)/\sqrt6\big)^T,\quad
 D_3(u)=|\pp(u)|^2,\quad T=4.35,\quad I=[-6,4.75].
\]
Define
\[
 P_0(u)=.737(1.305-.0993u-u^2/30),\quad
 A_0(t)=1+.167t+.019t^2,\quad
 \qq(t)=\sum_{j=0}^4 Q_j(t-1.65)^j .
\]
The five rational symmetric matrices $Q_j$ are specified in the
accompanying \texttt{high/line.json}, in the array named \texttt{Q}.
In this section arithmetic tests are in \texttt{high/}.

\begin{lemma}\label{L:line}
Suppose $0\le t\le T$, $0\le f\le1$ on $I$,
$g=f-\one_{u>t}$ and $z=\int_I\pp(u)g(u)\dg(u)$.
Then $\qq(t)$ is positive definite and
\[
 z^T\bb(t)z\le\int_I (t-u)P_0(u)g(u)\dg(u),\qquad
 \bb(t)=A_0(t)\qq(t)^{-1}.
\]
\end{lemma}
\begin{proof}
The routine \texttt{lines.local} verifies the positive leading minors
by interval subdivision, translating the polynomials to each midpoint.
It also checks, for $|x-t|,|y-t|\le1/1024$,
\begin{equation}\label{L:eq:little}
 2\phi(x)\pp(x)^T\bb(t)\pp(y)\le P_0(y).
\end{equation}
The two points vary independently in the same interval enclosure.
For $f=\one_{u>x}$ with $|x-t|\le1/1024$ expand $z^T\bb z$ on the
square between $x$ and $t$. Apply \eqref{L:eq:little} with the closer
point first. Its integration length is the distance of the farther
point from $t$, proving the claim. The same proof works on any
interval $I'$ containing the segment where \texttt{solver.cpp}
certifies the stronger test
$2(\phi\pp)(u)^T\bb(t)(\phi\pp)(v)<\inf_{I'}(\phi P_0)$
for all $u,v\in I'$.

If the lemma fails, the difference of its two sides attains a positive
maximum over $t,f$, by weak compactness of the box in $L^2$ and continuity
of the relevant moments. At a maximum let
\[
 F(u)=2\pp(u)^T\bb(t)z+(u-t)P_0(u).
\]
This is the first variation in $f$. If $F\equiv0$, integrating against
$g$ gives a difference of $-z^T\bb z\le0$, a contradiction.
Otherwise $f=\one_{F>0}$ almost everywhere by the variational inequality.
There are $j\in\{0,1,2,3\}$ distinct interior sign changes, at
$x_1<\cdots<x_j$, with initial jump direction $\omega=+1$ or $-1$,
and alternating directions $\omega_i=(-1)^{i-1}\omega$.
For $j=0$ take the two constant functions. Endpoints and any isolated
zeros do not matter.

At each sign change $F(x_i)=0$. Varying its position and using
nonpositivity of the second derivative of the objective gives
\[
 \omega_i F'(x_i)\ge2\phi(x_i)\pp(x_i)^T\bb(t)\pp(x_i),
\]
because the derivative of $z$ in $x_i$ is $-\omega_i\phi(x_i)\pp(x_i)$.
For $0<t<T$ stationarity in $t$ also requires
\[
 2\phi(t)\pp(t)^T\bb z+z^T\bb'(t)z-\int_I P_0g\dg=0.
\]
The last integral and the right side of the lemma are dot products with
$z$ using the Hermite coefficients of $P_0$ and $(t-u)P_0$.
If $F(u)=au^3+bu^2+du+e$, consecutive distinct roots $x,y$ satisfy
\[
 d+(x+y)b+(x^2+xy+y^2)a=0,\qquad e-xy(b+(x+y)a)=0.
\]
For three changes use also the coefficient identities from
$F=a\prod_i(u-x_i)$ and $\omega a>0$.

The file \texttt{solver.cpp} bisects $[0,T]\times I^j$ for both signs
and all four counts. A box is discarded only for failed root ordering,
a negative upper bound on the difference, a failed necessary condition
above, or a certified single-jump estimate for $\omega=1$.
The moments come from alternating endpoint sums of
\[
 \int_x^\infty\pp\dd\gamma_1
   =(1-\Phi(x),\phi(x),x\phi(x)/\sqrt2,(x^2-1)\phi(x)/\sqrt6)^T .
\]
The implementation encloses $\bb,\bb'$ by Taylor expansion on $512$
panels of $[0,T]$. The script \texttt{tables.py} supplies the midpoint
values and first derivatives and interval bounds on the second derivatives
by the quotient rule, using the determinant and adjugate polynomials.
Larger boxes take interval hulls. The script encloses $\phi,1-\Phi$
on nodes $a=j/64$ in $[-9,9]$. To evaluate a point $a+z$,
$|z|\le1/128$, the program expands $e^{-az-z^2/2}$ to degree 12 and
integrates the same polynomial for the tail. Cauchy's estimate on the
unit circle bounds either remainder, before the factor $z$ for the
integrated series, by $e^{9.5}128^{-13}/(1-1/128)<10^{-19}$.
Node subtraction is exact by Sterbenz's lemma or subtraction of zero.
Intervals between endpoints use monotonicity of the Gaussian tail
and the possible density maximum at zero. Arithmetic operations with
binary64 endpoints are enlarged by $2^{-50}$ times the absolute value
plus $10^{-100}$ in each outward direction. This covers rounding to
nearest in both the operation and the widening step. All nontrivial
decimal constants in these interval evaluations are enclosed, or
generated as rational expressions. Table endpoints are checked against
Arb enclosures. The program terminates after the following numbers of
boxes, without any unresolved leaf.
\[
 \begin{array}{c|rrrr}
  &0&1&2&3\\ \hline
 -1&229&40481&4016751&123238743\\
 +1&5375&14059717&38146091&29411633
 \end{array}
\]
This rules out a positive maximum.
\end{proof}

\paragraph{From line moments to the Gram bound}\label{at:L:3.1}
Use $a_*=1$ for $k=5$ and $1.025$ otherwise.
The code \texttt{cubic.py} checks $W(u)\ge a_*P_0(u)$ on $I$ by
interval subdivision of mesh $10^{-4}$. Here $P_0>0$ by concavity
and its endpoint values. Also $A_0(t)\ge e^{.167t}$ on $[0,T]$.
For this, the derivative of $e^{-.167t}A_0(t)$ has sign given by
$t(2\cdot.019-.167^2-.167\cdot.019t)$ and both endpoints suffice.
Put $\zeta=.167-\eta>0$ and
\[
 \overline Q(t)=\frac{1-\zeta t+\zeta^2t^2/2}{a_*}\qq(t).
\]
The Taylor coefficient matrices of $\qq$ about $T$ are all positive
definite by Cholesky tests in \texttt{cubic.py}, so $\overline Q$
is positive semidefinite for all $t\ge0$.
For $t\le T$, apply Lemma~\ref{L:line} to $h_i$ with fixed $Y,Z$.
The rank-one matrix bound is
\begin{equation}\label{L:eq:rank}
 zz^T\preceq\overline Q(t)
 \int_I |u-t|W(u)e^{-\eta t}|h_i|\dg(u),
 \qquad z=\int_I\pp h_i\dg.
\end{equation}
It follows by Cauchy--Schwarz in the $\qq$ metric and
$e^{\eta t}/A_0(t)\le e^{-\zeta t}\le1-\zeta t+\zeta^2t^2/2$.

Take a scalar test $F=F_3+\sqrt{\gamma_*}F_1$ in pure degrees three
and one, with $\|F_3\|_2^2+\|F_1\|_2^2\le1$. Its largest squared
pairing with $h_i$ is $E_3(h_i)+\gamma_* E_1(h_i)$ by duality.
Write $F=\pp(u)^T b(Y,Z)$. On $u\in I,\ t\le T$,
\eqref{L:eq:rank} and weighted Cauchy--Schwarz bound the squared
pairing by the corresponding portion of $\ch$ times
\[
 \E e^{\theta|Y|^2/2} b^T\overline Q(t)b\le L_3 .
\]
Here positivity permits integration over all $Y,Z$.

Expand in the auxiliary Hermites in $Z$. For auxiliary degree $3-d$,
$0\le d\le3$, the $j$th component of $b$ has degrees $d-j$ and
$d-2-j$ in $Y$, omitting negative degrees. Lift $Y$ to $n$
independent normals $G_j$ by $Y_j=G_j-\bar G$. Then
$t=(\max G_j-\bar G)/s$. Integrating out the mean permits replacing
$e^{\theta|Y|^2/2}$ by $\sqrt{1-\theta}e^{\theta|G|^2/2}$.
Use the full tensor basis of normalized Hermites in $G$ of the
indicated degrees, multiplying rows and columns from $F_1$ by
$\sqrt{\gamma_*}$ and omitting that block when $\gamma_*=0$.
This gives a finite real
symmetric matrix. Its top eigenvalue occurs on the subspace invariant
under permutations of the last $n-3$ coordinates. Indeed a top
eigenvector has some nonzero Hermite coefficient involving at most
three coordinates. Permute them to the first three and average over
the remaining permutations. The eigenvector remains nonzero, and the
matrix commutes with all these permutations. The code uses normalized
sums over these orbits. For orbits of sizes $a,b$ the entry is
$\sqrt{a/b}$ times the sum for a fixed first representative against
all $b$ second representatives, using normalized individual Hermites.

Expand all polynomials into monomials. A term of total degree $l$
including the power of $t$ gains the factor
$(1-\theta)^{-(m+l)/2}$ from radial scaling.
For centered maximum moments one has, with $R$ any polynomial,
\[
 \E e^{z(\max G-\bar G)}R(G)
   =e^{-z^2/(2n)}\E e^{z\max G}R(G-z\one/n)
\]
by completing the square. Coefficient extraction and division by $s^j$
give moments with $t^j$. For the uncentered maximum sum over the winning
coordinate $x$. The remaining coordinates contribute
$\int_{-\infty}^x y^a\phi(y)\dd y$ with initial value $\Phi(x)$
and recurrence $-x^{a-1}\phi(x)$ plus $a-1$ times the term at $a-2$
(the latter vanishes at $a=1$). Thus only
$J_{q,l}=\int_\R x^l\phi(x)^q\Phi(x)^{n-q}\dd x$ is needed. Use
\[
 qJ_{q,l}=(l-1)J_{q,l-2}+(n-q)J_{q+1,l-1}\qquad(l\ge1),
\]
omitting zero terms. For $l=0$ use Arb quadrature on $[-15,15]$
with absolute tail allowance $10^{-48}$ by $2\phi(15)/15$.
Ordinary floating-point eigenvalues propose upper bounds only.
Every bound is checked by Cholesky elimination with positive interval
pivots on the proposed scalar times identity minus the matrix.

\paragraph{The other regions}\label{at:L:3.2}
For any polynomial of degree at most three, tilting the squared norm
in $d$ standard Gaussian variables by $e^{\theta |x|^2/2}$ costs
at most
\[
 J_d^*=(1-\theta)^{-(d+6)/2}
 \left(1+\frac\theta2\sqrt{6d}\right)^2.
\]
Indeed let $a=(1-\theta)^{-1/2}$. On chaos $j\le3$ dilation
$x\mapsto ax$ equals $a^j$ times the identity plus
$(a^2-1)a^{j-2}\Delta/2$, by the Hermite formulas. The Laplacian
has norm at most $\sqrt{6d}$ by Cauchy--Schwarz across coordinates
and the Hermite derivative rule. Its images from degrees 2 and 3
are orthogonal. The triangle inequality and the radial normalizing
factor $a^d$ yield the claim, also with other variables present.

Put $b_*=.4$, $h_*=\sqrt{m/k}$ and define
\begin{align*}
 A_1&=e^{\eta T}\int_{\R\setminus I}
  \frac{D_3(u)\phi(u)}{W(u)d(u)}\dd u,\quad
 d(u)=\begin{cases}-u&u<-6,\\ u-T&u>4.75,\end{cases}\\
 B_1&=\int_\R\frac{D_3(u)\phi(u)}{W(u)\max(b_*,T-u)}\dd u,\\
 M_1&=4\phi(T-b_*)\sqrt{D_3(T-b_*)D_3(T+b_*)}/W(T+b_*),\\
 C_1&=n J^*_{m-1}
 \int_{T/h_*}^\infty D_3(y)\phi(y)e^{\theta y^2/2+\eta h_* y}\dd y.
\end{align*}
On $t\le T$, $u\notin I$, apply weighted Cauchy--Schwarz using
$|h_i|\le1$, $|F|\le\sqrt{D_3(u)}|b|$ and $|u-t|\ge d(u)$.
The multiplier on the corresponding cost times $\|F\|_2^2$ is
at most $A_1 J_m^*$.

On $t>T$, first with $|u-t|\ge b_*$, the one-dimensional bound
uses $B_1$ by the same argument before integrating in $Y,Z$.
For $|u-t|<b_*$ use $M_1$. To see this, bound the squared pairing
in $u$ by twice the sum of its two squared one-sided absolute
pairings. Order the two integration points on each side by distance
to $t$, contributing another factor two. At the inner point use
$|h_i|\le1$ and $\phi(u)\sqrt{D_3(u)}\le
\phi(t-b_*)\sqrt{D_3(t-b_*)}$. The interval available has length
at most the outer distance. At the outer point extract the cost
$|u-t| W(u)|h_i|\phi(u)$ and bound the remaining factor by
$\sqrt{D_3(t+b_*)}/W(t+b_*)$. Their product is decreasing in $t$
for $t\ge T$. Indeed $0<D_3'(u)/D_3(u)\le7/u$ for $u\ge3.95$
by expanding the polynomial, and $\theta\le1/15$, $\lambda_0<.1$.
This proves the claimed line estimate. Both estimates have remaining
factor $\E\one_{t>T} e^{\theta |Y|^2/2+\eta t}|b|^2$.
To bound it, sum over the possible winning coordinates of $Y$.
For each one, $y=Y_j\sqrt{n/m}$ is standard and $t=h_*y$ on its
winning region. Drop the winning constraint keeping $y>T/h_*$.
Expansion in the first four normalized Hermites along $y$ gives
the factor $D_3(y)$ by Cauchy--Schwarz. The remaining $m-1$
directions cost $J^*_{m-1}$. This gives $C_1\|F\|_2^2$.

The exterior bounds use only $\|F\|_2^2\le\max(1,\gamma_*)$.
Adding the disjoint costs by Cauchy--Schwarz, taking suprema and
summing over cells gives
\[
 r^2(E_3+\gamma_* E_1)\le K\ch C_3,\qquad
 C_3\ge\frac{r^2}K
 \big[L_3+\max(1,\gamma_*)\{A_1J_m^*+(B_1+M_1)C_1\}\big].
\]
For Table~\ref{L:tab} use \texttt{high/cubic.py} and
\texttt{cert/limits.py}. The variants used in Sections~\ref{sec:A} and \ref{sec:F67}
are checked by \texttt{addendum/cubic5.py} ($L_3\le1.7815$)
and \texttt{cubic678/cubic678.py} with the same tests on $W$ and
the enlarged Gram matrices.
\[
 \begin{array}{c|ccc}
 k&a_*&\gamma_*&C_3\\\hline
 5&1&.8&.345\\
 6&1.034&1&.235238\\
 7&1.038&1&.184922\\
 8&1.039&1.20&.155648
 \end{array}
\]
All integrals use Arb on the indicated pieces truncated at $\pm18$.
The allowance $10^{-35}$ covers both tails. There the integrands
are at most $10(1+|u|^6)e^{-.45u^2}$ since $\eta<.167$ and
$\theta\le1/15$, giving an integral below $10^{-50}$ by parts.

\subsubsection{The low levels and the radius}\label{at:L:4}
Return to edge coordinates. If $N=0$, both parts of \eqref{L:eq:low}
are immediate. Suppose $N>0$. Orthogonally decompose
\[
 H/N=O+R,\qquad R=P\diag(d)P,\qquad \sum_i d_i=0,\qquad
 O=O^T,\quad O\one=0,\quad O_{ii}=0.
\]
Indeed the diagonal of $R$ is $md/k$.
Write $o=\|O\|_F^2$, $a_R=\|R\|_F^2=m|d|^2/k$, so $o+a_R=1$.
For positive scalars $h_*,l$ and nonnegative $\lambda,\beta,\tau$
take the vector test
\[
 F_i=h_*(OX)_i+l d_i(X_i-\tau)
          -\lambda X_i(OX)_i+\beta (O X^{[2]})_i ,
 \qquad X^{[2]}_i=X_i^2 .
\]
Here $h_*$ is a new scalar, independent of the notation in Section~\ref{at:L:3}.
The choices in the program are
\[
\begin{array}{c|ccccc}
 & h_*& l&\lambda &\beta &\tau\\ \hline
 k=5&.95&.87&.28&.07&.65\\
 k\ge6&1&.92&\operatorname{round}_6(1.28/n)&0&
 \min(1.1,.65+.07(k-5)).
\end{array}
\]
The rounding is to six digits after the decimal point.
Because $\sum_i h_i=0$ identically, only $PF$ enters
$\langle h,F\rangle$. Its linear part pairs to $N(h_*o+l a_R)$
using $\tr H=0$ and the polar normalization. Its constant part is
$-l\tau d$, and the quadratic part has mean zero and squared norm
\[
 [\lambda^2(1-3/k)+\beta^2(2-4/k)+4\lambda\beta/k]o .
\]
For the last identity use Gaussian fourth moments with covariance $P$.
For $X_i(OX)_i$ the sum of squares is $(1-1/k)o$ before projecting
out the common label, whose squared norm is $2o/k$. The term
$OX^{[2]}$ has sum of squares $2(1-2/k)o$, and the cross inner product
is $2\sum_{ij}P_{ij}O_{ij}^2=-2o/k$.

By completing squares on the constant and quadratic tests,
\begin{align}
 N^2-nE_0-rE_2-(1-c)2\Lambda
 &\le N^2\bigg[P_O o+P_R a_R-1+\sum_e I_e\bigg]. \label{L:eq:field}
\end{align}
Here the constants and integrals are
\begin{align*}
 P_O&=2(1-h_*)+n[\lambda^2(1-3/k)+\beta^2(2-4/k)+4\lambda\beta/k],\notag\\
 P_R&=2(1-l)+l^2\tau^2 k/(mn),\notag\\
 I_e&=\frac2{N^2}\E\left[
 C_i(N(F_j-F_i)-(1-c)G_e)_+
 +C_j(N(F_i-F_j)+(1-c)G_e)_+\right].
\end{align*}
Indeed the transfer pairing
$2N\langle h,F\rangle-2(1-c)\Lambda$
is at most $N^2\sum_e I_e$ by $0\le f_i\le1$.
The lower bound for the constant and quadratic parts of
$2N\langle h,F\rangle$ is $-nE_0-rE_2$ minus $N^2$ times the
squared constant norm divided by $n$ and the squared quadratic norm
divided by $r$.

\paragraph{Symmetric matrix coordinates at an edge}\label{at:L:4.1}
Use the following scalars and vectors, with vector indices running
over $\ell\ne i,j$.
\[
 t_a=\sqrt{\frac{m-1}{2n}},\quad t_w=\sqrt{\frac{m-2}m},
 \quad a=O_{ij}/t_a,\quad v_\ell=O_{j\ell}-O_{i\ell},\quad
 W_\ell=(O_{j\ell}+O_{i\ell}+2O_{ij}/m)/t_w,
\]
\[
 p=(d_i+d_j)/\sqrt2,\qquad d'=(d_i-d_j)/\sqrt{2k/m},
 \quad y_e=(a-p)/\sqrt2 .
\]
Here both vectors have sum zero. The following inequalities and
identities keep track of all directions simultaneously.
\begin{align}
 a^2+|v|^2+|W|^2&\le o,\qquad p^2+(d')^2\le a_R,\label{L:eq:edge}\\
 \sum_e y_e&=0,\qquad
 \sum_e y_e^2=\frac{n}{2(m-1)}o+\frac{k}{4}a_R,\notag\\
 \sum_e |v|^2&=n o,\qquad
 \sum_e(d')^2=k a_R/2.\notag
\end{align}
For the first inequality the entries involving $i,j$ contribute
$2O_{ij}^2+4O_{ij}^2/m+|v|^2+t_w^2|W|^2$ to $o$.
The remaining block has prescribed row sums
$2O_{ij}/m-t_w W_\ell$ and zero diagonal. Its least norm is attained
by entries $2O_{ij}/(m(m-1))-t_w(W_\ell+W_{\ell'})/(m-2)$
off the diagonal, by orthogonality to all zero-row-sum changes.
Their squared norm is $4O_{ij}^2/(m(m-1))+2t_w^2|W|^2/(m-2)$.
For $d$ use the two orthogonal directions proportional to
$P(e_i+e_j)$ and $e_i-e_j$. Summing over edges gives the remaining
identities, using $\sum_e ap=0$ by the row sums, and applying
$\sum_{\ell<j}(b_\ell-b_j)^2=n\sum b_\ell^2$ to each column of $O$
with its zero diagonal entry removed.

Put $Y_\ell=X_\ell+2w/m$ for $\ell\ne i,j$, $b=|Y|$ and
$T_e=\sqrt2(\max_\ell Y_\ell-kw/m)_+$. Conditional on $w,Y$,
$u$ is standard normal and label $i$ wins exactly for $u>T_e$,
label $j$ for $u<-T_e$. Direct expansion gives $F_j-F_i=V+uU$ with
\begin{align}
 V&=A\,v\cdot Y+\beta v\cdot Y^{[2]}
       -l\sqrt{2k/m}\,d'(w-\tau),\qquad A=h_*-(\lambda+4\beta/m)w,\notag\\
 U&=\sqrt2\left[(h_*+(2\beta+2\lambda/m)w)t_a a
          +\lambda t_w W\cdot Y/2-lp/\sqrt2\right].\label{L:eq:uv}
\end{align}
Set $a_0=(h_*+(2\beta+2\lambda/m)w)t_a$, $p_0=-l/\sqrt2$.
Projection along $y_e$ in \eqref{L:eq:edge} gives
\begin{equation}\label{L:eq:U}
 U\le(a_0-p_0)y_e+
  \sqrt{(a_0+p_0)^2+2(\lambda t_w b/2)^2}\sqrt{1-y_e^2}.
\end{equation}

For $z=\max Y_\ell/b$ (define it arbitrarily on the null event $b=0$)
write $P_m$ for projection onto the zero-sum space in $\R^m$. Put
\[
 p_v=|A Y+\beta P_mY^{[2]}|^2,\qquad
 d_p=(2k/m)l^2(w-\tau)^2.
\]
Cauchy--Schwarz gives $|V|\le\sqrt{p_v+d_p}\sqrt{1-y_e^2}$.
Averaging over permutations of the $m$ residual coordinates gives
\begin{equation}\label{L:eq:average}
 \E_{\rm perm} V^2=\frac{p_v}{m-1}|v|^2+d_p(d')^2 ,
\end{equation}
by symmetry and the trace on the zero-sum space.
To bound $p_v$, use $\|P_mY^{[2]}\|^2\le(m-2)b^4/m$ since
$\max Y_\ell^2\le(m-1)b^2/m$. The cross term is $2A\beta\sum Y_\ell^3$.
We use
\[
 -1\le b^{-3}\sum Y_\ell^3\le
 \begin{cases}
   3z^3-1.5z &m=3,\\
   z-1/(mz)&m>3.
 \end{cases}
\]
For $m=3$ the upper bound is equality by the sum and norm conditions,
increasing for feasible $z\ge1/\sqrt6$. For $m>3$ sum
$(z-x)(x+1/(mz))^2\ge0$ over $x=Y_\ell/b$.
In the bound on $|V|$ alone use the crude upper bound
\[
 |V|\le x_u\sqrt{1-y_e^2},\qquad
 x_u^2=b^2 A^2+2\beta|A| b^3+\beta^2 b^4(m-2)/m+d_p .
\]

\paragraph{Integration on the normal line}\label{at:L:4.2}
Define $H_\theta(u)=\int_0^u e^{-\theta v^2/2}\dd v$,
$H_1(u)=\int_0^u e^{-v^2/2}\dd v$.
For fixed $Y,w$ the function $G_e(u)$ is odd and
\begin{equation}\label{L:eq:H}
 G_e(u)\ge G_e'(0) H_\theta(u)\qquad (u\ge0).
\end{equation}
Indeed in the Gaussian shifted by $-\sqrt\theta X$ for the noise
probability, condition on all directions perpendicular to $a_e$.
The normal coordinate must exceed some $b_0\ge0$ for label $i$ to win,
or be below $-b_0$ for label $j$ to win. The derivative of the difference
of these two tail probabilities, with label $j$ first, is proportional
to $\phi(b_0+\sqrt\theta u)+\phi(b_0-\sqrt\theta u)$, at least its
value at zero times $e^{-\theta u^2/2}$ by the hyperbolic cosine.
Average and integrate to prove \eqref{L:eq:H}.

Use any certified lower bound $0<g\le(1-c)G_e'(0)$.
For now assume $N\le N_*$, justified separately below.
Take an upper bound $U_+$ for $\max(0,U)$ as in \eqref{L:eq:U} and put
\[
 y=\frac{N_* U_+}g,\quad
 \kappa=\begin{cases}.70&k=5\\ .78&k=6\\ .83&k=7\\ .86&k\ge8\end{cases},
 \qquad \chi=1-\min(y,\kappa).
\]
Write $s_0=N/N_*$ and $Z_0=g(H_\theta(u)-s_0 yu)$.
The sum of both positive parts for matched points $u,-u$, $u\ge T_e$,
is at most
\begin{align*}
 (NV-Z_0)_++(-NV-Z_0)_+
 &=(N|V|-Z_0)_++(-N|V|-Z_0)_+\\
 &\le(N|V|-g\chi H_1(u))_+
     +(g\chi H_1(u)-Z_0)_++(-Z_0)_+ .
\end{align*}
The first term integrates explicitly after the substitution $H_1(u)$,
extending the integration range upwards. Including the factor $2/N^2$
gives at most
\begin{equation}\label{L:eq:first}
 \frac{\phi(0)V^2}{g\chi}
 \left(1-\frac{g\chi H_1(T_e)}{N_* x_u\sqrt{1-y_e^2}}\right)_+^2 .
\end{equation}
If $V=0$ use zero for this term. Use \eqref{L:eq:average} in
\eqref{L:eq:first} after taking bounds depending only on $w,b,z$ and
the scalar $y_e$.

Set $\Psi(y,a)=\sup_{0<s\le1}(sy-a)_+/s^2$ for $a>0$, equal to
$(y-a)_+$ up to $y=2a$ and $y^2/(4a)$ above it. The other two
terms together, also including $2/N^2$, cost at most
\begin{equation}\label{L:eq:psi}
 \frac{2g}{N_*^2}\left[
  (.398943+.01753)\Psi(y,\kappa)+.398943\Psi(y,.92)
 +\frac{y^2}4(1+\kappa^{-1})\frac{5.2\cdot.000001487}3\right].
\end{equation}
For verification, on $0<u\le5$ one has
\[
 H_\theta(u)-H_1(u)\ge\kappa (u-H_1(u)).
\]
The ratio of the derivatives on the two sides before multiplying
by $\kappa$ is $(x^\theta-x)/(1-x)$ for $x=e^{-u^2/2}$, decreasing
in $u$ by concavity of $x^\theta$. Thus check at 5. For $k=5,6,7,8$
the respective $H_\theta(5)$ exceed $3.89,4.25,4.46,4.59$ by the
Taylor lower bound of order seven for $e^{-x}$ integrated in $u$.
Also $H_1(5)\le\sqrt{\pi/2}<1.254$. Larger $k$ only increase $H_\theta$.
It follows that $H_\theta-\chi H_1\ge\min(y,\kappa)u$ there,
so the second term costs at most $g s_0^2 u\Psi(y,\kappa)$.
For the third term use $H_\theta/u\ge.92$ up to $2.5$
by $1-\theta u^2/6$, and $H_\theta/u\ge\kappa$ up to 5.
Integrating $u\phi(u)$ gives the coefficients $\phi(0)<.398943$
and $\phi(2.5)<.01753$. Beyond 5, $H_\theta\ge3$ and
$H_\theta-\chi H_1\ge3\kappa$ since $3.89-1.254>3\cdot .86$.
Apply $(x-b)_+\le x^2/(4b)$ and
$\int_5^\infty u^2\phi(u)\dd u\le5.2\phi(5)<5.2\cdot.000001487$.
This proves \eqref{L:eq:psi}.

\paragraph{Independent bound on the traceless centroid norm}\label{at:L:4.3}
For a preliminary estimate take $F=(O+R)X$ and a fixed
$q$ from Table~\ref{L:tab} in place of $N$ in the positive parts.
Use $\sqrt2 u$ in place of $(1-c)G_e$. Since
$\langle h,F\rangle=N$, the sum of the preliminary bounds
$I_e^{\rm init}$ satisfies
\[
 2(qN-\delta)/q^2\le\sum_e I_e^{\rm init}.
\]
The common label component of $R X$ cancels in differences.
Equations \eqref{L:eq:uv} apply with $h_*=l=1$, $\lambda=\beta=\tau=0$.
The resulting $U$ is at most $\sqrt{2(n-1)/n}$ by \eqref{L:eq:edge}.
Define
\[
 \mu_0=\sqrt2-q\sqrt{2(n-1)/n}>1,\qquad d_d=2kw^2/m .
\]
The resulting two positive parts on a line sum to at most
$(q|V|-\mu_0u)_+$ for $u\ge T_e$. Use $\phi(u)\le\phi(0)$,
$|V|\le\sqrt{b^2+d_d}$, and \eqref{L:eq:average}. The line bound,
including $2/q^2$, becomes
\begin{equation}\label{L:eq:init}
 \frac{\phi(0)}{\mu_0}\left(\frac{b^2|v|^2}{m-1}+d_d(d')^2\right)
 \left(1-\frac{\mu_0 T_e}{q\sqrt{b^2+d_d}}\right)_+^2 .
\end{equation}

\subsubsection{Evaluation of the edge bounds}\label{at:L:5}
We detail the remaining finite verification for \eqref{L:eq:low}.
The variables $w,b,z$ in \eqref{L:eq:first}--\eqref{L:eq:init} are
independent. The pair mean $w$ is normal of variance $m/(2k)$,
$b$ has the chi distribution in $m-1$ dimensions, and $z$ is the
maximum coordinate of a uniform unit vector in the zero-sum subspace
of $\R^m$.

\paragraph{The exterior of the rectangle}\label{at:L:5.1}
Use the rectangle $-3\le w\le5$, $0\le b\le8$.
Outside, \eqref{L:eq:score} at $u=0$ by a limit allows
\[
 g=\frac{(1-c)\sqrt2\alpha}{\sigma}
   e^{-\theta kw^2/m-\theta b^2/2-\gamma w},\qquad
 g^{-1}\le24 E_*(w,b),\qquad
 E_*(w,b)=e^{(\theta k/m+1/16)w^2+\theta b^2/2}.
\]
We used $c\le.5$, $\alpha>.12$, $0<\gamma<.31$, and
$\gamma w\le w^2/16+4\gamma^2$.
For the test parameters of Section~\ref{at:L:4}, \eqref{L:eq:uv} gives
\begin{equation*}
 V^2+U^2\le R_*(w,b)=[(1.1+.50|w|+.10b)b]^2
     +[2.1(|w|+1.2)]^2+[2+.50|w|+.30b]^2 .
\end{equation*}
Indeed use the squared norms of the coefficients of $(v,d')$ for
$V$ and the triangle inequality for $U$.
Taking $U_+=\max(0,U)$, the line bound is at most $4R_*/g$
by $\chi\ge .14$ in \eqref{L:eq:first} and
$\Psi(y,a)\le y^2/(4a)$ in \eqref{L:eq:psi}.
Here permutation averaging is unnecessary.
For $w<-3$ we have $T_e>4.8$ since $\sqrt2\cdot3 k/m>4.8$.
In this region the better bound $.0001R_*/g$ follows directly
by applying $(x-b_0)_+\le x^2/(4b_0)$ to both signs with
$b_0=gH_\theta(u)\ge g$, using
$\int_{4.8}^\infty (1+u^2)\phi(u)\dd u<.0001$.
Accordingly a common bound on the exterior contribution to $I_e$ is
\[
 B_{\rm ext}=24\E E_* R_*
 \left[4(\one_{b>8}+\one_{|w|>5})+.0001\one_{|w|>3}\right].
\]
For \eqref{L:eq:init} use the two exterior coefficients
\[
 (A_{\rm ext},D_{\rm ext})
 =\E E_* (b^2,4w^2)
    (\one_{b>8}+\one_{|w|>5}+\one_{|w|>3}).
\]
These follow by dropping the positive-part factor, using $\mu_0>1$
and $2k/m\le4$. The function \texttt{exterior} in
\texttt{cert/tails.py} expands the three squares and integrates
monomials by independence, using for $X\sim\chi_j$, $\ell\ge0$, $t<1$
\[
 \E X^\ell e^{tX^2/2}\one_{X>x}
  =\frac{2^{\ell/2}\Gamma((j+\ell)/2,(1-t)x^2/2)}
  {\Gamma(j/2)(1-t)^{(j+\ell)/2}} .
\]

\paragraph{Rectangle sums}\label{at:L:5.2}
Sections~\ref{at:L:A}--\ref{at:L:C} give the derivative and angular distributions with
their directed algorithms. Divide $w,b$ at mesh $.01,.02$.
Table entries in \texttt{certify\_g.py} give lower bounds for
$G_e'(0)$ on each rectangle. Multiply these by $1-c$ for $g$.
Use the angular bins $[j/H,(j+1)/H]$ with $H=100$ when $k=5$
and $H=400$ otherwise.
For $k=5$ use actual bin probability upper bounds.
For $k\ge6$, $\beta=0$ and the only angle dependence left is a
nonincreasing function of $z$ in \eqref{L:eq:first} and \eqref{L:eq:init}.
Use the stochastically smaller angular variable of Section~\ref{at:L:B}.

We specify the outward bounds in the rectangle sum, suppressing rounding
credits detailed in Section~\ref{at:L:C}. The programs \texttt{edge.cpp} for
$k=5$ and \texttt{fine.cpp} for $k\ge6$ perform these operations.
For a $w$-bin $[w_-,w_+]$, $b$-bin $[b_-,b_+]$, use
\[
 T_{\min}=\sqrt2(b_-j/H-kw_+/m)_+,\qquad
 H_1(T_e)\ge x(1-x^2/6+x^4/40-x^6/336),
 \quad x=\min(T_{\min},1.6).
\]
The last inequality follows from the cubic Taylor lower bound for
$e^{-t}$ and monotonicity. In $d_d,d_p$, and the squares of $A$,
take the largest endpoint square. Use $b_+$ and these bounds for
$x_u$ and for the denominator in \eqref{L:eq:init}.
For $p_v$ take the same upper bounds on the square terms. For
the cross term $2\beta A b^3 (b^{-3}\sum Y_\ell^3)$, maximize the
product within the separate intervals for $A,b^3$ and
$b^{-3}\sum Y_\ell^3$, taking the upper endpoint $(j+1)/H$ in
the increasing angular formula in Section~\ref{at:L:4}.
All normal and radial masses are bounded upwards.

Partition $[-1,1]$ for $y_e$ into intervals $[a,b']$ of length $1/I_0$,
$I_0=80$. Set $d_0=\max(0,a,-b')$, $L=1-d_0^2$.
In \eqref{L:eq:U} maximize the first product over endpoints of both
intervals, use the endpoint maximum for $(a_0+p_0)^2$, $b_+$
for the radius, and $\sqrt L$ for $\sqrt{1-y_e^2}$.
Truncate the resulting upper bound at zero from below.
In \eqref{L:eq:first} also use $\sqrt L$ in the denominator.
These substitutions are monotone in the indicated direction.
For each $w,b$ bin the remaining angular sum has the form
$\sum_j a_j(1-L_0'v_j)_+^2$, for increasing lower bounds
$v_j$ on $H_1(T_e)$ and a common nonnegative lower multiplier $L_0'$.
The code uses prefix sums of $a_j,a_jv_j,a_jv_j^2$ to evaluate it.
The angle-independent term \eqref{L:eq:psi} is counted once with
the normal and radial masses.

The output consists of two bounds $A_0',D_0'$ for the coefficients of
$|v|^2,(d')^2$ in \eqref{L:eq:init} on the rectangle and three bounds
$A_j',D_j',C_j'$ per interval of $y_e$ for
\eqref{L:eq:first}--\eqref{L:eq:psi}. Thus
\[
 I_e\le A_j'|v|^2+D_j'(d')^2+C_j'+B_{\rm ext}.
\]
First, the preliminary estimate and \eqref{L:eq:edge} imply $N<N_*$
as soon as
\begin{equation}\label{L:eq:pre}
 D_0<\alpha q\left[N_*-\frac q2
 \max\{n(A_0'+A_{\rm ext}),\ (k/2)(D_0'+D_{\rm ext})\}\right].
\end{equation}
This condition is checked independently of $I_e$ and justifies
using $N\le N_*$ in its calculation.

\subparagraph*{Summing over edges.}
The file \texttt{cert/verify.py} stores five rational numbers
$\pi_0,\pi_1,\pi_2,\pi_v,\pi_d$ per $k$, with $\pi_2\ge0$.
For each $y_e$ interval $[a,b']$, it checks exactly
\[
 \pi_0+\pi_1 y+\pi_2 d_0^2+\pi_v x+\pi_d z
   \ge A_j'x+D_j'z+C_j'
\]
at both endpoints $y$ and $(x,z)=(0,0),(L,0),(0,L)$.
By affinity in each variable this holds at
$(y,x,z)=(y_e,|v|^2,(d')^2)$, since \eqref{L:eq:edge}
implies $x+z\le L$. Increase $d_0^2$ to $y_e^2$ and sum
over edges. The right bracket in \eqref{L:eq:field} is bounded by
$\rho-1$ where
\begin{equation}\label{L:eq:dual}
 \rho=\binom{k}{2}(\pi_0+B_{\rm ext})+
 \max\left\{P_O+\frac{n\pi_2}{2(m-1)}+n\pi_v,\
 P_R+\frac{k\pi_2}4+\frac{k\pi_d}2\right\}.
\end{equation}
The checks \eqref{L:eq:pre}, $\rho<1$ and \eqref{L:eq:high} all pass
in \texttt{cert/verify.py}. This proves \eqref{L:eq:low} and completes
the proof of Theorem~\ref{L:thm}.

\subsubsection{Reproducing the finite checks}\label{at:L:6}
Run \texttt{bash check.sh} in \path{endpoints/prior/local_radii}
with assertions enabled. It regenerates the eight line checks and the
Gram and tail bounds, then the derivative and angular tables.
Finally it runs the C++17 edge sums with contraction and reassociation
disabled and checks the rational and interval bounds in
\texttt{verify.py}. See Section~\ref{at:L:C} for the arithmetic assumptions.
The moments $\mu,\nu$ used throughout are evaluated with Arb by
integrating $kx^j\phi(x)\Phi(x)^n$ over $[-16,16]$ for $j=1,2$,
adding $10^{-40}$ absolute error for the omitted tails by one
integration by parts. All other one-dimensional quadratures apart
from the derivative tables likewise use Arb's validated complex
integration on real intervals, with analytic integrands on each piece.
The C++ branch-and-bound and the C++ edge sums have separate
rounding arguments. Decimal diagnostics report ordinary approximations
only. The comparisons use interval, exact rational, or explicitly
outward-corrected values throughout.

\subsubsection{Derivative bounds on the edge rectangles}\label{at:L:A}
\subparagraph*{An exact lower envelope for the normal derivative.}
Keep the coordinates of Section~\ref{at:L:4}. For $a=r/\sigma$ and $G=G_e$,
holding $w,Y$ fixed, we claim
\[
 \frac{\partial G}{\partial u}(0)\ge
 \sqrt2\,a n\int_{\mathbb R}
 \phi(t)\,[\phi(t)+t\Phi(t)]\,
 \Phi(t-A-(m-1)B)\Phi(t-A+B)^{m-1}\,dt,
\]
where $A=akw/m$ and $B=ab/\sqrt{m(m-1)}$.
The right hand side is sharp given $w,b$ and is nonincreasing in both.
Indeed noise-conditioned winning probabilities are the probabilities
of winning with independent standard normal scores translated by $-aX$.
Condition on the winning value $z$. Writing $\lambda=\phi/\Phi$, their
difference is the integral of
$(\lambda(z+aX_j)-\lambda(z+aX_i))\prod_l\Phi(z+aX_l)$.
Differentiation at $u=0$, followed by $t=z+aw$, gives the formula with
the last two factors replaced by $\prod_{l\ne i,j}\Phi(t-A+aY_l)$.
Differentiation is justified by Gaussian tails, for instance by
differentiating the original product of one density and $k-1$ cdf
factors. For $F(y)=\log\Phi(t-A+ay)$, $F^{(3)}\ge0$ by Section~\ref{at:B:2}, since $(\log\Phi)'=\lambda$ and $\lambda'=-\lambda V$ is increasing.
Since $\sum_l Y_l=0$, each $Y_l\ge L=-b\sqrt{(m-1)/m}$ by
Cauchy--Schwarz. With $H=b/\sqrt{m(m-1)}$, the quadratic interpolant
to $F$ at $L,H,H$ (derivative at $H$) lies below $F$ on $[L,\infty)$
by the sign of the Hermite interpolation remainder. Its sum depends
only on $\sum Y_l,\sum Y_l^2$, so it equals $F(L)+(m-1)F(H)$.
The case $b=0$ follows immediately. The minimizing configuration
therefore has one entry $L$ and $m-1$ entries $H$.
Monotonicity in $w$ is immediate and monotonicity in $b$ follows by
differentiation, using that $\lambda$ decreases.

\subparagraph*{Verification of derivative tables.}
The script \texttt{certify\_g.py} evaluates this lower envelope at
the upper endpoints of the rectangles
$[(i-300)/100,(i-299)/100]\times[j/50,(j+1)/50]$ for
$0\le i<800$, $0\le j<400$, with $5\le k\le17$.
Here are error bounds for its quadrature. Denote the integrand,
including the prefactor, by $g$. By integrating the Gaussian density
on a horizontal line,
$|\Phi(t+iy)|\le e^{y^2/2}\Phi(t)$ for real $t,y$.
Consequently on each line $|y|=2$ the integral of $|g(t+iy)|$
is bounded by $8e^{2k}$ since $\sqrt2 a n<2$ and
$\int\phi(t)(\phi(t)+|t|+2)\,dt<4$. The function $g$ is Schwartz
on the real line. Shifting the Fourier integrals to these lines
and applying Poisson summation bounds the infinite trapezoidal-rule
error at spacing $1/8$ by
$16 e^{2k}/(e^{32\pi}-1)<10^{-24}$. All real summands are nonnegative,
so discarding the nodes outside $[-12,12]$ preserves a lower bound
up to this error.

Ball arithmetic rounds each node weight (including both density
terms and the mesh size) down to a nonnegative multiple of
$1/S$, $S=2^{31}$. The two shifted cdf arguments are rounded
down to the grid of spacing $1/(5000\cdot 10^6)$, then lower
bounds for the cdf are obtained by linearly interpolating downward
rounded values on the coarser grid of step $1/5000$.
The interpolation error is at most $1/(32\cdot5000^2)<3/S$
because $|\Phi''|<1/4$. Three units are therefore subtracted and
negative results replaced by zero. To the left of $-10$ use zero
and to the right of $10$ use the lower bound at $10$.
Dyadic products use integer multiplication followed by truncation.
The largest products are bounded by $S^2$ or $10^6 S$ and the sum
of the rounded weights is checked to be less than $S$ in integer units,
so unsigned 64-bit operations suffice. Finally subtract $1/S$
to cover the trapezoidal-rule error. Division by $S$ gives exact
binary floating-point output.

\subsubsection{Angular probabilities}\label{at:L:B}

With $V=Y/b$ uniform on the centered sphere as in Section~\ref{at:L:5},
let $F_m$ be the cdf of $\sqrt{m/(m-1)}\max_l V_l$, supported in $[0,1]$.
For $m=3$ the three directions are separated by $2\pi/3$, so
$F_3(t)=(1-3\arccos(t)/\pi)_+$ for $0\le t\le1$.
For $m\ge4$ condition on the first coordinate
$z=V_1\sqrt{m/(m-1)}$. The others are
$-V_1/(m-1)+\sqrt{1-z^2}\,V'_l$ with $V'$ uniform on the analogous
sphere for $m-1$ coordinates. The density of $z$ on $[-1,1]$ is
\[
 f_m(z)=\frac{\Gamma((m-1)/2)}{\sqrt{\pi}\Gamma((m-2)/2)}
        (1-z^2)^{(m-4)/2}.
\]
Summing over the winning coordinates gives
\[
 F_m(t)=m\int_0^t f_m(z)
 F_{m-1}\left(\sqrt{\frac{m}{m-2}}\frac{z}{\sqrt{1-z^2}}\right)dz.
\]

The script \texttt{twoangular.py} encloses this recursion on a uniform
grid of denominator $500000$ for $k=5$. The script \texttt{fresh.py}
uses denominator $250000$ for $k\ge6$. The density decreases and the distribution
factor increases. Use the left density and right distribution factor
for an upper bound and the opposite endpoints for a lower bound, rounding
the transformed argument outwards by integer square roots.
Cdf bounds and weights in the recursion are rounded outwards on the grid
of denominator $2^{46}$. To enclose masses of bins for $\max_l V_l$
apply the previous bounds at the bin endpoints multiplied by
$\sqrt{m/(m-1)}$, rounding grid indices outwards. Subtract the lower
bound at the left from the upper bound at the right. This gives the array
\texttt{p}. For nonnegative decreasing tests there is also an exact
probability vector on the lower bin endpoints giving an upper bound on
expectation. Use first differences of the upper cdf bounds at successive
endpoints, with the cdf values set to zero and one at the extremes.
The corresponding random variable is stochastically smaller since its cdf
dominates the true cdf throughout every bin. This gives the array
\texttt{a}. The independent $w,b$ bin masses use ball evaluation of
normal and chi-square probabilities, checking every proposed upper
bound directly.

\subsubsection{Rounding for the normal-line sums}\label{at:L:C}
The implementations \texttt{edge.cpp} and \texttt{fine.cpp} differ
only in the angular grid. Use IEEE 754 binary64, rounding to nearest,
with correctly rounded square root and decimal conversion, no
reassociation or fast-math, and assertions enabled. The ranges used
here are $5\le k\le15$, $40\le I\le120$, $.005\le N\le.10$,
$.04\le c\le.5$, $0\le\lambda\le.35$, $0\le\beta\le.10$,
$0\le\tau\le1.2$, $.7\le l,h\le1.1$ and $.03\le q\le.22$.
Only $\beta=0$ uses angular grid size $H=400$.
The four arrays of binary64 inputs are exact dyadics.
The arrays $W,R,P$ are nonnegative with sums below $1.1$ each.
Here the letters refer to the corresponding program variables.
All final printed upper bounds are below $100$.

Let $\epsilon=10^{-10}$, $u_*=2^{-53}$ and
$\gamma_d=d u_* /(1-d u_*)$. We use the usual product error bound
$\gamma_d$ for at most $d$ rounding factors, also allowing their
reciprocals. For a sum or difference expand the arithmetic into
signed monomials and charge $\gamma_d$ times the sum of their
absolute values, counting each repeated occurrence of a rounded
factor. Square roots of nonnegative products need at most the
errors already assigned to the product and one further rounding.
We retain the offsets from earlier steps as computed dyadics
when bounding the subsequent steps.

\emph{Panel quantities.}
Write $A_*=\max(|A_0|,|A_1|)$.
For the bin endpoints $w,t$ and $y,s$ one has
$|w|,|t|\le5$ and $0\le y\le s\le8$.
For $A_0,A_1$ the absolute sum of the defining terms is below
$3.52$ and a path uses at most 12 rounding factors, so the absolute
errors are below $5\cdot10^{-15}$. The analogous sums for
$a_0,a_1,t_p$ are below $3.4$ with at most 16 factors.
The panel endpoints for the auxiliary interval in $[-1,1]$ have
absolute errors below $2u_*$. The square root defining
\texttt{g.L} before correction is at least
$\sqrt{1-(119/120)^2}>.12$. Hence its error is below $10^{-13}$.
The squares defining $d_p$ and $d_d$ have errors at most
$\gamma_{24}\cdot160$, using
$(10/3)\cdot1.1^2(5+1.2)^2<160$.
The added offsets bound all three quantities upwards.

The square root defining \texttt{hw} is a Euclidean norm, so
perturbations in its entries with absolute sizes at most
$4\cdot10^{-14}$ give error below $10^{-13}$ including evaluation
of the norm. For \texttt{xu} the nonnegative inputs
$A=sA_*$, $B=\beta s^2$ and $D=d_p$ enter as
$\sqrt{A^2+2AB+e B^2+D}$ with $e=(m-2)/m\in[1/3,1]$.
The partial derivatives in $A,B$ are bounded by $\sqrt3,1$.
The input errors in $A,B$ are below $10^{-13}$, using also
$\sqrt{\mathrm{fl}(A_*^2)}$ rounded to nearest.
Since the sum under the root is nonnegative term by term, the
remaining multiplication, division and root errors cost at most
$\gamma_{24}\cdot50$. The calculation for \texttt{x0} is
the norm with entries $s,\sqrt{d_d}$. These estimates and the
product formulas for $U$ give errors below $10^{-12}$ before
the final $\epsilon$ credits in \texttt{xu}, \texttt{x0} and $U$.
Taking maxima never enlarges the largest absolute error of the
entries.

For $H=100$, the auxiliary function \texttt{third} uses an argument
$z\in[.01,1]$. Its two formulas have absolute term sums below $26$
and errors below $26\gamma_{10}$. The branch in \texttt{zz} bounds
the maximum of $A b$ for $A_0\le A\le A_1$ and $-1\le b\le g$,
where $g$ denotes that auxiliary function. Indeed negative $A$ cost
at most $-A_0$, and positive $A$ cost at most $A g$.
This works directly with the computed endpoints as well, allowing
for their errors. More explicitly one may clip the true $A$ into
the interval with the two computed endpoints, which remain ordered
by monotonicity, and clip the true $b$ downwards to the computed
$g$ if needed. If numerical error puts $g$ below $-1$, for a
nonempty bin replace this clipping argument by using $-1$ and
charging an additional $3.52\cdot26\gamma_{10}$ to the product.
Together with the multiplication error the possible downward error
in \texttt{zz} is below $5\cdot10^{-13}$.
Thus before correction the downward error in \texttt{pv} is
bounded by
\[
 .2\cdot8^3\cdot5\cdot10^{-13}
 +\gamma_{24}\big(64\cdot3.52^2+.2\cdot8^3\cdot3.52\cdot26+41\big)
 <8.1\cdot10^{-11},
\]
where the last term accounts for the remaining factors and sums,
including the perturbations in $s^2 A_*^2$ and $\beta^2 s^4 e$.
This leaves room for rounding in the final addition of $\epsilon$.
For $H=400$ the terms involving \texttt{zz} and $e$ vanish.

The subtractions in $\mu,b,T$ have uncorrected errors below
$25\gamma_{16}$. The degree-seven expression for the threshold
$v$ on $[0,1.6]$ has absolute term sum below $3$ and error
below $3\gamma_{24}$. It increases there, since its derivative is
$1-z/2+z^2/8-z^3/48$ with $z\in[0,2.56]$, decreasing to a positive
value. Thus the corrected quantities are lower bounds.
The program checks $b>.002$, so $U<10$ implies $Y$ before
correction is below $501$ and has rounding error below
$501\gamma_6$. Therefore the corrected $Y$ is an upper bound,
and $D=b(1-\min(Y,k_0))-\epsilon$ is a positive lower bound
after rounding. In particular $D>.00027$.
In the expression for $L$ the relative reduction by
$\epsilon$ covers the at most eight rounding factors in division
and multiplication. Its final subtraction and truncation preserve
the lower bound. The correction in \texttt{Ainit} covers the
division error when the ratio lies below two, and for larger
ratios the term vanishes.

\emph{Prefix sums.}
For the stored nonnegative $L,v_z$ the desired sum has terms
$a_z(1-Lv_z)_+^2$ with $a_z=P_z\,p_v/(m-1)$ or
$a_z=P_z\,d_p$. In the two multipliers use the upward corrected
dyadics. By monotonicity of the $v_z$, the binary search selects
an initial segment on which $Lv_z\le1+2u_*$. In exact arithmetic
on the stored dyadics an omitted term can contribute at most
$4u_*^2a_z$, and a retained term with $Lv_z>1$ can only increase
the upper bound. For each of the three moments in \texttt{Coef},
rounding the terms, summing and evaluating the quadratic has at
most $H+15$ factors along any path. Its total absolute error is
therefore bounded by
\[
 \gamma_{H+15}\sum_{\rm retained}a_z(1+Lv_z)^2
 <4.01\,\gamma_{H+15}\sum_z a_z.
\]
For $H=100$ the sum of the $a_z$ is below $5700$, by
$A_*\le3.52$, $|\texttt{zz}|\le3.52\cdot26$,
$s\le8$, $d_p\le160$ and $\sum P_z<1.1$.
For $H=400$ the same sum is below $450$ by $\beta=0$.
In both cases the total error is below $4\cdot10^{-10}$.
The maximum with zero and the added $10^{-9}$ in
\texttt{Coef::val} therefore suffice even for severe cancellation.

\emph{Final sums.}
For the function \texttt{psi} the two branches agree at $Y=2k_0$
or $Y=2\cdot.92$, respectively. For a positive divisor $b'$ equal
to either constant, if rounding in $b'$ switches the branch,
$|Y-2b'|<10^{-14}$ and the discrepancy between
$Y^2/(4b')$ and $Y-b'$ is $(Y-2b')^2/(4b')$.
In the linear branch $Y\le2.01$ so the absolute error due
to subtraction and conversion is below $10^{-14}$.
In the other branch use a relative error of $\gamma_8$.
Consequently the extra $10^{-12}$ inside the sum for the third
output covers all absolute errors in the three \texttt{psi}
terms. The remaining operations, including the tail estimate,
are positive sums, products and divisions, with $b+2\epsilon$
covering the earlier reduction in the coefficient $b$.
For \texttt{Ainit}, at most $400$ terms bounded in sum by $1.1$
up to roundoff are covered by the added $\epsilon$.
Across the final positive sums there are at most $320000$ additions.
The relative allowance $\gamma_{321000}$ accounts also for all
remaining prefactors and for the relative errors above.
Since the reported values are at most $100$, the total absolute
loss is below $100\gamma_{321000}/(1-\gamma_{321000})<4\cdot10^{-9}$.
The last $10^{-8}$ covers this and rounding to twelve decimal places.
Underflow, if encountered in a vanishing term, adds less than
$10^{-200}$ to these bounds since there are fewer than $10^{12}$
operations and all nonconstant divisors have magnitude above
$10^{-7}$, with fewer than ten such divisions on any product path.

\Needspace{9\baselineskip}
\subsection{A sharper odd tail for five labels}\label{sec:A}

Use Section~\ref{sec:L} with $k=5$, $r=1/4$ and $\sigma=\sqrt{1-r^2}$.
We estimate the odd tail from degree five directly, keeping the
first-level gain in the mixed cubic estimate.

\begin{theorem}
For $h=f-C$ and $\Lambda=r^{-1}\langle h,T_{-r}C\rangle$,
\[
 \sum_{j\ge 5,\ j\ {\rm odd}} r^{j-1} E_j(h) \le .084\cdot 2\Lambda .
\]
\end{theorem}

\subsubsection{A one-dimensional cost}\label{at:A:1}
For $X_i\ge X_j$ the edge estimate in Section~\ref{at:L:1} reads
\begin{equation}\label{A:jen}
 r^{-1}T_{-r}(C_j-C_i)(X)\ge\frac{\alpha}{\sigma}(X_i-X_j)
 e^{-|X|^2/30-\gamma(X_i+X_j)/2}.
\end{equation}
In the single-cell coordinates of Section~\ref{at:L:2}, write
$y=s X_i$, $s=\sqrt{5/4}$, $Y_j=X_j+X_i/4$ for $j\ne i$.
Then $y$ is standard normal, independent of $Y$ in its centered
three-space. Let $R=|Y|$, $t=\max Y_j/s\le\sqrt{3/5}\,R$.
Since $C_i=\mathbf1_{y>t}$, $|h_i|\le1$ and $(t-y)h_i\ge0$.
For fixed other coordinates put
\[
 W(y)=e^{-y^2/30-\lambda y},\qquad
 D_i=e^{-\eta t}\int |h_i(y)|\,|t-y|W(y)\phi(y)\dd y .
\]
The cell cost obtained there from \eqref{A:jen} satisfies
\begin{equation}\label{A:sumd}
 \frac{\alpha s}{\sigma}\sum_i\EE[e^{-R^2/30}D_i]\le2\Lambda .
\end{equation}
Here $\theta=1/15$, $\lambda=3\gamma/(8s)$ and $\eta=\gamma s/2$.
The moment quadrature of Section~\ref{at:L:6} in \texttt{hcheck.py}
gives $\alpha>.29074$, $.09928<\lambda<.09930$, $\eta<.166$.

\subsubsection{The line estimate}\label{at:A:2}
Let $H_p$ denote the normalized probabilists' Hermite polynomial,
$w_p=\int h_i H_p\phi\dd y$. Use
\[
 (b_0,\ldots,b_5)=(1,1.10,1.22,1.40,1.59,1.95),\qquad
 b_{p+2}=16b_p\quad(p\ge4).
\]
The profile we use is
\[
 F(t)=\min(4.95,\max(2.4,1.70+1.045t)) e^{.011(t^2-64)_+}.
\]
We verify
\begin{equation}\label{A:line}
 \sum_{p\ge0} w_p^2/b_p \le F(t)D_i.
\end{equation}
Write $V(y)=(H_p(y)/\sqrt{b_p})_{p\ge0}$, $K(y)=\norm{V(y)}^2$.
Since $b_p^{-1}\le1024r^p$, Mehler's formula gives
$K(y)\le1060e^{y^2/5}$. A subset of the line can always be charged
by Cauchy--Schwarz with coefficient
$\int K(y)\phi(y)/(W(y)|t-y|)\dd y$ on that subset relative to its
part of $e^{\eta t}D_i$. Coefficients for disjoint subsets add, by
another Cauchy--Schwarz inequality.
On $|y|\ge12$, $K\phi/W\le425e^{-.258y^2}$, whose integral is
less than $10^{-13}$ there by the Gaussian tail inequality.

For $t\ge8$ charge $|y-t|\ge .1$ by
\[
 \int \frac{K(y)\phi(y)}{W(y)\max(.1,8-y)}\dd y < 1.251.
\]
The verification in \texttt{far()} uses panels of width $.01$ on
$[-12,12]$, with the polynomial and Mehler bounds below. On
$|y-t|<.1$ use $\int_0^a xg(x)\dd x\ge(\int_0^a g)^2/2$
for $0\le g\le1$ on each side. The coefficient is at most
\[
 \frac{4\sup_{|y-t|\le.1}\phi(y)^2K(y)}
      {\inf_{|y-t|\le.1}W(y)\phi(y)}
 \le \frac{4240}{\sqrt{2\pi}}
 e^{-.8(t-.1)^2+(8/15)(t+.1)^2+.1(t+.1)} < .002.
\]
The exponent is decreasing on this ray and
$1.253e^{.166t}\le F(t)$ there.

For $0\le t\le8$, the region $|y-t|\ge20$ can be charged with
coefficient $10^{-13}$. Elsewhere use $x=|y-t|$, $y=t+\epsilon x$,
$\epsilon=\pm1$. Use $J=160$, $h=1/J$, and panels of length $h$
both for $t$ and for $x$. If $t$ is in panel $i$ starting at $ih$,
write $u$ for the first thirteen components of $V(ih)$ normalized
as a unit vector and extended by zeros. For the integrated vector
$v=\int h_i V\phi\dd y$ on this region, maximizing the inner product
with $v$ among unit vectors making angle $\psi$ with $u$ gives
$\cos\psi\,\langle v,u\rangle+\sin\psi\,\norm{v-\langle v,u\rangle u}$.
Taking $\psi=j\pi/20$ for $0\le j\le20$ attains at least
$\norm v\cos(\pi/40)$.

For each such angle let $y_0$ be the center of the panel range
of $y$ and $d=\langle V(y_0),u\rangle$. Projecting onto $u$ and
its orthogonal complement bounds the signed integrand, before
multiplication by $|h_i|$, by
\[
 A=\phi(y_0)\left[-\epsilon\cos\psi\,d
   +\sin\psi\sqrt{K(y_0)-d^2}\right]
   +h\sup_{|y-y_0|\le h}\norm{(\phi V)'(y)}.
\]
Use $B=\inf_{|y-y_0|\le h}\phi(y) W(y)$ or a lower bound.
Both $A$ and $B$ can be bounded with univariate tables.
Hermite bounds on a panel of radius $h$ about $y_0$ are obtained
recursively as $U_0=1,\ U_p=|H_p(y_0)|+h\sqrt p\,U_{p-1}$.
Use $P=30$ terms, and bound the tail in $K$ by
$1024\,2^{-P}M(y)$ where $M(y)=e^{y^2/3}/\sqrt{3/4}$.
For the derivative use
\[
 \norm{(\phi V)'(y)}^2/\phi(y)^2=\sum_{p\ge0}(p+1)H_{p+1}(y)^2/b_p .
\]
Here the corresponding tail is bounded by
$1024\,2^{-P}2(P+1)M(y)$ by Mehler at parameter $1/2$.

To bound the square of the positive part of a scalar integral $a$
divided by the cost $b$ on this region before multiplying by
$e^{-\eta t}$, use
\[
 \frac{(a_+)^2}b=\sup_{m\ge0}4m(a-mb)
 \le \sup_{m\ge0}\sum_{\epsilon,\,{\rm panels}}
       \int 4m(A-mBx)_+\dd x .
\]
If $b=0$ the result is immediate. It suffices to sample $m$ on
the geometric grid starting at $1/16$ with ratio $9/8$ and $1700$
points. An interior optimizer of the left-hand quadratic is within
relative error $1/17$ of a sample, giving a factor $289/288$.
An optimizer below the first sample yields at most $1/4$ by Bessel's
inequality, since $b_p\ge1$, which suffices even after restoring the
factor $e^{.166t}$ and the angular loss. Beyond the last sample all
panels contribute zero except the first one on either side, where
the upper bounds are constant. These conditions are checked by code.
On the first panel integrate exactly to
$\min(h,A_+/(mB))$. On other panels use trapezoidal upper bounds
by convexity. Each endpoint contributes until $m>A/(Bx)$, so all
samples can be evaluated together by reverse summation of the
nonnegative $A$ and $Bx$ in separate arrays.

\subparagraph*{Rounding details.}
In \path{endpoints/prior/local_radii/}, run \texttt{bash addendum/verify.sh}
with Python, python-flint and a C++17 compiler
using binary64, nearest rounding, no contraction or fast math.
Arb interval endpoints are rounded outward with relative padding
$10^{-13}$ in \texttt{htab.py}, at 96 bits.
In the signed dot product and trigonometric factors the code uses
midpoint values rounded to binary64. The $13$-term dot product has
absolute error at most $10^{-13}\sqrt{K_{\rm up}}$ by Cauchy--Schwarz,
including input errors, since all operations here are sums of
products with one unit vector. Here $K_{\rm up}$ is the table upper
bound. Inputs to the dot product are generated by the Hermite
recurrence through degree $12$ at $|y|\le28$ and the normalization
has denominator at least one. Equivalently the input error bounds
can be checked directly with the Arb radii as in \texttt{htab.py}.
Increasing $K_{\rm up}$ by the factor $1+10^{-10}$ before subtracting
the square covers the dot product error, including rounding in
that subtraction. The square root and subsequent products use
absolute padding $10^{-9}\phi\sqrt{K_{\rm up}}$ and a final factor
$1+10^{-8}$ on positive results. These cover errors of at most
$10^{-12}\phi\sqrt{K_{\rm up}}$ on the signed terms and at most
$10^{-13}$ relative error on the derivative term.

The cost is reduced by the factor $1-10^{-8}$. Endpoint inclusion
uses a ratio increased by $10^{-10}$ in relative terms. It therefore
includes all positive terms. If a negative term is included by the
padding, its magnitude is below $2\cdot10^{-10}$ times the positive
summand $A$. Each reverse sum uses fewer than $16000$ additions,
hence has relative error below $2\cdot10^{-12}$ before subtraction.
Increasing the positive sum and decreasing the negative one by
$10^{-9}$ in relative terms therefore bounds the positive part
after subtraction, including any excess endpoints. The first-panel
formula has a subtraction of at most half the positive term.
Its relative roundoff is below $10^{-12}$. The sample ratio differs
from $9/8$ by less than $10^{-15}$. These errors and the evaluation
of $F$ are covered by the final factor $1.000001$. All computations
are well inside the exponent range, with $|y|\le28$ and $m<10^{87}$,
and a final additive $10^{-8}$ covers the exterior and tiny terms.
The maximum computed ratio to the lower-endpoint $F$ is below $.9992$.
This establishes \eqref{A:line}.

\subsubsection{Lifting to arbitrary dimension}\label{at:A:3}
Put $m(R)=e^{\theta R^2/2}F(\sqrt{3/5}\,R)$.
The dual characterization of the norm and \eqref{A:line} give
\begin{align*}
 \left(\EE\sum_p w_p\sum_{j\ge0}r^j P_{p,j}\right)^2
 &\le \EE[e^{-\theta R^2/2}D_i]\,
   \sum_p b_p\EE\left[m(R)\left(\sum_{j\ge0}r^jP_{p,j}\right)^2\right].
\end{align*}
Here $P_{p,j}$ is any pure Hermite polynomial of degree $5+2j-p$
on all coordinates other than $y$, zero for negative degrees.
It suffices to use finite families. By orthogonality, the supremum
of the left side subject to $\sum_{p,j}\EE P_{p,j}^2\le1$ is
$\sum_j r^{2j} E_{5+2j}(h_i)$. For $p>5$ shift $j$ by one and
decrease $p$ by two, preserving the weighted expression since
$b_{p}r^2=b_{p-2}$. Thus it suffices to bound six operator norms
for $p=0,\ldots,5$.

Fix $d=5-p$. To bound the squared operator norm of
$(P_j)\mapsto\sum_{j\ge0}r^jP_j$ into $L^2(m)$,
split at $j=9$ and add the two squared norm bounds using
Cauchy--Schwarz. Expand in the auxiliary Hermite basis, whose
orthogonality is unchanged by $m$. For a pure polynomial of
degree $D$ the norm ratio with weight $m$ is bounded by
\[
 u^{-D}\,4.95\,(1-u^2)^{-3/2}
 \left(1-\theta-.011\cdot 6/5-2u/(1+u)\right)^{-3/2}
\]
for $u=.68$. Indeed, its active degree is at most $D$ once a
fixed auxiliary Hermite function is chosen. Use the diagonal
Mehler kernel in the three active variables and integrate the
exponential upper bound on $m$. The tail $j\ge9$ therefore
contributes at most the preceding expression with $D=d$, multiplied
by $(r/u)^{18}/(1-(r/u)^2)$.

For the remaining terms expand in spherical harmonics of degree
$l$ in $Y$. Writing $q=R^2/2$, the radial orthonormal polynomials
relative to $q^{l+1/2}e^{-q}\dd q$ are
\[
 L_{l,a}(q)=\sum_{v=0}^a
 \frac{(-q)^v\sqrt{\Gamma(l+3/2+a)a!}}{\Gamma(l+3/2+v)(a-v)!v!}.
\]
These are the normalized generalized Laguerre polynomials.
Multiplying a homogeneous harmonic polynomial of degree $l$
by $L_{l,a}$ gives a pure Gaussian polynomial of degree $l+2a$,
by orthogonality to all smaller degrees. These exhaust the pure
degree by harmonic decomposition of homogeneous polynomials.

If a fixed auxiliary and spherical component starts at $j=0$,
its radial indices are $a+j$ with $l+2a\le d$. A squared norm
bound is the Frobenius norm of its Gram matrix
\[
 Q_{ij}=r^{i+j}\int_0^\infty
  L_{l,a+i}(q)L_{l,a+j}(q)m(\sqrt{2q})q^{l+1/2}e^{-q}\dd q,
 \qquad 0\le i,j\le8 .
\]
If the component starts later, use the sum for $1\le j\le8$ of
$r^{2j}$ times the maximum diagonal integral without the factors
$r^{2j}$, over radial indices $a'$ with $l+2a'\le d+2j$.
All components stay orthogonal for the weighted norm.
The function \texttt{radial()} computes the required moments using
upper incomplete gamma functions on the four pieces of the profile
and Arb arithmetic at 160 bits. For $p=0,\ldots,5$ the total
squared bounds times $b_p$ are respectively below
\[
 7.196,\quad 7.103,\quad 6.936,\quad 6.888,\quad 6.637,\quad 6.676.
\]
Finally multiply by $r^4\sigma/(\alpha s)$ and apply \eqref{A:sumd}.
The result is less than $.084$ as claimed.

\subsubsection{Improved five-cell localization}\label{at:A:4}
\begin{theorem}
For $k=5$ and all measurable fuzzy partitions,
if $D\le .001300$ then $S(f)\ge S(C)$. Equality in this range
forces the regular simplex partition in the polar coordinates
up to a null set.
\end{theorem}
\begin{proof}
Section~\ref{at:L:3} gives the mixed cubic estimate
\begin{equation}\label{A:joint}
 r^2(E_3+.8E_1)\le .345\cdot 2\Lambda .
\end{equation}
For $\Lambda>0$ combine \eqref{A:joint} with the tail theorem and
the trace bound of Section~\ref{at:L:2} to obtain
\[
 \frac{\delta^2/n+\sum_{j\ge3,\ j\ {\rm odd}}r^{j-1}E_j
           +.05 E_1}{2\Lambda}
 \le .345+.084+\frac{(J\cdot .001300^3)^{1/4}}{2n\alpha^2}
 < .45 .
\]
We used $.8r^2=.05$.
In Sections~\ref{at:L:4}--\ref{at:L:5}, use
\[
 N_*=.055,\qquad c=.45,\qquad q=.154,\qquad I_0=100
\]
and the same five test coefficients as for $k=5$ there.
The rational multipliers in order are
\[
 10^{-6}(3680,\ 24095,\ 42271,\ 160161,\ 219404).
\]
The preliminary bound for $D$ exceeds $.001300$, so $N<N_*$.
The low-degree factor $\rho$ is less than $1.05$.
These inequalities and the trace comparison are checked by
\texttt{radius5.py}. The modified right side in the low-degree
bound is consequently at most $.05N^2$. This is absorbed by the
term $.05 E_1$ retained above, because $E_1=N^2+\delta^2/n$.
Substitution in the agreement difference gives strict improvement
by the regular partition for $\Lambda>0$. The case $\Lambda=0$
already forces $f=C$ almost everywhere.
\end{proof}

Run the addendum after the checks of Section~\ref{at:L:6}, since
it reuses their matrices, derivative tables and edge data.

\Needspace{9\baselineskip}
\subsection{Common moment estimates and ten through fifteen labels}\label{sec:E}

\subsubsection{Statement and proof strategy}\label{at:E:1}
\begin{theorem}\label{E:th:main}
For $10\le k\le15$, $n=k-1$ and every fuzzy partition $f$
as in Theorem~\ref{intro:ssc}, $S_{-1/n}(f)\ge S_{-1/n}(C)$. Equality requires a
regular simplex partition up to orthogonal maps, unused coordinates,
permutations and null sets.
\end{theorem}
Write $\rho=-1/n$, $S=S_\rho$ and assume $S(f)\le S(C)$. Conditional moments first
control the masses and centroid lengths. Gaussian widths with
prescribed label probabilities then bound the distortion of the
centroid Gram matrix. In the resulting range we work in the polar
frame. The score lost by assigning weight away from the winner
pays for both the cubic projections and the cross terms.

We use Section~\ref{sec:B}, Part VI, and Mulgund's comparisons
\cite{product,max}. Sections~\ref{sec:F9} and \ref{sec:F8} use the same reductions
with new numerical checks. We give the common line and transfer
estimates in Sections~\ref{at:E:4}--\ref{at:E:6} and the scalar tests in Sections~\ref{at:E:7}--\ref{at:E:8}.
Section~\ref{at:E:9} describes the final checks for $10\le k\le15$.
Section~\ref{sec:R} gives the cut ratios and the reduction.

\subsubsection{Global comparison by a matrix of conditional moments}\label{at:E:2}
\label{E:sec:matrix-entry}
Write $E_j=\sum_i\|\Pi_j f_i\|_2^2$, with simplex values $A_j$.
Let $M_*=\max_i G_i$ for independent standard normals,
$\mu=\EE M_*$, $\nu=\EE M_*^2$, $p=n/k$, $m=\mu/\sqrt p$ and
$F=\mu^2/n$. Write $B_f$ for the matrix of rows $b_i^\top=\EE[f_i(X)X^\top]$.
Pad the centroid span to dimension $n$, and set
$B_X=\|X_{\rm span}\|^2$. Let $u_i$ be the unit direction of $b_i$,
arbitrary in the padded span if $b_i=0$ and regular if all vanish.
Sample $I$ given $X$ with probabilities $f_i(X)$. Put
\[
 x_i=u_i^\top X,\quad Y=x_I,\quad \widehat Y=\max_i x_i,\quad
 Y_*=(M_*-\overline G)/\sqrt p,\quad m_j=\EE Y_*^j .
\]
We have $Y\le\widehat Y\le_{\rm st}Y_*$ by maximum comparison and
$\widehat Y\ge0$ by centering. Here $m_1=m$, $m_2=(\nu-1/k)/p$.
Use the following notation also in Sections~\ref{sec:F9} and \ref{sec:F8}.
\begin{align*}
 r_i&=k\|b_i\|/m,\quad w_i=(r_i-1)/\sqrt k,\quad v=\|w\|^2,\quad
 z_i=k\EE f_i-1,\quad z=\|(z_i)_i\|,\\
 \xi&=1-E_1/F,\qquad \Delta=m-\EE Y=\tfrac m2(\xi+v),\qquad
 \sum_i(r_i-1)=-k\Delta/m\le0,\\
 X_0&=n^2\xi,\quad Y_0=2n^2(1-\sqrt{1-\xi}),\quad
 W=nw,\quad V_0=n^2v,\quad Z_i=nz_i/\mu .
\end{align*}
For $B_f\ne0$ let
\[
 P=I-\mathbf1\mathbf1^\top/k,\quad H_f=n B_fB_f^\top/E_1-P,
 \quad T_f=\|H_f\|_F^2,\quad e_f=\|\operatorname{diag}H_f\| .
\]
Use subscripts $g$ after localization and omit subscripts when clear.
In mixed products such as $\langle w,z\rangle$, $z$ denotes the vector.

\subparagraph*{Certified inequalities.}
For each row of the tables \texttt{low}, \texttt{basic},
\texttt{boot}, \texttt{shift}, \texttt{seed}, \texttt{nonlinear},
\texttt{rough}, \texttt{bridge}, \texttt{quad}, \texttt{wide} and \texttt{extra} in the conditional-moment certificate,
the corresponding comparison is
\begin{equation}\label{E:eq:kernel-profile}
 A X_0 + B\|Z\|^2-C\|W\|^2+2U\langle W,Z\rangle\le E
 \qquad\text{if }S_{-1/n}(f)\le S_{-1/n}(C_*).
\end{equation}
Here $C_*$ denotes the regular simplex. Each of the five coefficients
is given to absolute error less than $10^{-12}$. The last five tables require $|r_i-1|$ bounded by the column
\texttt{u} divided by $1000$. A positive \texttt{shift} column
also gives a stronger inequality for certain ranges of the
normalized centroid Gram matrix. We specify that correction below.

\paragraph{The matrix bound}\label{at:E:2.1}
Let $h_j=\mathrm{He}_j/\sqrt{j!}$, $h=(1,x,h_2(x))^\top$ and
$T(y)=\int_y^\infty h(x)\,d\gamma(x)$, with $\gamma$ the standard
Gaussian measure on the line. For each label take conditional moments
$T_i=\int h(x_i)f_i\,d\gamma(x_i)$ over the coordinate in direction
$u_i$, retaining all other variables. Let $T_{ij}=P_j T_i$
where $P_j$ is projection on degree $j$ in those remaining variables.
In particular the first component of $T_{i1}$ is zero by the choice
of $u_i$. We number components of triples from 0.

Set $\theta=.9$, $g=1-1/(\theta^2n^2)$, $N=n/g$, $J=1/(ng)$.
Use a symmetric $3\times 3$ matrix $K$ and $u_0>0$ with
\begin{align*}
 M_1&=K_{\{1,2\},\{1,2\}}-\operatorname{diag}(-N,1)\succeq0,\qquad
 M_2=K-\operatorname{diag}(-N,1,-J)\succeq0,\\
 K&\succeq\operatorname{diag}(1,-J,0),\qquad
 K\succeq\operatorname{diag}(u_0,0,0),\qquad
 h(x)^\top K h(y)\ge0\quad(x,y\in\RR).
\end{align*}
These are checked for each row.  For the last inequality the verifier
gives a positive definite Gram matrix of the polynomial on the
monomials $1,x,y,xy$.  Split the integral for $\EE T_i^\top K T_i$
along $x>y$ and use $f_i(x)f_i(y)\le f_i(y)$ in each fiber.
Thus
\begin{equation}\label{E:eq:matrix-triangle}
 \sum_{i,j}\EE T_{ij}^\top K T_{ij}
 \le \EE[2h(Y)^\top K T(Y)].
\end{equation}

Write
\begin{align*}
 c_2&=\frac{n(m_2-1)}{\sqrt2 k(n-1)},\quad
 B_i^*=c_2\left(h_2(x_i)-\frac{B_X-n}{n\sqrt2}\right),
 \quad\lambda_2=\sqrt2 n c_2,\\
 r_2&=\sqrt{2(n-1)},\quad r_4=\sqrt{8(n^2-1)},\quad
 R_i=(B_X-n+1-x_i^2)/r_2,\\
 M&=(1,m,(m_2-1)/\sqrt2)^\top,\qquad
 V=\frac1{r_2}\big(1-m_2,2m-m_3,(4m_2-1-m_4)/\sqrt2\big)^\top,\\
 C_2&=K-\operatorname{diag}(0,1,-J),\qquad
 W'=2KM/k,\qquad z'=2 C_2 V/(kr_2).
\end{align*}
The symbol $C_2$ here denotes a matrix. The identity for the
second degree in Part VI gives
\[
 n(E_2-A_2)=\lambda_2(\EE Y^2-m_2)
              +n\|\Pi_2 f-B^*\|_2^2 .
\]
To bound $E_3-N\|\Pi_2 f-B^*\|^2-J E_4$, group the terms by the
degree in the variables orthogonal to $u_i$. At degree one the
quadratic form on components $1,2$ is
$\operatorname{diag}(-N,1)$, dropping the nonpositive
fourth-degree term involving $h_3(x_i)$. This leaves the nonnegative
remainder with matrix $M_1$ in \eqref{E:eq:matrix-triangle}.
At degree three the form is $\operatorname{diag}(1,-J,0)$.
At degree two write $T_{i2}=(Q_i,L_i,D_i)^\top$ and
$D_i^*=V_0 R_i/k$. The form to be bounded is
\[
 L_i^2-JD_i^2-N(Q_i-D_i^*)^2.
\]
Its difference from the available upper bound $T_{i2}^\top K T_{i2}$
is exactly
\begin{equation}\label{E:eq:matrix-remainder}
 (T_{i2}-V R_i/k)^\top M_2(T_{i2}-V R_i/k)
 +2 R_i V^\top C_2 T_{i2}/k-R_i^2 V^\top C_2 V/k^2 .
\end{equation}
Indeed the two terms involving $N$ in the expansion of the square
give precisely the required translation in $Q_i$. At the simplex
$\sum_i\EE R_i T_{i2}=V$, since
$\EE[(B_X-n)Y_*^j]=j m_j$ by homogeneity. The last two terms
therefore contribute $V^\top C_2 V/k$ at the reference.
The calculation uses $\EE R_i^2=1$ and applies without change if
the ambient space has unused or auxiliary variables.

At degree four the first conditional component has available weight
$u_0+J$.  Test this component on the unit vector
$[(B_X-x_i^2)^2-2(n+1)(B_X-x_i^2)+(n-1)(n+1)]/r_4$ in fourth
chaos, as in the two radial tests of Part VI. The sum of pairings is
\[
 \frac1{r_4}\EE[Y^4+2Y^2-1-2Y^2(B_X-n)]
\]
and its simplex value is $Q_*=(m_4-2m_2-1)/r_4$. Use the tangent to
the square at $Q_*/k$ in every label. At degree zero of the remaining
variables use the axial fourth-degree test on $h_4(x_i)$, with
tangent at $v_4 H_4/(k\sqrt{24})$, where $H_4=m_4-6m_2+3$ and
$v_4$ is the tabulated parameter \texttt{vax}.  Define
\[
 q_a=\frac{2(u_0+J)Q_*}{kr_4},\qquad
 q_b=\frac{2v_4 H_4 J}{24 k}.
\]
These tangents subtract
$(u_0+J)Q_*^2/k+(2v_4-v_4^2)J H_4^2/(24k)$ from the bound at the
reference.

\paragraph{Axial terms and the combined scalar test}\label{at:E:2.2}
The charge $T_{i0}^\top K T_{i0}$ in \eqref{E:eq:matrix-triangle}
must be removed.  Linearization at $M/k$ subtracts $M^\top K M/k$
at the reference and leaves the nonnegative remainder
$\|K^{1/2}(T_{i0}-M/k)\|^2$. Use the scalar axial dual estimate of
Part VI with
\[
 H_*=m_3-3m,\quad H=H_*-\chi,\quad
 \tau_0(y)=a_0 y_-+a_1 y_-^2+a_2(y-h_0)_+^2,
 \qquad y_-=\max(0,-y).
\]
For clarity, with $P=(1,x,x^2-1)^\top$ and $M'=(1,m,m_2-1)^\top$,
the dual upper bound $Q_{\rm ax}$ applies to
\[
 k\int[2s\mathrm{He}_3(x)-2b^\top P(x)-6k\tau_0(x)]_+\,d\gamma(x)
  +2b^\top M'+b^\top\mathcal D^{-1}b-2sH-s^2,
\]
meaning that a suitable $b$ exists for every $s\in[-95,95]$.
In the \texttt{basic} and \texttt{low} tables take
\[
 \mathcal D=\begin{pmatrix}
 c_p n^3&-\alpha\sqrt{c_pc_\ell}n^{5/2}&0\\
 -\alpha\sqrt{c_pc_\ell}n^{5/2}&c_\ell n^2&0\\
 0&0&3n
 \end{pmatrix}.
\]
For all other tables replace the bottom diagonal
entry by $3N$ and add $6D K D$, $D=\operatorname{diag}(1,1,1/\sqrt2)$.
This is permitted since $D(k\EE[P(x_i)f_i]-M')=kT_{i0}-M$.
The added quadratic cost cancels exactly the available degree-zero
remainder after division by $6k^2$. The bottom diagonal entry is
paid by the axial component of $N\|\Pi_2 f-B^*\|^2$.

Indeed, take $s=k\EE[\mathrm{He}_3(x_i)f_i]-H$, whose absolute
value is less than 95 by Cauchy--Schwarz and the checked bound
$k\sqrt6+|H|<95$. Insert $f_i$ in place of the positive-part
maximizer and bound the resulting mixed term by the quadratic
inequality for $\mathcal D$. Summing and expanding squares gives
the axial cubic charge at the reference
\[
 k d_3^2+(Q_{\rm ax}-\chi^2)/(6k),\qquad d_3=H_* /(k\sqrt6),
\]
the changes $H(\EE\mathrm{He}_3(Y)-H_*)/(3k)+\EE\tau_0(Y)$, and
the mass, length and mixed terms recorded below.
The verifier uses piecewise linear interpolation between the
tabulated dual vectors, adding $(s_{j+1}-s_j)^2/4$ by convexity
after restoring $s^2$.  Each integral is evaluated on the three
polynomial pieces as in Part VI, by bisection to depth 20 where
the sign is uncertain. Truncation outside $[-12,12]$ costs less
than $10^{-21}$ before multiplication by $k$, by the bounds
$|s|<100$ and $|b_i|<10^4$.

The resulting variable part, excluding the mass and length terms,
is $\EE[G(Y)+(-aY+bY^2)(B_X-n)]$, where
\begin{align*}
 G(y)={}&2h(y)^\top K T(y)-(W')^\top h(y)
       +(z')^\top h(y)(y^2-1)-\lambda_2 y^2/g\\
 &+H\mathrm{He}_3(y)/(3k)-q_a(y^4+2y^2-1)
             -q_b\mathrm{He}_4(y)+\tau_0(y),\\
 a={}&z'_1,\qquad b=2q_a-z'_2/\sqrt2 .
\end{align*}
The constant multiple of $B_X-n$ integrates to zero.
The quartic coefficient $u_4=z'_2/\sqrt2-q_a-q_b$ is negative.
In this term replace $y^4$ above $h_4=4.5$ by its tangent there.
Write $G_0$ for the resulting majorant. Its reference cost is at most
\[
 T_4=-u_4 k\int_{h_4}^{\infty}
 [y^4-h_4^4-4h_4^3(y-h_4)]\,d\gamma(y)
\]
by the union bound, and $\EE\tau_0(Y_*)\le
 T_\tau=a_2 k\int_{h_0}^\infty (y-h_0)^2\,d\gamma(y)$.

\subparagraph*{Controlling the mixed radial term.}
Let $\gamma_0>1$ be the recorded cutoff. Put
\[
 R_0=a(\gamma_0-1)n,\quad R_1=\frac{4bn^{3/2}}{3\sqrt3},
 \qquad R_2=b(\gamma_0-1)n .
\]
These are positive. Except in \texttt{basic} and \texttt{low} we check
\begin{align*}
 G_0'(y)+L&\ge\max\{a,R_1,R_0-2R_2y\}\quad(y\ge0),\\
 G_0(y)-G_0(0)+R_2y^2&\le (L-R_0)(-y)\quad(y<0).
\end{align*}
For $P_0(y)=-ay+by^2$, first replace $B_X-n$ in the
difference $[P_0(Y)-P_0(\widehat Y)](B_X-n)$ by
$\min(B_X,\gamma_0 n)-n$. The cost is at most
\[
 T_R=\EE[(2a\sqrt{B_X}+bB_X)(B_X-\gamma_0 n)_+].
\]
On $[0,\widehat Y]$, the negative derivative of the clipped radial
term is bounded by $\max(R_1,R_0-2R_2 y)$, using
$2b\sqrt{B_X}(n-B_X)\le R_1$ for $B_X<n$.  On $[Y,0]$ if $Y<0$
its total decrease is at most $R_0(-Y)+R_2Y^2$. Thus the cost
in going from $\widehat Y$ to $Y$ in the combined test is at most
$L\EE(\widehat Y-Y)+T_R$. By homogeneity the radial term at
$\widehat Y$ integrates to $\EE[-a\widehat Y+2b\widehat Y^2]$.
The derivative bound now permits comparison with $Y_*$ by
stochastic domination, for an additional $L(m-\EE\widehat Y)$.
In \texttt{basic} and \texttt{low} check the same two inequalities
without $R_0,R_1,a$ on their right sides, retaining $R_2 y^2$
on the left. Increase the resulting bound by $a+\max(R_0,R_1)$
to obtain $L$.

These tests involve a piecewise polynomial plus
$c(y)\Phi(-y)+d(y)\varphi(y)$ with $\deg c\le2$, $\deg d\le3$.
On $[-10,10]$ use intervals of width $1/250$. Left of zero
take secants to zero, switching to derivatives in the final twelve
panels. For $|y|\ge10$ use the limiting cdf and zero density.
The resulting error in the left value or right derivative is below
$10^{-10}$, since coefficients are smaller than $1000$ in modulus
and each Gaussian monomial decreases there. Check the remaining
coefficients in $|y|-10$. Integrate $T_R$ by incomplete gamma
and $\EE[2h(Y_*)^\top K T(Y_*)]$ by the recursions of Part VI.

\subparagraph*{Assembly.}
Let $H_o,K_o$ be the Borell odd-energy constants of Part VI at
$\theta=.9$.  The odd competitor energy from degree three onward,
weighted by $n^{3-j}$, is at most
\[
 g E_3+\frac{H_o+K_o\|z\|^2/k^2-\theta F(1-\xi)}{\theta^5 n^2}.
\]
The proof and the one-dimensional verification of the quadratic
majorant in the masses are unchanged. Keep the exact reference
remainder
$R_*=n^3(S_{-1/n}(C_*)-1/k)+n^2F-n A_2$, bounded above using the
lower endpoint of the cut ratio in Section~\ref{sec:R}.
Discard all competing even energies beyond degree four, divide the
comparison by $g$, and apply the previous estimates.  Write
$e_L=Lm/(2n\mu^2)$.  After division by $F$ we obtain
\eqref{E:eq:kernel-profile} with
\begin{align*}
 A&=1+1/(\theta^2 n^2)-e_L,\qquad
 B=p^2\left[(1-K_o/(\theta^5 n^5))/g-c_p/6\right],\\
 C&=e_L+c_\ell/6,\qquad U=p\alpha\sqrt{c_pc_\ell}/6,\\
 F E&=\EE[2h(Y_*)^\top K T(Y_*)]
    -(M^\top K M+V^\top C_2 V)/k\\
 &\quad -(u_0+J)Q_*^2/k-(2v_4-v_4^2)J H_4^2/(24k)
       +k d_3^2+(Q_{\rm ax}-\chi^2)/(6k)\\
 &\quad +R_*/g+(H_o-\theta F)/(g\theta^5 n^2)+T_R+T_4+T_\tau .
\end{align*}
Run \texttt{python3 check.py} in \texttt{prior/proofs/kernel}
to verify the tables and matrix inequalities. Only the bounds
certified by ball arithmetic enter the proof.

\paragraph{A correction from a common quadratic form}\label{at:E:2.3}
Assume $9\le k\le15$.  Suppose $T_-\le T\le T_+<.85$,
$e\le e_+<.35$ and $T_->r e_+^2$, $r=k/(k-2)$.
Let $S$ be a real symmetric matrix of Frobenius norm one on the
centroid span, with $u_i^\top S u_i=0$. Write
$\mathcal H_S=(X^\top S X-\operatorname{tr}S)/\sqrt2$ and
$c=\sum_i\langle B_i^*,\mathcal H_S\rangle=-k c_2\operatorname{tr}S/n$.

\subparagraph*{A choice of $S$.}
Use $m_-,m_+,d_0$ from the common quadratic test in Section~\ref{sec:B},
Part VI. Its hypotheses $p>2 e_+/\sqrt2$ and positivity of the
denominators hold on the boxes used here. For $U_0$ with rows $u_i$,
$G=U_0U_0^\top$ and unit vector $w$ proportional to the centroid
lengths, put $W_0=U_0^\top U_0-I/p$, $M_0=G-(I-ww^\top)/p$. Then
\[
 t=\|W_0\|_F=\|M_0\|_F\in[m_-,m_+],\quad
 \|\operatorname{diag} M_0\|\le d_0,\quad
 q_i=u_i^\top W_0u_i=(M_0^2)_{ii}+(M_0)_{ii}/p .
\]
Set $\epsilon=1/n+(m_+^2+d_0^2)/2+d_0/p$.  The Gram matrix of
$u_i u_i^\top$ is $I+D$ where $D$ has nonnegative entries and
row sums $1/n+q_i\le\epsilon$. Use only $\epsilon<1$.
For $v=\operatorname{diag}(M_0^2)$ we have
\[
 \|(I+D)^{-1/2}v\|^2\le \|v\|^2/(1-\epsilon^2),
 \qquad
 \|v\|^2\le t^2(t^2+d_0^2)/2 .
\]
The first inequality follows by dropping odd powers in the Neumann
series and the second by counting off-diagonal entries twice.
Consequently the squared norm of the part of $W_0$ orthogonal to
all $u_i u_i^\top$ is at least
\[
 f(t)=t^2-
 \left[\frac{t^2+d_0^2/2}{\sqrt{2(1-\epsilon^2)}}+
              \frac{d_0}{p\sqrt{1-\epsilon}}\right]^2.
\]
This is concave in $t^2$.  If both endpoint bounds and $m_-$ are
positive choose $S$ along that orthogonal component, obtaining
$c\ge c_*\colonequals c_2\sqrt{\min(f(m_-),f(m_+))}$.

\subparagraph*{A mixed estimate.}
Apply the mixed estimate of Section~\ref{sec:B}, Part VI, at $s=1/15$
with tail cutoff $22$. Testing the maximum for
$(I-sS)^{1/2}u_i$ at the winner for $\widehat Y$ gives
\[
 \EE[\widehat Y\mathcal H_S]\ge
 -\frac{\sqrt2}s(m-\EE\widehat Y)
 -\frac{\sqrt2 s}{2(1+\sqrt{1-s})^2}.
\]
The remainder uses $\|\EE[X(\nabla\widehat Y)^\top]\|_F\le1$
and the scalar square-root remainder on $[-s,s]$.
Replacing $\widehat Y$ by $Y$ costs at most
\[
 22\EE(\widehat Y-Y)+4e^{-11}
 \sqrt{14/(1-1/\sqrt2)}\exp(1/(8(1-1/\sqrt2)))
\]
by $\widehat Y-Y\le2\sqrt{B_X}$ and the same tilt by
$\exp(\mathcal H_S/2)$. The constants sum to less than $.013$
and $\sqrt2/s<22$, giving $\EE[Y\mathcal H_S]\ge-22\Delta-.013$.

\subparagraph*{Using the matrix remainders.}
For $S_i=(I-u_i u_i^\top)S(I-u_i u_i^\top)$ and $z_i^S=Su_i$
we have $\mathcal H_S=\mathcal H_{S_i}+\sqrt2 x_i\langle z_i^S,X\rangle$.
Put $T_{i2}'=T_{i2}-V R_i/k$ and identify linear functions with
their coefficients. The sum condition on the second projections
gives
\[
 \sum_i\left(\langle (T_{i2}')_0,\mathcal H_{S_i}\rangle
       +\sqrt2\langle (T_{i1})_1,z_i^S\rangle\right)=-c .
\]
Also $P_1(T_i)_0=0$ and $x_i^2=1+\sqrt2 h_2(x_i)$ give
\begin{align*}
 &\sum_i\left(\langle (T_{i2}')_1,\mathcal H_{S_i}\rangle
      +2\langle (T_{i1})_2,z_i^S\rangle\right)\\
 &\qquad=\EE[Y\mathcal H_S]-V_1\operatorname{tr} S/\sqrt{n-1}
 \ge -22\Delta-.013-1.48c .
\end{align*}
In fact $V_1\operatorname{tr} S/\sqrt{n-1}
=c(m_3-2m)/(m_2-1)$, and this ratio is checked by the verifier.

Let $t_0$ be the parameter \texttt{tau} in a row with positive \texttt{shift},
and $v_0$ its parameter \texttt{shift} divided by $n$.
The verified Schur complements give
\[
 (1,-t_0,0) M_2^{-1}(1,-t_0,0)^\top\le v_0,\qquad
 (\sqrt2,-2t_0) M_1^{-1}(\sqrt2,-2t_0)^\top\le 2.15 v_0 .
\]
Pair the two remainders with the negative of the first sum plus
$t_0$ times the second, multiplying by $2s_0$ for any $s_0\ge0$.
The matrix quadratic inequality and
$\|S_i\|_F^2=1-2\|z_i^S\|^2$ show that their combined cost is
at least
\[
 2s_0[(1-1.48t_0)c_* -t_0(22\Delta+.013)]-s_0^2 R,
 \qquad R=v_0[k+.15(1+\sqrt{T_+})/(p-e_+)] .
\]
Here $1-1.48 t_0>0$ and
$\sum_i\|z_i^S\|^2\le\|G\|_{\rm op}\le(1+\sqrt{T_+})/(p-e_+)$.
Thus in \eqref{E:eq:kernel-profile} we decrease $A$ and increase $C$
by $22t_0s_0\sqrt{k/n}/(n\mu)$, and subtract
\[
 [2s_0((1-1.48t_0)c_*-.013 t_0)-s_0^2 R]/F
\]
from $E$.  The script \texttt{bonus.py} takes
$s_0=((1-1.48 t_0)c_*-.035 t_0)/R$ when this is positive.
\paragraph{A comparison after a change of score}\label{at:E:2.4}
For the tables with column \texttt{u} we impose the additional
hypothesis $|\eta_i|\le u$ for all $i$, with
$\eta_i=\sqrt k w_i=r_i-1$ and $u$ equal to the tabulated integer
divided by 1000. The additional parameters in \texttt{curve} describe
a continuous piecewise affine function $D$ with slopes $v_j$ and
knots $\ell_j$, then $d,\pi_0,x_0,u$ and two mesh widths, all
in thousandths. Take the intercept in the leftmost piece to be zero.
For $|s|\le u$ write
\[
 D_s(t)=D(t)+d s(t-\pi_0),\qquad
 \overline D(y)=\EE_{Z_0}D(\sqrt p\,y+Z_0/\sqrt k)
\]
for an independent standard normal $Z_0$. All slopes of $D_s$
exceed $.01$, $d>0$, $1<\pi_0<5$ and $-1<x_0<0$.

Use $G_0-\overline D$ in the derivative and secant checks of the
combined scalar test, with the same radial terms and the same
charge $T_R$. In those checks $\overline D$ is computed as
\[
 v_0\sqrt p\, y+
 \sum_j (v_j-v_{j-1})\big[
 (\sqrt p\, y-\ell_j)\Phi(t_j)+\varphi(t_j)/\sqrt k\big],
 \qquad t_j=\sqrt k(\sqrt p\, y-\ell_j).
\]
The derivative is $\sqrt p[v_0+\sum_j(v_j-v_{j-1})\Phi(t_j)]$.
Thus for $y\ge10$ we can use the limiting slope plus
$\sqrt p\sum_j|v_j-v_{j-1}|\Phi(-t_j(10))$.  On the left,
$\overline D(0)-\overline D(y)$ for $y\le-10$ is at most
$-v_0\sqrt p\,y$ plus the sum in the display evaluated at zero
with each slope increment replaced by its positive part.

It remains to bound $\EE[\overline D(Y)-\overline D(Y_*)]$.
Set $G_i'=\sqrt p\,x_i+Z_0/\sqrt k$. Each marginal is standard normal.
Use the functions $q=\varphi/\Phi$, $V(t)=t+q(t)$,
$\Lambda(V(t))=\log\Phi(t)+q(t)^2/2$ and $\mathcal B=-\Lambda''$
from the separable width estimate in the endpoint paper.
At level $D(t)$ set $y(t,s)=D_s^{-1}(D(t))$.
For $t\ge x_0$ the arguments $q(t)+y(t,s)$ are positive, as checked
below.  The tilt proof of that paper gives
\[
 \log\Pr\{\max_i D_{\eta_i}(G_i')\le D(t)\}
 \ge k\log\Phi(t)+
 \sum_i[\Lambda(q(t)+y(t,\eta_i))-\Lambda(V(t))].
\]
The common coordinate supplies the required shift even at singular
covariance. For scores $A X'$ project $\sqrt k\,q(t)$ times the last
coordinate vector to the row space of $A$. The projection $A^\top h$
satisfies $AA^\top h=q(t)\mathbf1$ and $h^\top AA^\top h\le kq(t)^2$.
We use this observation also in the price tests below.

Since $\EE\overline D(Y_*)=\EE D(\max_i Z_i)$ for independent
standard normals, the inequality $e^t\ge1+t$ and integration give
\begin{align*}
 \EE\max_i D_{\eta_i}(G_i')-\EE\overline D(Y_*)
 &\le \epsilon+\sum_i\Psi(\eta_i),\\
 \Psi(s)&=\int_{x_0}^\infty\Phi(t)^k D'(t)
  [\Lambda(V(t))-\Lambda(q(t)+y(t,s))] \,dt,\\
 \epsilon&=\max_j v_j\,\Phi(x_0)^k/(k\varphi(x_0)).
\end{align*}
Here the discarded lower tail is bounded using that
$(\log\Phi)'=q$ decreases. We have $\Psi(0)=0$ and
$\Psi'(0)=d\int_{x_0}^\infty\Phi^k q(t)(t-\pi_0)\,dt
\ge d(\mu-\pi_0)/k$.
Changing variables in the first derivative gives
\[
 \Psi'(s)=d\int_{y_0}^\infty
 \Phi(t)^k\Lambda'(q(t)+y)(y-\pi_0)\,dy,
 \quad t=D^{-1}(D_s(y)),\quad y_0=y(x_0,s).
\]
Differentiate and return to $t$ to obtain
\[
 \frac{\Psi''(s)}{d^2}=
 \Phi(x_0)^k\frac{\widetilde q_0(y_0-\pi_0)^2}{D_s'(y_0)}
 +\int_{x_0}^\infty \varphi(t)\Phi(t)^{k-1}
  [k\widetilde q+\widetilde B V(t)]\frac{(y-\pi_0)^2}{D_s'(y)}\,dt,
\]
where $y=y(t,s)$, $\widetilde q=\Lambda'(q(t)+y)$,
$\widetilde B=\mathcal B(q(t)+y)$ and subscript zero refers to $t=x_0$.
The formulas hold almost everywhere. The changes of variable
are increasing and piecewise affine with uniformly bounded positive
slopes and reciprocal slopes. The finitely many breakpoints cause
no boundary jumps in the first derivative integral. On compact
intervals the arguments of $\Lambda$ are bounded away from zero.
The tails of the differentiated integrands are bounded by integrable
Gaussian tails times polynomials. These facts give absolute continuity
of $\Psi'$ and justify the differentiations.

For each sign let $J_\pm(b)$ be the maximum of the upper bounds for
$\Psi''(\pm a)$ on the mesh panels from $0$ through the panel
containing $b$. Set
\[
 Q_D=k\max_{\pm}\int_0^1(1-v)J_\pm(uv)\,dv .
\]
Then $\Psi(s)\le s\Psi'(0)+Q_D s^2/k$.
Since $\sum_i\eta_i=-k\Delta/m\le0$, the lower bound on $\Psi'(0)$
suffices.  Testing the maximum on the assigned labels contributes
the extra term $d\sum_i\eta_i[\mu r_i-\pi_0(1+z_i)]/k$ on the left.
It follows that
\[
 \EE[\overline D(Y)-\overline D(Y_*)]
 \le \epsilon-(d\mu-Q_D)\|w\|^2
        + d\pi_0\langle w,z\rangle/\sqrt k.
\]
Thus, after computing $L$ with the modified test, perform the
following changes to the assembly formulas:
\[
 C\gets C-\frac{d\mu-Q_D}{n\mu^2},\qquad
 U\gets U-\frac{d\pi_0}{2n\mu\sqrt k},\qquad
 E\gets E+\epsilon/F .
\]

The verifier \texttt{curve.py} encloses the displayed second
derivative on the supplied meshes up to $t=5$ and then on panels
of width $.025$ to $10$.  For a fixed $s$, $y$ increases in $t$.
For fixed $t$ it is monotone in $s$, with sign determined by
$\pi_0-t$.  Thus the four corners suffice, using the least slope
over the crossed pieces for a denominator bound.
To bound $\widetilde q,\widetilde B$, find a certified lower bound
for $q(t)+y$ of the form $V(j/1000)$, $-10000\le j\le11000$, and
use monotonicity of both functions.  For $t>10$,
$y>\pi_0>1$ and $y-\pi_0\le5000t$ by the slope bounds.
Here $\widetilde q\le1$, $\widetilde B\le2$ by comparison at
$V(.4)<1$, while $V(t)\le t+1$, $d<50$ and $k\le20$. The discarded
part of $\Psi''$ is bounded by
\[
 50^2\cdot5000^2\cdot100
 \int_{10}^\infty(22+2t)t^2\varphi(t)\,dt<10^{-6}.
\]

For the \texttt{wide} and \texttt{extra} tables we use an equivalent integral,
as implemented in \texttt{curveY.py}. In the formula for
$\Psi''(s)/d^2$ replace the integral by
\[
 \int_{y_0}^\infty \varphi(t)\Phi(t)^{k-1}
  [k\widetilde q+\widetilde B V(t)]\frac{(y-\pi_0)^2}{D'(t)}\,dy,
 \qquad t=D^{-1}(D_s(y)).
\]
The moving endpoint term is unchanged. The verifier checks $y_0>-1$,
uses the supplied step from $-1$ to $5$, then $.025$ to $10$, and
bounds $t$ by the four corners, discarding panels with $t<x_0$.
The denominator now has lower bound one. To check the tail, for
$y\ge10$ we have $t>\pi_0>1$ and $V(y-1)<y$.
Thus $\widetilde q\le2\varphi(y-1)$ and
$\widetilde B\le4y\varphi(y-1)$.
Since $d<20$ and $\varphi(t)V(t)\le1$, the omitted part of $\Psi''$
is bounded by
$400\int_{10}^\infty(40+4y)y^2\varphi(y-1)\,dy<10^{-6}$.

\subsubsection{Getting the centroids into the comparison region}\label{at:E:3}
\label{E:sec:boot12}
Use the notation of Section~\ref{E:sec:matrix-entry}, with
$\lambda_2=n(\nu-1)/(n-1)$. Below, $M=M_*$.

\subparagraph*{A penalty for one short centroid.}
For $H<h$ set $R(y)=(H-y)_+^2+(y-h)_+^2$. The function
$2hy-y^2+R(y)$ is nondecreasing, with derivative $2(h-H)$ below
$H$, $2(h-y)$ on $[H,h]$ and zero above $h$. Thus $Y\le_{\rm st}Y_*$
gives
\[
 \EE Y^2-m_2\ \ge\ -2h\Delta+\EE R(Y)-\EE R(Y_*).
 \tag{T}\label{E:eq:two-tails}
\]
Summing over all directions bounds the upper reference tail by
$T(h)=k\EE(G-h)_+^2$ for $G$ standard normal. By independence of $\overline G$ and the centered scores,
Jensen bounds the lower one by $\EE(H-M/\sqrt p)_+^2$.

Take $H=1.25$, $\theta=.8$, and $h=2.35,2.35,2.45,2.60$
at $k=12,13,14,15$ respectively. Retain the lower tail of $Y$
and the axial quadratic residual. With
$e_i=\mathbb E[(Y^2-1)\mathbf1_{I=i}]/\sqrt2
-(m_2-1)/(k\sqrt2)$, the initial inequality is
\[
 A\xi+Bz^2-Cv+\sum_i
 \left\{\lambda_2\mathbb E[(H-Y)_+^2\mathbf1_{I=i}]
           +n e_i^2\right\}\le E.
\]
Indeed $n\|\Pi_2 f-B^*\|^2\ge n\sum_i e_i^2$ by projection
onto the axial second polynomial in each label. The coefficients are
\begin{align*}
 A&=n\mu^2-F/\theta^2-C,\quad B=(n^3-K_o/\theta^3)/k^2,
 \qquad C=h\lambda_2m,\\
 E&=(H_o-\theta F)/\theta^3-A_3+(1/2-1/k-A_2)/n\\
 &\quad+\lambda_2\left(T(h)+\mathbb E(H-M/\sqrt p)_+^2\right).
\end{align*}
Combine \eqref{E:eq:two-tails} with the odd-energy bound from the
unrestricted starting profile. The test
$\sum_{j\ge3,\ j\text{ odd}}n^{3-j}E_j(f)
\le \theta^{-3}(H_o+K_o z^2/k^2-\theta F(1-\xi))$
is valid since $n\theta>1$. The preliminary entropy bound there,
including the check $r_i<6$, is repeated in the verifier.

For $r_i\in[l,u]$ with $u<1$, take $\tau=(H-m\,u)_+$.
For any $t\in[0,1]$
the $i$-th brace, multiplied by $k$, is at least $y_0+y_1z_i$, with
\begin{align*}
 y_0&=\lambda_2\left[(1-t)\tau^2+
 t(m_2+H^2-2Hm\,u-T(H))-k\lambda_2 t^2/(2n)\right],\\
 y_1&=\lambda_2\left[(1-t)(2H\tau-\tau^2)+t(1+H^2)\right].
\end{align*}
For the fraction $1-t$, use the tangent to the lower quadratic
tail as in the entry argument. For the remaining fraction write
$(H-Y)_+^2=(H-Y)^2-(Y-H)_+^2$ and use
$k\mathbb E[(Y-H)_+^2\mathbf1_{I=i}]\le T(H)$.
The second moment contributes
$m_2+z_i+k\sqrt2 e_i$ before multiplication by $t\lambda_2$.
Completing the square against $kn e_i^2$ proves the bound.

\subparagraph*{Prices and panel tests.}
Use the uncentered trial rows from the second length test there,
with trial length $r_i'=1+j_i(r_i-1)$.
For the initial profile use $j_i=1$. In the next test take
$j_i\in\{1,1.1,\ldots,2.8\}$ with $j_i=1$ on positive
deviations. In these two tests $\sum_i(r_i'-1)\le0$.
Take respectively $x_0=.35,.10$ in the price estimate.
At trial lengths above $.5$ use the ordinary prices $p a_1(r_i'-1)$
of levels zero and one, respectively. Below $.5$ use the prices
$p\max\{a'(r_i'-1),-a_0\}$ with $a_0=.97,.87$ respectively
and $a'=\operatorname{round}(.8\mu-.10,3)$.
At the first level the original price is also allowed.
The effective slope $a_i=P_i/(p(r_i'-1))$ below $.5$ lies
in $[a_1/2,a_1]$. Thus with $\eta_i=r_i'-1$ one has
$P_i\le p a_1(\eta_i+\eta_i^2)$. Since $V(x_0)<a_1$,
for all $x\le x_0$,
\[
 \sum_i(P_i-V(x)d_i'/2)\le p a_1\sum_i\eta_i^2,
 \qquad d_i'=p((r_i')^2-1).
\]
It follows as in the original truncation calculation that
\[
 \xi\ge\sum_i \left\{
 [ (\beta_i-\epsilon_1)j_i^2-(j_i-1)^2]w_i^2
      -2j_i\theta_iw_i z_i\right\}-\epsilon_0,
 \qquad \theta_i=pa_i/(\mu\sqrt k),
\]
where $\epsilon_0=2\Phi(x_0)^k/(\mu k\varphi(x_0))+10^{-20}$
and $\epsilon_1=2p a_1\Phi(x_0)^k/\mu$.
For later tests, the trial interval is contained in
$[.5,1.5]$ or $[.66,1.34]$. On these intervals use the respective
original level one or two estimate for arbitrary trial rows. These
have $\epsilon_1=0$ and the extra
$2\Phi(x_0)^k(a_1+1)/\mu$ in $\epsilon_0$, so $j_i$ need no
longer be restricted on positive deviations.

The programs \texttt{width.py} and \texttt{finewidth.py}
use the original integral formula for $\beta_i$ and the same
monotone divided differences. The latter program uses a trial mesh
of $.002$ below $.5$, direct differences below $.25$, and Taylor
differences above $.25$, with the effective slope in place of $a_1$.
The table uses $V(j/1400)$ and the integration mesh to $5$ is
$1/500$ for $x_0=.35$ and $1/800$ for $x_0=.10$. Each trial
interval uses the minimum certified $\beta_i$ and a containing
interval of effective slopes.

Substitute the price bound into $A\xi+Bz^2-Cv+2U\langle w,z\rangle\le E$.
For the initial profile $U=0$ and the braces are retained.
If the resulting label form is
$a w_i^2-2b w_i z_i+Bz_i^2$, the test just proved, whenever
$y_0>0$, allows increasing $a$ by $y_0/(1-l)^2$ and replacing
$|b|$ by $|b|+y_1/(2\sqrt k(1-u))$ as an upper bound.
Here $t$ runs from $.05$ to $1$ in steps of $.05$, with the
option to omit both improvements. The verifier keeps one
admissible choice on each original panel and uses the two Schur
complements for that choice. The panel exclusion and the estimates
on $v,z,\xi$ now follow just as in the original argument with
$E'=E+A\epsilon_0$. After the first step $z<.25$ and
$k\varphi(\Phi^{-1}(1.25/k))<1.4m$ are checked.
The largest projection of a fractional set of given mass is
obtained by an upper half-line, so $r_i<1.4$ follows.
All subsequent steps use the two global profiles
\texttt{low} and \texttt{basic}, in that order.
Their normalized coefficients $(a,b,c,u,d)$ are converted to
$(an\mu^2,bn,cn\mu^2,un\mu,dF)$.
The final bounds are tabulated below with the two smaller cases.

\paragraph{Entry at ten and eleven labels}\label{at:E:3.1}
\label{E:sec:boot10}
Here are extra steps for the proof of Section~\ref{E:sec:boot12}.
We start with $r_i\le k/(m\sqrt{2\pi})<3$ by the upper half-line
bound. Whenever $z$ has been bounded and $z<1$, we can also
replace the current upper endpoint by
$k\varphi(\Phi^{-1}((1+z)/k))/m$, rounded up to hundredths.

Here we retain both tails in \eqref{E:eq:two-tails}. This adds
$\lambda_2\EE[(Y-h)_+^2\mathbf1_{I=i}]$ inside each brace of the
initial inequality without changing the reference bound $T(h)$.
For $0<t<1$ set
\[
 u_t=Hh-\frac{t(h-H)^2}{4(1-t)}.
\]
Completing a square on each of the two outer intervals gives
\[
 (H-y)_+^2+(y-h)_+^2\ge t[y^2-(H+h)y+u_t] .
\]
Between $H$ and $h$ the right side is nonpositive.
Consequently, on a panel $r_i\in[l,u]$ below $1$ we may take
\[
 y_0=\lambda_2 t
  \left(m_2+u_t-(H+h)m u-\frac{k\lambda_2t}{2n}\right),
 \qquad y_1=\lambda_2t(1+u_t).
\]
This follows by completing the square in $e_i$ as before.
Use $|y_1|$ when raising the upper bound on the absolute mixed
coefficient. For $t=1$ the earlier lower-tail test remains available
and both penalties may be omitted.

Use $\theta=.8$ and first $(h,H)=(2,1)$ with the level zero
table, then $(2.2,1.2)$ with level three, the table at $x_0=.10$
including the fine prices below $.5$. Both steps use $j_i=1$.
For $k=11$ they give
$.46\le r_i\le1.26$. For $k=10$ they give
$.38\le r_i\le1.27$. On this latter range use the same level
again with $(h,H)=(2.2,1.1)$ and allow
$1.4\le j_i\le2.8$ on negative deviations and
$1\le j_i\le1.4$ on positive ones. Then
$\sum_i(r_i'-1)\le1.4\sum_i(r_i-1)\le0$. This step gives
$.52\le r_i\le1.27$.

For $k=11$ use the profile \texttt{seed} at level three with
$j_i=1$ on positive deviations, then at levels one and two with
unrestricted multipliers, followed by \texttt{nonlinear},
\texttt{rough} and \texttt{quad} at level two. The multipliers
lie in $\{1,1.1,\ldots,2.8\}$. For $k=10$ use the profile
\texttt{seed} with prices $p(1.04)(r_i'-1)$, trial lengths
in $[.2,1.5]$ and $x_0=-.10$. Use
$1.5\le j_i\le4.1$ on negative deviations and
$1\le j_i\le1.5$ on positive ones. Since
$\sum_i(r_i'-1)\le0$ as above and the prices are linear,
$\epsilon_1=0$ with the original small $\epsilon_0$.
The associated table in \texttt{center.py} uses a mesh $1/500$
in length, $1/1000$ for integration up to $5$,
and $1/1400$ for the lookup, with direct differences below $.30$.
The remaining profiles are \texttt{rough} and \texttt{bridge}.
Use $a_1=1.26,\ x_0=-.5$ on $[.6,1.4]$ as in the signed
length test, with the enlarged $\epsilon_0$ for arbitrary
trial rows and $j_i\in\{1,1.1,\ldots,4.1\}$.
All multipliers are in tenths with the entire trial panel required
to be in the stated range.

The input conditions on $\max_i|r_i-1|$ are checked at each
use of \texttt{rough}, \texttt{bridge}, and \texttt{quad} against
the bounds $.36,.18,.17$, respectively. The later comparisons
can use \texttt{quad} at both values of $k$ together with
\texttt{rough} for $k=11$ and \texttt{bridge} for $k=10$.
The table rounds the bounds from \texttt{entry.py} upwards.
The subsequent calculations use the full CSV entries.
\[
\begin{array}{c|rrrrrr}
 k&10&11&12&13&14&15\\\hline
 v&.002336&.001419&.001433&.000888&.000648&.000498\\
 z&.075233&.065840&.063250&.058216&.054305&.051272\\
 \xi&.003476&.002108&.002421&.001654&.001267&.001014
\end{array}
\]

\subsubsection{The weighted cubic estimate}\label{at:E:4}
\label{E:sec:newline}
Set $N=k-2$, $s=\sqrt{k/n}$, $R=2k+39$, $d=.012$ and
$B(c)=1+.14c+.02c^2$. The proof covers both polynomial matrices,
one for $k=8,9$ and one for $10\le k\le15$.
\[
\begin{array}{c|rrrrrrrr}
 k&8&9&10&11&12&13&14&15\\\hline
 \ell&.750&.715&.715&.69&.665&.645&.64&.64\\
 \gamma_1&.95&.95&.807&.75&.75&.75&.75&.75
\end{array}
\]
In the polar frame let $X$ be the standard Gaussian on $\mathbf1^\perp$
and $C$ the simplex indicators. For a label $i$ write
$y_i=sX_i$, $Z'_j=X_j+X_i/n$ for $j\ne i$. The variables $y_i,Z'$
are independent, $y_i$ is standard normal and $Z'$ is standard normal
on the zero-sum subspace of $n$ coordinates. Set
\[
 c_i=\max_{j\ne i}Z'_j/s,\qquad q_i=|Z'|^2,\qquad
 A_i=\ell+d(N+6-q_i).
\]
Thus $C_i=\1_{\{y_i>c_i\}}$ almost surely.

\begin{lemma}\label{E:lem:weighted3}
Suppose a fuzzy partition $g$ has $h=g-C$ supported in
$\{|X|^2\le R,\ \max_j X_j\le 5.62\}$, with any additional
Gaussian variables allowed. Then
\begin{equation}\label{E:eq:newcub}
 E_3(h)+\gamma_1 E_1(h)\le
 \sum_i \EE A_i B(c_i)|y_i-c_i|\,|h_i|.
\end{equation}
\end{lemma}
The first-degree term enters the final coefficient of $\xi_g$.
For $k=8,9$ the separate line and matrix checks are specified in
Section~\ref{at:F9:3.1}.

\paragraph{The line comparison}\label{at:E:4.1}
Let $P=(1,y,(y^2-1)/\sqrt2,(y^3-3y)/\sqrt6)^\top$,
and let $\gamma$ be the one-dimensional standard Gaussian probability.
Use the symmetric matrix
$Q(c)=\sum_{j=0}^4 Q_j(c-1.65)^j$, specified by the exact
decimal entries in \texttt{line/line.json}. Put $M(c)=B(c)Q(c)$.
For $0\le c\le6.1$, $0\le f\le1$, define
\[
 h=f-\1_{\{y>c\}},\qquad w=\int hP\,d\gamma,\qquad
 D=\int |y-c|\,|h|\,d\gamma=cw_0-w_1 .
\]
The finite verification proves
\begin{equation}\label{E:eq:line}
  M(c)\succ0,\qquad w^\top M(c)^{-1}w\le D.
\end{equation}
Here is the reduction to interval calculations. Write $L=M^{-1}$.
If the second inequality fails, maximize $w^\top Lw-D$ over
$c$ and $f$. The maximum exists by compactness of the interval
and weak-star compactness of the unit interval of functions.
At a positive maximum the first variation shows that, almost everywhere,
$f$ is the indicator of positivity of the polynomial
\[
   Y(t)=2P(t)^\top Lw+t-c .
\]
It cannot vanish identically, since in that case integrating $hY$
gives $2w^\top Lw=D$. Thus $f$ has at most three changes.

For every change $x\in[-9,9]$ write $\tau=1$ if it is rising
and $\tau=-1$ otherwise. Moving just that change gives first and
second derivative conditions
\[
 Y(x)=0,\qquad
 \tau Y'(x)\ge 2\phi(x) P(x)^\top L P(x).
\]
Indeed the first derivative of the objective is $-\tau\phi(x)Y(x)$
and $dw/dx=-\tau\phi(x)P(x)$. At an interior value of $c$ the
partial derivative with the function held fixed gives
\[
 2\phi(c)P(c)^\top Lw-w_0+w^\top L'w=0.
\]
If $Y(t)=a t^3+b t^2+e t+f_0$, distinct changes $x,y$ also give
$e+(x+y)b+(x^2+xy+y^2)a=0$ and $f_0=xy(b+(x+y)a)$.
For three changes, compare all coefficients with
$a(t-x)(t-y)(t-z)$ and check that $a$ has the sign of the
first change.

The tail vector $U(t)=\int_t^\infty P\,d\gamma$ is
\[
  (\Phi(-t),\phi(t),t\phi(t)/\sqrt2,(t^2-1)\phi(t)/\sqrt6)^\top .
\]
In the calculation with $j$ changes in $[-9,9]$, use
$w=b_0 e_0+\sum_{i=1}^j\tau_i U(x_i)-U(c)$ up to coordinatewise
error $2\cdot10^{-16}$. Here $b_0$ is the initial value in the window,
$e_0=(1,0,0,0)^\top$, and the error bound follows from $2U_l(9)$
by parity. The case of one rising change with $|x_1-c|<1/256$
is handled before subdivision. The checker verifies
\[
 \|L(c)\|_{\rm op}\le50,\qquad
 2\sup_{|t-c|\le1/256}\phi(t)\,
   \sup_{|t-c|\le1/256} P(t)^\top L(c)P(t)<.998.
\]
For the interval between $x_1$ and $c$, the squared moment
in the $L$ norm is bounded by $.998$ times its share of $D$.
For example, order the two integration variables by distance
from $c$ and bound the density of the closer variable by the
supremum. The remaining discrepancy occurs only at $|t|>9$.
Cauchy--Schwarz bounds its squared norm by its share of $D$ times
$50\int_{|t|>9}\|P(t)\|^2\phi(t)\,dt/2.9<.001$,
using $\|P(t)\|^2\le |t|^6$ there and Gaussian integration by parts.
Adding the two bounds by Cauchy--Schwarz proves the claim.

\subparagraph*{Verification of the line comparison.}
The scripts \texttt{lines.py} and \texttt{tables.py} use real balls
to prove the last local bounds and positive leading principal minors.
For an interval they center the polynomials before evaluating them.
For the inverse they divide the adjugate by the positive determinant,
subdividing as needed. On 512 equal panels they supply enclosures of
$L,L'$ at the center and of $L''$ throughout the panel, using
polynomial differentiation of the quotient. The C++ checker uses
Taylor's formula on subintervals and interval hulls on unions of panels.
It covers the closed domain of $c$ and the $j$ ordered changes
by successive bisection. Each discarded box violates one of the
necessary conditions above, has no strictly ordered changes, satisfies
the special single-change test or satisfies the desired inequality
directly. The numbers of boxes visited, including parents, were
\[
\begin{array}{r|rrrr}
 j&0&1&2&3\\\hline
 b_0=1&185&32289&9226911&236205715\\
 b_0=0&2135&29076869&10062729&38603655
\end{array}
\]

The checker \texttt{line.cpp} uses IEEE binary64 round-to-nearest
without contraction or reassociation. Check finiteness and expand
each endpoint $u$ outwards by $2^{-50}|u|+10^{-100}$ after every
basic operation, covering rounding of the operation and expansion.
Use outward-rounded balls for the normal density and upper tail at
the nearest multiple $v$ of $1/64$. For endpoint $t$, $z=t-v$
is exact by Sterbenz's lemma (or $v=0$). Evaluate $e^{-vz-z^2/2}$
and its integral by Horner's rule through integrand degree twelve,
with $a_0=1$, $a_1=-v$, $j a_j=-v a_{j-1}-a_{j-2}$.
On the circle of radius $1/2$ the modulus is below $110$, so at
$|z|\le1/128$ the error, also for the average along the segment
from zero, is at most $110\cdot64^{-13}/(1-1/64)<10^{-19}$.

\paragraph{Passing from lines to the whole Gaussian space}\label{at:E:4.2}
Fix a label and suppress the subscript $i$. Write a test polynomial
as $T=T_3+\sqrt{\gamma_1}\,T_1$ with $T_j$ in the $j$th homogeneous
Gaussian chaos and $\|T_3\|_2^2+\|T_1\|_2^2=1$.
Expand $T=P(y)^\top b$ in the independent line coordinate.
On the support of $h_i$, $q\le R$ and $c\le 5.62s<6.1$.
Using \eqref{E:eq:line} conditionally and then Cauchy--Schwarz gives
\[
 |\EE T h_i|^2\le
 \EE[AB(c)D]\ \EE\left[\1_{\{q\le R,\,c\le 6.1\}}
             \frac{b^\top Q(c)b}{A}\right].
\]
Here $A=A_i$ is positive when $q\le R$ and the first expectation
uses the conditional cost $D$. We prove that the second factor
is at most one. The assertion of Lemma~\ref{E:lem:weighted3} follows
by duality separately in each label.

Write $D_0=\ell+d(N+6)>dR$. On $[0,R]$ the polynomial
\[
 W(q)=\sum_{j=0}^5\frac{(dq)^j}{D_0^{j+1}}
              +\frac{(dq/D_0)^6}{D_0-dR}
\]
majorizes $1/A$. To remove the cutoff from the integral we use
\begin{equation}\label{E:eq:extendQ}
 Q(c)+(c/6.75)^{36}I\succeq0 \quad(c\ge0).
\end{equation}
Through $6.1$ this follows from \eqref{E:eq:line}. From $6.1$ to
$6.75$ check the leading principal minors of $Q$ on intervals of
length $.001$. At $c=6.75(1+t)$ the first five matrix coefficients
of the left side of \eqref{E:eq:extendQ} are positive definite and all
higher coefficients are nonnegative scalar multiples of the identity.
These checks are in \texttt{tail.py}. We may therefore bound the
factor in question by
\[
 \EE W(q)b^\top Q(c)b+\EE W(q)(c/6.75)^{36}|b|^2 .
\]

\subparagraph*{The second term is less than $.001$.}
Bound $c^{36}$ by $\sum_j(Z'_j/s)^{36}$. For one summand take
a unit normal coordinate $x$ so that $Z'_j/s=\sqrt{N/k}\,x$.
Then $q=x^2+q_\perp$ and $q_\perp$ is the squared radius in
$N-1$ independent coordinates perpendicular to $x$. Expanding
$b=\sum_{l=0}^3 P_l(x)b_l$ gives
$|b|^2\le\sum_l P_l(x)^2\sum_l |b_l|^2$ and
$\sum_l\EE |b_l|^2\le1$. For any polynomial $u$ of degree at most
three in the remaining variables,
\[
 \EE q_\perp^j|u|^2\le R_j\EE|u|^2,\qquad
 R_j=\prod_{t=0}^{j-1}(\sqrt{3+t}+\sqrt{3+t+N-1})^2.
\]
In fact, on polynomials of degree at most $a$ the vector of
multiplications by the $N-1$ coordinates is a sum of the lowering
and raising operators. Their squared norms are at most $a$ and
$a+N-1$ by the Hermite recurrence. Iterating the vector inequality
over ordered coordinate sequences proves the bound. Thus the
quantity checked in \texttt{tail.py} is
\[
 n\left(\frac{N}{k(6.75)^2}\right)^{18}
 \sum_{j=0}^6 [q^j]W\sum_{l=0}^j \binom{j}{l} R_{j-l}
      \EE\left[x^{36+2l}\sum_{i=0}^3 P_i(x)^2\right] <.001 .
\]
The Gaussian moments here follow from the double factorial rule.

\subparagraph*{The first term is at most $.999$.}
First decompose in the Hermite basis of any extra variables.
For an extra degree $a=0,1,2,3$ one needs a matrix on the
active chaos of degree $3-a$ together with degree $1-a$ when
nonnegative. Scale the latter block of test coefficients by
$\sqrt{\gamma_1}$. Realize $Z'=G-\bar G\mathbf1$ with $G$ a vector of
$n$ independent standard normals. We describe the finite matrix
used for each of these four tests.

In the product Hermite basis in $(y,G)$, the two line indices
$i,j$ select the entry $Q_{ij}(c)$. Expand all other factors in
monomials of $G$. Apply the following linear functional to each term
$G^\alpha c^j$ of the expansion, with $h=|\alpha|+j$,
\[
 \mathcal L(G^\alpha c^j)=
 \EE[G^\alpha c^j]\sum_{l=0}^6 [q^l]W
               \prod_{t=0}^{l-1}(N+h+2t).
\]
On expressions independent of $\bar G$ this agrees with integration
against $W(q)$, by homogeneity of $c$ and the radial recurrence
in dimension $N$. Indeed each homogeneous component of such an
expression is independent of $\bar G$. On the full space this is
just an extension of the required bilinear form. A bound on the
extension suffices since lifting by the orthogonal projection
preserves the Gaussian norm and the chaos degrees.

The moment rule in \texttt{grams.py} follows by differentiating
\[
 \EE e^{tsc}G^\alpha
   =e^{-t^2/(2n)}\EE e^{t\max_j G_j}
                       \prod_j(G_j-t/n)^{\alpha_j}.
\]
This is a translation in the common Gaussian coordinate.
Conditioning on the winning entry and integrating each other
coordinate up to the winner uses the recurrence
$I_l(x)=-x^{l-1}\phi(x)+(l-1)I_{l-2}(x)$ for truncated
moments, with $I_0=\Phi$ and $I_1=-\phi$. The remaining integrals
$J_{r,l}=\int x^l\phi(x)^r\Phi(x)^{n-r}\,dx$ satisfy
\[
 rJ_{r,l}=(l-1)J_{r,l-2}+(n-r)J_{r+1,l-1}\qquad(l\ge1),
\]
omitting terms with zero multiplier. Integrate $J_{r,0}$ on
$[-15,15]$ by complex balls, allowing $10^{-48}$ for the tails.

The form is invariant under permuting $G_1,\ldots,G_n$. It suffices
to check the subspace fixed by permutations of the last $n-3$
coordinates. Otherwise the orthogonal projection to a violating
eigenspace would be nonzero on some product Hermite basis vector.
That vector involves at most three of the $G$ coordinates.
The projection commutes with the permutations. After a permutation
its nonzero image is therefore in the stated fixed subspace.
An orthonormal basis there is given by normalized orbit sums,
indexed by the exponent in $y$, the first three exponents in $G$
and a partition of the remaining degree. For two such sums fix one
representative in the first orbit and sum over the second, multiplying
by the square root of the ratio of their sizes.

In \texttt{certify.py}, real-ball Cholesky gives positive pivots for
$.999 I$ minus each of the four matrices at each $k$, proving
Lemma~\ref{E:lem:weighted3}. Printed eigenvalues are diagnostic.

\subsubsection{The local comparison in the polar frame}\label{at:E:5}
\label{E:sec:local}
In the padded polar decomposition
$B_f=\mu\sqrt{1-\xi_f}\sqrt{P+H_f}\,Q/n$ take $QQ^\top=P$.
Write $X=QZ$ for the active coordinates of the Gaussian input $Z$.
Send back to the winning label $w$ each transfer violating one
of the cutoffs in the next subsection. Denote the resulting
partition by $g$, and let $h_b=f-g$ and
$\Lambda_b=n^3\langle h_b,T_{-1/n} C\rangle$.
The hypotheses used for this local step are
$(1-\xi_f)(1-\sqrt{T_f})>.0025$ and $r_{i,g}\ge .8$,
where $T_f=\|H_f\|_F^2$.

Use $W=4.12$, $h=.14$, $j=.02$, $d=.012$ and the parameters
of Section~\ref{E:sec:newline}. The joint comparison below has
right side $L_{\rm joint}\delta+D_*$. The pointwise estimate suffices
for $D_*=0$. For the other rows we integrate the excess.
\[
 \begin{array}{c|rrrrrrrrr}
 k&8&9&10&10&11&12&13&14&15\\\hline
 x&3.05&3.10&3.78&3.23&3.88&4.02&3.97&4.12&4.12\\
 L_{\rm joint}&1.81&1.72&2.39&2.00&2.15&2.075&1.856&1.705&1.700\\
 10^6D_*&377&230&0&569&0&0&0&0&0
 \end{array}
\]

\paragraph{A joint comparison for individual transfers}\label{at:E:5.1}
Set $a=(n^2-1)^{-1/2}$ and $J_2=k(\nu-1)/(n(n-1))$.
Retain transfers to $i\ne w$ only if
\[
 -U\le X_l\le M\ \ (\forall l),\qquad q=|X|^2\le R,\qquad
 X_w+X_i\le2W,\qquad M=5.62,\quad U=6.13 .
\]
Set $H=g-C$, $\delta=\mathbb E\sum_i g_i(X_w-X_i)$,
$\psi(y)=(y-x)_+^2$. With $y_i,q_i,c_i,A_i$ from
Section~\ref{E:sec:newline}, the joint comparison reads
\begin{align*}
 &2\sum_{\ell'\ge3}(-1/n)^{\ell'-3}\langle\Pi_{\ell'}C,H\rangle
 +\lambda_2\mathbb E\sum_{i\ne w}g_i
                  [\psi(sX_w)-\psi(sX_i)]\\
 &\hspace{25mm}
 +\mathbb E\sum_i A_i B(c_i)|y_i-c_i|\,|H_i|
 \ \le\ L_{\rm joint}\,\delta+D_* .
\end{align*}
The brackets include Gaussian integration and summation over labels.
Use \texttt{certify\_cross.py} at $12\le k\le15$ and
\texttt{joint\_ten.py} at $k=10,11$ for $D_*=0$. For $D_*>0$ see
the end of this section and Section~\ref{at:F9:3.2}.

\subparagraph*{Two functions of one variable.}
Let $\lambda=\phi/\Phi$, $\mathcal L=-\lambda'$, and
$\mathcal J=-\mathcal L'$, where $\phi,\Phi$ denote the standard
normal density and distribution function.
Section~\ref{at:B:2} shows that $V(z)=z+\lambda(z)>0$,
$V'(z)>0$, and $\lambda V$ is decreasing. Since
$\mathcal L=\lambda V=1-V'$, this gives
$0<\mathcal L<1$ and $\mathcal J\ge0$.

For a retained transfer set $u=X_w$, $v=X_i$. Conditioning on
the winning normal score $z$ among independent normal scores shifted by
$-aX_l$ gives
\[
 T_{-1/n}(C_i-C_w)
 =\int_{\mathbb R}[\lambda(z+av)-\lambda(z+au)]\prod_l\Phi(z+aX_l)\,dz .
\]
The first two projections of the difference are
$-(u-v)\mu/n$ and $-J_2(u^2-v^2)/2$. Indeed the common normal
coordinate discarded in passing to $X$ is independent of all
winners. The projections of $C_i$ are respectively a multiple of
$X_i$ and of $X_i^2-|X|^2/k$ by symmetry, since the projections
sum to zero. Pairing with $X_i$ and $X_i^2-1+1/k$ gives the two
coefficients using $\mathbb E \max X_l=\mu$,
$\mathbb E(\max X_l)^2=\nu-1/k$ and
$\mathbb E[(X_i^2-|X|^2/k)(X_i^2-1+1/k)]=2n(n-1)/k^2$.
It follows from the Hermite expansion of the noise operator that the
first sum in the joint comparison contributes, per unit of this
transfer,
\[
 \int_v^u 2n^3\left[
 \frac{\mu-J_2 t}{n^2}
 -a\int_{\mathbb R}\mathcal L(z+at)\prod_l\Phi(z+a X_l)\,dz
 \right]dt .
\]
To minorize the product set $q_0=25$, $y_0=q_0/(kU)$,
$F(y)=\log\Phi(z+ay)$, and
\[
 D=\frac{F(-U)-F(y_0)+(U+y_0)F'(y_0)}{(U+y_0)^2},
 \qquad A=F(y_0)-y_0F'(y_0)+D y_0^2 .
\]
The quadratic interpolant to $F$ at $-U,y_0,y_0$ lies below $F$
on $[-U,\infty)$ by $F'''\ge0$ and the Hermite interpolation
remainder. Summing over the coordinates and using the exponential
tangent at $q_0$ gives
\[
 \prod_l\Phi(z+aX_l)\ge
 \exp(kA+Dq)\ge H_q(z)\colonequals
 \exp(kA+Dq_0)\{1+D(q-q_0)\}.
\]
Both $A$ and $D$ increase in $z$. For $D$ this follows by writing
it as the integral remainder of order two, using monotonicity of
$-\mathcal L$. For $A$ it follows directly from its definition.
Also $-a^2/2\le D\le0$, so $H_q>0$ for $0\le q\le R$.
At $q=R$, $H_q$ increases in $z$ by inspection. At $q=0$ the
factor $\exp(Dq_0)(1-Dq_0)$ increases with $D\le0$. Thus $H_q$
increases to $1$ at both endpoints, hence also at every intermediate
$q$ by affinity.

For $b=0,R$ define
\[
 Q_b(t)=2n^3\left[\frac{\mu-J_2t}{n^2}
 -a\int_{-3}^\infty H_b(z)\mathcal L(z+at)\,dz\right].
\]
Both functions are concave. Indeed the derivative of the integral
term with its negative sign is a positive multiple of
$\int H_b(z)\mathbf1_{\{z\ge-3\}}\mathcal J(z+at)\,dz$, decreasing
by translation. The script supplies two cubic polynomials $P_0,P_R$
above $Q_0,Q_R$ on $[-U,M]$, with coefficients in millionths.
It checks concavity of the cubics and uses 60 equal panels. On each
panel the tangent to $Q_b$ at the midpoint lies below $P_b$ at the
two endpoints, hence throughout the panel. Complex ball integration
is used on $[-3,12]$ with the analytic flag for logarithms. The
errors of truncation for the integrals of $H_b\mathcal L$ and
$H_b\mathcal J$ are at most $\lambda(11)$ and $\mathcal L(11)$,
respectively, each below $10^{-24}$ since $aU<1$.
For the moments $\mu,\nu$ of the maximum of $k$ independent standard
normals the omitted tails outside $[-14,14]$ are bounded by
$2k(14\phi(14)+\Phi(-14))<10^{-28}$.

\subparagraph*{The two-coordinate calculation.}
Let $\overline P_b$ denote the average of $P_b$ on $[v,u]$.
This gives the polynomial substitution
\[
 1,\quad (u+v)/2,\quad (u^2+uv+v^2)/3,\quad
 (u+v)(u^2+v^2)/4
\]
for the monomials of degrees zero through three.
The receiving label has $c_i=(u+v/n)/s$ and $c_i-y_i=(u-v)/s$.
At the winning label, writing $m=\max_{l\ne w}X_l$,
one has $c_w=(m+u/n)/s$ and $y_w-c_w=(u-m)/s$.
The winner contributes its cost once for each unit of outgoing
mass. We may replace $m$ by $v\le m$ in that cost. Indeed
$(u-m) B((m+u/n)/s)$ is decreasing in $m$, even when
$(m+u/n)/s$ becomes negative. With $c=(m+u/n)/s$, its
negative derivative is
\[
 B(c)-(su-c)B'(c)
 \ge 1-hsu-\frac{(h-jsu)^2}{3j}
 \ge 1-hsM-\frac{(h-jsM)^2}{3j}>0 .
\]
The checker also verifies $A_i,B(c)>0$ on all required inputs.

Thus it suffices to verify
\begin{align*}
 &\overline P_0+\frac qR(\overline P_R-\overline P_0)
  +\lambda_2\frac{\psi(su)-\psi(sv)}{u-v}\\
 &\quad+
 \frac{B((u+v/n)/s)}s\{\ell+d(N+6-q+s^2v^2)\}\\
 &\quad+
 \frac{B((v+u/n)/s)}s\{\ell+d(N+6-q+s^2u^2)\}
 \ \le\ L_{\rm joint}.
\end{align*}
The displayed secant is defined by continuity at $u=v$.
In addition to $0\le q\le R$, we have
\[
 u^2+v^2+\frac{(u+v)^2}{k-2}\ \le q\le\
 u^2+v^2+(k-2)uU+(u+v)(U-u)
\]
by Cauchy--Schwarz and by summing $(u-X_l)(X_l+U)\ge0$ over
the remaining $k-2$ coordinates.
The checker recursively subdivides $[0,M]\times[-U,M]$ in $(u,v)$
and discards only boxes excluded by $v\le u$, $u+v\le2W$,
$v\ge-nu$ or the radius bounds. The secant increases in each argument
by convexity, so its upper bound uses the two right endpoints even
if they are in reversed order. For endpoints $p,q'$ put
$Y=(sp-x)_+$ and $Z=(sq'-x)_+$. An upper bound on the secant is
$s(Y+Z)$ and, for distinct endpoints, also
$\max(Y,Z)^2/|p-q'|$.
The remaining expression is affine in $q$, so interval evaluation
at both ends of the enclosing radius interval suffices. Every
retained box passes the inequality in ball arithmetic. Multiplying
by $(u-v)g_i$, summing and integrating proves the joint comparison.

\subparagraph*{The versions for ten and eleven labels.}
For $k=10,11$ we make two changes. First use $q_0=R$ in place
of $25$ in the interpolation of the product. All monotonicity and
tangent arguments apply unchanged. Second, apply a further upper
bound to the winner's cost, as follows.
Write $[l,r]$ and $[v_-,v_+]$ for the current intervals for $u,v$,
and $[q_-,q_+]$ for a subinterval of the enclosing radius interval.
Summing $(m-X_j)(X_j+U)\ge0$ over $j\ne w,i$ shows
\[
 m\ \ge\ \max\left\{v,-u/n,
 \frac{q-u^2-v^2-(u+v)U}{(k-2)U-u-v}\right\}.
\]
The denominator is positive since $(k-2)U>2M$. The second bound
uses the average of the $n$ nonwinning coordinates.
Let $m_0$ be any interval lower bound for the displayed maximum,
using $q_-$ in place of $q$. If $m_0>r$, the subinterval is empty
of feasible points. When $l>v_+$, the coefficient
$B((v+u/n)/s)/s$ of the winner's radius weight may be replaced
by the lesser of itself and
\[
 \frac{(r-m_0)B((m_0+u/n)/s)}{s(l-v_+)}.
\]
Indeed this also bounds $(u-m)B((m+u/n)/s)/(s(u-v))$ by the
monotonicity in $m$ proved above. Both bounds are independent of
$q$ on this subinterval, so the two-endpoint test still applies.
The script \texttt{joint\_ten.py} uses up to six additional levels
of bisection for the radius subintervals.

\subparagraph*{Integrating the excess for eight through ten labels.}
For a candidate winner $w$ the unrestricted variables
$u=X_w$ and $z=q-s^2u^2$ are independent, with laws
$N(0,1/s^2)$ and $\chi^2_N$. Set $v=X_i$, $m=\max_{j\ne w}X_j$,
$\sigma(u,v)=[\psi(su)-\psi(sv)]/(u-v)$ and
$A(t)=\ell+d(k+4-q+s^2t^2)$. Write $P(q)$ for the interpolated
cubic average, and $\overline\lambda_2$ for an upper bound on
$\lambda_2$. For one unit of mass from $w$ to $i$ the excess over
$L_{\rm joint}(u-v)$ is at most
\begin{align*}
 &(u-v)Z(u,v,q)+A(u)(u-m)B((m+u/n)/s)/s,\\
 Z(u,v,q)&=P(q)+\overline\lambda_2\sigma(u,v)-L_{\rm joint}
                 + A(v) B((u+v/n)/s)/s .
\end{align*}
Outgoing mass is at most one. Thus maximize over zero and all
recipients, integrate against the unrestricted law and multiply by $k$.
At $k=10$ use $x=3.23$, $L_{\rm joint}=2$, $q_0=R=59$ and
$P(q)=\overline P_0+(q/R)(\overline P_R-\overline P_0)$ from
\texttt{joint\_ten.py}. In increasing degree order the coefficients
of $P_0,P_R$ in millionths are $(46540,24371,-234022,3437)$ and
$(2237120,-248323,-225908,3667)$. Use $\overline\lambda_2=1.926117$
as checked in \texttt{excess.py}. The other two cases refine $P(q)$
and keep an angular variable as detailed in Section~\ref{sec:F9}.

The $N$ coordinates other than $u,v$ have mean $-(u+v)/N$ and
sum of squared deviations $q-q_*$ with $q_*=u^2+v^2+(u+v)^2/N$.
If $N$ centered numbers are bounded above by $b$, their deficits
from $b$ have sum $Nb$, hence sum of squares at most $N^2b^2$.
Therefore
\[
 m\ge\max\{v,-u/n,-(u+v)/N+\sqrt{(q-q_*)/(N(N-1))}\}.
\]
Use panels $[l,r],[a,b],[z_0,z_1]$ for $u,v,z$ covering
$[0,M],[-U,M],[0,R]$. The widths are $(1/J,1/J,1/Q)$,
with $(J,Q)=(80,10)$ at ten labels and $(48,8)$ at eight or nine.
Put $q_l=s^2 l^2+z_0$, $q_r=s^2 r^2+z_1$, $v_2=\max(a^2,b^2)$ and
\begin{align*}
 H&=r^2+v_2+\max\{(l+a)^2,(r+b)^2\}/N,\\
 m_0&=\max\{a,-r/n,-(r+b)/N+\sqrt{(q_l-H-10^{-8})_+/(N(N-1))}\}.
\end{align*}
Then $q_*\le H$, $m\ge m_0$. Drop boxes violating $v\le u$,
$u+v\le8.24$, $v\ge-nu$, $q\le R$, $q\ge u^2+v^2$ or $m_0\le u$,
allowing $10^{-8}$ slack and bounding $v^2$ below by
$\min(a^2,b^2)-1/J^2$.

For fixed $u,v,m$ the excess bound is affine in $q$, so use both
endpoints of its enclosing interval (at ten labels, $q_l$ and
$\min(R+10^{-8},q_r)$). Each cubic average is jointly concave in
$u,v$ by integration along the segment. Use the maximum of its
midpoint tangent. In $Z$ also use $\sigma(r,b)$, replace $v^2$
in $A(v)$ by $v_2$ and use $B((r+b/n)/s)$ by monotonicity on the
nonnegative half-line. Call this upper bound $Z_+$. Set $A_+=A(r)$ and
\begin{align*}
 G(y)&=\max\{(r-a)y,(l-b)_+y\},\\
 D_0&=\max\{B((a+l/n)/s), B((b+r/n)/s)\}/s,\qquad
 D(t)=(r-t)_+B((t+r/n)/s)/s .
\end{align*}
Using $m\ge v$ and $m\ge m_0$ separately, monotonicity in $m$,
convexity of $B$, $m_0+r/n\ge0$ and positivity of $A$ give
\[
 \min\{G(Z_++A_+D_0),\,G(Z_+)+A_+D(m_0)\}.
 \tag{X}\label{E:eq:excess}
\]
For $k=10$ the affine extension up to $59+10^{-8}$ can give a
slightly negative weight to $\overline P_0$. Its tangent excess
is at most $.001$, so the error is below $10^{-10}$.

\subparagraph*{Verification and error control.}
For $k=10$, run \texttt{bash verify.sh} in \path{prior/proofs/ten/excess/}
with Python, python-flint and a C++17
compiler using binary64 round-to-nearest with no contraction or
fast math. The printed estimate from \texttt{excess.cpp} is a
diagnostic only. Its binary output stores the maximum positive
part over recipient panels, adding $10^{-8}$ before taking the
positive part and rounding up in units of $10^{-10}$.
The integration of these entries uses Arb arithmetic with
normal and chi-squared distribution functions and gives an upper
bound below $.000569$.

Here are conservative error estimates for the C++ panel calculations.
Input endpoints are integer quotients of absolute value below $60$.
Endpoint coordinates have errors below $2\cdot10^{-15}$.
For radius bounds and exclusion tests, all sums of squared
coordinates and products before subtraction have errors below
$10^{-12}$, by the triangle inequality with relative unit error
$2^{-53}$. The $10^{-8}$ margins cover these errors. In particular
the subtraction before the square root is rounded down relative
to the undiminished argument, so the computed $m_0$ exceeds an
exact lower bound by at most $10^{-13}$. For the other terms one
can propagate absolute errors using
\[
 e_{x+y}\le e_x+e_y+2^{-52}(|x|+|y|+1),
 \quad e_{xy}\le |x|e_y+|y|e_x+e_xe_y+2^{-52}(|xy|+1),
\]
with absolute values bounded by $7$ for coordinates, $60$ for
radii, and $12$ for gaps. For each cubic average, the quadratic
and cubic monomials have errors below $10^{-12}$ and $10^{-11}$
respectively, and each final tangent error is below $10^{-11}$.
In the secant division branch the denominator is at least $1/80$.
Also $0\le(sr-x)_+\le s(r-b)$ there, so the secant error is
below $10^{-11}$, including endpoint errors. If either branch
is selected at a point with $|sb-x|<10^{-13}$, both formulas
still bound the required secant up to this error.
The polynomial $B$ has $|B'|<1$ on the arguments used,
and $|A_i|,|A_w|<2$. Thus the errors in $D_0,D(m_0)$ and in
the receiving term are below $10^{-11}$, and the final
excess error is below $3\cdot10^{-9}$. This is absorbed by
the additive margin, including the error in the last scaling
and the interpolation extension mentioned above.

\subsubsection{Combining the local estimates}\label{at:E:6}
Put $h=g-C$. Use the localization of Section~\ref{sec:B}, Part VI, for
$16,17$ labels with the cutoffs of Section~\ref{E:sec:local},
$\beta=.075/n$, $c_*=2.65$ and $\tau=1.88$. We require $r_{i,g}\ge.8$.
Use \texttt{small\_coeff.py} (at $k=8,9$ use \texttt{second.py} as
in Section~\ref{sec:F9}) to check the cutoff conditions
and positivity of $D_0$ and compute $\epsilon$, $\Pr(\mathcal B)$ and
the Frobenius error bound for $B_g-B_f$ in the padded dimension.

\subparagraph*{A refinement of the perpendicular term.}
Keep the notation of the quadratic term in the new centroid directions
in Part VI and put $\psi(y)=(y-x)_+^2$. The earlier proof bounded
$|\int h_i\psi'\,d\gamma|$ on each line by
$\omega_0\sqrt{D_i}$, with
\[
 y_*=(x+\sqrt{x^2+8})/2,\quad
 L_0=4(\varphi(x)-x\Phi(-x)),\qquad
 \omega_0=\sqrt{8\varphi(y_*)(y_*-x)^2}+\sqrt{L_0}.
\]
Here $\gamma$ denotes the one-dimensional Gaussian measure.
Let $V$ be a standard normal linear form perpendicular to $y=sX_i$,
and let $c_i=\max_j Z'_j/s$ be the projected threshold.
The union bound and Gaussian regression give
\[
 \mathbb E[V^2\mathbf1_{\{c_i\ge c\}}]\le
 p(c)\colonequals\min\{1,n\Phi(-z)+nz\varphi(z)/(n-1)\},
 \qquad z=c\sqrt{k/(n-1)},\quad c\ge0.
\]
Indeed each standardized coordinate of $Z'$ has unit variance and
the sum of the squared correlations of these standardized coordinates
with $V$ is at most $n/(n-1)$.

On $c_i<x$, the integrand $h_i\psi'$ is nonpositive. To bound the
perpendicular term from below, one needs only $V>0$ on this event.
Moreover Cauchy--Schwarz gives
\[
 \left|\int h_i\psi'\,d\gamma\right|^2
 \le D_i\min\{L_0,L_1/(x-c_i)\},\qquad
 L_1=4\big[(1+x^2)\Phi(-x)-x\varphi(x)\big].
\]
This follows by bounding $\int_x^\infty 4(y-x)^2/(y-c_i)\,d\gamma$
in the two indicated ways.
Set $u_0=L_0$, $u_i=\min(L_0,20L_1/i)$ for $1\le i\le60$,
and $u_{61}=0$. One may replace $\omega_0$ in both constants
$c_\delta,c_1$ of Part VI by $\omega$, where
\[
 \omega^2=\omega_0^2p(x)+
 \sum_{i=0}^{60}(u_i-u_{i+1})\min\{1/2,p(x-(i+1)/20)\}.
\]
In the last summand use $1/2$ in place of the minimum.
Indeed, for $c_i<x$ the indicated sum of differences of $u_i$
against the corresponding upper threshold indicators bounds
the squared coefficient of $D_i$ from above by telescoping.
Multiply by $V^2\mathbf1_{\{V>0\}}$, integrate and use the
two bounds just proved. On $c_i\ge x$ use the original estimate.
Cauchy--Schwarz over the perpendicular variables gives the claim.

\subparagraph*{Assembly.}
Let $\eta=\epsilon/1.88$ and $w_*=1-\eta(n-1)>0$. The
exceptional-region and threshold bounds of Section~\ref{sec:B}, Part VI, give
\[
 \sum_{j=0}^3 E_j(h)\le3.22\delta,\qquad
 \sum_{j\ge5} n^{3-j} E_j(h)
 \le\frac{4\phi(0)}{n^2(5/6)^{5/2}\sqrt{1/6}}\delta
 \le \frac{6.17}{n^2}\delta ,
\]
using $1/n\le\sqrt{5/6}$. The mixed and quadratic terms involving
$h_b$ together cost at most
$(1.88+\epsilon)\Lambda_b+\eta\sum_{j\ge0}n^{3-j}E_j(h)$.
Keep the full second degree of $g$. Degree four absorbs its share
of that sum. On degrees one to three, apart from the linear terms
in $h$, the cost is at most
\[
 \eta(n^2-n)E_1(h)+3.22\eta n\delta+w_*E_3(h).
\]
Lemma~\ref{E:lem:weighted3} leaves a credit $w_*\gamma_1 E_1(h)$.
Since $w_*\le1$, apply the joint estimate to the entire nonnegative
line cost together with the cross terms. Using
$E_1(h)=2\mu\delta/n-F\xi_g$ gives
\begin{align*}
 A_{\rm loc}&=1+[c_1+\eta(n^2-n)-w_*\gamma_1]/n^2,\qquad
 C_0=\lambda_2 x m,\qquad b_{\rm loc}=1-\eta,\\
 L&=L_{\rm joint}+c_\delta+3.22\eta n+
          (1+\eta)6.17/n^2+2n\mu(A_{\rm loc}-1).
\end{align*}
The scripts \texttt{combine.py} and (for the supplementary rows)
\texttt{second.py} enclose $A_{\rm loc},C_0$ within $10^{-12}$
below the reported values and round $L$ up, $b_{\rm loc}$ down.
The checks $L>0$ and $L\epsilon/(2n\mu\cdot.05)<2-1.88-\epsilon-.1$
allow the polar substitution of Part VI, giving
\begin{align*}
 n^3(S(f)-S(C))\ge{}&
 b_{\rm loc}n^3z_g^2/k^2+A_{\rm loc} n\mu^2\xi_g-C_0(\xi_g+v_g)
 +n\|\Pi_2g-B^*\|_2^2\\
 &-\frac{L\mu}{2}\left[2(1-\sqrt{1-\xi_g})+
 \sqrt{1-\xi_g}\,\mathcal U_g/n\right]+.1\Lambda_b-D_* ,
\end{align*}
where $\mathcal U_g=\|\sqrt{P+H_g}-P\|_F^2$ and $D_*$ is the
additive error in the table. In the scalar comparison obtained by
dividing by $F$, use $D_*/F\le .002165$ for the second ten-label row.

\subsubsection{Using the slack in the quadratic comparison}\label{at:E:7}
\label{E:sec:slopes}
For $8\le k\le12$ we retain a nonnegative term in the second-degree
identity of Section~\ref{E:sec:matrix-entry}. Use the data of $g$,
$F_x(y)=-(x-y)_+^2/2$ and $\psi(y)=(y-x)_+^2$. Then
\begin{equation}\label{E:eq:slack}
 \EE Y^2-m_2=-2x\Delta+\EE[\psi(Y)-\psi(Y_*)]
          +2\{\EE F_x(Y_*)-\EE F_x(Y)\}.
\end{equation}
The last difference can be bounded by perturbing the scores label
by label. Use the following parameters.
\[
\begin{array}{c|rrrrrrrr}
 k&x&a&b_*&t_0&\epsilon&\kappa&\epsilon_0&\text{panels}\\\hline
 8&3.05&2.98&1.105&-.6117&.229&.261&.000114&2400\\
 9&3.10&3.00&1.16&-.61&.188&.249&.000136&2400\\
 10&3.78&3.26&1.16&-.61&.027&.213&.000046&1900\\
 10&3.23&3.04&1.16&-.61&.121&.258&.000106&1900\\
 11&3.88&3.40&1.26&-.61&.031&.200&.000040&1700\\
 12&4.02&3.56&1.26&-.60&.026&.167&.000027&1600
\end{array}
\]
\begin{lemma}\label{E:lem:slopes}
For $j\ge0$ such that $j\max_i|r_i-1|\le .7$,
\[
 \EE F_x(Y_*)-\EE F_x(Y)\ \ge\
 -\epsilon\Delta+s^2\left[
  (\mu j-\kappa j^2)v
  -\frac{b_*j}{k}\sum_i(r_i-1)z_i-\epsilon_0\right].
\]
\end{lemma}
\begin{proof}
Let $G$ be a common independent standard normal and put
$U_i=\langle u_i,X\rangle/s+G/\sqrt k$. Each $U_i$ is standard
normal. Write $H(t)=-(a-t)_+^2/2$ and $A(y)=s^2\EE H(y/s+G/\sqrt k)$.
The derivative
$A'(y)=\EE(sa-y-G/\sqrt n)_+$ is at most $F_x'(y)+\epsilon$.
Indeed the maximum difference occurs at $x$ and equals
$\{\phi(z)-z\Phi(-z)\}/\sqrt n$ with $z=\sqrt n(x-sa)$.
Apply the stochastic comparison $Y\le_{\rm st}Y_*$ to
$F_x(y)+\epsilon y-A(y)$, which is increasing. The regular scores
after scaling and adding the common coordinate are independent normals, so
\[
 \EE F_x(Y_*)-\EE F_x(Y)
 \ge s^2[\EE H(M)-\EE H(U_I)]-\epsilon\Delta,
\]
where $M$ is the maximum of $k$ independent standard normals.
Here $I$ is sampled according to the assignment independently of $G$
conditionally on the original input.

For $|u|\le .7$, majorize $H(t)+u(t-b_*)$ by its running maximum
$H_u(t)$. If $u\ge0$ no change is needed. If $u<0$, flatten the
function after $a+u$ at the height $u(a-b_*)+u^2/2$.
We claim the following upper bound on the grid
$\eta_i\in\{j'/40:-28\le j'\le28\}$,
\begin{equation}\label{E:eq:pricecurve}
 \EE\max_i H_{\eta_i}(U_i)
 \le \EE H(M)+\frac1k\sum_i[\eta_i(\mu-b_*)+\kappa \eta_i^2]
            +\epsilon_0-\kappa/6400 .
\end{equation}
With this bound, round $j(r_i-1)$ randomly to the adjacent grid
points, preserving its mean. The extra variance is at most $1/6400$.
Use the unflattened value at the selected label as a lower bound
on the maximum. Since $\EE[g_iU_i]=\mu r_i/k$ and
$\EE g_i=(1+z_i)/k$, taking expectations gives precisely the lemma.

We prove \eqref{E:eq:pricecurve}. At the negative level $H(t)$ for
$t<a$, the condition $H_u(U_i)\le H(t)$ corresponds to
$U_i\le T_u(t)$, where
\[
 v_u=2u(a-b_*)+u^2,\qquad
 T_u(t)=a+u-\sqrt{(a-t)^2+v_u}.
\]
Take $T_u=+\infty$ for a negative radicand and ignore isolated
boundary levels in the integral. Use the same common-coordinate
tilt as in Section~\ref{at:E:2.4}, with increasing concave $\Lambda$ and
$\Lambda(+\infty)=0$ (Section~\ref{sec:B}, Part I). If
$T_{\eta_i}(t)+q(t)>0$ for all $i$, then $e^z\ge1+z$ gives
\[
 \PP\{\max_i H_{\eta_i}(U_i)\le H(t)\}\ge
 \Phi(t)^k\left[1+\sum_i
   \{\Lambda(T_{\eta_i}(t)+q(t))-\Lambda(V(t))\}\right].
\]
Pass to the limit for infinite thresholds. We check positivity
below on $[t_0,a)$. Dropping the probability below $t_0$ costs
at most, by concavity of $\log\Phi$,
\[
 E_-=\Phi(t_0)^k
 \left(\frac{a-t_0}{kq(t_0)}+\frac1{(kq(t_0))^2}\right).
\]
For positive levels use the union bound. The cost per label
$P_u=\EE(H_u(G))_+$ vanishes for $u\le0$. Otherwise, setting
$y=a+u-\sqrt{v_u}$ gives
\[
 P_u=(u+a-y)L_1(y)-L_2(y)+L_2(a),\qquad
 L_i(t)=\EE(G-t)_+^i/i,\quad i=1,2.
\]
This follows by integrating the derivative of the unflattened
function above its zero $y$.

Integrate the negative levels using $dH(t)=(a-t)\,dt$ and set
$w(t)=(a-t)\Phi(t)^k$. It remains to verify
\begin{align*}
 D(u)&= k\left[P_u+\int_{t_0}^a w(t)
      \{\Lambda(V(t))-\Lambda(T_u(t)+q(t))\}\,dt\right]\\
     &\qquad-u(\mu-b_*)-\kappa u^2,\\
 E_-+\max_u D(u)+\kappa/6400 &<\epsilon_0 .
\end{align*}
The checks use \path{slopes/verify_price.py} for $10\le k\le12$,
\path{nine/slopes/price.py} for $k=9$ and \path{eight/final/price8.py}
for $k=8$. Always $D(0)=0$ exactly. For the first integral use complex balls. For
the second one we need a lower bound. Subdivide uniformly as in the
table and split also at the end of the finite part of $T_u$. For
$u<0$, $T_u$ is convex there and its midpoint tangent is a lower
bound. For $u>0$ it is concave, so use the chord. Add the midpoint
tangent of the convex $q$. At both endpoints apply an affine
lower interpolation of $\Lambda$ between bracketing nodes
$V(i/7000)$, checking the brackets by interval arithmetic.
This verifies positivity of the arguments and gives, by concavity
and monotonicity, a nonpositive affine lower bound on each panel.
Multiply it by the chord of $w$ raised by
$\sup(-w'')_+\,(\Delta t)^2/8$, an upper bound on $w$.
The product of affine functions is integrated exactly using
the two endpoint weights. The truncated integral for $\mu$ outside
$[-14,14]$ costs less than $10^{-25}$. This proves the stated check.
\end{proof}

\subparagraph*{Insertion in the local bound.}
In the scaled variables of Section~\ref{at:E:2}, if the left side contains
$a_0X_0+b_0\|Z\|^2-c_0V_0+2u_0\langle W,Z\rangle$
and the right side is $d_0$, let
\[
 C_1=\frac{2\lambda_2 k}{n^2\mu^2},\qquad
 e_0=\frac{\epsilon C_1\mu}{2s}.
\]
After dividing the scaled energy by $F$, the last term of
\eqref{E:eq:slack} and Lemma~\ref{E:lem:slopes} permit the replacement
\begin{align*}
 a_0&\gets a_0-e_0,&
 c_0&\gets c_0+e_0-C_1(\mu j-\kappa j^2),\\
 u_0&\gets u_0-\frac{C_1 b_* j\mu}{2\sqrt k},&
 d_0&\gets d_0+n^2 C_1\epsilon_0 .
\end{align*}
Use $j\in\{3,4,5\}$ at $k=11,12$ and $j\in\{2,2.5,3,3.5\}$
at $k=8,9,10$ (omit $3.5$ at eight), always checking
$j\sqrt{kv}\le .7$. In table order round the increases in $d_0$
up to $.00160,.002,.00078,.00174,.0008,.00055$.
Keep also the original inequality, which drops the nonnegative
difference and is useful on boxes touching zero.

\subsubsection{Completing the scalar comparison}\label{at:E:8}
\paragraph{Quantities that enter the check}\label{at:E:8.1}
We specialize the scalar argument of Section~\ref{sec:B}, Part VI.
Abbreviate the scaled variables $X_0,Y_0,V_0$ by $X,Y,V$.
Write $r=k/(k-2)$ and $\delta=\operatorname{diag}H$, $e=\|\delta\|$,
$T=\|H\|_F^2$. The centered matrix $rP\operatorname{diag}(\delta)P$
has diagonal $\delta$ and is orthogonal to centered zero-diagonal
variations. Hence $T\ge r e^2$, its squared norm.
For either assignment we have an upper bound of the form
\[
 aX-\frac L{2n\mu}Y+b\|Z\|^2-cV+2u\langle W,Z\rangle
        -R_1T-R_2e^2+\mathcal E_b\le d .
\]
Globally this is \eqref{E:eq:kernel-profile} with $L=R_1=R_2=\mathcal E_b=0$.
Locally $a=A_{\rm loc}-c$, $c=C_0/(n\mu^2)$,
$b=p^2 b_{\rm loc}$, $u=0$, $\mathcal E_b=.1\Lambda_b/F$ and
$d=D_*/F$ before the optional modification of Section~\ref{E:sec:slopes}.
The change to localized centroids uses the Frobenius error $B_0'$
computed by the local scripts. As proved in Part VI, the upper
bounds $\lambda$ for $|\xi|$, $v_1$ for $v$ and $T_1$ for $T$ are
updated by
\[
 \lambda'=\lambda+2B_0'/F,\quad v_1'=(\sqrt{v_1}+B_0'/\sqrt F)^2,
 \quad T_1'=(\sqrt{T_1}+4nB_0'/\sqrt{F(1-\lambda)})^2 .
\]
Use the updated quantities below. With $\eta_0=(n-1)/n$ put
\begin{align*}
 G_0&=\frac{\lambda_2^2}{2kp^2\mu^2(1+\alpha e_1/p)^2},\\
 R_1&=\frac{L\sqrt{1+\lambda}}{2\mu}
 \left(\frac{\eta_0}{(1+\sqrt{1-\sqrt{\eta_0 T_1}})^2}
             +\frac{1-\eta_0}4\right)-(1-s_0)G_0,\\
 R_2&=G_0\left((1-s_0)r+\frac{e_1^2}{s_0 k^2p^4}\right),
\end{align*}
where $s_0=.01$ unless otherwise specified. Take $\alpha=1$ for $k\ge11$ and $.633$ for $8\le k\le10$. To justify that improvement,
in the proof of the quadratic residual estimate of Part VI,
the projection to the centered zero-diagonal matrices annihilates
every diagonal entry of $Q R_* Q$. For $i\ne j$,
\[
 Q_{ii} Q_{jj}\le 1+\frac{\delta_i+\delta_j}{2p}
       \le 1+\sqrt{\frac{k-2}{2k}}\, e/p
\]
by the arithmetic-geometric mean and $\sum_i\delta_i=0$.
Indeed the square root is at most $\sqrt{.4}<.633$ for $k\le10$.

The width tests in Section~\ref{sec:B}, obtained either by covariance
interpolation or by interpolation of edge lengths, give
\[
 Y\ge K_1T+\beta_1ke^2-\ell_1\langle\delta,Z\rangle
              -\ell_2e\|Z\|-\epsilon_1\|Z\|^2 .
\]
They are used only with their stated restrictions. Here is the
ordinary final test, after optionally substituting the length
test for a fraction of $aX$ as in Part VI. With $e\le e_1$ let
\[
 v_-=\frac{1-\lambda}{(1+\sqrt{1+e_1/p})^2},
 \quad v_+=\frac{(1+\lambda)^2}{(1+\sqrt{(1-\lambda)(1-e_1/p)})^2},
 \quad \omega=\max(1-2\sqrt{v_-},2\sqrt{v_+}-1).
\]
Write $v_c=c_+v_++(c-c_+)v_-$. For
$J=a-L/(2n\mu)\ \pm\,1.02\lambda(a/4+1.03 c_+v_+)$
use the whole indicated interval. Require $J>0$ and $b>J\epsilon_1$.
Bounding the length and signed cross terms as in Part VI and
minimizing over $Z$ gives
\begin{align*}
 C_1T+C_2e^2+\mathcal E_b&\le d,\quad C_1=JK_1-R_1,\\
 C_2&= k(J\beta_1-v_c)-R_2-
 \frac{(|J\ell_1-u\sqrt k|+J\ell_2+|u|\sqrt k\,\omega)^2}
      {4(b-J\epsilon_1)} .
\end{align*}
On each box use lower endpoints for $C_1,C_2$ and minimize the
affine function on the polygon $T_0\le T\le T_1$,
$e_0^2\le e^2\le\min(e_1^2,T/r)$. A strict contradiction excludes
the box. When $T_0=d=0$, use $C_1>0$ and $C_1+C_2/r>0$.
These imply $T=e=\mathcal E_b=0$.

\paragraph{Additional rows for the width estimate}\label{at:E:8.2}
\label{E:sec:widthx}
The rows \texttt{w8} through \texttt{w13} and \texttt{z1} use the enhanced estimate
of Part VI, with the following refinements in \texttt{plus4.py}.
All seven records satisfy $h^2+d^2<.46^2$ and use option
\texttt{enhanced=2}. The integrated tail bound with factor $4$
in Part VI therefore suffices. The checks use the more conservative factor $6$.

Use the notation of the finite Gaussian maximum estimate there.
For a fixed $t$, write $\lambda=\varphi(t)/\Phi(t)$, $c=b-\lambda$,
$r=1+u$, $y=(t+cu)/\sqrt r$, $A=\varphi(y)/\Phi(y)$,
$B=A(A+y)$ and $L=\log\Phi(y)$.
First, the direct enclosures of $L''$ and the Hermite coefficients
$m_j$ may be intersected with those obtained by evaluation at the
midpoint of the $u$ panel plus the radius interval times their
derivative. For $L''$ we need only improve its lower bound. We use
\begin{align*}
 y'''&=(9c\sqrt r/4-15y/8)/r^3,\\
 L'''&=Ay'''-3B y'y''-[A-B(2A+y)](y')^3,\\
 m_j'&=(m_{j+2}-m_jm_2)/2-b(m_{j+1}-m_jm_1).
\end{align*}
For the last identity put $F(u,z)=e^{\lambda z}\Phi(y-z/\sqrt r)$.
The generating function of $m_j$ is $F(u,z)/F(u,0)$ and
$F_u=F_{zz}/2-bF_z+(b\lambda-\lambda^2/2)F$.

Second, apply $e^x-1\ge x$ to the diagonal factor as in Part VI.
For a single coordinate $u$ the resulting second-order contribution
is
\[
 u^2 \int_0^1 (1-v)\int_{-2}^{10}\Phi(t)^k L''(vu)\,dt\,dv.
\]
For each sign and each of $M$ equal panels of $|u|$ on $[0,d]$,
let $a_j$ be the integrated lower bound for the inner integral
on that signed panel, indexed by $0\le j<M$. Whenever
$j/M\le v\le (j+1)/M$, the panel of $vu$ can be chosen
with index at most $j$. Thus we use the smaller of the two
signed bounds
\[
 \sum_{j=0}^{M-1} \frac{2M-2j-1}{2M^2}
                 \min_{0\le i\le j}a_i
\]
as the coefficient of $u^2$. The exponential bounds for the
diagonal factor multiplying graph terms are unchanged.

Finally, in the absolute graph estimates use, for each $j\ge2$,
a bound on $e^{-\eta u^2/d^2}|m_j(u)|$ and pay $e^\eta$
once per graph. This follows from distinctness of its vertex
labels before dropping any restrictions in the summation, and
$\sum_i u_i^2\le d^2$. We use $\eta=.2$ and, for the triangle,
also take the better of $.2$ and $.1$. Keep the original derivative
bound on $m_1$ and the ordinary unsigned and signed bounds in the
separate two-vertex comparisons.

\paragraph{A signed length test}\label{at:E:8.3}
\label{E:sec:twelve-global}
We give the calculation used globally at $k=11,12$ and, with the
changes below, for the smaller cases. Keep the notation of Section~\ref{at:E:8.1},
$X=Y-Y^2/(4n^2)$ and $|\xi|\le\lambda<.02$.
The following identity permits a different multiplier on each row
while retaining the signed price terms.
With $U_i=(1+r_i)/(1-\xi)$ one has
\[
 \delta_i=\frac{U_i W_i}{\sqrt{k}}+\frac{p\xi}{1-\xi},
 \qquad
 \sum_i\frac{U_i^2 W_i^2}{k}
 =e^2+\frac{n^2\xi^2}{k(1-\xi)^2}.
\]
Indeed $r_i^2=(1-\xi)(1+\delta_i/p)$ and $\sum_i\delta_i=0$.

Take trial lengths $r_i'=1+j_i(r_i-1)$ with $|r_i'-1|<.4$,
in the original unit centroid directions. Apply the length test for
possibly uncentered trial rows of Part VI with $a_1=1.26,\ x_0=-.5$,
preserving each signed term. This gives
\[
 X\ \ge\
 \sum_i \left(D_iW_i^2-
 \frac{2p a_1 j_i}{\sqrt{k}} W_i Z_i\right)-E_0,
 \qquad D_i=\beta_i j_i^2-(j_i-1)^2,
\]
\[
 E_0=n^2\left[\frac{2(.309)^k}{\mu}
 \left(\frac{1}{.35 k}+2.26\right)+10^{-20}\right].
\]
Here $\beta_i$ is a lower bound for the length coefficient evaluated
at $r_i'$. The common-coordinate shift from Section~\ref{at:E:2.4} works for arbitrary
trial rows. The omitted lower
linear term uses $P_i\le a_1$, the variance increment at least $-1$
and $V(x_0)<2$. The inequalities
$\Phi(-.5)<.309$ and $\varphi(.5)>.35$ give the stated $E_0$.
The directions exist since $\max_i|r_i-1|\le\sqrt{k v}<.2$.
The script \texttt{fine.py} uses the same Taylor remainder and
lookup estimate for $\beta_i$ as in Part VI, with $r_i'-1$ panels
of width $1/500$, integration mesh $1/1200$ through $5$ followed by
$1/10$ through $24$, and the lookup mesh $1/2400$ on $[-50,17]$.
The true integration endpoint is $-.5$, which is used in these
coefficient estimates. Compare \texttt{fine126.txt} with the output of
\texttt{python3 fine.py 1.26 12} in \texttt{final}. Append \texttt{11}
in \texttt{lower/final} and \texttt{11 10} in \texttt{ten/final}.

In the inequality of Section~\ref{at:E:8.1} retain $L,R_1,R_2$ in the local
case and set all three to zero globally. Discard $\mathcal E_b\ge0$
for this test. Use the width estimate there with coefficients
$(K_1,\beta_1,\ell_1,\ell_2,\epsilon_1)=(t,\beta,\ell,E,\epsilon)$.
Choose $0\le x<a$ and spend $xX$ on the length bound. The remaining
$X,Y$ terms give $JY$ with
\[
 J=(a-x)(1-Y/(4n^2))-L/(2n\mu).
\]
Enclose $J$ within $1.02(a-x)\lambda/4$ of $a-x-L/(2n\mu)$ and
require $J>0$, $B=b-J\epsilon>0$.
Put $\eta=.001$. For each panel choose $j_i$ so that the same
real number $q$ satisfies
\[
 k(xD_i-c)-\frac{1+\eta}{4B}
   (2\sqrt{k}\,u-2xj_i p a_1-J\ell U_i)^2
 \ \ge\ q U_i^2
\]
throughout that panel. Since $Z$ is centered, the common summand in
$\delta_i$ disappears. Minimizing in $Z$ and using
$(s+t)^2\le(1+\eta)s^2+(1+1/\eta)t^2$ for the two contributions
to the linear coefficient gives
\[
 (Jt-R_1)T+
 \left(kJ\beta+q-R_2-\frac{(1+1/\eta)(JE)^2}{4B}\right)e^2
 \ \le\ d+xE_0+
 \frac{(-q)_+ n^2\lambda^2}{k(1-\lambda)^2}.
\]
This estimate allows a negative $q$. The extra term on the right
accounts for the constant component of $(U_iW_i)_i$.

For $k=11,12$ use \texttt{global12.py} and \texttt{gx.py}.
For the bound on $T$ and for boxes with upper endpoint above $.64$
use the earlier global check with width rows \texttt{f8}, \texttt{f10}
and \texttt{f11}. Below that cutoff use the length interpolation
for the available rows and the shifted global profile with its
quadratic credit when available. In a box with $e\le e_+$ and
$v\le v_+$ divide $r_i-1$ into panels of width $1/160$, clipped at
\[
 |r_i-1|\le
 \min\big\{\sqrt{k v_+},\ 1-\sqrt{(1-\lambda)(1-e_+/\sqrt p)}\big\}.
\]
This follows from $|\delta_i|\le\sqrt p\,e_+$ and the identity for
$r_i^2$ above, by Cauchy--Schwarz for the positive
deviation as well. Test $x/a=0,.05,\ldots,.95$ and
$j_i=2,2.2,\ldots,4.8$. In the length table use the minimum coefficient
over all panels from a certified lower endpoint of $j_i(r_i-1)$ onward.
When $l\le U_i\le h$ the left side of the preceding row inequality
is concave in $U_i$. For each multiplier let $q_0$ be the smaller
endpoint value after division by $U_i^2$. If $q_0\ge0$, convexity
of the square proves the bound with $q_0$. For $q_0<0$, the undivided
left side is at least $q_0 h^2$, giving the bound with $q_0h^2/l^2$.
Take the best choice on each panel and then the minimum over panels.
A box is excluded when the last displayed comparison of $T,e^2$
fails strictly throughout it, checking each coefficient at its adverse
endpoint. The final ranges are given in Section~\ref{at:E:9}.

\subsubsection{Final checks}\label{at:E:9}
\paragraph{Thirteen through fifteen labels}\label{at:E:9.1}
\label{E:sec:finish13}
The table lists the transition values $T_b$ and the numbers of
boxes visited, including parents. For $k\ge13$ the single entry
counts both stages together.
\[
 \begin{array}{c|rrr}
 k&T_b&\text{global}&\text{local}\\\hline
 10&.37 &110&125\\
 11&.345&66&63\\
 12&.35 &92&49\\
 13&.35 &\multicolumn{2}{c}{71}\\
 14&.40 &\multicolumn{2}{c}{19}\\
 15&.40 &\multicolumn{2}{c}{17}
 \end{array}
\]
For $13\le k\le15$, \texttt{replay.py} in the final directory
recomputes the width rows of Section~\ref{sec:B}, Part VI, using
$h^2+d^2<.46^2$, positive output coefficients and the current
dimension in each integral and tail. The pairing bounds hold also
when a sum over distinct labels is empty. Omit any missing pairs
of coefficients. Apply \texttt{low}, \texttt{basic}, \texttt{shift}
and the common quadratic test on boxes satisfying their hypotheses.
Use two-sided $10^{-12}$ enclosures or bounds in the required direction.
The local estimate uses \texttt{combine.py} and the residual from
the sum constraint. The signed width and partial length substitutions
of Section~\ref{at:E:8} apply, with $\theta>0$ allowed even above $T=.30$
when $\sqrt{T_1}+\theta r e_1<1$.

For all six cases the global test gives $T_f\le T_b$. Check
$(1-\lambda)(1-\sqrt{T_b})>.0025$ and $\sqrt{k v_1}<.20$ with
the exceptional-region bounds. The local test then forces
$T_g=e_g=0$ and zero exceptional score loss. The strict mass
coefficient forces $Z_g=0$. Width and energy give $Y_g=0$ in the
scaled notation of Section~\ref{at:E:8}. The polar estimate forces zero loss
of winning score, hence $f=C$ in that frame by uniqueness off ties.

\paragraph{Ten labels}\label{at:E:9.2}
The global test in \texttt{glob10.py} uses \texttt{extra} with
quadratic credit where available and rows \texttt{f11}, \texttt{w8},
\texttt{w10} through \texttt{w13}. Use the ordinary test if the upper
endpoint of $T$ exceeds $1.35$ and the signed test below this cutoff.
The profile applies since $v\le.002336$ gives $\sqrt{10v}<.154$.

Locally \texttt{case10.py} uses \texttt{f8}, \texttt{f10},
\texttt{f11}, \texttt{w8} through \texttt{w13} and \texttt{z1}.
This last row uses the same enhanced computation with
$(h,d,b,N)=(.115,.102,.61,7)$, integration parameter $690$ and
$16$ panels per side. Check the covariance interpolation conditions
also for $\theta=.8,1,1.1,1.2,1.5,2$. On boxes away from $T=0$
allow the diagonal profiles, using the ordinary test even when $c<0$.
For $T_0>.10$ apply the signed test of Section~\ref{at:E:8.3} with $s_0=.02$
on selected local profiles. Try $100x/a=15,20,25,30,35,40,55$ and
minimize at adverse endpoints since the coefficients may have either sign.

We also sharpen the cost of the covariance interpolation
using a trace constraint. Both $H$ and the least-norm diagonal
correction $J_0$ of Part VI are traceless on $\mathbf1^\perp$.
For any traceless symmetric matrix $D$ of order $n$,
$\|D\|_{\rm op}\le\sqrt{(n-1)/n}\,\|D\|_F$ by applying Cauchy--Schwarz to the remaining eigenvalues. Thus in the Sylvester equation
estimate for the change of square roots in Part VI we use
\[
 B_\theta=
 \frac{1.003\,\theta^2 r p}
 {(\sqrt{1-\sqrt{\eta_0 T_1}}+
 \sqrt{1-\sqrt{\eta_0 T_1}-\theta\sqrt{\eta_0 r}\,e_1})^2}.
\]
Here $\|J_0\|_F=\sqrt r\, e$ and $\sqrt{1+\lambda}<1.003$ follows
from the verified $\lambda<.006$. All denominators are positive
under the original range checks. Either joint row is valid locally.
Add the joint and slope errors for that row.

\paragraph{Eleven and twelve labels}\label{at:E:9.3}
Use Section~\ref{E:sec:twelve-global} and the local profiles of
Lemma~\ref{E:lem:slopes}. At $k=11$ use \texttt{quad} and width
rows \texttt{f8}, \texttt{f10}, \texttt{f11} and \texttt{w10}
through \texttt{w13}. Covariance interpolation also permits
$\theta=.8,1,1.2,1.5,2$ when $T_1<.04$. Retest all cutoff and
spectral restrictions at each use.

\paragraph{How to check the proof}\label{at:E:9.4}
From \path{endpoints/prior/proofs/} in the \hyperref[intro:code]{computational supplement},
run \texttt{bash replay.sh} to regenerate
the enclosures, or \texttt{bash replay.sh summary} to check the final
comparisons with saved inputs.

\Needspace{9\baselineskip}
\subsection{Nine labels and the joint transfer estimate}\label{sec:F9}

\subsubsection{The endpoint and the two comparisons}\label{at:F9:1}
Use the notation of Section~\ref{at:E:2} for $k=9$, $n=8$.
Write $S=S_{-1/n}$, $M=M_*$ and $r=k/(k-2)$. Use Part VI of Section~\ref{sec:B} for the width estimates.
\begin{theorem}\label{F9:main}
Every fuzzy partition satisfies $S(f)\ge S(C)$, with equality
only for the regular partition up to unused coordinates, orthogonal
maps, permutations and null sets.
\end{theorem}
Assume $S(f)\le S(C)$. The joint axial and radial test controls
the lengths and masses. A width estimate using labelled graphs
then bounds the Gram distortion $T_f$. The table gives the required
global bounds, including the eight-label row proved in Section~\ref{sec:F8}.
Here $\xi\ge-v$ by $\Delta\ge0$ in Section~\ref{sec:E}. The polar loss $D_f$
is defined on page~\pageref{intro:map}.
\[
 \begin{array}{c|c|rrr|c}
 k&r_i& v\le & z\le &|\xi|\le &T_f<\\\hline
 9&[.867,1.100]&.002169&.06811&.003272&.46\\
 8&[.821,1.129]&.004508&.07969&.005923&.40
 \end{array}
\]
In this range the local argument rules out $T_g\ge.022$ for the
localized assignment $g$. For smaller $T_g$ a last scalar estimate
bounds the polar loss $D_f$ within the radius in Theorem~\ref{L:thm}.

\subsubsection{The global estimate}\label{at:F9:2}
Use the rows $AX_0+B\|Z\|^2-CV_0+2U\langle W,Z\rangle\le E$ of
Section~\ref{at:E:2} without its optional common quadratic correction.
The nine-label checks include the matrix tests, odd-energy and
one-variable bounds and all input restrictions on $|r_i-1|$.
The strengthened row \texttt{r15} below needs
$\max_i|r_i-1|\le.150$ and gives, to within $10^{-12}$ per entry,
\[
 (A,B,C,U,E)=(.399689304041,.771410736340,.064560934956,
 -.130014117655,.074128639061).
\]
\paragraph{The joint axial and radial test}\label{at:F9:2.1}
\label{F9:sec:joint-axial}
Use the radial polynomial $R_i$ in the orthogonal complement of
the centroid to strengthen the axial dual in Section~\ref{at:E:2.2}.
Take a row with positive \texttt{shift} and write
$t_0=\mathtt{tau}$, $v_0=\mathtt{shift}/n$,
$e=(1,-t_0,0)^\top$, $V_e=e^\top V$ and
$T'_{i2}=T_{i2}-VR_i/k$.  Then
\[
 \sigma_i=k\EE[f_i(1-t_0x_i)R_i]-V_e
       =k\langle e^\top T'_{i2},R_i\rangle.
\]
Use the same bound $Q_{\rm ax}$, with the following replacement
of the expression to be majorized.  For each $|s|\le95$ there exist
$b\in\mathbb R^3$ and $\lambda\ge0$ for which
\begin{align*}
 &k\EE\left[2s\mathrm{He}_3(x)-2b^\top P(x)-6k\tau_0(x)
                        -2\lambda(1-t_0x)R\right]_+\\
 &\qquad{}+2b^\top M'+b^\top\mathcal D^{-1}b
        +2\lambda V_e+v_0\lambda^2/6-2sH-s^2\le Q_{\rm ax}.
\end{align*}
Here $x$ is standard Gaussian, $R$ has the law of $R_i$ and
the variables are independent.  As in the scalar dual test
we insert $f_i$ in the positive-part inequality and take
$s=k\EE[\mathrm{He}_3(x_i)f_i]-H$. Dividing by $6k^2$ leaves
the extra term
\[
  2d_i\langle e^\top T'_{i2},R_i\rangle-v_0d_i^2,
       \qquad d_i=\lambda/(6k).
\]
This term is absorbed by the matrix remainder with $M_2$, since
$e^\top M_2^{-1} e\le v_0$ and $\|R_i\|_2=1$.

\subparagraph*{Numerical verification.}
The witnesses interpolate jointly in $b$ and $\lambda$.
The same interpolation bound in $s$ applies by convexity.
Write $R=(Z-q)/\sqrt q$ where $Z$ is gamma with shape $q=(n-1)/2$
and unit rate. On each of the three polynomial pieces the integrand
is $[G(x)-b_*(x)R]_+$ with $G$ cubic and
$b_*(x)=2\lambda(1-t_0 x)$. For a panel $[a,b]$ inside a piece,
replace $G$ by its secant plus
$(b-a)^2\max(0,-G''(a),-G''(b))/8$.
Convexity of the positive part bounds the integral by the
linear interpolation of the two endpoint expectations against the
Gaussian measure, using the exact Gaussian mass and first moment on
the panel.

At an endpoint let $v$ be the shifted value of $G$ and
$w=b_*$. If $w\ne0$ set $z=q+v\sqrt q/w$.
For $z>0$ put $p=\Gamma(q,z)/\Gamma(q)$ and
$u=z^qe^{-z}/(\sqrt q\,\Gamma(q))$.
The expectation is $v(1-p)+|w|u$ for $w>0$ and
$vp+|w|u$ for $w<0$, by the incomplete gamma recurrence.
For $z\le0$ the expectation is $v_+$. In ambiguous cases or
for $w=0$ use the bound $v_++|w|$ from $\EE|R|\le1$.
The tail beyond $|x|=12$ contributes less than $10^{-21}$ before
multiplication by $k$. Indeed one can drop $-6k\tau_0$ and use
$|s|<100$, $\|b\|_\infty,\lambda<10^4$, $0<t_0<1$ and
$\EE|R|\le1$.  The programs \texttt{verifyR.py} and
\texttt{rverify.py} implement these checks. In \path{nine/kernel/} run
\texttt{python3 checkR.py ../../prior/proofs/ratios/ratios.csv}.

\paragraph{Entry for nine labels}\label{at:F9:2.2}
\label{F9:sec:entrynine}
Use the panel tests of Section~\ref{at:E:3} with profiles \texttt{seed9},
\texttt{g3}, \texttt{o0}, \texttt{w18}, \texttt{w15}. The first uses the refined
matrix estimate without changing scores. The rest use the
change of score integrated in $y$, with $|r_i-1|\le u/1000$ for
the indicated column $u$. The coefficient normalization and
accuracy $10^{-12}$ are unchanged. We prove
\begin{equation}\label{F9:eq:nine-entry}
 .858\le r_i\le1.105,\quad
 v\le .002479,\quad z\le .071957,\quad \xi\le .003660 .
\end{equation}

\subparagraph*{Starting estimate.}
At $\theta=1/8$ the odd energy bound, keeping just the constant
term on the even side, gives
\[
 (1-K_o)z^2/k^2\le S(C)-1/k+H_o .
\]
The upper half-line estimate at mass $(1+z)/k$ now gives
$r_i\le1.70$. Take $\theta=.8$, $H=1.15$ and $h=2.2$ in the
two-sided quadratic test of the entry argument. Replace
$-A_3+(1/2-1/k-A_2)/n$ by
$R_*=n^3(S(C)-1/k)+n^2F-nA_2$ using the lower bound on the
cut probability. To bound $\EE(H-Y_*)_+^2$ take $b_0=.55$ and
$W(u)=\EE(u-b_0-Z/\sqrt n)_+^2$ for a standard normal $Z$.
Let $D$ be the maximum of $r^2/W(l)$ over the 2000 equal panels
$[l,r]$ of $[0,H]$. Then
\[
 \EE(H-Y_*)_+^2\le D\,\EE(H-b_0-M/\sqrt p)_+^2.
\]
Indeed $Y_*\ge0$, and $M/\sqrt p$ has the distribution of
$Y_*+Z/\sqrt n$ with independent summands.

For $T(y)=(H-y)_+^2+(y-h)_+^2$, $0<t<1$, put
\[
 b=H-(1-t)a,\quad d=H^2-(1-t)a^2,\qquad
 L(y)=ty^2-2by+d,\qquad P=\EE(L(Z)-T(Z))_+ .
\]
Below $H$ the difference is $-(1-t)(y-a)^2$.
On each other interval integrate the quadratic over the region
above zero, using
$\int_s^\infty L\,d\gamma=(t+d)Q(s)+(ts-2b)\varphi(s)$.
By $f_i\le1$ the expectation of this positive part on label $i$
is at most $P$. Thus the brace in the two-sided test multiplied
by $k$ is at least $y_0+y_1z_i+y_2r_i$, where
\begin{align*}
 y_0&=\lambda_2\big(tm_2+d-kP-k\lambda_2t^2/(2n)\big),\\
 y_1&=\lambda_2(t+d),\qquad y_2=-2b\lambda_2m .
\end{align*}
Use $k\EE[Y^2\mathbf1_{I=i}]=m_2+z_i+k\sqrt2 e_i$
and complete the square against $kn e_i^2$. The verifier tests
$t\in\{.45,.55,.65,.75,.85\}$ and
$a\in\{0,.2,.4,.6,.8,1\}+.0001$, also allowing zero for the
whole lower bound.

\subparagraph*{Widths.}
Use $r_i'=1+j_i(r_i-1)$, $P_i=p a_i(r_i'-1)$ as in the
entry argument for ten and eleven labels.  The table shows
the interval in $r_i'$, cutoff $x_0$, slope and mesh denominators
for the trial length ($n_r$), integration up to $5$ ($n_t$) and
lookup of $V$ ($n_V$).
\[
\begin{array}{c|c|r|c|rrr}
 \text{table}&r_i'&x_0&a_1&n_r&n_t&n_V\\\hline
 \texttt{x9}&[0,1.75]&-.05&1.05&1000&1400&2400\\
 \texttt{bridge9}&[.27,1.50]&-.28&1.04&1000&1800&2400\\
 \texttt{c115}&[.49,1.58]&-.65&1.15&500&2000&2200
\end{array}
\]
All slopes equal $a_1$ except that in the first row the price is
bounded below by $-.838p$. The effective slope is then between
$a_1/2$ and $a_1$. The integrals use the Taylor form with this
effective slope except for $r_i'<.2$ in the first row, where
they use the direct form. Above $5$ use steps $.1$ to $24$.

Write $d_i=r_i-1$. For $d_i<0$ let $20j_i$ range over the integers
from $j_0$ to $80$, and otherwise from $10$ to $j_0+f$, always
staying in the table. In the first row $f=0$, so
$\sum_i j_i d_i\le0$, and the truncation costs $\epsilon_0,\epsilon_1$
of the capped-price estimate apply unchanged. In the other rows
take $\epsilon_1=0$ and add
\[
 \frac{2\Phi(x_0)^k}{\mu}p a_1\frac f{20}\min(1-l,u-1)
\]
to $\epsilon_0$ if all $r_i\in[l,u]$. Indeed $V(x)\le a_1$
below the cutoff, so the omitted linear sum is bounded by
\[
 p(a_1-V(x))\sum_i j_i d_i
   -pV(x)\sum_i j_i^2d_i^2/2
 \le p a_1(f/20)\sum_{d_i>0}d_i.
\]
The last sum is at most $k\min(1-l,u-1)$ since
$\sum_i d_i=-k(\xi+v)/2\le0$.

\subparagraph*{Excluding a panel.}
Use original panels of length $.001$. With $A,B,C,U,E$
in unnormalized units let
\[
 L_i=A[(\beta_i-\epsilon_1)j_i^2-(j_i-1)^2],\quad
 M_i=A p a_i j_i/(\mu\sqrt k),\quad
 a_i'=L_i-C,\quad b_i'=M_i-U,\quad E'=E+A\epsilon_0 .
\]
The sum of the forms $Q_i=a_i'w_i^2-2b_i'w_i z_i+Bz_i^2$,
plus the braces when used, is at most $E'$. Pick on each panel
a multiplier favoring a large $t_i=a_i'-(b_i')^2/B$. Then
$Q_i\ge D_i z_i^2$ with $D_i=B-(b_i')^2/a_i'$ when
$a_i'>0$. In the starting test this estimate may include the
brace. On a short panel $[l,u]$ increase $a_i'$ by
$(y_0+y_2u)/(1-l)^2$ when the numerator is positive and the bound
on $|b_i'|$ by $|y_1|/(2\sqrt k(1-u))$. A positive $D_i$ is
checked everywhere. Thus when testing one label replace $B$ by
$B_0=B+\min_j D_j/(k-1)$ since $\sum_{j\ne i} z_j=-z_i$.
A lower bound on $k$ times this cost, including that contribution
from the other labels, is the maximum of
$(a_i'-(b_i')^2/B_0)d_i^2$ and the available expressions
\[
 (a_i'-(b_i')^2/B_0)d_i^2
   +y_0+y_2-y_1^2/(4kB_0)
   +(y_2+b_i'y_1/(B_0\sqrt k))d_i .
\]
Minimize the linear and quadratic terms separately. Exclude a
panel if the resulting bound exceeds $kE'$. On the remaining
panels $t_i>0$ even without the brace, so
$v\le E'/\min_i t_i$ and $z^2\le E'/\min_i D_i$.
Complete the square in $z_i$ in the original inequality to get
$\xi\le(E'+(C+U^2/B)v)/A$. Use the upper half-line bound
to update the length interval.

After the first conditional moment test there is a further option.
Suppose $k(\xi+v)/2\le R$ is already known, with $t_i,b_i'>0$
on all current panels. For $d_i<0$ put $d=1-u$, $r=d-R$, $s=1$.
For $d_i\ge0$ put $d=l-1$, $r=d$, $s=-1$. The sum of $s d_j$
on the other labels is at least $r$. For any $c\ge0$ set
\[
 T_s=\max_{j:\,s d_j>0}(c+b_j'/B)^2/t_j ,
\]
using all current panels on that side of $1$. Then a lower bound
on $k\sum_j Q_j$ is
\[
 t_i d^2+\frac{(c r+b_i'd/B)_+^2}{k/B+(k-1)T_s}.
\]
Indeed, writing $Z_j'=\sqrt k z_j$, each other form $kQ_j$
equals $t_jd_j^2+B(Z_j'-b_j'd_j/B)^2$ and is at least
$2s\lambda(c d_j+Z_j')-\lambda^2(1/B+T_s)$ for
$\lambda\ge0$. On the opposite sign the linear term left in $d_j$
after minimization in $Z_j'$ has the favorable sign. Sum these
bounds, minimize the selected form together with the resulting
linear term $-2s\lambda Z_i'$, and maximize over $\lambda\ge0$.
The verifier tests $c=0,1,2,3,5,8,15,30,100,10000$.

\subparagraph*{Numerical chain.}
Here are the successive choices and the resulting inclusive bounds.
\[
\begin{array}{c|c|rr|cc}
 \text{profile}&\text{table}&j_0&f&\text{lower}&\text{upper}\\\hline
 \text{start}&\texttt{x9}&20&0&.626&1.247\\
 \texttt{seed9}&\texttt{bridge9}&30&12&.722&1.160\\
 \texttt{g3}&\texttt{bridge9}&30&16&.793&1.149\\
 \texttt{o0}&\texttt{c115}&46&34&.831&1.117\\
 \texttt{w18}&\texttt{c115}&46&34&.853&1.106\\
 \texttt{w15}&\texttt{c115}&46&34&.858&1.105
\end{array}
\]
Finally retest the last profile on this smaller interval at
$f=0$, with $j_0=40,30,50$ respectively for the three targets
$\bar v,\bar z,\bar\xi$ on $v,z,\xi$ in \eqref{F9:eq:nine-entry}.
For the first target check $t_i>E'/\bar v$. For the second replace
$B$ in the Schur complement by $B-E'/\bar z^2>0$ and check
positivity. For the third set $q=1-E'/(A\bar\xi)\in(0,1)$ and check
$qL_i-C-(qM_i-U)^2/B>0$. This substitutes the width bound for
just the fraction $q$ of $A\xi$, leaving
$(1-q)A\xi\le E+qA\epsilon_0\le E'$.
The tests choose their multipliers independently.
Run \texttt{entry.py} on the inputs checked by \texttt{replay.sh}.

To obtain the length, mass and $\xi$ bounds of Section~\ref{at:F9:1}, apply
\texttt{r15} twice with the table and multipliers of \texttt{w15},
starting with its final interval. The first application gives
$.867\le r_i\le1.100$. Retest the three targets as above with
\texttt{strengthen.py} on the verified \texttt{r15.csv}.

\paragraph{A width bound using sums over labelled graphs}\label{at:F9:2.3}
The row \texttt{y2} uses the Gaussian maximum estimate of Part VI of
the large-label proof with the refinements of \texttt{plus4.py}
and the changes below. Its output $K,D$ satisfies the same estimate
\[
 \frac{2(\mu-M)}{\mu}\ge K\frac{s^2}{n^2}+D\frac{q^2}{k},
 \qquad s\le h,\quad q\le d .
\]
Use the notation of that estimate, so $u$ is the diagonal of the
centered traceless increment, $q=\|u\|$, and $V$ is its off-diagonal
part with $s=\|V\|_F$. We use $h^2+d^2<.58^2$ and $0<b\le1$.
The density remainder at the two ends of the integration range
can use the factor $8$. Indeed with $w$ the norm of the increment,
the logarithm in that calculation is at most
$[1/(2(1-.58^2))+1/(1-.58)]w^2<3.2w^2$, and
\[
 \frac1{4(1-.58^2)}+\frac1{1-.58}
       +\frac{3.2^2}{2}\exp(3.2\cdot .58^2)<8^2 .
\]

\subparagraph*{A bound for a family of degree sequences.}
For $s>0$ put $X=V/s$, and consider an order $j$. A labelled
multigraph on the $k$ indices has edge multiplicities
$\alpha_{il}$ for $i<l$, total size $j$, and positive degrees
$\lambda=(\lambda_1,\ldots,\lambda_m)$ listed in decreasing order.
Write $r=\#\{i:\lambda_i=1\}$, and
\[
 N_\lambda=
 \frac{\#\{\text{loopless pairings of the prescribed half-edges}\}}
      {\prod_i\lambda_i!\prod_{a\ge1}(\#\{i:\lambda_i=a\})!}.
\]
The count uses distinguishable half-edges at each vertex. Thus the
sum over all multigraphs of a given degree sequence with weight
$1/\alpha!$, where $\alpha!=\prod_{i<l}\alpha_{il}!$, equals
$N_\lambda$ times the number of injections of the $m$ vertices into
the $k$ indices. The identity continues to hold with a factor
depending on the assigned labels and their degrees, by permuting
vertices of equal degree.

As in the earlier estimate, $M_1$ bounds $|m_1(u_i)|/|u_i|$
by differentiation and $M_a$ for $a\ge2$ bounds
$e^{-.2u_i^2/d^2}|m_a(u_i)|$. For any collection $\mathcal D$ of
degree sequences at order $j$ we may charge, before the diagonal
factor and the common weight $\Phi(t)^k$, at most
\[
 s^2 e^{.2}
 \left[
 \sum_{\lambda\in\mathcal D}
  \frac{N_\lambda (k-r)!}{2^j j!(k-m)!}
       h^{2j-4}d^{2r}\prod_{i=1}^m M_{\lambda_i}^2
 \right]^{1/2}.
\]
Sequences with $m>k$ are omitted. Apply Cauchy--Schwarz to the
labelled sum with weights $1/\alpha!$. The first squared norm is
bounded by the sum over all $\alpha$ of total size $j$ of
$\prod_{i<l} X_{il}^{2\alpha_{il}}/\alpha!$, which equals
$1/(2^jj!)$. In the second squared norm the product of the squares
of the $r$ leaf factors $|u_i|$ sums to at most $d^{2r}$ over
distinct leaf indices. There are $(k-r)!/(k-m)!$ ways to complete
each such injection. The damping costs at most $e^{.2}$ before
squaring because the labels are distinct. Finally $s^j\le s^2 h^{j-2}$.
This also proves the estimate by continuity at $s=0$.
For $6\le j\le N$ use this bound for all sequences except the
two-vertex terms and, when $j\le8$, three-vertex terms of
minimum degree two.

\subparagraph*{Pair estimates.}
In this paragraph let $I$ denote integration from $-2$ to $10$
with weight $\Phi(t)^k$, and let $f_-,f_+$ be the earlier lower
and upper envelopes of the diagonal factor. Take $\theta=.004$.
Over all pairs of panels intersecting $u_i^2+u_l^2\le d^2$ use lower
bounds $v_2,v_3$ for
\[
 \begin{split}
 v_2&\le I(f_- |m_2(u_i)m_2(u_l)|)+4\theta(u_i+u_l),\\
 v_3&\le I(f_- |m_2(u_i)m_2(u_l)|)+4\theta(u_i+u_l)
          -\frac{h}{3\sqrt2}I(f_+|m_3(u_i)m_3(u_l)|).
 \end{split}
\]
These integrals are enclosed simultaneously by the products of
matrices of lower or upper bounds in \texttt{group3.py}.
As in Part VI, interpolation with weight
$\sqrt2(-V_{il})_+/h$ gives the contribution per $s^2$
\[
 \frac{v_2}{4}-\frac{\sqrt2}{4}(v_2-v_3)_+\rho
       -2\theta\sum_i u_i b_i,\qquad
 \rho=\frac{\sum_{il}(-V_{il})_+^3}{h s^2},\qquad
 b_i=\sum_l X_{il}^2,
\]
subject to the usual debit for opposite signs of the two
$m_3$ factors on positive entries. For every order $j\ge4$
the debit for opposite signs of the two moment factors on entries
with $V_{il}^j\ge0$ is bounded, per $s^2$ and before integration, by
\[
 f_+\frac{h^{j-2}(-m_{j,\min}m_{j,\max})_+}{2^{j/2} j!},
\]
using the lower and upper moment bounds without damping. For odd
$j\ge5$ charge the negative entries separately at most
\[
 f_+e^{.2}M_j^2\frac{h^{j-2}\rho}{2j!\,2^{(j-3)/2}} .
\]
Indeed $|V_{il}|\le h/\sqrt2$ and the remaining cube is summed in
$\rho$. Retain the positive fourth-order credit proportional to
$\rho^2$ from Part VI on panels where $m_4$ has a common sign.

\subparagraph*{Joint bounds on the entry sums.}
Put
\[
 c=\sum_{il}X_{il}^4,\qquad w=\sum_i b_i^2-c,\qquad
 g=\sum_{i,l,a}|X_{il}X_{ia}X_{la}|.
\]
We have $0\le c\le1/2$, $\rho^2\le c$ and $w\ge0$.
The last term of the displayed pair contribution costs at most
$2\theta d\sqrt{c+w-1/k}$ by centering $u$.
The three-vertex bounds for graph orders at least four use $w$
directly in place of its upper bound $G_2$ in Part VI.
The term $(4,2,2)$ can be dropped. Its graph is a doubled path,
with nonnegative edge product, and the integral of the signed
moment product times the diagonal factor is nonnegative.
The check \texttt{S4} uses the lower bound
$m_{4,\min} m_{2,\max}^2$ if $m_{4,\min}>0$, and
$m_{4,\min}m_{2,\min}^2$ otherwise, since $m_2<0$, with the
appropriate envelope $f_-$ or $f_+$ at each point.
For the term $(2,2,2,2)$ the corresponding $G_2$ is
$(1-2c)/4$ by the repeated-pair exclusion in Part VI.
All remaining explicit graph charges use the earlier bounds,
with $G_3$ replaced by $1$.

For the triangle one has
\[
 g^2\le 1-2c-3w,\qquad g^2\le(k-2)w .
\]
For the first inequality apply Cauchy--Schwarz to the sum over $i\ne l$
with first factor $|X_{il}|$. The square of the inner sum over $a$
is at most $(b_i-X_{il}^2)(b_l-X_{il}^2)$, whose sum over $i\ne l$
equals $1-2c-3w$. For the second use
$2|X_{il}X_{la}|\le X_{il}^2+X_{la}^2$ and symmetry, getting
$g\le\sum_{i,l,a\ {\rm distinct}}X_{il}^2|X_{ia}|$.
The two squared norms in Cauchy--Schwarz are now $k-2$ and $w$.

For the density tail, since $\max |X_{il}|^2\ge c$, the correction
in Part VI may be upper bounded by
\[
 G(c)=\prod_{j=1}^N\left(1-\frac{2j}{1+2j}c\right)^{1/2}
 \le 1-2(1-\zeta)c,\qquad \zeta=G(1/2).
\]
Indeed $4G''/G=(\sum_j t_j)^2-2\sum_j t_j^2$ for
$t_j=2j/(1+2j-2jc)\in[2/3,2]$. This is nonnegative for $N\ge8$,
so the chord is an upper bound.

\subparagraph*{Combination.}
Use the code's $A,B,C,U,W$ with the common normalization
$2n^2/\mu_{\rm up}$, where $\mu_{\rm up}$ is the computed upper
bound for $\mu$. The two-vertex negative and positive charges
have coefficients $B,C$, respectively, and $U,W$ multiply $g,w$.
Write $P_0=2n^2\theta/\mu_{\rm up}$, let $x_4$ and $t_0$ be
the normalized charges at $c=0$ for $(2,2,2,2)$ and the density
tail, and let $E$ be their sum plus the normalized charges
\texttt{W5} and \texttt{W6}. The off-diagonal coefficient is at least
\[
 A-E-B\rho+C\rho^2-2P_0d\sqrt{c+w-1/k}
       -Ug-Ww+2[x_4+(1-\zeta)t_0]c .
\]
Here $A$ already includes the remaining unsigned charges and the
integration tail. For $r,z>0$ let
\[
 \lambda=P_0d/r,\quad
 y=B/(2z)-C+\lambda-2[x_4+(1-\zeta)t_0],\quad
 D_*=3y/2-W-\lambda.
\]
Require $B/(2z)>C$, $y>0$ and $D_*>0$. Use
$B\rho-C\rho^2\le Bz/2+(B/(2z)-C)c$ and
$2P_0 d\sqrt{c+w-1/k}\le \lambda(c+w-1/k+r^2)$.
Substitute $c\le(1-3w-g^2)/2$ and $w\ge g^2/(k-2)$,
then complete the square in $g$. The resulting lower bound is
\[
 A-E-\frac{Bz}{2}-\lambda(r^2-1/k)-\frac y2
      -\frac{U^2}{4(y/2+D_* /(k-2))}.
\]
Take the best verified bound for $50r=18,\ldots,34$ and
$50z=20,\ldots,34$. The diagonal coefficient uses the signed-panel
integration of \texttt{plus4.py}, charging to it only graphs with
at least two leaves that were not already included in the grouped
estimate. Positivity of both coefficients justifies using
$\mu_{\rm up}$ throughout.

\paragraph{Global exclusion}\label{at:F9:2.4}
Use the uncorrected row \texttt{r15}, the strengthened entry bounds
and the single width row \texttt{y2}. In the notation of Section~\ref{sec:E},
\[
 (h,d,b,K,D)=(.457,.187,.548,.5524543868,.2266577342).
\]
Here $K,D$ are lower bounds. Use the initial large-distortion test
in Section~\ref{sec:B}, then the signed length calculation of Section~\ref{at:E:8.3} with
$a_1=1.26$, $x_0=-.5$, its $E_0$ at $k=9$ and edge-length
interpolation. The bound $|r_i-1|\le\sqrt{kv}<.2$ holds throughout.
Use \texttt{final/fine.py} for the length coefficients.
On each nonempty box the affine lower bound uses its left endpoint
for $T$ since $Jt>0$, and the endpoint of $e^2$ selected by the
sign of its coefficient. The checker \texttt{global9.py} covers
from the initial upper limit down to $.46$, using at most 17 levels
of subdivision. The exclusion is strict on all the terminal
boxes. There are 104 boxes including parents.
\subsubsection{The local bound}\label{at:F9:3}
We apply Sections~\ref{at:E:4}--\ref{at:E:8} at $k=8,9$. Recall that $s=\sqrt{k/n}$,
$N=k-2$, $M=5.62$, $U=6.13$, $W=4.12$, $R=2k+39$.
Each row of Section~\ref{at:F9:1} satisfies $(1-|\xi|)(1-\sqrt{T_f})>.0025$.
The error bounds in Section~\ref{at:F9:3.3} give $r_{i,g}>.8$.
\paragraph{A new matrix for the weighted cubic bound}\label{at:F9:3.1}
For both cases use \path{nine/line/line.json} and
\path{nine/line/certify.py}. Follow Section~\ref{at:E:4} for the two variations,
the extension beyond $6.1$, the radial majorant and all four orbit
matrices with degree-one scale $\sqrt{.95}$. In both cases
$5.62s<6.1$ and $\ell+.012(n+5-R)>0$.
The tail is below $.001$ and real-ball Cholesky verifies the
bound $.999 I$, also allowing extra Gaussian coordinates.
\paragraph{Joint transfer bounds for eight and nine labels}\label{at:F9:3.2}
We refine the excess estimate \eqref{E:eq:excess} of Section~\ref{at:E:5} in two ways.
A lower bound on the winning coordinate improves the cross term.
Conditioning on the residual angular variable then sharpens the
winner's cost. With the parameters in Section~\ref{sec:E}, the target bounds are
$1.72\delta+.000230$ for nine and $1.81\delta+.000377$ for eight.
Use \texttt{bash verify.sh} in \texttt{nine/joint} for both.
Keep $a=(n^2-1)^{-1/2}$ and $\lambda=\varphi/\Phi$ for the product bound.
\subparagraph*{Using the winner in the product bound.}
Each line of \texttt{fit9.txt} or \texttt{fit8.txt} gives
$q_0,\alpha,\beta$ and two lists of four cubic coefficients
(in increasing degree order). The first line, with $\alpha=\beta=0$,
uses the original minorant with $y_0=q_0/(kU)$ and the indicated
$q_0$. For any other line require $u\ge\alpha$ and, if $\beta>0$,
$v\ge\beta$. Set $\rho=\alpha^2+\beta^2$. Now take $y_0=0$ and
$D=[F(-U)-F(0)+UF'(0)]/U^2$, with $F(y)=\log\Phi(z+ay)$.
The quadratic error
\[
 \chi(y)=F(y)-F(0)-F'(0)y-Dy^2
\]
is nonnegative on $[-U,\infty)$ and nondecreasing on $[0,\infty)$.
Indeed $F''' \ge 0$ gives $2D\le F''(0)$, so $\chi''\ge0$ on
$[0,\infty)$, with $\chi'(0)=0$. Thus $\chi(u)\ge\chi(\alpha)$ and
$\chi(v)\ge\chi(\beta)$, including $\beta=0$ even for negative $v$.
Set
\[
 H_q=\Phi(z+a\alpha)\Phi(z+a\beta)\Phi(z)^{k-2}
  e^{-(\alpha+\beta)a\lambda(z)+D(q_0-\rho)}
  (1+D(q-q_0)).
\]
Summing the quadratic bound with these two error terms and taking
the exponential tangent at $q_0$ shows $\prod_l\Phi(z+aX_l)\ge H_q$.
We have $\rho\le q\le R$, $\rho<q_0<R$ and
$(R-q_0)a^2/2<1$. As before $H_q$ is positive and increases in $z$
to one at $q=\rho,R$. For $q=\rho$ group
$e^{D(q_0-\rho)}(1-D(q_0-\rho))$, which increases with $D\le0$.

Use the same concavity and tangent verification as for the
original comparison, now at $q=\rho,R$, with 60 panels and the
same integral truncations. The script \texttt{cert.py} verifies
both cubics $P_\rho,P_R$ and the respective upper bounds
$1.785849,1.632791$ on $\lambda_2$ for $k=9,8$. Thus use
\[
 P(q)=\overline P_\rho+
  \frac{q-\rho}{R-\rho}(\overline P_R-\overline P_\rho)
\]
for the cross term divided by $u-v$.

\subparagraph*{The angular distribution.}
Condition on $u=X_w$ and $z=q-s^2u^2$ as in Section~\ref{sec:E}. The other
$n$ coordinates, shifted by $u/n$, have independent uniform
direction $V$ in their zero-sum subspace and norm $\sqrt z$.
Thus $m=\sqrt z\,T-u/n$ for $T=\max_i V_i$.

For $p$ coordinates define $F_p$ as the distribution function of
$\sqrt{p/(p-1)}\max_i V_i$ on the analogous unit sphere. On $[0,1]$,
$F_3(t)=(1-3\arccos(t)/\pi)_+$ by the circle formula. For $p\ge4$,
\[
 F_p(t)=p\int_0^t
 \frac{\Gamma((p-1)/2)(1-y^2)^{(p-4)/2}}
 {\sqrt\pi\,\Gamma((p-2)/2)}
 F_{p-1}\left(\sqrt{\frac{p}{p-2}}\frac{y}{\sqrt{1-y^2}}\right)\,dy.
\]
Indeed, the first normalized coordinate has the displayed density
without the initial $p$. Conditional on this coordinate, the others
are centered at $-V_1/(p-1)$ and have deviations of norm
$\sqrt{1-y^2}$ and uniform direction. Summing over the possible
maximizing coordinates proves the formula.
On the mesh $1/50000$, bound each integrand using the decreasing
density and increasing cdf at opposite endpoints, with arguments
rounded outward by integer square roots. Round density masses and
cdf updates outward in units of $2^{-46}$ and clip to $[0,1]$.
The scripts \texttt{law.py} and \texttt{angle2.py} thus compute
upper and lower cdf bounds. For each bin
$[g/100,(g+1)/100]$, $0\le g<100$, use the upper bound on
$F_n(\sqrt{n/(n-1)}(g+1)/100)$ minus the lower bound on
$F_n(\sqrt{n/(n-1)}g/100)$. Denote this upper mass by $p_g$.

\subparagraph*{An upper sum for the excess.}
Use the boxes $[l,r]\times[a,b]\times[z_0,z_1]$ in $u,v,z$
of Section~\ref{sec:E}, with widths $1/48,1/48,1/8$, and the angular bins above.
Take the last applicable row of the coefficient file, testing its
thresholds against the lower endpoints with a $10^{-8}$ margin,
or the first row if none applies.
There are also two optional improvements. Every coordinate
is at least $-r/n-\sqrt{Nz_1/n}$, by Cauchy--Schwarz on the
centered $n$-coordinate sphere. The files \texttt{radius9.txt}
and \texttt{radius8.txt} give rows $(q_0,U',0)$ with cubic
coefficients computed using $\alpha=\beta=0$ and replacing
$U$ by $U'$. Use the smallest listed $U'$ above
$r/n+\sqrt{Nz_1/n}+10^{-8}$ if one exists. If this $U'\le4.25$
then rows from \texttt{winner9.txt} or \texttt{winner8.txt} may
also be used. These have the format of the original coefficient
files with $U=4.25$ and use the same lower threshold test.
Among the available rows choose one by comparing the estimated
values at the midpoint of the untrimmed radius panel.
This choice needs no rounding guarantee because every available
row is valid throughout the box. Use that one row for both
endpoints of the affine bound. Specifically, in \eqref{E:eq:excess} take
$q_-=\max(\rho,q_l)$, $q_+=\min(R,q_r)$ with $\rho$ from the
selected row and use its interpolated cubics in $Z_+$.
The radius and winner exclusions of Section~\ref{sec:E} apply, with $10^{-8}$
slack. The angular bin gives
\[
 m_1=\sqrt{z_0}\,g/100-r/n\ \le m\le\
 m_2=\sqrt{z_1}(g+1)/100-l/n .
\]
Discard also $m_1>r$ or $a>m_2$ with the same slack.
Since $m_1+r/n\ge0$, the argument of \eqref{E:eq:excess} gives the additional
upper bound $G(Z_+)+A_+D(m_1)$. Use the least of all three.
For each angular bin and pair of $u,z$ panels take the maximum
over zero, both $q$ endpoints and all recipient panels.
Sum against $p_g$ and the independent panel masses, then multiply by $k$.

\subparagraph*{Tangent bound for the full excess.}
For each fixed $q$, write $L=L_{\rm joint}$ and set
\begin{align*}
 A(t)&=\ell+d(k+4-q+s^2t^2),\\
 Y(u,v)&=P(q)-L+A(v)B((u+v/n)/s)/s+A(u)B((v+u/n)/s)/s,\\
 E(u,v)&=(u-v)Y(u,v)+\overline\lambda_2\{\psi(su)-\psi(sv)\}.
\end{align*}
This $E$ bounds the excess when using $v$ in place of $m$.
Evaluate $E,Y$ and their first derivatives at the midpoint of the
panel, denoted by a subscript $*$, and let $\eta=1/96$. A second
upper bound on $E$ throughout the feasible part of the box is
\begin{align*}
 T_*={}&E_*+\eta(|E_{u,*}|+|E_{v,*}|)\\
 &+\eta^2\big\{2(|Y_{u,*}|+|Y_{v,*}|)+.6(r-a)
                  +\overline\lambda_2 s^2\big\}.
\end{align*}
To see this, $P(q)$ is jointly concave in $u,v$. Each of the
two products in $Y$ contributes at most $.3\eta^2$ in Taylor
remainder, since $|u|,|v|\le6.2$, $s<1.07$, $|A|<2$,
$|B|<3$, $|B'|<.42$, and
\[
 d s^2\cdot3+2d s^2\cdot6.2\cdot .42s+2j s^2<.3.
\]
Here each argument of $B$ changes by at most $s\eta$.
Multiplying the resulting upper tangent with its remainder by
$u-v\ge0$ gives the mixed term in the displayed bound.
Finally, the convex function $\psi$ has derivative with Lipschitz
constant two. Only its positive occurrence contributes to the
upper remainder.

For the actual winner cost let
\[
 D_-=\{1-hsr-(h-jsr)^2/(3j)\}/s>0.
\]
By the derivative estimate in Section~\ref{at:E:5}, the negative
derivative of $(u-m)B((m+u/n)/s)/s$ in $m$ is at least $D_-$,
including between $v$ and $m$. Hence take the
minimum of the preceding box bound and
\[
 T_*-D_- A(l)\big(\max(m_0,m_1)-b\big)_+.
\]
These bounds are nonincreasing in the angular index until the
winner constraint is violated. Consequently the loop over angular
bins can stop for this recipient and radius endpoint once the
bound is nonpositive.

\subparagraph*{Arithmetic.}
The binary64 calculation in \texttt{bound.cpp} uses the same
error margins as the ten-label calculation, with all interval
endpoints computed from integer quotients. In particular
$R-\rho>26$, coordinates have magnitude below $6.2$, and nonzero
secant denominators are at least $1/48$. The angular square roots
are taken of nonnegative integer quotients with relative error
below $10^{-15}$ for nonzero inputs. Thus $m_1,m_2$ and the radius
thresholds have absolute errors below $10^{-13}$, covered by
the exclusion allowances.
The $10^{-8}$ excess allowance also covers $D(m_1)$ by the same
estimate as $D(m_0)$. For the additional tangent calculation,
the interpolated cubic values and derivatives have absolute
errors below $3\cdot10^{-11}$ by the same arithmetic bounds.
The linear arguments of $B$ have errors below $10^{-13}$,
and the price products and first derivatives have errors below
$10^{-11}$ each, using the bounds just proved on $A,B,B'$.
Thus the errors in $Y,Y_u,Y_v$ are below $10^{-10}$.
Multiplication by the gap, of magnitude below $12$, and addition
of the squared positive parts give errors below $2\cdot10^{-9}$
in $E,E_u,E_v$. Since $\eta=1/96$, the final error in the
corrected tangent bound remains below $4\cdot10^{-9}$.
The script adds $10^{-8}$ before taking a positive part.
Each $p_g$ is an exactly representable dyadic. The 100 products
and additions in the nonnegative sum have relative error below
$3\cdot10^{-14}$, covered by a factor $1+10^{-10}$ before rounding
upwards to units $10^{-10}$.
Finally \texttt{integrals.py} evaluates the upper sum in Arb using
the normal and chi-square cdfs. Only these sums are used for the
table. The C++ printed totals are diagnostic approximations.
\paragraph{Combining the estimates}\label{at:F9:3.3}
Use the local coefficients of Section~\ref{at:E:6} with $\gamma_1=.95$
and the corresponding joint rows. The scripts
\path{nine/local/second.py} and \path{eight/local/second.py} supply
\texttt{local.csv}, including the Frobenius bound $B'$ for $B_g-B_f$.
Apply the three updates of Section~\ref{at:E:8.1} to Section~\ref{at:F9:1}'s bounds
on $|\xi|,v,T$, rounding up to $8,11,8$ decimal places, respectively,
with one extra last unit allowed. Write $\lambda,v_1,T_1$ for the
results. Both rows give $\lambda<.006$ and $\sqrt{kv_1}<.20$.
All subsequent variables concern $g$. The columns $d$ and
$\Delta d$ bound $D_*/F$ and the increase $n^2C_1\epsilon_0$
in Section~\ref{at:E:7}. The last columns give the ordinary and signed
choices of $s_0$ in Section~\ref{at:E:8.1}.
\[
\begin{array}{c|rrr|rr}
 k&B'&d&\Delta d&s_0\ (\text{ordinary})&s_0\ (\text{signed})\\\hline
 9&.000000130822&.00084&.002&.03&.03\\
 8&.000000088434&.00131&.00160&.01&.02
\end{array}
\]
Use Section~\ref{at:E:8.1} with $\alpha=.633$ and drop $\mathcal E_b$ to get
\begin{equation}\label{F9:master}
 aX_0-\frac L{2n\mu}Y_0+b\|Z\|^2-cV_0
   +2u\langle W,Z\rangle-R_1T-R_2 e^2\le d .
\end{equation}
Use also \eqref{F9:master} with the modifications for each $j$ in
Section~\ref{at:E:7}. Enclose both endpoints of coefficients on signed terms.
The two 2400-panel checks in \texttt{nine/slopes/price.py} and
\texttt{eight/final/price8.py} give respective smoothing losses
below $.185813,.228286$ and total debits below
$.000135196,.000113547$, including interpolation.
At eight labels only, the modified inequalities also receive the
tilted gain of Section~\ref{at:F8:4}.

\paragraph{Finite exclusion and the last radius}\label{at:F9:3.4}
Use the ordinary and signed length tests of Section~\ref{at:E:8} and
the trace estimate of Section~\ref{at:E:9.2}. At nine the width rows are
\texttt{y2} and
\[
 \texttt{w10}\colon\quad (h,d,b,K,D)
 =(.373,.161,.672,.4924754125,.239345079).
\]
In the signed test Section~\ref{at:E:8.3}, \texttt{run.py} applies
the endpoint-ratio correction $q\mapsto qh^2/l^2$ when $q<0$.
The bisection covers $.022\le T\le T_1$,
$0\le e\le n\sqrt{v_1/k}(2+\sqrt{kv_1})/(1-\lambda)$.
The latter follows by projecting the vector of $r_i^2-1$
off the constants. At nine labels all boxes are strictly excluded
in 95 visits including parents.

For either label count with $T\le t=.022$, use the $j=3$
profile, discarding the positive quadratic remainder and any
tilted gain.
Set
\[
 d_e=\sqrt{t/r},\quad U=\frac{t}{(1+\sqrt{1-\sqrt t})^2},\quad
 V_+=\frac{(1+\lambda)^2( k d_e^2+n^2\lambda^2/(1-\lambda)^2)}
 {(1+\sqrt{(1-\lambda)(1-d_e/p)})^2}.
\]
Then $\mathcal U_g=\|\sqrt{P+H_g}-P\|_F^2\le U$ by the
eigenvalue bound, and $V_0\le V_+$ by squaring
$r_i-1=(r_i^2-1)/(r_i+1)$ and using the zero sum of
$\operatorname{diag} H_g$. Completing the square in $Z$ gives
\[
 \left(a(1-Y_0/(4n^2))-\frac{L}{2n\mu}\right)Y_0
 \le d+(c+u^2/b)V_++\frac{L\sqrt{1+\lambda}}{2\mu}U.
\]
The multiplier is positive throughout $|Y_0|\le1.02 n^2\lambda$.
For the original assignment we have
\[
 D_f\le F\left(\frac{Y_0}{2n^2}
              +\frac{\sqrt{1+\lambda}}{2n}U\right)
          +\frac{\mu}{n}\sqrt n\,B'.
\]
The first two terms follow by expanding the squared distance between
the positive square root and $P$. The last is the nuclear norm
bound on the centroid error of rank at most $n$.
At nine labels $D_f<.000152375<.000274$, so Theorem~\ref{L:thm}
proves Theorem~\ref{F9:main}.
\subsubsection{Verification}\label{at:F9:4}
From \path{endpoints/} in the \hyperref[intro:code]{computational supplement},
run \texttt{bash nine/replay.sh}. Append \texttt{final} to use stored inputs for the two scalar
comparisons. The line and transfer checks use the numerical error bounds above
and in Section~\ref{sec:E}.

\Needspace{9\baselineskip}
\subsection{Eight labels and tilted Gaussian rectangles}\label{sec:F8}

\subsubsection{The statement and reductions}\label{at:F8:1}
\begin{theorem}
For every eight-label fuzzy partition, $S_{-1/7}(f)\ge S_{-1/7}(C)$.
Equality requires a regular simplex partition up to unused coordinates,
orthogonal maps, permutations and null sets.
\end{theorem}
Keep the notation of Section~\ref{at:F9:1} and Section~\ref{at:E:2}, with
$k=8$, $n=7$, $p=n/k$, $r=k/(k-2)$ and $S=S_{-1/7}$.
Assuming $S(f)\le S(C)$, we prove the eight-label row of Section~\ref{at:F9:1}.
The extra ingredient is a lower bound for a tilted Gaussian rectangle.
It improves both the global comparison in Section~\ref{at:F8:3} and the local
estimate in Section~\ref{at:F8:4}.

\subsubsection{Bounds on centroid lengths and masses}\label{at:F8:2}
\paragraph{Conditional moments at restricted centroid lengths}\label{at:F8:2.1}

Apply Section~\ref{at:F9:2.1} without the common matrix correction,
using the profiles in \texttt{eight/kernel}. In the change of score
allow $.52<\pi_0<5$. The $y$-integral tail argument needs only
$t>\pi_0>0$ and $\varphi(t)V(t)\le1$. Extend the lookup of $V$ to
$-35$, keeping its step and lower-bound test.

For a label $i$ write $\eta=r_i-1$. A row $(l,h,c)$ of the
corresponding \texttt{.gain} table with $l\le1000\eta\le h$
adds $cW_i^2/1000$ to the left side of the conditional-moment
inequality. Choose at most one such row for each label, independently.

With $P(x_i)$ denoting the polynomial vector in Section~\ref{at:E:2},
the vector $X=k\EE[P(x_i)f_i]-M'$ satisfies $X_1=m\eta$ exactly. Put
$J=\{0,2\}$ and $y=b_J-m\eta\mathcal D_{J,1}$.
Maximizing the quadratic
$2b^\top X-X^\top\mathcal D X$ over the remaining two components
allows replacement of $b^\top\mathcal D^{-1} b$ in the joint
dual by
\[
 y^\top\mathcal D_{J,J}^{-1}y+2b_1m\eta-
                 \mathcal D_{11}m^2\eta^2 .
\]
The modified dual expression is bounded above on the stated interval by
$Q_{\rm ax}-(c/1000)\,6kn\mu^2\eta^2$.  After division by $6k^2 F$
this gives the indicated gain. The verification uses separate
witnesses for each interval. For fixed $s,b,\lambda$ it compares two
quadratic polynomials in $\eta$, checking both endpoints and any
interior maximum. At each recorded value of $s$, charge one fourth
of the larger squared spacing to its neighbors for interpolation.
Convexity after restoring $s^2$ holds for every fixed $\eta$,
which proves the required comparison on the full rectangle.
In \path{eight/kernel/} run
\texttt{python3 checkR.py ../../prior/proofs/ratios/ratios.csv},
then \texttt{python3 checkInd.py}.
\paragraph{Entry for eight labels}\label{at:F8:2.2}
\label{F8:sec:entryeight}
Use the nine-label argument with $k=8$, $n=7$ and the following
changes. In the very first odd-energy bound take $\theta=.143$,
which is larger than $1/n$, and hence gives an upper estimate
on all odd contributions at the endpoint. This again gives
$r_i\le1.70$. In both two-sided quadratic tests take $\theta=.8$.

\subparagraph*{The lower tail of the regular maximum.}
Write $F_q(t)$ for the distribution function of the maximum
of $q$ regular unit scores. Then $F_2(t)=2\Phi(t)-1$ for $t\ge0$,
and
\[
 F_q(t)=q\int_0^t \varphi(y)
       F_{q-1}\left(y\sqrt{\frac{q}{q-2}}\right)\,dy
       \qquad(q\ge3,\ t\ge0).
\]
Indeed sum over the index attaining the maximum. Conditioning
on that coordinate alone having value $y$, the remaining scores
have mean $-y/(q-1)$ and, after subtracting it and dividing by
$\sqrt{1-1/(q-1)^2}$, have the regular joint law for $q-1$ labels.
The maximum is nonnegative, giving the stated limits.

For $N=2000H$ and $s_q=\sqrt{k(k-1)/(q(q-1))}/2000$,
bound $F_q(i s_q)$ for $1\le i\le N$ recursively above by
\[
 B_{q,i}=\min\Big\{1,q s_q
 \sum_{j=1}^i \varphi((j-1)s_q) B_{q-1,j}\Big\},
 \qquad B_{1,i}=1.
\]
Use the left endpoint for the decreasing density and the right
endpoint for the increasing distribution function. At $q=2$
this simply integrates $2\varphi$ from zero.
Thus in place of the shifted-square estimate use
\[
 \EE(H-Y_*)_+^2
 =2\int_0^H(H-y)F_k(y)\,dy
 \le\sum_{i=1}^N(2(N-i)+1) B_{k,i}/2000^2.
\]

\subparagraph*{Application.}
Use the widths and mesh notation of Section~\ref{at:F9:2.2}.
Only the first row caps negative prices, at $-.838p$.
\[
\begin{array}{c|c|r|c|rrr}
 \text{table}&r_i'&x_0&a_1&n_r&n_t&n_V\\\hline
 \texttt{x8}&[0,1.75]&-.05&1.02&1000&1400&2400\\
 \texttt{y8}&[.30,1.50]&-.35&1.01&1000&1800&2400\\
 \texttt{c108}&[.44,1.58]&-.60&1.08&500&2000&2200
\end{array}
\]
On a panel covered by a \texttt{.gain} row $(l,u,d)$, replace
$C$ by $C-n\mu^2d/1000$ in unnormalized units. For the common
upper bound on $\xi$ between steps use the original $C$ and
replace $C+U^2/B$ by its positive part.
The two starting rows specify $(h,H)$.
\[
\begin{array}{c|c|rr|cc}
 \text{profile}&\text{table}&j_0&f&\text{lower}&\text{upper}\\\hline
 (1.95,1.14)&\texttt{x8}&20&0&.539&1.272\\
 (2.2,1.13)&\texttt{y8}&28&0&.606&1.239\\
 \texttt{f841}&\texttt{y8}&31&12&.727&1.149\\
 \texttt{f830}&\texttt{y8}&31&12&.782&1.148\\
 \texttt{f830}&\texttt{c108}&41&24&.793&1.141\\
 \texttt{g80}&\texttt{c108}&43&24&.811&1.129\\
 \texttt{g80}&\texttt{c108}&41&24&.813&1.129
\end{array}
\]
Retest \texttt{g80} with \texttt{c108}, $f=0$ and $j_0=36,36,42$
for $v,z,\xi$ respectively. This gives
\[
 .813\le r_i\le1.129,\quad v\le .004973,\quad z\le .07969,\quad
 \xi\le .006425 .
\]
Thus $4(\xi+v)\le.0456$. With \texttt{c108} and the individual
axial inequality for \texttt{j819}, \texttt{improve8.py} now gives
$r_i\ge.819$ using $(j_0,f)=(41,24)$. To test $\xi+v\le.0098$ use
$(42,0)$ in the last Schur complement of Section~\ref{at:F9:2.2}, subtracting
a further $(1-q)A$ so that $(1-q)A(\xi+v)$ stays on the left.
Repeat $(41,24)$ with $4(\xi+v)\le.0392$, then $(42,0)$ for $v,\xi$.
The results are
\[
 .821\le r_i\le1.129,\quad v\le .004508,\quad z\le .07969,
 \quad |\xi|\le .005923 ,
\]
using $\xi\ge-v$ for the lower bound.
\subsubsection{Controlling the full Gram matrix}\label{at:F8:3}
\paragraph{A quantitative refinement of the Gaussian tilt}\label{at:F8:3.1}
\label{F8:sec:laplace8}
In this subsection $R$ denotes a correlation matrix. For $z_i>0$
write
\[
 \mathcal L_R(z)=\inf_{a\in\mathbb R^k}
 \log\EE_{X\sim N(0,R)}
     \left[e^{a^\top X}\prod_i {\bf1}_{\{X_i\le z_i\}}\right].
\]
At $R=I$ this is $\sum_i\Lambda(z_i)$, with $\Lambda$ as in the
separable width estimate. We use a monotonicity fact that permits a
strict improvement of that estimate far from independence.

\subparagraph*{Attenuation of correlations.}
For positive definite $R$ and $0\le t\le1$,
\[
 \mathcal L_R(z)\ \ge\ \mathcal L_{I+t(R-I)}(z).
\]
It suffices to attenuate every off-diagonal entry incident to one
index $i$ by the same factor $u\in[0,1]$, and then to perform this
operation once at each index with $u=\sqrt t$. The covariance matrices
on such a path are positive definite by convexity.

First replace the indicators by
$\exp[-m(x-z_j)_+^2]$, $m>0$, and include the exponential tilt in
each factor $f_j$. The minimizing $a$ is unique by strict convexity,
and exists by integrating on a ball about zero contained in the
rectangle. This gives uniform coercivity on the path, also uniformly
in $m$, since one may integrate on subballs in the direction of $a$.
At the minimum the probability measure with density proportional to
$\prod_j f_j$ relative to the Gaussian has mean zero.
Use $\EE_*$ for expectation in that measure. By Gaussian integration
by parts,
$\EE_*[(\log f_j)'(X_j)]=0$ for every $j$.

Let $g(x)$ be the conditional expectation of
$\prod_{j\ne i} f_j(X_j)$ under the Gaussian given $X_i=x$.
It is log-concave by Pr\'ekopa's theorem, since the conditional mean
is linear in $x$ and the conditional covariance is fixed. The
derivative of the logarithmic integral with respect to $u$, multiplied
by $u$, equals
\[
 \EE_*\big[(\log f_i)'(X_i)(\log g)'(X_i)\big].
\]
Indeed the Gaussian covariance derivative gives
$\sum_{j\ne i}u R_{ij}\EE[f_i'f_j'\prod_{l\ne i,j}f_l]$
before division by the integral, and the same sum results by
differentiating $g$ in its conditional mean. Differentiation of the
minimum gives the same expression by stationarity. The price Hessian
is positive definite and differentiation of the Gaussian integrals is
justified by exponential times polynomial bounds. Both logarithmic
derivatives are nonincreasing, so their covariance is nonnegative by
using two independent copies of the scalar variable. The first has
mean zero. This proves monotonicity. Passing to the limit in $m$ is
valid by uniform convergence on compact sets of prices and the
coercivity just noted.

\subparagraph*{A lower bound at a smaller correlation.}
Set $A=I+sX$, with $X$ symmetric, zero diagonal and
$\|X\|_F=1$, and $0<s\le h<1$. Here $X$ is a matrix. Let
$G\sim N(0,A)$ and define
\[
 y_i=V^{-1}(z_i),\qquad \lambda_i=\varphi(y_i)/\Phi(y_i),\qquad
 f_i(x)=\frac{\exp(\lambda_i x-\lambda_i^2/2)}{\Phi(y_i)}
                         {\bf1}_{\{x\le z_i\}} .
\]
These functions have integral one and first moment zero under
standard Gaussian measure. Write
\[
 F_*=\prod_i f_i(G_i),\quad
 Z_*=\EE F_*,\qquad m_*=\EE[G F_*],\qquad Q_*=\EE[GG^\top F_*].
\]
Attenuation gives $Z_*\ge1$. Suppose $\|m_*\|\le s^2 P_*$
and $Q_*\succeq C_*I$. If $\Delta_*=C_*-h^4P_*^2>0$ and
$r_*=h^2P_*/\sqrt{\Delta_*}<1$, then
\[
 \mathcal L_A(z)-\sum_i\Lambda(z_i)
 \ \ge\ \log Z_*-
       s^2\frac{h^2P_*^2}{2\Delta_*(1-r_*)}.
 \tag{CL}\label{F8:eq:CL}
\]
To prove this, use the probability measure tilted by $F_*/Z_*$ and
a unit vector $v$. For the scalar projection $v^\top G$ let
$\psi(l)$ be its log moment generating function under this measure,
$\mu_0=\psi'(0)$ and $\sigma_0^2=\psi''(0)$. All its exponential
tilts have log-concave one-dimensional densities by Pr\'ekopa.
Consequently $|\psi'''|\le2(\psi'')^{3/2}$. To recall a proof,
compare a log-concave density standardized to mean zero and variance
one with $e^{-1-x}{\bf1}_{\{x\ge-1\}}$. Their difference has at most
three sign changes, in the order $+,-,+,-$ if all three occur, by
concavity of the logarithm on the common half-line.
Equality of moments through order two forces all three changes unless
the difference vanishes almost everywhere, by testing against the
polynomial whose roots are the changes. The monic cubic with these
roots then has nonpositive integral against the difference, proving
the upper third moment bound $2$. Reflection gives the lower bound.

Integrating $(\psi''(l))^{-1/2}\le \sigma_0^{-1}+l$ for $l\ge0$ gives
$\psi(l)\ge l\mu_0+l\sigma_0-\log(1+l\sigma_0)$.
The moment bounds and $Z_*\ge1$ imply
$|\mu_0|/\sigma_0\le s^2 P_*/\sqrt{\Delta_*}=:\beta\le r_*$.
Minimizing $(1-\beta)t-\log(1+t)$ over $t=l\sigma_0\ge0$ gives
$\beta+\log(1-\beta)\ge-\beta^2/(2(1-r_*))$.
Taking the infimum over all directions and $l\ge0$ proves
\eqref{F8:eq:CL}.

\subparagraph*{Hermite coefficients with one or two additional factors.}
Use the graph expansion of the Gaussian density in the finite width
estimate, now with all variances one. In this verification $k=8$.
Let $m_{ij}$ be the integral of the probabilists' Hermite polynomial
$\mathrm{He}_j$ against $f_i$ times standard Gaussian measure.
Its exponential generating function is
$e^{\lambda_i x}\Phi(y_i-x)/\Phi(y_i)$.
Thus $m_{i0}=1$, $m_{i1}=0$, $m_{i2}=-\lambda_i z_i$ and
\[
 m_{ij}=\lambda_i(m_{i,j-1}-\mathrm{He}_{j-1}(z_i))
 \quad(j\ge2).
\]
Put $v_i=1+m_{i2}$ and define
\[
 g_{ij}=m_{i,j+1}+j m_{i,j-1},\qquad
 b_{ij}=m_{i,j+2}+(2j+1-v_i)m_{ij}+j(j-1)m_{i,j-2},
\]
with negative subscripts interpreted as zero.
These correspond to the factors $x f_i$ and $(x^2-v_i)f_i$,
respectively. Both order-zero coefficients vanish. Use upper bounds
$M_j,G_j,B_j$ on the respective absolute values and write
$v_-\le v_i\le v_+$. Use $M_1=0$. In particular $G_1$ may be
taken equal to $v_+$, and $G_2=M_3$.

The three errors $Z_d,P_*,Q_d$ in \texttt{centered.py} give
\begin{align*}
 Z_*&\ge 1+s^2\left[
        \tfrac14\sum_{i,l} X_{il}^2 m_{i2}m_{l2}-Z_d\right],
 &\|m_*\|&\le s^2P_*,\\
 Q_*&\succeq C_* I,\qquad
 C_*=v_- -h\sqrt{(k-1)/k}\,v_+^2-h^2 Q_d .
\end{align*}
For the last assertion take a unit vector $x$ and expand
$x^\top Q_* x-(\sum_i x_i^2 v_i)Z_*$. The constant term vanishes.
The first order term is
$s x^\top\operatorname{Diag}(v_i)X\operatorname{Diag}(v_i)x$,
which gives the indicated bound by the traceless norm inequality.
For the first moment there is no constant or linear term.

We first give the initial debits, to which the higher orders and tails
below are added. Write $p_4,n_4$ for upper bounds on $m_{i4},-m_{i4}$.
\begin{align*}
 Z_d={}&h\sqrt{.7(M_2^3/6)^2+\tfrac12(M_3^2/12)^2}\\
 &+h^2\left[\frac{M_3^2 M_2}{16}+
    \frac{(n_4)_+ M_2^2}{32}+\frac{M_2^4}{32}
        +\frac{(n_4 p_4)_+}{48}\right],\\
 P_*={}&M_3 M_2/(2\sqrt2)
       +h\left[\frac{G_3 M_3}{12}
          +\frac{M_2^2 G_2}{4\sqrt2}
          +\frac{M_2 M_3 G_1}{2\sqrt2}\right],\\
 Q_d={}&B_2 M_2/4+M_3^2/4+v_+^2 M_2.
\end{align*}
For $Z_d$ use $c,g,w$ from Section~\ref{at:F9:2.3}. Combining the two
triangle bounds there gives $g^2\le(2/3)(1-2c)\le.7(1-2c)$, and
Cauchy--Schwarz gives $\sum|X_{ij}|^3\le\sqrt c$. Also
$w\le(\sum_{i<j}X_{ij}^2)^2=1/4$ since $w$ counts ordered pairs
of distinct edges with a shared endpoint. These give the third-order
bound by Cauchy--Schwarz. The fourth-order terms correspond
to degree sequences $(3,3,2)$, $(4,2,2)$, $(2,2,2,2)$ and $(4,4)$.

Here are details for the additional factors. Put
$d_i=\sum_j X_{ij}^2$, so $d_i\le1/2$ and $\|d\|\le1/\sqrt2$.
For $x^\top m_*$ the double edge charge follows from
$\sum |x_i|d_i\le1/\sqrt2$. The triple edge uses also
$|X_{ij}|\le1/\sqrt2$. For the triangle the sum at a fixed
vertex $i$ is at most $d_i\sqrt{1-2d_i}$ by applying
Cauchy--Schwarz to the matrix with row and column $i$ deleted.
These bounds have squared sum at most $1/8$ since
$d_i(1-2d_i)\le1/8$. The remaining graph $(3,2,1)$ has its
additional factor at the leaf. Its absolute label sum is bounded
by $\sum_{i,j}|x_i||X_{ij}|d_j\le1/\sqrt2$.
For $Q_d$ the double edge with both additional factors at one vertex
uses $\sum_i x_i^2d_i\le1/2$. With one at each vertex it uses
$\sum_{i,j}|x_i x_j|X_{ij}^2\le1/2$. The path with two edges has
a factor at each leaf and uses
$\sum_j(\sum_i |x_i||X_{ij}|)^2\le1$.

\subparagraph*{Higher-order debits.}
Use orders $5$ through $N$ for $Z_d$, $4$ through $N$ for $P_*$
and $3$ through $N$ for $Q_d$. At each order $j$ use the labelled
graph notation $N_\lambda,m$ of the grouped width bound. For each
degree sequence define
\begin{align*}
 T_\lambda&=\prod_i M_{\lambda_i},\\
 U_\lambda&=\sum_i G_{\lambda_i}\prod_{l\ne i} M_{\lambda_l},\\
 H_\lambda&=\sum_i B_{\lambda_i}\prod_{l\ne i} M_{\lambda_l},\\
 O_\lambda&=\sum_{i\ne l} G_{\lambda_i} G_{\lambda_l}
                                     \prod_{a\ne i,l}M_{\lambda_a}.
\end{align*}
For the three respective debits add
\[
 h^{j-2}\left(\sum_{\lambda}
 \frac{N_\lambda (k-1)!}{2^j j! (k-m)!}D_\lambda^2\right)^{1/2},
 \quad
 D_\lambda=\sqrt k\,T_\lambda,\quad U_\lambda,\quad
                    H_\lambda+O_\lambda/\sqrt{k-1},
\]
using the corresponding choice of $D_\lambda$. This follows by the
same Cauchy--Schwarz on labelled graphs. For a fixed sequence and
a fixed position, the sum of squares of the vector factor $x_i$
over the injections is $(k-1)!/(k-m)!$. The same bound holds for
$x_i^2$. For two distinct positions the sum of squares of $x_i x_l$
is at most $(k-2)!/(k-m)!$. Use the triangle inequality for
the different placements before summing over degree sequences.
More than two leaves give zero.

For $P_*$ and $Q_d$ through order $5$ one may alternatively add
$h^{j-2}\sum_\lambda N_\lambda U_\lambda$ and
$h^{j-2}\sum_\lambda N_\lambda(H_\lambda+O_\lambda)$.
Indeed every leaf carries a vector factor, so each index meets
at least two arrays of Euclidean norm at most one. Iterated
H\"older gives the absolute label bound one. For $Z_d$ through
order $6$ one may use $h^{j-2}\sum_\lambda N_\lambda T_\lambda
a_\lambda$ with the earlier graph estimates
\[
 a_\lambda=
 \begin{cases}
 2^{-(j-2)/2}&m=2,\\
 2^{-(j-4)/2}/4&m=3,\\
 \sqrt{2/27}\,2^{-(j-5)/2}&m=4,\\
 1&m\ge5 .
 \end{cases}
\]

For the tail put
\[
 B\ge\max_i e^{\lambda_i^2}\Phi(y_i-\lambda_i)/\Phi(y_i)^2,\qquad
 a\ge2\max_i\lambda_i,\qquad
 T=h^{N-1}\sqrt{\frac{\binom{2N+2}{N+1} B^k}
                         {4^{N+1}(1-h^2)}} .
\]
The three charges are $T$, $T\sqrt{k(1+a^2)}$ and
$Tk\sqrt{3+6a^2+a^4}$. Apply the density remainder bound from
Part VI to the unmodified product, the product times $x^\top G$,
and the product times $(x^\top G)^2-\sum_i x_i^2 v_i$.
Indeed the squared factors after normalization give independent
$N(2\lambda_i,1)$ variables truncated above at $z_i>0$. Their
second and fourth moments are bounded by
$1+a^2$ and $3+6a^2+a^4$ since the absolute value is
stochastically decreased by this upper truncation. Conditional
on the absolute value, acceptance has probability one up to
$z_i$, then $1/(1+e^{4\lambda_i |G_i|})$, a nonincreasing function.
For the last charge the squared multiplier is bounded by
$\|G\|^4+1$. The resulting fourth moment plus one is at most
$k(3+6a^2+a^4)+k(k-1)(1+a^2)^2+1\le k^2(3+6a^2+a^4)$.

\subparagraph*{Using the estimate in the change of score.}
For \texttt{g80} take $R$ the covariance of
$G'_i=\sqrt p\,x_i+Z_0/\sqrt k$ in Section~\ref{at:E:2.4},
$s_0=\|R-I\|_F$, $h=.45$, $y_i=D_{\eta_i}^{-1}(D(t))$ and
$z_i=q(t)+y_i$. In this calculation $z_i$ denotes a threshold.
Since $\sum_i r_i u_i=0$, $a_i=kq(t)r_i/\sum_l r_l$ gives
$Ra=q(t){\bf1}$ and $a^\top Ra=kq(t)^2$. Hence
\[
 \log\Pr\{G'_i\le y_i\ \forall i\}\ge-kq(t)^2/2+\mathcal L_R(z).
\]
Attenuate to $s=\min(s_0,h)$ with $X=(R-I)/s_0$, taking zero
correction if $s_0=0$. For singular $R$ first use
$R_\epsilon=(1-\epsilon)R+\epsilon I$, the same $a$, thresholds
$y+R_\epsilon a$ and cost $a^\top R_\epsilon a/2$.
The attenuated matrices stay positive definite. Thus for positive
thresholds the infimum is continuous by the compactness argument
above, and rectangle probabilities converge by atomless marginals.

For each retained panel let
\[
 J=\tfrac14\sum_{i,l} X_{il}^2 m_{i2}m_{l2},\qquad
 \rho=(1+h^2 M_2^2/4)^{-1},\qquad
 b_*=\frac{h^2 P_*^2}{2\Delta_*(1-r_*)}.
\]
Then $\log Z_*\ge s^2\rho(J-Z_d)$, by
$\log(1+x)\ge x/(1+x)$ for $x\ge0$ and $Z_*\ge1$ in the
other case. Thus one can add $s^2[\rho(J-Z_d)-b_*]$ to the earlier
logarithmic bound on the cdf. The inequality $e^x\ge1+x$ then gives
the same addition inside the integral with weight
$\Phi(t)^kD'(t)$. All other levels retain the earlier estimate.
The reduction in the constant $E$ of the global profile is this
integrated addition divided by $F$.

Here are details of \texttt{centered.py}. Take $N=13$. Use
$t$ on $[.30,2.20]$ in panels of length $.005$, with the
slopes and knots of \texttt{g80} in thousandths. No panel has
a knot in its interior. Divide $\eta\in[-.18,.13]$ in steps of
$.01$ and use $\sum\eta_i^2\le .0361$ by the improved entry bounds.
Enclose $y(t,\eta)=D_\eta^{-1}(D(t))$ by its corner values as in the original score
estimate, and $q(t)$ by its endpoint values. Use only panels
on which the resulting $z_i$ lie in $(.54,5.7)$.
Tabulate $V$ on $[-1,6]$ with mesh $1/1600$ and enclose the
moments by the displayed recurrences on every intervening interval.
The lookup checks both bracketing inequalities for $V$. A range
maximum is taken by using two overlapping blocks of length
the largest power of two not exceeding the range length.
For an individual $\eta$ panel the lower bound on $|m_{i2}|$
can use just the last interval in its range, since
$q(y)V(y)$ is decreasing. The other bounds use the full range
over all $\eta$.

Discard a $t$ panel unless the positivity checks for
\eqref{F8:eq:CL} and the script's positive lower estimate
\[
 w_-\rho\big[(\min |m_{i2}|)^2/4-Z_d\big]-w_+ b_*>0
\]
hold, using lower and upper bounds $w_-,w_+$ on the integral
weight from the panel endpoints. For each pair of $\eta$ panels
with possible squared sum at most $.0361$ sum the contributions
$w_-\rho\,|m_{i2}|_{\rm low}|m_{l2}|_{\rm low}/4$
over all retained $t$ panels using a matrix product. Take the
least sum and subtract the sum of $w_+(\rho Z_d+b_*)$.
This is valid since $\sum X_{il}^2=1$.
With $F<.28952$ the directed check gives the following reduction
in the global constant:
\[
 E\ \longleftarrow\ E-.169\min(s_0^2,.45^2).
\]

\paragraph{The global comparison for eight labels}\label{at:F8:3.2}
Use \texttt{g80} with the bounds of Section~\ref{F8:sec:entryeight}.
In Part VI of Section~\ref{sec:B} one may use
\[
 m_-=\frac{(\sqrt{(T_--re_+^2)_+}-e_+^2/(kp^2))_+}
                 {p+.613 e_+}
\]
for the lower bound on the Frobenius norm of
$M_0=G-(I-ww^\top)/p$, where $G$ is the Gram matrix of the unit
directions and $w$ is the unit vector proportional to their lengths.
Indeed, the estimate in Part VI uses
$\sqrt{(p+\delta_i)(p+\delta_l)}\le p+(\delta_i+\delta_l)/2$
on distinct indices. By centering,
$(\delta_i+\delta_l)/2\le e\sqrt{(k-2)/(2k)}<.613 e$ for $e>0$.
All other parts of the estimate are unchanged.
For $R=pG+\mathbf1\mathbf1^\top/k$ and $a=\mathbf1/\sqrt k$,
\[
 s_0^2=\|R-I\|_F^2
   =p^2\|M_0\|_F^2+2[1-(a^\top w)^2]+2p a^\top M_0a
   \ge p^2 m_-^2 ,
\]
using $M_0w=0$ and $pM_0\succeq-(I-ww^\top)$.
Thus \texttt{mono.py} reduces $E$ by
$.169\min(p^2m_-^2,.45^2)$ on each box, with no common quadratic correction.

Use Section~\ref{at:F9:2.4} with the grouped width row
\texttt{e2}, $a_1=1.10$ and $x_0=-1.30$, keeping the meshes.
Here $V(x_0)>.47>p a_1\cdot.4$. In the signed length test
$\Phi(x_0)<.097$ and $\varphi(x_0)>.171$ give
\[
 E_0=n^2\left[\frac{2}{\mu}(.097)^k
          \left(\frac{1}{.171k}+2.26\right)+10^{-20}\right].
\]
The upper bound $2.26$ still applies since the price is at most
$1.10$, the variance increment is at least $-1$, and $V(x_0)<2$.
Run \texttt{bash global8.sh} from \texttt{eight/final}.
The unshifted calculation in \texttt{centered.py} checks $.169$
using \texttt{g80.json}. With the local moment enclosures,
\texttt{python3 global8.py 8 .40} gives $T_f<.40$ in 90 boxes.
The two width rows are
\[
\begin{array}{c|ccccc}
 &h&d&b&K&D\\\hline
 \texttt{e2}&.438&.176&.53&.5316719853&.231697776\\
 \texttt{w10}&.365&.158&.62&.5672267518&.2455451663
\end{array}
\]
The row name \texttt{w10} is local to this directory. The grouped
graph computation of Section~\ref{sec:F9} uses $(N,m_t,u_k)=(15,780,23)$ and
$(13,730,22)$ respectively.

\subsubsection{The comparison in the polar frame}\label{at:F8:4}
\paragraph{Parameters and the uncorrected estimates}\label{at:F8:4.1}
Use Section~\ref{at:F9:3} with the eight-label row. In particular
$B'=.000000088434$ gives $k B'/m<.005$, so after localization
$-.185\le r_{i,g}-1\le.14$. Here $3\sqrt{kv_1}<.7$.
The ordinary and signed tests use $s_0=.01,.02$, respectively.
For $j=3,2,5/2$ the modified inequalities have right side
$d=.00131+.00160$ before applying the following gain.

\paragraph{Improving the inequality for the quadratic score}\label{at:F8:4.2}
Use Section~\ref{at:E:7} with $a=2.98$, $b_*=1.105$, rounding
$j(r_i-1)$ to adjacent multiples $u_i$ of $1/40$ with the same mean.
At level $-(a-t)^2/2$ the thresholds are
\[
 z_i=q(t)+T_{u_i}(t),\qquad
 T_u(t)=a+u-\sqrt{(a-t)^2+2u(a-b_*)+u^2}.
\]
Now take $R$ from the directions of $g$. The common shift again
permits \eqref{F8:eq:CL}. As in Section~\ref{F8:sec:laplace8}, the
gain in log probability enters the layer integral with weight
$\Phi(t)^k(a-t)$. It improves the difference of expected
quadratic scores with coefficient $n^2 C_1>12.88$ in the scalar test.
For each $h$ in the table, the available reduction of $d$ is
$c_{jh}\min(p^2m_-^2,h^2)$ with $m_-$ evaluated using the current
box for $g$. Take the largest of the three reductions within
a row. The entries are separate lower bounds, and are never summed.
\[
\begin{array}{c|cc|ccc}
 j&40u_{\min}&40u_{\max}&c_{j,.33}&c_{j,.39}&c_{j,.45}\\\hline
 3&-23&17&.125&.108&.084\\
 2&-15&12&.150&.135&.112\\
 5/2&-19&14&.138&.122&.098
\end{array}
\]
Here are the details for \texttt{transfer.py}. Use $N=13$ and
the mesh $1/1000$ for $V$. Take consecutive panels of width
$1/70$ starting at zero, stopping if the radicand for the least
$u$ at the upper endpoint is nonpositive. On the intervals in use
the radicand increases with $u$, $T_u(t)$ increases with $t$,
and the sign of the derivative in $u$ depends only on $t$, as seen
by comparing $(a-t)^2$ with $(a-b_*)^2$. Thus the corner bounds on
$T_u(t)$ and the two endpoint bounds on $q(t)$ suffice. Use the
same lookup as in the global estimate. On $[l,r]$ set
\[
 w_-=(r-l)\Phi(l)^k(a-r),\qquad w_+=(r-l)\Phi(r)^k(a-l).
\]
Keep only positive panels as before. Even the sum of the individual
panel minima, multiplied by $12.88$, suffices for the displayed
table. The check uses this simpler sum. The bounds are uniform in
the random rounding. Other levels retain the uncorrected estimate,
including the charge for rounding in Section~\ref{sec:E}.

\paragraph{Completion of the proof}\label{at:F8:4.3}
Apply the ordinary and signed length comparisons in Section~\ref{sec:F9} with
the two eight-label width rows. The signed calculation uses
$a_1=1.10$, $x_0=-1.30$ and the same error as in the global
step. The checker \texttt{local8.py} visits 157 boxes including
parents, ruling out $.022\le T_g\le T_1$. The last-radius
calculation of Section~\ref{sec:F9} with $t=.022$ and $j=3$, discarding the new
gain as well as the positive quadratic remainder, gives
\[
 D_f<.000227942<.000397.
\]
The comparison and equality statement follow from Theorem~\ref{L:thm}.

\subsubsection{Verification}\label{at:F8:5}
From \path{endpoints/} in the \hyperref[intro:code]{computational supplement},
run \texttt{bash eight/replay.sh}. Append \texttt{final} for the two scalar comparisons
with stored inputs. The transfer estimates and the line calculation
(\texttt{bash nine/replay.sh line}) are shared with Section~\ref{sec:F9}.

\Needspace{9\baselineskip}
\subsection{Five labels and spherical caps}\label{sec:F}

\subsubsection{Statement and signed comparison}\label{at:F:1}
Use Section~\ref{sec:D} with $k=5$, $r=1/4$, $S=S_{-r}$ and $S_*=S(C)$.
Let $p_i=\EE f_i$, $\ell_i=\|\EE Xf_i(X)\|$, $W=\sum_i\ell_i^2$,
$\alpha=\mu/4$ and $B$ be the positive square root of the centroid
Gram matrix as on page~\pageref{intro:map}.
\begin{theorem}
Without restrictions on the masses or the ambient dimension,
\[
  S(f)>S_*-.0009,\qquad
  S(f)\le S_*\ \Longrightarrow\ D\colonequals\alpha(\mu-\tr B)<.01654.
\]
\end{theorem}
Take $t=.93$, retaining the degrees $\mathcal J$, energies
$E_j$ of $f$ and weights $w_j$ of Section~\ref{at:D:2}. We use
\begin{equation}\label{F:sig}
 4(S(f)-S_*)\ \ge\ c-A W+b\sum_i(p_i-.2)^2+\sum_{j\in\mathcal J} w_j E_j .
\end{equation}
Here $A=.927738$, $b=3.984$ and $c=.275718$.
Indeed with $H,K$ as there, \texttt{base.py} verifies
\[
 K>0,\qquad A>1-r^2/t^2,\qquad b<4-r^2 K/t^3,\qquad
 c<4(.2-S_*)-r^2 H/t^3.
\]
Substitution proves \eqref{F:sig}. The enclosure
$.123390604933880<S_*<.123390604933881$ is the five-label
case of Section~\ref{at:R:4} after subtracting the ratio from one. The routine \texttt{baseconstants()} in \path{prior/five/base.py} checks $|\mu-1.162964473640520|<2\cdot10^{-14}$
by integrating the density $5\phi(x)\Phi(x)^4$ on $[-10,10]$
against $x$, with tail at most $10\phi(10)$.
\subsubsection{Zonal test functions}\label{at:F:2}
Put $v=.26$, $x_i=\ell_i-v$, $V=\sum_i x_i^2$.
Use the polar variables $R,\theta$ of Section~\ref{at:D:1}, with
$R\sim\chi_4$, $\theta$ uniform on $S^3$, $u_i$ the centroid
directions, $z_i=\langle\theta,u_i\rangle$ and $y_i=Rz_i$.
Here $C$ will denote the Gram matrix
\[
 C=(\langle u_i,u_j\rangle)_{ij},\qquad
 Z=\tr(C^2)-25/4=\sum_{j=1}^4(\lambda_j-5/4)^2 ,
\]
where the $\lambda_j$ are the eigenvalues of $\sum_i u_i u_i^T$.
The maximum comparison of Section~\ref{sec:D} gives
\begin{equation}\label{F:weak}
 \sum_i x_i=\EE\sum_i f_i y_i-1.3
 \le\EE\max_i y_i-1.3\le\sqrt{5/4}\,\mu-1.3<.000234 .
\end{equation}
For $d\in\mathcal J\setminus\{2\}$, $1\le l\le d$, $d-l=2h$
even, put
\[
 F_{dl}(R,z)=
 \sqrt{\frac{h!}{2^l(h+l+1)!}}\,
 R^l L_h^{l+1}(R^2/2) U_l(z).
\]
Here $U_l(\cos s)=\sin((l+1)s)/\sin s$ and $L_h^{l+1}$ is the
generalized Laguerre polynomial with leading coefficient $(-1)^h/h!$.
These are orthonormal pure Hermite modes at $z=z_i$. Indeed $z_i$
has density $2\sqrt{1-z^2}/\pi$ on $[-1,1]$, giving orthonormality of
the $U_l$. Since $R^2/2$ has density $x e^{-x}$, the radial
normalization follows from the squared Laguerre norm $(h+l+1)!/h!$
with weight $x^{l+1}e^{-x}$, by Rodrigues' formula.
The angular mode is a spherical harmonic of degree $l$ by
$(1-z^2)U_l''-3z U_l'+l(l+2)U_l=0$. Only terms of radial powers
$l,l+2,\dots,l+2h-2$ of a polynomial of degree below $d$ can pair
with this mode. Each such pairing vanishes by Laguerre orthogonality.
Distinct angular degrees are also orthogonal at different axes.

Set $s_0=\arccos(.492)$, $q=.068$ and define the test coefficients
using rising factorials by
\[
 t_{dl}=.91\left(\frac{\sin(l s_0)}l-
     \frac{\sin((l+2)s_0)}{l+2}\right)
 \frac{\Gamma(2+l/2)(l/2)_h}{\pi h!}
 \sqrt{\frac{h!}{(h+l+1)!}}.
\]
With absent coefficients counted as zero, let
\begin{align*}
 P(R,z)&=qR^2(z^2-1/4)+
        \sum_{d,l}2 w_d t_{dl} F_{dl}(R,z),\\
 T&=\frac{15 q^2}{8r}+5\sum_{d,l}w_dt_{dl}^2,\qquad
 e_0=\frac{2q^2}{20r}+\frac4{15}\sum_{d}w_d t_{d2}^2 .
\end{align*}
Put $L=(R^2-4)/\sqrt8$. For arbitrary reals $a_i'$,
\begin{equation}\label{F:test}
 \sum_{j\in\mathcal J} w_j E_j\ge
 \sum_i\EE f_i(P(R,z_i)+a_i' L)-T+e_0 Z-\sum_i(a_i')^2/(4r).
\end{equation}
Indeed, in degree $j$ a test $Q_i$ costs
$\sum_i\vnorm{Q_i}_2^2/(4w_j)$ by completing the square. Subtracting
the common average test in positive degree changes no pairing since
$\sum_i f_i=1$. Do this in angular degree two, where $U_2(z)=4z^2-1$
and $\EE U_2(z_i)U_2(z_j)=(4C_{ij}^2-1)/3$ by fourth moments.
The sum of all $25$ pairings is $4Z/3$. In Hermite degree two,
$R^2(z_i^2-1/4)$ has squared norm $3/2$ and is orthogonal to $L$.
These facts give both terms in $e_0$.
\subsubsection{A common score and five separate prices}\label{at:F:3}
For reals $a_0,c_0\ge0$, $0\le\beta\le1$, put
\[
 H_s(R,z)=(2Av-s)Rz-P(R,z),\qquad
 \tau=\beta a_0+(1-\beta)c_0,\qquad
 J(R)=(1-\beta) H_{c_0}(R,.492).
\]
Define the one-cell cost, independent of the index,
\[
 I(g,u,w)=
 \EE\big[(1-\beta)H_{c_0}(R,z_i)+g y_i-u-w L-J(R)\big]_+ .
\]
For a finite list $\mathcal P$ of triples $(g,u,w)$ put
\[
 Q(x)= -Ax^2-\tau x+
 \max_{\mathcal P}\left\{g(v+x)-u/5-\frac{u^2}{4b}-\frac{w^2}{4r}
                                     -I(g,u,w)\right\}.
\]
Combining \eqref{F:sig} and \eqref{F:test} and using the identity
$-A\ell_i^2=Av^2-Ax_i^2-2Av\ell_i$ yields
\begin{align}
 4(S-S_*)\ \ge\ &c+5Av^2-T-5v\tau-\EE J +e_0 Z+\sum_i Q(x_i)
                 \nonumber\\
                &-\beta\EE\max_i H_{a_0}(R,z_i). \label{F:master}
\end{align}
The common part is bounded by the pointwise maximum.
In the other part take $a_i'=w$ for the chosen triple and use
$f_i B'\le B'_+$ for the expression $B'$ inside $I$. Summation cancels
the common price against $\sum f_i=1$ and gives the term $-\EE J$.
Finally $b(p_i-.2)^2-u p_i\ge-u/5-u^2/(4b)$.
Each block of \texttt{prices.txt} is a choice of
$(a_0,c_0,\beta)$ followed by the number of triples and those triples.
All real parameters in that table are integers in units of $10^{-6}$.

\subsubsection{The angular maximum}\label{at:F:4}
The following comparison uses $Z$ explicitly. Suppose $h$ is a
nondecreasing piecewise polynomial majorant in the sense that
\[
 \EE\max_i H_{a_0}(R,z_i)\le \EE h(\max_i z_i)+10^{-10}.
\]
Its construction below uses only a radius integral and polynomial
coefficients. Set $t_0=.415$. If $P_1(t)=\PP(z_i>t)$, write
$P_2(t,\rho)$ for the probability of simultaneous exceedances of
two projections with axes of inner product $\rho$. For $t\ge t_0$,
\begin{align*}
 P_1(t)&=(\arccos t-t\sqrt{1-t^2})/\pi,\\
 P_2(t,\rho)&=P_1(t)+
 \frac{t^2\sqrt{(1-\rho)/(1+\rho)}-\frac12\arccos\rho}{\pi}
 \quad\text{if }2t^2<1+\rho,
\end{align*}
and $P_2=0$ otherwise. Indeed the projection on the two-plane
of the axes is uniform in its unit disk, by spherical coordinates.
The angular integral for $P_2$ is
$\pi^{-1}\int_{\arccos(\rho)/2}^{\arccos(t)}
(1-t^2\sec^2 x)\,dx$ on the indicated range.

For a triple of axes let $s$ be the norm of their average and
$q'$ the projection along the average unit direction. Their joint
tail is zero if $s\le t$. For $s>t$ it is bounded by
\begin{equation}\label{F:trips}
 \frac{3(s-t)^2}{2\pi s\sqrt{1-s^2}} .
\end{equation}
We use this only with $s\le.85$. To see it, let $a_i$ be the
three projections of the axes on the average direction. These sum
to $3s$, so some $a_i$ is at most $s$. If all $|a_i|>s$, one
of them is less than $-s$ and $3s<2-s$, hence $s<1/2$.
On the event $q'\ge t/s$ this projection of $\theta$ onto the
corresponding axis is then at most $-t+\sqrt{1-(2t)^2}<t$.
Thus we may assume $|a_i|\le s$ for some $i$. Given $q'$, the
projection on that axis is uniform on an interval of length at
least $2\sqrt{(1-s^2)(1-(q')^2)}$ by uniformity on a two-sphere.
All three exceeding $t$ requires that projection to lie between
$t$ and $3s q'-2t$. Integrate the ratio of lengths against
$2\sqrt{1-(q')^2}/\pi$ over $[t/s,1]$ to obtain \eqref{F:trips}.

Integrate the first three terms of inclusion-exclusion, an upper
bound for the union, against $dh$ above $t_0$ and use $h(t_0)$
as the base value. For suitable coefficients $F,m,P_*,T_*$ the
verifier certifies, with the quadrature convention detailed below,
\begin{align*}
 F&\ge h(t_0)+\int(5P_1(t)-10P_2(t,-1/4))\,dh(t)
,\\
 \int P_2(t,\rho)\,dh(t)&\ge F_2+m(\rho+.25)+P_*(\rho+.25)^2,\\
 \int \PP(\text{triple exceeds }t)\,dh(t)
 &\le T_*\big((9s^2-1.5)/2\big)^2.
\end{align*}
Precisely, $F_2$ is the mean-point lower quadrature for the pair
integral at $-.25$, $F$ uses $-10 F_2$ and an upper integral for
$5P_1$, and the slope is rounded down only after summation.
Write $d_{ij}=C_{ij}+.25$ for $i\ne j$, $r_i=\sum_{j\ne i}d_{ij}$,
$\sigma=\vnorm{\sum u_i}^2$. Then
\[
 \sum_{i<j}d_{ij}=\sigma/2,\quad
 \sum_{i<j}d_{ij}^2=Z/2+\sigma/4,\quad
 \sum_{\rm triples}\big((9s^2-1.5)/2\big)^2
 =\sum_{i<j}d_{ij}^2+\sum_i r_i^2 .
\]
For the last identity each triple term is the square of the sum
of its three $d_{ij}$. Each edge occurs in three triples and every
pair of incident edges occurs in one triple.
If $U=5/4+\sqrt{3Z/4}$, all eigenvalues $\lambda_j$ are at most $U$
by Cauchy--Schwarz and their sum. Thus $\sum r_i^2\le U\sigma$ and
$\sigma\le U V/v^2$ by $\sum\ell_i u_i=0$.
Consequently
\begin{align*}
 \EE\max_i H_{a_0}
 \le F+10^{-10}-\tfrac12(P_*-T_*)Z
  +\left(T_* U-\tfrac14(P_*-T_*)-\tfrac12m\right)_+ U V/v^2.
\end{align*}
The table for $T_*$ uses an upper bound on $s$ from
$(9s^2-1.5)/2\le\sqrt{Z/2+(.25+U)UV/v^2}$.
For $S\le S_*$, \eqref{F:sig} gives $W\ge c/A>.297$.
If $L_0=(5/4-\sqrt{3Z/4})_+$, then
$C\succeq L_0(I-\ell\ell^T/W)$ since $C\ell=0$ and its
other four eigenvalues are at least $L_0$. Apply this to the sum
of two coordinate unit vectors to get
\[
 C_{ij}\ge -1+L_0(1-2\ell_{\max}^2/.297).
\]
This determines the applicable lower cutoff for the pair table.
\subsubsection{Finite verification}\label{at:F:5}
Run \texttt{bash run.sh} in \path{endpoints/prior/five} under
the stated arithmetic conventions. Integer checks certify the
proposed multipliers.

\subparagraph*{Polynomial integration.}
The density of $R$ is $R^3 e^{-R^2/2}/2$. Beyond $R=12$ integration
by parts gives the bound $10^{-12}$ in \texttt{base.py} from the
absolute monomial coefficients of $H_0$, with an extra $120 R^2$
to cover all prices and shifts. The integral of
$R^{j+1}e^{-R^2/2}$ there is bounded by
$I_0=e^{-72}, I_1=146 I_0$, $I_j=12^j I_0+j I_{j-2}$.
A total allowance of $10^{-9}$ in \eqref{F:master} covers the tails,
including both copies of the score in each individual cost.

Use tensor Bernstein polynomials of degree $D'=15$ on
$[0,12]\times[-1,1]$. In \texttt{grid.py}, the interval counts
on radial blocks with endpoints $0,.8,3.6,6,12$ are $16,112,40,12$.
On angular blocks with endpoints $-1,.2,.415,.605,1$ the counts are
$24,24,38,30$. Use the monomial conversion and positive-part bound of
Section~\ref{at:D:5} with these meshes. Evaluate the basis masses
by ball arithmetic, checking strict positivity. In particular with
angular weight $2\sqrt{1-x^2}$ before division by $\pi$, the
antiderivatives satisfy
$(j+2)I_j=(j-1)I_{j-2}-2x^{j-1}(1-x^2)^{3/2}$ for $j\ge2$.

For $H_{a_0}$, multiply each coefficient by
its radial Bernstein mass. At each fixed radial index take running
maxima of these products in order of increasing angular intervals and
indices. The resulting angular polynomial increases on each interval,
since its derivative uses consecutive coefficient differences, and it
has nonnegative jumps. Summing in the radial index gives the function
$h$ used above. Indeed before integration in radius the same prefix
maxima divided by their positive radial masses bound every score
and are nondecreasing. Thus they bound the maximum score by their
values at the largest angle coordinate.

In \texttt{support.cpp}, radial-mass-weighted coefficients are rounded
out at $10^{-13}$, and adding one unit to the stored lower value of
$Rz$ gives an upper value. Angular basis masses are rounded up
at $10^{-15}$. All products use the price signs to select upper or
lower bounds, and signed division in upper estimates rounds up.
The output common coefficients and $\EE J$ have units $10^{-19}$,
and individual costs have units $10^{-28}$. Each input coefficient
has absolute value at most $10^{13}$ stored units, each real parameter
has modulus at most $3$, and angular masses sum to less than
$2\cdot10^{15}$ stored units. Numerators before division have
magnitude below $10^{27}$, and accumulated costs stay below
$5000\cdot2\cdot10^{15}\cdot (15\cdot10^{13})<10^{34}$, within
the range of signed 128-bit arithmetic.
\subparagraph*{Integration against the monotone score.}
On each angular interval $[l,h']$ above $.415$, the derivative
measure is a mixture of scaled beta laws with parameters
$(i,D'+1-i)$ for $1\le i\le D'$, weighted by consecutive differences
of coefficients. Include atoms at the jumps. For $P_1$ and the
right side of \eqref{F:trips}, use upper chords by convexity in $t$,
with $(s-t)_+$ in the latter formula. For $P_1$ one may also use
the bound by its value at the mean plus half the maximum
second derivative times the variance when $h'<1$.
For $P_2$ use its value at the mean for each term, a lower estimate
by convexity in $t$. The resulting function $F_2(\rho)$ of the
correlation is convex. Indeed in the active range the derivatives of
each summand before multiplying by its weight are
\[
 \frac{1/2-t^2/(1+\rho)}{\pi\sqrt{1-\rho^2}},\qquad
 \frac{\rho(1+\rho)+2(1-2\rho)t^2}
      {2\pi(1+\rho)(1-\rho^2)^{3/2}} .
\]
The first vanishes at entry. The second is nonnegative for $t\ge.415$,
by minimizing the quadratic for $\rho\le1/2$ and using
$2t^2\le1+\rho$ for $\rho>1/2$.

The code \texttt{angcheck.py} takes $F_2=F_2(-.25)$ and
$m=F_2'(-.25)$ before rounding. Within $.02$ of $-.25$, take
as $P_*$ a lower bound on half the second derivative from the terms
active throughout. Elsewhere compare the tangent at the midpoint of
every panel of width $.001$ with the proposed quadratic at both
endpoints, sufficient by concavity of the difference. Prefix sums
give the active terms. For the triple bound take panels of width
$.0001$ for $s$ from $.415$ to $.85$. Use the upper endpoint in
$(s-t)_+^2$ and $1/\sqrt{1-s^2}$ and the lower in $1/s$ and
$4/(9s^2-1.5)^2$. The resulting tables use cumulative bounds for
progressively larger domains, rounded out at $10^{-10}$.

\subsubsection{The scalar verification and the polar loss}\label{at:F:6}
The calculations in \texttt{finish.py} and \texttt{verify.py} assume
$4(S-S_*)\le\varepsilon$, first with $\varepsilon=0$ and then
with $\varepsilon=-.0036$. Divide $[-.26,.14]$ into closed panels
of width $1/20000$ for each $x_i$, which is allowed since
$\ell_i\le1/\sqrt{2\pi}$. For each price block the scalar minimum
on a panel is bounded below by taking the two endpoints for every
individual triple, using concavity before taking the maximum.
For a prescribed interval of $Z$ insert its lower endpoint in the
resulting positive coefficient of $Z$ and use the upper endpoint
in $U$ and in estimating $s$. Any negative coefficient of $V$
uses upper panel bounds for $x_i^2$. First use only $\beta=0$
to bound $\ell_{\max}$ and $V$. Apply all rows with these bounds
and refine three times. The comparison with $\beta=0$ also excludes
$Z\ge2.5$ without any upper bound on $Z$.

Use the panel argument of Section~\ref{at:F67:6.3} with
five labels and zero bonus. Thus, writing the constraints
(including \eqref{F:weak}) as $\sum_i A_{j,t_i}\le R_j$,
remove a panel $t$ if $A_{j,t}+4\min_s A_{j,s}>R_j$ for any row
on the remaining set. Certify any additive objective $\sum_i o_{t_i}$
by the upper bound $m\cdot R+5\max_t(o_t-\sum_jm_j A_{j,t})$,
$m\ge0$, using $o=0$ to test infeasibility.
Scalar entries are rounded out in units of
$10^{-10}$. Each nonnegative multiplier is an integer in units of
$10^{-6}$, checked to have sum below $100$ over all rows. The code
checks the scaled entries before the dot products. Their magnitudes
below $10^{10}$ and the integer multiplier sum below $10^8$ bound
all dot products below $10^{18}$. Final scalar additions use Python
integers. No fractional assignment of cells to panels is required.

For $Z\le z<2.08$ apply the spectral and trace estimates of
Section~\ref{at:F67:6.2} with $n=4$, $v=.26$,
$Y=-\sum x_i$, $s_*=\sqrt{4/5}$ and
$\lambda=5/4-\sqrt{3z/4}>0$. They give
\begin{align*}
 s_*\sum_i\ell_i-\tr B
 &\le \ell_{\max}\left(5s_*-\sqrt\lambda
              -3\sqrt{(5-\lambda)/3}\right)
     +\frac{(2v+\max_i x_i+Y/5)V}{2s_* W}.
\end{align*}
Indeed in the cubic numerator there, bound $x_i$ by its maximum
and drop $-2vY^2/5$. Use $W\ge(5v-Y)^2/5$.
For each surviving interval of $Z$, apply
these estimates and the array inequality to the remaining combination
of $Y,V$. The upper bound on $\mu$ can be used throughout
$\alpha(\mu-s_*(5v-Y)+\text{error})$ by monotonicity for the
indicated ranges. A separate upper bound on $Y$ is used in the
coefficient of $V$ and in the denominator.

The two loops in \texttt{verify.py} give the following checks.
For $\varepsilon=0$ all intervals from $Z=1.08$ onwards are excluded,
and the largest certified upper bound on $D$ is below $.01654$.
For $\varepsilon=-.0036$ all intervals are excluded.
This proves the theorem.

\Needspace{9\baselineskip}
\subsection{Intermediate losses for five through seven labels}\label{sec:F5}

\subsubsection{The transfer comparison}\label{at:F5:1}
At intermediate losses we keep a second estimate for the odd degrees
and interpolate in three variables to control the direction of the
centroid error. We give the common argument and complete it at five
labels. Section~\ref{sec:F67} supplies the remaining parameters and refinements.

\begin{theorem}
For $k=5$ and $.001300\le D\le.01654$, $S(f)>S(C)$. Hence
$S(f)\ge S(C)$ without any restriction, with equality only for
the regular partition in polar coordinates up to null sets.
\end{theorem}
Indeed Sections~\ref{sec:L} and \ref{sec:A} cover $D\le.001300$ and Section~\ref{sec:F} gives
$D<.01654$ whenever $S(f)\le S(C)$. Use the six parameter rows
in \texttt{arithmetic.py} and run \texttt{bash check.sh} in
\path{prior/local_radii/bridge5} after the checks of Sections~\ref{sec:L} and \ref{sec:A}.

Keep the notation of Section~\ref{sec:L}. Thus $n=k-1$, $m=k-2$, $r=1/n$,
$\alpha=\mu/n$, $\delta=D/\alpha$, $h=f-C$, $S=S_{-r}$,
$E_j=\|\Pi_j h\|_2^2$ and $E_1=N^2+\delta^2/n$. On edge $i<j$ use
\begin{align*}
 &u=(X_i-X_j)/\sqrt2,\quad w=(X_i+X_j)/2,\quad
 Y_\ell=X_\ell+2w/m\quad(\ell\ne i,j),\quad b=|Y|,\\
 &Z=\max Y_\ell/b,\quad Z'=-\min Y_\ell/b,\quad T=\sqrt2(bZ-kw/m)_+,\\
 &g_e=C_i f_j-C_j f_i,\qquad G_e=T_{-r}(C_j-C_i)/r,\qquad
 \Lambda=\sum_e\E G_e g_e .
\end{align*}
The independent $u,w,Y$ are standard normal, $N(0,m/(2k))$
and standard on the centered $m$-coordinate space respectively.
Thus $C_i=\one_{u>T}$ and $C_j=\one_{u<-T}$. With $\theta=1/(km)$,
Section~\ref{at:L:4} and Section~\ref{at:L:A} give
\begin{equation}
 G_e(u)\ge G H_\theta(u),\qquad
 H_\theta(u)=\int_0^u e^{-\theta v^2/2}\dd v\qquad(u\ge0),\label{amseq:F5:score}
\end{equation}
where $G\in(0,1)$ is the lower bound on $G_e'(0)$ in the
\texttt{certg}\emph{k}\texttt{.npy} table for the $(w,b)$ panel.
The score differences are odd in $u$. Write $p_0=\phi(0)$.

\subsubsection{Two bounds on the objective}\label{at:F5:2}
Set $t=.88$, $\mathcal O_t=(T_t-T_{-t})/2$ and
$\Delta_t=\mathcal O_t(C_i-C_j)$. Both rows below give
\begin{equation}
 n(S(f)-S(C))\ge
  2\sum_e\E\mathcal G_e g_e+B_0 E_0+rE_2-AE_1-\epsilon_0.\label{amseq:F5:objective}
\end{equation}
\[
\begin{array}{c|cccc}
 \text{mode}&\mathcal G_e&B_0&A&\epsilon_0\\\hline
 0&(1-c)G_e&n&A_0&0\\
 1&G_e-(r^2/t^3)\Delta_t&n-.05&A_1&\epsilon_B
\end{array}
\]
At five labels $(c,A_0,A_1,\epsilon_B)=(.429,.95,.9193,.001545)$.
Mode zero uses the Hermite expansion of Section~\ref{at:L:1} with
\[
 \sum_{d\ge3,\ d\ {\rm odd}}r^{d-1}E_d+(1-A_0)E_1\le2c\Lambda.
\]
Indeed Section~\ref{sec:A} gives $c=.345+.084$ and $1-A_0=.05$.
For mode one apply Section~\ref{at:D:2} to $f=C+h$ with constants
$H_t,K_t$. Writing $J=\langle C,\mathcal O_t C\rangle$ gives
\[
 \sum_{d\ge3,\ d\ {\rm odd}}r^{d-1} E_d
 \le\frac{r^2}{t^3}
 \left[H_t-J+K_t E_0-2\langle h,\mathcal O_t C\rangle-t E_1\right],
\]
since $r<t$. Use $\langle h,\mathcal O_t C\rangle=-\sum_e\E g_e\Delta_t$,
$r^2 K_t/t^3<.05$, $A_1\ge1-r^2/t^2$ and
$(r^2/t^3)(H_t-J)<\epsilon_B$. At $k=5$ the routine
\texttt{constants()} in \texttt{tables.py} verifies these inequalities
with $J\in(.3459613,.3459615)$ by Section~\ref{at:R:4},
using $\rho=\pm t$, lattice spacing $1/7$, cutoff $12$ and
Hermite degree 140.

\subparagraph*{Initial range of $N$.}
Assume $S(f)\le S(C)$. For each support line $\Lambda\ge aD-d$,
mode zero and the one-cell centroid estimate give
\begin{align}
 N^2&\ge 2(1-c)(aD-d)/A_0-\delta^2/n,\label{amseq:F5:lower}\\
 N^2&\le .407-n\alpha^2+2D.\label{amseq:F5:upper}
\end{align}
Indeed a cell of mass $p$ has centroid length at most
$\phi(\Phi^{-1}(p))$ by filling a half-line in its direction.
The check $\phi(z)^2\le.407\Phi(z)$ uses mesh $10^{-4}$ on
$[-3,0]$, $\Phi(z)\ge1/2$ above and
$\Phi(z)\ge|z|\phi(z)/(1+z^2)$ below by integration by parts.
Sum and use $\Tr B^2=n\alpha^2-2D+N^2+\delta^2/n$.

For a support line set $x=\sqrt2 a\alpha_{\rm upper}$.
By \eqref{amseq:F5:score} and $H_\theta(u)\ge u-u^3/(6km)$, the loss per edge and
sign in replacing $G_e$ by $a\alpha\sqrt2 u$ is bounded by
\[
 \int_0^\infty\pos{(x-G)u+Gu^3/(6km)}\dg(u)
 =p_0\left[(x-G)_++\frac{G}{3km} e^{-3km(1-x/G)_+}\right].
\]
Sum against upper panel masses and multiply by $kn$. For five
labels $.29074<\alpha<.290742$ by Section~\ref{sec:F}. Outside
$[-3,5]\times[0,8]$ use $20p_0 x\Pr(|w|>3\text{ or }b>8)<10^{-6}$.
With this allowance and \texttt{tmass5.npz}, \texttt{extra.py}
certifies $(a,d)=(.50,.000092),(.55,.000341),(.57,.000552)$.
Thus $N>0$ on the required range.

\subsubsection{Fixed tests and direction variables}\label{at:F5:3}
Use the decomposition and edge coordinates in Section~\ref{at:L:4}.
In particular $H=B-(\Tr B)P/n$ satisfies
\[
 H/N=O+P\operatorname{diag}(d)P,\quad
 o=\|O\|_F^2,\quad a_R=m|d|^2/k=1-o .
\]
Here $O$ is symmetric with zero row sums and diagonal and $\sum_i d_i=0$.
In this subsection the constant test uses $\tau$ directly, in place of
$l\tau$ in Section~\ref{sec:L}. For fixed $q>0,\lambda,\beta,\tau,l,h_*,z$ put
\begin{align*}
 F_i&=h_*(OX)_i+d_i(lX_i-\tau)
           -\lambda X_i(OX)_i+\beta(OX^{[2]})_i,\qquad X^{[2]}_i=X_i^2,\\
 I_e&=\frac2{q^2}\E\left[
 C_i\pos{q(F_j-F_i)-\sqrt2 zu-\mathcal G_e}
 +C_j\pos{q(F_i-F_j)+\sqrt2 zu+\mathcal G_e}\right].
\end{align*}
Completing squares as in Section~\ref{sec:L} gives
\begin{align}
 0\le\ &A(N^2+\delta^2/n)+2z\delta+\epsilon_0-2qN(h_*o+l a_R)
  +q^2\left[P_O o+P_R a_R+\sum_e I_e\right], \label{amseq:F5:test}\\
 P_O={}&n[(1-3/k)\lambda^2+(2-4/k)\beta^2+4\lambda\beta/k],
 \qquad P_R=k\tau^2/(mB_0).\nonumber
\end{align}
Indeed the linear part of $qF+zX$ pairs with $h$ to give
$qN(h_*o+l a_R)-z\delta$, and the square costs in \eqref{amseq:F5:objective} divide
the constant and quadratic squared norms by $B_0,r$ respectively.
The positive parts use only $0\le f_i\le1$.

Recall the edge variables of Section~\ref{at:L:4.1}. For $\ell\ne i,j$,
\begin{align*}
 t_a&=\sqrt{(m-1)/(2n)}, & a&=O_{ij}/t_a,& v_\ell&=O_{j\ell}-O_{i\ell},\\
 t_w&=\sqrt{(m-2)/m},& p&=(d_i+d_j)/\sqrt2,&
 W_\ell&=(O_{j\ell}+O_{i\ell}+2O_{ij}/m)/t_w .
\end{align*}
Put $d'=(d_i-d_j)/\sqrt{2k/m}$. Rotate
$(a,p)$ by setting $y=s_0a-s_1p$, $z'=s_1a+s_0p$ with
$s_0=.68$ at five labels and $s_1=\sqrt{1-s_0^2}$. Put
$s^2=|v|^2+(d')^2$, $R^2=1-y^2-s^2$, $R,s\ge0$.
Since $\sum_e ap=0$, the edge identities there give
\begin{align}
 (z')^2+|W|^2&\le R^2,\quad \sum_e y=0,\quad
 \sum_e y^2=\frac{n s_0^2}{m-1}o+\frac{k s_1^2}{2}a_R,\label{amseq:F5:edges}\\
 \sum_e|v|^2&=n o,\qquad\sum_e(d')^2=k a_R/2 .\nonumber
\end{align}
The same expansion gives $F_j-F_i=V+Uu$ with
\begin{align*}
 A_w&=h_*-(\lambda+4\beta/m)w,\qquad
 a_w=t_a(h_*+(2\beta+2\lambda/m)w),\qquad p_w=-l/\sqrt2,\\
 V&=v\cdot(A_wY+\beta Y^{[2]})-\sqrt{2k/m}\,d'(lw-\tau),\\
 U&=\sqrt2\big[(s_0a_w-s_1p_w)y+(s_1a_w+s_0p_w)z'\big]
       +\lambda t_w W\cdot Y/\sqrt2 .
\end{align*}

\subparagraph*{Finite set of directions.}
Let $J,L$ denote the two grid parameters \texttt{Ny,Ns}.
Use $\theta_i=i\pi/J$, $\varphi_j=j\pi/(2L)$,
$0\le i\le J$, $0\le j\le L$.
Consider the vertices
\begin{equation}
 (y,R,s)=\kappa(\cos\theta_i,\sin\theta_i\cos\varphi_j,
                         \sin\theta_i\sin\varphi_j),\qquad
 \kappa=\sec\!\frac{\pi}{2J}\sec\!\frac{\pi}{4L}. \label{amseq:F5:vertices}
\end{equation}
Their convex hull contains the unit sphere portion $R,s\ge0$.
For a point of the unit sphere choose the two adjacent meridians
in $\varphi$. In either of their planes, the convex hull from the
$\theta$ grid contains the half-disk of radius $\kappa\cos(\pi/(2J))$,
by the distance of each chord from the origin. At a fixed height $y$,
joining the two resulting radial segments gives reach at least
$\cos(\pi/(4L))\sqrt{\kappa^2\cos^2(\pi/(2J))-y^2}$
in every intervening direction, which suffices.

Keep $(z',W)/R$ and $(v,d')/s$ fixed as the point varies, choosing
arbitrary allowed directions at zero. Then $I_e$ is convex in
$(y,R,s)$ because its fields are linear.
Suppose on the vertices we have proved
\[
 I_e\le c_0+c_1y+c_2y^2+c_v|v|^2+c_d(d')^2+\epsilon_e .
\]
At a unit point the same bound holds with the addition of
$\rho(\kappa^2-1)$ where $\rho=\max(0,c_2,c_v,c_d)$.
Indeed the sum of the three variances in a convex representation
is exactly $\kappa^2-1$. The direction ratios are fixed so the
coefficient on $s^2$ is at most $\rho$. This loss will be included
in \eqref{amseq:F5:test}.

\subsubsection{Score panels}\label{at:F5:4}
Use the outer integration bins of Section~\ref{sec:L}
\[
 w\in[w_0,w_0+.01],\qquad b\in[b_0,b_0+.02].
\]
For five labels keep $-2.50\le w\le3.30$, $0\le b\le7$, $|u|\le6$.
The contribution of all omitted points to $q^2\sum_e I_e$ on the
original unit directions is below $10^{-6}$. To see this use
$|V|\le V_*$, $|U|\le U_*$ with
\[
 V_*=(1.5+.54|w|)b+.13b^2+1.83(1.35|w|+.7),\qquad
 U_*=\sqrt2(1.72+.25|w|+.10b).
\]
These follow by the displayed formulas and the actual parameter
ranges. Bound the integrand for a positive $u$ by
$.16(V_*+u U_*)+.18\sqrt2 u+.1$,
using $(r^2/t^3)|\Delta_t|<.1$ and $G_e\ge0$.
Use the union of $u>6$, $|w|>3.30$, $b>7$ and
$\{u>5.89, |w|>2.50\}$ because $w<-2.50$ implies $T>5.89$.
Multiply by 40 for the two signs, the ten edges, and the factor two.
The script \texttt{extra.py} checks the bound by products of
one-dimensional incomplete gamma integrals.
Thus convex interpolation can use the truncated $I_e$, with this
error added separately.

At $k=5$ the three centered coordinates of $Y$ with length $b$
can be written as $\sqrt{2/3}\,b$ times cosines spaced by $2\pi/3$.
By sorting and symmetry it suffices to integrate
$\psi$ uniformly from $0$ to $\pi/3$ and average all permutations.
Then
{\small \[
 \max Y=bZ,\quad -\min Y=bZ',\quad
 Z=\sqrt{2/3}\cos\psi,\quad Z'=\sqrt{2/3}\cos(\pi/3-\psi),\quad
 \sum Y_\ell^3=b^3\cos(3\psi)/\sqrt6 .
\]}
The code uses \texttt{Na} equal bins for $\psi$.

\subparagraph*{The odd-part correction.}
For row one let $a_t=t/\sqrt{1-t^2}$ and
$p_*=(r^2/t^3)a_t p_0$. For a standard normal $Z_0$, define
\[
 D_M(x)=\E\left[\Phi(x-B)-\Phi(-x-B)\right],
 \qquad B=(M+\sqrt3 Z_0)_+,\qquad
 d_M(x)=\frac{D_M(x)}{2p_0 x}\quad(x>0)
\]
with continuous extension to zero. For $u\ge0$,
\begin{equation}
 (r^2/t^3)\Delta_t\le p_*u
       \big[d_{M_+}(a_tu)+d_{M_-}(a_tu)\big],
 \qquad M_\pm=\sqrt2 a_t
 \begin{cases}
 bZ-kw/m&(+),\\
 bZ'+kw/m&(-).
 \end{cases} \label{amseq:F5:noisy-score}
\end{equation}
Divide the noisy scores by $\sqrt{1-t^2}$. At correlation $t$ the
normalized pair difference is standard normal shifted by $a_tu$,
independent of the pair mean and the other scores. Given those
variables, labels $i,j$ win beyond opposite thresholds $\pm B$.
For $u\ge0$ the probability difference decreases in $B\ge0$,
so retain only the competitor with largest $Y_\ell$. The threshold
becomes $(M_++\sqrt3Z_0)_+$ since the noise variance in the difference
of a competitor and the pair mean is $3/2$ before scaling by $\sqrt2$.
At $-t$ swap $i,j$ and use the smallest $Y_\ell$. Taking the half
sum gives \eqref{amseq:F5:noisy-score}.

Here $d_M$ decreases weakly in $M$. The table uses $M$ rounded
down to a multiple of $1/40$ in $[-12,12]$, rounding all larger
values down to 12. For $M<-12$ simply take $B=0$.
The inputs to this rounding are the lower endpoints of $bZ-kw/m$
and $bZ'+kw/m$ multiplied by $\sqrt2 a_t$.
For each tabulated $M$ compute the derivative
\[
 D'_M(x)=2\phi(x)\Phi(-M/\sqrt3)
   +\frac12\sum_{\pm}\phi((M\pm x)/2)
       \Phi((M\mp3x)/(2\sqrt3)).
\]
This follows by completing the square in the density on $B>0$.
The function $D'_M/(2p_0)$ is the average of
$\exp(-(x\pm B)^2/2)$ over the signs and $B$, so its second derivative
has magnitude at most 1. Averaging it over $[0,x]$ gives $d_M(x)$.
The trapezoid rule of mesh $a_t/100$ for this average costs at most
$a_t^2/120000$, also covering the limiting value at zero which is
evaluated directly. This gives upper tables for $p_*d_M(a_tu)$
on the grid $u=j/20$ up to 6. The same script tabulates upper
values of $1-H_\theta(u)/u$.

Write $L(u)$ for
\[
 G\big(1-H_\theta(u)/u\big)+p_*
 [d_{M_+}(a_tu)+d_{M_-}(a_tu)].
\]
Each average of an exponential on a dilated interval has second
derivative bounded by the bound before averaging divided by three,
by integrating the squared dilation factor on $[0,1]$.
Hence the linear interpolation error in $L$ on a grid interval
is at most
$(\theta+2p_*a_t^2)/(24\cdot400)<.00006$.

\subparagraph*{Replacing the score by a slope.}
Let $j_*$ be the fifth parameter (\texttt{base}) of a test,
$u_*=j_*/20$. In row one let $Q$ be the largest upper tabular
value of $L$ up to $u_*$. Put $g=G-Q-.00006$.
In row zero put $g=(1-c)G H_\theta(u_*)/u_*$, rounded down by
using the tabulated upper value for $1-H_\theta(u_*)/u_*$.
Then
\[
 \mathcal G_e\ge gu\quad(0\le u\le u_*).
\]
On the rest of $[0,6]$ use five intervals with node indices
$j_*,j_*+5,j_*+10,j_*+16,j_*+32,120$.
On $[a,b']$ in this list let $e$ denote the positive part of
the excess of the maximum upper tabular $L$ there above $Q$.
In row zero use instead the positive part of $g$ minus the
tabular lower slope at $b'$, by monotonicity of $H_\theta(u)/u$.
This proves $\mathcal G_e\ge(g-e)u$ on that interval.
The use of $e$ here for a nonnegative scalar is local to this estimate.

\subsubsection{An upper bound along the normal line}\label{at:F5:5}
We describe how \texttt{bridge.cpp} handles one panel at one vertex
of \eqref{amseq:F5:vertices}. Let $C_{\rm sl}=g+\sqrt2 z-qU$ denote the effective slope.
For either sign of $V$ the two positive parts paired at $u,-u$
with $u\ge T$ are bounded, apart from the interval corrections,
by the integrand in
\[
 \mathcal B(x,c,T)=\int_T^\infty\left[\pos{x-cu}+\pos{-x-cu}\right]\dg(u),
 \qquad x=q|V|,\quad c=C_{\rm sl}.
\]
The extension beyond 6 is allowed since the integrand is nonnegative.

\subparagraph*{Permutation and direction bounds.}
Let $D_0$ be an upper bound on $(2k/m)(lw-\tau)^2$,
and $P_0$ one on $\|A_wY+\beta P_mY^{[2]}\|^2$ with $P_m$ the
zero-sum projection on $m$ coordinates. For five labels
\[
 \norm{A_wY+\beta P_3Y^{[2]}}^2
   =A_w^2 b^2+2\beta A_w b^3\cos(3\psi)/\sqrt6+\beta^2 b^4/6,
\]
since $\sum Y_\ell^4=b^4/2$ by the zero-sum constraint.
The code uses endpoint maxima of the three terms separately,
taking the correct endpoint of $b^3$ when the cross coefficient
is negative. Cauchy--Schwarz and the zero sums give
\begin{equation}
 x\le M=q s\sqrt{P_0+D_0},\qquad
 \E_{\rm perm}x^2\le q^2\left[P_0|v|^2/(m-1)+D_0(d')^2\right]\le M^2 .
 \label{amseq:F5:permutation}
\end{equation}
In fact a uniform permutation of a zero-sum vector has covariance
equal to its squared length times $P_m/(m-1)$.

For a fixed panel take
\[
 U_0=\max_w\sqrt2(s_0a_w-s_1p_w)y,\quad
 J_0=\max_w\sqrt2|s_1a_w+s_0p_w|,\quad
 K=\sqrt{J_0^2+\lambda^2 t_w^2 b_{\max}^2/2}.
\]
Replace the first term of $U$ by $U_0$, using monotonicity.
The remaining term has magnitude at most $RK$ and permutation
mean at most $RJ_0$. Since $\mathcal B$ is convex in $c$,
its value is at most the convex interpolation between
\[
 c_1=g+\sqrt2 z-q(U_0+RK),\qquad
 c_2=g+\sqrt2 z-q(U_0-RK),
\]
with weight on $c_1$ having permutation average at most
$\omega=(1+J_0/K)/2$. If $R=0$ both endpoints agree.

\subparagraph*{A one-dimensional majorant.}
At either fixed slope $c$ we need
$\mathcal B(x,c,T)\le d+w'x^2$ for $0\le x\le M$.
Set $a=|c|$. Subtract the constant $2(-c)_+\phi(T)$.
For $a>0$ the remaining function $F(x)$ is zero for $x\le aT$,
and for $x>aT$ it equals
\[
 x(\Phi(x/a)-\Phi(T))-a(\phi(T)-\phi(x/a)).
\]
For $a=0$ it equals $x(1-\Phi(T))$.
For $T>0$ let $b_T>T$ solve
\[
 b_T(\Phi(b_T)-\Phi(T))-2(\phi(T)-\phi(b_T))=0 .
\]
Put $b_0=0$. For $v>T$ the derivative of the left side as a
function of $v$ is $\Phi(v)-\Phi(T)-v\phi(v)$, with derivative
$v^2\phi(v)>0$. Thus the root is unique, and $F(x)/x^2$
increases up to $a b_T$ and decreases thereafter, by differentiation.
Also $F$ as a function of $x^2$ is concave from that point onwards,
since the derivative just calculated is then nonnegative.
It follows that if $M\le a b_T$ we can use $F(M)x^2/M^2$,
with the zero case immediate. Otherwise use a tangent in $x^2$
at any $X_0\ge a b_T$, $X_0>0$. It dominates everywhere,
since its concave portion joins the line from the origin tangentially.
Its slope is $(\Phi(X_0/a)-\Phi(T))/(2X_0)$ and its intercept is
$F(X_0)$ minus the slope times $X_0^2$. Use the limiting formulas
for $a=0$. The program chooses the tangent points heuristically
subject to these inequalities. If $M<10^{-9}$ one may simply
use $F(x)\le M/2$.

For the two resulting pairs $(d_i,w'_i)$ including the constants,
take
\[
 d=d_2+\omega(d_1-d_2)_+,\qquad w'=\max(w'_1,w'_2).
\]
This gives the permutation-averaged bound $d+w'\E_{\rm perm}x^2$,
using \eqref{amseq:F5:permutation}. In particular no independence of $U$ and $V$ is needed.

\subparagraph*{Thresholds within a panel.}
Enclose $T$ by $[T_0,T_1]$ on a mesh of $1/4000$, with $T_1>T_0$,
using the extreme values of $w,b,Z$. For fixed $x,c$ the second
derivative of $\mathcal B$ with respect to $T$ is bounded below by
$-2(-c)_+\phi(0)$, by differentiating the integrand at the lower
limit. This holds also as a weak derivative since the first
derivative is continuous. Therefore linear interpolation from the
two endpoints is an upper bound with the addition of
$.1(-c_1)_+(T_1-T_0)^2$. Compute $d,w'$ at both endpoints as above.

For the interpolation weight it suffices to know
\[
 \E[T\mid\text{panel}]\ge
 \bar T=\sqrt2\big((b_0+.00970)\E[Z\mid\text{panel}]
                      -(k/m)(w_0+.00510)\big)_+ ,
\]
by independence and Jensen's inequality. Indeed for a density on
an interval of width $h$ with absolute log derivative bounded by $L$,
the mean differs from the midpoint by at most $Le^{Lh}h^2/12$,
by subtracting the midpoint density before integrating centered distance.
For the upper estimate on $w$ one needs only the increasing side,
where $L\le 2.51/.3$. For the lower estimate on $b$ compare
$b e^{-b^2/2}$ with $e^{-b^2/2}$, for which $L\le7$.
The angular mean is obtained by integrating the cosine.
Choose the weight on $T_0$ as $(T_1-\bar T)/(T_1-T_0)$
clipped to $[0,1]$ and rounded up. This is justified even when
the two endpoint bounds fail to be ordered. Indeed shrink $T$
toward $T_0$ by a constant factor so its conditional mean gives
this weight. This increases $\mathcal B$ pointwise. Now interpolate
with that random threshold, average over permutations at each
fixed $w,b,\psi$, and then average over the panel. The coefficients
on the right of \eqref{amseq:F5:permutation} are constant throughout the panel.

\subparagraph*{Interval corrections.}
On a remaining interval $[a,b']$ with slope loss $e$, the correction
is zero if $M\le(c_1-e)a$. Otherwise the increase of each positive
part is at most $eu$. If $c_1>e$, at most one of them can increase.
Thus add
\[
 (1+\one_{c_1\le e})e
  \left(\phi(\max(T_0,a))-\phi(b')\right)_+ .
\]
For the main integral the panel can be skipped if $M<c_1 T_0$.
All these bounds are multiplied by the upper panel probabilities
from the companion radial and pair-mean tables and by the uniform
angular-bin mass.

\subsubsection{Numerical enclosures and the final comparison}\label{at:F5:6}
The program prints three coefficients $Z_*,X_*,Y_*$
for the interior contribution to $I_e$, normalized by $2/q^2$.
The bound at each vertex before numerical errors is
$Z_*+X_*|v|^2+Y_*(d')^2$.
Since $|v|^2+(d')^2=s^2$, it suffices to verify two affine
inequalities, at $(s^2,0)$ and $(0,s^2)$. The LP solver proposes
the five multipliers $c_0,\ldots,c_d$. The inequalities are checked
on the printed values by rational arithmetic with slack greater
than $10^{-7}$. The magnitude limits are 1 for the multipliers
and 200 for the output coefficients. Rounding the coordinates
(printed to 13 significant figures) contributes less than $10^{-8}$
in these inequalities since $|y|,s<1.03$. This covers conversion
of the coefficients too.

Use the binary64 conventions and product bound $\gamma_j$ of
Section~\ref{at:L:C}. For Euclidean norms use the triangle inequality
on input errors. All transcendental inputs come from Arb. In
\texttt{bridge.cpp}, \texttt{eps} denotes $10^{-10}$ before conversion.
The following budgets are for the six five-label rows. Section~\ref{sec:F67}
gives the necessary adjustments.

\subparagraph*{Elementary operations.}
\renewcommand{\labelitemi}{$\bullet$}\begin{itemize}
\item All trigonometric inputs and vertex coordinates differ
from their real values by at most $10^{-13}$, by the conversion
tests in \texttt{arithmetic.py}. Coordinate endpoints in each
panel have error below $10^{-14}$.
The code for $X,Y$ (the two arguments before multiplication by
$\sqrt2 a_t$), $T$ and $\bar T$ therefore has error below
$5\cdot10^{-12}$, using absolute term sums below 40 and
$\gamma_{25}$. The factor \texttt{2.6201618703718204} differs
from $\sqrt2 a_t$ by less than $10^{-15}$.
The downward offsets in the indexing, the offsets at the
thresholds and the upward offset in the interpolation weight
cover these errors. In this last step the rounded-down mean
threshold is already a lower bound. The denominator is at
least $.00025$ and the numerator has magnitude below 8, so
the arithmetic cost in the ratio is below $3\cdot10^{-11}$.
The skip tests use the lower panel bound before flooring it
to the $1/4000$ mesh. This bound already includes a downward
offset. Interpolation uses the floored bound.
\item The absolute errors before the credits for $P_0,D_0$ are
below $4\cdot10^{-11}$. For $P_0$ use
$|h_*|+(\lambda+4\beta/3)|w|\le3.3$, $b\le7$,
$|g_j|\le.41$ for the two angular cubic factors, and
$\beta\le.13$. The sum of the term magnitudes is below 700
and the paths have fewer than 50 factors. The angular input
error contributes at most
$2(.13)(3.3)7^3\cdot10^{-13}$.
For $D_0$ the squared term has absolute sum below 100 and fewer
than 25 factors. Thus their credited values can be used directly
as exact upper bounds in \eqref{amseq:F5:permutation}. With those dyadics fixed, the
errors in the evaluation of $M$ including the vertex input
are below $2\cdot10^{-12}$ before its final credit.
\item In the slope calculation $|a_w|\le1.6$, $|p_w|<1$,
and $|U_0|<5$. The error in $J_0$ before the credit is below
$10^{-12}$ by $\gamma_{30}$ times 10. With the credited
value held fixed, the error in the norm for $K$ is below
$10^{-12}$ by the triangle inequality on its two entries.
The code enlarges $K$ as well, using the enlarged interval
for convex interpolation. Since $K\ge .28(.02)/\sqrt6$,
the extra numerator and ratio credits give an upper weight
even allowing for these changes. In fact the numerator with
its extra credit bounds the product of the true mean-ratio
bound with the enlarged denominator, by the triangle inequality
and $J_0/K\le1$. The preliminary errors in $c_1,c_2$ using
the enlarged interval are below $3\cdot10^{-12}$, from the
vertex input error and $\gamma_{50}$ times 20.
A common downward shift in both slopes is legitimate. The
last downward credits cover both errors, using the common
shifted secant before the final independent rounding steps.
The table maxima for the slope and residual intervals involve
term sums below 4 and fewer than 20 operations on a path.
Their offsets ensure a lower initial slope and upper interval
losses. Each main or tail skip test has an additional $10^{-10}$
on the left, exceeding its product error (below $10^{-12}$).
\end{itemize}

\subparagraph*{Normal functions and tangent bounds.}
At nodes $j/4000$ the values of $\phi,\Phi$ have absolute
errors below $10^{-13}$. The numbers $b_T$ are bracketed to
$10^{-8}$ by the root test in \texttt{normtables()}.
Only the verified bracket is used to choose the line from
the origin or a tangent point. In the second case the test
uses the upper endpoint with offset $2\cdot10^{-8}$.
For $0\le y<7$ the function \texttt{val} uses Taylor polynomials
of order two in the displacement of magnitude below $.000251$.
Both third derivatives are bounded by 4 over this half-line
by the Gaussian derivative formulas. For $y\ge7$ the replacement
by $0,1$ costs below $10^{-11}$. Including arithmetic and the
division to obtain $y$, the absolute errors are below $2\cdot10^{-11}$.
Indeed for $y\le7$ the division and displacement errors are
below $10^{-14}$, and the polynomials have absolute term sums
below 3 with fewer than 20 operations on a path.
The denominator floor at $10^{-30}$ only occurs when
the limiting values apply.

We charge errors of a line slope $w'$ against $w'M^2$, by \eqref{amseq:F5:permutation}.
Fix the computed dyadic slopes and upper support $M$ after
their credits. On the branch $M<10^{-9}$ there is no division.
On the other branches $a<3$ and the numerator evaluation
of $F(M)$ has absolute error below $10^{-9}$ since $M<6$.
After division by $M^2$ and multiplication by the moment upper
bound the error is still below $2\cdot10^{-9}$.
For a tangent, take the computed point as the exact choice, with
$M/5<X_0<80$ as tested. The intercept error is below
$3\cdot10^{-9}$ by the normal bounds applied to
$X_0(\Phi(X_0/a)-\Phi(T))/2-a(\phi(T)-\phi(X_0/a))$.
The slope error after multiplication by $M^2$ is below
$10^{-9}$ by $M^2/X_0\le5M$. Clipping the computed intercept
or slope from below at zero is harmless. Taking the larger
of the two slopes preserves these error bounds.
Allowing $2\cdot10^{-8}$ in the unnormalized paired integral on
each panel covers all these errors, including the final products,
maxima and additions (absolute sums below 200 with fewer than
100 rounding factors after charging the normal terms).
Multiplication by $2$ and summation over ten edges costs less
than $5\cdot10^{-7}$ overall since each input mass array sums
to less than $1.0000001$.

All subsequent sums are nonnegative. There are at most
$580\cdot350\cdot14$ panels. The additional relative error is
below $4\cdot10^{-10}$ by the product bound. Use the verified
bound 200 on each printed coefficient. Thus the error after
restoring the factor $q^2$ and summing ten edges is below
$10^{-7}$. A subnormal error below $10^{-300}$ per operation
has no effect on these bounds since divisors are at least
$10^{-30}$. Together with the omitted exterior the estimates
are covered by the single allowance $.000004$ in \eqref{amseq:F5:test}.

\subparagraph*{Checking coverage.}
With $e_*=kn/2$ and $L_*=e_*[c_0+\rho(\kappa^2-1)]$ put
\begin{align*}
 L_O&=P_O+L_*+\frac{n s_0^2}{m-1}c_2+n c_v,\qquad b_O=h_*,\\
 L_R&=P_R+L_*+\frac{k s_1^2}{2}c_2+\frac k2 c_d,\qquad b_R=l .
\end{align*}
For each test the right side of \eqref{amseq:F5:test} is bounded by the convex
combination with weights $o,a_R$ of the following left sides,
by \eqref{amseq:F5:edges}--\eqref{amseq:F5:vertices}. Thus it suffices to verify both inequalities
\begin{equation}
 A N^2-2q b_i N+q^2 L_i+A\delta^2/n+2z\delta
               +\epsilon_0+\epsilon_{\rm num}<0,\qquad i=O,R.\label{amseq:F5:criterion}
\end{equation}
At five labels use $\epsilon_{\rm num}=.000004$.
The program \texttt{verify.py} divides
$[.001300,.01654]$ at multiples of $.0001$, obtaining 153 strips.
In each, \eqref{amseq:F5:lower} and \eqref{amseq:F5:upper} give lower and upper bounds on $N^2$.
The maximum constant term in \eqref{amseq:F5:criterion} uses both endpoints
of the enclosure for $\delta$ by convexity. Intersect the two
intervals in $N$ for each test, using a strict rational lower bound
on the square root of the discriminant after dividing it by four.
The union over the six tests contains the full required interval
in each of the 153 strips. All interval endpoints in this last
comparison are rational or compared by squaring.
This contradicts the assumed $S(f)\le S(C)$ and finishes the proof.

\Needspace{9\baselineskip}
\subsection{Six and seven labels}\label{sec:F67}

\subsubsection{Statement and proof plan}\label{at:F67:1}
\begin{theorem}\label{F67:thm:main}
For $k=6,7$, every fuzzy partition satisfies $S(f)\ge S(C)$
at $\rho=-1/(k-1)$. Equality forces the regular simplex up to
orthogonal transformations, unused coordinates, relabelling and null sets.
\end{theorem}
Use the polar frame of page~\pageref{intro:map} and the width estimates of Section~\ref{sec:B}, Part VI.
Sections~\ref{at:F67:2}--\ref{at:F67:5} extend
the local estimates of Section~\ref{sec:L} by the transfer argument of Section~\ref{sec:F5}.
Sections~\ref{at:F67:6}--\ref{at:F67:7} give the global bounds. The fourth moments in
Section~\ref{at:F67:5} allow the two seven-label estimates to meet in $N$.
\[
\begin{array}{c|c|c}
 k&\text{local and intermediate ranges}&
 \text{consequence of }S(f)\le S(C)\\\hline
 6&D\le .01270&D\le .01243720024\\
 7&D\le .00704\ \text{or}\ N\le .10735&N<.1067
\end{array}
\]

\subsubsection{Objective and initial bounds}\label{at:F67:2}
The common test also applies at eight and nine labels, where the
local bounds alone suffice. Use $n=k-1$, $m=k-2$, $r=1/n$,
$\theta=1/(km)$, $\alpha=\mu/n$, $\delta=D/\alpha$ and both
modes of \eqref{amseq:F5:objective} in Section~\ref{sec:F5}, with $A_1=1-r^2/.88^2$.
\[
\begin{array}{c|cccc}
 k&D_{\min}&c&A_0^{\rm sharp}&\epsilon_B\\\hline
 6&.000975&.2871&.95906&.001043\\
 7&.000616&.2117&.97186&.000775\\
 8&.000397&.1705&.97547&.000605\\
 9&.000274&.1446&1&.000488
\end{array}
\]
\begin{theorem}
A successful check of the two transfer inequalities on
$[D_{\min},D_{\max}]$ gives $S(f)>S(C)$ there. Together with
Section~\ref{sec:L} it proves the comparison for $D\le D_{\max}$, strictly
unless $f=C$ almost everywhere in the polar frame.
\end{theorem}

In mode zero, Section~\ref{at:L:2} and \texttt{cert/verify.py}
give the indicated $c$ before adding the trace cost, with $A_0=1$.
For $6\le k\le8$ use the mixed cubic table of Section~\ref{at:L:3} and
the same $v,\epsilon$ as in Table~\ref{L:tab}. With $u_0=1-r^2/v^2$,
\texttt{cubic678/cubic678.py} verifies
\[
 u_0 C_3+4L_0S_0r^4/(Kv^5)\le c,\qquad
 u_0\gamma_* r^2+r^4/v^4\ge1-A_0^{\rm sharp}.
\]
Thus one may retain the sharper coefficient on $E_1$. We do so
at seven labels, keeping $A_0=1$ at six. In mode one,
\texttt{support.py} checks the mass allowance $.05$ and
$\epsilon_B$ as in Section~\ref{sec:F5}, with mesh $1/9$, cutoff $12$ and degree 140.

For an initial bound on $N$ always take $A_0=1$ in \eqref{amseq:F5:lower}--\eqref{amseq:F5:upper} of Section~\ref{sec:F5}.
For $S(f)\le S(C)$ this gives
\begin{equation}
 2(1-c)(aD-d)-\delta^2/n\le N^2\le .407-n\alpha^2+2D . \label{amseq:F67:initial}
\end{equation}
Use $a=.50,.55,.60,.65,.70$. Compute the dyadic upper bounds $d$
by the panel formula in Section~\ref{at:F5:2} with exterior cost
\[
 kn\phi(0)x\left[\Pr(b>8)+\Pr(w>5)+e^{-9k^2/m^2}\Pr(w<-3)\right],
 \qquad x=\sqrt2 a\alpha_{\rm upper}.
\]
The last factor uses $u\ge-kw\sqrt2/m$ on the winning side for $w<0$.
The script integrates the maximum density for $\alpha$ on $[-12,12]$,
allowing $10^{-28}$ for the tails by $2k\phi(12)/n$.

\subsubsection{Testing and interpolation}\label{at:F67:3}
Use \eqref{amseq:F5:test}--\eqref{amseq:F5:permutation} of Section~\ref{sec:F5}, with $s_0$ now a test parameter. The two
$d_M$ terms of the five-label slope table scale by $(4/n)^2$.
By integrating the third-order Taylor lower bound on the exponential,
\[
 1-H_\theta(u)/u\le v-.90v^2+9v^3/14,\qquad v=u^2/(6km).
\]
The second derivative bounds only decrease, so step $1/20$ and error
$.00006$ still suffice. For $P_0$ in \eqref{amseq:F5:permutation} use Section~\ref{at:L:4.1}
\[
 -1\le b^{-3}\sum Y_\ell^3\le Z-\frac1{m Z},\qquad
 |P_mY^{[2]}|^2\le b^4(m-2)/m .
\]

\subparagraph*{Angular integration.}
In place of the planar angle use the upper masses $p_i$ of the
bins $[i/400,(i+1)/400]$ for $Z=\max Y_\ell/b$ from the array
\texttt{p} in \texttt{more}\emph{k}\texttt{.npz} (Section~\ref{at:L:B}).
Group up to 20 consecutive bins. On a group $[z_0,z_1]$ take
$Z\ge z_0$ and $Z'\ge1/(m z_1)$ by summing
$(Z-Y_\ell/b)(Y_\ell/b+Z')\ge0$. The upper bound for the
normalized third moment increases with $Z$.

For interpolation in $T$, use the group extremes for the endpoints.
For a group of positive upper mass use
\[
 \bar T=\sqrt2\left((b_0+.00970)
      \frac{\sum_i p_i i/400}{\sum_i p_i}
                       -\frac{k}{m}(w_0+.00510)\right)_+ .
\]
Indeed, for the threshold in the main integral we can first
decrease $Z$ to $i/400$ by monotonicity. Enlarge the masses of
these nonnegative integrals to $p_i$. The endpoint bounds after
permutation averaging are uniform on the group. The fraction in
$\bar T$ is the exact mean of the left endpoints $i/400$ under
the normalized weights $p_i$. As in Section~\ref{at:F5:5}, Jensen's
inequality makes $\bar T$ a lower bound for the mean threshold.
The midpoint estimates of Section~\ref{sec:F5} apply since the increasing side of
the $w$ density on $[-3,3.80]$ has log derivative at most $9$,
and the radial density on $[0,7.60]$ is proportional to
$b^{m-2}e^{-b^2/2}$ with $7.60(.02)^2e^{.152}/12<.00030$.

\subsubsection{Margins and the certificate}\label{at:F67:4}
The parameter order in \texttt{params.py} is the pair of angular
resolution integers $J,L$ of the direction grid in Section~\ref{sec:F5}, the
number of bins per angular group, the mode, the cutoff index,
$q,\lambda,\beta,\tau,l,h_*,z,s_0$ and the positive auxiliary
tangent parameter \texttt{rate}. The ranges used below are
\[
 .02\le q\le .20,\quad .1\le\lambda\le .35,\quad
 0\le\beta\le .15,\quad 0\le\tau\le1.4,\quad
 .3\le l,h_*\le1.8,\quad |z|\le.35 .
\]
We use $J\ge16,L\ge6$, between 6 and 20 bins per angular group,
and $s_0\in[.5,.85]$.

For the exterior use the bounds
\begin{align*}
 |V|&\le (1.8+.5|w|)b+.15b^2+1.74(1.8|w|+1.4),\\
 |U|&\le \sqrt2(2.4+.29|w|+.18 b).
\end{align*}
Indeed $t_a\le\sqrt{3/8}$,
$t_a(2\beta+2\lambda/m)\le .29$ by checking the four values
of $m$, and $l/\sqrt2\le1.8/\sqrt2$.
The omitted region lies in the union
$u>6$, $|w|>3.8$, $b>7.60$ and $\{u>5.45,|w|>3\}$ on the
positive side, since $3k\sqrt2/m>5.45$.
Allow $.06$ for the correction to the noise gradient.
The scalar script integrates these bounds as in Section~\ref{sec:F5}
and checks a total below $.0000025$.

For the arithmetic use the conventions and the component estimates
of Section~\ref{sec:F5}, with these explicit adjustments.
The grouped angular masses are exact dyadics. The endpoints and
the rational mean of the angular coordinate, and the two bounds
on the cubic factor, have conversion errors below $10^{-14}$.
The mean-coordinate linear term and threshold errors are still below
$5\cdot10^{-12}$ since $k/m\le1.5$.
For $P_0$ the absolute sum of the expanded terms is below
$(3.7\cdot7.6+.15\cdot7.6^2)^2<1400$, and the error
before the $10^{-10}$ credit is below $4\cdot10^{-11}$
using $\gamma_{65}$ and the cubic-factor input error.
For $D_0$ use a sum below $210$ and $\gamma_{30}$.
In the slope calculation $|a_w|<2.3$,
$|p_w|<1.28$, $|U_0|<6$ and $K\ge .001$.
The bounds on the secant weight and both slopes still hold since
the input errors in the Euclidean norm are below $10^{-12}$.
The new tabular products and the cubic in $v$ have absolute
term sums below 3 with fewer than 30 rounding factors and
an upward credit of $10^{-10}$. The correction to the exponential
is monotone in the true argument, so an endpoint upper bound at
the larger $u$ suffices in mode zero.
For the normal evaluation use $|c_i|<4$, $M<9$ and the same
tested bound $M/5<X_0<80$. The estimates using $w'M^2$ remain
below $3\cdot10^{-9}$ for each of the slope and intercept errors,
by substituting these ranges in the formulas of Section~\ref{sec:F5}.
Thus the $2\cdot10^{-8}$ allowance per unnormalized paired integral
still suffices. For at most 36 edges and input mass sums below
1.02 this costs less than $1.6\cdot10^{-6}$ overall.
At most $680\cdot380\cdot67$ panels yield relative summation error
less than $2\cdot10^{-9}$. With the tested output bound 200,
$q^2\le.04$, and $\kappa^2<1.03$, the resulting absolute allowance
is below $1.3\cdot10^{-6}$.

Thus use $\epsilon_{\rm num}=.000006$ in \eqref{amseq:F5:criterion} of Section~\ref{sec:F5}. As there,
\texttt{proof.py} checks the two quadratics with rational bounds,
now using \eqref{amseq:F67:initial} on closed strips cut at multiples of $1/50000$.
Run \texttt{bash check.sh} in the parameter directory after the
local checks. All optimization steps only propose tests.

\subparagraph*{Application at six labels.}
The ten rows in \path{prior/local_radii/bridge6/params.py} give
strict inequalities throughout the 587 strips of $[.000975,.01270]$.
Together with Section~\ref{sec:L} this proves the six-label range in Section~\ref{at:F67:1}.

\subsubsection{A fourth moment improvement at seven labels}\label{at:F67:5}\label{F67:sec:quartic}
\begin{theorem}
For $k=7$, if $D\le.00704$ or $N\le.10735$, then $S(f)\ge S(C)$
with equality only for $C$ in polar coordinates up to null sets.
\end{theorem}
Section~\ref{sec:L} covers $D\le.000616$. Otherwise suppose $S(f)\le S(C)$.
Inequality \eqref{amseq:F67:initial} ensures $N>0$ on the verified strips. Use both
modes with $A_0=.97186$ as above.

\paragraph{Fourth moments over the edges}\label{at:F67:5.1}
Use the edge variables of Section~\ref{at:F5:3}, writing the index
explicitly, so $s_e^2=\|v_e\|^2+(d'_e)^2$. We claim
\begin{equation}
 \sum_e\|v_e\|^4\le Uo^2,\qquad
 \sum_e(d'_e)^4\le Va_R^2,\qquad
 U=3.601,\quad V=49/24. \tag{Q1}\label{amseq:F67:quartic}
\end{equation}
For the second inequality expand
$\sum_{i<j}(d_i-d_j)^4=k\sum_i d_i^4+3\|d\|^4$.
On the unit sphere of zero-sum vectors the maximum of the fourth
power sum is $(k^2-3k+3)/(k(k-1))$. Indeed the entries at a maximum
solve $4t^3-2\lambda t-\eta=0$ by Lagrange multipliers.
If there are three distinct values, the two extreme roots can occur
only once each. Otherwise a variation increasing one occurrence and
decreasing another by the same amount has strictly positive second
variation of the Lagrangian, since the cubic has positive derivative
at an extreme simple root. The three roots sum to zero, so the
middle root vanishes, giving fourth power sum $1/2$. If there are
two values with multiplicities $j,k-j$, the sum equals
$k/(j(k-j))-3/k$, maximized at $j=1$ or $k-1$. This proves the claim.

For the first inequality, \texttt{quartic.py} gives the following
integer sum of squares verification. Order pairs lexicographically
and take $A_*$ to be their unoriented vertex-edge incidence matrix.
The first seven columns form an invertible matrix with determinant of
absolute value two. The script constructs an integer matrix
$P_*$ with last fourteen rows the identity and $A_*P_*=0$,
checked exactly, so every $O$ above has edge entries $P_*x$ for
some $x\in\R^{14}$. Let $B_i$ be the matrix giving row $i$ of
$O$ as a column $B_i x$. Let $D_e$ equal $B_i-B_j$ with rows
$i,j$ zeroed, and $b_e$ be row $e$ of $P_*$. Define the following
lists of symmetric matrices
\begin{align*}
 \mathcal Q_0&=\left(2\sum_i B_i^T B_i\right)
       &&\text{(a one-element list)},\\
 \mathcal Q_1&=(2D_e^TD_e)_e,&
 \mathcal Q_2&=(2B_i^T B_i)_i,\\
 \mathcal Q_3&=(B_i^T B_j+B_j^T B_i)_e,&
 \mathcal Q_4&=(B_i^T B_j+B_j^T B_i+2b_e^Tb_e)_e .
\end{align*}
For a symmetric matrix $X$ of order fourteen set
\[
 M(\mathcal Q)=\sum_{Q\in\mathcal Q}(\Tr QX)^2,\qquad
 K(\mathcal Q)=\sum_{Q\in\mathcal Q}\Tr(QXQX).
\]
Write $K_j,M_j$ for these quadratic forms on the $105$ upper
triangular entries of $X$. They agree for $X=xx^T$.
The script checks positive definiteness of the matrix of
\[
 360100000 K_0-100000000 M_1-\sum_{j=0}^4 c_j(K_j-M_j),
\]
where
\[
 c=(-37109625,127400378,101253556,-8951578,-85439442).
\]
It verifies symmetry and positivity of every coefficient of the
characteristic polynomial of the negative matrix using FLINT
integer arithmetic. Hence this polynomial has no nonnegative
real root. For the preliminary matrix products signed 64-bit
arithmetic suffices. Each $Q$ has entries of magnitude below 100,
each list has length at most 21, and each coefficient of $K,M$
is a sum of at most $4\cdot21$ products of such entries.
Setting $X=xx^T$ now proves \eqref{amseq:F67:quartic}.

For $h_v\ge .76h_d\ge0$ we obtain
\begin{equation}
 \sum_e s_e^2\left(h_v\|v_e\|^2+h_d(d'_e)^2\right)
 \le h_v U o+h_d V a_R . \tag{Q2}\label{amseq:F67:weighted-quartic}
\end{equation}
Indeed the cross sum $\sum_e\|v_e\|^2(d'_e)^2$ is at most
$\sqrt{UV}\,o a_R$ by Cauchy--Schwarz. The claim follows from
$h_v U+h_d V\ge(h_v+h_d)\sqrt{UV}$, since
$.76\ge\sqrt{V/U}$.

\paragraph{Interpolation on the sphere}\label{at:F67:5.2}
In the intermediate-range test, keep the ratios of $(v,d')$
and the residual directions fixed. Let $p=(y,R,s)$ be the
three-dimensional interpolation variable of Section~\ref{sec:F5},
and put $t=\|v\|^2/s^2$ at nonzero $s$. At $s=0$ take any
fixed ratio. In the polynomial bound on a vertex add
\[
 H(t)F(p),\qquad H(t)=t h_v+(1-t)h_d,\qquad
 F(p)=\frac{s^4}{\|p\|^2},\quad F(0)=0 .
\]
Thus the extra term on the test vertices is $H(t)s^4/\kappa^2$,
and on the unit sphere its edge sum is bounded by \eqref{amseq:F67:weighted-quartic}.
Affineness in $t$ still permits the two tests $t=0,1$.

The function $1.6\|p\|^2-F(p)$ is convex. For $p\ne0$ write
$a=s^2/\|p\|^2$. In the radial direction and the tangential
direction toward the third coordinate axis the half Hessian of
$F$ has matrix
\[
 \begin{pmatrix}
 a^2 & \pm2a^{3/2}\sqrt{1-a}\\
 \pm2a^{3/2}\sqrt{1-a} & 6a(1-a)-a^2
 \end{pmatrix},
\]
with remaining eigenvalue $-a^2$. The degenerate positions follow
by continuity. Subtracting this matrix from $1.6I$ gives positive
first diagonal entry and determinant
$2.56-9.6a+9.6a^2+2a^3-3a^4>0$. Indeed the quadratic part has
minimum $.16$ and the remaining part is nonnegative for
$a\le2/3$. On $[2/3,.8]$ the quadratic part exceeds $.42$ and
the remainder exceeds $-.21$. On $[.8,1]$ the quadratic part is
at least $1.024$ and the remainder at least $-1$.
Differentiability at zero extends convexity across that point.

Consequently the interpolation loss in the criterion of Section~\ref{at:F5:3}
is still $\rho(\kappa^2-1)$ when we use
\[
 \rho=\max\left\{
 \max(0,c_2,c_v)+1.6h_v,\quad
 \max(0,c_2,c_d)+1.6h_d\right\}.
\]
For fixed $t$, subtracting $\rho\|p\|^2$ from the enlarged
majorant makes it concave. Apply its Jensen inequality to the
convex representation by vertices. The proof script uses an
upper enclosure for $\kappa^2$ both in the denominator of the
nonnegative extra term on vertices and in the interpolation loss.
This is conservative in both places. The same strict vertex slack
$10^{-7}$ covers printing and coordinate rounding, since the
additional vertex coefficients are below one and
$|s|<1.03$. The score integrations, truncation and absolute
allowance $.000006$ are unchanged.
In the final two inequalities of the intermediate criterion,
add $U h_v$ to $L_O$ and $V h_d$ to $L_R$.

\paragraph{Coverage}\label{at:F67:5.3}
After the local checks in Section~\ref{sec:L}, run \texttt{bash check.sh} in \path{prior/local_radii/bridge7}.
The rational verification checks all 720 strips from $.000616$
through $.015$. Up to $.00704$ use the upper bound for $N^2$
in \eqref{amseq:F67:initial} of Section~\ref{at:F67:2}. Above that point use
$.10735^2$, as the theorem requires. For the remaining range
$D\in[.015,n\alpha_{\rm upper}^2]$, the lower bound for $N^2$
in the same criterion, using $\alpha_{\rm lower}$ in the
negative term, is concave in $D$ for each support line.
The script finds a single such line for which both endpoint
values exceed $.10735^2$. Also $D\le n\alpha^2$ by positive
semidefiniteness of $B$. This proves the theorem.

The additional code is in \path{prior/local_radii/bridge7}.
The Gram computation used to retain degree one is in
\path{prior/local_radii/cubic678}.
\subsubsection{A global bound for six cells}\label{at:F67:6}
\label{F67:sec:global6}
\begingroup
\providecommand{\EE}{\mathbb E}
\providecommand{\PP}{\mathbb P}
\providecommand{\Tr}{\operatorname{tr}}
\providecommand{\ph}{\varphi}
We use the signed Hermite estimate of Section~\ref{sec:D} and apply the centered
Gaussian Laplace estimate of Section~\ref{sec:F8} twice, with different thresholds.

\begin{theorem}
For six labels, if $S(f)\le 1-.89153415$, then $D<.01270$.
\end{theorem}

Use Sections~\ref{at:D:1}--\ref{at:D:4} with $k=6$, $n=5$, $r=1/n$,
$s=\sqrt{k/n}$, $m=s\mu$, $v=m/k$, $m_2=s^2(\EE M^2-1/k)$
and $\alpha=\mu/n$. Write $\ell_i u_i^\top$ for the rows of
the centroid matrix $L$ and put
\[
 C_u=(u_i^\top u_j)_{ij},\quad Z=\Tr C_u^2-k^2/n,\quad
 W=\sum_i\ell_i^2,\quad x_i=\ell_i-v,\quad Y=-\sum_i x_i .
\]
We have $Z\ge0$ by the rank bound and $Y\ge0$ by the width bound
of Section~\ref{sec:D}. The quantity to bound is $D=\alpha(\mu-\Tr\sqrt{LL^\top})$.
Letters $A,B,C$ denote the coefficients of the signed inequality in
Section~\ref{sec:D}. Use $t=.9$, $q=.05006521$ and the test coefficients of
\texttt{fields6.json}.

\subparagraph*{A common quadratic correction.}
In the square completion of Section~\ref{sec:D} subtract the common average of the
tests $q(y_i^2-R^2/n)$ from every label. Here $y_i=\langle X,u_i\rangle$
and $R$ is the length of the projection of the standard normal $X$
on the chosen $n$-space. The linear contribution is unchanged, since
the fractions sum to one and the average has integral zero. The
radial degree-two tests are orthogonal to all these traceless
quadratics. The squared norm of the sum of the traceless tests is
$2q^2 Z$ by the Gaussian fourth moment identity. Thus the lower
bound for $n(S-1/k)$ gains $e Z$ where $e=q^2/(2rk)$.

\paragraph{Two applications of the tilted rectangle estimate}\label{at:F67:6.1}
Use $G_i=b_i y_i/s+Z_0/\sqrt k$, $V$ and $\Lambda$ of Section~\ref{at:D:3}, writing $\lambda(x)=\ph(x)/\Phi(x)$ for $q_0(x)$.
For test parameters $b_i$ and prices $\pi_i$ put
\[
 \sigma_i^2=b_i^2/s^2+1/k,\qquad
 R_b=\operatorname{Cov}\big((G_i/\sigma_i)_i\big),\qquad
 z_i=(V(x)+\pi_i)/\sigma_i .
\]
When $z_i>0$ for all $i$, Section~\ref{at:F8:3.1} improves Section~\ref{sec:D} to
\begin{align}
 \log\PP\{G_i\le x+\pi_i\ \forall i\}
 &\ge k\log\Phi(x)+\sum_i[\Lambda(z_i)-\Lambda(V(x))]+\Delta(x),
 \label{F67:eq:tilt6}\\
 \Delta(x)&=\mathcal L_{R_b}(z)-\sum_i\Lambda(z_i)\ge0 .
 \notag
\end{align}
Indeed shifting $Z_0$ by $\sqrt k\lambda(x)$ realizes the
shift $(\lambda(x)/\sigma_i)_i$ at squared cost $k\lambda(x)^2$.
Project onto the score span to obtain coefficients $a$ with
$R_b a=(\lambda(x)/\sigma_i)_i$ at no greater cost.
For singular $R_b$, use the same $a$ for $(1-\epsilon)R_b+\epsilon I$.
The thresholds and costs converge, as do the finite lower bounds
after attenuation by continuity of the infimum in Section~\ref{at:F8:3.1}.

Let $s_0=\|R_b-I\|_F$ and $X_0=(R_b-I)/s_0$ for $s_0>0$.
Fix $0<h_0<1$.
Apply the centered estimate with $s_*=\min(s_0,h_0)$.
Use $M_2,Z_d,P_*,\Delta_*,r_*$ as in Section~\ref{sec:F8}, with $h=h_0$
in that calculation only, and set
\[
 a_0=(1+h_0^2 M_2^2/4)^{-1},\qquad
 b_0=\frac{h_0^2 P_*^2}{2\Delta_*(1-r_*)},\qquad
 t_i=\lambda(V^{-1}(z_i))\,z_i .
\]
When the positivity tests there hold, the lower bound for $\Delta$
is
\begin{equation}\label{F67:eq:sixgain}
 s_*^2\left[a_0
  \left(\frac14\sum_{i,j}(X_0)_{ij}^2t_i t_j-Z_d\right)-b_0\right].
\end{equation}
One can always take zero, including when $s_0=0$. In Section~\ref{sec:F8} use
$k=6$ for the moments, density remainder and injection counts.
Thus omit degree sequences with more than six nonzero entries.
For the dimension-free graph estimates pad $X_0$ with zero rows
and columns as needed, as in Section~\ref{sec:F9}.

\subparagraph*{Common score.}
For any of the parameter pairs $\eta,\gamma$ of Section~\ref{sec:D} write
$d=2Av-\eta$, $h=d/(2q)$ and
\[
 Q(a)=ds a-qs^2(a^2-1)+qs^2(a-h/s)_+^2,\qquad
 J_h(y)=\EE(y+Z_0/\sqrt n-h)_+^2 .
\]
Apply \eqref{F67:eq:tilt6} first with $b_i=1,\pi_i=0$.
The covariance is $R_1=C_u/s^2+\mathbf1\mathbf1^\top/k$,
so $s_0^2=s^{-4}(Z+2\|\sum_i u_i\|^2/n)\ge s^{-4}Z$.
For the selected label $I$ of Section~\ref{sec:D},
$\EE_{Z_0} Q(G_I)=d y_I-q(y_I^2-1)+qJ_h(y_I)$.
Since $Q$ is increasing up to $h/s$ and constant thereafter,
\[
 \EE Q(G_I)\le \EE Q(M)-c_\eta\min(s^{-4}Z,.538^2)
\]
where $c_\eta$ is a lower bound on the integral of the bracket
in \eqref{F67:eq:sixgain} against $\Phi(x)^k Q'(x)$ on the retained
panels with $h_0=.538$. Indeed the selected score is bounded by the
maximum and the cdf difference is at least $\Phi^k\Delta$ by
$\exp(a)\ge1+a$.
In Section~\ref{sec:D} we can therefore replace the common upper bound by
\[
 \mathcal E'=d m-q(m_2-1)
  +k q\big[(s^2+h^2)\Phi(-h/s)-sh\ph(h/s)\big]
\]
and add the gain $\gamma c_\eta\min(s^{-4}Z,.538^2)$
to the global lower estimate. The upper bound sums the clipped parts
over the $k$ independent scores. In the residual integral
$\mathcal I$ replace $(y-h)_+^2$ by $J_h(y)$, leaving the radial
price $J(R)$ and the formula for $U_0$ unchanged.

\subparagraph*{Rescaling.}
In Section~\ref{at:D:3}, take length-dependent $b_i,\pi_i$, $x_0=-.55$,
$x_1=10$ and $\epsilon_b=10^{-9}$. Indeed $\sigma_b<1.5$,
$|\pi|\le.53$ give integrated upper tail at most
$1.5\ph(6.3)/6.3^2$ by Mills' bound. Write $J_{b,\pi}$ for $J_b$.
Apply $\exp(a)\ge1+a$ to the full log difference in
\eqref{F67:eq:tilt6}. With $c_w\ge0$ a lower bound on the integral of
the bracket in \eqref{F67:eq:sixgain} against $\Phi^k$ on the retained
panels, the width inequality becomes
\begin{equation}\label{F67:eq:sixwidth}
 \sum_i\left[\frac{b_i}s\ell_i+J_{b_i,\pi_i}
      -\pi_i(p_i-1/k)\right]+c_w\min(s_0^2,h_0^2)\le0.
\end{equation}
Use the per-cell expression $F$ of Section~\ref{sec:D} with the replacements just
given for $\mathcal E,\mathcal I,\pi_b,J_b$ and write $\rho$ for
the multiplier of the rescaling inequality, as in Section~\ref{sec:D}. Thus
\begin{equation}\label{F67:eq:master6}
 n(S-1/k)\ge
 \sum_i F(\ell_i)+eZ+\gamma c_\eta\min(s^{-4}Z,.538^2)
 +\rho c_w\min(s_0^2,h_0^2).
\end{equation}
The bound uses separate parameters $g,u,w,b,\pi$ for each cell,
with common $\eta,\gamma,\rho$. Here $s_0$ refers to the rescaled
covariance, and all corrections are nonnegative.

\paragraph{From the covariance to the polar objective}\label{at:F67:6.2}
\subparagraph*{Distortion in a rescaling.}
We need a lower bound on the covariance defect after rescaling.
For a row with all $b_i>0$ put
\[
 h_i=1/b_i,\qquad a_i=\frac{n b_i^2}{n b_i^2+1},
 \qquad L_i=\frac{(h_i^2-1)^2}{n^2}.
\]
For $i\ne j$,
$(R_b)_{ij}=\sqrt{a_i a_j}((C_u)_{ij}+h_i h_j/n)$.
Expanding the squares gives the identity
\begin{align*}
 \sum_{i\ne j}((C_u)_{ij}+h_i h_j/n)^2
 &=Z+\frac{2h^\top C_u h}n
       +\frac{(\sum_i(h_i^2-1))^2}{n^2}-\sum_i L_i .
\end{align*}
Here $h$ denotes the vector with entries $h_i$. In particular
\begin{equation}\label{F67:eq:shape6}
 s_0^2\ge(\min_{i\ne j}a_i a_j)\,(Z-\sum_i L_i)_+ .
\end{equation}
Rows allowing any $b_i=0$ can omit the entire rescaled covariance
gain.

\subparagraph*{Spectral estimate.}
This estimate holds for $k\ge5$, $n=k-1$, $s=\sqrt{k/n}$,
with any center $v>0$ in $x_i=\ell_i-v$, $Y=-\sum_i x_i$.
For $0\le Z\le z<ns^4/(n-1)$ put
\[
 a=s^2-\sqrt{(n-1)z/n},\qquad b=s^2+\sqrt{z/(n(n-1))},
 \qquad g(z)=ns-\sqrt{a}-(n-1)\sqrt{b}.
\]
We claim $ns-\Tr\sqrt{C_u}\le g(z)$ when $0\le Z\le z$.
List $n$ eigenvalues, padding by zeros if needed, apart from the
one forced zero. Their sum is $k$ and their squared deviations from
$s^2$ sum to $Z$. Each is at least $a>0$ by Cauchy--Schwarz on
the other $n-1$ eigenvalues. For $z>0$ interpolate $\sqrt{t}$ by
the quadratic agreeing at $a,b$ and tangent at $b$. Its error
has sign $(t-a)(t-b)^2$ by the third derivative test. Its quadratic
coefficient is negative by concavity. Its sum over the eigenvalues
is lowest at the largest allowed sum of squares, so the comparison
with $a,b,\ldots,b$ proves the claim. At $z=0$ it is immediate.

Since $C_u\ell=0$ and its rank is now $n$, its range projection is
$P_\ell=I-\ell\ell^\top/W$ when $W>0$. Write $L_0$ for the diagonal
matrix of lengths. By the nuclear norm bound on the trace,
\[
 \Tr\sqrt{LL^\top}\ge \Tr L_0\sqrt{C_u}.
\]
Indeed $LL^\top=L_0 C_u L_0$. The matrix
$(C_u+s^2P_\ell)/(2s)-\sqrt{C_u}$ is positive semidefinite
with trace at most $g(z)$. It follows that
\begin{align*}
 \Tr\sqrt{LL^\top}
 &\ge \frac1s\sum_i\ell_i
       -\frac{s}{2W}\big(\sum_i\ell_i^3-W\sum_i\ell_i/k\big)
       -g(z)\max_i\ell_i,\\
 \sum_i\ell_i^3-W\sum_i\ell_i/k
 &=\sum_i(2v+x_i+Y/k)x_i^2-2vY^2/k .
\end{align*}
For $v=s\mu/k$ and $Y\le Y_0<m=s\mu$, use
$W\ge W_0=(m-Y_0)^2/k$ to conclude
\begin{equation}\label{F67:eq:polar6}
 D\le
 \sum_i\left[-\frac{\alpha}{s}x_i+
 \frac{\alpha s}{2W_0}(2v+x_i+Y_0/k)x_i^2\right]
   +\alpha g(z)\max_i\ell_i .
\end{equation}

\paragraph{Verification of the global bound}\label{at:F67:6.3}
Run \texttt{bash run.sh} in \path{endpoints/six/} with
assertions enabled. The scalar constraints below exclude $Z\ge1.06$,
leaving the spectral estimate applicable throughout.

\subparagraph*{Smoothing the clip.}
Use the same polynomial basis integrals, fields, angular and radial
meshes, error budgets and parameter rounding as in Section~\ref{sec:D} except for
the following changes. For each pair $(\eta,\gamma)$,
\texttt{bound.py} supplies lower tangents to $J_h$. At the grid
points $z=j/50$ for $0\le j\le700$ write $A_z=\sqrt n(z-h)$. Then
\begin{align*}
 J_h(z)&=((z-h)^2+1/n)\Phi(A_z)+(z-h)\ph(A_z)/\sqrt n,\\
 J_h'(z)&=2((z-h)\Phi(A_z)+\ph(A_z)/\sqrt n).
\end{align*}
In units $1/P_0=10^{-7}$ round the slope and the intercept
$J_h(z)-zJ_h'(z)$ down, subtracting $28$ more units from the
intercept. A slope is always nonnegative and can be rounded up to
zero if needed. Its error of at most two units can cost at most
$28$ since $|y|\le14$ on the integration range. The code chooses a
tangent by the rectangle midpoint and uses it throughout that
rectangle. The polynomial upper bound for the residual follows
from convexity of $J_h$ and $J_h\ge0$. The code uses a lower
coefficient for $y$, and allows two units of error in the constant
basis coefficient multiplied by the absolute intercept.
The slope and absolute intercept are checked against $40,500$
respectively, within the signed 128-bit budgets of Section~\ref{sec:D}.
The tail estimate in Section~\ref{sec:D} still holds since $J_h(y)\le y^2+1/n$.

\subparagraph*{Coefficients without a second-order expansion.}
The script \texttt{precise.py} takes $b=j/100$, $j=0,2,\ldots,150$.
For $j<46$ use $\pi=-.525$. Otherwise use
$\pi=(13/15)(b-1)+t/50$ with integer $-4\le t\le4$ and retain
$|\pi|\le.53$. Positivity of the thresholds on $x\ge-.55$ is
checked at the left end. The integrals defining $J_{b,\pi}$ use
panels $[x,y]$ of length $d_0=1/1000$ with midpoint $m_0$. Put
$H=\Phi^k$, $l=\lambda(x)$ and
\[
 D_0=k H(y)(kl^2+1)d_0^2/24,\qquad
 K_0=(2klH(y)/H(x)+3l(V(y)^2+1))/24.
\]
The average of $H$ on a panel is in $H(m_0)\pm D_0$ by its
second derivative and $-1\le\lambda'\le0$. The $H$-weighted
average $\bar V$ of $V$ lies in
$[V(m_0), V(m_0)+K_0 d_0^2]$. For the lower bound use monotonicity
of $H,V$ and convexity of $V$. For the upper bound expand $V$ at
$m_0$. In the linear term subtract $H(m_0)$ from the weight and
use $0\le H'\le kl H(y)$, $0\le V'\le1$. In the remainder use
$0\le V''=\lambda(V^2-V')\le l(V(y)^2+1)$ and displacement
at most $d_0/2$. See Section~\ref{at:B:2} for the derivative signs.
Concavity gives the upper bound
\[
 \min(0,\Lambda(V(m_0))+\lambda(m_0)K_0 d_0^2)
\]
for the weighted average of $\Lambda(V)$. Multiply by the lower
average weight before subtracting.

For the other term use a lower secant for
$\Lambda((V+\pi)/\sigma_b)$ enclosing the full panel range of
the argument. Average that affine lower bound using $V(m_0)$, then
multiply by the upper average weight since the result is nonpositive.
For the secant, tabulate the abscissae $V(z)$ and ordinates
$\Lambda(V(z))$ on $[-12,29]$ in steps of $.0005$. Round ordinates
down. Enclose the transformed endpoints, round the transformed
midpoint down, and check the two bracketing inequalities on the
abscissae. When evaluating the secant at this lower midpoint, round
both abscissae up. This decreases the interpolated value since the
ordinates are increasing. The midpoint is checked to be between
the rounded abscissae. The integer scale is $10^8$ for these values
and $10^9$ for the upper average weight. Interpolation and the
product are rounded down, the latter in units $10^{-10}$.
All products fit in signed 64-bit integers by the checked ranges
(abscissae below $30$, absolute ordinates below $4$, weight below
$2$). The coefficient $T_0$ uses the same ball quadrature as in
Section~\ref{sec:D}. The resulting $J_{b,\pi}$ bounds are rounded down in units
$10^{-12}$.

\subparagraph*{Tables for the Laplace correction.}
For the common score use $N=14$ Hermite orders and
$x\in[-.5,3]$ in steps $1/160$. Enclose $t_i$ and all moment
coefficients by the recurrences in Section~\ref{sec:F8} on each closed interval.
All $t_i$ are equal on this application. The code discards a panel
unless the positivity checks pass and the resulting lower bracket
in \eqref{F67:eq:sixgain} is positive. For the weight use the left
value of $\Phi^k$ and the right value of
$Q'(x)=s(d-2qs x)_+$. The script \texttt{gain.py} rounds the sums
down in units $10^{-10}$.

For the rescalings the same script uses $N=13$ and
$x\in[-.5,3]$ in steps $1/100$. Four tables use the following
ranges of price indices.
\[
\begin{array}{c|cc}
 h_0 & j & t\\\hline
 .40&46\text{--}145&-2\text{ to }3\\
 .43&52\text{--}136&-2\text{ to }3\\
 .44&58\text{--}130&-2\text{ to }3\\
 .46&66\text{--}122&-1\text{ to }2
\end{array}
\]
Only pairs $(j,t)$ actually selected by the per-cell calculation
on length panels numbered $3100$ through $5359$ are tabulated.
The later check uses a table only when \emph{all} indices that
remain possible for the row occur in that table.

On a panel $[x,y]$ enclose the thresholds using $V(x),V(y)$.
Require them to lie in $[.54,5.9]$. The interval lookup of Section~\ref{sec:F8} uses
$V$ tabulated on $[-1,6]$ in steps $1/1250$. It checks the
bracketing inequalities and uses monotonicity of $\lambda V$ to
get a lower bound $t_i^-$ for each individual parameter choice.
All other moments use the full range of thresholds in the table on
the given panel. Use only panels passing the positivity tests and
having positive uniform lower bracket. For each pair of parameter
choices, the table entry is a lower bound on
\[
 \sum_{[x,y]\ \mathrm{retained}}
 (y-x)\Phi(x)^k
 \left[\frac{a_0}4 t_i^- t_j^- - a_0Z_d-b_0\right].
\]
Using only the lower weight for both terms is valid because the
bracket is nonnegative. The first terms are summed by a ball
matrix product. Round the resulting table down in units $10^{-9}$.
The minimum entry among possible parameter pairs gives a valid
$c_w$, since the weights $(X_0)_{ij}^2$ sum to one and are independent
of $x$.

\subparagraph*{Length panels and linear bounds.}
Use the closed length panels and rounding of Section~\ref{at:D:5} with
$U=10^{11}$, $N_\ell=20000$ and indices $0\le a<8000$. The rows use the parameter pairs at zero-based
indices $1,2,3,4,7,10,13$ of \texttt{support} in the fields file,
and
\[
 \rho/(\eta s)\in\{.25,.4,.5,.55,.65,.7,.75,.8,.85,.9,.95,1,1.1\}.
\]
For each row and panel, \texttt{combine.py} selects parameters
$g,u,w,b,\pi$ and certifies a lower bound for $F(\ell)$ at both
endpoints. This suffices by concavity. Save the price indices $j,t$
with the bound. The selection uses floating point only to propose
parameters.

Suppose $S(f)\le1-.89153415$. For a lower endpoint $z_-$ on $Z$,
these rows give constraints $\sum_i T_{\cdot,a_i}\le R'$ on the
six panel indices $a_i$ by \eqref{F67:eq:master6}, using $z_-$ in the
known gains and initially omitting the last gain. Append the bound
$\sum_i x_i\le0$ as one more row. The code uses units $1/U$,
rounding right sides up and left sides down. Iteratively remove
any panel whose entry in a row plus $k-1$ times the least remaining
entry in that row exceeds the right side.

For any $k$, on the remaining set $G$ subtract a nonnegative
combination of the constraints from the objective. Bound the term
attaining the bonus and the other $k-1$ terms separately to obtain
\begin{align}
 \sum_i o_{a_i}+\max_i d_{a_i}
 &\le u^\top R'+(k-1)\max_{a\in G}(o_a-u^\top T_{\cdot,a})\notag\\
 &\qquad+\max_{a\in G}(o_a+d_a-u^\top T_{\cdot,a})
 \qquad (u\ge0).
 \label{F67:eq:dual6}
\end{align}
The program \texttt{polar.py} guesses $u$ by ordinary linear
programming, then uses the right side with exact integer arithmetic
over \emph{all} remaining columns. In particular the solver outcome
alone never excludes a case. For safety, the integer multipliers
at scale $10^5$ have sum below $10^7$, all constraint entries and
right sides have absolute values below $6U$ in integer units, and
the two objective entries have magnitudes below $U$. Thus the
products and column evaluations are safe in signed 64-bit integers.
The final combination uses Python integers.

\subparagraph*{Refinement using the rescaled covariance.}
For $z_-\ge.75$ use up to eight rounds of the following steps.
First obtain a bound $X_2$ on $\sum_i x_i^2$ by \eqref{F67:eq:dual6}.
A negative bound excludes the case.
For each panel bound the loss $L_i$ in \eqref{F67:eq:shape6} from
above by the maximum among rows with $46\le j\le146$ on that panel,
using zero if the set is empty. Use \eqref{F67:eq:dual6} again to
bound the sum of these maxima by $L_2$. This bound applies to every
row with all its remaining indices in the indicated range. For each
such row and each of its possible price indices retain the smallest
lower bound for $x_i^2$ over panels having that price. A pair of
prices is possible only if the sum of these two lower bounds does
not exceed $X_2$. This applies to distinct labels even if the prices
coincide. Therefore in \eqref{F67:eq:shape6} we may take the minimum of
$a_i a_j$ over the remaining pairs and replace $(Z-\sum_i L_i)_+$
by $(z_--L_2)_+$. Use the same possible pairs to take the minimum
in each applicable correction table. The largest resulting bound
on the last gain in \eqref{F67:eq:master6} tightens the row. Retain any
stronger bound obtained earlier and repeat the panel removals.

For these steps \texttt{finish.py} rounds the endpoints for $x_i$
outwards and $a_i$ down at scale $10^5$. With $w=h_i-1$ it rounds
$(2+w)^2/25$ up at scale $10^5$ and uses an upper bound for $w^2$
to compute $L_i$. The loss objective is divided by $500$ with upward
rounding before using the dual, then its bound is multiplied back.
The squared covariance lower bounds use units $10^{-6}$. Both
corrections in \eqref{F67:eq:master6} use downward rounding. The panel
squares and the products with the scaled covariance and table
bounds fit in signed 64-bit integers by $|w|<2$, $0\le a_i<1$,
$z_-\le1.06$ and the checked table ranges.

\subparagraph*{Final objective and coverage.}
The tail $Z\ge1.06$ is excluded using the scalar constraints alone,
including the covariance refinement. For a remaining interval
$[z_-,z]$ first bound $Y$ by \eqref{F67:eq:dual6}. A negative result
excludes the interval. Otherwise the check $m-Y_0>.5$ gives
$W_0>0$. Evaluate \eqref{F67:eq:polar6} by the same dual, with bonus
$\alpha g(z)$ times the right panel endpoint. For the quadratic
term of the objective use the larger absolute endpoint for $|x_i|$
and the right endpoint for $2v+x_i+Y_0/k$. The intermediate
upper bounds use scale $10^9$ with the product bounds checked in
the code. The linear term and bonus round outward at scale $U$.
The script \texttt{verify.py} covers $[0,1.06]$ by closed intervals
with endpoints in units $10^{-4}$ and checks each integer upper
bound against $1270000000$ at scale $U$. The replay recorded in
\texttt{verified.log} has largest integer upper bound $1243720024$.
This proves $D<.01270$.
\endgroup

\subparagraph*{Conclusion for six labels.}
The endpoint computation in \path{prior/proofs/ratios/ratios.csv}
gives $1-S(C)>.89153415$. The preceding global bound therefore
applies to any $f$ with $S(f)\le S(C)$. The comparison on the
first range of the table proves Theorem~\ref{F67:thm:main} for $k=6$.

\subsubsection{Global estimates at seven labels}\label{at:F67:7}
\label{F67:sec:global7}
Assume $S(f)\le S(C)$. Use the notation of Section~\ref{at:E:2} with
$k=7$, $n=6$, $p=n/k$, $r=k/(k-2)$ as in Section~\ref{sec:F8} and $L=B_f$.
Thus $m=\mu/\sqrt p$, $F=\mu^2/n$,
$\eta_i=r_i-1=k\ell_i/m-1$ and $\xi\ge-v$ by maximum comparison.
The initial estimates imply $\|L\|_F>0$ before we use
$H=nLL^\top/\|L\|_F^2-P$, $T=\|H\|_F^2$ and
$e=\|\operatorname{diag}H\|$.

We first bound $v,\xi,e,z$ and then prove $T<.58$.
For this we adapt the conditional moment tests of Sections~\ref{at:E:2}, \ref{at:F9:2}
and \ref{at:F8:2}. With $W_i=n\eta_i/\sqrt k$,
$Z_i=n z_i/\mu$, $X_0=n^2\xi$ and $V_0=\|W\|^2$ they have form
\[
 A X_0+B\|Z\|^2-C V_0+2U\langle W,Z\rangle\le E.
\]

\paragraph{Conditional moments for seven labels}\label{at:F67:7.1}
\label{F67:sec:oriented}
We modify the joint axial and radial test as follows.
The parameters of the change of score have the same allowed range
as in the eight-label comparison. As before, coefficients in the
profile tables have absolute error less than $10^{-12}$.

\subparagraph*{Dividing the integral over negative scores.}
Let $J_j$ be consecutive disjoint negative intervals, in increasing
order, with endpoints given by \texttt{knots} in thousandths.
The matrix $P$ given by \texttt{order} in millionths is antisymmetric
and satisfies $0\le\mathbf 1_{a>j}+P_{ja}\le1$.  For
$y\in J_j$, $x\in J_a$ replace the indicator of $x>y$ in the proof
of \eqref{E:eq:matrix-triangle} of Section~\ref{sec:E} by $\mathbf 1_{x>y}+P_{ja}$.
These weights are nonnegative and the weights for the two
orders sum to one almost everywhere.  The bound on a fiber follows
from precisely the same product inequality as before. It adds
\[
  2h(y)^\top K\sum_a P_{ja}\int_{J_a}h(x)\,d\gamma(x)
\]
to $G_0(y)$ for $y\in J_j$. This changes only the negative
secants in the verification, since $Y_*\ge0$. The verification
uses a mesh of width $1/256$ from $-13$ to $10$, aligned with
the negative endpoints. Either limiting value is permitted at a
jump, and each adjacent interval is checked up to its endpoints.
From $-13$ to $-\infty$ the old tail test uses powers of $|y|-13$.
In profiles marked \texttt{tight} some intervals are further
divided into sixteen equal parts.

\subparagraph*{The lower tail test.}
Add $\ell(c-y_+)_+$ to $\tau_0(y)$ with $\ell=\mathtt{lt}$,
$c=\mathtt{low}/1000$. This contributes $\ell\int_0^c F_k(y)\,dy$
to the upper bound on $FE$, where $F_k$ is the cdf of the maximum
of $k$ regular unit scores. Use the recursion and upper sums of Section~\ref{at:F8:2.2} with spacing $\sqrt{k(k-1)/(j(j-1))}/2000$ at level
$j$. Integrate $F_k$ by right endpoint sums. The new term is
constant on negative scores and subtracts $\ell$ in the positive
derivative check below $c$. The unrestricted axial dual may discard
the added nonpositive summand in the positive part.
The following restricted test uses all four polynomial pieces,
split at $0,c,h_0$.

\subparagraph*{A mass penalty in the axial test.}
Extend a row of the restricted estimate to $(l,h,g_1,M_0,p_0)$,
where $l\le1000\eta_i\le h$, $M_0\ge0$ and $\alpha_0=p_0/1000$.
Write $\eta=\eta_i$ and use $X_0'=z_i$, $X_1'=m\eta$ for the first
two components of $X'=k\EE[P(x_i)f_i]-M'$ in the notation of the
axial test.  Maximize
\[
  2b^\top X'-(X')^\top\mathcal D X'-M_0(z_i-\alpha_0\eta)^2
\]
over the remaining components $J=\{0,2\}$. With $e_0=(1,0)^\top$,
$D'=\mathcal D_{JJ}+M_0e_0e_0^\top$ and
$y=b_J-m\eta\mathcal D_{J1}+M_0\alpha_0\eta e_0$, the answer is
\[
 y^\top(D')^{-1}y+2b_1m\eta-
           (m^2\mathcal D_{11}+ M_0\alpha_0^2)\eta^2 .
\]
Use this expression in place of $b^\top\mathcal D^{-1}b$.
The same interpolation and quadratic comparisons prove an upper
bound $Q_{\rm ax}-6kn\mu^2(g_1/1000)\eta^2$ on each stated interval.
Consequently one may add to the left side of
\eqref{E:eq:kernel-profile} of Section~\ref{sec:E} the term
\[
 \frac{g_1}{1000} W_i^2-
       \frac{M_0}{6k^2 F}(z_i-\alpha_0\eta_i)^2 .
\]
The choice of a row, including the option to omit the term, is
independent in each label. For tables with identical base parameters
one may take any convex combination of the applicable terms for
each label, since all these choices concern only its own summand.
These individual rows make no claim to the common quadratic gain.
In \path{seven/kernel/} run
\texttt{python3 checkR.py ../../prior/proofs/ratios/ratios.csv},
then \texttt{python3 checkInd.py} to verify the individual rows.

\subparagraph*{A smaller radial tail bound.}
In the rows marked \texttt{radial}, put
$Y^- = \max_i(-x_i)$ and $T_j=\EE[B_X^{j/2}(B_X-\gamma_0 n)_+]$.
By convexity, $-Y^-\le Y\le\widehat Y$ gives
\[
 \Phi(Y)-\Phi(\widehat Y)
 \le \max\{0,\Phi(-Y^-)-\Phi(\widehat Y)\}
 \le aY^-+b(Y^-)^2+a^2/(4b).
\]
Here $Y^-\ge0$ and $Y^-$ has the same law as $\widehat Y$.
The radial part of the standard Gaussian in the padded span is
independent of its angular part. Thus $Y^-/\sqrt{B_X}$ is independent
of $B_X$, with first two moments at most $m/\EE\sqrt{B_X}$ and
$m_2/n$ by maximum comparison. This permits the replacement
\[
 T_R\gets \frac{amT_1}{\EE\sqrt{B_X}}+
           \frac{bm_2T_2}{n}+\frac{a^2T_0}{4b}
\]
throughout the assembly.

\paragraph{A change of score depending on the length interval}\label{at:F67:7.2}
\label{F67:sec:varying}
The \texttt{.ucsv} row with last entry $b$ is valid for
$-b/1000\le\eta_i\le.15$ for every label.  Its common quadratic
correction uses $0\le\lambda\le.65$. The interval subdivision for
this row is given in \texttt{.unif}, and the common constants and
individual slopes are in \texttt{.uspec}.  Keep the function $D$,
its knots, $x_0$ and $\pi_0$ of the base comparison. For a label
in interval $[l_i,h_i]$, write $d_i$ for its tabulated slope
divided by 1000 and use
\[
 D(t)+s_i(t-\pi_0),\qquad s_i=d_i\eta_i\in[-.98,.74].
\]
Here $l_i,h_i$ also include the division by 1000. In the formula
for $\Psi$ take $d=1$. The change-of-score argument up through the
second derivative computation applies separately in each label.
Let $Q_i$ be the curvature bound $Q_D$ for the indicated sign of
$s_i$ with $u$ rounded up from $\max(|d_i l_i|,|d_i h_i|)$
to a multiple of $.01$. Take both signs if necessary.  Then
\[
 k\Psi(s_i)\le s_i(\mu-\pi_0+\delta)+Q_i s_i^2,
\qquad \text{where}
\]
\[
 0\le\delta=\int_{-\infty}^{x_0}(\pi_0-t)\,d\Phi_{\rm N}(t)^k
 \le \left(\pi_0-x_0+\frac1{k\varphi(x_0)}\right)\Phi_{\rm N}(x_0)^k
 =:\bar\delta .
\]
The last inequality follows by parts and monotonicity of
$(\log\Phi_{\rm N})'$. After testing the assigned labels,
in addition to the single unchanged lower tail charge $\epsilon$,
the upper bound for the change of score has the summands
\[
 k^{-1}\left[\bar\delta d_i(h_i)_++
 (Q_i d_i^2-\mu d_i)\eta_i^2+d_i\pi_0\eta_i z_i\right].
\]

Write $M_0$ for \texttt{cost}, $D_0=M_0/(6k^2n)$,
$U_*$ for \texttt{U}, and $U_0=p\alpha\sqrt{c_p c_\ell}/6$
before the change of score. In the preceding axial mass penalty
use
\[
 \alpha_i=D_0^{-1}\left[
       \frac{(U_*-U_0)\mu}{\sqrt{k}}+\frac{d_i\pi_0}{2nk}
             \right]
\]
in place of $\alpha_0$.  Thus the resulting normalized mixed term,
including the change of score, is $2U_* W_i Z_i$.
Use $R_i^{\rm ax}(\eta)$ for the restricted dual expression with
this price.  For each $s$ in the axial dual the verifier supplies
witnesses with
\begin{align*}
 R_i^{\rm ax}(\eta)
 &+6k\bar\delta d_i(h_i)_+
 +\big[M_0\alpha_i^2+6k(Q_i d_i^2-\mu d_i)\big]\eta^2\\
 &\hspace{2cm}\le Q_0+\sigma\eta-6kn\mu^2 G\eta^2
 \qquad(l_i\le\eta\le h_i).
\end{align*}
Here $Q_0,\sigma,G$ are \texttt{target}, \texttt{sigma}, \texttt{G}
from the certificate. The now redundant price field in each
witness is ignored.  As in the restricted estimate this is a
comparison of quadratics throughout the interval for each axial
mesh node, with the spacing charge for interpolation included.
Every witness has $0\le\lambda\le .65$, preserved by interpolation.

Write $A,B,E$ for the unmodified profile values, with the change of
score already included in $E$. Since
$\sum_i\eta_i=-k(X_0+\|W\|^2)/(2n^2)$, division by $6k^2 F$
and summation give the new profile
\[
 \left(A+g_0,\quad B-D_0,\quad e_L+c_\ell/6-G-g_0,
             \quad U_*,\quad E+\frac{Q_0-Q_{\rm ax}}{6kF}\right),
 \qquad g_0=\frac{\sigma}{12kn\mu^2}.
\]
Run \texttt{checkDyn.py} to verify this calculation.
The auxiliary file \texttt{YY.py} uses the same enclosure as
\texttt{curveY.py}, retaining the separate cumulative bounds
for each sign and each endpoint of the mesh.

\paragraph{Entry for seven labels}\label{at:F67:7.3}
\label{F67:sec:entryseven}
Here $k=7$, $n=6$, and we start with the argument for eight labels.
Use $\theta=.167$ for the initial odd estimate, so that $r_i\le1.58$.
The two-sided quadratic tests below use $\theta=.8$.

\subparagraph*{Omitting one label in the maximum comparison.}
To improve the estimate for a short row $i$ let $Y'=Y$
if $I\ne i$ and $Y'=0$ otherwise. Write $Y_j^*$ for the regular
maximum of $j$ unit scores and put
\[
 T(y)=(H-y)_+^2+(y-h)_+^2,\qquad g(y)=2hy-y^2+T(y).
\]
Since $g$ is nondecreasing and $Y_{k-1}^*\ge0$, the maximum
comparison for the other $k-1$ directions gives
$\EE g(Y')\le\EE g(Y_{k-1}^*)$. The atom at zero is
allowed because $Y'$ is bounded by the larger of zero and the
maximum over those directions.

In the quadratic Hermite test replace just $B_i^*$ by
$-c_2(B_X-n)/(n\sqrt2)$. Its squared norm is now $c_2^2/n$
in place of $c_2^2(1-1/n)$. Thus the completion of squares gives
\[
 n(E_2-A_2)\ \ge\
 \lambda_2(\EE (Y')^2+p_i-m_2)+(n-2)c_2^2+
 n\sum_{j\ne i} e_j^2.
\]
Indeed the common radial term pairs to zero after summation over
all labels, and the linear part of the axial test now includes only
the remaining labels. Apply the comparison of $g$ and use
$\EE Y'=\EE Y-mr_i/k$. The resulting inequality keeps all the
ordinary two-sided braces except for label $i$. Its replacement,
after multiplication by $k$, is
\[
 \lambda_2\left[(1+H^2)(1+z_i)-2hmr_i+
 k\big(\EE g(Y_k^*)-\EE g(Y_{k-1}^*)\big)\right]+k(n-2)c_2^2.
\]
In particular this is another option of the form
$y_0+y_1z_i+y_2r_i$. It is used only on the panel of the selected
label. The common Schur bound for the other labels uses only
ordinary braces.

For the new expectations write
\[
 \EE g(Y_q^*)=h^2-2\int_0^h(h-\max(y,H))F_q(y)\,dy.
\]
Use the preceding distribution recursion with spacing $1/2000$
at the final level and the corresponding dilates at earlier levels.
Keep both endpoint enclosures for each increasing distribution
function and the decreasing normal density. At the first step
the constant one may be enclosed by $[0,1]$ on the first panel.
All quantities are evaluated with directed rounding.

\subparagraph*{Two linear multipliers.}
For the conditional-moment rows use their individual estimates.
If an entry $(l,u,g,m_0,r_0)$ of the corresponding
\texttt{.gain} file applies, so $1000(r_i-1)\in[l,u]$,
put $D=m_0/(6k^2)$, $\alpha=r_0/1000$. In unnormalized units
take
\[
 B_i=B-D,\quad C_i=C+D\alpha^2k-n\mu^2 g/1000,\quad
 U_i=U+D\alpha\sqrt k .
\]
When omitting this estimate use $B,C,U$ unchanged. These
replacements apply independently in each label. No common
quadratic correction is used here.

Write $d_i=r_i-1$ and $Z_i'=\sqrt k z_i$. Before substituting
the price bound, multiply the profile by $k$ and subtract
\[
 \lambda\left(k\xi+\sum_i(d_i^2+2d_i)\right)
    +2\tau\sum_i Z_i'=0 .
\]
Take $\lambda<A$ and allow either sign for $\lambda,\tau$.
Thus, with $L_i,M_i$ from the nine-label argument,
\begin{align*}
 a_i'&=(1-\lambda/A)L_i-C_i-\lambda,\qquad
 b_i'=(1-\lambda/A)M_i-U_i,\\
 &\sum_i\Big[\big(a_i'-(b_i')^2/B_i\big)d_i^2
   -2(\lambda+\tau b_i'/B_i)d_i-\tau^2/B_i\Big]\\
 &\quad\le k\big(E+(A-\lambda)\epsilon_0\big).
\end{align*}
Here we minimized in each $Z_i'$ using $B_i>0$. On each
panel choose a trial multiplier giving a large lower bound
for the summand by minimizing the quadratic on the closed interval.
If $d_i$ is in one panel, add to its bound $(k-1)$ times the
least bound on any panel. Exclude the panel if this exceeds the
right side.

Use also the elementary Schur test with $B_i$ in place of $B$
and no linear multipliers. In particular the bound for a single
label uses $B_i+\min_j D_j/(k-1)$ with $D_j$ the Schur bound in
the mass variable. When bounding $\xi$ after this step, replace
$C+U^2/B$ by $\max_i(C_i+U_i^2/B_i)_+$.

\subparagraph*{Numerical chain.}
Use the following widths in the notation of the nine-label argument.
Only the first row caps the negative prices, here at $-.845p$,
and uses the direct estimate below $.2$.
\[
\begin{array}{c|c|r|c|rrr}
 \text{table}&r_i'&x_0&a_1&n_r&n_t&n_V\\\hline
 \texttt{x7}&[0,1.75]&-.05&.975&500&1200&1800\\
 \texttt{y7}&[.18,1.68]&-.32&.94&500&1500&2150\\
 \texttt{z7}&[.32,1.68]&-.55&1.01&500&1800&2200
\end{array}
\]
The first two rows below give $(h,H)$ and the others give
the profile names. A star means to use only the gains on negative
panels. An empty entry for $\lambda,\tau$ means the ordinary
Schur test. All bounds are obtained from \texttt{entry.py}.
\[
\begin{array}{c|c|rr|rr|cc}
 \text{profile}&\text{table}&j_0&f&\lambda&\tau&
       \text{lower}&\text{upper}\\\hline
 (1.8,1.24)&\texttt{x7}&20&0&&&.325&1.351\\
 (2.08,1.09)&\texttt{y7}&24&4&&&.501&1.274\\
 \texttt{q750}^*&\texttt{y7}&28&24&.06&.04&.663&1.274\\
 \texttt{q750}^*&\texttt{y7}&28&24&&&.663&1.235\\
 \texttt{q734}^*&\texttt{z7}&34&30&.09&.05&.700&1.235\\
 \texttt{q734}&\texttt{z7}&40&25&-.10&-.08&.700&1.148\\
 \texttt{q734}&\texttt{z7}&40&25&&&.700&1.142
\end{array}
\]
The last row gives
$v<.025153,\ z<.24740,\ \xi<.045179$.

\subparagraph*{A sharper seven-label test.}
Use \texttt{r730} and the individual estimates for
\texttt{r730}, \texttt{u730}, \texttt{v730}.
On each panel test the original profile with no additional term,
each applicable estimate and each average of two of these
possibilities. They use a common base profile. All trials are
therefore independent in the different labels.
The three width tables now have common cutoff $x_0=-.53$ and no
price cap.
\[
\begin{array}{c|c|c|rrr}
 \text{table}&r_i'&a_1&n_r&n_t&n_V\\\hline
 \texttt{a7}&[.24,.49)&.93&1000&2500&3200\\
 \texttt{b7}&[.49,.71)&1&1000&2500&3200\\
 \texttt{c7}&[.71,1.79]&1.085&1000&2000&2600
\end{array}
\]
Use $j_0=35,f=25$. At a breakpoint either bound can be used with
its own slope. If an interval meets two rows, the verifier uses
the lower of the curvature bounds and encloses both slopes.
In the formula for the additional cost in $\epsilon_0$ replace
$a_1 f$ by $1.085(j_0+f)-.93j_0$. Indeed $V(x)\le .93$ on
the omitted range, so the term with coefficient
$p(.93-V(x))j_0/20$ has nonpositive sum and one only needs the
remaining terms with $d_i>0$.

Let $w=k^{-1}\sum_i d_i^2(1+d_i/2)^2$. For a further
multiplier $m_0\ge0$, subtract $km_0$ times a target
$J\in\{v,\xi,\xi+v,z^2,w\}$ from both sides of the
two-multiplier test before substituting the price bound.
If $J$ contains $\xi$, replace $A-\lambda$ by $A-\lambda-m_0$
in the scale factor and on the right. If it contains $v$,
subtract $m_0$ from $a_i'$. For $J=w$ subtract
$m_0(1+d_{\rm high}/2)^2$ from $a_i'$ with $d_{\rm high}$
the upper endpoint for $d_i$ on that panel. For $J=z^2$ subtract
$m_0$ from $B_i$, dropping options where this leaves a nonpositive
coefficient. Minimize as before. Writing $b_*$ for the least
panel bound and $\xi_J=1$ for a target containing $\xi$,
$\xi_J=0$ otherwise, we obtain
\[
 m_0 J\le E-F\Delta+(A-\lambda-m_0\xi_J)\epsilon_0-b_* .
\]
Here $\Delta=0$ unless there is an independently justified
improvement of the normalized constant in the profile, in which case
the same proof admits that improvement. By the signed length identity
\[
 e^2=\frac{n^2(4w-\xi^2)}{k(1-\xi)^2}.
\]
We list the tests needed from \texttt{improve7.py}.
First exclude panels in $[.700,1.142]$ using
$(\lambda,\tau)=(.202,-.003)$. Without any improvement this gives
$r_i\ge .730$. On the remaining panels the upper bounds are
\[
\begin{array}{c|r|c}
 \text{quantity}&1000(\lambda,\tau,m_0)&\text{upper bound}\\\hline
 v&(80,0,3450)&.01155\\
 z\ \text{via }z^2&(0,0,2210)&.12784\\
 \xi&(9,-29,2704)&.01359\\
 \xi+v&(0,0,1560)&.02298\\
 e\ \text{via }w&(76,-15,4547)&.431
\end{array}
\]
Since $\xi\ge-v$, the bound on $\xi$ also holds for $|\xi|$.
With $\Delta=.017$ the same exclusion gives $r_i\ge .755$.
The $w$ test with $1000(\lambda,\tau,m_0)=(72,-15,4650)$ then
gives $e<.398$, using $1-\xi\ge .98641$.

\subparagraph*{Using a universal profile on the shorter interval.}
For $r_i\in[.750,1.142]$ use the normalized \texttt{t71.ucsv}
profile. Its improvement $\Delta$ must be justified separately.
The three tables, parameters and test are as above with no
additional individual terms. The first test excludes panels
with $(\lambda,\tau)=(.150,-.012)$. For each subsequent bound
take the best of the following triples $1000(\lambda,\tau,m_0)$
on the remaining panels.
\begin{align*}
 v:\quad &(99,-11,2660),\ (88,-12,2750),\\
          &(78,-12,2950),\ (72,-14,3100),\\
 \xi:\quad &(1,0,1795),\ (30,0,2088),\\
          &(25,-20,2100),\ (30,-10,2120),\\
 w:\quad &(87,-24,3289),\ (68,-15,3380),\\
          &(59,-11,3515),\ (51,-9,3611),\\
 z^2:\quad &(1,-1,2174).
\end{align*}
For $\Delta=.023$, \texttt{strong7.py} verifies
\[
 r_i\ge .804,\quad v<.0061,\quad |\xi|<.0081,\quad
 e<.323,\quad z<.089 .
\]
For $e$ the program uses the unrounded upper bounds on $w$ and
$\xi$. Section~\ref{F67:sec:globalseven} justifies both improvements
under the hypothesis $T\ge .58$.

\paragraph{A quantitative Gaussian tilt for seven labels}\label{at:F67:7.4}
\label{F67:sec:tilt7}
We strengthen the estimate of Section~\ref{at:F8:3.1}
by changing coordinates in the calculation of the first and second
moments. Use the same definitions $A=I+sX$, $F_*=\prod_i f_i$,
$Z_*,m_*,Q_*$ and $v_i=1+m_{i2}$. Write $\gamma=\sqrt{(k-1)/k}$
and set
\[
 c=.4,\qquad D=I+csX,\qquad L=DA^{-1}.
\]
Both $D$ and $L$ are positive definite since
$\|X\|_{\rm op}\le\gamma$ by the trace condition.
In the proof of \eqref{F8:eq:CL} of Section~\ref{sec:F8} we may use $Lm_*,LQ_*L$ for the
two moments, since the infimum over linear prices does not change
under an invertible map.

Write $H_j$ for the expectation tensor of the $j$th derivative
of $F_*$, for $j=0,1,2$, with the Gaussian expectation at covariance
$A$. Derivatives are distributional, equivalently taken by
translating the density. In particular $H_0=Z_*$. Integration
by parts gives
\[
 Lm_*=DH_1,\qquad
 LQ_*L= DH_2D+(I+c^2sX)Z_*-(1-c)^2sX A^{-1}Z_* .
\]
This follows from $Q_*=A H_2 A+A Z_*$ and the scalar identity
$(1+cx)^2/(1+x)=1+c^2 x-(1-c)^2 x/(1+x)$.

Use the labelled graph expansion with the following coefficients
in place of the former additional factors.
\[
 g_{ij}=m_{i,j+1}+cj m_{i,j-1},\qquad
 b_{ij}=m_{i,j+2}+(2cj-m_{i2})m_{ij}
                  +c^2j(j-1)m_{i,j-2}.
\]
The vector with one such $g$ factor is $DH_1$. The matrix with
a $b$ factor on the diagonal and two $g$ factors on distinct
vertices off the diagonal is
\[
 DH_2D +\big[c^2sX-\operatorname{Diag}(m_{i2})\big] Z_* .
\]
To see this, differentiation adds one to the Hermite index at its
vertex, by integration by parts in the standard Gaussian.
Multiplication by $csX$ instead adds an edge from the matrix
index to the differentiated vertex. Its contribution at the matrix
index $i$ of total degree $j$ is $cj m_{i,j-1}$, since there are
$j$ choices of the edge with its multiplicity.
If two edges are added at the same vertex there are $j(j-1)$
ordered choices. At distinct vertices the product of the two
$g$ terms includes choices of the same edge, giving precisely
the additional term $c^2sX Z_*$.
These arguments apply coefficient by coefficient and the convergent
tail estimate below justifies evaluation.

All finite-order debit estimates of Section~\ref{at:F8:3.1}
continue to hold with the new coefficients and with $G_1$ in
place of $v_+$ in $Q_d$. In $Z_d$ use $.625=(k-2)/(k+1)$ in
place of $.7$, by the same two triangle bounds.
For $Z_d$ the alternative estimate through order six is
also used for order seven, since the same two-, three- and
four-vertex bounds apply. The first-order matrix term now uses
$\operatorname{Diag}(g_{i1}) X\operatorname{Diag}(g_{i1})$.
Since $sX A^{-1}\preceq h\gamma I/(1+h\gamma)$, use
\[
 C_* = v_- -\frac{(1-c)^2 h\gamma}{1+h\gamma}
                     -h\gamma G_1^2-h^2 Q_d .
\]
When $C_*>0$, use of $Z_*\ge1$ is valid because the coefficient
$v_--(1-c)^2 h\gamma/(1+h\gamma)$ is then positive.

\subparagraph*{Tails of the differentiated expectations.}
For an integer $l\ge1$ and derivative order $r=0,1,2$ put
\[
 a_{lr}^2=\frac{(2l+r)!}{4^l(l!)^2},\qquad
 \rho_{lr}=\begin{cases}
 1&r=0,\\
 \dfrac{(2l+r+1)(2l+r+2)}{4(l+1)^2}&r=1,2,
 \end{cases}
\]
\[
 T_{lr}=h^{N-1} B^{k/2} a_{lr}(1-h^2\rho_{lr})^{-1/2},
\]
with $B$ as in the earlier tail and $h^2\rho_{lr}<1$.
For $m=N+1-l\ge0$ the terms of $s^m H_r$ with total order
above $N$ have norm bounded by $s^2 T_{lr}$, in operator norm
for matrices. Indeed, after choosing any unit test vectors for all
$r$ arguments, the density representing the coefficient of $s^j$
in $H_r$ has pure Hermite degree $2j+r$ and $L^2$ norm at most
$a_{jr}$ under the standard Gaussian.
To verify this, its Gaussian generating function (testing the density
against $\exp(t^\top G-\|t\|^2/2)$ under the standard Gaussian)
is
\[
 \frac{(t^\top X t)^j}{2^jj!}\prod_{i=1}^r (v_i^\top t).
\]
This follows by differentiating the generating function
$\exp(s t^\top X t/2)$ with respect to a translation of the mean.
For a symmetric tensor $U$ of order $a$ the polynomial
$\langle U,t^{\otimes a}\rangle$ corresponds to a Hermite
polynomial of squared norm $a!\|U\|_F^2$, by the multinomial
formula and orthogonality. Symmetrization is contractive and each
tensor factor $X,v_1,\ldots,v_r$ has Frobenius norm one.
The translated density derivatives here are in $L^2$ relative to
standard Gaussian measure since $0\prec A\prec 2I$, so completeness
identifies the expansion. Now
$a_{j+1,r}^2/a_{jr}^2\le \rho_{lr}$ for $j\ge l$, and
$\|F_*\|_{L^2(N(0,I))}\le B^{k/2}$. Orthogonality and
Cauchy--Schwarz give the claim.

Accordingly the tails to add to $Z_d$, $P_*$ and $Q_d$ are respectively
\[
 \begin{split}
 &T_{N+1,0},\\
 &T_{N+1,1}+c\gamma T_{N,1},\\
 &T_{N+1,2}+2c\gamma T_{N,2}+c^2\gamma^2 T_{N-1,2}
        +M_2 T_{N+1,0}+c^2\gamma T_{N,0}.
 \end{split}
\]
Here the index $2$ in $M_2$ denotes a Hermite moment.

\subparagraph*{Numerical application.}
Run \texttt{centered7.py} with the two profiles
\texttt{r730} and \texttt{t71}. In both cases use
$t\in[.15,2.20]$ with mesh $.005$.
For \texttt{r730} the parameters $N,h$ are $15,.50$, the mesh for
$V$ is $1/1500$, and $\eta$ ranges from $-.27$ to $.15$ in steps
of $.01$. Use $\sum_i\eta_i^2\le.088$, valid since $7v\le7(.01155)$.
For \texttt{t71} use $N=16,h=.55$, mesh $1/1800$, and the slope
perturbation $s_i$ of Section~\ref{F67:sec:varying} between $-.98$
and $.74$ with mesh $.02$, retaining all pairs.
In the latter case the inverse maps are those for
$D(t)+s_i(t-\pi_0)$. The corner argument applies because this map
is increasing and all the maps have the same value at $\pi_0$.
All other integration details are as in the eight-label verification.
Using $F<.30475$, the reductions in the respective normalized
constants $E$ are
\[
 \Delta_{\texttt{r730}}=.08995\min(s_0^2,.50^2),\qquad
 \Delta_{\texttt{t71}}=.10673\min(s_0^2,.55^2).
\]
In particular the first reduction is independent of the choice
of individual axial witnesses with the same change of score.

\paragraph{A projection estimate for the common quadratic test}\label{at:F67:7.5}
\label{F67:sec:projection}
We now use the notation of the common quadratic test of Section~\ref{at:E:2}.
The tilt parameter $\Delta$ used for the entry estimates denotes a
reduction in the constant, distinct from the mean score loss of Section~\ref{sec:E}.
In the notation of the common quadratic test put $B=I+D$,
$d_i=(D\mathbf1)_i$, $a=1/n$, $y=\|M_0\|_F^2$ and
$b=\sum_i d_i=ka+y$. Assume $\epsilon<1$. Since the matrices
$u_i u_i^\top$ have Gram matrix $B$ and individual trace one,
the squared length of the residual of $W_0$ after projection onto their
span is
\[
 R=\frac{kp-\mathbf1^\top B^{-1}\mathbf1}{p^2}.
\]
The identity follows on projecting $-I/p$ in place of $W_0$.
A useful lower bound on the quadratic form of $B$ is
\[
 x^\top Bx=\sum_i(1-d_i)x_i^2+
 \tfrac12\sum_{ij}D_{ij}(x_i+x_j)^2
 \ge\sum_i(1-d_i)x_i^2+2(d\cdot x)^2/b.
\]
Consequently, writing $C=\sum_i1/(1-d_i)$, the rank-one inverse
formula gives
\[
 R\ge p^{-2}\left[kp-C+\frac{2(C-k)^2}{2C-2k-b}\right].
\]
Indeed $\sum_i d_i/(1-d_i)=C-k$ and
$\sum_i d_i^2/(1-d_i)=C-k-b$. The bracket is increasing in $b$
and decreasing in $C$ when $2(C-k)>b$. Two upper bounds on $C$
are $k+b/(1-\epsilon)$ and
\[
 \frac{k}{1-a}+\frac{1}{(1-a)^2}
 \left[y+\frac{((y+d_0^2/2)/\sqrt2+d_0/p)^2}{1-\epsilon}\right].
\]
The latter follows by expanding the reciprocals at $a$ through
the exact quadratic remainders, using $d-a\mathbf1=q$ and the
previous estimate on $\|q\|$. The former gives the simpler bound
$R\ge [b/(1+\epsilon)-1]/p^2$. On each panel of $y$, substitute
its lower endpoint in $b$ on the right side and its upper endpoint
in $\epsilon$ and the upper bound for $C$. Take the best of these
two estimates and the previous endpoint estimate, then the
minimum over panels.

\paragraph{The global comparison for seven labels}\label{at:F67:7.6}
\label{F67:sec:globalseven}
Here $k=7$, $n=6$, $p=6/7$. Suppose $T\ge .58$.
We first give a lower estimate on $s_0=\|R-I\|_F$ from the
Gaussian tilt, with $R=pG+\mathbf1\mathbf1^\top/k$ for the Gram
matrix $G$ of the unit directions. Write $\delta=\operatorname{diag} H$,
$e=\|\delta\|$, $u_i=\sqrt{1+\delta_i/p}=r_i/\sqrt{1-\xi}$
and $D_0=\operatorname{Diag}(u_i)$ in this paragraph.

Let $Y$ be the normalized projection of $H$ onto the symmetric
matrices of zero diagonal and zero row sums. Its inner product with
$H$ is $\sqrt{T-1.4e^2}$ by the off-diagonal projection in
Section~\ref{sec:B}. Use this only when the square root is positive.
The squared row norms $d_i$ of $Y$ are at most $.4$. Indeed, on
deleting row and column $i$, the remaining six by six matrix has
prescribed row sums $x$ of squared norm $d_i$ with $\sum x_j=0$.
Among symmetric zero-diagonal matrices with these row sums the
one of least squared norm has off-diagonal entries
$(x_j+x_l)/4$, by orthogonality to zero-row-sum matrices. Its
squared norm is $d_i/2$. Thus $1\ge2d_i+d_i/2$.
Consequently $\sum_i d_i^2\le.4$ and
$\langle d,\delta\rangle\le e\sqrt{.4-1/k}\le .5071e$.
Expanding the squared norm gives
\[
 \|D_0YD_0\|_F^2
 \le1+1.0142e/p+.4e^2/p^2
\]
by $2\delta_i\delta_j\le\delta_i^2+\delta_j^2$.
Use $P+H=D_0(P+R-I)D_0$ and test against $Y$.
The contribution of $D_0PD_0$ is $-u^\top Yu/k$, of absolute
value at most $\|Pu\|^2/k\le v/(1-\xi)$, since $v$ bounds
$k^{-1}\sum_i(r_i-1)^2$. This proves the following bound for
$T\ge L$, $|\xi|\le\lambda$.
\[
 s_0^2\ \ge\
 \frac{\big(\sqrt{(L-1.4e^2)_+}-v/(1-\lambda)\big)_+^2}
 {1+1.0142e/p+.4e^2/p^2}.
\]
Use the unconditional seven-label bounds $e\le.431$, $v\le.01155$,
$|\xi|\le.01359$. The program \texttt{global7.py} with the function
in \texttt{mono7.py} verifies $\Delta_{\texttt{r730}}>.017$.
The conditional entry estimate now gives $r_i\ge.755$ and $e\le.398$.
The upper bound $r_i\le1.142$ remains valid, so the \texttt{t71.ucsv}
profile applies. Substituting $e\le.398$ gives
$\Delta_{\texttt{t71}}>.023$ and hence
\[
 e\le .323,\qquad v\le.0061,\qquad |\xi|\le.0081,\qquad z\le .089.
\]
All uses of the improvements are separate applications to the same
putative counterexample. From this point the global comparison uses
only the \texttt{t71.ucsv} row, with its constant reduced exactly
once by the lower estimate for $\Delta_{\texttt{t71}}$ on each
box using these latest bounds.

\subparagraph*{The common quadratic correction at seven labels.}
We give the precise substitutions in \texttt{fb7.py} for the
common quadratic test. The hypotheses on a box are
$.03<T_-\le T\le T_+<.85$, $e\le e_+<.35$ and
$T_->1.4e_+^2$. Put
\[
 a=.598e_+,\quad d_0=e_+/(np),\quad
 m_-=\frac{\sqrt{T_--1.4e_+^2}-e_+^2/(kp^2)}{p+a},
\]
\[
 m_+^2=d_0^2+
 \left(\frac{\sqrt{T_++2e_+^2/((k-2)n^2)}+e_+^2/(kp^2)}{p-a}\right)^2 .
\]
These bound the same matrix norm as in Section~\ref{sec:B}.
Indeed for any pair $i\ne j$, let
$t=(\delta_i+\delta_j)/2$ and $w=(\delta_i-\delta_j)/2$.
Centering gives $2(1.4t^2+w^2)\le e_+^2$, so $|t|\le a$.
Consequently
\[
 (p-a)^2\le(p+\delta_i)(p+\delta_j)\le(p+a)^2 .
\]
For the lower bound minimize
$p^2+2pt+2.4t^2-e_+^2/2$ over
$|t|\le e_+/\sqrt{2.8}$, using $p>2.4a$.
This is the only change to the two norm bounds.

Set $y=\|G-(I-ww^\top)/p\|_F^2$ where $w$ now denotes
the unit vector proportional to the centroid lengths.
Write $G\circ G=I+D$, $d_i=(D\mathbf1)_i$ and $a_0=1/n$.
In addition to $d_i\le a_0+(y+d_0^2)/2+d_0/p$ we can use
\[
 d_i\le
 \frac{(T_+/2-p/k)_+}{(p-a)^2}
          +\frac{2}{k(p-\sqrt p\,e_+)} .
\]
Indeed, $d_i$ is the sum of
$(H_{ij}-1/k)^2/((p+\delta_i)(p+\delta_j))$ over $j\ne i$.
The sum of numerators is bounded by
$T_+/2+2\delta_i/k+p/k=(T_+/2-p/k)+2(p+\delta_i)/k$,
by symmetry and zero row sums of $H$.
For the second summand use $\delta_j\ge-\sqrt p\,e_+$,
which follows by centering. Use the lesser upper bound $\epsilon$
and require $m_->0$, $\epsilon<1$, first on the entire interval
and then separately on each of $40$ equal panels of $y$.

On $[l,h]$, combine the two rank-one bounds in
Section~\ref{F67:sec:projection} with the estimate of Section~\ref{sec:E} for the
squared residual of $W_0$. The latter is the smaller of $f(l),f(h)$
where
\[
 f(y)=y-\left[
 \frac{y+d_0^2/2}{\sqrt{2(1-\epsilon^2)}}+
              \frac{d_0}{p\sqrt{1-\epsilon}}\right]^2 .
\]
For the rank-one bounds use $b=k/n+l$ in the lower bounds and
$y=h$, $a=a_0$ in the upper bound on $C$.
Take the largest of the three lower bounds on each panel
and let $f_*$ be the minimum of these maxima. Use this correction
only for $f_*>0$.

We use the common quadratic test of Section~\ref{at:E:2} with the
following adjustment for the joint radial and axial witnesses.
Before division by $F$, the scalar test uses
$d_i=\lambda_i/(6k)$ times the radial polynomial $R_i$
in the direction $(1,-t_0,0)^\top$. To apply the mixed estimate
in Section~\ref{sec:E} we must use $d_iR_i-s_0'\mathcal H_{S_i}$ in this direction.
The inner product $\langle R_i,\mathcal H_{S_i}\rangle
=\operatorname{tr}S/\sqrt{n-1}$ is nonpositive because
$c=-kc_2\operatorname{tr}S/n$ is positive.
Thus the extra quadratic cost is
$-2v_0d_i s_0'\operatorname{tr}S/\sqrt{n-1}$ for each label.
Here $d_i$ denotes the radial multiplier, distinct from the
row sums used to estimate $f_*$.
The tilted Gaussian estimate uses dimension at most $14$,
since the random variables in that estimate involve only the chosen
$n$-dimensional span, with $n=6$. The mixed bound uses
the checked ratio $(m_3-2m)/(m_2-1)<1.48$ and the two
Schur complement checks for this profile.
Put $c_2=\lambda_2/(\sqrt2 n)$, $c_*=c_2\sqrt{f_*}$,
$t_0=\texttt{tau}$, $v_0=\texttt{shift}/n$, and
\[
 A_*=\left(1-1.48t_0-
     \frac{.65\,\texttt{shift}}{6k c_2\sqrt{n-1}}\right)c_*,
 \qquad R=v_0[k+.15(1+\sqrt{T_+})/(p-e_+)] .
\]
Indeed for the joint axial witnesses
$\sum_i\lambda_i/(6k)\le.65/6$. With $c=-k c_2\operatorname{tr}S/n$,
the added cost of their simultaneous use in the common test
is at most $2s_0'v_0(.65/6)pc/(c_2\sqrt{n-1})$, where
$s_0'$ denotes the common test multiplier. This yields exactly the
last subtraction in the positive coefficient of $c_*$ above.
Take $s_0'=(A_*-.035t_0)/R$ if positive.
Decrease $A$ and increase $C$ of the profile by
$22t_0s_0'\sqrt{k/n}/(n\mu)$, and decrease $E$ by
$[2s_0'(A_*-.013t_0)-R(s_0')^2]/F$.
If the hypotheses of this test fail, only the change-of-score
improvement is used.

\subparagraph*{Finite comparison.}
Use \texttt{setup7.py} with moments from \texttt{entry/slice.py}
and the grouped width proof with rows
\[
\begin{array}{c|rrrrrr}
 &h&d&b&N&\texttt{mt}&\texttt{uk}\\\hline
\texttt{a1}&.43&.202&.53&15&810&22\\
\texttt{a2}&.40&.180&.59&14&780&20\\
\texttt{a3}&.46&.155&.55&15&800&22
\end{array}
\]
For the scalar mass comparison choose $B_0$ by rounding up
$1.25zp/\mu$ as in the program and verify
$zp\exp(\sqrt2 B_0r(\nu-1)/\mu+B_0^2/2)<\mu B_0$,
where $r=k/(k-2)$ and $\nu$ is the second moment of the maximum
of $k$ independent standard normals.

Use the large-distortion comparison and the signed length test of
the previous global verifications. The large-distortion comparison
only uses the original \texttt{t71.ucsv} constants and may use the
conditional entry bounds since we have assumed $T\ge.58$.
For the signed length table use $a_1=1.03$, $x_0=-1.30$,
and the same meshes and lower tail error as for eight labels.
The earlier estimates apply since $V(-1.30)>.47>p a_1\cdot.4$.
On each box it suffices to tabulate $\eta_i=r_i-1$ in
$[-.25,.142]$ and to use
\[
 |\eta_i|\le\min\left(\sqrt{kv},
 1-\sqrt{(1-\lambda)(1-e_+/\sqrt p)}\right).
\]
Indeed $r_i^2=(1-\xi)(1+\delta_i/p)$ and
$|\delta_i|\le\sqrt p\,e_+$. Apply Cauchy--Schwarz to see that
\[
\sqrt{(1-\lambda)(1-e_+/\sqrt p)}+
\sqrt{(1+\lambda)(1+e_+/\sqrt p)}\le2.
\]
Use panels of size $1/160$ clipped to this range, and test
multipliers $j_i=1.4,1.5,\ldots,4.0$ with $|j_i\eta_i|<.4$.
The length coefficient used on a panel is the minimum over
all length mesh intervals starting with the one containing the lower
endpoint of $j_i\eta_i$ or an earlier interval.
The remaining comparisons use the edge-length interpolation and
the same signed term and subdivision rules as at eight labels.
In particular the code checks each nonempty terminal box by a
strict inequality and requires success at depth at most $17$.

Run \texttt{bash global7.sh} in \path{seven/final/}, keeping
\path{seven/entry/} alongside it.
The script checks the global comparison, the two centered tilt
constants, all three grouped width tables and the length table.
For \texttt{python3 global7.py 7 .58} the check uses $133$ boxes
and proves $T<.58$.

\paragraph{Passing from \texorpdfstring{$T$ to $N$}{T to N}}\label{at:F67:7.7}
Put $a=\sqrt{5(.58)/6}$ and
\[
 R_0=\frac{\sqrt{1-a}+5\sqrt{1+a/5}}{6}>.98139 .
\]
On $\one^\perp$ the eigenvalues of $P+H$ have sum $6$, sum
of squared deviations from $1$ at most $.58$, and minimum at
least $1-a$. The quadratic minorant of the square root through
$1-a$ and tangent at $1+a/5$, as in the six-label argument,
gives $R\colonequals\Tr\sqrt{P+H}/6\ge R_0$. In particular
\[
 \frac{\Tr B}{\mu}=\sqrt{1-\xi}\,R,\qquad
 N^2=F(1-\xi)(1-R^2).
\]
Use the unconditional $v\le.01155$, so that
$1-\xi\le1.01155$, and $F<.30475$ by the integral enclosure
for $\mu$ in \path{prior/local_radii/bridge7/support7.txt}.
Consequently
\[
 N^2<.30475(1.01155)(1-.98139^2)<.1067^2<.10735^2 .
\]
Section~\ref{F67:sec:quartic} now proves Theorem~\ref{F67:thm:main} at seven
labels. Using $N$ removes the upper bound on $\xi$ from the final step.

\subsubsection{Certificates}\label{at:F67:8}
From \path{endpoints}, run \texttt{(cd six \&\& bash run.sh)} for
six labels and \texttt{bash seven/replay.sh} for seven. The latter
checks the conditional moment profiles, the entry bounds, then
the width and final comparisons. The verification record
distinguishes the regenerated integrals from the saved inputs.

\clearpage
\section{Gaussian assignment and the large-label endpoint}\label{sec:topic:B}
\subsection{Gaussian assignment and the endpoint for sixteen or more labels}\label{sec:B}

\begin{theorem}\label{B:th:big}
For an integer $k\ge16$ put $\rho=-1/(k-1)$. Let
$X,Y$ be jointly Gaussian standard vectors in $\mathbb R^d$ with
$\mathbb E XY^T=\rho I_d$. Suppose $f_i\ge0$ are measurable and
$\sum_i f_i=1$ almost everywhere. Then
\[
 S_\rho(f)\colonequals\sum_{i=1}^k\mathbb E f_i(X)f_i(Y)
 \ \ge\ S_\rho(C),
\]
where $C$ denotes the regular simplex partition obtained by choosing
the largest of $k$ independent standard Gaussian scores. The two sides
may be evaluated in different dimensions. Equality holds only for
its indicator functions, up to null sets, label permutations, orthogonal
maps and the addition of unused coordinates.
\end{theorem}

\subparagraph*{Proof plan.}
For $51\le k\le91$ we first bound masses and centroid lengths
by Mulgund's comparisons \cite{product,max} (Part I), then control
the Gram matrix by Gaussian assignment at fixed masses (Part II).
A local Hermite comparison in the polar frame and rescaling the
centroids complete the proof (Part III). Parts IV and V extend it
to $92\le k\le10^6$ and $k\ge10^6$, respectively. Part VI treats
$16\le k\le50$ by tracking signed mass errors and exploiting the
quadratic constraint from $\sum_i f_i=1$.

In Part I and Section~\ref{B:sec:allentry}, $\Delta$ is the expected
linear score loss. Locally, $\Delta(f)=S(f)-S(C)$.
Decimal bounds denote rationals. In the \hyperref[intro:code]{computational supplement},
run \texttt{bash run\_all.sh} in each of \path{base/big/},
\path{base/above/} and \path{base/mid/} with Python 3.12,
\texttt{python-flint} 0.9.0 and assertions enabled. Below, paths
beginning with \path{big/}, \path{above/} or \path{mid/} are relative
to \path{base/}.
\Needspace{10\baselineskip}
\subsubsection{Part I. Control of mass and centroid lengths}

\subsubsection{Statement and notation}\label{at:B:1}
Throughout Part I, \(51\le k\le91\). Put \(n=k-1\),
\(S=S_{-1/n}\), and use a star for the simplex partition of
Theorem~\ref{B:th:big}. For independent standard normals \(Z_1,\dots,Z_k\)
write \(M=\max Z_i,\ \mu=\EE M,\ F=\mu^2/n,\ m=\sqrt{k/n}\,\mu\).
Put \(p_i=\EE f_i,\ b_i=\EE X f_i,\ \ell_i=\nn{b_i},\ w=\sum\ell_i^2\), and
\[
 r_i=\frac{k\ell_i}{m},\quad v=\frac1k\sum_i(r_i-1)^2,\quad
 \xi=1-\frac{w}{F},\quad z=k\nn{p-\1/k}_2,\quad
 \Delta=m-\sum_i\ell_i=\frac m2(\xi+v).
\]
\begin{theorem}\label{B:thm}
If \(S(f)\le S_*\), then
\[
 v<.00047,\qquad z<.0249,\qquad \xi<.00024.
\]
The columns \texttt{v,z,xi} of \texttt{endgame.csv} give the
individual upper bounds used in Section~\ref{B:sec:close}.
\end{theorem}

Let \(\gamma\) denote standard Gaussian measure on the line, with
density \(\ph\), cdf \(\Phi\) and upper tail \(Q=1-\Phi\).
Write \(h_j=\mathrm{He}_j/\sqrt{j!}\) for the normalized probabilists'
Hermite polynomials. Since \(\sum_i b_i=0\), after adjoining unused
coordinates an \(n\)-dimensional subspace contains the centroid span.
Choose unit vectors \(u_i\) in it along \(b_i\) when \(b_i\ne0\),
arbitrarily otherwise. Given \(X\), select label \(I\) with probabilities
\(f_i(X)\). In Part I we use \(Y\) for the selected score,
\[
 Y=\la X,u_I\ra,\qquad Y_*=\sqrt{k/n}\,(M-\bar Z),\qquad m_j=\EE Y_*^j .
\]
Mulgund's maximum comparison \cite{max} gives \(Y\le_{\rm st}Y_*\), since
\(Y\le\max_i\la X,u_i\ra\). Thus
\(\Delta=\EE Y_*-\EE Y\ge0\).
If \(g\) is continuous and piecewise differentiable with polynomial growth
and \(g'\ge-L\), apply this comparison to the increasing function
\(g(y)+Ly\) to obtain
\begin{equation}\label{B:sel}
 \EE g(Y)\le\EE g(Y_*)+L\Delta .
\end{equation}
Also \(r_i<16\), since \(\ell_i\le1/\sqrt{2\pi}\)
and the moment bounds below give \(\mu>2.25\) throughout, and \(\mu>2.47\) for \(k=91\).

\subsubsection{A separable Gaussian width estimate}\label{at:B:2}\label{B:sec:separable}
Put \(q(x)=\ph(x)/\Phi(x)\), \(V(x)=x+q(x)\). The map \(V\) increases
from \(0\) to infinity and \(V'=1-qV>0\) is the variance of a standard
normal conditioned to lie below \(x\). Define
\[
 \Lambda(V(x))=\log\Phi(x)+q(x)^2/2,\qquad
 \Lambda'(V(x))=q(x),\qquad
 B(V(x))=-\Lambda''(V(x))=\frac{q(x)V(x)}{1-q(x)V(x)} .
\]
The last function is decreasing. Indeed, \(x-Z\) conditional on \(Z\le x\)
has mean \(V\) and a log-concave survival function \(T(s)=\Phi(x-s)/\Phi(x)\).
Then \(T(s+t)\le T(s)T(t)\). Integration in both variables gives
\(\EE(x-Z)^2\le2V^2\) under this conditioning. Consequently
\((qV)'=q(1-qV-V^2)\le0\).

\begin{lemma}\label{B:tilt}
Let \(G\) be centered Gaussian with covariance \(R\succeq0\) and
marginal deviations \(\sigma_i>0\). Suppose \(c_i+q_0>0\) for all \(i\)
and some \(h_0\) in the range of \(R\) satisfies
\(Rh_0=q_0\1,\ h_0^TRh_0\le kq_0^2\). Then
\[
 \log\PP\{G_i\le c_i\ \forall i\}
 \ \ge\ \sum_i\Lambda((c_i+q_0)/\sigma_i)-kq_0^2/2 .
\]
\end{lemma}
\begin{proof}
Maximize \(\sum_i\Lambda((c_i+(Rh)_i)/\sigma_i)-h^TRh/2\)
over \(h\) in the range of \(R\) with positive arguments. The point
\(h_0\) is feasible. The objective tends to minus infinity at a finite
boundary and at infinity, by the one-dimensional Mills estimates
\(\Lambda(0+)=-\infty,\ \Lambda(\infty)=0\) and positive definiteness on
the range. At a maximum put
\(a_i=\Lambda'((c_i+(Rh)_i)/\sigma_i)/\sigma_i\).
Stationarity gives \(Ra=Rh\). The change of measure by the Gaussian
shift \(-Ra\) gives the probability as
\[
 e^{-a^TRa/2}\ \EE\prod_i e^{a_i G_i}
       \1_{\{G_i\le c_i+(Ra)_i\}} .
\]
Each factor is log-concave with zero first moment under its own marginal.
Indeed \(V(x_i)=(c_i+(Ra)_i)/\sigma_i\) gives \(a_i\sigma_i=q(x_i)\),
so the tilted, truncated marginal has mean zero and normalizing constant
\(e^{\Lambda(V(x_i))}\). Standardizing each coordinate, the centered
Gaussian product inequality \cite{product} bounds the expectation below by the product
of these constants. All factors are bounded since \(a_i>0\), and the
product inequality allows singular correlations. Thus the logarithm
dominates the maximum above,
in particular its value at \(h_0\).
\end{proof}
If \(R\1=\1\) take \(h_0=q_0\1\). More generally, if \(R=LL^T\) and
the last column of \(L\) is \(\1/\sqrt{k}\), choose \(L^Th_0\) to
be the projection of \(\sqrt{k}q_0\) times the last coordinate vector
onto the row space of \(L\), with \(h_0\perp\ker L^T\). The discarded
component lies in \(\ker L\), so \(Rh_0=q_0\1\), and projection
does not increase the norm.

\subparagraph*{Width bound for arbitrary trial rows.}
For trial centroids $b_i'$ set $G_i=(n/\mu)\la b_i',X\ra+Z_0/\sqrt k$
with $Z_0$ an independent standard normal. In this calculation put
$r_i'=k\|b_i'\|/m$, $\eta_i=r_i'-1$, $d_i=\sigma_i^2-1=(n/k)((r_i')^2-1)$,
$w_i'=\eta_i/\sqrt k$, $z_i=kp_i-1$. The common last coordinate
allows Lemma~\ref{B:tilt} even if $\sum_i b_i'\ne0$.
Take prices $P_i$ with $V(x_0)+P_i>0$. On $[x_0,U]$ the lemma
with $c_i=x+P_i$, $q_0=q(x)$ and $e^u\ge1+u$ bounds the cdf of
$\max_i(G_i-P_i)$ minus $\Phi^k$ below by
\[
 \Phi^k\sum_i[q(P_i-Vd_i/2)+J_i],\qquad
 J_i=\Lambda((V+P_i)/\sigma_i)-\Lambda(V)-q(P_i-Vd_i/2).
\]
The linear terms integrate over the line to $\sum_i(P_i/k-\mu d_i/(2n))$
since $\int\Phi^k q=1/k$, $\int\Phi^k qV=\mu/n$ by parts.
Integrate the cdf difference and use
$(n/\mu)\sum_i\la b_i,b_i'\ra\le\EE\max_i(G_i-P_i)+\sum_i p_iP_i$.
After multiplying by $2/\mu$ and completing squares this yields
\begin{align}
 \xi+\sum_i\|b_i'-b_i\|^2/F
 &\ge\sum_i\bigl(\beta_i (w_i')^2-2\theta_i w_i'z_i\bigr)-\epsilon_0,
 \quad\theta_i=\frac{P_i}{\mu\sqrt k\,\eta_i},\label{B:width}\\
 \beta_i&\le\frac{2k}{\mu\eta_i^2}
 \left(\int_{x_0}^{U}\Phi^k J_i\,dx-T_i\right).\label{B:beta}
\end{align}
For the prices below, $P_i/\eta_i$ extends continuously to zero
displacement and $T_i$ vanishes nearby. Use both quotients there
by continuity. Below $x_0$ the cdf
difference is at least $-\Phi^k$, whose integral in absolute value
is at most $\Phi(x_0)^k/(k\ph(x_0))$ by log concavity. If
$\sum_iP_i\le ka_1$, the total contribution to $\epsilon_0$ there,
including the omitted linear terms, is at most
\begin{equation*}
 \frac2\mu\Phi(x_0)^k\left(\frac1{k\ph(x_0)}+a_1+V(x_0)/2\right)
\end{equation*}
since $d_i\ge-1$. Above $U$, charge the absolute linear tail to
$\epsilon_0$. The integrated union bound for label $i$ is
$\sigma_i[\ph(t_i)-t_iQ(t_i)]$ with $t_i=(U+P_i)/\sigma_i$.
Use it as $T_i$ or set $T_i=0$ and charge it to $\epsilon_0$,
in both cases with the normalization $2/\mu$.

For the present range take $b_i'=b_i$, so $w_i=(r_i-1)/\sqrt k$.
Drop primes and put
$U=10$, $P_i=\alpha(r_i)d_i$ with $\alpha(r)=a_0\min(1,2/(r+1))$.
Then $\theta_i=n\alpha(r_i)(r_i+1)/(k\mu\sqrt k)$.
Use the lower tail bound with $a_1=2a_0$ since $P_i\le2a_0r_i$
and $\sum r_i\le k$, rounding $V(x_0)/2$ up to one.
Take $T_i=0$ for $r_i\le1.5$ and charge all other union terms
to $\beta_i$. In the former range $t_i>7$ by splitting at $1,1.3$.
Thus $10^{-10}$ covers the extra error in $\epsilon_0$ by
$\ph(t)-tQ(t)\le\ph(t)/t^2$ for $t>0$, $\Phi^kq\le\ph$,
$V(x)\le x+1$ above $10$, $|P_i|<40$ and $|d_i|<256$.

\subparagraph*{Evaluation of the one-dimensional penalties.}
Suppress the label index. Write \(\lambda=n/k,\ \eta=r-1,\ D=\lambda(r+1)\),
\(y=(V+\alpha d)/\sigma=V+\eta\delta\), where
\(\delta=D(\alpha-V/(1+\sigma))/\sigma\). Taylor's formula gives
\begin{equation}\tag{W}\label{B:eq:widtaylor}
 \frac{J}{\eta^2}=qG-\delta^2\mathcal H(V,y),\qquad
 G=\frac{D^2}{\sigma(1+\sigma)}
      \left(\frac{V(2+\sigma)}{2(1+\sigma)}-\alpha\right).
\end{equation}
Since \(B=-\Lambda''\) decreases, the remainder factor
\[
 \mathcal H(u,v)=\int_0^1(1-t)B((1-t)u+tv)\,dt
 =\frac{\Lambda(u)+\Lambda'(u)(v-u)-\Lambda(v)}{(v-u)^2}
\]
decreases in both arguments, with \(\mathcal H(u,u)=B(u)/2\).
One may use the maximum of \(B\) on the segment or on each quarter.
Away from \(r=1\) one may instead evaluate \(J\) directly.
The lookup table uses \(s=j/1000,\ -20000\le j\le14000\). A table row
is used only after the directed test \(V(s)\le y\) or the corresponding
test at a curvature endpoint. It supplies a lower bound on \(\Lambda\)
and an upper bound on \(B\). The tests also prove positivity of all
arguments. The main calculation uses
\((a_0,x_0)=(1.147,.78)\) for \(k\le62\) and \((1.2,.93)\) otherwise.
The last calculation uses \(x_0=0\), with \(a_0=1\) or \(1.07\), respectively,
and requires \(.8\le r_i\le1.2\). The \(x\) meshes are \(1/100\) and
\(1/150\). All panels are closed and use interval enclosures, including
variation within each panel.
\subsubsection{Comparison of the second and third Hermite energies}\label{at:B:3}
Let \(E_j=\sum_i\nn{\Pi_j f_i}_2^2\) be the energy of the degree-\(j\)
Hermite projection, and \(A_j\) its value for the simplex. Vector norms
include summation over labels. By Mehler's formula
\(S(f)=\sum_{j\ge0}(-1/n)^j E_j\).
Here \(E_0=1/k+z^2/k^2,\ E_1=w\), and symmetry gives each simplex
centroid length \(m/k\), hence \(A_1=F\). Let \(R_X\) denote
\((\nn{X_{\rm span}}^2-n)/\sqrt2\) on the chosen \(n\)-dimensional subspace.
Write \(x_i=\la X,u_i\ra\). Define
\[
 c_2=\frac{n(m_2-1)}{\sqrt2 k(n-1)},\quad
 B_i^*=c_2(h_2(x_i)-R_X/n),\quad
 d=\EE h_3(Y_*)/k,\quad \lambda_2=\sqrt2\,n c_2 .
\]
At the simplex the degree-two projection is \(B_i^*\). Indeed, the
only invariant quadratic forms under the stabilizer of label \(i\)
are generated by \(x_i^2\) and the squared radius, and the radial term
alone is orthogonal to the cell indicator. In particular
\(A_2=c_2^2 k(n-1)/n\). For arbitrary directions the sum of squared
norms of \(B_i^*\) is unchanged and \(\sum f_i=1\), so
\begin{equation}\label{B:second}
 n(E_2-A_2)=\lambda_2(\EE Y^2-m_2)+n\nn{\Pi_2 f-B^*}^2 .
\end{equation}

\subparagraph*{Conditioning on each centroid coordinate.}
For label \(i\), condition on the orthogonal complement of \(u_i\) and put
\[
 Q_i=\int f_i(x)\,d\gamma(x),\quad
 L_i=\int x f_i(x)\,d\gamma(x),\quad
 A'_i=\int h_2(x)f_i(x)\,d\gamma(x).
\]
Here \(x\) ranges over the chosen coordinate alone, with the other
variables suppressed. Let \(P_j\) project onto degree \(j\) in those
remaining variables for each label. Set
\(W=P_2Q,\ U=P_1L,\ V_1=P_2L,\ e_i=\EE A'_i-c_2(1-1/n)\).
The perpendicular component of \(B_i^*\) is
\(D_i=-c_2(R_X-h_2(x_i))/n\), with \(r=\nn D=\sqrt{k(n-1)}c_2/n\).
Then \(P_1 Q=0\) by the centroid choice, and
\begin{align}
 \nn{\Pi_2 f-B^*}^2&=\nn{W-D}^2+\nn U^2+\nn e^2,\nonumber\\
 E_3&=\nn{P_3 Q}^2+\nn{V_1}^2+\nn{P_1 A'}^2+
                      \sum_i(\EE h_3(x_i)f_i)^2 .             \label{B:split}
\end{align}
The decomposition includes every auxiliary coordinate.

\begin{lemma}\label{B:slice}
For any real \(g\) with finite integrals, set
\(g_+=\max(g,0)\), \(g_-=\max(-g,0)\). Then
\[
 \sum_i\EE\left(\int g(x)f_i(x)\,d\gamma(x)\right)^2
 \le2\EE\sum_{\pm} g_\pm(Y)\int_Y^\infty g_\pm(x)\,d\gamma(x).
\]
\end{lemma}
\begin{proof}
Drop the negative mixed term. For each nonnegative part integrate
over \(y<x\) and replace \(f_i(y)f_i(x)\) by its upper bound \(f_i(y)\).
The sum of the outer expectations gives the selected score.
\end{proof}

Use parameters \(s=2.05,\ u=2.2\), and \(t=1.6,1.7,1.8\)
on \(51\)--\(60\), \(61\)--\(76\), \(77\)--\(91\), respectively.
Let \(F_t(y)=\ph(y)-tQ(y)\), and set
\[
 g_1(y)=2(y-t)\left(F_t(y)-F_t(t)\1_{\{y<t\}}\right),\qquad
 g_2(y)=(y-s)^2\left((1+s^2)Q(y)+(y-2s)\ph(y)\right).
\]
Lemma~\ref{B:slice} for \(1,x-t,(x-s)^2\), followed by orthogonality, gives
\begin{align*}
 \nn{P_3 Q}^2&\le 2\EE Q(Y)-1/k-\nn W^2,\\
 \nn{V_1-tW}^2&\le \EE g_1(Y)-(m-t)^2/k+2(m-t)\Delta/k=:v_1,\\
 \nn{P_1A'-\sqrt2s U}^2&\le \EE g_2(Y)/2 .
\end{align*}
For the last bound the conditional integral of \((x-s)^2 f_i\)
is nonnegative, so its odd part has at most half its squared norm.
Use \(P_1Q=0\). In the middle bound the removed mean square is
at least \((m-\Delta-t)^2/k\).

Put \(V_0=(n+1)/(n+1-t^2),\ R_0=tnr/(n+1)\),
\(J=n/[2(n-2s^2)]\). Completing squares gives
\begin{align*}
 \nn{V_1}^2-\nn W^2-n\nn{W-D}^2
 &\le V_0(\sqrt{v_1}+R_0)^2-\frac{n}{n+1}r^2,\\
 \nn{P_1 A'}^2-n\nn U^2&\le J\EE g_2(Y).
\end{align*}
Indeed the first negative pair equals
\(-(n+1)\nn{W-nD/(n+1)}^2-nr^2/(n+1)\), and one uses
\(\nn{V_1-tW}\le\sqrt{v_1}\). For a positive scalar \(v_0\)
majorize the first right side by its tangent at \(v_0\), whose slope
is \(H=V_0(1+R_0/\sqrt{v_0})\).
\subparagraph*{The axial cubic term.}
Assume now \(z\le.12\), so that \(p_i\le p_{\max}=1.12/k\).
Write
\[
 R(y)=(\max(y,0)-u)^3,\quad R_j=\EE(Y_*-u)^j,\quad
 h(y)=\frac{R(y)+3uy^2-3(1+u^2)y+u^3}{\sqrt6}.
\]
Thus \(h\ge h_3\), with equality on the nonnegative half-line. For
\(a_i=\EE h_3(x_i)f_i\), \(\widetilde a_i=\EE h(x_i)f_i\), we have
\(a_i^2\le\widetilde a_i^2+(a_i^-)^2\). The vector
\(\widetilde a-d\1\) is the sum of \(\sqrt3 u e\) and the three vectors
\[
 \frac{1}{\sqrt6}
 \left(\EE R(x_i) f_i-\frac{R_3}{k}\right),\qquad
 -\frac{3(1+u^2)}{\sqrt6}(\ell_i-m/k),\qquad
 \frac{3u+u^3}{\sqrt6}(p_i-1/k).
\]
For \(K=n/(n-3u^2)\), completing squares in \(e\), followed by the
weighted Cauchy inequality with weights \(2,5/2,10\) (their reciprocals
sum to one), proves
\begin{align*}
 \nn a^2-n\nn e^2
 &\le k d^2+2d(\EE h(Y)-kd)+\sum_i(a_i^-)^2
      +B_\ell Fv+B_p z^2/k^2\\
 &\qquad+\frac K3\left(p_{\max}\EE R(Y)^2
          -2 R_3\EE R(Y)/k+R_3^2/k\right),\\
 B_\ell&=\frac{5K}{12}[3(1+u^2)]^2,\qquad
 B_p=\frac{10K}{6}(3u+u^3)^2 .
\end{align*}
Here \((\EE R(x_i) f_i)^2\le p_{\max}\EE R(x_i)^2 f_i\).

\subparagraph*{Two estimates for the negative part.}
For any preliminary bound \(\Delta\le\Delta_0\) one has
\begin{align}
 \sum_i(a_i^-)^2
 &\le \frac{2}{3}\frac{1.02}{k}
  +\left(2\sqrt{2/3}\,p_{\max}+b_0\Delta_0+d_0\right)(b_0\Delta+d_0),
 \label{B:minus}\\
 b_0&=22/\sqrt6,\qquad d_0=2k\ph(5)/\sqrt6 .\nonumber
\end{align}
Indeed the scalar negative part is bounded by
\(\sqrt{2/3}+b_0(-y)_++(-y)_+(y^2-25)_+/\sqrt6\).
The sum of the last two contributions after selection is at most
\(b_0\Delta+d_0\) by \eqref{B:sel} and a union bound.
Expand squares and use \(\sum p_i^2\le1.02/k\).
The second estimate is zero if
\(\ell_i\ge1.76p_i\) for all \(i\). To see this, put \(a=1.85\).
Then
\[
 \sqrt6\,a_i\ge (3a^2-3)\ell_i-2a^3p_i
   -\int_{-\infty}^{-2a}(x-a)^2(-x-2a)\,d\gamma(x).
\]
The integral is below \(0.000939\) by the elementary Gaussian moment
recursion. Since \(p_i\ge.88/91\), the right hand side is positive.
This check uses only the displayed hypotheses.

\subparagraph*{A single test in the selected score.}
Combine \eqref{B:second} and \eqref{B:split}. The nonconstant part of the
test for \(E_3-A_3-n(E_2-A_2)\) is
\[
 g(y)=2Q(y)+H g_1(y)+Jg_2(y)+2d h(y)
       +\frac K3\left(p_{\max}R(y)^2-2R_3 R(y)/k\right)-\lambda_2 y^2 .
\]
Choose \(v_0\) equal to \(\EE g_1(Y_*)-(m-t)^2/k\) with the term
\(\EE(t-Y_*)_+\) replaced by \(\EE(t-\sqrt{k/n}M)_+\) in
\(g_1(y)=2(y-t)F_t(y)+2 F_t(t)(t-y)_+\). This is an upper bound by
conditional Jensen because \(\sqrt{k/n}M=Y_*+\bar Z\sqrt{k/n}\)
with independent summands. The program checks \(v_0>0\).
For any \(-L_0\le g'\), \eqref{B:sel} and the tangent bound give
\begin{align}
 E_3-A_3-n(E_2-A_2)
 &\le C+\left(L_0+\frac{2H(m-t)}k\right)\Delta
       + B_\ell Fv+B_p z^2/k^2+\sum_i(a_i^-)^2,\label{B:charge}\\
 C&=2\EE Q(Y_*)-\frac1k+V_0(\sqrt{v_0}+R_0)^2-\frac n{n+1}r^2
       +J\EE g_2(Y_*)\nonumber\\
 &\qquad +kd^2-A_3+\frac K3(p_{\max}R_6-R_3^2/k).\nonumber
\end{align}
The use of \(v_0\) in the constant is justified by the positive tangent
slope \(H\).

\subsubsection{The reference quantities and the remainder}\label{at:B:4}
For the reference partition put \(X_i=Z_i-\bar Z\)
on the active space \(\1^\perp\), \(B=\sum X_i^2\),
\(H_j=\sum_i X_i^j\), and \(\nu=\EE M^2,\ \chi=\EE M^3,\ \omega=\EE M^4\).
Use colons around a homogeneous polynomial to denote projection to its
top Hermite degree. The equivariant label-centered cubic and quartic
projections of the simplex are spanned, respectively, by the projections
of
\[
 (X_i^3-H_3/k,\ X_iB),\qquad
 (X_i^4-H_4/k,\ (X_i^2-B/k)B,\ X_iH_3).
\]
Indeed, invariance under permutations of the other coordinates permits
only polynomials in \(X_i\) and the power sums, with \(H_1=0\).
Subtracting the label average removes the common terms. Lower-degree
terms are fixed by the Hermite projection. The inner products with the
cell vector, summed over labels, are
\[
 b_3=(\chi-3\mu,-\mu)^T,\qquad
 b_4=(\omega-6\nu+3,-2(\nu-1),-2(\nu-1))^T .
\]
The first components follow by adding the independent mean coordinate.
For the radial terms use \({:}B P_j{:}=(B-n-2j)P_j\) for the homogeneous
harmonic polynomials \(P_1=X_i,\ P_2=X_i^2-B/k\), then integrate the
radius. Finally \({:}X_i H_3{:}=X_i H_3-3(X_i^2-B/k)\), and Gaussian
integration by parts gives
\(\EE \max_i X_i\,H_3=\EE [(\max_i X_i)^2-B/k]=\nu-1\).
For this identity write \(H_3=\sum_j{:}X_j^3{:}\), integrate each
third power once and use the a.e.\ gradient of the maximum.
The two Gram matrices are as follows, with symmetry understood.
\[
 G_3=
 \begin{pmatrix}
 6n(n^2-n+1)/k^2&6n^2/k\\ *&2n(n+2)
 \end{pmatrix},
\quad
 G_4=\begin{pmatrix}
 \frac{24n(n-1)(n^2+1)}{k^3}&\frac{24n^2(n-1)}{k^2}&\frac{24n^2(n-1)}{k^2}\\
 *&\frac{4(n+4)n(n-1)}k&\frac{12n(n-1)}k\\
 *&*&\frac{6n(n-1)(n+3)}k
 \end{pmatrix}.
\]
These entries follow by pairing the factors of each monomial with
all permutations of the factors of its partner, assigning \(ij\)
the covariance \(\delta_{ij}-1/k\). In particular \(A_j=b_j^TG_j^{-1} b_j\)
for \(j=3,4\).

For the competitor's fourth energy set
\(h_0=4.1,\ l_4=4h_0^3-12h_0,\ a_4=m_4-6m_2+3\), and
\[
 T_4=k\EE[(\mathrm{He}_4(Z)-\mathrm{He}_4(h_0)-l_4(Z-h_0))
                  \1_{\{Z>h_0\}}].
\]
Replacing the quartic above \(h_0\) by its tangent gives a lower function
of derivative at most \(l_4\) everywhere. Apply \eqref{B:sel} to its negative
and use a union bound at the simplex. Thus
\(\EE\mathrm{He}_4(Y)\ge a_4-l_4\Delta-T_4\).
Testing \(\Pi_4 f\) against the vector \((\mathrm{He}_4(x_i))_i\) or
completing squares with coefficient \(a_4/(24k)>0\) gives
\[
 E_4\ge \frac{a_4^2-2a_4(l_4\Delta+T_4)}{24k}.
\]
The competitor has odd energy at most \(1/2\), since \(f\ge0\) and
\(\sum f_i^2\le1\). The simplex has even energy exactly \(1/2\) since
its opposite cells are disjoint from themselves up to null sets.
Define
\begin{align*}
 T&=\frac1n\left(A_4-\frac{a_4^2-2a_4 T_4}{24k}\right)
       +\frac1{2n^2}+\frac{1/2-1/k-A_2-A_4}{n^3},\\
 L&=L_0+\frac{2H(m-t)}k+\frac{2a_4 l_4}{24kn}.
\end{align*}
Expanding the noise operator in Hermite degrees and applying
\eqref{B:charge} now gives
\begin{equation}\label{B:global}
 n^3(S-S_*)\ge n\mu^2\xi+\frac{n^3-B_p}{k^2}z^2-B_\ell Fv
        -L\Delta-C-T-\sum_i(a_i^-)^2.
\end{equation}
Only the assumption \(z\le.12\) was used to reach \eqref{B:global}.
All quantities here are computed for each actual integer \(k\).
\subsubsection{Unrestricted entry and minimization}\label{at:B:5}\label{B:sec:stage}
Assume \(S\le S_*\). Each stage has a comparison
\begin{equation}\label{B:stage}
 n^3(S-S_*)\ge a\xi+bz^2-cv-E
\end{equation}
with positive \(a,b,c\). Substitute \(\Delta=m(\xi+v)/2\) whenever it
appears. The stages in order are these.
\begin{enumerate}
\item No mass condition. At \(h=3.1\), put
\(T_2=k[(1+h^2)Q(h)-h\ph(h)]\).
The quadratic lower test replacing \(y^2\) by its tangent above \(h\)
gives \(\EE Y^2\ge m_2-2h\Delta-T_2\) as in the quartic argument.
Use \eqref{B:second}, \(E_3\le1/2-w\), and charge the full even
reference energy above degree two at degree four. The resulting
right side before substitution is
\[
 (n\mu^2-F)\xi+\frac{n^3}{k^2}z^2-2h\lambda_2\Delta
 -\left(\frac12-F-A_3+\frac{1/2-1/k-A_2}{n}
           +\frac1{2n^2}+\lambda_2 T_2\right).
\]
This proves \(z<.12\) and supplies an upper bound \(\Delta_0\).
\item Apply \eqref{B:global} with \eqref{B:minus} and the preceding
\(\Delta_0\). This gives \(\ell_i\ge1.76p_i\) for all \(i\).
\item Apply \eqref{B:global} with zero negative-part error. This gives
\(\sqrt{kv}<.2\) and hence \(.8\le r_i\le1.2\).
\item Use the same \eqref{B:global} with the narrow width estimate.
Here and in the preceding stage the coefficients are
\[
 a=n\mu^2-Lm/2,\quad b=(n^3-B_p)/k^2,\quad
 c=Lm/2+B_\ell F,\quad E=C+T .
\]
\end{enumerate}
For clarity, these inferences use only scalar quadratics. For an
interval \(\mathcal I\) of values of \(r_i\), take
\(\beta_i\ge\beta\) and \(0\le\theta_i\le\theta\) from \eqref{B:width}.
After substitution the label's quadratic form in \(w_i,z_i\) is
bounded below both by \(\eta_\mathcal I w_i^2\) and by
\(\zeta_\mathcal I z_i^2\), where
\[
 \eta_\mathcal I=a\beta-c-a^2\theta^2/b,\qquad
 \zeta_\mathcal I=b-a^2\theta^2/(a\beta-c).
\]
Both are checked positive on every remaining interval.
The sum of the forms is at most \(E'=E+a\epsilon_0\). Thus
\(\mathcal I\) is excluded if its distance from 1 is greater than
\(\sqrt{kE'/\eta_\mathcal I}\). Over the retained intervals,
\(v\le\max_\mathcal I E'/\eta_\mathcal I\) and
\(z^2\le\max_\mathcal I E'/\zeta_\mathcal I\).
Then \(\xi\le(E+cv)/a\) from \eqref{B:stage}. Only earlier exclusions
are used as inputs to later steps.
To check \(mr_i\ge1.76(1+z_i)\) in the second stage, use the bound
on \(z\) for \(r_i\ge1\), and the applicable \(\eta_\mathcal I\) for
\(r_i\le1,\ z_i\le0\). For \(r_i\le1,\ z_i\ge0\) the mixed term is
nonnegative, so
\[
 m(1-r_i)+1.76z_i\le
 \sqrt{E'\left(\frac{m^2 k}{a\beta-c}+\frac{1.76^2}{b}\right)} .
\]
Applying these bounds at the final stage proves Theorem~\ref{B:thm}
with the directed computations below.
\subsubsection{Reproducibility and directed computations}\label{at:B:6}\label{B:sec:repro}
Run \texttt{sh verify.sh} in \path{base/big/entry/} to generate
the tables used by \path{base/big/verify_beta.py}. The driver
\path{base/big/run_all.sh} runs both steps.

\subparagraph*{Reference moments.}
We integrate functions of \(M\) against \(k\ph(x)\Phi(x)^{k-1}\) by Arb complex ball integration
on \([-14,14]\), using the appropriate upper limit for the positive part
in \(v_0\). All integrands on these finite intervals are entire. For
the omitted tails the absolute test function at \(x\) is bounded by
\(100(1+|x|^6)\) for \(|x|\ge14\). Multiplication by \(91\ph(x)\) and
the Gaussian moment recursion give a two-sided error below \(10^{-27}\).
To evaluate \(\EE g_j(Y_*)\), write \(A=\sqrt{k/n}M=Y_*+\sqrt e\,Z\)
for \(e=1/n\), \(Z\) independent. The moments \(m_j\) are obtained
by the binomial identity. With \(\tau=\sqrt{1-e}\),
\(Q(x/\tau)\) and \(\ph(x/\tau)/\tau\) have conditional expectations
at \(x=A\), given \(Y_*=y\), equal to \(Q(y)\) and \(\ph(y)\).
To insert a factor of \(y\) replace the test at \(x\) by
\(x-e\partial_x\) acting on it. This is Gaussian integration by parts.
The program applies this recursion through degree three. It uses the
closed forms for the Gram matrices given above.

\subparagraph*{The derivative bound.}
The same program encloses \(g'\) on \([-10,10]\) by direct interval
evaluation on panels of length \(1/200\), with separate one-sided
formulas at \(0,t\). Here are details for the tails. For \(y\le-10\),
the coefficient
\(2\lambda_2-2J(1+s^2)-(2d/\sqrt6)6u\) is positive. The terms
involving \(\ph(y)\) times powers up to four have combined adverse effect
below \(10^{-10}\), by monotonicity of \((|y|+s)^4\ph(y)\) there.
Thus a valid lower bound is the negative of
\[
 2H(t+F_t(t))+2Js(1+s^2)+(2d/\sqrt6)(3+3u^2)+10^{-10}.
\]
For \(y\ge10\), the contribution of the term \(K/3\) to \(g'\)
is at least \(Kp_{\max}(y-u)^5\), since
\(p_{\max}(10-u)^3/2>R_3/k\). This dominates
\((2\lambda_2+1)y\) by the check at \(10\). The other adverse
density terms are smaller than \(1\) in total. The script rounds the
upper bounds \(C,L,B_\ell,B_p,T\) outwards in \texttt{slices.csv}.
\subparagraph*{Width and final steps.}
In \texttt{batch.py} and \texttt{near.py}, \texttt{verify\_diagonal.py}
certifies \eqref{B:beta}. Each row starts with the endpoints for $k$
and $100r_i$, with the lower bound after \texttt{coef}.
Then \texttt{verify\_endgame.py} checks coverage and stage hypotheses
by intervals. The entries of \texttt{endgame.csv} through \texttt{delta}
are upper bounds. Its last three columns give diagnostic values of $a,b,c$.

\paragraph{A sharper diagonal estimate for moderate centroid lengths}\label{at:B:6.1}
\label{B:sec:refinedbeta}
For $51\le k\le91$ and $.66\le r_i\le1.34$ use
$\alpha(r)=a/(1+r)$, hence $P_i=\lambda a(r_i-1)$, with
\[
 \begin{array}{c|cccc}
 k&51\text{--}54&55\text{--}62&63\text{--}75&76\text{--}91\\ \hline
 a&1.90&1.90&1.98&2.02\\
 m_{\rm mesh}&850&550&450&450
 \end{array}
\]
Then
\begin{equation}\label{B:eq:refinedbeta}
 \xi\ge 0.832 v
 -\frac{2\lambda a}{\mu\sqrt k}\sqrt v\,z-3\cdot10^{-14}.
\end{equation}
In \eqref{B:eq:widtaylor} take \(R=(r+1)/(1+\sigma)\),
\(\delta=\lambda(a-RV)/\sigma\). For \(0\le x\le10\),
\(y>0\) since \(V(x)\ge V(0)>.79\) and \(P_i\ge-2.14\cdot.34\).
The two linear integrals used in \eqref{B:width} give
\begin{equation}\tag{W$'$}\label{B:eq:widlinear}
 \frac{2k}{\mu}\int_{\mathbb R}\Phi^k qG\,dx
 =\lambda R^2+\frac{2\lambda R}{\sigma}
       \left(R-\frac{\lambda a}{\mu}\right).
\end{equation}
The omitted part below zero is nonpositive, since the factor in parentheses
in $G$ is negative at zero. The raw parameters satisfy $D<2.34$,
$0.65<\sigma<1.35$, and $2<\mu<3$. Thus the omitted part above $10$ is
at most $91\cdot6(\ph(10)+Q(10))<10^{-17}$, using
$\Phi^k q\le\ph$ and $V(x)\le x+1$ there.

Thus \texttt{verify\_beta.py} checks that \eqref{B:eq:widlinear} less
$10^{-17}+(2k/\mu)\int_0^{10}\Phi^k\delta^2\mathcal H(V,y)\,dx$
is at least $.832$. Use closed $r$ panels of length $.001$ to $.72$,
$.002$ to $.85$ and $.005$ thereafter. Both $\sigma$ and $R$ increase
with $r$, since $R'$ has the sign of $1-\lambda+\sigma-\lambda r>0$.
Each $x$ panel of length $1/m_{\rm mesh}$ uses endpoint bounds on
$V,\Phi^k$. Round both arguments of $\mathcal H$ down to $V(j/2000)$,
$-24000\le j\le30000$, checking each lookup by intervals in the table
of $V,\Lambda(V),q,B(V)$. For $\mu$ the earlier Arb integral has
tail at most $2k\ph(14)$.

Apply the tails of \eqref{B:width} with $x_0=0$, $U=10$, $a_1=2.14$
since $P_i\le ar_i$ and $\sum r_i\le k$. The checks $t_i>7.9$ and
$|P_i|,|d_i|\le1$ on every panel give, with all $T_i=0$, total error at most
\[
 2^{-51}\left(\frac{1}{51\ph(0)}+2.14+1\right)
 +91\cdot1.35\frac{\ph(7.9)}{7.9^2}
 +91(2Q(10)+\ph(10))<3\cdot10^{-14}.
\]
Finally the cross term is controlled by Cauchy--Schwarz since
$\alpha(r_i)(r_i+1)=a$ is constant. This proves \eqref{B:eq:refinedbeta}.

\Needspace{10\baselineskip}
\subsubsection{Part II. The Gaussian assignment problem}
\subsubsection{Concavity of Gaussian assignment in the covariance}\label{at:B:7}
\label{B:sec:concavity}
Let $P=I-\mathbf1\mathbf1^T/k$ and $E=P\mathbb R^k$.
Write $d_{ij}=e_i-e_j$ and $\ell_{ij}(Q)=(d_{ij}^TQd_{ij})^{1/2}$.
For masses $p_i>0$ with $\sum_i p_i=1$, and a covariance $Q$ on
$E$ extended by zero on $E^\perp$, define
\[
 F(z,Q)=\mathbb E\max_i(z_i+Z_i),\qquad
 C_p(Q)=\inf_{z\in E}\{F(z,Q)-p\cdot z\},\qquad Z\sim N(0,Q).
\]
Replacing $Z$ by $PZ$ leaves the expected maximum unchanged,
since the subtracted common score has mean zero.
For $z\in E$, Jensen's inequality gives
$F(z,Q)-p\cdot z\ge\sum_i p_i(\max_j z_j-z_i)\ge k(\min_i p_i)\max_j z_j$.
Thus the infimum is attained. Suppose first that $Q$ is positive definite
on $E$. Let $A_{ij}(Q,p)$ be the standard Gaussian surface area of the interface
between cells $i,j$ in the winning partition for scores
$z_i+(Q^{1/2}X)_i$, $X\sim N(0,I_E)$, at the minimizing prices $z$.
At the minimum the winning probabilities are $p_i$ by stationarity.
The minimizer is unique because the Hessian is
\[
 L=F_{zz}=\sum_{i<j}\frac{A_{ij}(Q,p)}{\ell_{ij}(Q)}d_{ij}d_{ij}^T
\]
and all interfaces have positive area. This formula follows by differentiating
the winning probabilities using Gaussian surface integration.
The covariance heat equation and Gaussian integration by parts give
$2D_Q C_p[H]=\operatorname{tr}(HL)$ and $C_p=\operatorname{tr}(QL)$.

\subparagraph*{The comparison.}
For $Q$ positive definite on $E$ and every real symmetric $H$ on $E$ one has
\begin{equation}\label{B:eq:width-hessian}
 -4D_Q^2 C_p[H,H]\ \ge\
 \sum_{i<j}A_{ij}(Q,p)
       \frac{(d_{ij}^THd_{ij})^2}{\ell_{ij}(Q)^3}.
\end{equation}
In particular $C_p$ and $C_p^2$ are concave on the positive semidefinite
cone.

\subparagraph*{Proof of the curvature bound.}
We give the argument for the matrix Brascamp--Lieb variance inequality
\cite[Theorem~4]{CE} to specify our index conventions.
For a smooth positive definite integrable matrix weight $g(x)$ let
\[
 K_{aj,bk}(g)=
 (-\partial_{jk}g+\partial_jg\,g^{-1}\partial_kg)_{ab}.
\]
If $K(g)$ is positive definite and $V$ is a $C^1$ vector field in $L^2(g)$, then
\[
 \inf_c\int (V-c)^Tg(V-c)\,dx
 \le\int \langle g\nabla V,K(g)^{-1} g\nabla V\rangle\,dx .
\]
The gradient convention is $(\nabla V)_{aj}=\partial_j V_a$,
and $g$ acts on the vector index $a$. Indices are in orthonormal
coordinates on $E$.

Write $\|V\|_g^2=\int V^TgV$ and
$\mathcal L u=g^{-1}\sum_j\partial_j(g\partial_j u)$ on smooth
compactly supported vector fields. With $K_{k,j}$ denoting the block
with row derivative $k$ and column derivative $j$, one has
\[
 \partial_k\mathcal L u=\mathcal L\partial_k u
      -g^{-1}\sum_j K_{k,j}\partial_j u .
\]
Integrating by parts twice therefore gives
\[
 \|\mathcal L u\|_g^2=-\sum_k\langle\partial_k u,\partial_k\mathcal L u\rangle_g
 =\sum_{k,j}\|\partial_{kj}u\|_g^2+
   \int\langle K(g)\nabla u,\nabla u\rangle .
\]
The range of $\mathcal L$ is dense in the orthogonal complement of
the constant fields in $L^2(g)$. Indeed a field $v$ orthogonal to the
range solves $\sum_j\partial_j(g\partial_j v)=0$ in distributions.
It is locally $H^1$ because it is locally $L^2$ and
$\Delta v=-\sum_j g^{-1}(\partial_j g)\partial_j v$ is locally $H^{-1}$.
To see the last implication, multiply by a smooth compactly supported
cutoff and use Plancherel on the cut-off field and its Laplacian.
Testing the equation against $\chi_R^2 v$ by local approximation, with
$\chi_R$ a smooth cutoff equal to one on the radius $R$ ball and
$\|\nabla\chi_R\|_\infty=O(1/R)$, gives
\[
 \sum_j\|\chi_R\partial_j v\|_g^2
 \le4\|\nabla\chi_R\|_\infty^2\|v\|_g^2 \longrightarrow0.
\]
Thus $v$ is constant. Conversely constants are orthogonal to the range.
The variance on the left of the claimed inequality is consequently
$\sup_u(2\langle V,\mathcal L u\rangle_g-\|\mathcal L u\|_g^2)$.
After one integration by parts in the first term, completing the square
in $\nabla u$ using the preceding identity proves the inequality.

Let $f_s(x)=s^{-1}\log\sum_i e^{s x_i}$ for $s>0$, and set
$M=\nabla^2 f_s$. At each $x$ let $Y$ be the centered categorical
vector taking the values $e_i-\pi$ with probabilities
$\pi_i=e^{s x_i}/\sum_j e^{s x_j}$. Its covariance is $M/s$.
The third and fourth derivatives of $f_s$ are $s^2$ and $s^3$ times
the respective cumulants. The linear functions of $Y$ exhaust the
mean-zero functions on its $k$ atoms. Consequently contracting the third
cumulants of $(Y_a,Y_j,\cdot)$ and $(\cdot,Y_b,Y_k)$ against the inverse
covariance gives $\operatorname{Cov}(Y_aY_j,Y_bY_k)$ exactly.
Subtracting the fourth cumulant gives
\[
 K_{aj,bk}(M)=s(M_{ab}M_{jk}+M_{ak}M_{bj}).
\]
Thus $\langle U,K(M)U\rangle=2s\|M^{1/2}\operatorname{sym}(U)M^{1/2}\|_F^2$.
Writing $\phi_Q$ for the centered normal density on $E$, we obtain
\[
 K(g)=\phi_Q(x-z)(M\otimes Q^{-1}+K(M)),\qquad
 g(x)=M(x)\phi_Q(x-z).
\]
This weight is positive definite, has finite integral, and its curvature
is positive definite. The affine fields below meet the integrability
conditions by $K(g)\succeq g\otimes Q^{-1}$ and boundedness of $M$
at fixed $s$.

Apply this variance inequality to $V(x)=HQ^{-1}(x-z)$.
Write $F_s$ and $C_{p,s}$ for the smoothed objectives obtained by replacing
the maximum by $f_s$. Evaluate at the minimizing price $z_s$. With
$\mathcal D_H=\sum H_{ab}\partial_{ab}$ acting in the price coordinates,
two integrations by parts show that the left side equals
\[
 \operatorname{tr}(HQ^{-1}H L_s)+\mathcal D_H^2F_s-
 (\nabla\mathcal D_HF_s)^TL_s^{-1}(\nabla\mathcal D_HF_s)
 =\operatorname{tr}(HQ^{-1}HL_s)+4D_Q^2 C_{p,s}[H,H].
\]
Here $L_s=\mathbb E M(z_s+Z)$, and the last equality follows by differentiating
the price minimum twice using $2D_QF_s[H]=\mathcal D_H F_s$.

Set $B=M\otimes Q^{-1}$, with matrices indexed as above.
The right side of Brascamp--Lieb is the expectation of
$\langle BH,(B+K(M))^{-1}BH\rangle$.
Subtracting this from $\operatorname{tr}(HQ^{-1}HL_s)$ gives the
expectation of the nonnegative quantity
\[
 J_s(x)=\min_U\left\{
 \|M^{1/2}(H-U)Q^{-1/2}\|_F^2+
 2s\|M^{1/2}\operatorname{sym}(U)M^{1/2}\|_F^2\right\}.
\]
For a pair $i<j$, put $d=d_{ij}$ and $m=s\pi_i\pi_j$.
The identity $M=\sum_{i<j}s\pi_i\pi_j d_{ij}d_{ij}^T$ gives $M\succeq mdd^T$.
By applying this lower bound in both terms, Cauchy--Schwarz in the first
term, and then minimizing in $d^TUd$, one obtains
\[
 J_s(x)\ge\min_{a\in\mathbb R}
 \left\{\frac{m}{d^TQd}(d^THd-a)^2+2s m^2a^2\right\}
 =\frac{m(d^THd)^2}{d^TQd}\frac{2s m\,d^TQd}{1+2s m\,d^TQd}.
\]
Assign each $x$ to its two largest scores, which partitions $E$ up to ties.
On the region for $i,j$, change coordinates to
$x=y+d u/(s\|d\|^2)$, where $y\perp d$. The volume element is
$d y\,d u/(s\|d\|)$. If $y_i=y_j>\max_{\ell\ne i,j}y_\ell$ then, at fixed
$u$, $m/s\to e^u/(1+e^u)^2$ and the final fraction tends to one.
The logistic density integrates to one. The minimizing prices converge
to the limiting price by coercivity, uniqueness and the uniform error
$(\log k)/s$. Thus Fatou's lemma bounds the limiting expectation from
below by the right side of \eqref{B:eq:width-hessian}, since the Gaussian
surface integral on the score tie plane divided by $\|d\|$ equals
$A_{ij}/\ell_{ij}$. On the left, all required derivatives of $F_s$ converge
locally uniformly by convolving the bounded approximation error with
derivatives of the Gaussian density. The Hessian of the price minimum
therefore converges by the displayed Schur complement. This proves
\eqref{B:eq:width-hessian}.

\subparagraph*{Consequences.}
Weighted Cauchy--Schwarz and $C_p=\sum A_{ij}\ell_{ij}$
give
\[
 -C_p D^2C_p[H,H]\ge(D C_p[H])^2.
\]
This proves concavity of $C_p^2$.
Coupling with the same standard normal vector bounds
$|F(z,Q)-F(z,R)|$ by $\|Q^{1/2}-R^{1/2}\|_F$, uniformly in $z$,
so $C_p$ extends continuously to singular covariances.
For a segment $\ell(t)=(1-t)\ell(Q)+t\ell(R)$ realized by positive definite centered
Gram matrices $Q(t)$, the identities
$d^TQ''(t)d=2(\ell_{ij}'(t))^2$ and
$d^TQ'(t)d=2\ell_{ij}(t)\ell_{ij}'(t)$ together with
\eqref{B:eq:width-hessian} show $(C_p(Q(t)))''\le0$. Thus
\begin{equation}\label{B:eq:width-global}
 C_p(R)\le \sum_{i<j} A_{ij}(Q,p)\,\ell_{ij}(R)
\end{equation}
for $Q$ positive definite on $E$ whenever the segment is realizable in its relative interior.
The segment from $Q=P$ to every positive semidefinite $R$ has this
property because the pairwise distance matrix $\ell(R)$ is of negative type, since
$\sqrt{x}=(2\sqrt{\pi})^{-1}\int_0^\infty (1-e^{-tx})t^{-3/2}\,dt$
and $\exp(-t\ell_{ij}(R)^2)$ is a positive semidefinite Gaussian kernel.
Thus the centered Gram matrix for $\ell(t)$ is
$(1-t)^2P+t^2R-\sqrt2\,t(1-t)P[\ell_{ij}(R)]P$, positive definite on
$E$ for $0\le t<1$. The singular endpoint follows by continuity.

\subparagraph*{A quantitative consequence at equal masses.}
Let $p_i=1/k$, $n=k-1$, $\mu=\mathbb E\max_{i\le k}G_i$ for independent
standard normals and $R=P+H\succeq0$, $H\mathbf1=0$,
$\operatorname{tr}H=0$. Define $h_{ij}=(H_{ii}+H_{jj})/2-H_{ij}$,
$m=\binom{k}{2}$ and $b=\max_{i<j}h_{ij}$. Symmetry and
\eqref{B:eq:width-global} at $Q=P$ give
\[
 \frac{C_p(R)}{\mu}\le\frac1m\sum_{i<j}\sqrt{1+h_{ij}}
 =1-\frac1{2m}\sum_{i<j}\frac{h_{ij}^2}{(1+\sqrt{1+h_{ij}})^2}
 \le 1-\frac{\|H\|_F^2+(k/2)\sum_i H_{ii}^2}
                  {2kn(1+\sqrt{1+b})^2}.
\]
Here $\sum_{i<j} h_{ij}=0$ and
$2\sum_{i<j}h_{ij}^2=\|H\|_F^2+(k/2)\sum H_{ii}^2$, by direct expansion.

\subsubsection{A finite Gaussian maximum estimate near independent scores}\label{at:B:8}
\label{B:sec:quant-width}
Let $J=J^\top$, $J\mathbf1=0$, $\operatorname{tr}J=0$,
$u_i=J_{ii}$, $V=J-\operatorname{diag}(u)$, $s=\|V\|_F$, $q=\|u\|_2$.
For $51\le k\le91$ take a tuple $(h,d,b)$ in
\texttt{width\_cert.py}, with $h,d>0$, $h^2+d^2\le .34^2$ and
$0<b\le1$. Suppose $s\le h$ and $q\le d$. For $Y\sim N(0,I+J)$ put
$M=\EE\max_i(Y_i-bu_i)$ and, for $s>0$, put
$\rho_*=\sum_{i\ne j}(-V_{ij})_+^3/(hs^2)$.
Take $\rho_*=0$ if $s=0$. For $0<s\le h$, symmetry gives
$|V_{ij}|\le s/\sqrt2$, so $\rho_*\le s/(h\sqrt2)\le1/\sqrt2$.
The rational coefficients in the file satisfy
\begin{equation}\label{B:eq:width-certificate}
 \frac{2(\mu-M)}{\mu}
 \ \ge\ \frac{s^2}{n^2}(A+B\rho_*+C\rho_*^2)+\frac{q^2}{k}D_0.
\end{equation}
Since the verifier checks
$-B>\sqrt2 C\ge0$, $A+B/\sqrt2+C/2$ bounds the shape coefficient
from below.

\paragraph{Tilt and diagonal term}\label{at:B:8.1}
For $t\in\mathbb R$ put $\lambda(t)=\varphi(t)/\Phi(t)$,
$\lambda=\lambda(t)$ and $c=b-\lambda$.
For $|u|\le d$ put
\[
 r=1+u,\quad y=(t+c u)/\sqrt r,\quad x=\lambda\sqrt r,\quad
 g_u(a)=\frac{e^{xa-x^2/2}1_{\{a\le y+x\}}}{\Phi(y)}.
\]
Thus $g_u$ has integral one against standard Gaussian measure. Write
$r_i=1+u_i$, $y_i=y(u_i)$, and
$X_i=Y_i/\sqrt{r_i}$. Since $(I+J)\mathbf1=\mathbf1$ and
$\sum r_i=k$, exponential tilting by $\lambda\sum Y_i$ gives exactly
\[
 \mathbb P(Y_i-bu_i\le t\ \forall i)
  =\prod_i\Phi(y_i)\ \mathbb E\prod_i g_{u_i}(X_i).
\]
For $L(u)=\log\Phi(y)$,
\[
 y'=\frac{c\sqrt r-y/2}{r},\qquad
 y''=\frac{3y/4-c\sqrt r}{r^2},\qquad
 L''=\lambda(y)y''-\lambda(y)(\lambda(y)+y)(y')^2 .
\]
Let $a_-,a_+$ bound $L''$ from below and above over $[-d,d]$.
As $\sum u_i=0$, the ratio $F=\prod\Phi(y_i)/\Phi(t)^k$ satisfies
\[
 F-1\ge a_-q^2/2,\qquad
 f_-\colonequals e^{\min(a_-,0)d^2/2}\le F\le
 e^{\max(a_+,0)d^2/2}=:f_+ .
\]

\paragraph{Hermite coefficients and the remainder}\label{at:B:8.2}
For the probabilists' Hermite polynomials $\mathrm{He}_j$ define
\[
 m_j(u)=r^{-j/2}\int \mathrm{He}_j(a)g_u(a)\,d\gamma(a),\qquad
 H_j=r^{-j/2}\mathrm{He}_j(y+x).
\]
Integration by parts gives
$m_0=1$, $m_j=\lambda m_{j-1}-\lambda(y)H_{j-1}/\sqrt r$.
One has $H_0=1,\ H_1=(y+x)/\sqrt r$ and
$H_j=H_1H_{j-1}-(j-1)H_{j-2}/r$.
The first coefficient vanishes at $u=0$. We bound $|m_1(u)|\le M_1 |u|$
by enclosing the derivative
$\lambda(y)(\lambda(y)+y)y'/\sqrt r+\lambda(y)/(2r^{3/2})$.
For $j\ge2$ enclose $m_j$ between $l_j,v_j$ and write $M_j$ for an
upper bound on $|m_j|$. Finally,
$\|g_u\|_2^2=e^{x^2}\Phi(y-x)/\Phi(y)^2\le N_0$.

The standardized covariance of $X$ is $I+S$, where
$S_{ij}=V_{ij}/\sqrt{r_i r_j}$. Put $R=h/(1-d)<1$.
For the density of $X$ relative to the standard Gaussian, the squared
$L^2$ norms of its homogeneous chaoses of degree $2j$ have generating
series $\det(I-zS^2)^{-1/2}$ in the variable $z$.
Indeed smoothing by the Gaussian noise operator of correlation $v$
replaces $S$ by $v^2S$, and a Gaussian integral gives the identity at
$z=v^4$. Odd degrees vanish. Expanding the log determinant and using
$\operatorname{tr}(S^{2j})\le\|S\|_F^{2j}$ bounds its coefficients by
those of $(1-z\|S\|_F^2)^{-1/2}$.
Consequently when degrees above $2N$ are omitted, $N\ge4$, the absolute
error in $\mathbb E\prod_i g_{u_i}(X_i)$ is at most
\begin{equation}\label{B:eq:quant-tail}
 s^2\sqrt{N_0^k-1}\,
 \frac{R^{N+1}}{h^2}
 \left(\frac{\binom{2N+2}{N+1}}{4^{N+1}(1-R^2)}\right)^{1/2}.
\end{equation}
This is Cauchy--Schwarz on the mean-zero components, using
$\|S\|_F\le(s/h)R$.

\paragraph{The finite pairing estimate}\label{at:B:8.3}
For $1\le j\le N$ use nonincreasing partitions
$\lambda=(\lambda_1,\ldots,\lambda_v)$ of $2j$ into parts at most
$j$, now denoting vertex degrees. Give vertex $a$ exactly
$\lambda_a$ distinct half-edges. The contribution is
\[
 \frac{1}{\prod_a\lambda_a!\prod_l c_l!}
 \sum_{\text{loopless pairings }\pi}
 \sum_{i_1,\ldots,i_v\ \mathrm{distinct}}
 \prod_a m_{\lambda_a}(u_{i_a})\prod_{ab\in\pi}V_{i_a i_b},
 \qquad c_l=\#\{a:\lambda_a=l\}.
\]
Indeed the generating function for Gaussian Hermite moments is
$\exp(\sum_{i<j} S_{ij} t_i t_j)$. Taking the corresponding coefficient
gives all loopless pairings, and the powers $r_i^{-1/2}$ from their edges
have already been absorbed into $m_{\lambda_a}$. The loopless count
follows by inclusion--exclusion. If
\[
 \prod_a\sum_{r=0}^{\lfloor\lambda_a/2\rfloor}
 \frac{(-1)^r\lambda_a!x^r}{2^r r!(\lambda_a-2r)!}
 =\sum_i b_i x^i ,
\]
the count is $\sum_i b_i(2j-2i)!/(2^{j-i}(j-i)!)$.

Except for the two-vertex terms below, put
$r=c_1$, $e=\max\{0,j-2(v-1),(j-c_1-2c_2)/3\}$.
Each pairing has absolute label sum at most
\begin{equation}\label{B:eq:paircharge}
 2^{-e/2}s^j q^r\prod_a M_{\lambda_a}.
\end{equation}
Take absolute values, drop distinctness and use arrays
$|V_{ij}|$ on edges and $|u_i|$ at leaves. Give edges weights
$w_e\in[0,1]$ and leaf factors weight one with total at each
vertex at least two. Successive H\"older in each independent label
bounds the sum by the product of $\ell_{2/w_e}$ edge norms and
$\ell_2$ leaf norms. Indeed at each vertex increase exponents as
needed for reciprocal sum one and use monotonicity of sequence
norms. This applies even to repeated arrays. Each edge norm is
at most $s\,2^{-(1-w_e)/2}$ by interpolation with $|V_{ij}|\le s/\sqrt2$.

Two choices of weights suffice. Delete edges while preserving degree
at least $\min(2,\lambda_a)$ at every vertex, taking weight one on
surviving edges and zero on deleted edges. A minimal such graph has
at most $2(v-1)$ edges, since every edge touches a vertex of degree
at most two. If all vertices have degree at most two the count is at
most $v$, and otherwise sum the degrees over the at most $v-1$
low-degree vertices. Alternatively take weight $2/3$ on edges
joining two vertices of degree at least three and weight one on
the others. This proves \eqref{B:eq:paircharge}. If $r\le1$, bound
$s^j q^r$ by $s^2 h^{j-2}d^r$ (then $j\ge2$). If $r\ge2$, bound
it by $q^2 h^j d^{r-2}$.

For two vertices of degree $j$, the contribution is exactly
$\sum_{i\ne l} V_{il}^j m_j(u_i)m_j(u_l)/(2 j!)$.
For even $j\ge4$ bound the possible negative part by
\[
 \frac{s^2 h^{j-2}}{2^{j/2}j!}\,(-l_j v_j)_+.
\]
The degree-two interval is checked to be strictly negative.
When $j=2,4$ and the coefficient interval is of one sign, instead
retain a lower bound $P_j$ on $|m_j(u_i)m_j(u_l)|$ over
$u_i^2+u_l^2\le d^2$. These terms give respectively
$s^2 P_2/4$ and $s^2h^2\rho_*^2P_4/48$ by
$\sum V_{il}^4\ge s^2h^2\rho_*^2$. In the cubic case the corresponding
lower bound is
\[
 -\frac{s^2h}{12}
 \left(\rho_* P_3^++\frac{(-l_3v_3)_+}{\sqrt2}\right),
\]
with $P_3^+$ an upper bound on $|m_3(u_i)m_3(u_l)|$ over the same disk.
All odd orders above three are covered by \eqref{B:eq:paircharge}.

\paragraph{Integration and end intervals}\label{at:B:8.4}
To integrate $\mu-M$ over $7/20\le t\le10$, multiply each favorable
term above by $\Phi(t)^k f_-$ and each adverse term, including
\eqref{B:eq:quant-tail}, by $\Phi(t)^k f_+$. Add the diagonal term
$\Phi(t)^k a_- q^2/2$. In the refined version one may use in the
diagonal term the larger lower number
\[
 \overline a_-=\sum_{i=0}^{m-1}\frac{2m-2i-1}{m^2}
 \inf_{|u|\le d(i+1)/m} L''(u)
\]
or a directed lower bound for it. This follows by integrating the Taylor
remainder $u^2\int_0^1(1-v)L''(vu)\,dv$ in $m$ equal intervals.
The original $f_\pm$ are unchanged.

For the end intervals, let $P_J$ be the density of $Y-bu$ relative
to the independent standard Gaussian. Put
$A_1(x)=-b u\cdot x+x^TJx/2$ and $w=\|J\|_F$. By exchangeability,
$\int_{\{\max x_i\le t\}}A_1\,d\gamma=0$ because
$J\mathbf1=0$ and $\operatorname{tr}J=0$.
Completing the square and integrating $A_1$ under both laws gives
$\|P_J-1-A_1\|_2^2$ equal to
\[
 e^L-1-w^2/2-b^2q^2-b^2u^TJu,\quad
 L=-\tfrac12\log\det(I-J^2)+b^2u^T(I-J)^{-1}u.
\]
Here are the three tail bounds used in this and subsequent parts.
Each row specifies upper bounds $w_0,b_0$ on $w,b$ and constants
$c,C$ giving $0\le L\le cw^2$ and $\|P_J-1-A_1\|_2\le Cw^2$.
\[
\begin{array}{c|cc|cc|cc}
 k&w_0&b_0&c&C&t_-&t_+\\\hline
 51\text{--}91&.34&1&2.1&3&7/20&10\\
 92\text{--}10^6&.34&3&15&100&7/20&14\\
 16\text{--}50&.46&1&2.5&4&-2&10
\end{array}
\]
Indeed expansion of the determinant and inverse gives
$L\le w^2[1/(2(1-w_0^2))+b_0^2/(1-w_0)]$ and
\[
 L-w^2/2-b^2q^2-b^2u^TJu\le w^4
 \left(\frac1{4(1-w_0^2)}+\frac{b_0^2}{1-w_0}\right).
\]
Add $e^L-1-L\le w^4c^2e^{cw_0^2}/2$ to verify $C$.
By Cauchy--Schwarz on the lower event and the upper complement,
log concavity of $\Phi$ and $\ph(t_+)/\Phi(-t_+)\ge t_+$, the
integrated error is at most
\[
 C(s^2+q^2)\left(\frac{2\Phi(t_-)^{k/2+1}}{k\ph(t_-)}
                 +\frac{2\sqrt{k\Phi(-t_+)}}{t_+}\right).
\]

Use rational meshes and 128-bit outward intervals, with equal
numbers of $u$ boxes on either side of zero. For disk products
use magnitude bounds for each pair of absolute-coordinate boxes
whose lower endpoints have squared sum at most $d^2$. Use endpoint
probabilities in $t$ according to sign. For normalization check
positivity of the numerators throughout $0\le\rho_*\le1/\sqrt2$
before using the upper bound on $\mu$ from a left sum for
$t_-+\int_{t_-}^{t_+}(1-\Phi(t)^k)\,dt+k\ph(t_+)$.
Round lower coefficients down to multiples of $10^{-10}$.

\subsubsection{Diagonal interpolation with a prescribed mass vector}\label{at:B:9}
Let $H\mathbf1=0$, $\operatorname{tr}H=0$, $P+H\succeq0$.
Write $\delta=(H_{ii})_i$, $e=\|\delta\|$, $T=\operatorname{tr}H^2$,
$r=k/(k-2)$ and $D=ke^2/n^2$. Fix a positive mass vector $p$ with
$m=p-\mathbf1/k$ and $z=k\|m\|$. Set $\nu=\mathbb E[(\max_i G_i)^2]$ and
$a=(\nu-1)/\mu$. Choose $B_0>0$ such that
\[
 U=\exp(\sqrt2\,B_0ra+B_0^2/2),\qquad
 \frac zk < \frac{\mu B_0}{n U}.
\]
Define the diagonal component $J_0=rP\operatorname{diag}(\delta)P$.
It has diagonal $\delta$, squared Frobenius norm $re^2$, and is
orthogonal to $H-J_0$. Select $0\le\sigma\le1$, $0<\tau\le1$
and put $g=\tau+(1-\tau)\sigma$, $q_0=(1-\tau)/\tau$. Require
\[
 \sigma r e<1,\qquad ge\le d,\qquad
 s^2=\tau^2(T-re^2)+(r-1)g^2e^2\le h^2.
\]
Apply \eqref{B:eq:width-certificate} with $J=\tau H+(1-\tau)\sigma J_0$,
which has diagonal $g\delta$ and off-diagonal squared norm $s^2$.
Put $K=A+B\rho_*+C\rho_*^2$.
For any $W\ge0$ such that $\mu\sqrt W\le C_p(P+H)$ we then have
\begin{align}
 2(1-\sqrt W)&\ge \tau K\,T/n^2+\beta D-\ell e z-\epsilon z^2,
 \label{B:eq:mass-width}\\
 \beta&=\frac{n^2}{k}\left[
 \frac{D_0 g^2}{\tau k}-\frac{\tau Kr}{n^2}
 -\frac{q_0\sigma^2 r U}{n(1+\sqrt{1-\sigma r e})^2}\right],
 \notag\\
 \ell&=\frac{|2 b g-(1-\tau)\sigma r a|+
              (1-\tau)\sigma r \sqrt{2} B_0}{\tau \mu k},
 \qquad
 \epsilon=\frac{q_0 n U}{\mu^2k^2}.\notag
\end{align}
A lower bound for $K$ can always be substituted in both terms together
since $T-re^2\ge0$. In the centroid application with
$H=nBB^T/\|B\|_F^2-P$ and $W=n\|B\|_F^2/\mu^2$, the required
support inequality follows by using the score matrix
$\sqrt n\, B/\|B\|_F$.

\subparagraph*{Price bounds at the regular covariance.}
For centered $\theta$ define
$L(\theta)=\sum_{i<j}w_{ij}(\theta)d_{ij}d_{ij}^T$ with
\[
 w_{ij}(\theta)=\int\varphi(t-\theta_i)\varphi(t-\theta_j)
       \prod_{l\ne i,j}\Phi(t-\theta_l)\,dt.
\]
Then $L(0)=(\mu/n)P$, and
$D\log w_{ij}(0)[\theta]=ra(\theta_i+\theta_j)$.
Indeed the mean tie height at zero is $a$, as follows by integrating
$t\varphi(t)^2\Phi(t)^{k-2}$ by parts or by evaluating
$\nu-1=kn\int t\varphi^2\Phi^{k-2}$. Each of the two distinguished
price derivatives is $a$, and common translation invariance gives the
remaining derivatives $-2a/(k-2)$. The function $w_{ij}$ is log-concave
by Pr\'ekopa's theorem. Gaussian translation on the tie region and Jensen's
inequality give the opposite estimate
\[
 ra(\theta_i+\theta_j)-\|\theta\|^2/2
 \le\log(w_{ij}(\theta)/w_{ij}(0))
 \le ra(\theta_i+\theta_j).
\]
Thus throughout $\|\theta\|\le B_0$ one has
$\mu P/(nU)\preceq L(\theta)\preceq\mu UP/n$.
The price derivative in each radial direction at the boundary of this
ball exceeds $\|m\|$, after subtracting the uniform probabilities.
Consequently the price $\theta$ for $p$ lies inside it. Integrating the
price Hessian along the segment gives
$C_p(P)\ge\mu-nU\|m\|^2/(2\mu)$.

Writing $L=L(\theta)$, we also have
\[
 \left|\sum_i\delta_i L_{ii}-a\delta\cdot m\right|
 \le \sqrt2 B_0 e\|m\|.
\]
To prove this, compare $\theta$ to its image under the transposition
of $i,j$. Along the joining line the derivative of the winning mass
of $i$ in direction $e_i-e_j$ is a positive combination of $w_{il}$,
$l\ne i$. Since $L_{ii}=\mathbb E[G_i\ind_{\{i\text{ wins}\}}]$,
its derivative is the same combination with each weight
multiplied by the conditional mean of $t-\theta_i$ on that tie.
For the current prices this mean differs from $a$ by at most
$\max_l\theta_l-\min_l\theta_l\le\sqrt2 B_0$.
Indeed increasing any of the prices shifts the tie-height density
upwards in monotone likelihood ratio order, by log-concavity of both
$\varphi$ and $\Phi$. Comparison to two constant price vectors proves
the claim. Integrating yields
$|(L_{ii}-L_{jj})-a(m_i-m_j)|\le\sqrt2 B_0|m_i-m_j|$.
Squaring and summing over pairs, then applying Cauchy--Schwarz on $E$,
gives the displayed estimate.

\subparagraph*{Interpolation.}
Testing the score matrix $(P+\sigma J_0)^{1/2}$ on the regular-covariance
winning partition of masses $p$ gives
\[
 C_p(P+\sigma J_0)\ge
 \operatorname{tr}\big((P+\sigma J_0)^{1/2} L\big)
 \ge C_p(P)+\frac{\sigma r}2\sum_i\delta_i L_{ii}
 -\frac{\sigma^2 r e^2\mu U}{2n(1+\sqrt{1-\sigma r e})^2}.
\]
Here the centroid matrix of that partition is $L$ by integration by parts.
The second inequality applies
$\sqrt{1+y}=1+y/2-y^2/(2(1+\sqrt{1+y})^2)$ to each eigenvalue perturbation.
Finally, concavity gives
\[
 \tau C_p(P+H)+(1-\tau)C_p(P+\sigma J_0)
 \le C_p(P+J)\le M+b g\,\delta\cdot m.
\]
The last inequality uses the trial prices $-bg\delta$.
Substituting the bounds above and dropping the nonnegative contribution
$K(r-1)g^2 e^2/(\tau n^2)$ proves \eqref{B:eq:mass-width}.

\Needspace{10\baselineskip}
\subsubsection{Part III. The exact comparison from 51 to 91}
\subsubsection{Higher Hermite degrees in the comparison with a simplex}\label{at:B:10}
\label{B:sec:highscore}

Let $51\le k\le91$, $r=1/(k-1)$ and let $w$ maximize $k$
independent standard Gaussian scores $X_i$. Centered scores $y=X-\bar X\mathbf1$
are equivalent here. Adding back an independent common normal of
variance $1/k$ preserves cells, gaps and Hermite energies. For
any simplex-valued $f$, put $C_i=1_{\{i=w\}}$, $h=f-C$,
$\Delta=\sum_i f_i\,(X_w-X_i)$ and
$\delta=\EE\Delta$. We show, with $P_d$ the projection to Hermite
degree $d$ in all variables including any independent auxiliaries,
\begin{equation}\label{B:eq:highs}
 2\sum_{d\ge3}(-r)^{d-3} h\cdot P_d C\le .56\Delta
\end{equation}
pointwise for $\|y\|^2\le3(k-1)$, $\max_j |y_j|\le7.5$.
The projected indicators are invariant under common shifts.

\subparagraph*{Finite polynomial for the signed term.}
For $i\ne w$ fix the indices in $F=C_i-C_w$. It suffices to bound
$A(x)=2\sum_{d\ge3}(-r)^{d-3}P_dF(x)/(x_w-x_i)$ by $.56$ when
$x_w>x_i$, then multiply by $f_i\,(x_w-x_i)$ and sum. At ties the
numerator vanishes by antisymmetry. For $y=x-\bar x\mathbf1$ put $u=y_w$, $v=y_i$ and
$p_m=\sum_j y_j^m$, so $p_1=0$.
For $\lambda=\ph/\Phi$, $\tau=z/\sqrt{1-z^2}$, conditioning on the winning
score after subtracting the common shift gives
\[
 T_zF(x)=\int_{\mathbb R}
  \big[\lambda(a-\tau v)-\lambda(a-\tau u)\big]
  \prod_{\ell=1}^k \Phi(a-\tau y_\ell)\,da.
\]
Its $z^d$ coefficient is $P_d F(x)$ by Mehler's formula.
Termwise differentiation is valid near zero since each unfactored
integrand has a Gaussian density times $k-1$ cdfs, with derivatives
bounded for fixed $x$ by a polynomial in $|a|$ times $e^{-a^2/4}$.

For $b\ge1$ put $H_b=\sum_{\ell=0}^{b-1}u^\ell v^{b-1-\ell}$.  In
the expansion in $-\tau$, the difference of the two $\lambda$ terms
contributes $-(u-v)H_b\lambda^{(b)}(a)/b!$ at degree $b$.
The logarithm of the product contributes $k\log\Phi(a)$ at degree
zero and $p_m\lambda^{(m-1)}(a)/m!$ at degree $m\ge1$.  For a
nondecreasing tuple $\pi$ of integers at least two, let $|\pi|$
denote its sum, and $n_m$ the multiplicity of $m$.  Include the empty
tuple.  Define
\[
 I_{b,\pi}=\frac{\displaystyle
  \int_{\mathbb R}\Phi(a)^k \lambda^{(b)}(a)
  \prod_{m\in\pi}\lambda^{(m-1)}(a)\,da}
 {b!\displaystyle\prod_{m\in\pi}m!\prod_{m\ge2} n_m!}.
\]
With $j=b+|\pi|$ in each term, the contribution to $A$ from
$3\le d\le N=10$ is exactly
\begin{equation}
 \label{B:eq:highpoly}
 \sum_{b,\pi:\,j\le N} 2I_{b,\pi} H_b\prod_{m\in\pi}p_m
 \sum_{\substack{l\ge0\\3\le j+2l\le N}}
 r^{j+2l-3}\frac{\prod_{a=0}^{l-1}(j+2a)}{2^l l!}.
\end{equation}
Indeed the inner factor uses $(1-z^2)^{-j/2}$ and
$-(-1)^j(-1)^{j+2l-3}=1$.

\subparagraph*{Uniform estimate above $N$.}
Mehler bounds the sum $K_m(x,x)$ of squared normalized degree-$m$
Hermites in $k$ variables by
$s^{-m}(1-s^2)^{-k/2}\exp(s\|x\|^2/(1+s))$, $0<s<1$.
Taking $s>|z|^2$ also proves local uniform convergence above.
Hermite differentiation gives
$\|\nabla P_d F\|_2^2=d\|P_dF\|_2^2\le2d/k$, so the pointwise
gradient norm is at most $\sqrt{2dK_{d-1}(x,x)/k}$.
Integrate from $x=y$ to the orthogonal projection on $x_i=x_w$,
distance $(u-v)/\sqrt2$, where $P_d F=0$. The segment stays in the
centered ball. With $s=N/(5k)$ and $\|y\|^2\le5k$ the tail of $A$
is bounded by
\begin{equation}
 \label{B:eq:hightail}
 E_k=
 \frac{2\sqrt{(N+1)/k}\ r^{N-2} s^{-N/2}
       (1-s^2)^{-k/4}\exp(5ks/(2+2s))}
      {1-1.1r/\sqrt{s}} .
\end{equation}
Here the ratio of successive estimates is at most
$1.1r/\sqrt{s}$ since $d\ge11$.

\subparagraph*{Reproducible verification of \eqref{B:eq:highs}.}
The script \texttt{cross.py} writes \texttt{cross.json} using
rational subdivisions and 272-bit Arb balls for all 41 integers.
First expand $\lambda^{(b)}$ as a polynomial in $a,\lambda$ using
$\lambda'=-a\lambda-\lambda^2$.  Every monomial $a^q\lambda^m$ in the
integrals has $1\le m$ and $m+q\le N+1$.  Its integral against
$\Phi^k$ is $U_{m,q}=\int a^q\varphi^m\Phi^{k-m}\,da$.  Integration
by parts gives
\[
 mU_{m,q}=(q-1)U_{m,q-2}+(k-m)U_{m+1,q-1}\qquad (q\ge1),
\]
omitting the first term if $q=1$.
For $U_{m,0}$ use 136-point Gauss--Legendre on each of the 30 unit
intervals in $[-15,15]$.  The Bernstein ellipse of parameter two over
such an interval has imaginary parts of modulus at most $3/8$.
On this ellipse $|\varphi|\le\varphi(0)\exp((3/8)^2/2)<1$, and by
vertical integration $|\Phi|\le1+(3/8)\varphi(0)\exp((3/8)^2/2)<6/5$.
Hence the integrand is bounded in modulus by $M_0=(6/5)^{91}$.
The Laurent estimate on the circle of radius two bounds the
rescaled Chebyshev coefficients by $2M_0\,2^{-j}$ for $j\ge1$.
Hence the uniform error past degree 271 is at most $4M_0\,2^{-272}$.
Positivity and exactness double this per unit interval. With the real
integrand bounded by $\ph$ on both tails, the total error is
$240M_0\,2^{-272}+2\varphi(15)/15<10^{-49}$ to each base integral.

For the range calculation put $M=15/2$.  By hypothesis,
$|y_j|\le M$.  Start with $(u,v)\in [0,M]\times[-M,M]$.
On a box $[a,b]\times[c,d]$ discard if $c>b$ or $a-d>18$, and
otherwise replace $d$ by $\min(b,d)$.  Let $W=\sum_{j\ne i,w}y_j^2$.
Use the enclosure
\[
 \frac{\max(0,a+c,-b-d)^2}{k-2}
 \le W\le 3(k-1)-a^2-\max(0,c,-d)^2 .
\]
The lower bound uses $\sum_{j\ne i,w}y_j=-u-v$.  The upper uses
$\sum y_j^2\le3(k-1)$.
Discard if the enclosure is empty.  Each remaining score lies between
$-e$ and $b$ where $e=\min(M,18-a)$, so use
\[
 p_j\in u^j+v^j+W
 \begin{cases}
  \{1\},& j=2,\\
  [-e^{j-2},b^{j-2}], & j\ge3\text{ odd},\\
  [0,\max(e,b)^{j-2}], & j\ge4\text{ even}.
 \end{cases}
\]
Compute $H_1=1$, $H_{j+1}=uH_j+v^j$.  Accept the box if the interval
evaluation of \eqref{B:eq:highpoly} plus \eqref{B:eq:hightail} is strictly
below $.56$.  Otherwise bisect a longer side at its midpoint, choosing
the second on ties.  The computation accepts 1,658 boxes, discards none,
and needs at most 10 bisections along any path.  The largest $E_k$ is
less than $0.00003615$.  This proves \eqref{B:eq:highs}.

\paragraph{A univariate bound for the first four Hermite moments}\label{at:B:10.1}
\label{B:sec:univariatefour}
Set
\[
 P(x)=\left(1,x,\frac{x^2-1}{\sqrt2},\frac{x^3-3x}{\sqrt6}\right),
 \qquad C=\frac{161}{100}.
\]
For any measurable $f\colon\mathbb R\to[0,1]$ and $c\in\mathbb R$ put
\[
 h(x)=f(x)-{\bf1}_{\{x>c\}},\qquad
 w=\int hP\,d\gamma,\qquad d=\|w\|,\qquad
 D=\int |x-c|\,|h|\,d\gamma=cw_0-w_1.
\]
The indices of $w$ start at zero. We claim that
\begin{equation}\label{B:eq:four-moment-bound}
 d^2\le C D,
\end{equation}
with equality only for $h=0$ almost everywhere. We give a computer-assisted proof.
The short exhaustive interval check is in \texttt{hermite\_root.py}.

\subparagraph*{Analytic bounds.}
We may assume $c\ge0$ by replacing $f(x)$ with $1-f(-x)$ and $c$ with $-c$.
Let
\[
 g(t)=\tfrac32+\tfrac32t-\tfrac12t^2+\tfrac16t^3,\qquad
 M(x)=g(x^2)\ph(x)=\|P(x)\|^2\ph(x).
\]
Then $g$ is increasing and $g'-g/2=-(t-3)(t^2-6t+3)/12$.
Consequently $M<0.67$ everywhere, $M(3.5)<0.22$ and $M$ is decreasing on
$[3.5,\infty)$. The script checks the numerical inequalities at the critical
points and the needed tail estimates by ball arithmetic.

Suppose $c\ge5$. Write $w^{(i)},D^{(i)}$ for the defining integrals restricted
respectively to $(-\infty,3.5)$, $[3.5,c]$ and $(c,\infty)$ for $i=1,2,3$.
By Bessel's inequality and $|h|^2\le|h|$ we have
$\|w^{(1)}\|^2\le(2/3)D^{(1)}$.
On the second interval $\|P(x)\|\ph(x)$ decreases, as follows by squaring.
Integrating first over ordered pairs gives
\[
 \|w^{(2)}\|^2
 \le 2\int_{3.5}^c |h(x)|\|P(x)\|
             \int_x^c\|P(y)\|\ph(y)\,dy\,d\gamma(x)
 \le 2\int_{3.5}^c |h(x)|(c-x)M(x)\,d\gamma(x)
 \le 0.44D^{(2)}.
\]
For $m=\int_c^\infty|h|\,d\gamma$, integration over $c\le y\le x$ gives
$m^2\le2\ph(c)D^{(3)}$. Since $\|P'(x)\|\le1.3x^2$ for $x\ge5$,
subtracting $P(c)$ under the integral and applying Cauchy--Schwarz gives
\[
 \|w^{(3)}\|\le
 \sqrt{D^{(3)}}\left(\sqrt{2M(5)}+
         1.3\left(\int_5^\infty x^5\,d\gamma(x)\right)^{1/2}\right)
 \le 0.13\sqrt{D^{(3)}}.
\]
Here $\int_5^\infty x^5\,d\gamma=(5^4+4\cdot5^2+8)\ph(5)$.
Thus $d^2\le(2/3+0.44+0.13^2)D$, which proves the strict bound for $D>0$
in this range.

\subparagraph*{Necessary conditions at a maximum.}
If the assertion fails, there is a global maximizer of $J=d^2-CD$ with $D>0$
and $J\ge0$. Indeed on $[-5,5]$ a maximum exists by weak compactness of
$\{0\le f\le1\}$ in $L^2(\gamma)$ and continuity of the four moments in
$f,c$. Outside that interval the preceding bounds apply. If the maximum is
zero one may use the nontrivial equality case assumed to exist.
After reflection $0\le c<5$, and $c$ is interior to the original domain.
Holding $f$ fixed, $dw/dc=\ph(c)P(c)$ and $dD/dc=w_0$, so
\begin{equation}\label{B:eq:stationary-c-4}
 2\ph(c)P(c)\cdot w=Cw_0.
\end{equation}
Write $w=w_0P(c)+R$. For $|x|\le6$ the difference quotient
$\|P(x)-P(c)\|/|x-c|$ is bounded by
$\sqrt{1+11^2/2+88^2/6}<37$. For $|x|>6$ one has $|x-c|\ge1$ and
$\|P(x)-P(c)\|^2\le4g(x^2)\le(2/3)x^6$. Thus
\[
 \|R\|\le37D+
 \sqrt D\left(\frac23\int_{|x|>6}x^6\,d\gamma(x)\right)^{1/2}
 \le37D+0.009\sqrt D.
\]
The last integral without the factor $2/3$ equals
$2[(6^5+5\cdot6^3+15\cdot6)\ph(6)+15\Phi(-6)]$.
From \eqref{B:eq:stationary-c-4} we get $\|w_0P(c)\|\le(1.34/C)d$.
Using $0<D\le d^2/C$ therefore forces
\begin{equation}\label{B:eq:stationary-d-4}
 d\ge(C-1.34-0.009\sqrt C)/37>0.006.
\end{equation}

The first variation in $f$ has density
\[
 Y(x)=2P(x)\cdot w+C(x-c)
\]
against $\gamma$. This polynomial cannot vanish identically. Otherwise any
admissible change in $f$ of nonzero integral would strictly increase $J$
by the squared norm of the moment change. Maximization gives
$f={\bf1}_{\{Y>0\}}$ almost everywhere. At a sign-changing root $r$ let
$\tau=+1$ for a rising change in $f$ and $-1$ for a falling change. Moving
this single threshold varies $w$ with derivative $-\tau\ph(r)P(r)$.
The corresponding first derivative of $J$ is $-\tau\ph(r)Y(r)$.
Taking a second derivative at the root yields
\begin{equation}\label{B:eq:stationary-root-4}
 Y(r)=0,\qquad \tau Y'(r)\ge 2M(r).
\end{equation}

\subparagraph*{Finite exclusion.}
Keep only sign changes in $[-8,8]$, at $r_1<\cdots<r_n$, $0\le n\le3$.
Let $\sigma$ denote the first orientation and $\tau_i=\sigma(-1)^{i-1}$.
With no changes take $\sigma=1$ for the constant zero and $-1$ for the constant
one on this interval. Set
\[
 F(t)=\int_t^\infty P\,d\gamma
 =\left(\Phi(-t),\ph(t),t\ph(t)/\sqrt2,(t^2-1)\ph(t)/\sqrt6\right).
\]
Extending the step function constantly on both outer rays gives
\[
 w=\tfrac{1-\sigma}{2}(1,0,0,0)+
      \sum_{i=1}^n\tau_i F(r_i)-F(c)+E,
 \qquad \|E\|\le\sqrt{2\Phi(-8)}<5\cdot10^{-8}
\]
by Bessel's inequality. In addition to the necessary conditions above, Rolle's
theorem requires a zero of $Y'$ between any two successive roots.
If $n=3$, put $u=\sqrt2w_2$ and $v=2w_3/\sqrt6$. Then $\sigma v>0$ and
comparison of coefficients in $Y(x)=v\prod_i(x-r_i)$ gives
\[
 u+v\sum_i r_i=0,\quad
 C+2w_1-v\left(3+\sum_{i<j}r_i r_j\right)=0,\quad
 -Cc+2w_0-u+v r_1r_2r_3=0.
\]

In \path{base/big/} run \texttt{python3 hermite\_root.py} with \texttt{python-flint}.
For each $n,\sigma$ the script starts with $[0,5]\times[-8,8]^n$.
It encloses each coordinate of $P,P',F$ on a given interval by the hull of
its endpoint values and the values at any of
$0,\pm1,\pm\sqrt3$ therein. These include every possible interior extremum
of a nonconstant coordinate, using $F'=-\ph P$. It encloses each error
coordinate independently in $[-5\cdot10^{-8},5\cdot10^{-8}]$.
A box is discarded if a necessary condition fails by interval arithmetic,
testing \eqref{B:eq:stationary-d-4} with the weaker lower bound $0.006$,
$d^2\ge CD$, \eqref{B:eq:stationary-c-4}, \eqref{B:eq:stationary-root-4},
Rolle's theorem and the cubic identities. The arithmetic uses Arb at
128-bit precision. All box endpoints and splits are rational.

Otherwise the script bisects one interval, prioritizing wider intervals near
zero. It tightens root lower bounds left to right and upper bounds right
to left by the ordering. A child with a nonpositive root interval width
after tightening cannot contain a strictly ordered tuple. Indeed any such
tuple in the original positive-width child could be perturbed slightly
into its interior while preserving strict order. The run terminates with
all boxes excluded. The counts of visited boxes are
\[
\begin{array}{c|rrrr}
 & n=0&n=1&n=2&n=3\\ \hline
 \sigma=1&793&65767&16601&8459\\
 \sigma=-1&7&2629&4021&9817
\end{array}
\]
for the recorded run. This rules out a nontrivial maximizer and completes
the proof of \eqref{B:eq:four-moment-bound}.

\paragraph{The large-coordinate and large-radius tails}\label{at:B:10.2}\label{B:sec:badtail}
For $50\le n=k-1\le90$, take $r=1/n$, $X$ standard Gaussian on
$H=\mathbf1^\perp$, $Y$ independent Gaussian auxiliary coordinates
and $C_i$ the cell where $X_i$ wins. For $M=7$ or $7.5$ take any
measurable $B\subseteq\{\max_i|X_i|>M\}\cup\{|X|^2>3n\}$.
Set $h_b=1_B(f-C)$ and $\Lambda_b=n^3\langle h_b,T_{-r}C\rangle$.
We claim
\begin{equation}\label{B:eq:badtail}
 n^3\|\mathbb E h_b\|^2+n^2\|P_1h_b\|_2^2
 \le n^3\sum_i\langle h_{b,i},T_r h_{b,i}\rangle
 \le \epsilon_M\Lambda_b,\qquad
 \epsilon_7=8\cdot10^{-6},\quad \epsilon_{7.5}=2\cdot10^{-6}.
\end{equation}
The first inequality follows by the Hermite expansion.

For $e=(i,j)$ with $i<j$, use $v=(e_i-e_j)/\sqrt2$ and decompose
$x=uv+z$ orthogonally. Define
\[
 q=1_B(1_{C_i}f_j-1_{C_j}f_i),\qquad
 G=T_{-r}(1_{C_j}-1_{C_i}).
\]
Then $|q|\le1$, $uq\ge0$, $h_b=\sum_e(e_j-e_i)q_e$,
and $\Lambda_b=n^3\sum_e\mathbb E[q_e G_e]$. The incidence matrix
multiplied by its transpose is $kI-\mathbf1\mathbf1^T$, so applying it
after $T_{\sqrt r}$ gives
$\sum_i\langle h_{b,i},T_rh_{b,i}\rangle\le k\sum_e\langle q_e,T_r q_e\rangle$.

\subparagraph*{Score estimate.}
Let $a=(n^2-1)^{-1/2}$ and $Z$ be standard Gaussian on $H$ with
$U=v\cdot Z$. Since the conditional winner is that of $Z-ax$,
reflection exchanging $i$ and $j$ gives
\[
 |G(x)|=2e^{-a^2|x|^2/2}\mathbb E[
 1_{C_i}(Z)\sinh(a|u|U)e^{-az\cdot Z}],\qquad uG(x)\ge0 .
\]
By symmetry and centering,
$d_0=\EE[U1_{C_i}]=\mu/(\sqrt2 n)$, since
$\EE[Z_i1_{C_i}]=\mu/k$ and each other coordinate contributes
$-\mu/(kn)$. For the Gaussian density ratio $w=U1_{C_i}/d_0$
and $m=\EE[wZ]$ we have
\[
 |m|^2/2\le \mathbb E[w\log w]\le\log\mathbb E w^2
 \le \log\big(\sqrt{3/k}/d_0^2\big)=J/2 .
\]
The first inequality follows from relative entropy against the
density $\exp(m\cdot Z-|m|^2/2)$, the second from Jensen, and the third
from Cauchy--Schwarz using $\mathbb E U^4=3$. With $\beta=1/500$, put
\[
 b=a^2/2+\beta,\qquad d=2ad_0 e^{-a^2 J/(4\beta)}.
\]
Using $\sinh s\ge s$ for $s\ge0$ and Jensen under $w$, we get
$|G(x)|\ge d|u|e^{-b|x|^2}$ by
$a|z|\sqrt J\le\beta|x|^2+a^2J/(4\beta)$.

\subparagraph*{A tilted measure.}
Write $\gamma_H$ for standard Gaussian measure on $H$ and put
\[
 K=(1-r^2)^{-n/2},\qquad g=\frac{r}{2(1+r)},\qquad
 t=2g+b,\qquad R=1-2t\in(0,1).
\]
The Mehler density on the active variables is at most
$K\exp(g(|x|^2+|x'|^2))$, by $2x\cdot x'\le |x|^2+|x'|^2$.
Conditioning on the two auxiliary inputs and applying Cauchy--Schwarz
to their joint law gives
\[
 \langle q,T_rq\rangle\le K\mathbb E_Y
   \left(\int |q(x,Y)|e^{g|x|^2}\,d\gamma_H(x)\right)^2 .
\]
At fixed $Y$, split this integral into $I_F$ on $|u|>1$ and $I_N$ on
$|u|\le1$. Write $D_F,D_N$ for the corresponding integrals of
$|q||u|e^{-b|x|^2}$. Let $P_F$ bound the integral of $1/|u|$ for
$x=Z/\sqrt R$ on the first region with a winner in $\{i,j\}$ and
either tail condition. Cauchy--Schwarz gives
$I_F^2\le D_F R^{-n/2}P_F$. On $|u|\le1$ fix $z$ and note
\[
 \left(\int_{|u|\le1}|q|\ph(u)\,du\right)^2
 \le 4\ph(0)\int_{|u|\le1}|q||u|\ph(u)\,du.
\]
Indeed packing mass at density $\ph(0)$ on a centered interval
minimizes its absolute first moment. Using $e^{(2g+b)u^2}\le e^t$
and Cauchy--Schwarz in $z$ gives
$I_N^2\le4\ph(0)e^tD_NR^{-(n-1)/2}P_N$.
Here $P_N$ bounds the probability that $z=W/\sqrt R$, $W$ standard
on $H\cap v^\perp$, admits $|u|\le1$ with either tail condition
and a winner in the pair. Write $\Phi_{\rm N}=\Phi$.

\subparagraph*{Bounds using the winning labels.}
Write $Q_j(s)=\Pr(\chi_j^2>s)$ and
\[
 p=2\Phi_{\rm N}(-M\sqrt{Rk/n}),\qquad
 L_m=\int\ph(s)\Phi_{\rm N}((s+1)/\sqrt2)^m\,ds .
\]
We may take
\begin{align*}
 P_F&=\big(1+1/3+\Phi_{\rm N}(-(M-3\sqrt2)\sqrt R)\big)p
                +(2/k)Q_n(3nR),\\
 P_N&=2\Phi_{\rm N}\big(-(M-1/\sqrt2)\sqrt{2Rk/(n-1)}\big)\\
    &\qquad +(n-1)(p/2)L_{n-2}+ Q_{n-1}((3n-1)R)L_{n-1}.
\end{align*}
For $P_F$, the radial event has conditional winning probability $2/k$.
For a coordinate $x_l<-M$, the winner is uniform among the remaining
$k-1$ labels by symmetry and the zero sum. Summing over $l$ gives
$(p/2)\sum_l(2-1_{l\in\{i,j\}})/(k-1)=p$.
For a positive extreme the winning coordinate, say $x_i$, exceeds $M$.
On $|u|\ge3$ the integrand is at most $1/3$. Otherwise
$x_j>M-3\sqrt2$, whose conditional probability given $x_i>M$ is at most
$\Phi_{\rm N}(-(M-3\sqrt2)\sqrt R)$ by negative conditional mean and
conditional variance at most $1/R$. The same bound with labels exchanged
gives the asserted sum.

For $P_N$, $A=W_i=W_j$ has variance $(n-1)/(2k)$.
An extreme among the pair forces $|A|\ge(M-1/\sqrt2)\sqrt R$,
and any positive extreme entails one among the pair. Winning
requires $W_l\le A+1/\sqrt2$ for all outside $l$, an event of
probability $L_{n-1}$ by averaging the tied pair of independent
normals and removing the common mean. Conditional on any
$W_l<-M\sqrt R$ (variance $n/k$), the remaining differences
have the analogous law on $k-1$ labels, since conditioning adds
a common shift. Thus use $L_{n-2}$ there. Finally the winning
comparison decreases along rays, so its intersection with
$|W|^2>(3n-1)R$ costs at most the product of the two probabilities
by independence of direction and radius.

Combining the two regions by Cauchy--Schwarz, using $R<1$ and
$d\mathbb E_Y[D_F+D_N]\le\mathbb E[qG]$, it suffices to verify
\[
 \frac{kK R^{-n/2}}{d}\big(P_F+4\ph(0)e^tP_N\big)<\epsilon_M .
\]
For each $n,M$, \texttt{bad.py} uses 160-bit balls and right sums
of step $1/256$. For $L_m$ weight the cdf power by Gaussian interval
masses on $[-8,8]$ and add both tails. For a lower bound on $\mu$
(hence on $d_0,d$), sum $1-\Phi(s)^k-\Phi(-s)^k$ over $[0,6]$,
using its nonnegative decrease and integral $\mu$ on the positive
ray. The $Q_j(s)$ are regularized upper incomplete gamma functions
with shape $j/2$ and argument $s/2$.

\paragraph{Truncation, the energy inequality and the polar frame}\label{at:B:10.3}
\label{B:sec:localenergy}
We give the argument once for $n=k-1\ge50$, $r=1/n$. In the notation
of Part I, with $u=\1/k$, $P=I-\1\1^T/k$, let $B_v$ have rows
$\EE[v_i(Z)Z^T]$ for the full Gaussian input $Z$, $p_v=\EE v$,
$E_d(v)=\|P_dv\|_2^2$. Put
\[
 \xi_v=1-\|B_v\|_F^2/F,\quad z_v=k\|p_v-u\|,\quad
 H_v=\frac{nB_vB_v^T}{\|B_v\|_F^2}-P,\quad
 e_v=\|\operatorname{diag}H_v\|,\quad T_v=\|H_v\|_F^2,
\]
using the last three only for $B_v\ne0$. Pad coordinates so
$B_f=(B_fB_f^T)^{1/2}Q$, $QQ^T=P$, and let $C$ choose the largest
coordinate of $X=QZ$. Here $\Delta(v)=S_{-r}(v)-S_{-r}(C)$.
Use the whole exceptional union from Section~\ref{B:sec:badtail},
with $M=7.5$ for $n\le90$ and $M=3.7\sqrt{\log k}$ thereafter.
Set
\[
 h_b=1_B(f-C),\qquad h_g=1_{B^c}(f-C),\qquad
 g=C+h_g,\qquad \delta_g=\mu-\langle B_g,Q\rangle_F .
\]
Thus $\delta_g$ is measured in the original frame.
In particular $\delta_g=\mathbb E\sum_i g_i(\max_j X_j-X_i)\ge0$.

For $n\le90$ integration of \eqref{B:eq:highs} gives
\begin{equation}\label{B:eq:local-linear}
 2\sum_{d\ge3}(-r)^{d-3}\langle h_g,P_d C\rangle\le .56\,\delta_g .
\end{equation}
We deduce
\begin{align}
 n^3\Delta(f)\ \ge{}&
 .999\,n^3\|p_g-u\|^2+n\mu^2\xi_g
       +n(E_2(g)-E_2(C))\notag\\
 &\hspace{12mm} -3.783\,\delta_g+\Lambda_b .
 \label{B:eq:localfinal}
\end{align}
In particular one may use $3.85$ in place of $3.783$.

\subparagraph*{Conditioning at a threshold.}
Restore the common mean to obtain independent scores $Y_i$
as in Section~\ref{B:sec:highscore}. Condition on all variables
except $Y_i$, so $C_i=1_{\{Y_i>c_i\}}$ with $c_i=\max_{j\ne i}Y_j$.
Put $D_i=\EE[|Y_i-c_i|\,|h_{g,i}|]$.
Then $\sum_iD_i\le2\delta_g$. The nonwinning labels contribute exactly
$\delta_g$, and the winning label pays its gap to the second largest
times the total mass sent to those labels, bounded by their contribution.
Using \eqref{B:eq:four-moment-bound} conditionally and then Bessel's
inequality in the other coordinates yields
\begin{equation}\label{B:eq:local-joint}
 \sum_{d=0}^3 E_d(h_g)\le 1.61\sum_i D_i\le 3.22\,\delta_g.
\end{equation}
Indeed the left side uses only moments of order at most three in $Y_i$
for label $i$.

For $0<s<1$ the noise energy in $Y_i$ alone bounds that in all
coordinates from above, by the Hermite expansion. In the univariate
energy drop pairs with arguments on opposite sides of the threshold,
where the product is nonpositive. On the same side, order the two
arguments by distance from $c_i$. Given the farther argument $x$,
the other lies in an interval of length $|x-c_i|$ with conditional
density at most $\ph(0)/\sqrt{1-s^2}$. Bound its factor in absolute
value by one. Integrating and doubling for the two orders proves
\[
 \sum_{d\ge0}s^d E_d(h_g)\le
 \frac{2\ph(0)}{\sqrt{1-s^2}}\sum_iD_i
 \le\frac{4\ph(0)}{\sqrt{1-s^2}}\delta_g .
\]
Thus with $s=\sqrt{5/6}$,
$\sum_{d\ge5}r^{d-3}E_d(h_g)
\le 4\ph(0)r^2\delta_g/(s^5\sqrt{1-s^2})\le6.17\delta_g/n^2$.

\subparagraph*{Collecting the terms.}
Let $L_k$ replace $.56$ in \eqref{B:eq:local-linear}, and suppose
$n^3\langle h_b,T_r h_b\rangle\le\epsilon\Lambda_b$,
$2n^2\epsilon\le1$. As $B_C=(\mu/n)Q$, the first three degrees in
$n^3\Delta(g)$ give
$n^3\|p_g-u\|^2+n\mu^2\xi_g+n(E_2(g)-E_2(C))$.
The rest is bounded below by
$-L_k\delta_g-E_3(h_g)+rE_4(h_g)-6.17\delta_g/n^2$.
Replacing $g$ by $f$ adds
\[
 2\Lambda_b+2n^3\langle h_g,T_{-r}h_b\rangle+
 n^3\langle h_b,T_{-r}h_b\rangle .
\]
The last term costs at most $\epsilon\Lambda_b$, and by Hermite
Cauchy--Schwarz the mixed term costs at most
$\Lambda_b/2+2\epsilon n^3\sum_{d\ge0}r^d E_d(h_g)$.
This leaves at least $\Lambda_b$ and the fraction $1-2\epsilon$
of the mass term. The positive quartic absorbs its own error.
Degrees one and two have cost coefficients at most one, so
together with the cubic they cost at most
$(1+2\epsilon)3.22\,\delta_g$ by \eqref{B:eq:local-joint}.
Alternatively a sharper bound $E_3(h_g)\le C_3(k)\delta_g$ gives
the cost $(C_3(k)+6.44n^2\epsilon)\delta_g$ for these degrees.

For $n\le90$, $\epsilon=2\cdot10^{-6}$ by \eqref{B:eq:badtail}.
Hence $.56+(1+2\epsilon)(3.22+6.17/n^2)<3.783$ proves
\eqref{B:eq:localfinal}.

\subparagraph*{Change of centroid parameters.}
For $50\le n\le90$ assume $T_f\le.65$ and $|\xi_f|\le.001$. Then
\begin{align*}
 |z_g-z_f|&<2\cdot10^{-9},&
 |\xi_g-\xi_f|&<5\cdot10^{-8},\\
 |e_g-e_f|&<2\cdot10^{-6},&
 |T_g-T_f|&<3\cdot10^{-6}.
\end{align*}
Indeed, the checks in \texttt{bad.py} give $\mu>2$ and
\[
 \pi_B=\Pr(B)\le 2k\Phi_{\rm N}(-7.5)+Q_n(3n)<1.3\cdot10^{-11}.
\]
We have $\|p_g-p_f\|\le\sqrt2\pi_B$ and
$\|B_g-B_f\|_F\le\sqrt2\,105^{1/8}\pi_B^{7/8}<10^{-9}$.
For the latter, test against any matrix $A$ of Frobenius norm one.
Then $\mathbb E\|AZ\|^8\le105$ by convexity applied to the fourth power
of a convex combination of squares of standard normals. Apply
H\"older using $\|h_b\|\le\sqrt2\,1_B$. Bessel gives
$\|B_f\|_F,\|B_g\|_F\le1$, and $\|B_f\|_F>.2$ by the lower bound on
$\mu$ and the assumption on $\xi_f$. These estimates imply the first
two bounds. Dividing each centroid matrix by its Frobenius norm gives
matrices at distance at most $2\|B_g-B_f\|_F/\|B_f\|_F<10^{-8}$,
hence $\|H_g-H_f\|_F<1.8\cdot10^{-6}$. This gives the last two bounds
using $\|H_f\|_F\le\sqrt{.65}$.

\subparagraph*{The polar correction.}
On $\mathbf1^\perp$ the least eigenvalue of $(B_fB_f^T)^{1/2}$ is
at least
\[
 \sigma=(\mu/n)\sqrt{.999(1-\sqrt{.65})}>.009 .
\]
For any $Q'$ with $Q'Q'^T=P$,
\[
 \langle B_f,Q'-Q\rangle_F=
 -\tfrac12\operatorname{tr}\big[(B_fB_f^T)^{1/2}
                (Q'-Q)(Q'-Q)^T\big]\le-\tfrac{\sigma}{2}\|Q'-Q\|_F^2 .
\]
Replacing $B_f$ by $B_g$ on the left adds at most
$\|B_g-B_f\|_F\|Q'-Q\|_F$. Optimize the resulting quadratic upper
bound and take $Q'$ to be a polar frame for $B_g$. By
\eqref{B:eq:badtail}, $n^2\|B_g-B_f\|_F^2\le2\cdot10^{-6}\Lambda_b$,
so
\[
 0\le\delta_g-\left(\mu-\operatorname{tr}\sqrt{B_gB_g^T}\right)
 \le\frac{\|B_g-B_f\|_F^2}{2\sigma}
 \le 5\cdot10^{-8}\Lambda_b .
\]

\subsubsection{Completing the comparison for every integer from 51 through 91}\label{at:B:11}
\label{B:sec:close}
Return to the notation of Part I, with $B$ the matrix of centroids and
$P=I-\mathbf1\mathbf1^T/k$.
Use $H=nBB^T/\|B\|_F^2-P$, $T=\|H\|_F^2$, $e=\|\operatorname{diag}H\|$,
$D=ke^2/n^2$ and $Y_0=2(1-\sqrt{1-\xi})$.
In this section $r=k/(k-2)$ is the factor in the diagonal interpolation,
and $U$ is its price bound with $B_0=.013$.
The ratio of centroid energy to the reference in \eqref{B:eq:mass-width}
is $W=1-\xi$. Indeed the actual assignment tested on the scores
$\sqrt n\,B X/\|B\|_F$ gives $\sqrt n\|B\|_F=\mu\sqrt{1-\xi}$.

\paragraph{Initial bounds on the masses and diagonal entries}\label{at:B:11.1}
Assume $S(f)\le S(C)$. Write $A,B_1,C_1,E$ for the final $a,b,c,E$
of \eqref{B:stage}, reading $C,T,L,B_\ell,B_p$ from the columns
\texttt{C,tail,L,disp,mass} of \texttt{slices.csv}. Thus
\begin{equation}\label{B:eq:basic-end}
 A\xi+B_1z^2-C_1 v\le E.
\end{equation}
We use the upper bounds $\bar v,\bar\xi,\bar z$ in
\texttt{endgame.csv}. Since $\sum_i\|b_i\|\le m$,
$\xi\ge-v$. Thus $|\xi|<.00047$, $z<.0249$, and $B\ne0$.
Subtracting the mean of the vector $(r_i^2)$ is an orthogonal projection,
so
\begin{equation}\label{B:eq:ed}
 e\le e_0(\bar v)\colonequals\frac{n\sqrt{\bar v}(2+\sqrt{k\bar v})}
                            {\sqrt k(1-\bar\xi)}<.36 .
\end{equation}
In fact $H_{ii}=(n/k)(r_i^2/(1-\xi)-1)$ and
$\|(r_i^2-1)_i\|\le (2+\sqrt{kv})\sqrt{kv}$.

\paragraph{Testing with rescaled directions}\label{at:B:11.2}
All numerical assertions from this point on are checked separately for
each $k$ in \texttt{finish.py} by 160-bit interval arithmetic.
The input rows for the width bounds have $b=1$ and we use
$K=A_{\rm width}+B_{\rm width}/\sqrt2+C_{\rm width}/2$.
Write $G$ for the diagonal coefficient $D_0$ of the same row.
The check $Z/k<\mu B_0/(nU)$ with $Z=.025$ covers both $f$ and
the truncated partition used later.

For $j=2$ and then $j=3$, let $V_0$ be the current upper bound on
$v$, initially $\bar v$. Write $u_i=b_i/\|b_i\|$ and
$t_i=1+j(r_i-1)$. The checker verifies $j\sqrt{kV_0}<.34$ at each
step, so $.66<t_i<1.34$.

In \eqref{B:width} take $b_i'=(m/k)t_i u_i$. The added squared
distance is $(j-1)^2v$ and $\sum_i t_i\le k$, so the bounds of
Section~\ref{B:sec:refinedbeta} apply. Since $w_i'=jw_i$, they give
$\xi+(j-1)^2v\ge.832j^2v-2\theta j\sqrt v\,z-3\cdot10^{-14}$,
where $\theta=na/(k\mu\sqrt k)$ uses the price parameter there.
Combine with \eqref{B:eq:basic-end} and minimize in $z$ to get
\[
 \left[j^2\left(.832-\theta^2 A/B_1\right)-(j-1)^2-C_1/A\right]v
 \le E/A+3\cdot10^{-14}.
\]
The coefficient of $v$ is positive both times. Update $V_0$ by
division at each step. After the second step \eqref{B:eq:ed} gives $e<.10$.

\paragraph{A common scalar comparison}\label{at:B:11.3}
We give the details allowing the three remaining checks to be implemented
without any subdivision of the geometric variables. For $|\xi|\le.001$
and $e\le e_*$, we have $r_i^2=(1-\xi)(1+kH_{ii}/n)$ and hence
\begin{equation}\label{B:eq:variance}
 v\le V(D+\xi^2),\qquad
 V=\frac{1.001^2}{(1+\sqrt{.999(1-ke_*/n)})^2}.
\end{equation}
Indeed, square $r_i-1=(r_i^2-1)/(1+r_i)$ and sum, using
$\operatorname{tr}H=0$. For $A_0,C_0>0$ with $2C_0 V<A_0$ we use
\[
 A_0\xi-C_0 v\ \ge\
 \min_{a'\in\{.999A_0,\,1.001 A_0\}}a'Y_0-C_0 V D .
\]
This follows from $\xi=Y_0-Y_0^2/4$, $|Y_0|<.001002$,
and $\xi^2\le(1.001)^2 Y_0^2$.

Use the original integration rule for $(.32,.05)$ and the refined
rule for $(.28,.13)$.
\[
\begin{array}{l|rrrrrr}
\text{range}&T_*& e_*&h&d&t&u\\ \hline
T_f\ge .50&.50&.10&.32&.05&.45&.10\\
.12\le T_g\le .51&.51&.101&.32&.05&.446&.09\\
0\le T_g\le .12&.12&.101&.28&.13&.76&.08
\end{array}
\]
In the first row set $x=\sqrt{T/T_*}$, and in the other rows set $x=1$.
Use $\tau=t/x$, $\sigma=u\tau/(1-\tau)$ in \eqref{B:eq:mass-width}.
At $x=1$ write $g_0=t(1+u)$ and $\sigma_0=ut/(1-t)$, and denote
the corresponding values of $\beta,\ell,\epsilon$ by
$\beta_0,\ell_0,\epsilon_0$, evaluating $\beta_0$ at $e=e_*$
so that it is a lower bound for all $e\le e_*$. The bounds on the input are verified by
\[
 0<\sigma_0<1,\quad \sigma_0 r e_*<1,\quad
 g_0 e_*<d,\qquad t^2 T_*+(r-1)g_0^2 e_*^2<h^2.
\]
For all these rows, when $x=1$,
\begin{align}
 A_0\xi+B_2z^2-C_0v
 &\ge\min_{a'}\left[\frac{a't K}{n^2}T+J(a')D\right],
 \label{B:eq:combine}\\
 J(a')&=a'\beta_0-C_0V-
 \frac{(a'\ell_0)^2 n^2}{4k(B_2-a'\epsilon_0)}.\notag
\end{align}
This is minimization in $z$ after inserting \eqref{B:eq:mass-width}.
All three rows pass $B_2>a'\epsilon_0$ and $J(a')>0$.

\subparagraph*{The first row.}
Take $(A_0,B_2,C_0)=(A,B_1,C_1)$. For $x\ge1$,
$g=g_0/x$, $\sigma\le \sigma_0$, $\ell=\ell_0$ and
$\epsilon=\epsilon_0+(x-1)\epsilon_0/(1-t)$.
Also $\beta\ge\beta_0/x$, since the negative term in $\beta$ involving
$\sigma^2(1-\tau)/\tau=u^2\tau/(1-\tau)$ decreases in absolute value
at least as fast as $1/x$.
The right side of \eqref{B:eq:mass-width} therefore exceeds or equals
its lower bound with $x=1,T=T_*$ and coefficient $\beta_0$ by at least
\[
 (x-1)\left(\frac{t K T_*}{n^2}
      -\frac{\beta_0 k e_*^2}{n^2}
      -\frac{\epsilon_0 Z^2}{1-t}\right).
\]
Here $\beta_0>0$, $1-1/x\le x-1$, and the bracket is positive.
But $a'tKT_*/n^2>E$ for each $a'$, contradicting
\eqref{B:eq:basic-end} by \eqref{B:eq:combine}. We conclude that $T_f<.50$.

\paragraph{The remaining two rows}\label{at:B:11.4}
Apply the truncation comparison \eqref{B:eq:localfinal}. From now on the
parameters without subscripts are those of $g$. Consequently
$T<.51$, $e<.101$, $|\xi|<.001$ and $z<.025$.
For $x_0=4.5$ on the middle row and $x_0=7.6$ on the last, write
$\psi(y)=(y-x_0)_+^2$. Since $y^2-\psi(y)$ has derivative at most
$2x_0$, the maximum comparison for the selected unit score of $g$ gives
\[
 \mathbb E Y^2-m_2\ge -x_0m(\xi+v)
   +\mathbb E\psi(Y)-\mathbb E\psi(Y_*).
\]
Here $Y_*$ is the winning score of the original regular unit directions
and $m_2=\mathbb E Y_*^2$. As before we may choose any $n$-plane
containing the new centroids for the identity \eqref{B:second}.
For $x_0=4.5$, a union bound gives
\[
 \lambda_2(\mathbb E\psi(Y)-\mathbb E\psi(Y_*))\ge
 -E_0,\qquad
 E_0=\lambda_2 k[(1+x_0^2)\Phi(-x_0)-x_0\ph(x_0)] .
\]

For $x_0=7.6$ use $E_0=0$. This requires a different estimate.
Let $u_i^*$ be the original unit simplex directions and let $u_i$ point
along the centroids of $g$. If $Y_*>x_0$, then $X_w>7.5$ in the
original centered coordinates, since $7.6>7.5\sqrt{k/n}$.
Thus $g=C$ there. Convexity of $\psi$ and symmetry at a winning vertex
give
\begin{align*}
 \mathbb E\psi(Y)-\mathbb E\psi(Y_*)
 &\ge \sum_i \left\langle\mathbb E[C_i\psi'(Y_*) Z],u_i-u_i^*\right\rangle\\
 &=-\frac{\mathbb E[Y_*(Y_*-x_0)_+]}{k}
                   \sum_i\|u_i-u_i^*\|^2 ,
\end{align*}
with $Z$ here denoting the full input. The first inequality uses
$\psi'(Y_*)=0$ below the threshold. The scalar factor is at most
$\Phi(-x_0)$ by summing the one-dimensional Gaussian expectations.
Normalizing the centroid rows and using \eqref{B:eq:local-joint} gives
\[
 \sum_i\|u_i-u_i^*\|^2\le4(k/m)^2\|B_g-B_C\|_F^2
 \le 4(k/m)^2(3.22)\delta_g .
\]
After multiplication by $\lambda_2$ this error is at most $.001\delta_g$.
In particular the estimate has no fixed error as $g$ approaches $C$.

In both rows the total debit proportional to $\delta_g$ is now at most
$3.86\delta_g$. Put $U_1=\|\sqrt{P+H}-P\|_F^2$. Using the polar correction
and $\operatorname{tr}(P+H)=n$ gives
\[
 \delta_g\le\mu\left(\frac{Y_0}2+
          \frac{\sqrt{1-\xi}}{2n} U_1\right)+5\cdot10^{-8}\Lambda_b,\qquad
 U_1\le\frac{T}{(1+\sqrt{1-\sqrt{T_*}})^2}.
\]
The last bound follows termwise on the eigenvalues from $\|H\|_{\rm op}\le\sqrt{T_*}$.

Set
\[
 C_0=\lambda_2 m x_0,\qquad A'=n\mu^2-C_0,\qquad
 A_0=A'-3.86\mu/2,
\]
\[
 B_2=.999 n^3/k^2,\qquad
 L_*=\frac{3.86\mu(1.001)}{2n(1+\sqrt{1-\sqrt{T_*}})^2}.
\]
The lower bound from \eqref{B:eq:localfinal} and \eqref{B:second} becomes
\[
 n^3\Delta(f)\ge A'\xi-(3.86\mu/2)Y_0+B_2z^2-C_0v
                   -L_*T-E_0+.99\Lambda_b.
\]
We may use \eqref{B:eq:combine} on the first four terms with the indicated
$A_0$. Indeed $A'<1.1 A_0$ and $2C_0V<A_0$. The same substitution
as in \eqref{B:eq:variance} now loses at most
$(1.1/4+1.001^2/2)A_0Y_0^2<.001 A_0|Y_0|$ when $Y_0\ne0$.
On the middle row the verifier obtains
$(a'tK/n^2-L_*)\cdot .12>E_0$ for both slopes. On the last it obtains
$a'tK/n^2>L_*$. Thus $T>0$ is impossible.

If $T=0$, then $D=0$. The positive mass coefficient $B_2-a'\epsilon_0$
forces $z=0$ by the same comparison before minimizing in $z$.
We also have $\Lambda_b=0$ and $Y_0\ge0$ by \eqref{B:eq:mass-width}.
Strict positivity of both slopes forces $Y_0=0$. The polar estimate now
gives $\delta_g=0$, hence $g=C$ by the almost sure uniqueness of the
winner. On the bad set, the score of every nontrivial transfer is
strictly positive off the null tie planes, so $\Lambda_b=0$ gives
$f=C$ there as well. This proves the assertion including equality.
\hfill$\square$

\Needspace{10\baselineskip}
\subsubsection{Part IV. Extension to one million labels}
Section~\ref{B:sec:bridge} uses the next estimates only through one
million. The mass and length calculations extend to four million.
\subsubsection{Control of masses and centroid lengths from 92 through four million}\label{at:B:12}
\label{B:sec:allentry}
We use the notation of Part I with the new range of \(k\).

\begin{lemma}\label{B:lem:allentry}
Let \(92\le k\le4000000\) and \(S(f)\le S_*\). Then
\begin{equation}\label{B:eq:allentry-controls}
 n^2 v<.244,\qquad nz/\mu<.373,\qquad
 -v\le\xi<.180/n^2,\qquad n^2\Delta/m<.212.
\end{equation}
Moreover there are positive \(A,B_1,C_1,E\) with
\begin{align}
 A\xi+B_1 z^2-C_1 v&\le E,\qquad .889\le A/(n\mu^2)\le 1,
 \label{B:eq:allentry-stage}\\
 B_1/n&\ge.977,\qquad C_1/A\le.156,\qquad E/F\le.128 .\nonumber
\end{align}
For \(1001\le k\le4000000\), the upper bounds on \(n^2v,nz/\mu,n^2\xi\)
can be replaced by \(.19,.365,.15\), respectively, and
\[
 A/(n\mu^2)\ge.94,\qquad B_1/n\ge.997,\qquad
 C_1/(n\mu^2)\le.06,\qquad E/F\le.126 .
\]
\end{lemma}

Run \texttt{sh verify.sh} in \path{base/above/entry/}.

\paragraph{Truncation, prices and scalar comparisons}\label{at:B:12.1}
In \eqref{B:width} take the actual rows and write $r=r_i$,
$\eta=r-1$, $\lambda=n/k$, $d=\lambda(r^2-1)$,
$\sigma=\sqrt{1+d}$, $P=P_i$. Since $P_i\le a_1r_i$ and
$\sum r_i\le k$, the lower tail costs at most
\begin{equation}\label{B:eq:allentry-lower}
 \frac2\mu\Phi(x_0)^k
 \left(\frac1{k\ph(x_0)}+a_1+V(x_0)/2\right).
\end{equation}

Whenever a stage of the proof gives
\(A\xi+B_1 z^2-C_1 v\le E\), and the width estimate has
\(\beta_i\ge\beta,\ |\theta_i|\le\theta\), put \(E'=E+A\epsilon_0\).
Cauchy--Schwarz and completion of squares give
\begin{equation}\label{B:eq:allentry-quads}
 v\le\frac{E'}{A\beta-C_1-A^2\theta^2/B_1},\qquad
 z^2\le\frac{E'}{B_1-A^2\theta^2/(A\beta-C_1)},\qquad
 \xi\le\frac{E+C_1v}{A}
\end{equation}
when the denominators are positive. Each such application below verifies
this condition. Use \(\max_i |r_i-1|\le\sqrt{kv}\) to restrict the
next application.

A preliminary entropy estimate gives \(r_i<6\). Indeed,
\(\ell_i\le p_i\sqrt{2\log(1/p_i)}\) by Jensen's inequality applied
to a Gaussian exponential against \(f_i/p_i\), with value zero
for \(p_i=0\). Writing \(g=2\log k\) and using
\(p_i^2\log(1/(kp_i))\le p_i/(ek)\) gives
\(w\le g(1/k+z^2/k^2)+2/(ek)\). Comparing the first two energies,
with the full odd and even remainders bounded by \(1/2\), gives
\[
 z^2\le\frac{kg+2k/e-k^2F+k^2/(2n)+k^2/(2n^2)}{n-g}.
\]
The scripts check \((1+z)\sqrt g/m<6\) with this bound. This
controls \(r_i\) by the entropy estimate, using monotonicity of
\(p\sqrt{2\log(1/p)}\) on \([0,1/k]\). On a block \(l\le k\le h\)
the coarser bound used is
\[
 z^2\le
 \frac{2\log h+2/e-\mu_l^2+.51}{1-(1+2\log h)/l},
\]
where \(\mu_l\) is the mean of the maximum of \(l\) independent normals.

\paragraph{The width calculation}\label{at:B:12.2}
The coefficients furnished by \texttt{verify\_broad.py} are as follows.
Each bound on \(\beta_i\) applies when all labels lie in the specified
interval of values of \(r\).
\[
\begin{array}{c|ccc|c}
 k&\multicolumn{3}{c|}{\text{lower bounds on }\beta_i}&
   \sqrt{k}\,|\theta_i|\text{ at most}\\
 92\text{--}1000&.25\ [0,6]&.35\ [.2,2]&.78\ [.8,1.2]&.86\\
 1001\text{--}4000000&.20\ [0,6]&.48\ [.4,2]&.80\ [.8,1.2]&1
\end{array}
\]
The prices are \(P=a_0d\) for \(r<.5\) and \(P=\lambda a_1\eta\)
for \(r\ge.5\). The output \texttt{broad.log} specifies the two
endpoints of the integer block, a flag for a separate narrow run,
then \(x_0,a_0,a_1\), the left and right endpoints for \(100r\),
and a certified lower bound. The narrow run is used only in the
last application for \(92\le k\le1000\).
The width error \(\epsilon_0\) uses \eqref{B:eq:allentry-lower} with
\(V(x_0)/2\) replaced by \(2\), plus \(10^{-12}\) for \(k\le1000\)
and \(10^{-23}\) for larger \(k\). In particular
\(\epsilon_0<10^{-5}/k^2\) for \(1001\le k\le4000000\).

Here are details of the verification. The common upper endpoint is
\(U=24\). For \(r<2\) the check \(t_i>12\) bounds the omitted union
cost by \(2\ph(12)/12^2\) per label. For \(r\ge2\) charge \(T_i\)
to \(\beta_i\). The stated additive errors cover the first costs and
the omitted linear tails since \(|P|<30\), \(|d|<36\),
\(\Phi^k q\le\ph\), \(V(x)\le x+1\) for \(x\ge24\).
For \(r<.5\) or \(r\ge2\) the integral of \(q(Vd/2-P)\) over
the whole line after weighting and normalization is
\[
 \frac{r^2-1-2P/\mu}{\eta^2}.
\]
Subtract \(2\Phi(x_0)^k(2|d|+|P|)/(\mu\eta^2)\) and \(10^{-20}\)
to cover its lower and upper truncations. The remaining terms
\(\Lambda(y)-\Lambda(V)\) with \(y=(V+P)/\sigma\) are integrated
directly. Both values are nonpositive, so the first uses an upper
weight and the subtracted term a lower weight.

For \(.5\le r<2\) apply \eqref{B:eq:widtaylor} and \eqref{B:eq:widlinear}
with \(a=a_1,\ \alpha=a_1/(r+1)\), so
\(\delta=\lambda(a_1-RV)/\sigma\) and \(R=(r+1)/(1+\sigma)\).
Bound the omitted lower part by \(2\Phi(x_0)^k/\mu\) times \(G\)
evaluated at \(V(x_0)\) with \(a_1=0\). For the upper part subtract
\(10^{-20}\) by the normal tail bound. As in Section~\ref{B:sec:refinedbeta},
round both arguments of \(\mathcal H\) down before evaluating the divided
difference and use monotonicity of \(\sigma,R\) in \(r\).

The \(x\)-mesh is \(1/100\) up to 5 and \(1/10\) thereafter. Each
panel uses endpoint values of the increasing functions \(V,\Lambda(V)\)
and \(\Phi\). For \(l\le k\le h\) the upper weight is the right
cdf raised to \(l\), and the lower weight is the left cdf raised to \(h\).
The lookup grid uses \(V(j/500)\) with \(-10000\le j\le8500\).
Each rounded argument is checked by an interval comparison, which
also proves positivity. The length panels have width at most \(.02\)
below \(1.5\), then \(.05,.1,.2\) up to \(2,3,6\), respectively.
The price parameters and mesh subdivisions can be chosen using floating
point because only the directed bounds on the resulting cover are used.
Monotonicity of \(\mu\) in \(k\) permits enclosing it between block
endpoint values, integrated as before over \([-14,14]\) with tail at
most \(2k\ph(14)<10^{-27}\).

\paragraph{A radial improvement of the slice bound}\label{at:B:12.3}\label{B:sec:radial}
For every \(k\) in this section we use a more precise form of
\eqref{B:charge}. Return to the conditional projections \(W,V_1,D\)
of \eqref{B:split}, and in this calculation let \(r=\|D\|\). When
completing squares retain the inner product with \(D\), obtaining
\begin{align*}
 \|V_1\|^2-\|W\|^2-n\|W-D\|^2
 &\le V_0\|V_1-tW+tnD/(n+1)\|^2-\frac{n}{n+1}r^2\\
 &\le V_0\left(v_1+R_0^2+\frac{2tn}{n+1}
               \langle V_1-tW,D\rangle\right)-\frac{n}{n+1}r^2 .
\end{align*}
This uses only \(t^2<n+1\). With \(B=\|X_{\rm span}\|^2\),
the quadratic entries of \(D\) give the exact identity
\[
 \langle V_1-tW,D\rangle=\frac{c_2}{n\sqrt2}
 \left(\EE[(Y-t)(Y^2-1)]-\EE[Y(B-n)]\right).
\]
Indeed \(D_i=-c_2[B-n-(x_i^2-1)]/(n\sqrt2)\) is independent of
\(x_i\), and the constant shift \(t\) multiplying \(B-n\)
integrates to zero on summing the labels.

By radial homogeneity $\EE[\widehat Y(B-n)]=\EE\widehat Y\ge m-\Delta$
for $\widehat Y=\max_i x_i$. For any cutoff $\gamma_0\ge2$, use
$0\le\widehat Y-Y\le2\sqrt B$ and $\EE(\widehat Y-Y)\le\Delta$ to get
\[
 \EE[Y(B-n)]\ge m-((\gamma_0-1)n+1)\Delta-T_{\rm rad},\qquad
 T_{\rm rad}=\frac{2n(n+2)}{\sqrt{\gamma_0 n}}\,3^{n/2+2}e^{-\gamma_0 n/3}.
\]
Indeed $2\EE[\sqrt B(B-\gamma_0 n)_+]
\le2\EE[B^2 e^{(B-\gamma_0 n)/3}]/\sqrt{\gamma_0 n}=T_{\rm rad}$.
Since $[(y-t)(y^2-1)]'\ge-1-t^2/3$, \eqref{B:sel} gives
\[
 \langle V_1-tW,D\rangle\le\frac{c_2}{n\sqrt2}(G_0+G_1\Delta),\quad
 G_0=m_3-2m-t(m_2-1)+T_{\rm rad},\quad
 G_1=(\gamma_0-1)n+2+t^2/3 .
\]
Here use $\gamma_0=3$, $J_r=2V_0tc_2/(\sqrt2(n+1))$. In
\eqref{B:charge} and \eqref{B:global} set $H=V_0$, use
$V_0(v_0+R_0^2)+J_rG_0$ for the completed square in $C$ before
subtracting $nr^2/(n+1)$, and increase $L$ by $J_rG_1$.
For $v_0$ use $\EE g_1(Y_*)-(m-t)^2/k$ or the earlier Jensen bound.

\paragraph{Exact integer checks from 92 through 1000}\label{at:B:12.4}
Keep the reference and tail formulas in \eqref{B:global} and use
\[
 \begin{array}{c|cccc}
 k&92\text{--}160&161\text{--}300&301\text{--}600&601\text{--}1000\\\hline
 t&2.10&2.30&2.55&2.75
 \end{array}
 \qquad s=t+.20,\qquad u=t+.35 .
\]
The fourth-degree threshold remains \(4.1\).
The program \texttt{verify\_slices.py} encloses the derivative
on \([-10,40]\) with mesh \(1/20\), splitting at \(0,t\).
For \(y\le-10\) the same negative tail estimate applies. For
\(y\ge40\) the positive tail test uses \(40\) in place of \(10\).
The integral truncation at \(\pm14\) still costs less than
\(10^{-27}\) per calculation by the same moment recursion with
\(1000\ph(x)\) and the envelope \(100(1+|x|^6)\).

There are three applications of \eqref{B:eq:allentry-quads}, using
successively \(\beta=.25,.35,.78\) and \(\theta=.86/\sqrt k\).
\begin{enumerate}
 \item Use the unrestricted stage of \eqref{B:stage} with the threshold
 \(h=\sqrt{2\log k}+.25\). This gives \(z<.12,\ kv<.64\) and
 a first upper bound on \(\Delta\).
 \item Apply \eqref{B:global} with \eqref{B:minus}, clipping at \(6\)
 instead of \(5\). Thus \(b_0=33/\sqrt6,\ d_0=2k\ph(6)/\sqrt6\)
 by the same pointwise estimate. This gives \(kv<.04\) and
 positivity of all axial cubic coefficients. Indeed, for \(a=.8m\)
 the tangent calculation reads
 \[
  k\sqrt6\,\EE h_3(x_i)f_i
  \ge(3a^2-3)m(1-\sqrt{kv})-2a^3(1+z)
   -k[(a^2+2)\ph(2a)-2a^3Q(2a)]>0.
 \]
 \item In \eqref{B:global} drop the vanishing negative-part cost.
 Use $A,B_1,C_1,E$ as in \eqref{B:eq:basic-end} and $\xi\ge-v$
 from $\Delta\ge0$ to conclude.
\end{enumerate}
The script \texttt{verify\_finish.py} uses the local \texttt{slices.csv},
expanding moment bounds by $10^{-12}$ on both sides for rounding.
In \texttt{finish.csv}, \texttt{ratio} bounds $E'/F$ above.
The next five entries enclose $A/(n\mu^2), B_1/n$ and bound $C_1/A$
above. The last four bound $n^2v,nz/\mu,n^2\xi,n^2\Delta/m$ above.

\paragraph{Block estimates from 1001 through four million}\label{at:B:12.5}
For the same $87$ width blocks take $b=Q^{-1}(1/k)$, $t=s=b$,
$u=b+.15$ and quartic cutoff $h_0=1.5b$. On each block $[l,h]$
use the endpoint quantiles and check $\mu_l>Q^{-1}(1/h)$. Thus
$3.09<b<5.1$ and $b\le\mu\le m\le b+1/b$. Indeed for $Z=M,Y_*$
the union bound and $kQ(b+x)\le e^{-bx}$ for $x\ge0$ give
$\EE(Z-b)_+^j\le j!/b^j$ for $j\ge1$.
Since \(Y_*\ge0\), this implies in particular
\(m_2\le b^2+2+2/b^2\) and \(m_3\le b^3+3b+6/b+6/b^3\).
The negative tail of \(M\) contributes at most
\(2^{1-k}\EE|Z_1|^j\) to its absolute \(j\)-th moment.
For \(j=2,\ldots,6\),
\[
 b^j/k\le .01,\ .03,\ .093,\ .29,\ .90,
\]
respectively. Indeed \(b^j Q(b)\) is decreasing for \(b^2>j\) by
the Mills inequality and the first quantile is below \(3.091\).

\subparagraph*{The unrestricted step.}
Apply the initial stage of \eqref{B:stage} with \(h=1.5b\), retaining
the notation \(A,B_1,C_1,E\) for its coefficients. The elementary bounds
\[
 b^2-1\le\lambda_2=\frac{n^2(m_2-1)}{k(n-1)}\le1.14 b^2,\qquad
 kQ(h)\le e^{-5b^2/8}
\]
give \(T_2=k\EE(Z_1-h)_+^2\le2e^{-5b^2/8}/h^2\). Consequently
\[
 .98\le \frac{A}{n\mu^2}\le1,\quad \frac{C_1}{n\mu^2}<.018,
 \quad \frac{B_1}n\ge.997,\quad E\le.505,\quad E'\le.506.
\]
Indeed \(C_1=h\lambda_2m,\ A=n\mu^2-F-C_1,\ B_1=n^3/k^2\), and
\(E\le1/2+1/(2n)+1/(2n^2)+\lambda_2 T_2\).
Use \(\theta=1/\sqrt k\) in \eqref{B:eq:allentry-quads}. The normalized
loss \(A^2\theta^2/(B_1 n\mu^2)\) is below \(.013\), since
\(\mu^2/k\le (b+1/b)^2/k<.0123\). First \(\beta=.20\)
gives \(kv<.36\). The resulting restriction permits \(\beta=.48\),
giving \(kv<.35^2\) and \(z<.025\). In particular \(r_i>.65\).
All axial cubic terms are positive. With \(a=.65b\), the same
tangent test gives
\[
 k\sqrt6\,\EE h_3(x_i) f_i
 \ge .95a^3-3a-k(a^2+2)\ph(2a)>0.
\]
Indeed \(.95a^3-3a>1\) and the last subtracted term is at most
\((a^2+2)(b+1/b)e^{-.345 b^2}<1\) by the lower Mills inequality
\(Q(b)\ge b\ph(b)/(1+b^2)\). The expression is decreasing for \(b\ge3.09\).

\subparagraph*{A positive integral bound on the slice constant.}
We use the notation \(r=\|D\|,\ d=\EE h_3(Y_*)/k,\ c_2,\lambda_2,
V_0,H,J,K,J_r,G_0,G_1\) of the slice comparison \eqref{B:charge}
again, with \(H=V_0\). Put \(w_0=bn/(n+1)\). The reference cubic
energy satisfies
\[
 A_3\ \ge\ kd^2+\frac{(m_3-2m)^2}{2k(n-1)}.
\]
For each simplex label, project onto the two orthogonal cubics
\(h_3(x_i)\) and \(x_i(R_X-h_2(x_i))\), the latter of squared norm
\(n-1\). Its inner products with the indicators sum to
\((2m-m_3)/\sqrt2\) by the radial integration identity. This proves
the bound. Setting \(j_0=(m_3-2m)/(m_2-1)\), we have
\(r^2=(m_2-1)^2/(2k(n-1))\). Thus
\begin{align*}
 &V_0 R_0^2+J_r(G_0-T_{\rm rad})-\frac n{n+1}r^2+kd^2-A_3\\
 &\quad\le r^2\left[V_0w_0^2+2V_0w_0(j_0-b)-\frac n{n+1}-j_0^2\right]\\
 &\quad\le r^2\left[V_0(V_0-1)b^2-\frac n{n+1}\right]\le0 .
\end{align*}
For the middle inequality complete the square in \(j_0\) and use
\(w_0\le b\). The last one follows from \(V_0\le1.011,\ b^4/k\le.093\).
Also \(kJ_r T_{\rm rad}<10^{-12}\), directly from
\(J_r=V_0 b\lambda_2/(kn)\) and \(T_{\rm rad}\le e^{-n/3}\) for
\(n\ge1000\). The independent mean decomposition yields
\[
 \EE Q(Y_*)=\EE Q\left(\sqrt{k/(k-2)}\,M\right)
 \le\frac1{k+1}+2^{-k}
\]
since \(\EE Q(M)=1/(k+1)\).
In the radial estimate for $v_0$ use the exact expectation and
drop the subtracted square. Omitting also the favorable $R_3^2$
term in \eqref{B:charge} gives
\begin{equation}\label{B:eq:allentry-slice}
 kC\le 1+10^{-9}+ kV_0\EE g_1(Y_*)+kJ\EE g_2(Y_*)
                  +\frac{1.12K}{3}\EE(Y_*-u)^6 .
\end{equation}

Each remaining expectation is of a nonnegative test. A density
upper bound for \(Y_*\) on \(y>0\) is
\begin{equation}\label{B:eq:allentry-density}
 k\ph(y)\Phi\left(\sqrt{k/(k-2)}\,y\right)^{k-1}.
\end{equation}
Conditioning on one simplex score $y$, the others have mean
$-y/n$, variance $1-1/n^2$ and negative mutual covariances.
Interpolating the standardized covariance to the identity can only
increase the probability that all lie below $y$. Indeed, for smooth
decreasing approximations of the indicators, Gaussian integration by
parts pairs nonnegative covariance increments with nonnegative
mixed partials of the product. Passage to the limit covers the
singular endpoint. Summing the product bounds over the winner
gives \eqref{B:eq:allentry-density}.

The script \texttt{verify\_high.py} integrates the tests against
\eqref{B:eq:allentry-density} on \([0,16]\) in panels of length \(.01\).
For a panel \([x,y]\) the density upper bound used is
\(h\ph(x)\Phi(\sqrt{l/(l-2)}\,y)^{l-1}\).
The test \(g_1\) is bounded above by
\[
 2(y-b)_+[\ph(y)-bQ(y)]_+ + (b-y)_+^3\ph(y)
\]
at any argument \(y\ge0\), by integrating \((b-v)\ph(v)\) over
\([y,b]\) when \(y<b\). The two other tests are evaluated directly.
A tail of \(10^{-20}\) is added per expectation, since for \(y\ge16\)
the tests are bounded by \(100y^6\) and the density by \(4000000\ph(y)\).
In particular this check gives \(R_6<1\), hence \(|R_3|<1\).

\subparagraph*{A bound on the fourth and higher terms.}
The quartic Gram matrix given earlier satisfies
\[
 G_4\succeq\operatorname{diag}(23k,2k^2,3k^2).
\]
Indeed the first entry is at least \(24k(1-5/k)>23.8k\),
its two off-diagonal entries are at most \(24k\) in absolute value,
and the lower block after the indicated subtraction dominates
\(1.9k^2 I\) by diagonal dominance. The Schur complement is positive
since \(2(24k)^2/(1.9k^2)<.8k\).
With \(\nu=\EE M^2,\ \omega=\EE M^4,\ \eta_4=\omega-6\nu+3\) and
\(D_4=b^4+16\), we have
\[
 0<\eta_4\le D_4,\qquad a_4=(k/n)^2\eta_4,\qquad
 A_4\le\frac{\eta_4^2}{23k}+\frac{4(b^2+3)^2}{k^2}.
\]
In fact \(\nu\ge\mu^2\ge b^2\) gives positivity by Jensen.
The positive-part bounds give
\(\omega\le b^4+4b^2+12+24/b^2+24/b^4+3\cdot2^{1-k}\)
and \(\nu\le b^2+2+2/b^2+2^{1-k}\), proving the upper bounds
using the Gram matrix. The formula for \(a_4\) follows by adding
the independent mean Gaussian to the winning centered coordinate.

Writing \(x=Z_1-h_0>0\) in the upper tail, the quartic tangent
remainder is \((6h_0^2-6)x^2+4h_0 x^3+x^4\). Consequently
\[
 T_4\le kQ(h_0)(12+24/h_0^2+24/h_0^4)
       \le14e^{-5b^2/8}.
\]
In the earlier bound \(T\) on the remainder this gives
\begin{equation}\label{B:eq:allentry-tail}
 kT\le\frac{k}{n}
 \left[\frac{D_4^2}{552k}+\frac{4(b^2+3)^2}{k^2}
 +\frac{14\cdot1.01D_4}{12k}e^{-5b^2/8}\right]+\frac1k .
\end{equation}
Here \(1/23-1/24=1/552\) and \(k/(2n^2)+k/(2n^3)\le1/k\).
The script checks that the sum of the upper bounds in
\eqref{B:eq:allentry-slice} and \eqref{B:eq:allentry-tail} divided by
\(\mu_l^2\) is below \(.126\) on each block. The file
\texttt{high.log} records the endpoints and upper bounds on this
ratio, \(R_6\) and \(k^2\epsilon_0\). Since \(kF\ge\mu_l^2\), this
suffices for \(E/F\le.126\).

\subparagraph*{A uniform derivative bound.}
Use the same selected test \(g\) as in \eqref{B:charge}. Set
\(D_0=2d/\sqrt6\). The moment estimates give
\[
 H\le1.011,\quad J\le.511,\quad K\le1.035,\quad
 0<D_0\le .47b^3/k,\quad b\le u\le 1.05b .
\]
Here \(m_3\ge m^3\) by nonnegativity. An admissible positive \(L_0\)
such that \(g'\ge-L_0\) is
\begin{align*}
 L_0={}&.8+2H\big[b+.4+.4(b+1)^2\big]
   +J\big[2b(1+b^2)+.4(b+1)^4\big]\\
 &+ D_0(3+3u^2)+\frac{2K}{k}(1.12u^3+1)u^2
   +2\lambda_2 u
   +\frac{8\lambda_2}{5}(2\lambda_2 k/5)^{1/4}.
\end{align*}
For verification, \(\ph(y)(|y|+b)^j\le .4(b+1)^j\) for \(j=2,4\),
as the maximum on the positive half-line occurs at \(y(y+b)=j\).
For \(g_1'\) the remaining adverse terms are bounded by
\(2(b+.4)\). In \(g_2'\) the contribution
\(2(y-b)\int_y^\infty (v-b)^2\,d\gamma(v)\)
is at least \(-2(b+(-y)_+)(1+b^2)\). For \(y<0\), linear terms
can be dropped together since
\[
 2\lambda_2>2J(1+b^2)+6uD_0 .
\]
For \(y\ge0\) the axial contribution \(2d h'(y)=D_0(3y^2-3)\)
is at least \(-3D_0\). The term from \(K\) in the derivative is then
\[
 \frac{2K}{k}(1.12 x^3-R_3)x^2,\qquad x=y-u.
\]
For $-u\le x\le0$ this is at least $-2K(1.12u^3+1)u^2/k$.
For $0\le x\le u$ it is at least $x^5/k-2K u^2/k$,
and for $x>u$ it is at least $x^5/k$ since $K\ge1$ and
$|R_3|<1$. Combining with $-2\lambda_2y$ and minimizing
$x^5/k-2\lambda_2x$ at $x=(2\lambda_2 k/5)^{1/4}$ on $x\ge0$
gives the last two terms of $L_0$.

The remaining terms in \(L\) satisfy
\[
 J_rG_1+\frac{2H(m-b)}k+\frac{2a_4 l_4}{24kn}
 \ \le\ 3b^3/k + 2H/(kb)+1.5 b^7/(kn).
\]
This follows from \(G_1=2n+2+b^2/3\), \(l_4\le13.5b^3\) and
\(a_4\le1.01(b^4+16)\). Inserting the moment and coefficient
bounds gives
\[
 L\le2.1 b^4+1.6 b^{5/2} k^{1/4},\qquad
 B_\ell\le 6b^4,\qquad B_p\le 4 b^6 .
\]
In the first inequality, divide all contributions except the last
term of \(L_0\) by \(b^4\), bound \(b^j/k\) as above and use
\(1/b\le1/3.09\). This gives a coefficient below \(2.019\).
The last term of \(L_0\) uses \(\lambda_2\le1.14 b^2\).
The scalar substitutions are checked in \texttt{verify\_bounds.py}.

\subparagraph*{Final substitution.}
Use $A,B_1,C_1,E$ from \eqref{B:eq:basic-end} with the upper bounds above.
We have \(Lm/(2n\mu^2)<.058\), by
\(b^3/k\le.03\) and \(b^{3/2}k^{-3/4}\le\sqrt{.03}/1001^{1/4}\).
Consequently \(A/(n\mu^2)\ge.94,\ B_1/n\ge.997\) and
\(C_1/(n\mu^2)\le.06\). The bound on \(\epsilon_0\) gives \(E'/F<.127\).
With \(\theta=1/\sqrt k\), we first apply
\eqref{B:eq:allentry-quads} with \(\beta=.48\). This gives
\[
 n^2v\le\frac{.127}{.94\cdot.48-.06-.013}<.35,
\]
so the same comparison is now available with \(\beta=.80\).
It gives
\[
 n^2v<.19,\qquad
 nz/\mu\le\sqrt{\frac{.127}{.997-.013/(.94\cdot.80-.06)}}<.365,
 \qquad n^2\xi<.15.
\]
The identity \(2\Delta/m=\xi+v\) and \(\Delta\ge0\) finish the proof
of Lemma~\ref{B:lem:allentry}.

\subsubsection{Uniform finite width estimates above 91 labels}\label{at:B:13}
\label{B:sec:highwidth}
In the notation of Section~\ref{B:sec:quant-width}, for each row of
the table below and every integer $k$ in its indicated range,
\begin{equation}\label{B:eq:highwidth}
  \frac{2(\mu-M)}{\mu}\ge K\,\frac{s^2}{n^2}+D_0\,\frac{q^2}{k}
  \quad\text{if}\quad s\le h,\quad q\le d .
\end{equation}
All rows have $d>.8/\sqrt n$. Equation~\eqref{B:eq:mass-width} applies
with these $K,D_0,b$, since $b\le1$ was needed only in the first
tail row of Section~\ref{B:sec:quant-width}.

\begin{center}\small
\begin{tabular}{r|rrrrrrr}
$k$ & $h$ & $d$ & $b$ & $N$ & $m_u$ & $K$ & $D_0$ \\ \hline
92--220 & .30 & .09 & 1.12 & 13 & 10 & 1.23 & .163\\
221--600 & .27 & .06 & 1.31 & 14 & 8 & 1.68 & .180\\
601--1900 & .25 & .04 & 1.48 & 15 & 6 & 2.11 & .186\\
1901--6500 & .23 & .025 & 1.67 & 16 & 5 & 2.62 & .199\\
6501--25000 & .22 & .012 & 1.86 & 17 & 4 & 3.14 & .208\\
25001--100000 & .20 & .01 & 2.02 & 18 & 3 & 3.55 & .210\\
100001--400000 & .185 & .01 & 2.16 & 19 & 3 & 3.93 & .209\\
400001--1000000 & .18 & .01 & 2.31 & 21 & 3 & 4.14 & .213\\
\end{tabular}
\end{center}

Keep the tilt, derivative enclosures, \eqref{B:eq:quant-tail},
integrated diagonal Taylor bound and pairing rules of
Section~\ref{B:sec:quant-width} with the following changes.
\subparagraph*{Two vertices.}
The two-vertex terms of orders $2,\ldots,10$ contribute
\[
 \frac14\sum_{i\ne l} V_{il}^2 P_{il}(V_{il}),\qquad
 P_{il}(v)=\sum_{j=2}^{10}\frac{2}{j!}m_j(u_i)m_j(u_l)v^{j-2}.
\]
The entry bound is $|V_{il}|\le h/\sqrt2$. For $v\ge0$, use
$m_2\le v_2<0$ and
\[
 P_{il}(v)\ge v_2^2-\sum_{j=3}^{10}
   \frac{2}{j!}(-l_jv_j)_+ (h/\sqrt2)^{j-2}.
\]
For $v\le0$, put $v=-xh/\sqrt2$ with $0\le x\le1$.
Factor from each coefficient the common positive factor
$\prod_{a\in\{i,l\}}\lambda(y_a)/\sqrt{r_a}$.
For each coordinate, the remaining moments
$\widehat m_j=m_j\sqrt r/\lambda(y)$ satisfy
\[
 \widehat m_1=\lambda\sqrt r/\lambda(y)-1,\qquad
 \widehat m_j=\lambda\widehat m_{j-1}-H_{j-1}.
\]
On each pair of $u$ intervals meeting the disk, bound the remaining
coefficients of $x^j$ below by $c_j$. Use the smallest Bernstein
coefficient $\min_{0\le r\le8}\sum_{j=0}^r c_j\binom rj/\binom8j$,
since the basis is nonnegative and sums to one. Restore the positive
factors by interval multiplication and minimize over signs and boxes.

\subparagraph*{Higher orders.}
For $11\le j\le N$ bound all sequences by \eqref{B:eq:paircharge},
even on two vertices. Put $\widetilde M_1=dM_1$ for leaves,
$\widetilde M_l=M_l$ otherwise. Use $s^j\le s^2h^{j-2}$ and
$2^{-e/2}\le2^{v-1-j/2}$. For a standard normal $Z$ define
\[
 \sum_{m\ge0} P_m(Z)t^m
 =\exp\left(2\sum_{l=1}^{N}
      \frac{\widetilde M_l}{l!}\mathrm{He}_l(Z)t^l\right).
\]
The expected Hermite product counts loopless pairings, so only
degrees $l\le j$ contribute at order $j$. The exponential supplies
$2^v/\prod_l c_l!$, giving the total bound
\[
 \frac{s^2}{2h^2}\sum_{j=11}^{N}(h/\sqrt2)^j\mathbb E P_{2j}(Z).
\]
Differentiation and the Hermite product identity give the recurrence
\[
 mP_m=2\sum_{l=1}^{\min(m,N)}
   \frac{l\widetilde M_l}{l!}\mathrm{He}_l P_{m-l},\qquad
 \mathrm{He}_l\mathrm{He}_q=\sum_{i=0}^{\min(l,q)}
    \binom li\binom qi i!\,\mathrm{He}_{q+l-2i}.
\]
All coefficients are nonnegative. Omit indices $q>2N-m$ at stage
$m$ since the remaining degrees cannot lower them to zero.

\subparagraph*{Integration and integer intervals.}
Use the second tail row of Section~\ref{B:sec:quant-width}
($C=100$), with $130,2160,280$ equal panels on $[7/20,1],[1,7],[7,14]$
respectively and $m_u$ intervals on each half of $[-d,d]$.

On a block $l\le k\le u$ use weights $\Phi(x_0)^u,\Phi(x_1)^l$
on $[x_0,x_1]$. For \eqref{B:eq:quant-tail} take an upper bound $p$
on $\Phi(x_1)$ capped at one. Then
$p^{2k}(N_0^k-1)\le\max((p^2N_0)^l,(p^2N_0)^u)-p^{2u}$.
Use $k=l$ in the lower tail and $k=u$ in the upper tail and
the upper sum for $\mu$. For positive integrated numerators use
$l-1,l$ in place of $n,k$ in the normalization. The 128-bit
Arb script \texttt{high\_width.py} rounds down in units of
$10^{-10}$. The script \texttt{check\_high.py} checks coverage
and rational bounds, and compares the recurrence against ordinary
monomial evaluation on two test sequences per order.

\subsubsection{Uniform estimates for the local comparison}\label{at:B:14}
Use the polar frame, $\Delta(f)$ and $P_d$ of Part III.
\paragraph{The signed linear term for \texorpdfstring{$k\ge92$}{92 labels and above}}\label{at:B:14.1}
\label{B:sec:uniformcross}

Let $n=k-1$, $r=1/n$, $M=3.7\sqrt{\log k}$. For $x\in\mathbf1^\perp$
with $\|x\|_\infty\le M$, $\|x\|^2\le3n$, and winner $w$, we prove
\begin{equation}\label{B:eq:uniformcross}
 2\sum_{d\ge3}(-r)^{d-3}P_d(C_i-C_w)(x)\le c_K(x_w-x_i)
 \qquad(k\ge K)
\end{equation}
for any $i$ and every pair in this table.
\[
\begin{array}{c|rrrrrrr}
 K&92&100&120&150&200&300&400\\
 c_K&.485&.46&.405&.35&.285&.215&.175\\ \hline
 K&500&700&1000&2000&5000&10000&50000\\
 c_K&.15&.117&.09&.054&.027&.0155&.0042
\end{array}
\]
As in Section~\ref{B:sec:highscore}, weight by $f_i$, sum and integrate
on the good set to obtain \eqref{B:eq:local-linear} with $L_k=c_K$.

\subparagraph*{A convexity bound.}
Set $\lambda=\ph/\Phi$, $V(t)=t+\lambda(t)$ and
$L=-\lambda'=\lambda V$. By Section~\ref{B:sec:separable},
$\lambda$ and $L$ decrease, $0<L<1$ and $\lambda$ is convex.

For $x_w>x_i$, set $u=x_w,\ v=x_i,\ h=(u+v)/2$ and
\[
 a=\frac{r}{\sqrt{1-r^2}},\qquad b=aM,\qquad
 H_a(t)=\prod_{j=1}^k\Phi(t+a x_j),\qquad
 D_a(s)=\int_{\mathbb R} H_a(t)L(t+s)\,dt.
\]
Integrating by parts gives $D_a(s)=\int H_a'(t)\lambda(t+s)\,dt$,
so $D_a$ is convex.  The boundary terms vanish since $\lambda$
has at most linear growth at $-\infty$ and tends to zero at $+\infty$.
Using the winning score integral of Section~\ref{B:sec:highscore}
at $z=-r$ gives
\begin{align*}
 \frac{T_{-r}(C_i-C_w)(x)}{u-v}
 &=\int_{\mathbb R} H_a(t)
        \frac{\lambda(t+a v)-\lambda(t+a u)}{u-v}\,dt\\
 &=a\int_0^1D_a\big(a(v+\theta(u-v))\big)\,d\theta
 \ \ge\ a D_a(ah).
\end{align*}
As $u\ge0$, one has $-M/2\le h\le M$.

Taylor's formula for $\log\Phi$ and $\sum x_j=0$ give
\[
 \log H_a(t)
 =k\log\Phi(t)-a^2\sum_j x_j^2
       \int_0^1(1-\theta)L(t+\theta a x_j)\,d\theta .
\]
For each integral use monotonicity of $L$ on the two half intervals
to bound it by $(3L(t-b/2)+L(t-b))/8$.  With
\[
 U_b(t)=L(t-b/2)\frac{3L(t-b/2)+L(t-b)}4 ,
\]
the inequalities $e^{-z}\ge1-z$ and $L(t+ah)\le L(t-b/2)$ give
\begin{equation}\label{B:eq:uniformcrossloss}
 \frac{T_{-r}(C_i-C_w)(x)}{u-v}
 \ge a D_0(ah)-\frac{a^3\|x\|^2}{2}\int_{\mathbb R}\Phi(t)^k U_b(t)\,dt.
\end{equation}

\subparagraph*{Cancellation of degrees one and two.}
Let $X_k$ be the maximum of $k$ independent standard normals and
$I=\mathbb E\lambda(X_k)$, $J=\mathbb E L(X_k)$.
Convexity gives $D_0(ah)\ge I-ahJ$.
Since $\lambda$ decreases and $V$ increases, their covariance is
nonpositive.  Integration by parts gives
$I=k\int\ph^2\Phi^{k-2}=\mathbb E X_k/n$.
Using the Gaussian exponential moment bound for the expected maximum
gives
\[
 J\le I\mathbb E V(X_k)
    =I\frac{k}{n}\mathbb E X_k
    \le I\frac{k}{n}\sqrt{2\log k}.
\]
Thus
\[
 a(I-ahJ)-r(I-rhJ)=(a-r)(I-(a+r)hJ)\ge0 ,
\]
since $(a+r)M(k/n)\sqrt{2\log k}<1$ at $k=92$ and decreases thereafter.
Indeed this expression is a constant times
$(1+(1-n^{-2})^{-1/2})(k/n)(\log k)/n$.

The terms of orders one and two in the exact quotient above are
$rI-r^2hJ$, since $\partial_a H_a|_{a=0}=0$ and $a=r+O(r^3)$.
The differentiation and Hermite identification were justified in
Section~\ref{B:sec:highscore}. Multiplying the remainder in
\eqref{B:eq:uniformcrossloss} by $-2n^3$ shows that the
left side of \eqref{B:eq:uniformcross} divided by the gap is at most
\[
 (na)^3\|x\|^2\int_{\mathbb R}\Phi^k U_b
 \le 3(na)^3\,\mathbb E G_b(X_k),
 \qquad G_b(t)=U_b(t)/\lambda(t),
\]
where we used the density $k\lambda(t)\Phi(t)^k$ of $X_k$ and $n/k<1$.
At a tie the left side of \eqref{B:eq:uniformcross} vanishes by antisymmetry.

\subparagraph*{One finite calculation for an infinite range.}
Fix a row entry $K$.  Both $na$ and $b=aM$ decrease as $k$ increases,
and $G_b$ increases as a function of $b$.  In the following calculation
take $n,a,b$ at $k=K$.  Construct a nonincreasing majorant $G^+$ of
$G_b$ on the whole real line.  Since $X_k\ge X_K$ under the natural
coupling, $3(na)^3\mathbb E G^+(X_K)$ then bounds the required ratio
for every $k\ge K$.

On $t<0$ use $G_b(t)\le1/\lambda(0)<2$.  For $t\ge10$, since
$b<.1$, $\lambda(t-b)\le2\ph(t-.1)$ and $V(t-b)\le t+1$,
\[
 G_b(t)\le4(t+1)^2 e^{.01}\ph(t-.2)<10^{-16}.
\]
The last bound uses monotonicity on the indicated ray and evaluation
at $10$.  On each interval $[l,q]$ of length $1/1024$ in $[0,10]$
use $U_b(l)/\lambda(q)$.  Replace each bound by the maximum of itself
and all bounds to its right, including the outer rays.  This gives
$G^+$ up to the irrelevant convention at endpoints.  The probability
of a panel under $X_K$ is $\Phi(q)^K-\Phi(l)^K$.  The script
\texttt{uniform\_cross.py} computes the resulting finite sum in 160-bit
Arb balls using \texttt{python-flint} 0.9.0.  It checks the strict
upper bounds in the table and writes \texttt{uniform\_cross.json}.

\paragraph{Uniform tail and energy bounds for \texorpdfstring{\(k\ge92\)}{92 labels and above}}\label{at:B:14.2}
\label{B:sec:uniform-bad}
In Section~\ref{B:sec:localenergy} take $n\ge91$, so
$M=3.7\sqrt{\log k}$. Put
\[
 \eta_n=\begin{cases}
 10^{-4}&91\le n<200,\\
 1.21\,k^{-1.845}&n\ge200 .
 \end{cases}
\]
Then $\eta_n\le10^{-4}$ and
\begin{equation}\label{B:eq:uniform-bad}
 n^3\|\mathbb E h_b\|^2+n^2\|P_1 h_b\|_2^2
 \le n^3\langle h_b,T_r h_b\rangle
 \le \frac{\eta_n}{n^2}\Lambda_b .
\end{equation}

\subparagraph*{Verification of the uniform tail bound.}
In the proof of \eqref{B:eq:badtail} take $\beta=1/(6n)$.
In the positive-extreme part of $P_F$ split at $|u|=4$ in place of
$3$, so
\[
 P_F=\big(1+1/4+\Phi_{\rm N}(-(M-4\sqrt2)\sqrt R)\big)p
       +(2/k)Q_n(3nR).
\]
All other formulas stay the same, including the definition of $P_N$.
In particular it suffices to prove
\[
 \frac{n^2 kK R^{-n/2}}d(P_F+4\ph(0)e^t P_N)\le\eta_n .
\]
For $91\le n<200$ the script \texttt{uniform\_bad.py} checks this
expression by the same directed estimates from \texttt{bad.py}. Its
largest upper bound is less than $9.791\cdot10^{-5}$.
The constants in the following analytic estimates are checked in the
same script. Observe $\mu\ge\mu_{92}>2.25$ by monotonicity and the
earlier integral lower estimate.

Suppose $n\ge200$. Since $R=1-2/(n+1)-1/(n^2-1)-1/(3n)$,
\[
 R\ge1-\frac7{3n}>.988,\quad
 K\le e^{n/(2(n^2-1))}<1.01,\quad R^{-n/2}\le e^{7/(6R)}<3.3 .
\]
From $d_0=\mu/(\sqrt2 n)$ we have $J\le3\log n$ and hence
\[
 \frac{a^2J}{4\beta}\le \frac{4.5\,n\log n}{n^2-1}<.12,\qquad
 d>2.5/n^2,\qquad 4\ph(0)e^t<1.7 .
\]
For the single-coordinate probability, the normal tail estimate gives
\[
 p\le\frac{2\ph(0)}{3.7\sqrt{R\log k}}
      \exp\!\left(\frac{7\cdot6.845\log k}{3n}\right)
      k^{-6.845}\le .15 k^{-6.845}.
\]
The first term in $P_N$ is at most
$\exp(-R(M-1/\sqrt2)^2)\le k^{-10}$, since
$R(3.7-1/\sqrt{2\log k})^2>10$.
For $j=n,n-1$, the radial terms have thresholds at least $2.9j$.
Exponential Markov gives
$Q_j(2.9j)\le\exp(-j(1.9-\log(2.9))/2)\le k^{-10}$.
All comparisons here follow at $n=200$ and improve with $n$ by
monotonicity of $\log(n+1)/(n-1)$, $\log(n+1)/n$ and $n\log n/(n^2-1)$.

The random variable $(Z+1)/\sqrt2$ for standard normal $Z$ has
density at most $\sqrt{2\exp(1)}\,\ph$. Indeed the ratio is
$\sqrt2\exp(1/2-(x-\sqrt2)^2/2)$. Thus
$L_j\le\sqrt{2\exp(1)}/(j+1)<2.34/(j+1)$ by integration of
$\ph\Phi_{\rm N}^j$. It follows that
\[
 P_F\le2p+k^{-10},\qquad
 P_N\le1.17p+2k^{-10}.
\]
Substituting these bounds gives
$2k^5(2p+k^{-10}+1.7(1.17p+2k^{-10}))\le1.21k^{-1.845}$
as an upper bound for the desired coefficient.

\subparagraph*{Uniform form of the energy inequality.}
In Section~\ref{B:sec:localenergy} use $\epsilon=\eta_n/n^2$,
$L_k$ from \eqref{B:eq:uniformcross} and the second cost bound for
degrees one to three, with $E_3(h_g)\le C_3(k)\delta_g$. We obtain
\begin{align}
 n^3\Delta(f)\ge{}&
 (1-2\eta_n/n^2)n^3\|p_g-u\|^2+n\mu^2\xi_g
       +n(E_2(g)-E_2(C))\notag\\
 &\hspace{15mm} -A_k\,\delta_g+\Lambda_b, \label{B:eq:uniform-energy}\\
 A_k={}&L_k+C_3(k)+6.44\eta_n+
                  \frac{6.17}{n^2}(1+2\eta_n/n^2). \notag
\end{align}
With $C_3(k)=3.22$, the first cost bound there replaces $6.44\eta_n$
by $6.44\eta_n/n^2$.
\subparagraph*{Perturbations and the polar frame.}
For $n\ge91$ we have
\[
 \pi_B\le
 \frac{2\ph(0)}{3.7\sqrt{\log k}}k^{-5.845}
       +e^{-n(2-\log3)/2}
 \le .11 k^{-5.8},
\]
since the second term is at most $k^{-9}$. Therefore the previous
eighth moment argument gives
\[
 \|p_g-p_f\|\le .16 k^{-5.8},\qquad
 \|B_g-B_f\|_F\le\sqrt2\,105^{1/8}\pi_B^{7/8}
        \le.37 k^{-5}.
\]
In particular $p_{g,i}\le p_{f,i}+.16 k^{-5.8}$. If $|\xi_f|\le.001$,
then $\|B_f\|_F\ge2/\sqrt n$. As before, division by the respective
Frobenius norms and subtraction give
\[
 \|H_g-H_f\|_F
 \le4n\|B_g-B_f\|_F/\|B_f\|_F\le.74 k^{-3.5}.
\]
Using $\|H_v\|_F\le n$ for $v=f,g$ by positivity and trace of $P+H_v$,
we obtain
\begin{align*}
 |z_g-z_f|&\le.16 k^{-4.8},&
 |\xi_g-\xi_f|&\le.2 k^{-4},\\
 |e_g-e_f|&\le.8 k^{-3.5},&
 |T_g-T_f|&\le1.6 k^{-2.5}.
\end{align*}

Finally set $\bar\delta_g=\mu-\operatorname{tr}\sqrt{B_gB_g^T}$.
For every $T_f$ the variational description of the nuclear norm gives
\[
 0\le\delta_g-\bar\delta_g
 \le2\sqrt n\,\|B_g-B_f\|_F\le .74\,k^{-4.5}.
\]
Indeed each of the two polar frames has Frobenius norm $\sqrt n$, and
$B_f$ has maximal pairing with the original frame. This estimate
allows an arbitrary singular $B_f$. If either $T_f\le.5$ or $T_g\le.5$,
then $T_f\le.51$ and the least singular value on $\mathbf1^\perp$ is
at least $\mu\sqrt{.999(1-\sqrt{.51})}/n>1/n$. Applying the quadratic
estimate from Section~\ref{B:sec:localenergy} and \eqref{B:eq:uniform-bad},
we obtain the bound without an additive error
\[
 0\le\delta_g-\bar\delta_g
 \le\tfrac n2\|B_g-B_f\|_F^2\le\frac{\eta_n}{2n^3}\Lambda_b .
\]

\subsubsection{Completing the interval from 92 to one million}\label{at:B:15}
\label{B:sec:bridge}
We use Section~\ref{B:sec:close}'s notation and the eight rows
of \eqref{B:eq:highwidth}. All bounds in this section hold separately
for every integer in the stated range. The short verification is
\texttt{bridge.py}, with inputs regenerated by the accompanying scripts.

\subparagraph*{Entry.}
Suppose $S(f)\le S(C)$. By the extended entry argument,
\[
 n^2 v_f<.244,\qquad -v_f\le\xi_f<.180/n^2,\qquad
 n z_f/\mu<.373 .
\]
By \eqref{B:eq:ed}, $e_f\le 1.02/\sqrt n$. Use the bad set of
Section~\ref{B:sec:uniform-bad} and $g$ as there. Consequently
\[
 |\xi_g|<.001,\qquad n z_g/\mu<.38,\qquad
 e_g\le 1.03/\sqrt n,\qquad |T_g-T_f|<.01 .
\]
We apply \eqref{B:eq:mass-width} with the corresponding $h,d,b,K,D_0$
from the table for each $k$. In that inequality use the price
radius $B_0=.5/n$ and write $U=\exp(\sqrt2 B_0 r a+B_0^2/2)$,
where $r=k/(k-2)$, $a=(\nu-1)/\mu$ and $\nu=\mathbb E(\max_i Z_i)^2$.
Writing $Z_0=.38$ we have $Z_0 U n/k<.5$, so the price condition
holds for both partitions.

\subparagraph*{Excluding large distortion.}
If $T_f\ge.35$, take $\sigma=0$, $\tau=h/\sqrt{T_f}$.
Then $\tau\le1$, $\tau e_f\le d$, $s\le h$, and the coefficient of
$D_f$ in \eqref{B:eq:mass-width} is $\tau P_0$, where
$P_0=D_0(n/k)^2-rK/k>0$. Put $Z=nz_f/\mu$.
After multiplication by $n^2$ the mixed term in this estimate is
$-2b(n/k)e_f Z$, and the last debit is at most $U Z^2/(\tau n)$.
Minimize the quadratic in $e_f$ to obtain
\[
 n^2Y_0(f)\ge\sqrt{T_f}
 \left[hK-\frac{Z_0^2}{h}\left(\frac{b^2}{kP_0}+\frac{U}{n}\right)\right].
\]
The right side at $T_f=.35$ exceeds $.188$, whereas
$n^2Y_0(f)<.181$ by the entry bound on $\xi_f$.
Thus $T_f<.35$ and $T_g<.36$.

\subparagraph*{Local comparison.}
All parameters below refer to $g$ unless otherwise indicated.
Apply \eqref{B:eq:uniform-energy} with $L_k=.485$, $C_3(k)=3.22$,
and use the comparison with $\psi$ in Section~\ref{B:sec:close},
now taking $x_0=3.8\sqrt{\log k}$. Indeed
$x_0>3.7\sqrt{k/n}\sqrt{\log k}$, so in the region in which
$\psi'(Y_*)\ne0$ we have $g=C$. Here
\[
 4\cdot3.22\lambda_2(k/m)^2\Phi(-x_0)
 \le 4\cdot3.22\cdot1.02 k^{-5.22}<.001
\]
by $\lambda_2=n(\nu-1)/(n-1)$ and the Gaussian Poincar\'e bound
$\nu-1\le\mu^2$. Thus we can use $3.72$ for the total coefficient
of $\delta_g$, including this cost. The polar comparison gives
\[
 \delta_g\le\mu\left(\frac{Y_0}2+
     \frac{1.001 T}{2n(1+\sqrt{1-\sqrt{.36}})^2}\right)
           +\frac{\eta_n}{2n^3}\Lambda_b .
\]
For brevity write $p_0=n/k$, $w=z/\mu$ and
\[
 c=\frac{\lambda_2 m x_0}{n\mu^2}=\frac{a x_0}{\sqrt{p_0}(n-1)},
 \qquad A=1-c-\frac{3.72}{2n\mu},\qquad
 R_*=\frac{3.72\cdot1.001}{2\mu(1+\sqrt{1-\sqrt{.36}})^2}.
\]
This yields
\[
 \frac{n^3\Delta(f)}{n\mu^2}\ge
 (1-c)\xi-\frac{3.72}{2n\mu}Y_0-cv+
 .999p_0^2 w^2-R_*\frac{T}{n^2}+\frac{.99\Lambda_b}{n\mu^2}.
\]
Use \eqref{B:eq:variance} with $e_*=1.03/\sqrt n$.
The checks $A>0$, $1-c<1.1 A$ and $2cV<A$ imply that the first
three terms on the right are at least
$\min_{J\in\{.999A,1.001A\}}J Y_0-cVD$ by the same argument
as in Section~\ref{B:sec:close}.

Set $t=1.65h$, $\tau=t$, $\sigma=.35$, $g_0=t+(1-t)\sigma$.
We check $0<t<1$, $\sigma r e_*<1$, $g_0e_*<d$ and
$t^2\cdot .36+(r-1)g_0^2e_*^2<h^2$.
Use \eqref{B:eq:mass-width}, with $\beta_*$ the lower bound on
$\beta$ obtained by taking $e=e_*$. Put
$q=(1-t)/t$, $\ell'=\mu k\ell$ and
$B'=.999p_0^2-JqU p_0/k$. For each of the two slopes the checks are
\[
 B'>0,\qquad
 J\beta_*-cV-\frac{J^2(\ell')^2 p_0^2}{4k B'}>0,\qquad
 JtK-R_*>0.
\]
Indeed minimizing $B'w^2-J\ell'e w/k$ in $w$ leaves precisely
the indicated debit on $D$. These inequalities force $T=0$ and
$\Lambda_b=0$, and then $z=Y_0=0$ as in Section~\ref{B:sec:close}.
It follows that $f=C$ almost everywhere in the chosen frame.

\subparagraph*{Reproduction.}
For $92\le k\le1000$ the checker uses the individual moment bounds
in \texttt{entry/slices.csv}, with $\nu-1=(m_2-1)n/k$.
Thereafter the checks are performed on consecutive integer intervals
starting at $l$ and ending at the smaller of $\lfloor1.03l\rfloor$
and the end of the current row of \eqref{B:eq:highwidth}.
Use $3\le\mu\le\sqrt{2\log k}$, by monotonicity from $k=1000$
and the exponential moment bound, and
$2\le\mu-1/\mu\le a\le\mu$ by Jensen and Gaussian Poincar\'e.
All signs are checked before decimal rounding.

\Needspace{10\baselineskip}
\subsubsection{Part V. The unbounded range}
\subsubsection{All integers at least one million}\label{at:B:16}
\label{B:sec:infinite}
Take $k\ge10^6$, $n=k-1$, $L=\log k$ and use the notation of
Section~\ref{B:sec:close}. All bounds here are analytic.
\paragraph{Mass entry without numerical integration}\label{at:B:16.1}
Exponential moments give $\mu\le\sqrt{2L}$. For $t=1.2\sqrt L$,
$k\Phi(-t)\ge kt\ph(t)/(1+t^2)>4$, by checking $k=10^6$ and
monotonicity of $e^{.28L}\sqrt L/(1+1.44L)$. The negative part of
the maximum has expectation at most $2^{1-k}\ph(0)$, so
$\mu\ge t(1-e^{-4})-2^{1-k}\ph(0)\ge1.17\sqrt L$.
Assume $S(f)\le S(C)$. The total odd Hermite energy of $f$ is at most
$1/2$. The simplex satisfies $n A_2=k(\nu-1)^2/(2(n-1))\le2.01 L^2$
where $\nu=\mathbb E[(\max_i Z_i)^2]$ and $\nu-1\le\mu^2$ by Gaussian
Poincar\'e. Dropping favorable degrees therefore gives
\begin{equation}\label{B:eq:entrylarge}
 \frac{n^3}{k^2}z_f^2+n\mu^2\xi_f\le2.01 L^2+1 .
\end{equation}

To control negative $\xi_f$, transfer the excess of each surplus cell
proportionally to its function, dividing among the deficient labels
in proportion to their deficits. At uniform masses the assignment
value at trace $n$ is at most $\mu$ by concavity at $P$. Testing with
the normalized centroid matrix therefore bounds the new squared
centroid norm by $F$.

By exponential moments $\|b_i\|\le p_i\sqrt{2\log(1/p_i)}$ (zero at
$p_i=0$). Thus a transfer from $i$ to $j$ moves centroid of length
at most $\sqrt{2L}$ per unit mass and
$\|b_i-b_j\|\le (2+z_f)\sqrt{2L}/k$ beforehand.
The transferred mass is at most $z_f/(2\sqrt k)$. Keeping only
the linear loss in squared norm gives
\[
 \|B_f\|_F^2-F\le\frac{2L(2+z_f)z_f}{k\sqrt k}.
\]
Together with \eqref{B:eq:entrylarge} this gives
\[
 z_f^2\le \frac{k}{n}\frac{2L(2+z_f)z_f}{\sqrt k}
              +\frac{k^2}{n^3}(2.01L^2+1).
\]
After division by $z_f^2$ the right side is less than one for
$z_f\ge.07$, as checked at $z_f=.07$, $k=10^6$, with the factors
decreasing thereafter. The same bounds give $|\xi_f|<.0003$.
Use the good partition $g$ and the estimates of Section~\ref{B:sec:uniform-bad}.
For its parameters we have $z<.071$, $|\xi|<.001$, and $r_i<1.30$
by the centroid bound and $p_{g,i}\le1.071/k$.

\paragraph{A width estimate for these masses}\label{at:B:16.2}
Take price radius $B_0=1.2z/\mu$ in the regular price argument.
Here $r=k/(k-2)$, $a=(\nu-1)/\mu\le\mu$, so
$\exp(\sqrt2\,raB_0+B_0^2/2)<1.14<1.2$.
Thus $\|\theta\|\le1.14z/\mu$ (zero if $z=0$) and
$1/1.14\le w_{ij}(\theta)/w_0\le1.14$, $w_0=w_{ij}(0)$.
Using $|\log(w_{ij}/w_0)|\le ra|\theta_i+\theta_j|+\|\theta\|^2/2$
and averaging over unordered pairs with $\theta$ centered gives
\[
 \overline{(w/w_0-1)^2}
 \le 1.14^2\left( 2r^2a^2
             \frac{2(k-2)}{kn}\|\theta\|^2+\frac{\|\theta\|^4}{2}\right)
 \le 7 z^2/k+1.2 z^4/\mu^4 .
\]
Set $h_{ij}=(H_{ii}+H_{jj})/2-H_{ij}$. We have
$-1\le h_{ij}\le 2(1.30)^2/.999-1<2.4$ by bounding the squared
edge length by twice the sum of the squared endpoint lengths.
Also $\bar h=0$, $\overline{h^2}=(T+ke^2/2)/(kn)$.
The perimeter comparison from $P$ gives
$\sqrt{1-\xi}\le\overline{(w/w_0)\sqrt{1+h}}$, with
$\overline{w/w_0}\le1$ by the zero-price test. In
$2\sqrt{1+h}=2+h-h^2/(1+\sqrt{1+h})^2$ the averaged quadratic
term has coefficient at least $1/(1.14(1+\sqrt{3.4})^2)>.108$.
Use $|\overline{(w/w_0-1)h}|\le.008\overline{h^2}
 +31.25\overline{(w/w_0-1)^2}$. Since $z<.071$ and
$\mu\ge1.17\sqrt L$, this gives
\begin{equation}\label{B:eq:largewidth}
 Y_0\ge .0999(T/n^2+D/2)-.02z^2/\mu^2 .
\end{equation}
Indeed $31.25(7\mu^2/k+1.2 z^2/\mu^2)<.02$ using $\mu^2\le2L$.

\paragraph{Cubic energy on a rare support}\label{at:B:16.3}
In the threshold argument of Section~\ref{B:sec:localenergy}
fix $i$ and write $x=Y_i$, $c=\max_{j\ne i}Y_j$, $h=h_{g,i}$,
$y$ for all remaining coordinates. Any unit test $P$ of pure degree
three expands as $\sum_{a=0}^3 h_a(x)P_a(y)$ with
$\sum_a\|P_a\|_2^2=1$. On each region below we bound the squared
pairing with $h$ by $c_jD_j$, where $D_j$ integrates $|h||x-c|$
there. We use Gaussian hypercontractivity
$\|P\|_q^2\le(q-1)^3\|P\|_2^2$ for degrees at most three and $q\ge2$.
\begin{enumerate}
\item On $c<4.15$ the conditional four-moment estimate
\eqref{B:eq:four-moment-bound} and Cauchy--Schwarz give
$c_1=1.61\sum_a\mathbb E[1_{\{c<4.15\}}P_a^2]$ as an admissible coefficient.
Mills' lower bound gives $\Phi(4.15)^n<7\cdot10^{-8}$. Gaussian
hypercontractivity $\|P_a\|_6^2\le5^3\|P_a\|_2^2$ and H\"older
therefore give $c_1<.0035$.
\item On $c\ge4.15$, $|x-c|\le.25$, put $p(x)=(h_a(x))_{a=0}^3$
and $M(x)=\|p(x)\|^2\ph(x)$. All components of $p$ are positive here.
Thus the squared norm of the conditional moment vector has a nonpositive
cross term between the two sides of $c$. On each side, order by
distance to $c$, taking $x$ farther and $x'$ nearer. The integrand
factor $\|p(x)\|\|p(x')\|\ph(x')$ is at most $M(3.9)<.099$ on the lower
side since both $M$ and $\|p\|\ph$ decrease on $[3.9,\infty)$.
On the upper side this factor is at most
$M(c)\|p(x)\|/\|p(c)\|\le .054(1+.25/4.15)^4<.099$,
by $M(4.15)<.054$ and the explicit polynomials
($h_a(t)/t^4$ decreases for $t\ge4.15$).
Bound $|h(x')|\le1$ and integrate $x'$ over length at most $|x-c|$,
doubling for the two orders. This bounds the squared conditional norm
by $.198$ times the conditional cost. Cauchy--Schwarz in the other
variables gives $c_2=.198$.
\item On $c\ge4.15$, $|x-c|>.25$, Cauchy--Schwarz gives the
coefficient $4\mathbb E[|h|P^2]$. Since $\mathbb E|h|\le 2.071/k$,
H\"older and $\|P\|_8^2\le7^3$ give $c_3\le4(2.071/k)^{3/4}7^3<.076$.
\end{enumerate}

Cauchy--Schwarz bounds the squared pairing by
$(\sum_j c_j)\sum_jD_j\le.278\sum_jD_j$. Maximizing in $P$ and
summing over labels gives $E_3(h_g)\le.556\delta_g$ by the bound
on $\sum_i D_i$ in Section~\ref{B:sec:localenergy}.
\paragraph{Closing the unbounded range}\label{at:B:16.4}
Apply \eqref{B:eq:uniform-energy} with \eqref{B:eq:uniformcross}, using
the row $K=50000$. With the preceding cubic estimate the total
coefficient of $\delta_g$ is less than $.57$. Use the tangent
argument of Section~\ref{B:sec:close} with $x_0=3.8\sqrt L$.
Here $x_0>3.7\sqrt{kL/n}$, so the same zero-error argument applies.
By $\lambda_2=n(\nu-1)/(n-1)\le2.01L$ and the Gaussian tail bound,
\[
 4\cdot3.22\lambda_2(k/m)^2\Phi(-x_0)<.001.
\]
Increase the total coefficient to $.60$. Writing
$C_0=\lambda_2 m x_0\le11L^2$, $A'=n\mu^2-C_0$, we get
\[
 n^3\Delta(f)\ge A'\xi-.30\mu Y_0+
        .99 n z^2-C_0v-.301\,\mu T/n+.99\Lambda_b-\mathcal E,
\]
where $\mathcal E=0$ for $T\le.5$, and $\mathcal E=k^{-4.5}$ otherwise.
Indeed $U_1\le T$ term by term with no rank assumption and the
polar corrections of Section~\ref{B:sec:uniform-bad} apply.

Use $v\le1.001^2(D+\xi^2)$ by squaring $r_i^2-1$ without
dividing by more than one. Since $C_0/(n\mu^2)<.00012$,
$|\xi|<.001$ and $\xi=Y_0-Y_0^2/4$,
\[
 A'\xi-.30\mu Y_0-C_0 v\ge
 \min_{a'\in\{.99,1.01\}}a'n\mu^2Y_0-1.003 C_0D .
\]
Inserting \eqref{B:eq:largewidth}, using $\mu\ge1.17\sqrt{\log(10^6)}>4.34$,
yields
\[
 n^3\Delta(f)\ge .028\,\mu^2 T/n+.04 n\mu^2 D+
                 .96 n z^2+.99\Lambda_b-\mathcal E .
\]
The first term exceeds the error for $T>.5$. Hence any competing
partition with $S(f)\le S(C)$ has $T=D=z=\Lambda_b=0$, and the width bound and positive
slopes again force $Y_0=0$. The equality argument in
Section~\ref{B:sec:close} completes the proof for $k\ge10^6$.

\Needspace{10\baselineskip}
\subsubsection{Part VI. The remaining finite range}
\newcommand{\MINLABEL}{16}
We finish Theorem~\ref{B:th:big} for \(\MINLABEL\le k\le50\).
All files in this part are under \texttt{mid}.
\subsubsection{Entry estimates at smaller integers}\label{at:B:17}
\label{B:sec:midentry}

Assume \(18\le k\le50\) and \(S(f)\le S_*\). As in Part I,
\(w_i=(r_i-1)/\sqrt k,\ z_i=kp_i-1\), so
\(\sum_i w_i^2=v,\ \sum_i z_i^2=z^2,\ 2\Delta/m=\xi+v\).
Run \texttt{sh verify.sh} in \path{base/mid/mid_entry/}.

\begin{lemma}\label{B:lem:midentry}
For each such \(k\), the columns \texttt{v,z,xi} of
\texttt{entry.csv} bound \(v,z,\xi\) from above. Simultaneously,
for each of the profiles \(0,1,2,3,4\) we have
\begin{equation}\label{B:eq:midentry}
 A\xi+Bz^2-Cv+2U\sum_i w_i z_i
 +\delta n\|\Pi_2 f-B^*\|^2\le E,
\end{equation}
where \(\delta=0\) in profiles \(0,1,2\), and \(\delta=.35\)
in profiles \(3,4\).
The columns \texttt{A,B,C,U,E} with the profile number appended
give the respective normalized coefficients
\[
 \frac A{n\mu^2},\quad\frac Bn,\quad\frac C{n\mu^2},
 \quad\frac U{n\mu},\quad\frac EF
\]
rounded up with error less than \(10^{-12}\). The same convention
applies to \texttt{mu,m2} for \(\mu,m_2\).
\end{lemma}

For arbitrary trial rows \(b'_i\) let \(r_i'=k\|b_i'\|/m\),
\(v'=\sum_i(r_i'-1)^2/k\). If \(\max_i |r_i'-1|\le j/100\),
where \(j=20,27,30,34,40,50\), the corresponding columns
\texttt{beta}, \texttt{theta}, \texttt{err} with suffix \(j\) give
\(\beta,\theta,\epsilon\) such that
\begin{equation}\label{B:eq:midentrydiag}
 1+\frac{\sum_i\|b_i'\|^2}{F}
 -\frac{2\sum_i\langle b_i,b_i'\rangle}{F}
 \ \ge\ \beta v'-2\theta\sqrt{v'}\,z-\epsilon.
\end{equation}
Equivalently, the left side is \(\xi+\sum_i\|b_i'-b_i\|^2/F\).

\subparagraph*{Prices and truncations.}
Use \eqref{B:width} with the actual rows, $\lambda=n/k$,
$\eta=r_i-1$ and $P_i=\lambda\max(a_1\eta,-a_0)$, $0<a_1<2a_0$.
Thus $P_i=\lambda a_1\eta$ for $r_i\ge.5$. Take $U=24$ and
charge the union bound to $\beta_i$ only for $r_i\ge2$. We obtain
\begin{align}
 \xi&\ge\sum_i(\beta_i w_i^2-2\theta_i w_i z_i)
                  -\epsilon_0-\epsilon_1 v,\label{B:eq:midwidth}\\
 \epsilon_0&=\frac{2\Phi(x_0)^k}{\mu k\ph(x_0)}+10^{-20},
 &\epsilon_1&=\lambda a_1\Phi(x_0)^k/\mu .\nonumber
\end{align}
Indeed, the omitted lower linear term has integrand
\(\Phi^k q\sum_i(P_i-Vd_i/2)\). Use
\[
 (-a_0-a_1\eta)_+\le \frac{a_1^2\eta^2}{4a_0},
 \qquad \sum_i\eta_i=-k(\xi+v)/2,\qquad \sum_i d_i=-n\xi.
\]
Thus \(\sum_i P_i\le -na_1\xi/2\).
For \(x\le x_0\) one has \(0<V(x)\le V(x_0)<a_1\) and
\(\xi\ge-v\), giving \(\sum_i(P_i-Vd_i/2)\le na_1v/2\).
Integrate this bound. The upper tail costs less than $10^{-20}$
as in Section~\ref{B:sec:allentry}, using $t_i>12$ for $r_i<2$,
$|P_i|<30$ and $|d_i|<36$.

For \eqref{B:eq:midentrydiag} take the trial rows in \eqref{B:width}.
Use $P_i\le a_1$, $V(x_0)<2$ in its lower tail, giving
\[
 \epsilon=\frac2\mu\Phi(x_0)^k
       \left(\frac1{k\ph(x_0)}+a_1+1\right)+10^{-20}.
\]
Use the minimum \(\beta_i\) over the specified interval.
Before Cauchy--Schwarz the mixed term is
\(-2\theta\sum_i (r_i'-1)z_i/\sqrt{k}\), with
\(\theta=\lambda a_1/(\mu\sqrt{k})\). The \texttt{theta} columns
bound this coefficient from above with error below \(10^{-12}\).

\subparagraph*{Details of the width calculation.}
The file \texttt{all.log} records, in order, the integer \(k\),
a level \(0,1,2\) for ranges \([0,6],[.5,1.5],[.66,1.34]\),
the choices \(x_0,a_0,a_1\), the endpoints of a panel in \(100r\),
and a certified lower bound on \(\beta_i\).
Apply the direct and Taylor rules of Section~\ref{B:sec:allentry}
on the same $r$ ranges, with $a=a_1$ for the Taylor rule.
In the direct rule the lower truncation of the linear integral now costs
$2\Phi(x_0)^k(V(x_0)|d_i|/2+|P_i|)/(\mu\eta^2)$. Both upper
linear truncations cost at most $10^{-20}$ per coefficient.
The script \texttt{width.py} uses the same directed endpoint and
lookup tests with $V(j/1200)$, $-60000\le j\le20400$.
The $r$ mesh is $.01$ below 2 and $.05$ thereafter. The $x$ mesh
is $1/200$, $1/300$ or $1/600$ to 5 and $1/10$ to 24.

\subparagraph*{A joint estimate for three conditional squares.}
Retain the notation \(W,V_1,U,D,e,Q_i,L_i,A'_i\) of \eqref{B:split}
within this paragraph, where \(U=P_1 L\).
Put \(N=(1-\delta)n\) and choose \(t>0,\ 2t^2<N\). Define
\[
 V_0=\frac{N+1}{N+1-t^2},\qquad J=\frac{N}{2(N-2t^2)},\qquad
 r_D=\|D\|,\qquad R_0=\frac{tNr_D}{N+1}.
\]
Use \(P_1 Q=0\) and \(R'_i=\int(x-t)^2 f_i(x)\,d\gamma(x)\).
Since \(R'_i\ge0\), the odd part has squared norm at most
\(\|R'_i\|^2/2\). Completing squares as in the slice argument gives
\begin{align*}
 \|P_1 A'\|^2-N\|U\|^2
   &\le J\|P_1 R'\|^2\le (J/2)\|R'\|^2,\\
 \|V_1\|^2-\|W\|^2-N\|W-D\|^2
   &\le V_0\|V_1-tW+tND/(N+1)\|^2-\frac{N}{N+1}r_D^2 .
\end{align*}
To bound \(\|P_3Q\|^2\) use
\(\|Q\|^2-1/k-\|W\|^2\). To bound \(\|V_1-tW\|^2\) use
\(\|L-tQ\|^2-(m-t)^2/k+2(m-t)\Delta/k\).
The combined kernel
\[
  1+V_0(x-t)(y-t)+(J/2)(x-t)^2(y-t)^2
\]
is nonnegative since \(2J>V_0^2\). On \(y<x\) we can therefore
replace \(f_i(x)f_i(y)\) by \(f_i(y)\) before doing the \(x\)-integral.
This gives the simultaneous bound
\begin{align*}
 \|Q\|^2+V_0\|L-tQ\|^2+(J/2)\|R'\|^2
 &\le\EE[2Q(Y)+V_0g_1(Y)+Jg_2(Y)],\\
 g_1(y)&=2(y-t)[\ph(y)-tQ(y)],\\
 g_2(y)&=(y-t)^2[(1+t^2)Q(y)+(y-2t)\ph(y)] .
\end{align*}
This retains mixed products of opposite signs in $g_1$.
For the cross term in the second square apply
Section~\ref{B:sec:radial} at $\gamma_0\ge2$. Only the prefactor changes,
since the underlying space still has dimension $n$. Thus the bound is
$J_r(G_0+G_1\Delta)$ with $J_r=2V_0tN c_2/((N+1)n\sqrt2)$,
using $G_0,G_1,T_{\rm rad}$ there.

\subparagraph*{Centering the cubic residual.}
Choose \(u>0,\ 3u^2<N,\ b\ge0,\ j>1,\ p_{\max}\ge \max_i p_i\).
Put
\begin{align*}
 R(y)&=y_+^3-3u y_+^2+b y_+,&
 h(y)&=\big(R(y)+3u y^2-(3+b)y\big)/\sqrt6,\\
 \bar R&=\EE R(Y_*),& R_6&=\EE(R(Y_*)-\bar R)^2,\qquad
 K=N/(N-3u^2).
\end{align*}
Since \(h\ge h_3\) with equality on the positive half-line,
\(a_i=\EE h_3(x_i)f_i\), \(\widetilde a_i=\EE h(x_i)f_i\)
satisfy \(a_i^2\le\widetilde a_i^2+(a_i^-)^2\).
With \(d=\EE h_3(Y_*)/k\) one has
\[
 \widetilde a_i-d
 =\sqrt3 u e_i+
 \frac{\EE[(R(x_i)-\bar R)f_i]-(3+b)\sqrt F w_i+
          (3u+\bar R)z_i/k}{\sqrt6}.
\]
Apply Cauchy--Schwarz with $p_{\max}$ to the centered residual.
For the negative part, the tangent at $h_->1$ has slope
$a_-=3(h_-^2-1)$ and intercept $-b_-=-2h_-^3$. Integrating the
negative part of $(x-h_-)^2(x+2h_-)$ gives
\[
 \sqrt6\,a_i\ge
 a_-\ell_i-b_-p_i-(h_-^2+2)\ph(2h_-)+b_-Q(2h_-).
\]
The right side is verified positive at $(\ell_i,p_i)=(m/k,1/k)$,
so $6(a_i^-)^2\le(a_-\sqrt F w_i-b_-z_i/k)^2$.

Complete the square in \(e\) at cost \(N\|e\|^2\), giving the
factor \(K\). Apply the two-term squared norm bound with weights
\(j,\ j/(j-1)\) to the centered residual and the remaining joint
linear expression in \(w_i,z_i\). Write
\[
 D_1=3+b,\qquad D_2=3u+\bar R,\qquad
 M_{ab}=\frac16\left(\frac{Kj}{j-1}D_a D_b+d_a d_b\right),
 \qquad (d_1,d_2)=(a_-,b_-).
\]
The resulting estimate is
\begin{align*}
 \sum_i a_i^2-N\|e\|^2
 &\le kd^2+2d(\EE h(Y)-kd)
       +\frac{Kj p_{\max}}6\EE(R(Y)-\bar R)^2\\
 &\quad+M_{11}Fv+M_{22}z^2/k^2
       -\frac{2M_{12}\sqrt F}k\sum_i w_i z_i .
\end{align*}

\subparagraph*{Coefficient formulas.}
Apply \eqref{B:sel} to the following test with \(g'\ge-L_0\).
\[
 g(y)=2Q(y)+V_0g_1(y)+Jg_2(y)+2d h(y)-\lambda_2 y^2
       +\frac{Kj p_{\max}}6(R(y)-\bar R)^2 .
\]
Use the earlier fourth and higher degree remainder \(T\) with
truncation \(h_0=4\). If \(a_4\le2T_4\), replace \(a_4\) by zero
throughout this remainder and its derivative charge, using only
\(E_4\ge0\). With \(v_0=\EE g_1(Y_*)-(m-t)^2/k\), put
\begin{align*}
 L&=L_0+\frac{2V_0(m-t)}{k}+J_rG_1+\frac{2a_4 l_4}{24kn},\\
 E&=2\EE Q(Y_*)-\frac1k+V_0(v_0+R_0^2)+J_rG_0
       -\frac{N}{N+1}r_D^2+J\EE g_2(Y_*)\\
  &\qquad+kd^2-A_3+\frac{Kj p_{\max}}6 R_6+T,\\
 A&=n\mu^2-Lm/2,\qquad B=(n^3-M_{22})/k^2,\qquad
 C=Lm/2+FM_{11},\qquad U=M_{12}\sqrt F/k .
\end{align*}
Indeed, \eqref{B:second} leaves \(n-N=\delta n\) of the second
energy square unused. The preceding bounds and the Hermite expansion
as in \eqref{B:global} now give \eqref{B:eq:midentry}, using
\(\Delta=m(\xi+v)/2\).

The script \texttt{slice.py} uses the deconvolution and tail error
$10^{-27}$ of Section~\ref{B:sec:repro} (here $k\le50$, with the same
$100(1+|x|^6)$ envelope). It checks $g'$ on $[-10,20]$ with mesh
\(1/200\), using the one-sided formulas at zero. For \(y\le-10\)
the verified inequality \(2\lambda_2>2J(1+t^2)+6u(2d/\sqrt6)\)
permits the linear terms in \(y\) to be dropped. The adverse
density terms are below \(10^{-10}\) since \(t<3,\ V_0,J<2\)
and \((|y|+3)^4\ph(y)\) decreases with \(|y|\) there.
Thus one may take
\(2V_0t+2Jt(1+t^2)+(2d/\sqrt6)(3+b)+10^{-10}\)
as the negative derivative bound on this tail.
For \(y\ge20\), one has \(R(y)-\bar R\ge y^3/2\) and
\(R'(y)\ge y^2\), using \(u<3,\ b\ge0,\ |\bar R|<30\).
The derivative of the residual square with its coefficient exceeds
\((2\lambda_2+1)y\) by the check at 20. The other adverse
terms beyond \(-2\lambda_2 y\) are below 1 by the normal tails,
using \(d>0\).

\subparagraph*{Getting into the range of the estimates.}
Apply the preliminary entropy estimate in Section~\ref{B:sec:allentry}
with \(g=2\log k\). Here again \(n>g\) and the resulting bound on
\(z\) verifies \((1+z)\sqrt g/m<6\), hence \(r_i<6\).

For the unrestricted step of \eqref{B:stage} take
\(h=2.6\) if \(k<25\), and \(h=2.95\) otherwise.
For \(k<25\) we also set \(H=1.35\) and keep the lower quadratic
tail. Namely,
\[
 \EE Y^2\ge m_2-2h\Delta-T_2
        +\EE(H-Y)_+^2-\EE(H-\sqrt{k/n}\,M)_+^2.
\]
This follows from \eqref{B:sel} applied to the negative of
\(y^2-(y-h)_+^2-(H-y)_+^2\), followed by the usual upper tail
union bound and Jensen conditional on $Y_*$. Only for $k<25$ add
$\lambda_2\EE(H-\sqrt{k/n}\,M)_+^2$ to the unrestricted $E$ of
Section~\ref{B:sec:stage} and keep the positive $H$-term. In both cases
use $U=0$, $C=h\lambda_2m$, $A=n\mu^2-F-C$ and $B=n^3/k^2$.
For \(r_i\in[l,r]\) and \(H>mr\), put \(\tau=H-mr\). The tangent
lower bound gives
\[
 k\EE[(H-Y)_+^2\1_{\{I=i\}}]\ge
 \tau^2+(2H\tau-\tau^2)z_i .
\]

To carry out each scalar step set \(E'=E+A\epsilon_0\). Substituting
\eqref{B:eq:midwidth} gives a sum of quadratic forms bounded above by
\(E'\). For each panel the label's form has diagonal coefficients
\(a=A\beta_i-C-A\epsilon_1,\ B\) and mixed coefficient
\(-2b=-2(A\theta_i-U)\). In the initial step with \(\tau>0\)
increase the lower bound on \(a\) by
\(\lambda_2\tau^2/(1-l)^2\), and the upper bound on \(|b|\) by
\(\lambda_2(2H\tau-\tau^2)/(2\sqrt k(1-r))\). This uses
\((1-r_i)^2=kw_i^2\) and the preceding tangent inequality.
Use the panel exclusions of Section~\ref{B:sec:stage}, checking positivity
of $\eta=a-b^2/B$, $\zeta=B-b^2/a$. This gives
$v\le\max E'/\eta$, $z^2\le\max E'/\zeta$ on the retained panels.
Completing the square in \eqref{B:eq:midentry} gives the looser bound
$\xi\le(E'+(C+A\epsilon_1+U^2/B)v)/A$, also valid initially by
dropping the nonnegative lower tail.

The program \texttt{finish.py} checks the cover, applying the
unrestricted estimate and then profiles $0,1,2$ in order at the
narrowest justified levels. It specifies $(t,u,b,j,h_-,\gamma_0,kp_{\max})$
by decimal strings, checks $z<kp_{\max}-1$ before each conditional
estimate, then verifies profiles $3,4$. It rounds upper bounds up and
\texttt{beta} columns down, checking containment in the stated unit
of $10^{-12}$ for normalized coefficients. This proves
Lemma~\ref{B:lem:midentry} and \eqref{B:eq:midentrydiag}.

\subsubsection{A sharper global estimate using an axial dual and radial tests}\label{at:B:18}
\label{B:sec:dual}
For $18\le k\le25$ assume $S(f)\le S_*$, nonzero centroids and
$\xi\le1-\omega$, with $\omega=.990$ at $18,19$ and $.996$ otherwise.
We prove \eqref{B:eq:midentry} with $\delta=0$, retaining the signed
mixed term. The normalized coefficients lie within $10^{-12}$ of
\texttt{entry\_du/full.csv}. The last two subsections treat $16,17$.

\paragraph{Changes in the joint conditional estimate}\label{at:B:18.1}
Keep the notation of Section~\ref{B:sec:midentry}. Use \(N=n\) and
\(t=1.28+.021(k-20)\). The term involving the first projection
of \(A'\) now uses
\[
 \|P_1 A'\|^2-n\|U\|^2
 \le J\|P_1R'\|^2
 \le J\left(\|R'\|^2-2v_0'\EE (Y-t)^2/k+(v_0')^2/k\right),
 \qquad v_0'=m_2-2tm+t^2.
\]
Here we test the constant projection against $v_0'/k$ in each
label. The kernel stays nonnegative on doubling its last term
($4J>V_0^2$). Replace $Jg_2(y)$ by
$2Jg_2(y)-2Jv_0'(y-t)^2/k$ in the test, and $J\EE g_2(Y_*)$
by $J(2\EE g_2(Y_*)-(v_0')^2/k)$ in the constant.
Use $\gamma_0=3.60$ and retain a radial degree-four projection
when bounding $\|P_3 Q\|^2$, as detailed below.

\paragraph{A scalar dual estimate}\label{at:B:18.2}
Write \(H_3(x)=x^3-3x\), \(M=(1,m,m_2-1)\),
\(P(x)=(1,x,x^2-1)\), \(\chi=.185\),
\(H_*=m_3-3m\), \(H=H_*-\chi\). Define
\[
 R_i=k\EE[H_3(x_i)f_i]-H,\qquad
 d_i'=k\EE[P(x_i)f_i]-M=(z_i,k\sqrt F w_i,k\sqrt2\,e_i).
\]
The third coordinate follows from the formula for \(c_2\).
Use the positive definite matrix
\[
 \mathcal C=\begin{pmatrix}
 c_p n^3& -\alpha\sqrt{c_p c_\ell}\,n^{5/2}&0\\
 -\alpha\sqrt{c_p c_\ell}\,n^{5/2}& c_\ell n^2&0\\
 0&0&3n
 \end{pmatrix},
 \qquad c_p=.9,\quad c_\ell=.42,\quad\alpha=.6.
\]
Let \(y_-=\max(0,-y)\) and set
\[
 \tau(y)=a_0y_-+a_1 y_-^2+a_2(y-h)_+^2,\qquad
 (a_0,a_1,a_2,h)=(1.5,.12,4.25,3.75).
\]
For real \(s\) and \(b\in\mathbb R^3\) consider the scalar function
\begin{align*}
 \mathcal J(s,b)={}& k\int
    [2sH_3(x)-2b\cdot P(x)-6k\tau(x)]_+\,d\gamma(x)\\
  &+2b\cdot M+b^\top\mathcal C^{-1}b-2sH-s^2 .
\end{align*}
Using \(2b\cdot d_i'\le (d_i')^\top\mathcal C d_i'
+b^\top\mathcal C^{-1}b\) and \(0\le f_i\le1\) gives
\[
 2sR_i-s^2\le (d_i')^\top\mathcal C d_i'
     +6k^2\EE[\tau(x_i)f_i]+\mathcal J(s,b).
\]
In particular \(|R_i|\le k\sqrt6+|H|<95\).

For each $k$, \texttt{w}$k$\texttt{.json} gives a grid $s_j$ covering
$[-95,95]$ with vectors $b_j$. The script \texttt{dual.py} rounds up
\[
 Q_*=\max_j\left[
 \max(\mathcal J(s_j,b_j),\mathcal J(s_{j+1},b_{j+1}))
             +(s_{j+1}-s_j)^2/4\right].
\]
Joint convexity of $\mathcal J(s,b)+s^2$ gives $\mathcal J\le Q_*$
along the linear interpolants. Set $s=R_i$, sum over labels and
expand with $D=H/(3k)$ to get
\begin{align}
 \sum_i(\EE h_3(x_i)f_i)^2-n\|e\|^2
 &\le kd^2+D(\EE H_3(Y)-H_*)+\frac{Q_*-\chi^2}{6k}
       +\EE\tau(Y) \notag\\
 &\quad+\frac{c_\ell n^2 F}6v+\frac{c_p n^3}{6k^2}z^2
       -2U_*\sum_i w_i z_i,\qquad
 U_*=\frac{\alpha\sqrt{c_p c_\ell}\,n^2\mu}{6k}.
 \label{B:eq:axial}
\end{align}
Here \(d=H_*/(\sqrt6 k)\). Since \(Y_*\ge0\), the reference charge
for \(\tau\) is bounded by the union bound
\[
 \EE\tau(Y_*)\le T_\tau=a_2 k[(1+h^2)Q(h)-h\ph(h)].
\]

\paragraph{Two orthogonal radial tests}\label{at:B:18.3}
Put \(B_X=\|X_{\rm span}\|^2\) and \(B_i=B_X-x_i^2\).
In each label test against
\[
 \mathcal Q_i=B_i^2-2(n+1)B_i+(n-1)(n+1),\qquad
 \mathcal P_i=-(x_i^2-1)(B_i-(n-1)).
\]
These belong to degree four and are orthogonal to each other
and to \(\mathrm{He}_4(x_i)\). Indeed \(B_i\sim\chi^2_{n-1}\)
is independent of \(x_i\), and \(\mathcal Q_i\) is orthogonal
to the constants and to \(B_i\), hence by rotational symmetry to
every quadratic. Their squared norms are \(8(n-1)(n+1)\)
and \(4(n-1)\), respectively, by the chi-square moments.
Write \(Q_f=\sum_i\EE f_i\mathcal Q_i\), \(P_f=\sum_i\EE f_i\mathcal P_i\).
Direct expansion gives
\begin{align*}
 Q_f&=\EE[Y^4+2Y^2-1-2Y^2(B_X-n)],\\
 P_f&=\EE[Y^4-2Y^2+1-Y^2(B_X-n)].
\end{align*}
The reference values are \(q=m_4-2m_2-1\) and
\(p=m_4-4m_2+1\), since \(\EE[Y_*^2(B_X-n)]=2m_2\)
in the reference frame by homogeneity. Both \(p,q\) are positive.

Since $\mathcal Q_i$ involves only the orthogonal complement of
direction $i$, $\langle Q_i,\mathcal Q_i\rangle=\EE f_i\mathcal Q_i$.
Subtract $Q_f^2/(8k(n-1)(n+1))$ in the bound on $\|P_3 Q\|^2$
from \eqref{B:split}. Both tests also contribute to $E_4/n$
independently of the axial test. Their combined credit is
\[
 \frac{(1+1/n)Q_f^2}{8k(n-1)(n+1)}+\frac{P_f^2}{4kn(n-1)}
 \ \ge\ b_Q Q_f+b_P P_f-\frac{b_Q q+b_P p}2,
 \]
 where
 \[
 b_Q=\frac{2(1+1/n)q}{8k(n-1)(n+1)},\quad
 b_P=\frac{2p}{4kn(n-1)}.
\]
Introduce
\(b_4=b_Q+b_P,\ b_2=2(b_Q-b_P),\ b_R=2b_Q+b_P\).
To handle the mixed term use
\begin{equation}\label{B:eq:radial-dual}
 \EE[Y^2(B_X-n)]\le 2m_2+\frac{4n^{3/2}}{3\sqrt3}\Delta
     +3n\,\EE Y_-^2+T_R,\qquad
 T_R=n(n+2)3^{n/2+2}e^{-4n/3}.
\end{equation}
In fact \(\widehat Y=\max_i x_i\ge0\) since a positive
linear combination of the directions vanishes. By homogeneity and
the maximum comparison,
\(\EE[\widehat Y^2(B_X-n)]=2\EE\widehat Y^2\le2m_2\).
For \(B_X<n\), replacing \(\widehat Y\) by \(Y\)
in this mixed term costs at most
\(2\sqrt{B_X}(n-B_X)(\widehat Y-Y)\). Maximize
the coefficient and use \(\EE(\widehat Y-Y)\le\Delta\).
For \(n\le B_X\le4n\) the cost is at most \(3nY_-^2\).
For \(B_X>4n\), use \(B_X^2\) and the exponential moment
at \(1/3\), giving the last term of \eqref{B:eq:radial-dual}.

Let \(P_4(y)\) equal \(y^4\) below \(h_4=4.5\) and the tangent
to \(y^4\) at \(h_4\) above it. Replace \(Y^4\) by \(P_4(Y)\)
in the lower estimate. Its reference cost is at most \(b_4T'_4\),
where by a normal tail integral
\[
 T'_4=k[(h_4^3+3h_4)\ph(h_4)+(3-h_4^4)Q(h_4)
           -4h_4^3(\ph(h_4)-h_4Q(h_4))].
\]

\paragraph{Final constants and verification}\label{at:B:18.4}
Collecting these estimates, apply \eqref{B:sel} with \(g'\ge-L_0\) and
\begin{align*}
 g(y)={}&2Q(y)+V_0g_1(y)+2Jg_2(y)-2Jv_0'(y-t)^2/k
             +D H_3(y)+\tau(y)\\
        &-(\lambda_2+b_2)y^2-b_4P_4(y)+3n b_R y_-^2 .
\end{align*}
In the remainder $T$ of Section~\ref{B:sec:midentry}, with the same
optional axial test at 4, subtract $\omega F/n^2$ since the
competitor's odd energy above degree three is at most
$1/2-E_1(f)\le1/2-\omega F$. Using $2\Delta=m(\xi+v)$ gives
\eqref{B:eq:midentry} with
\begin{align*}
 L &=L_0+2V_0(m-t)/k+J_r G_1+2a_4 l_4/(24kn)
       +4 b_R n^{3/2}/(3\sqrt3),\\
 E &= 2\EE Q(Y_*)-1/k+V_0(v_0+R_0^2)+J_rG_0
          -n r_D^2/(n+1)+J(2\EE g_2(Y_*)-(v_0')^2/k)\\
   &\quad+kd^2-A_3+(Q_*-\chi^2)/(6k)+T_\tau\\
   &\quad-(b_Q q+b_P p)/2+b_4T'_4+b_RT_R+T-\omega F/n^2,\\
 A&=n\mu^2-Lm/2,\qquad B=(1-c_p/6)n^3/k^2,\qquad
 C=Lm/2+c_\ell n^2 F/6,\qquad U=U_* .
\end{align*}
In \path{base/mid/entry_du/} run \texttt{python3 dual.py} (importing \texttt{slice.py}).
In $\mathcal J$ the integrand on $|x|>12$ is at most
$2|s||H_3|+2\sum |b_i||P_i|$. Since $|s|<100$ and $|b_i|<10^4$,
the Gaussian moments through order three give total tail error
below $10^{-21}$. On $[-12,12]$ split at zero and $h$. For each
cubic of certified sign integrate its positive part by the Gaussian
tails $Q(x),\ph(x),x\ph(x),(x^2-1)\ph(x)$ of $1,y,y^2-1,y^3-3y$.
Otherwise bisect to depth 20, then use length times the upper bound
on the positive part since $\ph\le1$. No optimality of the supplied
vectors is needed.

For \(g'\) the verifier covers \([-30,12]\) with mesh \(1/150\).
The derivative uses \(P_4'(y)=4\min(y,h_4)^3\).
For \(y\le-30\) writing \(u=-y\), discard the nonnegative term
\[
 4b_4u^3+3D u^2
  +[2(\lambda_2+b_2)-4J(1+t^2)-2(a_1+3nb_R)]u ,
\]
whose sign is checked at \(u=30\) after division by \(u\).
Using \(Q\le1\) and dropping \(-4Jv_0'(y-t)/k\ge0\)
leaves a lower bound
\(-2V_0 t-4Jt(1+t^2)-3D-a_0-10^{-10}\).
For \(y\ge12\), use \(a_2>\lambda_2+b_2+2Jv_0'/k\)
to get a lower bound \(3D(12^2-1)-2a_2 h-4b_4 h_4^3-10^{-10}\).
In each tail the \(10^{-10}\) covers the adverse terms containing
\(\ph\), and on the right also \(Q\), by \(Q(y)\le \ph(y)/y\)
for \(y>0\) and \(1<t<2,\ 0<J<1,\ 1<V_0<2\).
This completes the additional global estimate.

\paragraph{An unrestricted starting profile for sixteen and seventeen labels}\label{at:B:18.5}
\label{B:sec:ax17}
At $k=16,17$, \eqref{B:eq:midentry} with $\delta=0$ holds without
a prior bound on $\xi$, with normalized coefficients within
$10^{-12}$ of \texttt{both.csv}. We change the odd tail estimate
and repeat the parameter checks. Zero centroids may use any unit
directions in the chosen $n$-plane, using the regular simplex if
all vanish. Indeed $P_1Q=0$ still holds, and $\widehat Y\ge0$ in
\eqref{B:eq:radial-dual} follows from $\sum_i\ell_i u_i=0$ if some
$\ell_i>0$ and from the simplex relation otherwise.

Let \(\theta=.9,\ u=1/k\) and write \(J_\theta(a,a)\) for the
probability that both coordinates of a standard bivariate normal of
correlation \(\theta\) lie below \(\Phi^{-1}(a)\). Set
\[
 h_o(a)=\tfrac12(J_\theta(a,a)-J_{-\theta}(a,a)),\qquad
 H_o=k h_o(u),\qquad K_o=k(h_o'(u)-H_o).
\]
We claim the odd-energy bound
\begin{equation}\label{B:eq:oddbound17}
 \sum_{\ell\ {\rm odd}}\theta^\ell E_\ell(f)
       \le\sum_i h_o(p_i)\le H_o+K_o z^2/k^2.
\end{equation}
Apply the odd-energy argument of Section~\ref{at:D:2} at
$t=\theta$, with $h,H,K$ there equal to $h_o,H_o,K_o$.
Its Borell comparison \cite{Borell} applies to fractional cells.
For the quadratic majorant, $h_o''$ decreases up to $1/2$.
The check $h_o'(u)+K_o(1-2u)>0$ extends the majorant by symmetry
even without assuming $K_o>0$. The same correlation integral in
Section~\ref{sec:D} computes $H_o$, since differentiating the Gaussian density
in correlation gives its mixed spatial derivative and hence the
corner density after integration.

Write \(\Gamma=1-1/(\theta^2 n^2)>0\). Since \(n\theta>1\),
\[
 E_3(f)+\sum_{\substack{\ell\ge5\\\ell\ {\rm odd}}}n^{3-\ell}E_\ell(f)
 \le \Gamma E_3(f)+
 \frac{H_o+K_o z^2/k^2-\theta F(1-\xi)}{\theta^5 n^2}.
\]
Divide $n^3(S-S_*)$ by $\Gamma$ and apply Section~\ref{B:sec:dual},
keeping $N=n$ by dropping the excess second-degree square. Take
\[
 t=1.205+.020(k-16),\quad \gamma_0=3.90,\qquad
 (a_0,a_1,a_2,h)=(.5,.025,3.05,3.62).
\]
Keep $c_2,d,F$ and the reference moments. Collecting the terms above
requires the following changes.
\begin{enumerate}
\item In \(g\) and its derivative replace \(\lambda_2\) by
\(\lambda_2/\Gamma\). Replace \(1+1/n\) in \(b_Q\) by
\(1+1/(n\Gamma)\) and divide \(b_P\) by \(\Gamma\).
Compute \(b_4,b_2,b_R\) using these new values.
\item In \(L\) divide the term \(2a_4 l_4/(24kn)\) by \(\Gamma\).
In \(E\) replace \(-A_3\) by \(-A_3/\Gamma\), and replace
\(T-\omega F/n^2\) by
\[
 \frac1\Gamma\left(T-\frac1{2n^2}
                    +\frac{H_o-\theta F}{\theta^5n^2}\right).
\]
Use $T$ with the same optional axial test at 4.
\item Use
\[
 A=n\mu^2\frac{1-1/(\theta^4n^4)}{\Gamma}-Lm/2,\qquad
 B=\frac{n^3}{k^2}
 \left(\frac{1-K_o/(\theta^5 n^5)}{\Gamma}-\frac{c_p}{6}\right).
\]
The expressions for \(C,U\) in terms of \(L\) and the parameters
are unchanged.
\end{enumerate}
In \path{base/mid/start/} run \texttt{python3 both.py} with \texttt{ax16.json} and \texttt{ax17.json}.

\paragraph{A common quadratic test for sixteen labels}\label{at:B:18.6}
\label{B:sec:shift16}
Take $k=16$, $p=n/k$ and the normalized centroid quantities
$H,T,e$ of Section~\ref{B:sec:localenergy}, with
$\delta=\operatorname{diag}H$. Suppose
\[
 .1<T\le T_+<.60,\qquad T\ge T_-,\qquad
 e\le e_+<.26,\qquad T_->r e_+^2,\qquad r=k/(k-2).
\]
We use only boxes with \(T_->.1\). Thus the active
space is \(n\)-dimensional and all centroid directions \(u_i\)
exist. For symmetric matrices on this space write
\(\mathcal H_S=(X^\top S X-\operatorname{tr} S)/\sqrt2\),
an isometry for the Frobenius norm.

\subparagraph*{Choosing a test.}
We seek \(S\) of unit norm with \(u_i^\top S u_i=0\) for
all \(i\) and with \(c=\sum_i\langle B_i^*,\mathcal H_S\rangle\)
large. Let \(U_0\) have rows \(u_i\), \(G=U_0U_0^\top\),
and \(D_0=\operatorname{diag}(\sqrt{1+\delta_i/p})\).
Then \(G=p^{-1}D_0^{-1}(P+H)D_0^{-1}\) and its null direction
is \(w=D_0\mathbf1/\sqrt k\). Write \(M=G-p^{-1}(I-ww^\top)\),
\(m_0=\|M\|_F\), \(a=e_+/\sqrt2,\ d_0=e_+/(np)\).
The diagonal of \(M\) equals \(\delta/(np)\). We use
\begin{align*}
 m_-&=\frac{\sqrt{T_--re_+^2}-e_+^2/(kp^2)}{p+a},\\
 m_+^2&=d_0^2+
 \left(\frac{\sqrt{T_++2e_+^2/((k-2)n^2)}+e_+^2/(kp^2)}
 {p-a}\right)^2 .
\end{align*}
Indeed, for \(i\ne j\),
\[
 p(D_0 M D_0)_{ij}
 =H_{ij}+\frac{\delta_i+\delta_j}{n}
      +\frac{\delta_i\delta_j}{kp^2}.
\]
The off-diagonal matrix with entries
\(H_{ij}+(\delta_i+\delta_j)/(k-2)\) has zero row sums and
squared norm \(T-r e^2\). It is orthogonal to the matrix of
off-diagonal sums \(\delta_i+\delta_j\), of squared norm
\(2(k-2)e^2\). Also \(p-a\le p(D_0)_{ii}(D_0)_{jj}\le p+a\).
For this last fact, when \(x^2+y^2\le e_+^2\), write
\((p+x)(p+y)=p^2+p(x+y)+((x+y)^2-x^2-y^2)/2\)
for the lower bound, and use the arithmetic mean for the upper
bound. This proves \(m_-\le m_0\le m_+\).

Write \(W_0=U_0^\top U_0-I/p\), of norm \(m_0\) by the
nonzero eigenvalues. Define
\[
 w_0^2=(m_+^2+d_0^2)/2,\qquad
 d_1=1-1/n-w_0^2-d_0/p,\qquad
 f_0=1-(w_0+d_0/(p m_-))^2/d_1.
\]
Only use the test when \(m_-,d_1,f_0>0\).
The vector \(q_i=u_i^\top W_0 u_i=(M^2)_{ii}+M_{ii}/p\)
satisfies
\(\|q\|\le w_0 m_0+d_0/p\) and \(q_i\le w_0^2+d_0/p\).
In fact \((M^2)_{ii}\le w_0^2\), since all off-diagonal
entries of row \(i\) appear twice in the norm calculation.
The Gram matrix of \(u_i u_i^\top\) has diagonal one and
off-diagonal row sums \(1/n+q_i\). Its least eigenvalue is
therefore at least \(d_1\). The squared norm of the projection
of \(W_0\) onto these matrices is at most \(\|q\|^2/d_1\).
Taking \(S\) along the orthogonal remainder yields
\[
 c=c_2\langle W_0,S\rangle\ge c_2m_-\sqrt{f_0}=:c_* .
\]

\subparagraph*{The mixed moment.}
For this \(S\) we have
\begin{equation}\label{B:eq:shift-mixed}
 \EE[Y\mathcal H_S]\ge-44\Delta-.016 .
\end{equation}
Here \(\Delta=m-\EE Y\).
To see this put \(s=.08\). Apply the maximum comparison to
the directions \((I-sS)^{1/2}u_i\), still of unit length.
Test their maximum on the original winning labels of
\(\widehat Y=\max_i u_i^\top X\). With
\(A=\EE[(XX^\top-I)\widehat Y]=\EE[X(\nabla\widehat Y)^\top]\)
by Gaussian integration by parts, this gives
\[
 m\ge \EE\widehat Y-\frac{s}{\sqrt2}\EE[\widehat Y\mathcal H_S]
                 -\frac{s^2}{2(1+\sqrt{1-s})^2}.
\]
Indeed \(\|A\|_F\le1\) by Bessel applied to the gradient, and
the scalar square-root remainder applied to each eigenvalue
is bounded in Frobenius norm by the last term, as \(\|S^2\|_F\le1\).
The cost of replacing \(\widehat Y\) by \(Y\) in the mixed
moment is at most
\[
 26\Delta+4e^{-13}\EE[\sqrt{B_X}\exp(\mathcal H_S/2)]
 \le 26\Delta+4e^{-13}
 \sqrt{\frac{n}{1-1/\sqrt2}}\,
 \exp\left(\frac1{8(1-1/\sqrt2)}\right).
\]
The first bound uses \(\widehat Y-Y\le2\sqrt{B_X}\).
For the second, diagonalize \(S\). The tilted Gaussian has covariance
\((I-S/\sqrt2)^{-1}\), and its normalizing factor is bounded
by the exponential shown using the logarithmic series in the
eigenvalues and \(\|S\|_F=1\). Since \(m-\EE\widehat Y\le\Delta\),
the two estimates imply \eqref{B:eq:shift-mixed}.

\subparagraph*{Completing the shifted squares.}
Use the same odd-tail adjustment as in Section~\ref{B:sec:ax17},
with \(t=1.193\). Write
\[
 \lambda=.0022,\quad \varepsilon=.01,\quad
 a_1=\frac{tn}{n+1-t^2},\quad b_1=\frac{n(t^2-1)}{n+1-t^2},
 \; z_i'=S u_i,\;
 S_i'=(I-u_iu_i^\top)S(I-u_iu_i^\top).
\]
The vectors \(z_i'\) are perpendicular to \(u_i\).
Let \(J=n/(2(n-2t^2))\). In the cubic estimate the unshifted
negative square can be written
\[
 -n\|\Pi_2 f-B^*\|^2=
 -n\sum_i\|\Pi_2 f_i-B_i^*+\lambda\mathcal H_S\|^2
          -2n\lambda c+nk\lambda^2,
\]
since \(\sum_i\Pi_2 f_i=0\). In the notation of \eqref{B:split}
the axial component \(e_i\) is unchanged, \(D_i\) is replaced by
\(D_i-\lambda\mathcal H_{S_i'}\) and \(U_i\) by
\(U_i+\sqrt2\lambda z_i'\) in the negative squares.
Here projections onto linear functions are identified with
their coefficient vectors.

The completed bound for the \(W\)-square of Section~\ref{B:sec:midentry}
thus changes by
\[
 -2a_1\lambda\sum_i\langle (V_1-tW)_i,\mathcal H_{S_i'}\rangle
       +b_1\left(-2\lambda c+\lambda^2\sum_i\|S_i'\|_F^2\right),
\]
as \(\sum_i\langle D_i,\mathcal H_{S_i'}\rangle=c\).
Put \(R_i''=P_1R_i'\). Orthogonality and \(P_1Q=0\) give
\[
 \sum_i\langle (V_1-tW)_i,\mathcal H_{S_i'}\rangle
 =\EE[Y\mathcal H_S]-\sqrt2\sum_i
           \langle R_i''+t U_i,z_i'\rangle .
\]
In fact
\(\mathcal H_S=\mathcal H_{S_i'}+\sqrt2\,x_i\langle z_i',X\rangle\)
and \(x_i(x_i-t)=(x_i-t)^2+t x_i-t^2\).
Combine the resulting term involving \(U_i\) with the other
completed square, using \(P_1A'=(R''+2tU)/\sqrt2\).
Maximizing over \(U\) yields
\begin{align*}
 &\frac12\|R''+2tU\|^2-n\|U+\sqrt2\lambda z'\|^2
          +2\sqrt2 a_1\lambda\langle R''+tU,z'\rangle\\
 &\quad\le J\|R''\|^2-
 \frac{2\sqrt2 a_1\lambda}{n-2t^2}\langle R'',z'\rangle
       +2\lambda^2\left(\frac{(n-a_1t)^2}{n-2t^2}-n\right)\|z'\|^2\\
 &\quad\le (J+\varepsilon)\|R''\|^2+\lambda^2 Z\|z'\|^2,\qquad
 Z=2\left(\frac{(n-a_1t)^2}{n-2t^2}-n\right)
            +\frac{2a_1^2}{\varepsilon(n-2t^2)^2}.
\end{align*}

Since \(\|G\|_{\rm op}\le(1+\sqrt{T_+})/(p-e_+)<3\) on the checked
ranges, we have \(\|z'\|^2\le3\) and
\(\sum_i\|S_i'\|_F^2=k-2\|z'\|^2\). It follows from
\eqref{B:eq:shift-mixed} that the total change in the estimate, relative
to using \(J+\varepsilon\) in place of \(J\) throughout the joint
conditional estimate, is at most
\[
  2a_1\lambda(44\Delta+.016)-2(n+b_1)\lambda c_*
                 +\lambda^2 R,\qquad
  R=(n+b_1)k+3\max(0,Z-2b_1).
\]
In \path{base/mid/shift/}, compare the output of \texttt{python3 gain.py}
with \texttt{gain.csv}. The calculation uses the earlier method with \(t=1.193\) and
\(J\) increased by \(.01\), retaining all other parameters of
the sixteen-label starting profile. In \texttt{profile.py},
subtract \(44a_1\lambda\sqrt{k/n}/(n\mu)\) from the normalized
\(A\) and add it to the normalized \(C\), using
\(2\Delta=m(\xi+v)\). Subtract
\[
 \frac{2(n+b_1)\lambda c_*-\lambda^2 R-2a_1\lambda(.016)}{F}
\]
from the normalized \(E\). The profile then gives the claimed
global inequality with \(\delta=0\) for each indicated box.
The script uses \(T_-,T_+,e_+\) as its bounds on that box.

\subsubsection{Covariance comparison below 51 labels}\label{at:B:19}
\label{B:sec:mid-width}
For $16\le k\le50$ we strengthen \eqref{B:eq:width-certificate} in
the notation of Section~\ref{B:sec:quant-width}, proving
\begin{equation}\label{B:eq:mid-width}
 \frac{2(\mu-M)}{\mu}
 \ \ge\ K\,\frac{s^2}{n^2}+D_0\,\frac{q^2}{k}
 \qquad(s\le h,\ q\le d).
\end{equation}
Use only verified rows $(h,d,b,K,D_0)$ with positive coefficients.
Then \eqref{B:eq:mass-width} applies. We give the changes below.

\paragraph{The concentration of the off-diagonal entries}\label{at:B:19.1}
If $s>0$ let $A=V/s$, $x=\max_{i\ne j}|A_{ij}|$, and
\[
 \rho_*=\frac{\sum_{i\ne j}(-V_{ij})_+^3}{h s^2}.
\]
If $s=0$ set $A,x,\rho_*$ to zero and omit all terms carrying $s^2$.
Since $A$ is symmetric and has zero diagonal, $x\le1/\sqrt2$ and
\[
 \rho_*\le \sum_{i\ne j}|A_{ij}|^3\le
 \min\left\{x,\ 2x^3+\frac{(1-2x^2)^{3/2}}{\sqrt2}\right\}.
\]
After deleting a largest pair the other entries are at most
$\sqrt{(1-2x^2)/2}$ in magnitude. For $\rho_*\in[y,y+.001]$
start with $z=y$. If $y>1/2$ increase $z$ by $.001$ while
the new point is below $1/\sqrt2$ and its second bound is less
than $y$. That bound increases for $x\ge1/2$, so $x\ge z$.
Put $R_z=\sqrt{1-2z^2}$.

\subparagraph*{Pair terms.}
In the two-vertex contributions of orders two and three, use the
common bound over $u_i^2+u_j^2\le d^2$ of
\[
 v_2\le |m_2(u_i)m_2(u_j)|,\qquad
 v_3\le |m_2(u_i)m_2(u_j)|-\frac{h}{3\sqrt2}|m_3(u_i)m_3(u_j)|.
\]
As before we check $m_2<0$ on every interval. For $V_{ij}\le0$ apply
the convex combination of the two lower bounds with second weight
$-\sqrt2 V_{ij}/h$. For $V_{ij}\ge0$ an opposite sign in the two
$m_3$ factors can cost at most
$h(-l_3v_3^{\rm up})_+/(3\sqrt2)$ inside this bound, where $l_3,v_3^{\rm up}$
enclose $m_3$. Thus the combined contribution is at least
\[
 s^2\left(\frac{v_2}4-\frac{\sqrt2}4(v_2-v_3)_+\rho_*
              -\frac{h}{12\sqrt2}(-l_3v_3^{\rm up})_+\right).
\]
Keep the order-four credit and the even-order debits of the original
argument. Odd orders above three on two vertices still use
\eqref{B:eq:paircharge}.

\subparagraph*{Three vertices, all degrees at least two.}
In order three the only graph is a triangle. Its absolute label sum
after removing the moment bounds and the factor $s^3$ is at most
\[
 G_1=\begin{cases}
 1 & z<.4,\\
 \min(1,R_z^3+3 zR_z^2/2)& z\ge .4 .
 \end{cases}
\]
Indeed \eqref{B:eq:paircharge} gives one. After removing a largest edge
$\{i,j\}$ the remaining triangle sum is at most $(1-2x^2)^{3/2}$
by the same estimate. The remaining six orders cost at most
$6x\sum_{l\ne i,j}|A_{il} A_{jl}|\le3x(1-2x^2)/2$.
The sum of these two bounds decreases for $x\ge .4$, by differentiation.

In any order $j\ge4$ the graph contains a triangle with one edge
doubled or a path with both edges doubled. In fact if all three
edges occur one must occur twice. If only two occur, the two outer
vertices each have degree at least two. Bound every other edge by
$x\le1/\sqrt2$. With $b_i=\sum_l A_{il}^2$, the absolute sum for
either of the four-edge graphs is at most
\[
 \sum_i b_i^2-\sum_{il}A_{il}^4
 \le \frac14-\frac12\sum_{il} A_{il}^4.
\]
For the path the first expression is exact, and for the triangle use
$2|A_{il} A_{jl}|\le A_{il}^2+A_{jl}^2$. To see the second inequality,
assign the weight $A_{ij}^2$ to each unordered edge. The weights add
to $1/2$. The square of this sum counts each product of distinct
incident edges at least as often as $\sum b_i^2$, and each squared
weight once instead of twice. Consequently the label factor multiplying
$s^j\prod M_{\lambda_a}$ may be taken to be
$2^{-(j-4)/2}G_2$, with
\[
 G_2=\begin{cases}(1-4z^4)/4&z>y,\\
 (1-2y^2)/4&z=y.\end{cases}
\]
Here $\sum_{il} A_{il}^4\ge2x^4$ and
$\sum_{il} A_{il}^4\ge\rho_*^2$ by Cauchy--Schwarz.

\subparagraph*{Four or more vertices without leaves.}
Let $j$ be the number of edges and $v\ge4$ the number of vertices,
all of degree at least two. The exponent $e$ in \eqref{B:eq:paircharge}
satisfies $e\le j-3$. We show that its bound on the absolute label
sum can be multiplied by
\[
 G_3=\min\left\{1,\
 \frac1{\sqrt2}\left(\frac{U^4}2+
   \max\left\{2U^2,\max_{4\le l\le N}l U^{l-1}\right\}\right)
 \right\},\qquad U=\sqrt2 R_z .
\]
This is automatic for $U\ge1$. Otherwise normalize by $s^j$ and
the moment bounds. Deleting the largest unordered pair of labels
from $A$ leaves Frobenius norm at most $R_z$. Thus iterated
H\"older bounds the assignments avoiding this pair by $R_z^j$.
If a vertex pair of multiplicity $m$ uses it, no other vertex pair
can do so by distinctness. Fix these endpoints in either order.
The $j-m$ remaining edge arrays have norm at most $R_z$, including
one-index arrays for edges meeting one fixed endpoint. Every free
vertex still meets at least two edges, so H\"older with weight one
per edge gives $2\cdot 2^{-m/2}R_z^{j-m}$ including both orders.
At least two vertices are free, hence $1\le m\le j-2$. Since the
multiplicities sum to $j$, division by $2^{-e/2}$ gives at most
\[
 \frac{U^j}{2\sqrt2}+
 \frac j{\sqrt2}\max_{1\le m\le j-2}\frac{U^{j-m}}m.
\]
For $0<U<1$ the maximum occurs at an endpoint by log-convexity.
Since $j/(j-2)\le2$ this proves the claim, including the limit $U=0$.
Graphs containing leaves retain the original estimates.

\subparagraph*{Density tail.}
The bound \eqref{B:eq:quant-tail} may be multiplied by
\[
 G_4=
 \left(\prod_{l=1}^N\frac{1+2l(1-z^2)}{1+2l}\right)^{1/2}.
\]
A unit vector with squared mass $v$ on the largest pair gives
an absolute quadratic form for $A$ of at most
$xv+\sqrt{1-2x^2}\sqrt{1-v^2}\le\sqrt{1-x^2}$.
Here we split off the $2$-by-$2$ principal block and use
Cauchy--Schwarz on the rest. Thus $S$ in the density expansion
satisfies $\|S\|_F\le a=s/(1-d)$, $\|S\|_{\rm op}\le a\sqrt{b'}$
with $b'=1-z^2$. In the log determinant use
$\operatorname{tr}S^{2j}\le a^{2j}(b')^{j-1}$. Exponentiating gives
the coefficient majorant $(1-a^2b't)^{-1/(2b')}$, whose coefficients
relative to $(1-a^2t)^{-1/2}$ are at most $G_4^2$ from degree $N+1$
on by the binomial series.

\paragraph{Integration and verification}\label{at:B:19.2}
In $\overline a_-$ use $[-d(i+1)/m,0]$ and $[0,d(i+1)/m]$
separately. These diagonal coefficients multiply the sums of $u_i^2$
of the corresponding signs, so take the smaller coefficient after
integration.
Use the third tail row of Section~\ref{B:sec:quant-width}
($C=4$, $t_-=-2$, $t_+=10$), including the left sum for $\mu$. In \texttt{middle\_width.py} each
\texttt{family.csv} row gives the order $N$, mesh count
$m=\texttt{uk}$ per half of $[-d,d]$ and $M_t=\texttt{mt}$
for the following equal panels.
\[
 \begin{array}{c|ccccc}
  \text{interval}&[-2,-1]&[-1,0]&[0,4]&[4,6]&[6,10]\\ \hline
  \text{panels}&M_t/2&M_t/5&4M_t&M_t/2&M_t/5
 \end{array}
\]
Use the earlier interval rules, including the disk test for pairs.
Integrate the graph terms for each $G_i$ separately. On each
$[j/1000,(j+1)/1000]$ for $\rho_*$, $0\le j\le707$, use the right
endpoint for the adverse slope, the left squared for the quartic
credit and the factors $G_i$ above. Take the minimum off-diagonal
coefficient. The script uses 128-bit Arb, rounding $K,D_0$ down
to multiples of $10^{-10}$ and storing rational strings.

\paragraph{Additional estimates for larger comparison radii}\label{at:B:19.3}
\label{B:sec:mid-width-enhanced}
Rows marked \texttt{enhanced=1} or \texttt{enhanced=2} use the
following improvements. The script \texttt{replay.py} recomputes
and compares all records in a fresh directory.

\subparagraph*{Normalizing by the row norms.}
For vertices of degrees $\lambda_i$, put $p_i=(\lambda_i-2)_+$
and $S=\sum_i p_i$. A second permissible factor in place of
$2^{-e/2}$ in \eqref{B:eq:paircharge} is
\begin{equation}\label{B:eq:mid-weight}
 F_\lambda=\left[\prod_{p_i>0}(p_i/S)^{p_i}\right]^{1/4},
\end{equation}
interpreted as one for $S=0$.
We use the smaller bound for graphs with four or more vertices,
apart from the explicit exception below. For such graphs without leaves,
apply the factor $G_3$ only if the selected bound is at least
$2^{-(j-3)/2}$, since that lower estimate was all that was used to
justify $G_3$.

Here is a proof of \eqref{B:eq:mid-weight}. Assume $s>0$ and, when
there are leaves, $q>0$, since otherwise the term vanishes. Write
$b_l=\sum_m A_{lm}^2$ and omit labels with $b_l=0$.
Let $W$ be the product of the absolute normalized edge entries and
the additional factors $|u_l|/q$ at leaves. For an arbitrary linear
order of the vertices let $a_i$ count, with multiplicity, the
edges from vertex $i$ to earlier vertices. Define
$t_i=a_i p_i/\lambda_i$. For labels $l_i$ we have
\[
 \sum_{\text{distinct } l_i} W\prod_i b_{l_i}^{-t_i/2}\le1.
\]
Indeed drop the distinctness constraint and sum in the given order.
An edge to a later vertex labeled $m$ can be written
$|A_{lm}|/\sqrt{b_m}$, leaving the factor $\sqrt{b_m}$
for the later vertex. Each such normalized array has $\ell_2$
norm one in the label $l$. Thus at the current vertex the remaining
factors consist of the $\lambda_i-a_i$ normalized arrays,
$b_l^{(a_i-t_i)/2}$ and, for a leaf, $|u_l|/q$.
The array $\sqrt{b_l}$ also has norm one. The total exponent on
the factors of norm one is
$\lambda_i-t_i+1_{\{\lambda_i=1\}}\ge2$, so H\"older bounds
the sum at this vertex by one. This argument proves the displayed
inequality by elimination.

Apply Cauchy--Schwarz to this bound and that for the reversed
order. Each $a_i$ becomes $\lambda_i-a_i$, so
$\sum_{\rm distinct} W\prod_i b_{l_i}^{-p_i/4}\le1$.
For distinct labels the sum of their $b_{l_i}$ is at most one.
Weighted AM--GM gives $\prod_i b_{l_i}^{p_i/4}\le F_\lambda$,
as claimed.

\subparagraph*{Triangles and the degree sequence $(2,2,2,2)$.}
In the notation of the concentration estimate, set
$\alpha=\sqrt{1-z^2}-z$. We may use
\[
 G_1=\min\{1,\tfrac32(z+\alpha)(1-2z^2-\alpha^2)+\alpha^3\},
 \qquad
 G_2=\tfrac14\min\{1-4z^4,1-2y^2\}.
\]
The latter follows from the same two fourth-power bounds.
For the former write the entrywise absolute value of $A$ in blocks
with the largest pair in the first two positions. Denote the remaining
parts of its first two columns by $a,b$, and the complementary
principal block by $C$. Put $r=\|C\|_F$,
$t=\|a\|^2+\|b\|^2=(1-2x^2-r^2)/2$.
The triangle sum is $6x a^T b+3a^T Ca+3 b^T Cb+
\operatorname{tr}C^3\le3(x+r)t+r^3$.
The right hand side is maximized at $r=\sqrt{1-x^2}-x$ by differentiation.
Its optimized value decreases in $x$ since its derivative there is
$-3x(2x+r)$. Hence we can use $x=z$ in this optimized bound.

For the four vertices of degree two, fix their four labels and let
$a,b,c$ now denote the three products of edge entries of $A$
on their perfect matchings. Removing the common factor $s^4$
and the moment factors gives
\[
 \tfrac14(a^2+b^2+c^2)+ab+bc+ca\ge-\tfrac14(a^2+b^2+c^2).
\]
Indeed the possible graphs are a pair of double edges, with
coefficient $1/4$, and the three cycles, with coefficient one.
The common moment product is nonnegative by $m_2<0$.
The sum over label sets of $a^2+b^2+c^2$ equals
$\frac18\sum_{\rm distinct} A_{ij}^2 A_{lm}^2
\le(1-2\sum_{ij} A_{ij}^4)/8$, omitting at least the repeated
unordered pairs. This bounds the adverse term by $s^4 M_2^4G_2/8$.

\subparagraph*{Density remainder.}
For $i\ne j$, $\sqrt{(1+u_i)(1+u_j)}\ge1-d/\sqrt2$.
Indeed $v=(u_i+u_j)/2$ lies in $[-d/\sqrt2,d/\sqrt2]$
and the product is at least $1+2v+2v^2-d^2/2$, increasing in
that interval here. Thus replace $1-d$ by $1-d/\sqrt2$ in the
density estimate, including the argument giving $G_4$. For the
operator bound, entrywise domination by $s|A|/(1-d/\sqrt2)$
suffices since the proof of $\|A\|_{\rm op}\le\sqrt{1-x^2}$
applies equally to the matrix of absolute values.

\subparagraph*{Four vertices of minimum degree two.}
Rows with \texttt{enhanced=2} use all the preceding enhancements,
with one further change for four vertices and $j\ge5$ edges.
For these graphs of minimum degree two the absolute label sum is
bounded by
\[
 C_j=\sqrt{2/27}\;2^{-(j-5)/2}
       =\sqrt{8/27}\;2^{-(j-3)/2}.
\]
Here the edge array is $|A|$ with squared Frobenius norm one, labels
are distinct, the factor $s^j$ has been removed and the moment factors
are accounted for separately. We first prove this bound.

Repeatedly delete edges while keeping all degrees at least two.
In the minimal subgraph each edge meets a vertex of degree two.
Two or more vertices of degree at least three would therefore need
at least six incidences at the other vertices, which have at most four.
If all degrees are two, the graph is a four-cycle or two disjoint
doubled edges. Restore one of the deleted edges. The resulting five-edge
product is bounded by the average of the analogous products for two
disjoint doubled edges with the same additional edge. For a four-cycle
this follows from $2uv\le u^2+v^2$ with $u,v$ the products on its
two perfect matchings.

For disjoint doubled edges with an extra copy of one edge, the sum
is at most
\[
 \sum_{ij}|A_{ij}|^3(1-2 A_{ij}^2)\le
 \max_{0\le x\le 1/\sqrt2}x(1-2x^2)=\sqrt{2/27}.
\]
For disjoint doubled edges with an extra edge between the two pairs,
fix labels $i,j$ at this extra edge. Write
$B_{ij}=(b_i-A_{ij}^2)(b_j-A_{ij}^2)$, with $b_i$ the sum of squares
in row $i$. Summing out the other two labels costs at most $B_{ij}$.
We have $\sum_{i\ne j}B_{ij}\le1$, and $B_{ij}\le1/16$ because
the sum of its two factors is at most the total weight $1/2$ on
unordered edges. Thus
\[
 \sum_{i\ne j}|A_{ij}| B_{ij}
 \le\left(\sum_{i\ne j} A_{ij}^2 B_{ij}\right)^{1/2}
       \left(\sum_{i\ne j} B_{ij}\right)^{1/2}\le1/4.
\]

If there is one vertex of higher degree, that degree must be four or
six. In the first case the other three vertices support exactly
one edge among them. The minimal graph is a triangle with a doubled
edge to the fourth vertex. Fix the labels $i,j$ of the doubled edge,
with $i$ in the triangle. The sum of products on the triangle over
its two remaining labels is at most $b_i-A_{ij}^2$ by the operator
norm bound one on the submatrix of $|A|$ excluding $i,j$.
Multiplying by $A_{ij}^2$ and summing gives at most
$\sum_i b_i^2-\sum_{ij} A_{ij}^4\le1/4$ as proved above.
In the second case all three edges at the central vertex are doubled.
Their sum of products costs at most
$(\max_i b_i)(\sum_i b_i^2-\sum_{ij} A_{ij}^4)\le 1/8<C_6$.
Every additional edge costs at most $1/\sqrt2$ in all cases.
This proves the bound $C_j$.

When $G_3<1$, the deletion argument giving $G_3$ above bounds the
sum by $2^{-(j-3)/2}G_3$, by using $j-3$ in place of $e$ in that
calculation. Thus the final coefficient for this family of graphs
is $C_j\min\{1,\sqrt{27/8}\,G_3\}$, precisely the charge in the
verification code.

\paragraph{Interpolation of the edge lengths}\label{at:B:19.4}
\label{B:sec:mid-length}
The script \texttt{perimeter.py} uses the length segment of
Section~\ref{B:sec:concavity}. For masses $\pi$ set $p=n/k$,
$Z=n(k\pi-\mathbf1)/\mu$ and let $\bar Z\ge\|Z\|$.
Assume $H\mathbf1=0$, $\operatorname{tr}H=0$, $P+H\succeq0$, and set
\[
 T=\|H\|_F^2,\qquad \delta=\operatorname{diag} H,\qquad e=\|\delta\|,
 \qquad Y=2n^2(1-\sqrt W),\qquad \mu\sqrt W\le C_\pi(P+H).
\]
For a positive width row $(h,d,b,K,G)$, where $G=D_0$,
the output provides coefficients $(t,\beta,\ell,E,\epsilon)$ such that
\begin{equation}\label{B:eq:mid-perimeter}
 Y\ge tT+\beta k e^2-\ell\langle\delta,Z\rangle
       -E e\|Z\|-\epsilon\|Z\|^2 .
\end{equation}
As in the price estimate for \eqref{B:eq:mass-width}, assume
$C_\pi(P)\ge\mu-nU\|\pi-\mathbf1/k\|^2/(2\mu)$.

Suppose $0\le e_-\le e\le e_+$, $e_+>0$ and $e_+^2<L\le T\le H_+$.
Write $Q=\sqrt{T-e^2}$ and set
\[
 Q_-=\sqrt{L-e_+^2},\qquad Q_+=\sqrt{H_+-e_-^2},\qquad
 \alpha=\left(1+\sqrt{1+\min\{\sqrt{H_+},(Q_++e_+)/\sqrt2\}}\right)^{-2}.
\]
Define $D_{ij}=(\delta_i+\delta_j)/2-H_{ij}$ for all $i,j$.
For $i\ne j$ we have
$D_{ij}=d_{ij}^T H d_{ij}/2\in[-1,\sqrt{H_+}]$ and also
$|D_{ij}|\le (e_++Q_+)/\sqrt2$ by symmetry of the off-diagonal entries.
Let $0<\tau\le1$ and form the matrices
\[
 M=\alpha\tau(1-\tau)D^{\circ2},\qquad
 R=P+\tau H+PMP,
\]
with $\circ2$ denoting entrywise squaring.
For $R\succeq0$ its squared lengths divided by two are
$1+\tau D_{ij}-M_{ij}$, at least
\[
 (1-\tau+\tau\sqrt{1+D_{ij}})^2
 =1+\tau D_{ij}-\frac{\tau(1-\tau)D_{ij}^2}{(1+\sqrt{1+D_{ij}})^2}.
\]
By Section~\ref{B:sec:concavity} the length segment is realizable
and $C_\pi$ is concave along it. Also $2D C_\pi[N]=\operatorname{tr}(N L_\pi)$
with $L_\pi$ the price Hessian, so $C_\pi$ increases with the squared
lengths by integrating on covariance segments and passing to the
boundary by continuity. Thus
\begin{equation}\label{B:eq:mid-length-combine}
 (1-\tau) C_\pi(P)+\tau C_\pi(P+H)\le C_\pi(R).
\end{equation}

\subparagraph*{Bounding the change of shape.}
Let $S=\sum_{ij}M_{ij}$ and $u=S/(kn)$.
The row sums of $H$ vanish, as does $\sum\delta_i$, so
\[
 S=\alpha\tau(1-\tau)(T+ke^2/2),\qquad
 a=\alpha(H_++ke_+^2/2),\qquad u\le u_*\colonequals a/(4kn).
\]
Use only boxes with $0<u_*<1$. We have
$R=(1-u)(P+J)$, where
\[
 J=\frac{\tau H+B}{1-u},\qquad
 B=PMP+uP,\qquad \operatorname{tr}B=0 .
\]
Put
\[
 C=\sqrt{(1-2/k+2/k^2)/2},\quad D_*=\sqrt{2-4/k},\quad
 F_*=\frac{Q_+^2}{\sqrt2}+\sqrt2 e_+Q_++\frac{e_+^2}{2}.
\]
Then, writing $\eta=\operatorname{diag}B$,
\[
 \|\eta\|\le D_*S/k,\qquad
 \|B\|_F\le\min\{CS,\alpha\tau(1-\tau) F_*\}.
\]
Indeed $\eta=-2PM\mathbf1/k$. Decompose $M$ into symmetric
single-pair matrices with entries $1/2$ on that pair and weights
summing to $S$. Each has centered row sums of norm $\sqrt{1/2-1/k}$
and two-sided projection of norm $C$ by direct expansion.
Removing the trace along $P$ only decreases the norm. Alternatively,
write $A=\operatorname{Diag}(\delta)$ and $V=H-A$. Expanding gives
\[
 P D^{\circ2}P=P\big[V^{\circ2}-AV-VA-A^2+
                  \delta\delta^T/2\big]P.
\]
The first term inside the projection has norm at most $Q^2/\sqrt2$,
since $\max|V_{ij}|\le Q/\sqrt2$. Next
$\|AV+VA\|_F\le\sqrt2 e Q$ and
$\|-A^2+\delta\delta^T/2\|_F^2=e^4/4$.
Thus we can use both bounds
\[
 \|B\|_F\le\tau(1-\tau)v,\quad \|B\|_F\le S\,\chi,
 \quad
 v=\min\{aC,\alpha F_*\},\quad
 \chi=\min\{C,F_* /(L+ke_-^2/2)\}.
\]

\subparagraph*{Choosing the interpolating point.}
Assume $Q_+>h$. Define $\tau_0$ to be the smaller positive root of
$y(Q_++(1-y)v)=h(1-u_*)$ and $\tau_+$ to be the minimum of
\[
 1,\qquad
 \frac{d(1-u_*)-D_* a/(4k)}{e_+},\qquad
 \text{the positive root of } y(Q_--(1-y)v)=h.
\]
Set $\tau_-=\min(\tau_0,\tau_+)$. Use the row only if
\[
 0<\tau_-\le\tau_+,\qquad
 w\colonequals\min\{h,\tau_+(Q_--(1-\tau_+)v)\}>0 .
\]
For $\tau\le\tau_+$ the diagonal norm is bounded by
$(\tau e_++D_*a/(4k))/(1-u_*)\le d$. Increase $\tau$ from zero
until $\|\operatorname{off}J\|_F=h$ or $\tau=\tau_+$, whichever
comes first. The upper bound $\tau(Q_++(1-\tau)v)/(1-u_*)$ on this
norm ensures $\tau\ge\tau_-$. Its lower bound
$\tau(Q_--(1-\tau)v)/(1-u)$ at $\tau_+$ ensures
$w\le\|\operatorname{off}J\|_F\le h$ in either case.
Thus $\|J\|_F\le\sqrt{h^2+d^2}<1$ and $R$ is positive definite
on $\mathbf1^\perp$.

\subparagraph*{The resulting coefficients.}
Apply \eqref{B:eq:mid-width} at $J$ with trial prices
$-b\operatorname{diag}J$. Since
$C_\pi(R)=\sqrt{1-u}\, C_\pi(P+J)$, \eqref{B:eq:mid-length-combine} gives
\begin{align*}
 Y\ge{}&\frac{2n^2(1-\sqrt{1-u})}{\tau}
 +\frac{K\|\operatorname{off}(\tau H+B)\|_F^2+
          Gk p^2\|\tau\delta+\eta\|^2}{\tau(1-u)^{3/2}}\\
 &-\frac{2bp}{\tau\sqrt{1-u}}\langle\tau\delta+\eta,Z\rangle
 -\frac{(1-\tau)Up}{\tau k}\|Z\|^2 .
\end{align*}
The first term is at least $pS/\tau$. For the off-diagonal term
one factor of $\|\operatorname{off}(\tau H+B)\|_F$ is at least
$w(1-u)$ and the other is at least $\tau Q-\chi S$.
Thus this term contributes at least $Kw(Q-\chi S/\tau)$.
The diagonal term contributes at least
$Gkp^2(\tau e^2-2e\|\eta\|)$.
Write
\[
 c=p-Kw\chi-2 D_*p^2G\tau_+ e_+
        -\frac{2D_* b p\bar Z}{k\sqrt{1-u_*}},
 \qquad c>0,
\]
discarding the row if the last test fails. The terms involving $S$
and $\eta$ together contribute at least
$c S/\tau=\alpha c(1-\tau)(T+ke^2/2)$.

Finally $Q\ge (T-e^2)/Q_+$ and
\begin{align*}
 &Gkp^2(\tau-\tau_-)e^2+
      \alpha c(\tau_+-\tau)(T+ke^2/2)
 \ \ge\ \omega(\tau_+-\tau_-)ke^2,\\
 &\omega=\min\left\{Gp^2,\alpha c\left(\frac{L}{ke_+^2}+\frac12\right)\right\}.
\end{align*}
Collecting terms proves \eqref{B:eq:mid-perimeter} with
\begin{align*}
 t_0&=Kw/Q_+,\qquad g=\alpha c(1-\tau_+),\qquad t=t_0+g,\\
 \beta&=Gp^2\tau_- -t_0/k+g/2+\omega(\tau_+-\tau_-),\\
 \ell&=2bp,\quad E=\ell\big((1-u_*)^{-1/2}-1\big),\qquad
 \epsilon=(1-\tau_-)Up/(\tau_- k).
\end{align*}
The error $E$ covers the change in the coefficient of
$\langle\delta,Z\rangle$ since $0\le u\le u_*$.

\subsubsection{An estimate using the projected threshold and the radius}\label{at:B:20}
\label{B:sec:mid-local}
For $18\le k\le50$, take $n=k-1$, $r=1/n$ and $X=QZ$ in the
original polar frame of Section~\ref{B:sec:localenergy}. Retain $\mu,\nu$
from Part I. Put
\[
 s=\sqrt{k/n},\quad m=s\mu,\quad \lambda_2=n(\nu-1)/(n-1),\qquad
 R=2k+36,\quad U=7,\quad W=(M+.35)/\sqrt2 .
\]
Use linear interpolation for $M$ on the following grid.
\[
\begin{array}{c|rrrrrrrr}
 k&15&20&25&30&35&40&45&50\\\hline
 M&5.15&5.35&5.55&5.70&5.80&5.90&6.00&6.10
\end{array}
\]
Let $\mathcal B$ be the union of
\[
 \max_j X_j>M,\qquad \min_j X_j<-U,\qquad
 |X|^2>R,\qquad \max_{i<j}(X_i+X_j)>2W .
\]
For winner $w$ move a transfer $f_i(e_i-e_w)$ to $h_b$ if any
of the first three events holds or $X_w+X_i>2W$. Put $h=f-C-h_b$,
$g=C+h$, $\Lambda_b=n^3\langle h_b,T_{-r}C\rangle$ and
\[
 D(X,Z)=\sum_i g_i(Z)(\max_j X_j-X_i),\quad
 \delta=\mathbb E D=\mu-\langle B_g,Q\rangle_F,\qquad
 \mathcal U_g=\|\sqrt{P+H_g}-P\|_F^2.
\]
Assume $(1-\xi_f)(1-\sqrt{T_f})\ge .0025$ and
$r_{i,g}=k\|(B_g)_{i,\cdot}\|/m\ge .7$ for every $i$.
In \texttt{radlocal.csv}, $A,C_0,L$ are rounded up, $b$ down,
to twelve places. With $A,C_0$ exact we prove
\begin{align}
 n^3\Delta(f)\ \ge{}&
 b\, n^3 z_g^2/k^2+A\,n\mu^2\xi_g-C_0(\xi_g+v_g)
   +n\|\Pi_2g-B^*\|_2^2\notag\\
 &-\frac{L\mu}{2}\left[2(1-\sqrt{1-\xi_g})
       +\sqrt{1-\xi_g}\,\mathcal U_g/n\right]+.3\Lambda_b .
 \label{B:eq:mid-local-final}
\end{align}
Here $B^*$ is defined using the directions of $g$ in \eqref{B:second}.
The columns \texttt{p}, \texttt{B} bound $\Pr(\mathcal B)$ and
$\|B_g-B_f\|_F$ from above, respectively, and
$|z_g-z_f|\le k\sqrt2\,\Pr(\mathcal B)$.

\paragraph{The exceptional event}\label{at:B:20.1}
As in Section~\ref{B:sec:badtail}, put $a=(n^2-1)^{-1/2}$,
$d_0=\mu/(\sqrt2 n)$, and use
\[
 J_2=\frac{k(\nu-1)}{n(n-1)},\qquad J=\left(\frac{nJ_2}{\mu}\right)^2
 \frac{n-1}{2k},\qquad \beta=.14/n,\qquad
 d=2ad_0 e^{-a^2J/(4\beta)} .
\]
In the proof there, only the projection of the tilted mean onto
$v^\perp$ matters for $v=(e_i-e_j)/\sqrt2$. Its squared norm equals $J$.
Indeed the degree-two term of $C_i$ equals
$J_2(X_i^2-|X|^2/k)/2$ by the second-order calculation at \eqref{B:second}.
Multiplying the second-moment matrix by $v$ and projecting off $v$
gives $J_2(Pe_i-v/\sqrt2)/\sqrt2$, before dividing by $d_0$.
The same reflection and Jensen argument thus gives the score lower
bound $d|u|\exp[-(a^2/2+\beta)|X|^2]$, with its original sign.

For the tilted measure write
\[
 t=r/(1+r)+a^2/2+\beta,\quad D_0=1-2t,\quad K=(1-r^2)^{-n/2},
 \quad A_* =W\sqrt{2k/(n-1)}.
\]
Use $Q_j$ for the upper tail of $\chi_j^2$ and
$L_j=\int\ph(y)\Phi((y+1)/\sqrt2)^j\,dy$.
With $c_*=2.6$ define $p_M=2\Phi(-M\sqrt{D_0k/n})$ and
$p_U=2\Phi(-U\sqrt{D_0k/n})$. The far and near probabilities of
Section~\ref{B:sec:badtail} may now be bounded by
\begin{align*}
 P_F={}&p_U+(1/c_*+\Phi(-(M-c_*\sqrt2)\sqrt{D_0}))p_M+
 \tfrac2k Q_n(RD_0)+2\Phi(-\sqrt{D_0})\Phi(-A_*\sqrt{D_0}),\\
 P_N={}&2\Phi(-(M-1/\sqrt2)\sqrt{2D_0k/(n-1)})
       +(n-1)p_U L_{n-2}/2\\
       &\qquad +Q_{n-1}((R-1)D_0)L_{n-1}+\Phi(-A_*\sqrt{D_0}).
\end{align*}
The first three terms use separate cutoffs with $c_*$ replacing $3$.
The last uses only the transfer pair. Its standardized sum is normal
and independent of $(X_i-X_j)/\sqrt2$. Thus
\begin{equation}\label{B:eq:midbad}
 n^2\|B_f-B_g\|_F^2\le n^3\langle h_b,T_rh_b\rangle
 \le\epsilon\Lambda_b,\qquad
 \epsilon=kKD_0^{-n/2}(P_F+4\ph(0)e^tP_N)/d .
\end{equation}
The same incidence-matrix argument applies since each transfer has
the same sign and support properties on its own exceptional set.
By the union bound,
\[
 p=k(\Phi(-sM)+\Phi(-sU))+Q_n(R)+kn\Phi(-A_*)/2
 \ \ge\ \Pr(\mathcal B).
\]
We have $\|h_b\|\le\sqrt2\,1_{\mathcal B}$ pointwise. Testing
$B_f-B_g$ against any matrix $A'$ of Frobenius norm one, Jensen's
inequality gives $\mathbb E\exp(.45\|A'Z\|^2)\le\sqrt{10}$ by
diagonalization. A second application conditional on $\mathcal B$ gives
the bound $\sqrt2\,p\sqrt{\log(\sqrt{10}/p)/.45}$ for the centroid
difference, using $p<.001$ and monotonicity. The mass estimate follows
by integration.

\paragraph{A pointwise inequality for the higher cross terms}\label{at:B:20.2}
Set $\lambda=\ph/\Phi$, $\mathcal L=-\lambda'$, $\mathcal J=-\mathcal L'$.
By Section~\ref{B:sec:separable}, $0<\mathcal L<1$ and $\mathcal J\ge0$.
To prove $\mathcal J\le .31$ use
$\mathcal J=\lambda[(z+\lambda)(z+2\lambda)-1]$ on $[-6,10]$.
On each interval of length $.001$, bound $\lambda$ at the left
endpoint and $z+\lambda$ at the right, also bounding
$z+2\lambda$ by their sum. For $z\ge10$, use
$\mathcal J\le4(z+2)^2\ph(z)$. When $z\le-6$ the third central
moment of $z-G$ conditional on $G\le z$ is $\mathcal J$, by
differentiating $\log\int_0^\infty\exp(zy-y^2/2)\,dy$.
This variable is stochastically dominated by an exponential of rate
$6$ by the decreasing density ratio. Hence the central moment is
at most $(6+2)/6^3$.

With $m'=4$ put
\[
 H_0(z)=\frac{a^2}{2(m')^2}\sum_{j=1}^{m'}(2m'-2j+1)
                \mathcal L(z-jaU/m'),\qquad
 H(z)=\Phi(z)^k e^{-R H_0(z)} .
\]
On any surviving transfer from $w$ to $i$ write $u=X_w$, $v=X_i$,
so that $-U\le v<u\le M$ and $u+v\le2W$. Taylor expansion with integral
remainder, $\sum_jX_j=0$ and monotonicity of $\mathcal L$ show that
\[
 \prod_j\Phi(z+aX_j)\ \ge\ \Phi(z)^k e^{-|X|^2 H_0(z)}
 \ \ge\ H(z)\{1+(R-|X|^2)H_0(z)\}.
\]
Indeed $H_0/a^2$ is an upper Riemann sum with the integrated
weights $1-y$ on the four quarters of $[0,1]$.

Define
\begin{align*}
 Q_0(t')&=2n^3\left[r\mu/n-r^2J_2t'-a\int H(z)\mathcal L(z+at')\,dz\right],\\
 \alpha&=2n^3 a\int H H_0\mathcal L,\qquad
 \alpha_+=2n^3 a^2R\cdot .31\int H H_0.
\end{align*}
The signed cross term per unit of transferred mass satisfies
\begin{align}
 2\sum_{j\ge3}(-r)^{j-3}\Pi_j(C_i-C_w)
 \le\int_v^u\big[Q_0(t')+\alpha_+(t')_+
                     -\alpha(R-|X|^2)\big]\,dt' .
 \label{B:eq:mid-line}
\end{align}
In the winning-score integral of Section~\ref{B:sec:uniformcross},
$T_{-r}(C_i-C_w)=a\int_v^u\int\mathcal L(z+at')\prod_j\Phi(z+aX_j)\,dz\,dt'$.
The first two projections are $-(u-v)\mu/n$ and $-J_2(u^2-v^2)/2$.
Subtract these with their powers of $-r$ and use the product
bound with $\mathcal L(z+at')\ge\mathcal L(z)-.31a(t')_+$ in the
radial correction. This gives \eqref{B:eq:mid-line}.

Since $H$ increases, $\int H(z)\mathcal J(z+at')\,dz$ decreases
in $t'$ by translation. It enters $Q_0'$ with positive coefficient
and the rest is constant, so $Q_0$ is concave. Use the minimum
of the tangents at
\[
 (-100,-50,-26,-16,-10,-6,-3,0,4,8,13,20,30,50,80,120)/20 .
\]
Their slopes strictly decrease and the intersections of consecutive
lines are increasing, as checked in \texttt{rad.py}.
Choose $\kappa>5\alpha s^2$. An upper bound $X_0$ on
$Q_0(t')+\alpha_+(t')_++\kappa(t')^2$ throughout $[-U,M]$
is obtained by using the tangent envelope in place of $Q_0$,
evaluating at both endpoints and at every intersection. This follows
from convexity between consecutive breakpoints.

Write $j_0=\alpha s^2$ and choose $W<t_0<M<3t_0$ such that
\begin{align*}
 \lambda_2 s^2(M-t_0)^2
 &<\min\{(\kappa/3-j_0-(2j_0/3)\sqrt{j_0/\kappa})M^3,\,
          2(\kappa W^2-j_0M^2)(M-W)\}.
\end{align*}
For $x=s t_0$ let $\psi(y)=(y-x)_+^2$. We then have
\begin{equation}\label{B:eq:mid-cap}
 \kappa\int_v^u (t')^2 dt'\ \ge\
 \frac{j_0}{2}(u^2+v^2)(u-v)+\lambda_2(\psi(su)-\psi(sv)).
\end{equation}

When $u\le t_0$ the assertion follows from
$u^2+uv+v^2\ge(u^2+v^2)/2$. Suppose therefore that $u>t_0$,
so $v\le2W-u<t_0$. Subtract the first term on the right
of \eqref{B:eq:mid-cap} from the left. If $v\le0$ the difference
is at least $(\kappa/3-j_0)u^3$, since
$(u^2+v^2)(u-v)/2\le u^3+|v|^3$. If $v\ge0$ it is bounded below
by $\int_v^u(\kappa(t')^2-j_0u^2)\,dt'$.
The minimum over $0\le v\le 2W-u$ occurs either at
the left endpoint $v=0$ or at the right endpoint, by concavity.
The former value equals $(\kappa/3-j_0)u^3$, and the latter is
at least $2(u-W)(\kappa W^2-j_0 M^2)$ by averaging. Both
$(u-t_0)^2/u^3$ and $(u-t_0)^2/(u-W)$ increase up to $M$.
This proves \eqref{B:eq:mid-cap}.

\paragraph{Two weighted inequalities on a line}\label{at:B:20.3}
We require sharper cubic control on lines where a threshold is
positive. In the notation of Section~\ref{B:sec:univariatefour} use
$P(t)$ for the column vector of the first four normalized Hermite
polynomials, $w=\int h P\,d\gamma$ for
$h=f-1_{\{t>c\}}$, $0\le f\le1$, and $D_c=cw_0-w_1$.
For a list $v$ of six entries let $S(v)$ have all diagonal
entries one and have upper triangular entries $10^{-4}v$ in lexicographic
order, extended symmetrically. Write
\[
 S_1=S(2602,-934,-1074,4620,-857,4919),\qquad
 S_2=S(3585,135,-1088,5255,-29,5256).
\]
In this display the arguments of $S$ are the entries of its list.
The following two matrix inequalities hold.
\[
 ww^\top\preceq C D_c S_j,\qquad
 \begin{array}{c|c|c}
 j&c\ge c_*&C\\\hline
 1&.75&1.07\\
 2&1.10&.975
 \end{array}
\]
We give the details of the verification as modifications of the
unweighted proof. The matrices satisfy $S_1\succeq I/4$ and
$S_2\succeq I/5$, both are bounded above by $2.1 I$, and
$1.07 S_1\preceq .975 S_2+.23 I$. The checks use leading principal
minors. Write $B=S_j^{-1}$, $d=\sqrt{w^\top B w}$ and
$q(t)=P(t)^\top B P(t)$. In the rest of this paragraph paired
numerical constants refer respectively to $j=1,2$.

For $c\ge c^*=(10,11.5)$ split at $5,c$ and repeat the tail
argument of Section~\ref{B:sec:univariatefour} with the Euclidean norm,
multiplying the final squared estimate by $b_*=(4,5)$.
It yields $d^2\le b_*[1/(c^*-5)+2\|P(5)\|^2\ph(5)+.13^2] D_c$
with coefficient strictly less than $C$. If a counterexample exists,
take a maximizer of $d^2-CD_c$ with positive value, so
$c_*\le c<c^*$. We first check that $d\ge d_*=(10^{-4},10^{-5})$.
For $x_0=(11,12.5)$ and $|t|\le x_0$, bounding each coordinate of
the difference quotient of $P$ by its defining polynomial gives
\[
 \frac{\|P(t)-P(c)\|_B}{|t-c|}
 \le K=(270,400),\quad
 K=(108,160)\ \text{if }c=c_* ,
\]
where $\|v\|_B^2=v^\top Bv$. For example the bounds for the
second-degree numerator $|t+c|$ are $(21,24)$ and the bounds
for $|t^2+tc+c^2-3|$ are $(328,431)$ before normalization.
At $c_*$ these two pairs become $(11.75,13.6)$ and $(130,169)$.
For $|t|>x_0$ use $\|P(t)-P(c)\|_B^2\le 2 b_* t^6/3$,
$|t-c|\ge1$ and Gaussian integration. This gives
\[
 \|w-w_0 P(c)\|_B\le K D_c+10^{-8}\sqrt{D_c}.
\]
The univariate programs check
$2\ph(c)q(c)<(1.03,.955)$ on $[c_*,c^*]$.
If $c>c_*$ then $Cw_0=2\ph(c)P(c)^\top B w$ by stationarity,
so $d\ge d_*$ follows by substitution and $D_c\le d^2/C$.
If $c=c_*$, use $\Delta_0=(.02,.008)$ and
\[
 |w_0|\le\sqrt{2\ph(c_*-\Delta_0)D_c}+D_c/\Delta_0 .
\]
Indeed the absolute difference of the two one-sided masses on the
interval $[c_*-\Delta_0,c_*+\Delta_0]$ is bounded by their maximum,
and each mass satisfies the one-sided bounded density estimate.
The complement costs at most $D_c/\Delta_0$. The programs check
\[
 \sqrt{2\ph(c_*-\Delta_0)q(c_*)}+
 (K+\sqrt{q(c_*)}/\Delta_0)d_*/\sqrt C+10^{-8}<\sqrt C ,
\]
again implying $d\ge d_*$.

For the finite verification replace the polynomial in the first
variation by $Y(t)=2P(t)^\top B w+C(t-c)$. The sign rule and the
root conditions are unchanged except that the necessary second
derivative bound is now $\tau Y'(t)\ge2\ph(t)q(t)$ with
orientation $\tau$. Use $Bw$ in place of $w$ in the cubic identities.

The two scripts \texttt{weighted.py} and \texttt{weighted3.py} apply
the same exclusions as in Section~\ref{B:sec:univariatefour} on
$[c_*,c^*]\times[-9,9]^l$ with $l\le3$ sign changes. For the
boundary $c=c_*$ repeat with that first interval a singleton,
omitting stationarity in $c$. Each coordinate of the moment error due
to truncation is at most $\sqrt{2\Phi(-9)}<5\cdot10^{-10}$.
An additional exclusion applies for one rising change within
$\Delta_0$ of $c$. If $c>9$ all discrepancies lie outside $[-8,8]$, contrary
to $d\ge d_*$ by Bessel and $\sqrt{2b_*\Phi(-8)}<d_*$.
Otherwise, between $c$ and this change the truncated
difference is a single signed interval. By integration on ordered
pairs its squared moment norm is at most
$D_c\sup_t 2\ph(t-\Delta_0)q(t)$ for $t$ in that interval.
Indeed, for the variable farther from $c$ use $d\gamma$ and for
the variable closer to $c$ bound its density by the supremum
of $\ph$ on the interval. The product of the two polynomial norms
is at most the largest $q$ on it. The supremum bound follows since
the interval has length at most $\Delta_0$ and all its points
are positive. The grid tests at step $.001$ give
$2\ph(t-\Delta_0)q(t)<(1.06,.97)$ for
$c_*-\Delta_0\le t\le c^*$.
If the rising change lies above $c$, it is at most $9<c^*$.
Even adding the error $\sqrt{2b_*\Phi(-9)}$ to the norm gives
less than $d$ by $d\ge d_*$ and $D_c<d^2/C$. This proves the
extra exclusion. Together these checks give the two claimed
matrix bounds.

\paragraph{Cubic moments at the projected threshold}\label{at:B:20.4}
For each label $i$ use the standard normal coordinate $y=s X_i$
and write the other centered scores as $X_j=Z'_j-X_i/n$ for
$j\ne i$. Then $Z'$ is standard on the zero-sum space of $n$
coordinates and independent of $y$. The remaining Gaussian coordinates
are auxiliaries. Write $N=n-1$, $c_i=\max_j Z'_j/s$, so $C_i=1_{\{y>c_i\}}$
and $|X|^2=y^2+\|Z'\|^2$. Let
\[
 D_i=\int |y-c_i|\,|h_i|\,d\gamma(y).
\]
At any input the nonwinning labels pay their full gaps divided
by $s$, and the winner pays the outgoing mass times its gap
to the runner-up divided by $s$. Hence $\sum_i\mathbb E D_i\le 2\delta/s$.
For a cubic test polynomial of pure Hermite degree three and unit norm,
write its expansion in $y$ as $P(y)^\top b$. Each $b_j$ has pure degree
$3-j$ in the remaining variables and $\mathbb E\|b\|^2=1$.

\subparagraph*{The lower tail of the threshold.}
Let $\mathcal R(c)$ bound the squared norm restricted to $\{c_i\le c\}$
of any unit polynomial of a single Hermite degree at most three in
the remaining variables. Here and below the event restricts the
integral without renormalizing its measure. The following construction
is implemented in \texttt{rare2.py}. Add a common independent Gaussian
$G/\sqrt n$ to the $n$ entries of $Z'$ to obtain independent standard
coordinates. On the event $G\le-h'$ and $c_i\le c$ they are all at most
$t'=sc-h'/\sqrt n$. Since the polynomial ignores the common
direction, on replacing the inputs by independent normals truncated
above at $t'$ it also ignores their common mean. Denote by $m_j'$
the centered moments of this univariate truncated normal and write
$m'=m_2'\le1$. Then $\mathcal R(c)$ may be taken to be
\begin{align}
 \frac{\Phi(t')^n}{\Phi(-h')}\max\left\{1,\,
  \frac{m_4'-(m')^2+n(1-m')^2}{2},\,
  Z_3\right\},\qquad
 Z_3=\lambda_{\max}
 \begin{pmatrix}(a_1^2+n(m_3')^2)/6&a_1a_2/6\\
 a_1a_2/6&a_2^2/6+a_3\end{pmatrix},
 \label{B:eq:mid-rare}
\end{align}
where
\begin{align*}
 a_1&=\sqrt{m_6'-6m'm_4'+9(m')^3-(m_3')^2}
       +3(1-m')\sqrt{m'},\\
 a_2&=3(1-m')\sqrt{(n-1)m'/3},\qquad
 a_3=\big[m'(m_4'-(m')^2)+(m_3')^2\big]/2 .
\end{align*}
One may also use the trivial upper bound one. We minimize over
$h'\in\{-.5,-.4,\ldots,5.9\}$.

Here is a verification. Expand in the auxiliary Hermite basis first.
For each component use a symmetric tensor of unit Frobenius norm
$T$ in the independent coordinates, contracted with the corresponding
Hermite tensor divided by the square root of the degree factorial.
This polynomial represents the restriction to the centered subspace
by taking the tensor zero on the common direction. Write $V_j$ for
the independent recentered truncated coordinates. Up to degree one
the bound is immediate. The quadratic off-diagonal terms have
squared norm at most their share of the tensor norm, since $m'\le1$.
For the diagonal terms split $V_j^2-1$ into a centered part and a
constant. The squared trace is bounded by $n$ times the sum of the
squared diagonal coefficients. This gives the second entry of the
maximum.

For degree three group the terms by the set of variables having
centered nonconstant factors. Different supports are orthogonal.
Terms with three distinct indices have factor $(m')^3\le1$ in
the squared norm. The terms on pairs are
$3T_{jjl}(V_j^2-m')V_l/\sqrt6$ for $j\ne l$.
For the two orders of a pair the Gram matrix of the products
has diagonal $m'(m_4'-(m')^2)$ and off-diagonal $(m_3')^2$,
giving a contribution at most $a_3 b_2^2$ for
$b_2^2=3\sum_{j\ne l}T_{jjl}^2$. Put $b_1^2=\sum_j T_{jjj}^2$.
The singleton terms, multiplied by $\sqrt6$, are
\[
 \sum_j T_{jjj}\big(V_j^3-3m'V_j-m_3'\big)
       -3(1-m')\sum_j(\operatorname{tr}T)_j V_j .
\]
Here $(\operatorname{tr}T)_j=\sum_l T_{llj}$ has vector norm
at most $b_1+\sqrt{(n-1)/3}\,b_2$ by Cauchy--Schwarz. Thus the
squared singleton contribution is at most $(a_1b_1+a_2b_2)^2/6$.
The constant coefficient contributes at most $n(m_3')^2 b_1^2/6$.
Summing these bounds and the pair bound proves the claimed
eigenvalue estimate, since the share of the tensor on these terms
is $b_1^2+b_2^2$.
\subparagraph*{Using the radius to weight the cubic test.}
Put $\eta=\epsilon/1.6$, $w_*=1-\eta(n-1)>0$ and
$d_*=\alpha s/(2w_*)$. Choose a positive $\ell$ and write
$h_*=\ell+d_*(R-N-6)$. On the support of the transfers,
\[
 A_i=\ell+d_*(R-\|Z'\|^2)\ge\ell .
\]
Define
\[
 B_*=\frac1{h_*}+
 \frac{.12d_*\sqrt{2N+4}+2.1d_*^2(6N+56)/\ell}{h_*^2} .
\]
The preceding weighted bounds give either of two sufficient tests
for controlling the cubic moment.
\begin{align*}
 1.07 B_*+1.3425\mathcal R(.75)/\ell&<1,\\
 .975 B_*+(.23\mathcal R(1.10)+1.3425\mathcal R(.75))/\ell&<1.
\end{align*}
Indeed the conditional moments $w$ of $h_i$ satisfy
$ww^\top\preceq D_i M_i$, where one can choose
\[
 M_i=1.07 S_1+1.3425\, I\, 1_{\{c_i<.75\}}
\quad\text{or}\quad
 M_i=.975 S_2+.23 I\,1_{\{c_i<1.10\}}
                   +1.3425 I\,1_{\{c_i<.75\}}.
\]
This uses the two matrix comparisons above and
$1.07 S_1+1.3425 I\succeq1.61 I$, followed by
\eqref{B:eq:four-moment-bound}. Conditional integration and Cauchy--Schwarz
therefore bound the squared moment against the test polynomial by
\[
 \mathbb E[A_iD_i]\,
 \mathbb E[1_{\{\|Z'\|^2\le R\}}\,b^\top M_i b/A_i].
\]
In expressions with a denominator $A_i$ the integrand is set to
zero off the indicated event. Each term with an indicator of a
lower threshold is handled using $A_i\ge\ell$ and $\mathcal R$.
For the main matrix $S_j$ put $V=\|Z'\|^2-N-6$ and bound
\[
 \frac{1_{\{\|Z'\|^2\le R\}}}{A_i}
 \le \frac1{h_*}+\frac{d_* V}{h_*^2}
       +\frac{d_*^2 V^2}{\ell h_*^2}.
\]
This follows from the exact quadratic remainder of the reciprocal,
and off the event $V>0$. We have
\begin{align*}
 \mathbb E[b^\top S_j b]&=1,\quad
 \mathbb E[V b^\top S_j b]\le .12\sqrt{2N+4},\quad
 \mathbb E[V^2 b^\top S_j b]\le 2.1(6N+56).
\end{align*}

To see this, use orthogonality for the first assertion. On pure degree
$j'$ in the $N$ active coordinates multiplication by
$\|Z'\|^2-N$ splits into the Laplacian, the scalar $2j'$ and the
adjoint of the Laplacian, by the Hermite recurrence. Through
degree three the norm of the Laplacian is at most $\sqrt{2N+4}$.
Indeed its squared norm at degree two is $2N$, and at degree three
use the commutator $[\nabla^2,(\nabla^2)^*]=2N+4j'$ at degree one,
where $\nabla^2$ here denotes the scalar Laplacian. The commutator
also follows directly from the recurrence. Thus the adjoint has
squared norm at most $4N+16$ through degree three. For the bound
linear in $V$ the diagonal terms are nonpositive, and the remaining
terms pair degrees differing by two. These have matrix entries
of absolute value less than $.12$ and can be bounded using
$2xy\le x^2+y^2$. Finally the sum $2N+4+4N+16+36$ bounds the squared
norm of multiplication by $V$ on each pure degree in question.
All these assertions extend to the auxiliary coordinates by expanding
in their Hermite basis. This proves the bounds for both matrices.

It follows by duality, with $c_3=2\ell/s$, that
\begin{align}
 E_3(h)&\le\sum_i\mathbb E[A_iD_i]\notag\\
 &\le c_3\delta+
 \frac1{w_*}\mathbb E\sum_{i\ne w}g_i(u-v)
 \left[\alpha(R-|X|^2)+\frac{j_0}{2}(u^2+v^2)\right],
 \label{B:eq:mid-c3}
\end{align}
where $w$ is the winner and $u=X_w,\ v=X_i$ inside the sum.
In fact the two endpoint values of $\|Z'\|^2$ on a transfer are
$|X|^2-s^2u^2$ and $|X|^2-s^2v^2$, and the winner's gap to the
runner-up is at most $u-v$. The earlier bound
$\sum_{j=0}^3 E_j(h)\le3.22\delta$ also holds by the same conditioning
and \eqref{B:eq:four-moment-bound}.

\paragraph{The quadratic term in the new centroid directions}\label{at:B:20.5}
Let $u_i^*$ be the unit directions of the original frame, so
$\langle u_i^*,Z\rangle=sX_i$, and write $u_i$ for the unit
directions of the centroids of $g$. Put $v_i=u_i-u_i^*$ and
$V_0=k^2/(.7m^2)$. For two vectors of lengths $a,b$ the squared
distance is at least $ab$ times the squared distance of their unit
directions. Since $r_{i,g}\ge .7$ and the original lengths are
$m/k$, this gives $\sum_i\|v_i\|^2\le V_0 E_1(h)$.

Choose the random label with probabilities $g_i$, and let $Y$ be
the selected value of $\langle u_i,Z\rangle$ and $Y_*=s\max_j X_j$.
Apply \eqref{B:sel} to $\psi(y)-y^2$ with derivative at least $-2x$.
Since $m-\mathbb E Y=m(\xi_g+v_g)/2$, this gives
\[
 \lambda_2(\mathbb E Y^2-\mathbb E Y_*^2)\ge
 -C_0(\xi_g+v_g)+\lambda_2(\mathbb E\psi(Y)-\mathbb E\psi(Y_*)),
 \qquad C_0=\lambda_2 x m.
\]
By convexity the last difference before multiplication by $\lambda_2$
is at least
\[
 \mathbb E\sum_{i\ne w}g_i[\psi(sv)-\psi(su)]+
 \sum_i\mathbb E\big[g_i\psi'(sX_i)\langle v_i,Z\rangle\big] .
\]
Write $v_i=-(\|v_i\|^2/2)u_i^*+v_i^\perp$. For the parallel
part use $\int y\psi'(y)\,d\gamma(y)=2\Phi(-x)$ and $0\le g_i\le1$,
which gives a lower bound $-\Phi(-x)\sum_i\|v_i\|^2$.
For the perpendicular part replace $g_i$ by $h_i$ by symmetry of
$C_i$. We claim
\[
 \left|\int h_i \psi'(y)\,d\gamma(y)\right|
 \le \omega\sqrt{D_i},\quad
 \omega=\sqrt{8\ph(y_*)(y_*-x)^2}+2\sqrt{\ph(x)-x\Phi(-x)},
 \quad y_*=(x+\sqrt{x^2+8})/2.
\]
The two sides of the threshold have opposite signs, so we need
only bound each side separately.

On $y<c_i$ order pairs $y\le z<c_i$ in the square of the integral.
Bound $\psi'(y)\psi'(z)\ph(z)$ by $4\sup_z(z-x)_+^2\ph(z)$,
which yields the first summand after taking a square root.
On $y>c_i\ge0$ take the constant part $\psi'(c_i)$ and use the
one-sided density bound with density at most $\ph(c_i)$,
again giving the first summand. The remainder is bounded by
$2\min(y-c_i,(y-x)_+)$, so Cauchy--Schwarz gives the second
summand. This proves the claim.

Using $\sum_i\mathbb E D_i\le2\delta/s$ and Cauchy--Schwarz over
the perpendicular coordinates and the labels, the perpendicular
terms lose at most $\omega\sqrt{2\delta V_0 E_1(h)/s}$.
With $d_1=\sqrt{2\mu V_0/n}$, put
\[
 c_\delta=\lambda_2\omega d_1/\sqrt{2s},\qquad
 c_1=\lambda_2 V_0\left(\Phi(-x)+\omega/(d_1\sqrt{2s})\right).
\]
Combining the arithmetic-geometric mean inequality with
\eqref{B:second} proves
\begin{align*}
 n(E_2(g)-E_2(C))\ge{}&
 -C_0(\xi_g+v_g)+n\|\Pi_2g-B^*\|_2^2
 -c_\delta\delta-c_1 E_1(h)\\
 &\quad-\lambda_2\mathbb E\sum_{i\ne w}g_i[\psi(su)-\psi(sv)] .
\end{align*}

\paragraph{Combination and verification}\label{at:B:20.6}
Use Section~\ref{B:sec:localenergy} with \eqref{B:eq:midbad},
bounding the mixed term by
$1.6\Lambda_b+\eta n^3\sum_{j\ge0}r^j E_j(h)$.
This leaves $(2-1.6-\epsilon)\Lambda_b$ from the bad region,
changes the mass coefficient to $b=1-\eta$, and preserves a
nonnegative quartic. The threshold argument there gives
$\sum_{j\ge5}r^{j-3}E_j(h)\le(6.17/n^2)\delta$.
Keeping $E_2(g)-E_2(C)$ separately, \eqref{B:eq:local-joint}
gives the following estimate for the cubic and error terms.
\begin{align*}
 \eta n^2 E_1(h)+\eta n E_2(h)+(1+\eta) E_3(h)
 &\le \eta(n^2-n) E_1(h)
       +3.22\eta n\delta+w_* E_3(h) .
\end{align*}
In \eqref{B:eq:mid-c3} the radius term cancels the credit
from \eqref{B:eq:mid-line}. The term in $(u^2+v^2)/2$ and the
loss from $\psi$ are covered by \eqref{B:eq:mid-cap}.
Finally $E_1(h)=2\mu\delta/n-F\xi_g$. Thus, with
\begin{align*}
 A&=1+[c_1+\eta(n^2-n)]/n^2,\\
 L&=X_0+c_\delta+w_*c_3+3.22\eta n+
             (1+\eta)6.17/n^2+2n\mu(A-1),
\end{align*}
the resulting lower bound is \eqref{B:eq:mid-local-final}
with its last line replaced by $-L\delta+(2-1.6-\epsilon)\Lambda_b$.
By the polar correction of Section~\ref{B:sec:localenergy} with
$\sigma=.05\mu/n$ and \eqref{B:eq:midbad},
\[
 \delta\le\frac{\mu}2\left(2(1-\sqrt{1-\xi_g})+
              \frac{\sqrt{1-\xi_g}}n\mathcal U_g\right)
              +\frac{\epsilon}{2n^2\sigma}\Lambda_b .
\]
The verifier checks $L\epsilon/(2n^2\sigma)<2-1.6-\epsilon-.3$,
giving the claim.

\subparagraph*{Reproducibility.}
The script \texttt{mid\_local/verify.sh} uses 128-bit balls in
the weighted tests and 112 bits otherwise. In \texttt{acb.integral}
the integrands use entire functions and divisions. Denominator
balls containing zero require subdivision. Indeterminate integrals
cannot pass. Truncate Gaussian moments and rank integrals to
$[-14,14]$ with error $10^{-25}$ by the tail bound $50z^2\ph(z)$.
In the tangent estimates the range
is $[-2,10]$ with absolute error $10^{-14}$ for each integral before
scaling. On the negative tail the integrand is bounded by $\Phi(z)^k$,
and $\int_{-\infty}^{-2}\Phi(z)^k dz\le\Phi(-2)^{17}\ph(2)$.
On the positive tail every integrand has a factor
$\mathcal L(z+h)$ or $\mathcal J(z+h)$ with $|h|\le7/\sqrt{288}<.42$.
Either is bounded there by $4(z+3)^2\ph(z-.42)$, whose integral
from $10$ is less than $10^{-14}$. These bounds follow by direct
substitution of $\lambda=\ph/\Phi$. The moments in
\eqref{B:eq:mid-rare} are evaluated by the Gaussian integration by
parts recurrence for moments truncated at $t'$, then recentered.

In \texttt{rad.py}, bisection nominates $\ell$ for the two tests
separately. Final checks require no monotonicity. Test
$\kappa=.075,.076,\ldots,.200$ with the strict tests for $\kappa,t_0$.
The script \texttt{genrad.py} checks the table, of which only
$A,C_0,b,L,p,B$ and the enclosures of $\mu,\nu$ are used later.

\paragraph{Additional local estimates at sixteen and seventeen labels}\label{at:B:20.7}
\label{B:sec:mid-local-small}
At $k=16,17$ use \texttt{small.csv} with the same rounding rules.
The modifications below prove \eqref{B:eq:mid-local-final} under
$r_{i,g}\ge .8$ with $.1\Lambda_b$ in place of $.3\Lambda_b$.

\subparagraph*{Scalar parameters and the cross term.}
Use
\[
 M=5.62,\quad W=4.12,\quad U=6.13,\quad R=2k+39,
 \quad c_*=2.65,\quad \beta=.075/n .
\]
Replace $1.6$ by $1.88$ throughout the mixed-term bound and $\eta$,
and $.7$ by $.8$ in $V_0$. Take $m'=12$ in $H_0$, retain
$H=\Phi^k\exp(-R H_0)$ and put
$\alpha=1.034\cdot2n^3a\int H H_0\mathcal L$.
In \eqref{B:eq:mid-line} replace $Q_0(t')+\alpha_+(t')_+$
by the maximum over $j=0,1$ of
\[
 2n^3\left[r\mu/n-r^2 J_2 t'
   -a\int H(z)(1+jR H_0(z))\mathcal L(z+at')\,dz\right]
      +j R\alpha .
\]
After the radial credit the upper bound is affine in $R-|X|^2$,
so it suffices to test the endpoints. Both functions are concave
since $H(1+R H_0)$ also increases. Use tangents at multiples of $1/4$
in $[-6,6]$, add $\kappa(t')^2$ and take the larger bound for $X_0$.
The proof of \eqref{B:eq:mid-cap} permits $(\kappa/3-j_0)M^3$ as the
first entry of the minimum defining the $t_0$ test.

\subparagraph*{A Fourier estimate of the threshold restriction.}
We use the following upper bounds for $\mathcal R(c)$.
\[
\begin{array}{c|cc}
 k&c=.75& c=1.1\\ \hline
 16&.0151&.148\\
 17&.0107&.129
\end{array}
\]
Fix $c$ and put $T=sc$. Let
\[
 f_j(t)=\int_{-\infty}^{T}x^j e^{itx}\ph(x)\,dx,\quad f=f_0,\qquad
 \mathfrak A(q)=\sqrt{2n/\pi}\operatorname{Re}\int_0^\infty f(t)^n q(t)\,dt .
\]
For the complex functional with moments $f_j/f$ write
$m',h',o',p'$ for its centered moments of orders $2,3,4,6$.
Multiplication by $f^n$ cancels all denominators. To obtain
the restricted squared norm of a polynomial in centered scores,
apply $\mathfrak A$ to its second moment under the product
functional. Indeed condition $n$ independent normals on zero sum,
so the restriction becomes $G_i\le T$ for every $i$. Fourier
inversion in the sum, divided by its density at zero, gives
the formula. Convolution of the truncated polynomial densities
gives continuity and the bounds below ensure absolute convergence.
Translation invariance, a polynomial identity valid over $\mathbb C$,
permits subtraction of the common complex mean.

In the expansion by supports used for \eqref{B:eq:mid-rare} we
may now evaluate all inner products by $\mathfrak A$. In particular,
different supports still have zero product integral, since this
cancellation holds algebraically before integration. A sufficient
restriction bound is the maximum of
\[
 \mathfrak A(1),\quad \mathfrak A(m'),\quad
 \mathfrak A((m')^2),\quad\mathfrak A((m')^3),\quad
 \frac{\mathfrak A(o'-(m')^2)+n\mathfrak A((1-m')^2)_+}{2},
 \quad\lambda_{\max}\begin{pmatrix}A'&Z'\\Z'&B'\end{pmatrix}.
\]
Here $x_+=\max(x,0)$ is applied after computing the real integral.

For $y'=o'-3(m')^2$ the entries of the two by two matrix are
\begin{align*}
 A'&=\tfrac16\mathfrak A\big(p'-6m'o'+9(m')^3+(n-1)(h')^2
                 -6(1-m')y'+9(1-m')^2m'\big),\\
 B'&=\tfrac12\left(\mathfrak A\big(m'(o'-(m')^2)\big)
       +|\mathfrak A((h')^2)|+(n-1)\mathfrak A((1-m')^2m')_+\right),\\
 Z'&=\tfrac16\sqrt{(n-1)/3}\,
       \mathfrak A\big(-3(1-m')y'+9(1-m')^2m'\big).
\end{align*}
Indeed the first five bounds in the maximum follow from the
constant, linear, distinct-index quadratic and cubic terms, and
the diagonal quadratic, respectively. In the cubic calculation
use the earlier symmetric tensor notation, with $v_j=T_{jjj}$
and $w_j=\sum_{l\ne j}T_{llj}$. Thus $\|v\|=b_1$ and
$\|w\|\le\sqrt{(n-1)/3}\,b_2$. The pair terms cost at most
the first two terms of $B'$ times $b_2^2$, including the prefactor
$1/2$. Before the factor $1/6$, the singleton squared terms are obtained
by expanding
\[
 (p'-6m'o'+9(m')^3-(h')^2)\|v\|^2
 -6(1-m')y'\langle v,v+w\rangle
 +9(1-m')^2m'\|v+w\|^2.
\]
The constant term adds at most
$n b_1^2\mathfrak A((h')^2)_+/6$ after integration.
For these four cases the script checks $\mathfrak A((h')^2)>0$.
Together this gives the bound
$A'b_1^2+2|Z'|b_1b_2+B'b_2^2$. The sign of the off-diagonal entry
does not affect the largest eigenvalue.

The script \texttt{fourier.py} uses
\[
 f=e^{-t^2/2}\Phi(T-it),\qquad
 f_j=it f_{j-1}+(j-1)f_{j-2}-T^{j-1}\ph(T)e^{itT}
\]
with the term of index $-1$ omitted. These identities follow from
Gaussian integration by parts and analytic continuation.

Complex ball quadrature on $[0,12]$ is used for each real integral
individually, adding error $10^{-8}$ for the remaining ray.
For $0\le j\le6$ and $t>0$ integration by parts gives
$|f_j(t)|\le4^j/t$. For $j=0$ use $2\ph(0)<1$, and for $j\ge1$
bound the numerator by
$T^j\ph(T)+j\mathbb E|G|^{j-1}+\mathbb E|G|^{j+1}\le4^j$,
using $0<T<1.2$. Expanding the centered moments by the binomial
theorem, an order-$j$ centered moment multiplied by $f^j$ has
absolute bound $8^j t^{-j}$. Each integrand before the constant
$\sqrt{2n/\pi}$ therefore has absolute bound $100\cdot 8^6 t^{-n}$.
Here the sum of the absolute coefficients in each combination of
moment products is below $100$ and their total moment orders are
at most six. The resulting tail bound is at most
$3.3\cdot100\cdot8^6/(14\cdot12^{14})<10^{-8}$.

\subparagraph*{Radius weight and verification.}
Use the second matrix test in the cubic estimate. We may replace
$.12,2.1,6N+56$ in $B_*$ by $.014,1.014,6N+20$, respectively.
Indeed only entries of $S_2$ joining equal parities contribute
under an even weight. The two off-diagonal entries joining like
parities have absolute values $.0135,.0029$, so the corresponding
matrix has operator norm at most $1.014$. The squared norm of
multiplication by $V$ for active degrees zero through three is
bounded, respectively, by $2N+36$, $2N+20$, $6N+12$ and $6N+20$,
using the same recurrence but retaining the degree in the scalar
term $2j'-6$. All are at most $6N+20$ here.

For terms with a threshold indicator only, replace the factor
$1/\ell$ in the second matrix test by
\[
 \frac1{h_*}+\frac{4.3d_*+150d_*^2/\ell}{h_*^2},
\]
retaining $1/\ell$ inside $B_*$. After expansion in auxiliary variables,
each scalar test in $Z'$ has pure Hermite degree $j\le3$. On a ray
it is $(r')^e q((r')^2)$ with $e=j\bmod 2$ and $\deg q\le1$.
The increasing radial weight $1/\max(\ell,A_i)$ dominates the
reciprocal on the support. Restricting to the initial interval
allowed by the threshold can only decrease its average under the
Gaussian radial measure times the squared test. Cross multiplication
covers zero integrals.

Under the factor $(r')^{2e}$ the unrestricted law of $t=(r')^2$
is $\chi^2_b$, $b=N+2e$. By the same quadratic majorant it suffices
to bound the averages of $V=t-N-6$ and $V^2$ with weight $q(t)^2$.
In the basis $1,(t-b)/\sqrt{2b}$ the two moment matrices are
\[
 D=\begin{pmatrix}b-N-6&\sqrt{2b}\\
   \sqrt{2b}&b-N-2\end{pmatrix},
 \qquad D^2+\operatorname{diag}(0,4(b+2)).
\]
These follow from the first four moments of $\chi^2_b$.
For $N=14,15$ and $e=0,1$ their top eigenvalues are respectively
below $4.3$ and $150$, by the quadratic formula. This proves
the claimed weight bound, which now multiplies each of the two
restriction estimates.

The script \path{base/mid/small/verify.sh}
runs \texttt{fourier.py} and \texttt{verify\_small.py}, using the
same ball arithmetic as in the local calculation above. The left
tail in the tangent integrals now costs at most
$\Phi(-2)^{15}\ph(2)$, still below $10^{-14}$, and
$aU\le 6.13/\sqrt{224}<.42$ on the right. The common estimates for
the hazard function and the two weighted univariate inequalities
come from the preceding local calculation. No other change is needed.

\subsubsection{Combining the estimates for the finite range}\label{at:B:21}
\label{B:sec:midfinish}

We keep the signed price term and exploit the zero sum of the second
projections. All intervals are closed and the bounds are independent
of the number of auxiliary coordinates.

\paragraph{Normalization}\label{at:B:21.1}
Use $n=k-1$ and $H,T,e,B,P$ from Section~\ref{B:sec:close},
$p=n/k$, $r=k/(k-2)$, $\delta=\operatorname{diag}H$ and
$J_0=rP\operatorname{diag}(\delta)P$. As in the price interpolation,
$J_0$ has diagonal $\delta$ and squared norm $re^2$, while $H-J_0$
is the orthogonal projection onto symmetric matrices with zero
diagonal and row sums. Thus $re^2\le T\le n(n-1)$, the last
bound by positivity and trace $n$ of $P+H$.
We use the scaled variables
\begin{align*}
 X&=n^2\xi,\qquad Y=2n^2(1-\sqrt{1-\xi}),\qquad
 X=Y-Y^2/(4n^2),\\
 W_i&=n(r_i-1)/\sqrt k,\qquad V=\|W\|^2=n^2v,
 \qquad Z_i=n(kp_i-1)/\mu,\qquad Z=\|(Z_i)_i\|=nz/\mu.
\end{align*}
Here $\langle W,Z\rangle$ pairs the two vectors, $m=\mu/\sqrt p$
and $F=\mu^2/n$.

Assume \(S(f)\le S(C)\). Lemma~\ref{B:lem:midentry} and, for \(k<18\),
the variant in Section~\ref{B:sec:cost-small}, give upper bounds
\(\bar v,\bar z,\bar\xi\). We have \(\xi\ge-v\) by the
maximum comparison, so take \(\lambda=\max(\bar v,\bar\xi)\).
The verifier checks \(\lambda<.02\). In particular \(B\ne0\).
For each entry profile, division by \(F\) and deletion of the
nonnegative residual give
\begin{equation}\label{B:eq:centry}
 aX+bZ^2-cV+2u\langle W,Z\rangle\le d .
\end{equation}
These are the normalized coefficients of the entry estimates.
Through $25$ add the profiles of Sections~\ref{B:sec:dual}
and \ref{B:sec:ax17} when the initial $\xi$ bound permits.
At $16$ use Section~\ref{B:sec:shift16} on its stated $T,e$ boxes.

\paragraph{A second use of the length test}\label{at:B:21.2}
For $v\le v_1$, $\sqrt{kv_1}<1$ and $j\ge1$, repeat the
rescaling of Section~\ref{B:sec:close} with $a_i=b_i/\|b_i\|$,
$t_i=1+j(r_i-1)$ and $b_i'=(m/k)t_i a_i$. Use coefficients
$\beta,\theta,\epsilon$ on a certified symmetric interval of
radius exceeding $j\sqrt{kv_1}$, hence $t_i>0$. In \eqref{B:eq:midentrydiag}
keep the signed term $-2\theta\sum_i(r_i'-1)z_i/\sqrt k$
from the linear prices. Multiplying by $n^2$ gives
\begin{equation}\label{B:eq:rescaled-mid}
 X\ge D V-2u_1\langle W,Z\rangle-b_1 Z^2-d_1,
\end{equation}
where
\[
 D=\beta j^2-(j-1)^2,\quad u_1=\mu\theta j,\quad b_1=0,\quad d_1=n^2\epsilon .
\]
In particular whenever \(b>a b_1\), \eqref{B:eq:centry} gives
\[
 \left(aD-c-\frac{(u-a u_1)^2}{b-a b_1}\right)n^2 v
 \le d+a d_1.
\]
We repeatedly improve the upper bound on \(v\) with this inequality
when the coefficient is positive. All applications satisfy \(a>0\).

\paragraph{Entry at the additional small integers}\label{at:B:21.3}
\label{B:sec:cost-small}
For $16,17$ the programs in \texttt{extra} recheck the signs and
ranges of the moment, width, conditional and tail calculations.
We use the initial quadratic form of Section~\ref{B:sec:midentry}
with \(h=2.40,H=1.40\). At \(\theta=.9\) replace the crude
odd-energy estimate by \eqref{B:eq:oddbound17} in the form
\[
 \sum_{j\ge3,\ j\ {\rm odd}}n^{3-j}E_j(f)
 \le \theta^{-3}\big(H_o+K_o z^2/k^2-\theta F(1-\xi)\big).
\]
Thus in the original starting form replace the \(F\) subtracted
in \(A\) by \(F/\theta^2\), subtract \(K_o/(k^2\theta^3)\)
from \(B\), and replace \(1/2-F+1/(2n^2)\) in \(E\) by
\((H_o-\theta F)/\theta^3\). The width parameters for level zero
are \(x_0=.35,\ a_0=.97,\ a_1\) given in the width script,
with \(x\)-mesh \(1/600\) up to 5. This gives \(z<.20\).
We may now use the joint conditional estimate with parameters
\[
 (t,u,b,j,h_-,\gamma_0,kp_{\max})
 =(1.34,1.10,1.30,1.80,1.74,3.60,1.20).
\]
To sharpen the width estimate use \eqref{B:width} with
$r_i'=1+j_i(r_i-1)\ge0$ and unchanged directions. Choose $j_i\ge1$
on each panel, taking $j_i=1$ unless the panel lies below one.
Thus $\sum_i(r_i'-1)\le0$. Use level-zero prices. Since $a_1>V(x_0)$,
on $x\le x_0$
\[
 \sum_i(P_i'-V(x)d_i'/2)
 \le p\frac{a_1^2}{4a_0}\sum_i(r_i'-1)^2
\]
by the same positive-part estimate as in \eqref{B:eq:midwidth}.
Consequently, if \(\beta_i,\theta_i\) are the panel coefficients
at the trial lengths, we have
\begin{align*}
 \xi&\ge\sum_i\{[(\beta_i-\epsilon_2)j_i^2-(j_i-1)^2]w_i^2
               -2j_i\theta_i w_i z_i\}-\epsilon_0,\\
 \epsilon_2&=\frac{p a_1^2}{2a_0\mu}\Phi(x_0)^k ,
\end{align*}
with \(w_i=(r_i-1)/\sqrt k,\ z_i=kp_i-1\).
The script \texttt{project.py} minimizes tabulated lower bounds over
all panels crossed by the trial interval and encloses the prices.
It selects one multiplier per original panel with positive first
Schur complement, using both complements for that same choice.
Use the $v,z,\xi$ bounds in \texttt{extra}, this conditional
profile and the axial profile in \texttt{start}.

\paragraph{Two ways of controlling the diagonal}\label{at:B:21.4}
From \(r_i^2=(1-\xi)(1+\delta_i/p)\), orthogonal projection off the
constant vector gives
\begin{equation}\label{B:eq:mid-e}
 e\le\frac{n\sqrt{v_1/k}(2+\sqrt{k v_1})}{1-\lambda}.
\end{equation}
Suppose now \(e\le e_1<p\). Define
\[
 v_-=\frac{1-\lambda}{(1+\sqrt{1+e_1/p})^2},\qquad
 v_+=\frac{(1+\lambda)^2}{(1+\sqrt{(1-\lambda)(1-e_1/p)})^2},
 \qquad \omega=\max(1-2\sqrt{v_-},2\sqrt{v_+}-1).
\]
Then
\begin{align}
 v_- k e^2&\le V\le v_+(k e^2+n^2\xi^2),\label{B:eq:mid-V}\\
 \big|2\langle W,Z\rangle-\sqrt{k}\langle\delta,Z\rangle\big|
 &\le\sqrt{k}\,\omega e Z.\label{B:eq:mid-cross}
\end{align}
For the upper bound, divide \(r_i^2-1\) by \(1+r_i\), using
\(\sum_i\delta_i=0\) when squaring the numerator. For the other two
bounds write \(W_i\) as a constant plus
\(\sqrt k\,\delta_i\sqrt{1-\xi}/(1+\sqrt{1+\delta_i/p})\).
The multiplier after \(\sqrt k\,\delta_i\) is between
\(\sqrt{v_-}\) and \(\sqrt{v_+}\). Pair with \(\delta\) and with
the centered vector of mass errors, respectively.

\paragraph{The quadratic residual in the local estimate}\label{at:B:21.5}
When \(T<1\) and \(e\le e_1<p\), the span of the centroids has
dimension \(n\). Choose this span in \eqref{B:second}. Denote the matrix
of the unit rows \(a_i\) by \(R\), and put
\[
 Q=\operatorname{diag}\big(\sqrt{1+\delta_i/p}\big),
 \quad P_Q=I-(Q\mathbf1)(Q\mathbf1)^\top/k,\quad
 R_*=pR R^\top-P_Q.
\]
Here \(Q\mathbf1\) spans the kernel of \(R^\top\) and has squared
length \(k\), so that \(\|R_*\|_F=\|pR^\top R-I_n\|_F\).
As \(\sum_i\Pi_2 g_i=0\), the definitions of \(B_i^*,c_2\)
in \eqref{B:second} give
\[
 \frac nF\|\Pi_2 g-B^*\|^2
 \ \ge\ \frac n{kF}\left\|\sum_i B_i^*\right\|^2
 =\frac{\lambda_2^2}{2kp^2\mu^2}\|R_*\|_F^2 .
\]
Indeed the normalized second Hermite polynomials identify
\(a_i a_i^\top\) isometrically with \(h_2(a_i\cdot X_{\rm in})\)
in the symmetric matrix norm, where \(X_{\rm in}\) is the Gaussian input.
The identity \(P+H=Q P_Q Q+Q R_* Q\) allows projection onto the
symmetric matrices with zero diagonal and zero row sums. In \(Q P_Q Q\)
the diagonal part disappears, and the only remaining term comes
from \(-\delta\delta^\top/(kp^2)\). Hence
\[
 \sqrt{T-r e^2}\le e^2/(kp^2)+(1+e_1/p)\|R_*\|_F .
\]
By the elementary weighted square inequality, for \(s_0=.01\),
\begin{equation}\label{B:eq:sumcredit}
 \frac nF\|\Pi_2 g-B^*\|^2
 \ \ge\ G_0\left[(1-s_0)(T-r e^2)
        -\frac1{s_0}\left(\frac{e_1}{kp^2}\right)^2e^2\right],
 \qquad G_0=\frac{\lambda_2^2}{2kp^2\mu^2(1+e_1/p)^2}.
\end{equation}

\paragraph{Width inequalities with signed mass errors}\label{at:B:21.6}
Our width tests all have the form
\begin{equation}\label{B:eq:widthsigned}
 Y\ge K_1 T+\beta_1 k e^2-\ell\langle\delta,Z\rangle
          -\ell' e Z-\epsilon_1 Z^2.
\end{equation}
Here are the exact coefficients for the covariance interpolation.
Use a row \(h,d_0,b_0,K,G\) of \eqref{B:eq:mid-width}, writing \(G=D_0\),
and \(a_*=(\nu-1)/\mu\). For the price estimate in
\eqref{B:eq:mass-width} take
\[
 B_0>0,\quad U=\exp(\sqrt2\,B_0r a_*+B_0^2/2),\qquad
 z p U<\mu B_0 .
\]
The last check uses the bound \(\bar z+\sqrt2 k\,\Pr(\mathrm{bad})\)
for both stages. Let \(0<t<1,\ 0\le\sigma\le1,\ \theta\ge0\),
\(q=(1-t)\sigma/t\), \(g_*=t(1+\theta+q)\). Require
\[
 \sigma r e_1<1,\quad g_* e_1\le d_0,\quad
 t^2(T-r e^2)+(r-1)g_*^2e^2\le h^2 .
\]
If \(\theta>0\), also require \(\sqrt{T_1}+\theta r e_1<1\). Then
\begin{align*}
 K_1&=tK,\qquad \ell=p(2 b_0 g_*/t-q r a_*),\quad
 \ell'=p q r\sqrt2 B_0,\quad \epsilon_1=(1-t)U p/(tk),\\
 \beta_1&=\frac{Gg_*^2p^2}{t}-\frac{tKr}{k}
  -\frac{(1-t)\sigma^2 r p U}{t(1+\sqrt{1-\sigma r e_1})^2}
  -B_\theta .
\end{align*}
Take \(B_\theta=0\) if \(\theta=0\), and otherwise set
\[
 B_\theta=\frac{1.02\,\theta^2rp}
  {(\sqrt{1-\sqrt{T_1}}+\sqrt{1-\sqrt{T_1}-\theta r e_1})^2}.
\]
For \(\theta=0\) this follows from the proof of \eqref{B:eq:mass-width},
multiplying by \(n^2\) and keeping the signed price term before
Cauchy--Schwarz. For general \(\theta\), interpolate between
\(P+H+\theta J_0\) and \(P+\sigma J_0\). The interpolated increment is
\(t(H-J_0)+g_*J_0\), with the displayed diagonal and off-diagonal bounds.
The support at the first endpoint is at least
\[
 \mu\sqrt{1-\xi}\left(1-\frac{\|A_1-A_0\|_F^2}{2n}\right),
 \quad A_1=\sqrt{P+H+\theta J_0},\quad A_0=\sqrt{P+H}.
\]
Indeed the centroid matrix has polar form
\(\mu\sqrt{1-\xi}\,A_0 O/n\), where \(OO^\top=P\)
after adjoining auxiliary dimensions as necessary. Test \(A_1 O\)
against the given partition and use
\(\operatorname{tr}(A_i^2)=n\). On \(\mathbf1^\perp\),
\[
 A_1(A_1-A_0)+(A_1-A_0)A_0=\theta J_0 .
\]
Taking the inner product with \(A_1-A_0\) bounds its norm by
\(\theta\sqrt r e\) divided by the sum of the two indicated
square roots, since \(\|J_0\|_{\rm op}\le r e\). This proves the
extra debit using \(\sqrt{1-\xi}\le1.02\).
We also use the length interpolation above, with its own coefficients
in \eqref{B:eq:widthsigned}.

\paragraph{From the original assignment to the localized one}\label{at:B:21.7}
For an initial coarse bound on \(T\), take \(T\ge x^2\) and use
\(t=t_*/\sqrt T,\ \sigma=\theta=0\), with \(0<t_*<x,\ t_*\le h,\)
\(t_*e_1\le x d_0\). This application only needs the bound
\eqref{B:eq:mid-e} on \(e\). For \(Gp^2>rK/k\) we can drop the
nonnegative diagonal term. With \(Z_*=n\bar z/\mu\) this gives
\[
 Y\ge (t_*K-p U Z_*^2/(kt_*))\sqrt T-2b_0p e_1 Z_* .
\]
For a positive slope and a positive right side at \(x\), use
\(X\ge(1-\lambda)Y\) together with
\(aX\le d+(c+u^2/b)n^2v_1\) from \eqref{B:eq:centry}. When these
bounds contradict each other we reduce the cap on \(T\) to \(x^2\).
This is the test called \texttt{large}.

Below the resulting cap the test in the next subsection excludes
successive intervals down to the transition value \(T_b\) given
in the verification record. Consequently \(T_f\le T_b\).
For the local calculation change the partition to \(g\) as in the
local estimate. The record checks
\((1-\lambda)(1-\sqrt{T_b})>.0025\).
Let \(B_0'\) bound \(\|B_g-B_f\|_F\), as supplied by that estimate.
The following bounds on passing to \(g\) suffice.
\[
 \lambda\gets\lambda+2B_0'/F,\quad
 v_1\gets(\sqrt{v_1}+B_0'/\sqrt F)^2,\quad
 T_1\gets\left(\sqrt{T_b}+
       \frac{4nB_0'}{\sqrt{F(1-\lambda_{\rm old})}}\right)^2 .
\]
Indeed row lengths change in Euclidean norm by at most $B_0'$.
For $\lambda,T_1$ use the Bessel and normalized Gram estimates
of Section~\ref{B:sec:localenergy}. The updated values satisfy
$T_1<1$, $\lambda<.02$ and $\sqrt{k v_1}<.30$, so $r_i>.70$.
At $16,17$ the checker requires $\sqrt{k v_1}<.20$, giving $r_i>.80$.

\paragraph{The final two-variable check}\label{at:B:21.8}
Both estimates now have the common form
\begin{equation}\label{B:eq:energy-fin}
 aX-\frac L{2n\mu}Y+bZ^2-cV+2u\langle W,Z\rangle
       -R_1 T-R_2 e^2+\mathcal E_b\le d .
\end{equation}
For \(f\) use \eqref{B:eq:centry} with \(L=R_1=R_2=\mathcal E_b=0\).
For \(g\), divide the local lower bound for \(n^3(S(f)-S(C))\)
by \(F\), including \eqref{B:eq:sumcredit}, to get
\begin{align*}
 c&=C_0/(n\mu^2),\quad a=A_{\rm loc}-c,\quad
 b=p^2 b_{\rm loc},\quad u=d=0,\quad \mathcal E_b=.1\Lambda_b/F,\\
 R_1&=\frac{L\sqrt{1+\lambda}}
        {2\mu}\left(\frac{\eta}{(1+\sqrt{1-\sqrt{\eta T_1}})^2}+\frac{1-\eta}{4}\right)-(1-s_0)G_0,\qquad
 R_2=G_0\left((1-s_0)r+\frac{e_1^2}{s_0 k^2p^4}\right).
\end{align*}
Here \(L\) is the local debit coefficient and \(\eta=(n-1)/n\).
Since the \(n\) eigenvalues of \(H\) on \(\mathbf1^\perp\)
sum to zero, the sum of the squares of the negative eigenvalues is
at most \(\eta T\). Indeed the positive sum has magnitude at least the
negative Euclidean norm, and uses at most \(n-1\) terms. Apply
\((1-\sqrt{1+x})^2=x^2/(1+\sqrt{1+x})^2\) on each eigenspace,
using \(x\ge-\sqrt{\eta T_1}\) for the negative terms and the
factor \(1/4\) for the others. This gives the stated \(R_1\).

For an optional \(x\in[0,a)\), substitute \eqref{B:eq:rescaled-mid} for
\(xX\). This replaces
\[
 (a,b,c,u,d)\gets (a-x,b-x b_1,c-xD,u-xu_1,d+x d_1).
\]
In the notation after this replacement, let \(c_+=\max(c,0)\) and
\(v_c=c_+v_++(c-c_+)v_-\).
Since \(|Y|\le1.02 n^2\lambda,\ |\xi|\le 1.01|Y|/n^2\),
\eqref{B:eq:mid-V} implies, for some \(J\) in the interval
\[
 J\in a-\frac L{2n\mu}
   +[-1,1]\cdot1.02\lambda(a/4+1.03 c_+v_+),
\]
that
\(aX-\frac L{2n\mu}Y-cV\ge JY-k v_c e^2\).
For instance, one may take the less favorable endpoint for the
actual sign of \(Y\). The verifier requires \(J>0\) on this entire
interval. Substitute \eqref{B:eq:widthsigned}, use \eqref{B:eq:mid-cross},
and minimize over \(Z\), requiring \(b-J\epsilon_1>0\). We find
\begin{align}
 C_1 T+C_2 e^2+\mathcal E_b&\le d,\qquad C_1=J K_1-R_1,\label{B:eq:last-affine}\\
 C_2&= k(J\beta_1-v_c)-R_2
 -\frac{(|J\ell-u\sqrt k|+J\ell'+|u|\sqrt k\,\omega)^2}
         {4(b-J\epsilon_1)} .\notag
\end{align}
In particular this last test does not require \(\xi\) or \(c\) to
be positive.

\subparagraph*{Verification and equality.}
In \texttt{mid/finish.py}, \texttt{diagonals} gives the rescaling tests,
\texttt{rules} and \texttt{mid\_width/perimeter.py} give the covariance tests,
and \texttt{energies} gives the coefficients leading to \eqref{B:eq:last-affine}.
Each test, including its range conditions,
uses ball arithmetic. Rounding to a trial interpolation parameter
is followed by checking all hypotheses. A call to \texttt{cover}
covers the polygon
\[
    T_0\le T\le T_1,\qquad e_0^2\le e^2\le\min(e_1^2,T/r)
\]
by bisection of one of the intervals until the following check
succeeds. A box with \(r e_0^2>T_1\) is empty. In any other box
with \(T_0>0\), the program finds a test for which the lower endpoints
of \(C_1,C_2\) give \(C_1 T+C_2 e^2>d\) throughout. This requires
only the two ends of the feasible \(T\) interval and possibly the
kink at \(r e_1^2\), since the minimizing \(e^2\) is one endpoint
of its interval. With \(T_0=0\) the program uses no positive share
of the rescaled test, and verifies \(d=0,\ C_1>0,\ C_1+C_2/r>0\).
No fixed truncation error is used here.

The transition values \(T_b\) are \(.35\) for \(k=16\),
\(.36\) for \(k=17\), \(.37\) for \(k=18,19\), and \(.42\)
for \(20\le k\le50\). The numbers of calls to the box test at
\(16,17,18,19\) are \(139,33,31,17\), respectively, including
intermediate boxes. All checks succeed, so that \eqref{B:eq:last-affine} forces \(T=e=0\)
for \(g\), and \(\mathcal E_b=0\). Before minimizing, the strict
quadratic coefficient forces \(Z=0\). Then \(Y\ge0\) by
\eqref{B:eq:widthsigned} and \(Y=0\) by positivity of \(J\).
With \(\Lambda_b=0\), the polar estimate gives zero loss of linear
score. Thus \(g=C\) by uniqueness of the winner almost surely,
and \(f=C\) as well since the bad-region score of each nontrivial
transfer is strictly positive off the ties. This finishes the proof.
\hfill\(\square\)

\clearpage
\section{The tetrahedron}\label{sec:topic:T}
\subsection{The cut endpoint for four labels}\label{sec:T}

\subsubsection{Statement and plan of proof}\label{at:T:1}\label{T:sec:statement}
Use standard Gaussian measure $\gamma_n$, fuzzy partitions $f$ and
stability $S_\rho$ of the guide. Write $T_\rho g(x)=\E[g(Y)\mid X=x]$.
For four labels, take $V$ with rows $v_i^T$ and let $\Phi$ choose the
largest $v_i\cdot x$ in three standard coordinates, where
\[
 2V=\begin{pmatrix}1&1&1\\1&-1&-1\\-1&1&-1\\-1&-1&1\end{pmatrix},
 \qquad \alpha=\frac{\arccos(-1/3)}{\pi^{3/2}} .
\]
Throughout the four-label arguments put
\[
 Z_f=\E[X(V^Tf(X))^T],\quad B=(Z_f^TZ_f)^{1/2},\quad
 D=3\alpha^2-\alpha\operatorname{tr}B.
\]
Set $S_*=S_{-1/3}(\Phi)$ and $\Delta=S_{-1/3}(f)-S_*$.
\begin{theorem}\label{T:thm:main}
For every $n\ge1$ and every such $f$, without constraints on its masses,
$D\ge0$ and
\[
 \Delta\ \ge\
 \min\left\{\frac{D^2}{60000\alpha^2},\,\frac1{600000}\right\}.
\]
Equality in $S_{-1/3}(f)\ge S_*$ holds precisely when $f$ equals
$\Phi$ on three orthonormal coordinates up to relabelling and null sets.
In particular equality requires $n\ge3$.
\end{theorem}

This is the four-label endpoint of the Isaksson--Mossel
comparison \cite{IM}. The reference value satisfies
$0.1425121342513536502<S_*<0.1425121342513536503$.
We divide at $D_0=.0097$. For $D\ge D_0$,
Sections~\ref{T:sec:compact}--\ref{T:sec:supports} bound the odd Hermite
levels and reduce to two coordinates or a subdivision in the six
entries of $B$. For $0<D\le D_0$, Sections~\ref{T:sec:score}--\ref{T:sec:scalar}
charge the quadratic noise term to the costs of six transfers and
their first normal moments. Sections~\ref{sec:N4} and \ref{sec:P4} reuse these estimates.
All terminating decimal bounds are rational. Section~\ref{T:sec:verification}
lists the verification procedure.

Write $\phi,\Ncdf$ for the standard Gaussian density and CDF.
For $\exp(tx-t^2/2)=\sum_{j\ge0}\He_j(x)t^j/j!$, products of
$\mathsf h_j=\He_j/\sqrt{j!}$ form the orthonormal Hermite basis.
The generating function gives the multiplier $\rho^d$ in degree $d$.

\subsubsection{The large-displacement estimate}\label{at:T:2}\label{T:sec:compact}
Put $r=1/3$, $p=\E f$, $q_f=V^Tf$ and $\eta=V^Tp$. Since
$V^TV=I$, $VV^T=I-\mathbf1\mathbf1^T/4$, the mass penalty is
$J=\|\eta\|^2=\sum_i(p_i-1/4)^2$.
By polar decomposition choose coordinates with $Z_f$ equal to $B$
on its first three rows and zero elsewhere. Extend the partial
isometry to three orthonormal columns if necessary, adding unused
dimensions. On these active coordinates $X'$ write $C_i$ for the
winning cones and $q=V^T\Phi$. The centroid block of $q$ is
$\alpha I$ by Section~\ref{T:sec:reference}. Thus
$D=\alpha\E[\max_i v_i\cdot X'-q_f\cdot X']\ge0$, with equality
precisely for $\Phi$ since ties have measure zero.

Denote the total energy of the cells in degree $j$ by $E_j(f)$
and put $e_j=E_j(\Phi)$. Positive degrees have the same energy
for $f$ and $q_f$. In particular,
\[
 E_0(f)=1/4+J,\quad E_1(f)=W=\operatorname{tr}(B^2),\quad
 e_1=F=3\alpha^2,\quad \sum_jE_j(f)=\E\sum_i f_i^2\le1 .
\]

\paragraph{The signed estimate}\label{at:T:2.1}
Set $t=4657/5000$,
$a=1-r^2/t^2$, $b=2.97$ and $c=0.26666288$.
For all masses,
\begin{equation}\label{T:eq:signedcc}
 3\Delta\ \geq\ c-aW+b\|\eta\|^2+
 \sum_{j\geq2,\ j\ne3} w_j E_j(f),\qquad
 w_j=\begin{cases}r^{j-1}& j\text{ even},\\
 r^2(t^{j-3}-r^{j-3})&j\geq5\text{ odd}.
 \end{cases}
\end{equation}
Indeed let $J_s(p,p)$ denote the Gaussian lower-orthant probability with
both quantiles $p$ and correlation $s$, and set
$h(p)=(J_t(p,p)-J_{-t}(p,p))/2$.
Borell's two-set inequality \cite{Borell} bounds the $i$th cell's
agreement from above at $t$ by $J_t(p_i,p_i)$ and, by reflection and
complementation on one side, from below at $-t$ by $J_{-t}(p_i,p_i)$.
For fractional cells use independent thresholds
$\Ncdf(X_{n+1})\le f_i(X)$ and $\Ncdf(Y_{n+2})\le f_i(Y)$ in the enlarged
correlated pair. Subtraction gives $\sum_{j\ {\rm odd}}t^j E_j(f)
\le\sum_i h(p_i)$.
Let $u=1/4$, $H=4h(u)$ and $K=4(h'(u)-H)$. We have
\[
 h(p)\leq h(u)+h'(u)(p-u)+K(p-u)^2.
\]
To see this, write $z$ for the standard Gaussian quantile of $p$ and
$e=\sqrt{(1-t)/(1+t)}$. Direct differentiation gives
$h'(p)=\Phi_{\rm N}(ez)-\Phi_{\rm N}(z/e)$ and
$h''(p)=e\exp(tz^2/(1+t))-e^{-1}\exp(-tz^2/(1-t))$,
where $\Phi_{\rm N}$ is the normal distribution function.
Thus $h''$ decreases on $(0,1/2)$, so the divided Taylor remainder
$\int_0^1(1-v)h''(u+v(p-u))\,dv$ is at most its value $K$ at $p=0$.
Reflection $h(1-p)=h(p)$ and $h'(u)+K/2>0$ extend the bound to $[1/2,1]$.
Summing cancels the linear term. Hence
\[
 \sum_{j\ {\rm odd}}t^jE_j(f)\le H+KJ,\qquad
 H=\frac1\pi\int_{-\arcsin t}^{\arcsin t}
 \exp\left(-\frac{(\Ncdf^{-1}(u))^2}{1+\sin s}\right)\dd s ,
\]
where the integral follows by differentiating the orthant probability
in correlation as in Section~\ref{T:sec:bivar}. Eliminate the negative
cubic term in
$3\Delta=3(1/4-S_*)+3J-W+\sum_{j\ge2}(-1)^jr^{j-1}E_j(f)$
by subtracting $r^2/t^3$ times the nonnegative slack in the odd bound.
This gives \eqref{T:eq:signedcc} since
$3-K/(9t^3)>2.9760$ and $3(1/4-S_*)-H/(9t^3)>.26666288$.
The checker uses complex ball quadrature for $H$ and the expansion
through degree 24 with tail $3^{-25}$ for $S_*$.

\paragraph{Reference Hermite moments}\label{at:T:2.2}\label{T:sec:reference}
The reference energies have a one-dimensional recurrence.
Take a common independent normal $X_0$ and, in this calculation,
write $Y_i=X_0/2+v_i\cdot X'$. These four scores are independent
standard normals.
For a multi-index $(h,j,k,l)$ of positive degree, integrate the three
losing coordinates against their Hermite polynomials up to $Y_1=x$.
Each positive losing degree $s$ gives $-\phi(x)\operatorname{He}_{s-1}(x)$
and degree zero gives $\Phi_{\rm N}(x)$. If all losing degrees vanish,
one integration by parts gives $3\operatorname{He}_{h-1}(x)$ against
$\phi^2\Phi_{\rm N}^2$. Consequently the winner coefficients use
only the moments
\[
 J_{q,m}=\int x^m\phi(x)^q\Phi_{\rm N}(x)^{4-q}\,dx,\qquad
 J_{q,m}=\frac{m-1}{q}J_{q,m-2}+\frac{4-q}{q}J_{q+1,m-1}
\]
for $q=2,3,4$ and $m\geq1$, omitting zero terms.
For $q=2$, normalizing $\phi(x)^2$ gives the law $N(0,1/2)$.
Comparing this normal to two independent standard normals produces a
bivariate orthant probability of correlation $1/3$. Thus
$J_{2,0}=(1/4+\arcsin(1/3)/(2\pi))/(2\sqrt\pi)=\alpha/4$.
Reflection and elementary Gaussian integrals give
$J_{3,0}=1/(4\pi\sqrt3)$ and
$J_{4,0}=1/(4\sqrt2\,\pi^{3/2})$. At degree one the winning coordinate
has moment $3\alpha/4$ and each losing coordinate has moment
$-\alpha/4$. Since $X'=V^TY$, multiplying these moments by $V^T$
gives $\E[X'1_{C_i}]=\alpha v_i$, as claimed. Summing squares divided by the multi-index
factorials and multiplying by four yields the reference energies.

\paragraph{A common two-coordinate test}\label{at:T:2.3}
The following test also applies to all fourteen comparisons in
Section~\ref{sec:N4}. From a bound
$\mathcal F\ge c-aW+bJ+vE_2(f)$ with $a,b>0$, $v\ge0$, we obtain
\begin{equation}\label{T:eq:rankcc}
 \mathcal F\ge c-a_0\lambda_{\min}(B)^2-4g\sup_{0\le s\le1/2}T(s).
\end{equation}
Project onto the two leading left singular directions of $Z_f$.
For each cell take orthonormal axes $X_i,Y_i$ there with centroid
pointing along $X_i$ (arbitrarily if zero). The radius
$R=(X_i^2+Y_i^2)^{1/2}$ is common to all cells. Put
\[
 L=R^2/2-1,\quad \zeta=R/\sqrt2,\quad
 x_i=\E X_i f_i,\quad y_i=\E(X_i^2-Y_i^2)f_i,\quad \ell_i=\E Lf_i .
\]
Then $\sum_i x_i^2=W-\lambda_{\min}(B)^2$ and
$E_2(f)\ge\sum_i(y_i^2/4+\ell_i^2)$ by orthonormality of $L$
and $(X_i^2-Y_i^2)/2$ in each cell.

Choose $a_0\ge a$, $0\le\delta<1/2-1/\sqrt{2\pi}$,
$g\ge a_0/(1-4a_0\delta^2/v)$ with positive denominator, a radial
price $M$ and affine prices $u_s,w_s$. For $v=0$ take
$\delta=w_s=0$ and set their squared quotients by $v$ to zero.
With $Z=X_i-\delta(X_i^2-Y_i^2)$ define
\begin{equation}\label{T:eq:Tcc}
 T(s)=2\E(sZ-M\zeta-u_s-w_sL)_+
       +\tfrac12(M\sqrt\pi/2+u_s)+g(u_s^2/b+w_s^2/v)-s^2 .
\end{equation}
Completing a square yields
$a_0x_i^2-vy_i^2/4\le g((\E Zf_i)_+)^2$.
Indeed the left side is nonpositive if $x_i-\delta y_i<0$, since
$x_i\ge0$. Also $\E Zf_i\le 1/\sqrt{2\pi}+\delta<1/2$
by $\E(Y_i^2-X_i^2)_+\le1$. Hence the positive-part square equals
$\sup_{0\le s\le1/2}(2s\E Z f_i-s^2)$. With $h_i=p_i-1/4$,
\[
 2s\E Zf_i-s^2-2M\E[\zeta(f_i-1/4)]-(bh_i^2+v\ell_i^2)/g
 \le T(s).
\]
This follows by bounding $(sZ-M\zeta-u_s-w_sL)f_i$ by the positive
part, using $\E\zeta=\sqrt\pi/2$ and completing squares in $h_i,\ell_i$.
Taking suprema separately and summing cancels the radial price,
proving \eqref{T:eq:rankcc}.

\subparagraph*{Quadrature for both applications.}
Since $T(s)+s^2$ is convex, the maximum on $s=j/100$, $0\le j\le50$,
plus $.01^2/4$ bounds $\sup T$. At radius $R$ the integrand before
taking the positive part is $c'+A\cos\theta-B'\cos(2\theta)$, where
\[
 c'=-MR/\sqrt2-u_s-w_s(R^2/2-1),\quad A=sR,\quad B'=\delta sR^2.
\]
For $A=0$ use $(c')_+$. Otherwise intersect
$c'+B'+Ax-2B'x^2>0$ with $[-1,1]$ in $x=\cos\theta$
(a linear test if $B'=0$). An empty interval gives zero, and on the
resulting interval $[l,h]$ the positive-part angular mean is
\[
 \pi^{-1}\left[
 c'(\arccos l-\arccos h)+A(\sqrt{1-l^2}-\sqrt{1-h^2})
 -B'(l\sqrt{1-l^2}-h\sqrt{1-h^2})\right].
\]
Interpolate the means at the 801 radii $j/100$ on $[0,8]$.
In both applications $M>0$, $|u_s|<.20$, $|w_s|<.082$,
$\delta s+|w_s|/2<.087$. The last bound controls the quadratic
coefficient for fixed angle, so adding $.087\cdot .01^2/4$ to the
interpolant suffices by convexity of the positive part. Integrate
the linear hats against $R e^{-R^2/2}\dd R$. For $R\ge8$ use
$R^2$ as majorant, costing $66e^{-32}$.

\subparagraph*{Endpoint.}
For $\mathcal F=3\Delta$, \eqref{T:eq:signedcc} gives $v=1/3$.
Take $a_0=.872$, $\delta=.09$, $g=.953$, $M=.253$,
$u_s=.74(s-M)$, $w_s=.32(s-M)$.
The program \file{planar_bound.py} verifies the upper bound $.06432$ at each node (largest value below $.064262$),
so $\sup T\le.064345$. For $\lambda_{\min}(B)\le.156$ we get
$3\Delta\ge .26666-.872(.156)^2-4(.953)(.064345)>.000155$.

\paragraph{An unrestricted compact comparison}\label{at:T:2.4}
We next prove $3\Delta>5\cdot10^{-6}$ whenever $D\geq .0097$,
so by the two-coordinate test we can assume $B\succeq .156 I$.
For unit $x$, the scalar $x\cdot q_f$ lies in
an interval of length at most $\sqrt2$, so
$x^TBx=\mathbb E[(x\cdot X')(x\cdot q_f)]\leq 1/\sqrt\pi$ by
splitting according to the sign of $x\cdot X'$. Thus $B\preceq .6 I$.
For a coordinate unit vector the interval has length one,
giving $B_{jj}\leq 1/\sqrt{2\pi}$. Permuting coordinates and
changing an even number of signs preserve the tetrahedral vertex set.
By simultaneous input and output action take
$B_{11}\geq B_{22}\geq B_{33}$ and $B_{12},B_{13}\geq0$.
All off-diagonal entries have modulus at most $(.6-.156)/2=.222$
by subtracting the midpoint of the spectral interval. The six
coordinates $x=(B_{11},B_{22},B_{33},B_{12},B_{13},B_{23})$
therefore lie in the closed box
\[
 [.156,.4]^3\times[0,.222]^2\times[-.222,.222].
\]

Write $q_d$ for the degree-$d$ projection of $q$.
For a field $j$ choose symmetric matrices $C_{j,d}$ of degrees
$d\geq2$, $d\ne3$, symmetric $Z_j$ and $\xi_j\in\mathbb R^3$.
Put $H_j=\sum_d C_{j,d}q_d$ and $G_j=2Z_jX'+\xi_j-4H_j$.
The field support bound means
\begin{equation}\label{T:eq:fieldcc}
 \mathbb E\big[\max_i v_i\cdot G_j-q\cdot G_j\big]\leq\varepsilon_j.
\end{equation}
Each $\mathbb E q_dq_d^T$ is $(e_d/3)I$ by even sign changes and
coordinate permutations. Since $q_f$ is in the convex hull of the
vertices pointwise, \eqref{T:eq:fieldcc} gives
\[
 4\mathbb E[H_j\cdot q_f]\geq
 R_j(B,\eta)\colonequals
 \frac43\sum_d e_d\operatorname{tr} C_{j,d}
 -\varepsilon_j+2\operatorname{tr}\big(Z_j(B-\alpha I)\big)+\xi_j\cdot\eta.
\]
The eight field orbits use these upper bounds.
\[
\begin{array}{c|cccccccc}
 j &0&17&188&248&260&264&40^*&64^*\\
 \varepsilon_j&.020432&.0004&.006973&.007471&.006187&.00209&.003439&.002953
\end{array}
\]
Indices start at zero. Fields 188 and 212 share an orbit.
Use $P_j$ for the affine field with $C_d=0$, $Z=A_{j-295}/2$ and
$\xi=\zeta_{j-295}$ from the affine price table.
Using $G_j$ for the original field with index $j$, the two new fields
are
\begin{align*}
 G_{40}^*&=.16G_{17}+.042(G_{15}+G_{16})+.12(G_{248}+G_{251})
    +.12(P_{5743}+P_{5744}),\\
 G_{64}^*&=.54G_{17}+.2G_{260}+.11(G_{264}+G_{265})
    +.132(P_{3967}+P_{3968}).
\end{align*}
The files \file{extra.py} and \file{bound.py} use their signed
permutations in rows 40--51 and 64--75, integrating the combined
polynomials directly for sharper bounds. Orbits are matched by
exact rational signed permutations of $(C_{j,d},Z_j,\xi_j)$,
discarding precisely zero degree blocks.

The remaining rows $R_j$ satisfy $R_j(B,\eta)\leq0$ on the feasible
domain and have all $C_{j,d}=0$. The affine support rows are
$\operatorname{tr}(A_jB)+\zeta_j\cdot\eta-U_j$,
where $U_j$ bounds $\mathbb E\max_i v_i\cdot(A_j X'+\zeta_j)$.
Other rows impose
\[
 .0097\leq F-\alpha\operatorname{tr}B\leq .354,\qquad
 B_{11}\geq B_{22}\geq B_{33},\qquad B_{jj}\leq 1/\sqrt{2\pi}
\]
and $.156\leq y^TBy/\|y\|^2\leq .6$ for primitive integer vectors
$y\in[-4,4]^3$ with first nonzero coordinate positive.
The upper displacement bound follows from $F<.354$ and $B\succeq0$.

For nonnegative multipliers $\lambda_j$ put
$C_d=\sum_j\lambda_j C_{j,d}$ and
$\sum_j\lambda_jR_j=K_0+u\cdot x+v\cdot\eta$.
Completing the square in \eqref{T:eq:signedcc} against
$4\mathbb E[(\sum_d C_d q_d)\cdot q_f]$ and minimizing the mass
quadratic without constraints gives on a closed box $[l,h]$
\begin{align*}
 3\Delta\ \geq\ &
 c+K_0-\frac{\|v\|^2}{4b}
 -\frac43\sum_d\frac{e_d}{w_d}\|C_d\|_F^2\\
 &+\sum_{k=1}^6\min_{z\in\{l_k,h_k\}}
      \{u_kz-a\omega_k z^2\},\qquad
 \omega=(1,1,1,2,2,2).
\end{align*}
Indeed the square completion pays
$4\,\mathbb E\|C_d q_d\|^2/w_d$ in degree $d$. All cross terms
are present. The quadratic in each coordinate is concave, which
justifies taking its endpoints independently.

The checker \file{compact_check.py} reads \file{closed_tree.txt} in
preorder. Each split visits both closed midpoint halves, lower first.
Each leaf supplies nonnegative rational multipliers for the displayed
test. Directed evaluation gives a minimum exceeding $5.03\cdot10^{-6}$
over 2,763 leaves (5,525 nodes, depth 36, 325 affine prices).
With the support bounds below and \eqref{T:eq:rankcc}, this proves
$3\Delta>5\cdot10^{-6}$ for $D\ge .0097$.

\subsubsection{Verification of the supporting inequalities}\label{at:T:3}\label{T:sec:supports}
All field and affine inputs in \texttt{coefficients.json} are rational.
The upper bounds in \eqref{T:eq:fieldcc} are obtained by direct
integration, and the affine support bounds are checked separately.

\paragraph{Polynomial supports by positive interpolation}\label{at:T:3.1}
In each degree $d$, the recurrence above gives the coefficients of the
projection of the first winning indicator in the four independent
coordinates $Y_i$. Its leading homogeneous part is
\[
 \sum_{|m|=d} \frac{\mathbb E[1_{C_1}\operatorname{He}_m(Y)]}{m!}Y^m.
\]
The projection commutes with orthogonal transformations. Since the winner
is independent of the common coordinate $X_0$, so is this projection.
Substitute $Y_i=v_i\cdot X'$ into the leading part, and replace each
resulting monomial $(X')^a$ by $\operatorname{He}_a(X')$. This gives the
entire projection since a polynomial in the $d$th chaos is determined by
its degree-$d$ part. The other cells follow by even sign changes.
This construction in \texttt{fields.py} gives the full tensor Hermite
coefficients of $G=G_j$. The checker also recovers the squared norms
$e_d$ independently from those tensors.

Write $G(x)=\sum_{|\nu|\le d}g_\nu\operatorname{He}_\nu(x)$, where
$d\le14$. Put $M(z)=\max_i v_i\cdot z$. The integral of $q\cdot G$
is exactly $2\alpha\operatorname{tr}Z_j-(4/3)\sum_l e_l\operatorname{tr} C_{j,l}$.
It suffices to bound the integral of $M(G)$. Outside $[-11,11]^3$ this
costs at most
\[
 \left(3\operatorname{erfc}(11/\sqrt2)
       \sum_\nu \nu!\|g_\nu\|^2\right)^{1/2}<10^{-10}
\]
by Cauchy--Schwarz.
On each one-dimensional mesh interval $[l,h]$ put
$u=(x-l)/(h-l)$ and use the Bernstein polynomials
$B_i(x)=\binom di u^i(1-u)^{d-i}$. The Bernstein coefficient of $x^a$ is
\[
 c_i(x^a)=\binom da^{-1}
 \sum_{b=0}^a\binom ib\binom{d-i}{a-b}h^bl^{a-b}.
\]
Indeed, of $d$ independent draws taking values $l,h$ with mean $x$,
condition on exactly $i$ high draws and average the product of the first
$a$. Use this formula linearly for the Hermite polynomials and let
$U_{a,i}=c_i(\operatorname{He}_a)\int_l^h B_i\,d\gamma_1$, including the
interval in the index $i$. These moments use only polynomial integration
against a Gaussian density by parts. Adjacent endpoint columns can be
merged since their coefficient vectors agree before multiplication by
the weights. Reflect the grid in zero using Hermite parity.
By positivity, convexity and homogeneity,
\begin{equation}\label{T:eq:bern}
 \int_{[-11,11]^3} M(G)\,d\gamma_3
 \le \sum_{i,j,k} M\left(\sum_{a,b,c} g_{abc}
             U_{a,i}U_{b,j}U_{c,k}\right).
\end{equation}
This upper bound applies on boxes meeting any number of tie surfaces.

Starting at $l=0$, take $h$ to be the smaller of $11$ and
$l+(1+l^2/6)/m$ rounded up to the next multiple of $10^{-5}$.
The checker uses $m=14$ for representative 0, $m=8$ for
$40^*,64^*$, and $m=10$ for $17,188,248,260,264$.
The three nested sums in \eqref{T:eq:bern} are evaluated by
\texttt{poly.cpp}, using the identity
$2M(x,y,z)=\max(x+|y+z|,|y-z|-x)$.

\subparagraph*{Rounding bounds.}
The one-dimensional calculations and the chaos coefficients use
400-bit ball arithmetic. For the final tensor contraction only, the
checker \texttt{bound.py} verifies absolute conversion errors of at most
$10^{-15}|v|+10^{-95}$ for every input $v$ to binary64, magnitudes
below $10^{20}$, at most $N=16384$ columns, and
\[
 \sum_{a,b,c}\|g_{abc}\|_1
 \left(\sum_i|U_{a,i}|\right)\left(\sum_j|U_{b,j}|\right)
 \left(\sum_k|U_{c,k}|\right)<1000 .
\]
Here is a forward error bound for the supplied loops with round to nearest
and no reassociation across the nested loops. Each elementary product
in this last display has four factors before summation.
The $10^{-95}$ absolute terms cost less than $10^{-12}$ in total even
with $10^5N^3$ products, using the magnitude bound on the other
three factors. The relative conversion errors cause a factor of at most
$(1+10^{-15})^4$. Each contraction uses a dot product of length at most
15. The sums of nonnegative maxima are grouped in blocks of 128, then
added over the remaining two indices. Fewer than $40000$ rounding
steps occur on any path from a product to the result. At each signed
addition the absolute majorants add, while maximum and absolute value
have Lipschitz constant one in the sup norm. Thus expansion of the
standard rounding bounds gives total error at most
\[
 1000\left((1+10^{-15})^4(1+2^{-53})^{40000}-1\right)+10^{-11}<10^{-8}.
\]
The small additive allowance also covers subnormal errors, each
below $10^{-307}$ before propagation through at most three remaining
factor multiplications. Overflow is excluded by the same magnitude
and term counts. Adding $2\cdot10^{-8}$ to the contracted value pays
both this rounding error and the Gaussian tail.

\paragraph{Affine supports by integration on tie planes}\label{at:T:3.2}
For an affine row let $a_i=A v_i$, $q_i=v_i\cdot\zeta$, and
$F(s)=\mathbb E\max_i(a_i\cdot X'+s q_i)$. For a pair $i<j$ put
$L=\|a_i-a_j\|$, $n=(a_i-a_j)/L$, $u=(q_i-q_j)/L$. For the other two
indices $k$ write $a_i-a_k=m_k n+\ell_k w_k$, $w_k\perp n$ unit,
$\ell_k>0$. Let $r'$ be the inner product of the two $w_k$, and $b,d$
the two values $(q_i-q_k-u m_k)/\ell_k$. None of the denominators vanish
in the data. Conditional on $n\cdot X'=-su$, the chance that this pair
wins is $P(s)=\Phi_2(sb,sd;r')$, a bivariate normal CDF. In particular
$P(0)=1/4+\arcsin(r')/(2\pi)$. Gaussian integration by parts on the
four cones at $s=0$ and differentiation of the moving cells give
\[
 F(0)=\sum_{i<j}L\phi(0)P(0),\qquad
 F''(s)=\sum_{i<j}\frac{(q_i-q_j)^2}{L}\phi(su)P(s).
\]
Indeed $F'(s)$ averages the prices of the winners, and the flux of
winning probability across each face is $u\phi(su)P(s)$. Intersections
of two distinct tie planes have codimension two and give no first
derivative term. At zero the probability of cell $i$ is
\[
 \frac18+\frac1{4\pi}\sum_{k<l,\ k,l\ne i}
 \arcsin\frac{\langle a_i-a_k,a_i-a_l\rangle}
 {\|a_i-a_k\|\|a_i-a_l\|},
\]
by expanding the three sign indicators.

To compute $F(1)=F(0)+F'(0)+\int_0^1 (1-s)F''(s)\,ds$, use
\[
 P'(s)=b\phi(sb)\Phi_{\rm N}\big(s(d-r'b)/\sqrt{1-(r')^2}\big)
 +d\phi(sd)\Phi_{\rm N}\big(s(b-r'd)/\sqrt{1-(r')^2}\big).
\]
The program \texttt{affine.py} checks $x^2/2<6$ for each argument slope
$x$ in the densities and CDFs. For $0\le s\le1$, the degree-192
Maclaurin polynomial of $\phi(sx)$ has error at most $\epsilon=6^{97}/97!$
and absolute value below one. Integrating gives a CDF error below
$4\epsilon$, since $|x|<4$. Substitution then costs $40\epsilon$ for
$P'$ and hence for $P$. The remaining density product costs at most
$41\epsilon$ including this error. Integrate the polynomials without
truncation and add this last allowance before multiplying by each face
factor. All 5,808 rows pass in 227 symmetry classes, with slack
greater than $3.44\cdot10^{-8}$.

\subsubsection{Small displacement and the exact score}\label{at:T:4}\label{T:sec:score}
We give the transfer calculation for $0<|\rho|\le1/3$, using
$\rho=-1/3$ for the endpoint. For $e=(i,j)$, $i<j$, take the
orthonormal axes $(v_i-v_j)/\sqrt2$, $v_i+v_j$, $(v_k-v_l)/\sqrt2$
with $k<l$ the other labels. In the corresponding coordinates $u,w,z$
the scores are $w/2\pm u/\sqrt2$ and $-w/2\pm z/\sqrt2$. Set
\begin{align*}
 q_e&=\ind_{C_i} f_j-\ind_{C_j} f_i,&
 j_e&=\E[u q_e],& D_e&=c_*j_e,\quad c_*=\sqrt2\alpha,\\
 G_{\rho,e}&=T_\rho(\ind_{C_i}-\ind_{C_j})/\rho,&
 \Lambda_e&=\E[q_e G_{\rho,e}].
\end{align*}
Then $|q_e|\le1$, $u q_e\ge0$ and $q_e$ vanishes on
$|u|<T(w,z)=(|z|-\sqrt2 w)_+$, even with all auxiliary coordinates
fixed. Since choosing $j$ in $C_i$ costs $c_*u$, $\sum_eD_e=D$.
Substitute $h=f-\Phi=\sum_{i<j}q_{ij}(e_j-e_i)$ to obtain
\begin{equation}\label{T:eq:localid}
 \frac{S_\rho(\Phi)-S_\rho(f)}{\rho}
 =2\sum_e\Lambda_e-\mathcal A(h),\qquad
 \mathcal A(h)=\rho^{-1}\sum_i\langle h_i,T_\rho h_i\rangle .
\end{equation}
The left side at the endpoint is $3\Delta$. The active first moments
of $V^Th$ form $B-\alpha I$ and its auxiliary first moments vanish.
We call symmetry of the former and vanishing of the latter the polar
conditions.

\paragraph{Scaling and an inverse moment}\label{at:T:4.1}
Write $G_e=G_{-1/3,e}$, $y=(u,w,z)$. For $0<r'\le1/3$, put
$\sigma'=\sqrt{1-(r')^2}$, $a'=r'/\sigma'$ and $\theta=\sqrt8\,a'$.
The cones are homogeneous and interchanged by reflection in $u$, so
\[
 G_{-r',e}(y)=\frac{G_e(\theta y)}{3r'},\qquad
 G_{r',e}(u,w,z)=G_{-r',e}(u,-w,-z).
\]
Indeed at negative correlation the winner is evaluated at $Y-a'y$
for $Y=(U,W,Z)$ standard Gaussian. For $u\ge0$, translating its density
and pairing the cones gives
\[
 G_{-r',e}(y)=\frac{2}{r'} e^{-(a')^2|y|^2/2}
 \E\big[\ind_{C_i}(Y)\sinh(a'uU)e^{-a'(wW+zZ)}\big]
 \ \ge\ \frac{c_*u}{\sigma'} e^{-(a')^2|y|^2/2-\theta Aw}.
\]
Here $\sinh s\ge s$ for $s\ge0$ and Jensen's inequality uses weight
$U\ind_{C_i}$ of mean $\alpha/\sqrt2$, even in $Z$. Thus
$A=\E[UW\ind_{C_i}]/(2\alpha)$ has modulus at most
$\sqrt{e_2/4}/(2\alpha)<1/4$ by projection on $UW$.
Each score has the sign of $u$. Integrating in the three coordinates
with $b=1-4(a')^2\ge1/2$ gives, at either sign of $r'$,
\[
 c_*^5\E\frac{|u|^5}{|G_{\rho,e}|^4}
 \le c_*(\sigma')^4\sqrt{2/\pi}\,b^{-2}e^{8\theta^2 A^2/b}<5 .
\]
H\"older with exponents $5/4,5$ and $|q_e|\le1$ yields
$\Lambda_e\ge5^{-1/4}D_e^{5/4}$.

\paragraph{Piecewise affine bounds}\label{at:T:4.2}
At $\rho=-1/3$ use $\lambda=j/100$, $1\le j\le80$, and the support bound
\[
 \Lambda_e\ge \lambda D_e-b_\lambda,\qquad
 b_\lambda\ge
 \mathbb E\left[1_{\sqrt2 w+|u|\ge|z|}
        (\lambda c_*|u|-|G_e|)_+\right].
\]
The files \file{scoredata.py} and \file{scoregrid.cpp} compute $b_\lambda$.
For $u\ge0$ the conditional probability of label $j$ is
\[
 \int_\mathbb R\phi(y)\Phi_{\rm N}(y+u/2)
 \Phi_{\rm N}(y+u/4-w/\sqrt8+z/4)
 \Phi_{\rm N}(y+u/4-w/\sqrt8-z/4)\,dy .
\]
This follows by adding a common normal coordinate and conditioning on
the independent score of $j$. Subtract its reflection in $u$ and
multiply by three. The result is odd in $u$ and even in $z$.
Expand through degree 35 by differentiating the CDFs and using the
moments $J_{q,m}$ above. Equivalently this is the expansion of the
translated Gaussian density divided by its centered density in
orthogonal Hermite polynomials. With $x=(u,w,z)$ and $|x|\le7$ the omitted part is bounded
by
\[
 3\left(\frac{v^{36}}{36!}\,\frac1{1-v/37}\right)^{1/2},
 \qquad v=49/8 ,
\]
by Cauchy--Schwarz, since the squared norm of its degree $d$ term is
$(|x|^2/8)^d/d!$ and the difference of the two indicators has norm at
most one.

Use the lattice with spacing $h=1/64$. Inside each cube in $u\ge0$,
trilinear interpolation of $G_e$ costs at most $9h^2/64$, by applying
the one-dimensional interpolation remainder in each variable. Indeed a
second pure derivative is bounded by $3\mathbb E|U^2-1|/8<3/8$ by
differentiating the translated density. Subtract both errors at the
vertices before applying the positive part, and round $c_*$ up.
Convexity then bounds the desired integrand by a sum of nonnegative
vertex values times the product of the linear hat functions.
A vertex of a cube meeting the source satisfies
$\sqrt2(w+h)+u+2h\ge |z|$. The program uses this necessary condition
rounded outward, and integrates the hats over their whole supports
against the one-dimensional Gaussians. It includes both signs of $u,z$,
counting vertices on each symmetry plane once. All cubes intersecting
$|x|\le L=7-\sqrt3 h$ have vertices within radius seven. On the remainder
use $|x|$ as an upper bound, costing at most
$\sqrt{2/\pi}(L^2+2)e^{-L^2/2}$.

The tensor coefficients in $x/8$ are enclosed to within two units of
$2^{-52}$, using 320-bit ball arithmetic. Evaluation by nested Horner
rules uses fixed-point integers. Each shift loses at most one unit,
and propagation multiplies errors by factors of modulus at most one.
There are 2,109 coefficient positions, with at most one shift at each
position and one final shift, so the extra $10^5$ units subtracted in
the program suffice. The sum of absolute integer coefficients is
less than $2^{82}$. The coordinate-square multipliers are at most
$448^2$, allowing exact signed 128-bit products. The program first
rounds up the one-dimensional hat integrals in units of $2^{-44}$ and
then their products in units of $2^{-60}$.
At a lattice point the expression inside the positive part is affine
in the integer $j$ and its slope is nonnegative. The program adds its
weighted slope and intercept starting at the first $j$ for which it is
positive. The integer accumulations use overflow checks.
In particular, no smoothness is assumed across the positive-part
threshold or across the boundary of a source cell.

\paragraph{Rescaling to a single displacement}\label{at:T:4.3}\label{T:sec:scale}
For any price table, round $b_\lambda$ up to multiples of $10^{-12}$.
Set $L(x)=\max(0,\max_\lambda(\lambda x-b_\lambda))$ and
\[
 P(y)=\max\left(0,\max_\lambda\left\{\lambda y-
                \max\left(b_\lambda,\frac{\lambda^2}{4K}\right)\right\}\right)
 \le\min(L(y),Ky^2).
\]
Use $(g,K)=(2\cdot10^{-6},12000)$ here, $(3\cdot10^{-6},8000)$
in Sections~\ref{sec:N4} and \ref{sec:P4}. In both cases $5g^3K^4<1$, so the inverse
moment gives $\Lambda_e\ge KD_e^2$ for $D_e\le g$.
On $[g,\infty)$ the checker proves $L(x)/x^2$ nonincreasing by
testing $\lambda x\ge 2b_\lambda$ at the left endpoint of each
active line there. Indeed the derivative is $(2b_\lambda-\lambda x)/x^3$.
Thus for any cutoff $D_0$,
\begin{equation}\label{T:eq:scaled}
 0<D\le D_0,\qquad x_e=D_e/D
 \quad\Longrightarrow\quad
 \frac{\Lambda_e}{D^2}\ge\frac{P(D_0 x_e)}{D_0^2}.
\end{equation}
Compare $\Lambda_e/D_e^2$ with $P(y)/y^2$ at $y=D_0x_e\ge D_e$,
using $K$ below $g$ and monotonicity above it.
At $D_e=0$, $u q_e\ge0$ forces $q_e=0$ almost everywhere.

\subsubsection{Normal capacities on each edge}\label{at:T:5}\label{T:sec:normal}
Write $q$ for a single edge flow in this section and the next.
For $\rho=-r'$ use the scaling notation of Section~\ref{T:sec:score}
and independent unit-variance normals $W,Z$ of means $-a'w,-a'z$.
With $\tilde T=T(W,Z)$ and $\ph_0=\phi(0)$, conditioning gives
\begin{align*}
 G&=(r')^{-1}\E[\Ncdf(a'u-\tilde T)-\Ncdf(-a'u-\tilde T)],\\
 \partial_uG&=\frac{2\ph_0}{\sigma'} e^{-(a')^2u^2/2}
              \E[e^{-\tilde T^2/2}\cosh(a'u\tilde T)] .
\end{align*}
Since $(a')^2\le1/8$, the score satisfies $|G|\ge p_* H(|u|)$ with
\[
 p_*=\frac2{\sigma'}\E e^{-\tilde T^2/2},\qquad
 H(u)=\ph_0 H_{\rm n}(u)=\ph_0\int_0^u e^{-t^2/16}\dd t
     =\sqrt2\,\operatorname{erf}(u/4).
\]
For positive correlation reflect $(w,z)$ in $p_*$ alone, keeping
the support restriction unchanged. We now specialize to $r'=r=1/3$,
$\sigma=\sqrt{1-r^2}$, $a=r/\sigma=1/\sqrt8$, $2/\sigma=6a$.
\paragraph{A capacity bound on each normal line}\label{at:T:5.1}\label{T:sec:capacity}
Let $m_d=\int \mathsf h_d(u)q(u)\dd\ga_1(u)$ on each fiber. Put $s=3/5$. For a lower bound $0\le T_0\le T$ choose numbers $b,c>0$ satisfying, for all $v\ge T_0$,
\begin{align}
 b\big(\Ncdf(v/2)-\Ncdf((5T_0-3v)/4)\big)&\le H(v),\label{T:eq:pure}\\
 c\big(\Ncdf(v)-\Ncdf(T_0)\big)^2&\le2\int_{T_0}^v H(u)\dd\ga_1(u).\label{T:eq:mass}
\end{align}
For $T_0=0$ the choices $b=4/5$, $c=1$ work. Indeed, $H(v)\ge\Ncdf(v)-1/2$ by the derivative comparison. For \eqref{T:eq:pure}, differentiate the left side and use $1/2,3/4\ge a$ and $(4/5)(1/2+3/4)=1$.

For general $T$ take $T_0=\min(3,\lfloor128T\rfloor/128)$ and the corresponding row of \path{plane_caps128.json} in millionths. All 385 pairs satisfy \eqref{T:eq:pure}--\eqref{T:eq:mass}, with $b\ge4/5$ and $c\ge1$. The verification is detailed below.

\begin{lemma}\label{T:lem:capacity}
For every $0\le\vartheta=\vartheta(T)\le1$ on each fiber we have
\[
 2\int qG\dd\ga_1\ge\sum_{d\ge0}\widetilde g_dm_d^2,\qquad
 \widetilde g_d=p_*\left((1-\vartheta)b s^d+\vartheta c\ind_{d=0}\right).
\]
\end{lemma}
\begin{proof}
By the Gaussian noise identity, $\sum_ds^d m_d^2=\E[q(U)q(V)]$ for two
standard normals of correlation $s$. Discard the nonpositive
contributions where the signs differ. By symmetry restrict to
$|V|\le|U|$ and double the result. On that region bound $|q(V)|$ by
$\ind_{|V|\ge T_0}$. Conditional on $U$ with $|U|=v\ge T_0$,
the probability that $V$ lies on the same side with magnitude in
$[T_0,v]$ is
$\Ncdf(v/2)-\Ncdf((5T_0-3v)/4)$. By \eqref{T:eq:pure} this proves
$b\sum_ds^dm_d^2\le2\int H(|u|)|q(u)|\dd\ga_1(u)$.

On each half-axis, for a given mass $m$ of $|q|$, the integral against $H(|u|)$ is minimized by filling from $T_0$ out to the Gaussian quantile giving mass $m$. This follows by comparing the two densities against $H$ minus its value at the quantile. Apply \eqref{T:eq:mass} to the two sides, using $m_+^2+m_-^2\ge(m_+-m_-)^2=m_0^2$. The endpoint at infinity follows by continuity. Taking the indicated convex combination and multiplying by $p_*$ proves the lemma.
\end{proof}
\paragraph{The joint cost}\label{at:T:5.2}
We will also test $q$ against the anchored polynomials
$P_a(u)=\mathsf h_a(u)-\mathsf h_a(0)$, $1\le a\le13$. Subtracting
the constant makes their products integrable against an inverse weight
singular at zero. To retain a mass estimate, split
$H(x)=t_0 L(x)+D_*(x)$ on $x\ge0$, with $L(x)=\Ncdf(x)-1/2$,
$t_0=.7$. For $m=\Ncdf(y)-\Ncdf(T)\le\Ncdf(-T)$,
\[
 2\int_T^y L(x)\dd\ga_1(x)=m^2+2mL(T)\ge(\Ncdf(-T)^{-1}-1)m^2 .
\]
Apply the half-axis filling argument to $L$, and use $|q|\ge q^2$
for $D_*\ge0$. Combine the resulting bound with
Lemma~\ref{T:lem:capacity} at $\vartheta=7/20$, assigning them fractions
$\omega_0=.3$ and $1-\omega_0$ respectively. With $\widetilde g_a$ from that
lemma and $g_0=(1-\omega_0)\widetilde g_0+\omega_0 t_0p_*(\Ncdf(-T)^{-1}-1)$
this gives the cost shared by all three comparisons,
\begin{equation}\label{T:eq:jointcost}
 2\Lambda_e\ge
 \E\left[g_0 m_0^2+(1-\omega_0)\sum_{a\ge1}\widetilde g_a m_a^2
       +2\omega_0p_*D_*(|u|)q^2\right]=:\mathcal C_e .
\end{equation}
To bound it from below in terms of moments, we need upper bounds on
Gram matrices for the reciprocal weights. The three plane densities
relative to $\ga_2$ are
\begin{equation}\label{T:eq:weights}
 \text{mass}\colon 1/g_0,\qquad
 \text{pure}\colon s^a/\widetilde g_a\quad(a\ge1),\qquad
 \text{raw}\colon 1/p_* .
\end{equation}
The pure density is independent of $a$. Section~\ref{T:sec:tables}
certifies rational moments $M_{ij}$, zero for odd $j$, such that for
every polynomial $P(w,z)$ of degree at most 13,
\begin{equation}\label{T:eq:gram}
 \int P^2\,\text{density}\dd\ga_2\le
 \sum_{i+j\le26}[w^iz^j]P^2\,M_{ij}.
\end{equation}

\paragraph{A global lower bound and a Schur estimate}\label{at:T:5.3}\label{T:sec:schur}
We first establish
\begin{equation}\label{T:eq:global}
 p_*(w,z)\ge K\exp\left(-\frac{3}{64}(w^2+z^2)\right),\qquad
 K=\frac{e^{(1-2/\pi)/3}}{\sqrt3\,\sigma}.
\end{equation}
Write $t=aw$, $h=-az$. Dropping the positive-part operation in the exponent and integrating out $W$ gives
\[
 p_*(w,z)\ge\frac{6a}{\sqrt3}\E_{Z\sim N(h,1)}
      \exp\big(-(|Z|+\sqrt2t)^2/6\big).
\]
Change the latter law to $N(m,v)$ with $m=h/4$, $v=1/4$. Jensen gives a lower bound on the logarithm of the expectation by
\[
 -\frac16\E_{N(m,v)}(|Z|+\sqrt2t)^2
 -\frac12\big((m-h)^2+v-1-\log v\big).
\]
For this law $(\E|Z|)^2\le m^2+2v/\pi$. In fact the derivative of $\operatorname{Var}|Z|$ in $m$ is $2\operatorname{Cov}(|Z|,\operatorname{sign}Z)\ge0$ for $m\ge0$, because the conditional mean of the sign given $|Z|$ is $\tanh(m|Z|/v)$, an increasing function. Use symmetry for $m<0$. Now
\[
 \frac{\sqrt2}{3}|t|\E|Z|\le\frac{t^2}{24}+\frac43(m^2+2v/\pi).
\]
Substitution gives \eqref{T:eq:global}, since the logarithmic lower bound becomes $(1-2/\pi)/3-\log2-3(t^2+h^2)/8$.

For $0<x\le s$ put
\[
 A_x=\frac{1+x^2}{4(1-x^2)}-\frac3{128},\quad B_x=\frac{x}{1-x^2},
 \qquad L_x=\frac1{2K(1-x^2)(A_x+\sqrt{A_x^2-B_x^2/4})}.
\]
Then $A_x>B_x/2$. With $W(y)=\exp(-3|y|^2/64)$ on $\R^2$, the Gaussian noise operator of correlation $x$ satisfies
\[
 \langle m,T_xm\rangle_{\ga_2}\le K L_x\int m^2 W\dd\ga_2.
\]
Indeed, after substituting $m(y)\sqrt{W(y)\,d\gamma_2/dy}$ as the new
function, the kernel with respect to Lebesgue measure becomes
\[
 \frac{\exp(-A_x(|y|^2+|y'|^2)+B_xy\cdot y')}{2\pi(1-x^2)}.
\]
The positive test function $\exp(-\sqrt{A_x^2-B_x^2/4}\,|y|^2)$ is mapped to itself times $K L_x$, proving the bound by the symmetric Schur test.

\subsubsection{Upper Gram matrices from Gaussian integrals}\label{at:T:6}\label{T:sec:tables}
In \path{base/four/}, the command \file{python3 plane_verify.py plane 128 1} checks the
supplied capacity pairs with 224-bit ball arithmetic and regenerates
the plane tables with 192 bits for the pointwise estimates and 896
for the moment recurrence.

\paragraph{Bivariate normal primitive}\label{at:T:6.1}\label{T:sec:bivar}
Write $F(x,y)=\Phi_2(x,y;1/3)$ and $\theta=\arcsin(1/3)$. Differentiating the bivariate Gaussian density in correlation gives its mixed derivative in the two coordinates, so integration yields
\[
 F(x,y)=\Ncdf(x)\Ncdf(y)+\frac1{2\pi}\int_0^\theta
 \exp\left(-\frac{(x+y)^2}{4(1+\sin v)}-\frac{(x-y)^2}{4(1-\sin v)}\right)\dd v.
\]
For any real $x,y$, the integrand extends analytically to the Bernstein ellipse of parameter $4$ over $[0,\theta]$ with modulus at most one. In fact $|\Re\sin v|\le\sin(25\theta/16)\cosh(15\theta/16)<1$ there, so both reciprocal denominators have positive real part. On mapping to $[-1,1]$, the Chebyshev coefficients have absolute value at most $2\cdot4^{-m}$ at degree $m$ by the Laurent expansion on the circle of radius 4. Truncation at degree $2n-1$ and positivity and polynomial exactness of the $n$-point Gauss--Legendre rule therefore give the conservative error bound $8\theta\,16^{-n}$ used in the code. The same bound holds uniformly for real interval inputs.
\paragraph{Capacity verification}\label{at:T:6.2}
For each $T_0>0$, the difference in \eqref{T:eq:pure} is tested on $[T_0,16]$ by a closed binary subdivision, bounding the value at each midpoint below and subtracting a derivative bound times the half-width. On $[16,\infty)$ the code checks $H(16)>b$.
For \eqref{T:eq:mass}, the derivative of the difference is
$2\phi(v)h(v)$ where $h(v)=H(v)-c(\Ncdf(v)-\Ncdf(T_0))$. Its sign changes are controlled by
$h'(v)=\phi(v)(e^{7v^2/16}-c)$. Thus, besides the left endpoint, it suffices to check either the limit at infinity or the root at which $h$ crosses from negative to positive. The latter is isolated by 62 directed bisections, using the minimum of $h$ as left endpoint. The primitive is
\[
 \int_x^\infty H(u)\dd\ga_1(u)=2\sqrt2\left(F(-x,0)-\frac12\Ncdf(-x)\right),
\]
since $H(u)=2\sqrt2(\Ncdf(au)-1/2)$ and $a/\sqrt{1+a^2}=1/3$.

\paragraph{Plane formula}\label{at:T:6.3}
By symmetry take $z\ge0$ and put $t=z-\sqrt2w$, $x=at/\sqrt3$ and $y=a(t-2z)/\sqrt3$. In these coordinates
\begin{align*}
 p_*/(6a)={}&F(x,y)+\tfrac12 e^{-3x^2/8}F(y-x/2,-x/2)\\
 &+\tfrac12 e^{-3y^2/8}F(x-y/2,-y/2).
\end{align*}
The first term is the probability $\sqrt2 W\ge|Z|$. For the sector $Z\ge0$ and $Z-\sqrt2W\ge0$, tilt by $\exp(-(Z-\sqrt2W)^2/2)$. With $l=(-\sqrt2,1)$ the tilted pair has covariance $I-ll^\top/4$ and mean $(I-ll^\top/4)(-aw,-az)^\top$. The normalizing constant is $e^{-3x^2/8}/2$. Its two coordinates $Z,Z-\sqrt2 W$ both have variance $3/4$ and correlation $1/3$, giving the second term. Reflect $Z$ for the third. The logarithmic derivatives of $p_*$ use $F_x(x,y)=\phi(x)\Ncdf((y-rx)/\sigma)$ and its symmetric version.
\paragraph{Upper density and exterior}\label{at:T:6.4}
The raw measure folded to $z\ge0$ has density
\[
 d(t,z)=\frac{\exp(-R^2/2)}{\sqrt2\,\pi p_*},\qquad
 R^2=(t-z)^2/2+z^2.
\]
Since $p_*\exp(a^2 R^2/2)$ is the moment generating function of a positive finite measure evaluated at linear arguments, its logarithm is convex. At any center $(t_0,z_0)$, writing $u=t-t_0$, $v=z-z_0$, we obtain
\[
 d(t,z)\le d(t_0,z_0)\exp\{\nabla\log d(t_0,z_0)\cdot(u,v)-Q(u,v)\},
 \qquad Q=\tfrac7{32}(u^2-2uv+3v^2).
\]
The grid covers $[-24,24]\times[0,14]$. The $t$ mesh is $1/128$ on $[0,3]$. Elsewhere the mesh is $1/8,1/4,1/2$ according as $|t|$ is at most $6$, between $6$ and $12$, or beyond. The $z$ mesh is $1/8,1/4,1/2$ with breakpoints $5,8$. Thus $T_0$ can be fixed on every rectangle. Its value on a shared boundary is immaterial.

For each rectangle replace each logarithmic slope by a dyadic number. Increase the center amplitude by the exponential of the sum of the two absolute slope errors times the corresponding half-widths. Take an outward upper endpoint for this amplitude. Finally replace $e^{-Q}$ by its upper secant $1-Q(1-e^{-Q_{\max}})/Q_{\max}$, where $Q_{\max}$ uses the half-widths with opposite signs. This constructs a positive dominating measure on each rectangle. For the other two densities use constant multiples of this bound.
In $g_0$ replace $T$ inside $\Ncdf(-T)$ by the rectangle minimum,
which increases $1/g_0$. Their moments reduce to one-variable exponential moments. For slope $b\ne0$ and center $c$ the recursion is
\[
 I_j=\frac{[x^je^{b(x-c)}]_{l}^h-jI_{j-1}}{b}.
\]
The zero-slope case is polynomial integration. The last change of variables uses $w^iz^j=2^{-i/2}(z-t)^iz^j$. The folded measure is reflected equally to the two half-planes, so odd $z$ moments vanish.

Outside this rectangle, $R^2\ge192$ because $|t|\le\sqrt3R$ and
$z\le R$. Each density in \eqref{T:eq:weights} is at most
$1/(\omega p_*)$ with $\omega=.52$ for the pure table and $.4$
for the mass and region tables, since $b\ge.8$, $c\ge1$ and
$\Ncdf(-T)\le1/2$. By \eqref{T:eq:global} the exterior is dominated by
the Gaussian of covariance $2I$ times
$2\exp(-13\cdot192/64)/(\omega K)$. Include the moments of this
additional positive measure before rounding.
\paragraph{Rounding in positive semidefinite order}\label{at:T:6.5}
Each rational moment before the last correction is checked to differ from the constructed moment by less than $2^{-320}$. An arbitrary signed entrywise rounding could change a quadratic form in either direction, so a final correction is needed. For any polynomial $P$ of total degree at most 13 let $\|P\|_{\rm coef,1}$ be the sum of absolute monomial coefficients. The normalized Hermite polynomial $\mathsf h_j$ has coefficient sum at most $5\sqrt{j!}$, by summing the explicit absolute coefficients $\sqrt{j!}/(2^i i!(j-2i)!)$. Expansion in the 105 orthonormal bivariate Hermite polynomials through degree 13 and Cauchy--Schwarz give
\[
 \|P\|_{\rm coef,1}^2\le 25^2\cdot105\cdot13!\,\|P\|_{L^2(\ga_2)}^2<2^{64}\|P\|_{L^2(\ga_2)}^2
\]
for $P\ne0$. Hence adding $2^{-256}$ times the standard Gaussian moment to each entry dominates the entire rounding error on $P^2$. This proves \eqref{T:eq:gram}.

\paragraph{Plane regions and anchored normal moments}\label{at:T:6.6}\label{T:sec:anchor}
The file \file{plane_extra.json} extends \file{plane_exact128_1.json}.
Use \file{mass_profiles} key \file{30,70} and \file{pure} for the
first two densities in \eqref{T:eq:weights}. For the third, use
\file{raw_bins} separately on each region $j=\min(32,\lfloor8T\rfloor)$.
The index is constant almost everywhere on each grid rectangle.
Each of the 33 regions receives the full exterior and rounding
corrections.

On region $j$ enlarge the support $|u|\ge T$ to $|u|\ge j/8$.
For $v=t_0$ the normal part of the inverse-weight Gram in
\eqref{T:eq:jointcost} is
\[
 U^{(v,j)}_{ad}=\frac12\int_{|x|\ge j/8}
 \frac{P_a(x)P_d(x)}{H(|x|)-vL(|x|)}\dd\ga_1(x),
 \qquad 1\le a,d\le13 .
\]
When $a+d$ is odd the matrix entry vanishes. Each monomial $x^{2m}$ for $1\le m\le13$ in an even product contributes
\begin{align*}
 I_{m,j}(v)&=\int_{j/8}^\infty
 \frac{x^{2m}e^{-x^2/2}}{H_{\rm n}(x)-v\int_0^x e^{-t^2/2}\dd t}\dd x\\
 &=\int_{j^2/128}^\infty
 \frac{(2y)^{m-1}e^{-y}}{F_{1/8}(y)-vF_1(y)}\dd y,
 \qquad F_b(y)=\int_0^1 e^{-byt^2}\dd t.
\end{align*}
The substitution $y=x^2/2$ removes the apparent singularity.

The program \path{tgram.py} generates \path{tgram.json} by integrating the last expression at 528 bits. For $y\ge480$ we have $F_{1/8}(y)-v F_1(y)\ge(3/10)e^{-y/8}$. The tail is at most
\[
 \frac{10}3\cdot960^{12}e^{-420}\big/(7/8-12/480)
\]
by $\log(y/480)\le(y-480)/480$. The compact interval is split at $j^2/128$ for $0\le j\le32$, then subdivided so every panel with center $M$ and half-width $h$ satisfies $34h\le1+M$. Its Bernstein ellipse of parameter 4 is contained in $|z-M|\le(1+M)/16$.

Throughout that disk, for $b\in\{1/8,1\}$ we have
\[
 |F_b(z)-F_b(M)|\le .14F_b(M).
\]
If $M<1$, bound the difference by $(e^{1/8}-1)F_b(M)$. If $M\ge1$, then $|z-M|\le M/8$. Integrating the bound $|e^{-b(z-M)t^2}-1|\le e^{bMt^2/8}-1$ and using a change of variables in $F_b(7M/8)$ bounds the difference by $(\sqrt{8/7}-1)F_b(M)$. Consequently the denominator has absolute value at least
\[
 (1-.7-.14(1+.7))F_{1/8}(M)> e^{-M/8}/20.
\]
On this ellipse $|2z|\le1100$, and the modulus of the whole integrand is at most $40\cdot1100^{12}$ since $\Re z\ge M-(1+M)/16$. The same Chebyshev argument as for the bivariate normal primitive bounds the total error of 136-point Gauss--Legendre quadrature by $16\cdot480\cdot20\cdot1100^{12}16^{-136}$. All nodes are strictly positive and use $F_b(y)=\sqrt\pi\operatorname{erf}(\sqrt{by})/(2\sqrt{by})$.

Rounding to rationals costs less than $2^{-320}$ including both
remainders. As for plane moments, $25\cdot14\cdot13!<2^{64}$ suffices
in one variable. Add $2^{-256}$ times the ordinary Gaussian moment
to dominate the rounding error in positive semidefinite order.
The function \file{Ugrams(level)} converts the resulting moments
to the anchored Hermite basis.

\subsubsection{A signed operator bound for all six flows}\label{at:T:7}\label{T:sec:signedop}
We now bound the quadratic term of \eqref{T:eq:localid} by a fraction
of the six costs and a quadratic form in $j=(j_e)$.
Use the edge order $12$, $13$, $14$, $23$, $24$, $34$. Pair each edge
with its opposite to form $(12,34)$, $(13,24)$ and $(14,23)$. The entries of $\kappa$ below apply to the two
edges of each respective pair. For each row we prove
\begin{equation}\label{T:eq:opineq}
 \mathcal A(h)\le 2\sum_e (\kappa_e+\tau)\Lambda_e+j^T Rj,
 \qquad \tau=\frac{0.0055}{0.7}.
\end{equation}
The symmetric $6\times 6$ matrices $R$ will be defined by an orthogonal
change of basis from the rational matrices in the indicated files.
\[
\begin{array}{c|ccc}
\text{file}&\kappa_1&\kappa_2&\kappa_3\\ \hline
\texttt{T700.json}&.85&.85&.85\\
\texttt{T701.json}&.805&.835&.985\\
\texttt{T702.json}&.755&.985&.985
\end{array}
\]
Each operator applies without any restriction on $D$ or on the masses.

\paragraph{From the fiberwise cost to a finite matrix}\label{at:T:7.1}
Since the weights in \eqref{T:eq:jointcost} are independent of
the auxiliary coordinates $Y$, Parseval splits $\mathcal C_e$ into
costs $\mathcal C_{e,\beta}$ for auxiliary multi-indices $\beta$.
Suppress $\beta$ in the following active moment vector,
\[
 x_{e,abc}=\E[q_e\mathsf h_a(u)\mathsf h_b(w)\mathsf h_c(z)\mathsf h_\beta(Y)],
 \qquad a+b+c\le13.
\]
Let $x_a$ denote its block of normal order $a$. For
$\mathsf h_b(w)\mathsf h_c(z)$, $b+c\le13-a$, use the upper Gram
$W_a$ from the mass table if $a=0$ and the pure table otherwise.
For $a\ge1$ put $y_{abc}=x_{e,abc}-\mathsf h_a(0)x_{e,0bc}$.
Write $U_j$ for the upper normal Gram of Section~\ref{T:sec:anchor},
$V_j$ for the corresponding raw plane Gram, and restrict
$\mathcal J=\sum_{j=0}^{32}U_j\otimes V_j$ to the indices of $y$.
The program \file{gram4.py} uses
\begin{equation}\label{T:eq:matrixmetric}
 \mathcal C_{e,\beta}\ge
 \mathcal M(x_e)\colonequals x_0^TW_0^{-1}x_0+
 (1-\omega_0)\sum_{a=1}^{13}s^a x_a^TW_a^{-1}x_a+
 \omega_0 y^T\mathcal J^{-1}y .
\end{equation}
Indeed, for moments $z=\int gP$ and any matrix
$A\succeq\int PP^\top/\omega$, completing the square gives
$2v^\top z-v^\top A v\le\int g^2\omega$ for all $v$.
Maximize over $v$. For the last term take tests with the anchored
normal factor $P_a$. Support enlargement increases the Gram matrix for the reciprocal weight,
and tensor products preserve order between positive semidefinite
factors. All exact Grams are positive definite by independence of the
polynomials on open sets where their measures have positive density.

\paragraph{The four symmetry classes}\label{at:T:7.2}
For the following formulas, number the three active coordinate axes by
$1,2,3$. Pair $i$ consists of $e=(1,i+1)$ and its complementary edge
$e'$. Let $l<m$ be the other axes. In terms of the common active
coordinates $X'_j$, edge $e$ uses
\[
 u=(X'_l+X'_m)/\sqrt2,\qquad w=X'_i,\qquad z=(X'_l-X'_m)/\sqrt2.
\]
Edge $e'$ uses $(z,-w,u)$. Let $g_i$ fix axis $i$ and change the signs
of the other two axes. Together with the identity these maps form a
group of order four. A character is recorded as
$\chi=(\chi_1,\chi_2,\chi_3)$ with $\chi_i=\chi(g_i)$, each entry
$\pm1$, of product one.

The oriented flows transform under simultaneous coordinate and label
changes, with a minus sign if the order of the endpoints reverses.
Within the pair, $g_i$ negates $u,z$ and reverses each edge. The map
$g_l$ exchanges the two edges preserving their orientation and takes
their local axes to one another. Thus the $\chi$ coordinates are
\[
 X_{i,abc}^{\chi}
   =\frac{x_{e,abc}+\chi_l x_{e',abc}}{\sqrt2},
 \qquad (-1)^{a+c+1}=\chi_i.
\]
For each $i,a,b,c$, the two characters with the displayed parity give
the orthogonal sum and difference. This is a decomposition of the whole
space of moments, without any symmetry assumption on $f$.
There are $3\cdot280=840$ coordinates for each character. The matrix
of $\sum_e\kappa_e\mathcal M(x_e)$ is block diagonal because the two
edges of each pair have the same weight and $\mathcal M$ preserves
parity in the normal and transverse variables.

We give the signed noise matrix explicitly. The vector $V^Th$ has the
same pointwise inner products as $h$, since $\sum_i h_i=0$. A flow
contributes $-(v_i-v_j)q_{ij}$ to this vector. Expand the three
components in the common active Hermite basis. For a pair $i$ and
$X_{i,abc}^{\chi}$, consider the output index with degrees $b,j,k$
on axes $i,l,m$, where $j+k=a+c$. Put
\[
 d_{a,c,j}=\left(\frac{j!k!}{a!c!2^{a+c}}\right)^{1/2}
        \sum_{v=\max(0,j-c)}^{\min(a,j)}
            \binom av\binom c{j-v}(-1)^{c-j+v}.
\]
This follows by expanding the top homogeneous part of $\mathsf h_a(u)\mathsf h_c(z)$
in the rotated axes, since the rotation preserves total Hermite degree.
The complementary expansion has the additional factor $(-1)^{b+k}$.
The vectors $-(v_1-v_{i+1})$ and its opposite-edge counterpart have
respective entries $(-1,-1)$ and $(-1,1)$ on axes $l,m$.
It follows that the output coefficient contributed is
$-\sqrt2\,d_{a,c,j}X_{i,abc}^{\chi}$, in component $l$ when
$\chi_l(-1)^{b+k}=1$ and component $m$ otherwise. Contributions at
the same output coordinate are added before squaring.
The map is equivariant, so distinct characters have orthogonal
outputs. Equivalently, each component and common multi-index has a
single character given by the product of its coordinate signs.

Denote this linear map on a character by $Q_\chi$.
The signed active matrix on degrees at most 13 is
\[
 H_\chi=Q_\chi^T\operatorname{diag}_{d}
               \big(-3(-1/3)^d\big)Q_\chi ,
\]
with $d$ the total active degree. For $n=|\beta|$ the corresponding
contribution to $\mathcal A$ has matrix $(-1/3)^n H_\chi$.
At $n=0$ impose symmetry of the degree-one output matrix, and at $n=1$
impose vanishing of the degree-zero output vector. These are precisely
the polar constraints. The symmetry equations and the vanishing
equations split by character, because transposition commutes with
simultaneous sign changes on the two indices. The programs \texttt{operator4.py} and \texttt{gates.py} construct these maps.

\paragraph{A correction from positivity of the edge measures}\label{at:T:7.3}
The remaining issue is that a quadratic estimate on arbitrary signed
moments could treat $uq_e$ as changing sign. For each edge and any
polynomial $P$ in the three local variables, Cauchy--Schwarz for
$u q_e\,d\gamma$ gives
\[
 \mathcal V_e(P)=
 j_e\mathbb E[u q_eP^2]-\big(\mathbb E[u q_eP]\big)^2\ge0 .
\]
These expectations integrate out $Y$, so only $n=0$ occurs. Use the
same polynomials on both edges of a pair. Each polynomial has total
degree at most three and fixed parity $a+c$ in the normalized product
basis $\mathsf h_a(u)\mathsf h_b(w)\mathsf h_c(z)$. The files in the table contain six matrices
under the key \texttt{L}, in pair order, even parity then odd parity.
Use each column as the coefficients of one polynomial, with the rows
in lexicographic order of $(a,b,c)$ of the given parity, $1\le
a+b+c\le3$. All entries are exact rationals.

The sum of these corrections again splits by character. To see it
directly, the coefficient of $uP^2$ has odd parity in $(u,z)$, just
as $u$ does. The coefficients of $uP$ have parity opposite to $P$.
On adding the two edges, the orthogonal sum and difference therefore
give $\mathcal V_e(P)$ in the quotient coordinates for the applicable
terms. More explicitly, the first product is used only when
$\chi_i=1$ and the negative square only when $\chi_i=(-1)^{a+c}$
for the parity of $P$. Denote the sum in character $\chi$ by
$\mathcal V_\chi$. Only the sum of the four character forms on the
actual moments is asserted to be nonnegative.
The products used by \texttt{certify.py} follow from
\begin{align*}
 u\mathsf h_a(u)&=\sqrt{a+1}\mathsf h_{a+1}(u)+\sqrt a \mathsf h_{a-1}(u),\\
 \mathsf h_a \mathsf h_b&=\sum_{v=0}^{\min(a,b)}
   \sqrt{\binom av\binom bv\binom{a+b-2v}{a-v}}\ \mathsf h_{a+b-2v}.
\end{align*}
The term with $\mathsf h_{-1}$ is taken to vanish.

\paragraph{Matrix inequalities and return to the original edges}\label{at:T:7.4}
For a given character let $M_\chi$ be the matrix of
$\sum_e\kappa_e\mathcal M(x_e)$ in that character. Denote by $N_\chi$
the extraction of entries $(i,1,0,0)$ in order of increasing $i$, present
only if $\chi_i=1$. Write $R_\chi$ for the matrices under the key
\texttt{charges} in order
\[
 (+,+,+),\quad (+,-,-),\quad (-,+,-),\quad (-,-,+).
\]
These have sizes $3,1,1,1$. At $n=0$, the entries of $N_\chi X^\chi$
are exactly $(j_e+\chi_l j_{e'})/\sqrt2$ for the indicated pairs.
Define $R$ on the original six edges by
\[
 j^T Rj=\sum_\chi (N_\chi X^\chi)^T R_\chi (N_\chi X^\chi).
\]
The implementation \texttt{global\_R} uses this identity over the rationals.

The certificate verifies the following matrices are positive definite
on the polar subspaces for every operator and character,
\begin{equation}\label{T:eq:operatorsigned}
 \begin{array}{ll}
 n=0:&M_\chi-H_\chi-\mathcal V_\chi+N_\chi^TR_\chi N_\chi,\\[2pt]
 n=1,2,3:&M_\chi-(-1/3)^n H_\chi.
 \end{array}
\end{equation}
Here $\mathcal V_\chi$ denotes the symmetric matrix of its quadratic
form. No polar constraint is needed at $n=2,3$. For each $n\ge4$,
the matrix in the second row is a convex combination of $M_\chi$ and
the tested matrix at $2$ or $3$ according to parity. This proves the
required nonnegativity for the entire finite active expansion, including
each auxiliary multi-index of every degree.

For a nontrivial character at $n=0,1$, solve the single constraint
for one coordinate, substitute on both sides of the matrix and fill
the removed coordinate with a separate unit diagonal. At $n=0$
normal moments need no elimination since their degree-one outputs
are symmetric. For each resulting matrix $A$, a numerical Cholesky factor
of a slightly shifted approximation supplies a dyadic matrix $B_0$.
The proof is the directed check on $D'=A-B_0B_0^T$ that
\[
 D'_{ii}-\sum_{j\ne i}|D'_{ij}|>0
 \quad\text{for every row }i.
\]
Consequently $D'$ is positive definite and so is $A$. The script
\file{certify.py} uses 192-bit Arb for inversions, the $3\cdot4\cdot4=48$
tests of dimension 840 and the tail estimate below.

\paragraph{The omitted degrees}\label{at:T:7.5}
Summing \eqref{T:eq:operatorsigned} and using \eqref{T:eq:matrixmetric}
and the nonnegative total correction bounds the contribution
through active degree 13 by $\sum_e\kappa_e\mathcal C_e+j^TRj$.
For the tail use $K,L_s$ of Section~\ref{T:sec:schur}.
Only odd total degrees contribute adversely.
At auxiliary degree $n$ the first adverse omitted active degree is
$m=15$ for $n$ even and $m=14$ for $n$ odd.
Use $r^d\le(r/s)^m s^d$ for active degree $d\ge m$.
Let $q_{e,\beta}$ be the auxiliary Hermite coefficient at $\beta$,
as a function of the three active coordinates. The matrix $I$ with
columns $e_j-e_i$ has $II^T=4I_4-\mathbf1\mathbf1^T$, so the squared
operator norm of this incidence map is four. Applying it separately
on each active degree and then summing bounds the omitted part above by
\[
 12r^n(r/s)^m\sum_e
 \langle q_{e,\beta},T_s q_{e,\beta}\rangle_{\gamma_3}.
\]
Here we enlarged the sum of nonnegative terms at $s$ to all active
degrees. Rotating separately to each edge frame preserves $T_s$.
The plane Schur estimate in Section~\ref{T:sec:schur} now bounds this by
\[
 \frac{12L_s r^n(r/s)^m}{(1-\omega_0)(13/20)(4/5)}
     \sum_e \mathcal C_{e,\beta}.
\]
In detail, the plane noise at $s$ costs at most
$KL_s$ times the $L^2$ integral with weight
$\exp(-3(w^2+z^2)/64)$. The normal factor is $s^a$, and
\eqref{T:eq:jointcost} includes at least $(1-\omega_0)(13/20)(4/5)K$
times this same weighted sum. Since $r^n(r/s)^m\le(r/s)^{15}$,
the numerical coefficient is at most
\[
 \frac{1}{1-\omega_0}\frac{12L_s(r/s)^{15}}{(13/20)(4/5)}
 <\frac{0.0055}{0.7}=\tau .
\]
Parseval sums these charges over all auxiliary indices with no extra
factor. Thus $\mathcal A(h)\le\sum_e(\kappa_e+\tau)\mathcal C_e+j^TRj$,
and \eqref{T:eq:jointcost} gives \eqref{T:eq:opineq}.

\subsubsection{Comparison on the displacement simplex}\label{at:T:8}\label{T:sec:scalar}
Suppose $0<D\le D_0$. Put $x_e=D_e/D$, so that
$x_e\ge0$ and $\sum_e x_e=1$. In this section $P$ denotes the
nonnegative, nondecreasing piecewise affine function of
Section~\ref{T:sec:scale}. For each of the three operators put
$d_i=1-\kappa_i-\tau>0$ on the $i$th opposite pair, and write $d(e)$ for
the value on the pair containing $e$. From
\eqref{T:eq:localid}, \eqref{T:eq:scaled} and \eqref{T:eq:opineq}, using
$j_e=Dx_e/(\sqrt2\alpha)$, we have
\begin{align}
 \frac{6\alpha^2}{D^2}\Delta
 &\ge 4\alpha^2\sum_e d(e)\frac{\Lambda_e}{D^2}-x^T R x \notag\\
 &\ge \frac{C}{D_0^2}\sum_e d(e)P(D_0x_e)-x^TRx,
 \qquad C=.470939<4\alpha^2 .\label{T:eq:last}
\end{align}
It remains to prove that at each $x$ some choice of operator makes the
last line greater than $10^{-4}$.

Denote the three pairs by $I_i$ and put $z_i=\sum_{e\in I_i}x_e$.
Assume $z_1\ge z_2\ge z_3$. Indeed, permuting the three active axes
and the corresponding labels fixing label 1 realizes every permutation
of the pairs. The polar conditions are preserved under this simultaneous
action. An edge whose orientation reverses changes the signs of both $u$
and $q_e$, preserving $j_e$ and $\Lambda_e$.
For each operator form the rational bounds
\[
 a_i=\max_{e\in I_i} R_{ee},\qquad
 b_i=\max(0,R_{ef})\quad(I_i=\{e,f\}),\qquad
 c_{ij}=\max_{e\in I_i,\ f\in I_j}R_{ef}\quad(i<j).
\]
The matrices satisfy $a_i\ge b_i\ge0$.

Consider a box $L_i\le z_i\le U_i$ in the ordered simplex. The cross
term between pairs $i,j$ is bounded below by
$-2c_{ij}U_i U_j$ for $c_{ij}>0$, and by $-2c_{ij}L_i L_j$ otherwise.
Within a pair write $x_e=t z_i$, $x_f=(1-t)z_i$, $0\le t\le1$.
Its contribution to the last line of \eqref{T:eq:last} is at least
\begin{equation}\label{T:eq:pair}
 \frac{C d_i}{D_0^2}\left[P(D_0 L_i t)+P(D_0 L_i(1-t))\right]
 +U_i^2\left[-a_i+2(a_i-b_i)t(1-t)\right].
\end{equation}
Here we used monotonicity of $P$ and the nonpositivity of the second
bracket. For $L_i=0$ use the bound $-a_iU_i^2$. Otherwise
\eqref{T:eq:pair} is concave on each interval between successive changes
of slope of the two affine envelopes. By symmetry it suffices to test
$t=0$ and the points where $D_0L_i t$ is a breakpoint of $P$ in
$[0,D_0 L_i]$. Thus each pair requires only a finite rational minimum.

\subparagraph*{Subdivision.}
The program \texttt{reduce.py} starts with the rectangle
$[1/3,1]\times[0,1/2]$ for $(z_1,z_2)$. It bounds $z_3=1-z_1-z_2$
using the endpoints, intersects with $z_3\ge0$, and tightens the bounds
using the ordering. Inconsistent intervals or bounds whose sums exclude
one can be discarded. On each remaining rectangle it sums the three
pair minima and the three cross-term bounds for each operator in order.
A rectangle passes as soon as the sum exceeds $10^{-4}$. Otherwise
bisect its longer interval, using the first in case of a tie, and check
both closed halves.

The 103 accepted rectangles use \file{T700}, \file{T701}, \file{T702}
respectively 25, 51, 27 times. The least bound exceeds $.00104627$.
Thus $\Delta>D^2/(60000\alpha^2)$ for $0<D\le D_0$.
For $D\ge D_0$ we proved $\Delta>1/600000$.
At $D=0$ pointwise maximization forces $\Phi$, whose centroid has
rank three, so adding unused dimensions cannot create equality
in dimension below three. This proves Theorem~\ref{T:thm:main}.
\hfill$\square$

\subsubsection{Reference value and the cut threshold}\label{at:T:9}\label{T:sec:threshold}
Since $\sum_j e_j=1$, the recurrence of Section~\ref{T:sec:reference}
gives the independent check
\[
 \left|S_*-\sum_{j=0}^{40}(-1/3)^j e_j\right|
 \le 3^{-41}\left(1-\sum_{j=0}^{40} e_j\right)<2.001\cdot10^{-21}.
\]
The script \file{reference.py} verifies the interval in
Section~\ref{T:sec:statement}, $\alpha>.34312512$ and the degree-two
bound used for $A$. Section~\ref{sec:R} gives the cut ratio $1-S_*$.

\subsubsection{Reproducing the four-label checks}\label{at:T:10}\label{T:sec:verification}
Run the following commands in order from a writable copy of
\path{MAX_k_CUT_computations/} in the \hyperref[intro:code]{computational supplement}.
Retain Python assertions, IEEE binary64 round-to-nearest and the
specified grouping of sums. The compiler must support signed 128-bit
integers, C++20 and OpenMP SIMD.

\begin{itemize}
\item \file{bash base/four/run_all.sh} checks the endpoint fields,
tree, capacity pairs and operator data, rebuilding the integration
tables.
\item \file{bash four/run.sh} uses these fields, tree, capacity pairs
and operator polynomials for Section~\ref{sec:N4}. It regenerates the field
losses, prices, integrated Grams and rational charges.
\item \file{bash four/run_positive.sh} checks Section~\ref{sec:P4} with the
shared routines in \file{four/code/}, the tests and tree in
\file{four/positive/} and freshly generated integration tables.
\end{itemize}

\Needspace{9\baselineskip}
\subsection{A uniform negative interval}\label{sec:N4}

\subsubsection{Statement and notation}\label{at:N4:1}
Retain the polar coordinates and notation of Sections~\ref{at:T:1}--\ref{at:T:2}. In particular $J=\|\eta\|^2=\sum_i(\E f_i-1/4)^2$
and $D=3\alpha^2-\alpha\tr B$.
\begin{theorem}\label{N4:thm}
For $0<r\le R=1/3$ and any fractional four-cell partition,
\[
 S_{-r}(f)-S_{-r}(\Phi)
 \ \ge\ (1-3r)^2 J+
 r\min\left\{\frac{D^2}{20000\alpha^2},\,\frac1{250000}\right\}.
\]
Equality of the two stabilities holds precisely for the regular
tetrahedral partition on three orthonormal coordinates, up to null
sets and permutations of the labels.
\end{theorem}

Put $x=r/R$ and $\delta_r=(S_{-r}(f)-S_{-r}(\Phi)-(1-x)^2J)/r$.
In the Hermite expansion of $\delta_r$ the constant level contributes
$3(2-x)J$. Use the cutoff $D_0=.0097$ as in Section~\ref{sec:T}.
For the replay commands see Section~\ref{at:T:10}.

\subsubsection{Fourteen inequalities for large displacement}\label{at:N4:2}
For $D\ge D_0$ apply the signed estimate of Section~\ref{at:T:2}
with $t=.9314$. As there, remove the cubic term by subtracting
$r^2/t^3$ times the slack in $\sum_{d\ {\rm odd}}t^d E_d(f)\le H+KJ$.
The remaining weights $w_d(r)$ are $r^{d-1}$ for even $d$ and
$r^2(t^{d-3}-r^{d-3})$ for odd $d\ge5$, all nonnegative.
Retain $\mathcal I=\{2,4,5,\ldots,14\}$ and multiply by $x$ to get
\begin{align}
 x\delta_r\ge{}&
 \sum_{d=1}^{14}e_d(-R)^{d-1}x^d-R^{14}x^{14}
 -\frac{HR^2x^3}{t^3}
 -\left(x-\frac{R^2x^3}{t^2}\right)W \notag\\
 &+\left(3(2x-x^2)-\frac{KR^2x^3}{t^3}\right)\|\eta\|^2
 +\sum_{d\in\mathcal I}xw_d(r)E_d(f).\label{N4:eq:bern}
\end{align}
Here the reference tail costs at most
$xr^{14}\sum_{d\ge15}e_d\le R^{14}x^{14}$. Thus the right side
has degree at most 14 in $x$.

Extract degree-14 Bernstein coefficients by replacing each $x^d$
with $p_{\ell d}=\binom{\ell}{d}/\binom{14}{d}$, zero for $\ell<d$.
The coefficient at $\ell=0$ vanishes. For $\ell=1,\ldots,14$, divide
the coefficient by
\[
 A_\ell=(p_{\ell1}-R^2p_{\ell3}/t^2)/a_*,\qquad a_*=1-R^2/t^2 ,
\]
and denote the result by
$F_\ell=c_\ell-a_*W+b_\ell J+\sum_{d\in\mathcal I}u_{\ell d}E_d(f)$.
Thus, for instance, $u_{\ell2}=Rp_{\ell2}/A_\ell$.
The program \file{bparams.py} evaluates these coefficients by the
quadrature for $H$ and the moment recurrence in Section~\ref{sec:T}. It checks
$A_\ell>0$, $b_\ell>2.9$, $u_{\ell d}\ge0$.
We prove $F_\ell>4.8\cdot10^{-6}$. This suffices since the polynomial
with Bernstein coefficients $(0,A_1,\ldots,A_{14})$ equals
$x(1-r^2/t^2)/a_*\ge x$.

\paragraph{Two-coordinate test}\label{at:N4:2.1}
If $\lambda_{\min}(B)\le.156$, use the two-coordinate test of
Section~\ref{at:T:2} on $\mathcal F=F_\ell$, with $a_0=a_*$,
$b=b_\ell$, $c=c_\ell$, $v=u_{\ell 2}$ and
\begin{align*}
 \delta&=.27v,& M&=.2801-.0843v,&g&=\frac{a_*}{1-4a_*(.27)^2v},\\
 u_s&=(.53+.57v)(s-M),&&&w_s&=.96v(s-M).
\end{align*}
The zero-weight convention handles $\ell=1$.
The program \file{rank_ext.py} checks the hypotheses and the same
51 price nodes and 800 radial panels. It gives $c_\ell-a_*(.156)^2-4g\sup T>.0004$
for every $\ell$, with lower bound $.009$ at $\ell=1$.

\paragraph{Compact comparison}\label{at:N4:2.2}

For $B\succeq.156 I$, use the six-coordinate box, affine rows,
polynomial fields and subdivision tree of Sections~\ref{at:T:2}--\ref{at:T:3}.
Replace each degree block $C_{jd}$ by $B_{\ell d}C_{jd}$, where
$B_{\ell d}=u_{\ell d}/w_d(R)$. This includes the two combined
fields at indices 40 and 64. Degree scaling preserves the orbits
and leaves the coefficients of $B$ and $\eta$ in each support row
unchanged. Recompute the constant term using the scaled trace
and the support loss for the new field.

At $\ell=14$ all $B_{\ell d}=1$ and \file{bound.py} checks the
eight original bounds. At the other indices \file{bfields.py}
checks $13\cdot8=104$ supports. For degree $d'$ use Bernstein
mesh parameter $\lfloor122/d'\rfloor$ for representatives $0,17$,
$\lfloor80/d'\rfloor$ for $188,248,260,264,40,64$. The program
\file{polyext.cpp} uses the same arithmetic and input bounds as
Section~\ref{sec:T}. Include its $2\cdot10^{-8}$ allowance and round up to a
multiple of $10^{-8}$. The affine checks use \file{affine.py}.

Keep each leaf's nonnegative multipliers $\lambda_j$. For mass
coefficient $m$ pay $\|m\|^2/(4b_\ell)$. For degree $d$ the square
completion costs
\[
 B_{\ell d}\frac{4e_d}{3w_d(R)}
       \left\|\sum_{j\ {\rm field}}\lambda_j C_{jd}\right\|_F^2
\]
because the field is squared and the weight $u_{\ell d}$ divides
out one factor $B_{\ell d}$. When this factor vanishes both field
and cost vanish. The same coordinatewise endpoint test in
\file{bcompact.py} gives more than $4.8\cdot10^{-6}$ in all
$14\cdot2763$ cases.

\subsubsection{Uniform linear estimates on the six flows}\label{at:N4:3}

Use the flows $q_e$, costs $\Lambda_e$ at $\rho=-r$ and polar
conditions of Section~\ref{at:T:4}. For $h=f-\Phi$ the adjusted
transfer identity reads
\begin{equation}\label{N4:eq:local}
 \delta_r=2\sum_e\Lambda_e-\mathcal A_r(h),\qquad
 \mathcal A_r(h)=\frac{(1-x)^2J-\sum_i\langle h_i,T_{-r}h_i\rangle}{r}.
\end{equation}
Write $G_r=G_{-r,e}$, suppressing the edge. With
$\sigma_x=\sqrt{1-x^2/9}$, $a=r/\sigma_x$ and $\theta=\sqrt8\,a$,
the scaling and inverse moment estimates give
\begin{equation}\label{N4:eq:change}
 G_r(y)=\frac{\sqrt{8+\theta^2}}{3\theta}\,G_R(\theta y),
 \qquad \Lambda_e\ge5^{-1/4}D_e^{5/4}.
\end{equation}

\paragraph{Two simultaneous price tables}\label{at:N4:3.1}

For $\lambda=j/100$, $1\le j\le80$, bound $\Lambda_e$ below by
$\lambda D_e-b_\lambda$ on $x\le z_0$. Use spatial spacing $1/32$
for $z_0=.6$, $1/64$ for $z_0=1$. Since $\sigma_x\ge\sigma_1$,
$\theta\le x\le z_0$. For $u\ge0$, use the tangent
$\sqrt{8+\theta^2}/3\ge(8+\theta)/9$ in \eqref{N4:eq:change}.
If $P_d$ are the homogeneous Taylor terms of $G_R$, this gives on
$|y|\le7$ the lower polynomial
\[
 \sum_{d=1}^{35}\left(\tfrac89\theta^{d-1}+\tfrac19\theta^d\right)P_d(y)
\]
less the remainder of Section~\ref{at:T:4}, since the tail at
$\theta y$ gains $\theta^{36}$. The pure second derivatives of
$G_r$ are bounded by $(a^2/r)\E|U^2-1|\le3/8$ for standard normal
$U$, so the interpolation error remains $9h^2/64$ for spacing $h$.

Expand the polynomial in $\theta/z_0$ in the degree-35 Bernstein basis.
At index $k$ its degree-$d$ spatial multiplier is
\[
 \frac{8z_0^{d-1}}9\frac{\binom{k}{d-1}}{\binom{35}{d-1}}
 +\frac{z_0^d}9\frac{\binom{k}{d}}{\binom{35}{d}}.
\]
All multipliers lie in $[0,1]$. Apply convexity of the positive part
in the price estimate at each vertex, using common Bernstein weights.
Sum the nonnegative Gaussian hat integrals before maximizing over the
36 indices. Reflection in $u$ and the spatial tail are unchanged.
The program \file{score_ext.py} applies the rational multipliers to
\file{scoredata.py} coefficients. Rounding down adds at most one unit
per coefficient. The $10^5$ units reserved in \file{scoregrid.cpp}
suffice for three units per coefficient and one per Horner shift
since $4\cdot2109+1<10^5$. The size and product bounds still hold.

For each table \file{reduce_seg.py} checks the rescaling test of
Section~\ref{at:T:4} with $(g,K)=(3\cdot10^{-6},8000)$. Its
piecewise affine function $P$ therefore satisfies
\begin{equation}\label{N4:eq:scaled}
 0<D\le D_0,\quad y_e=D_e/D\quad\Longrightarrow\quad
 \Lambda_e/D^2\ge P(D_0y_e)/D_0^2 .
\end{equation}

\subsubsection{Interpolation of the inverse plane weights}\label{at:N4:4}

Denote the plane weight of Section~\ref{at:T:5} by
\[
 p_x(w,z)=\frac2{\sigma_x}
      \E\exp\left(-T(W'-aw,Z'-az)^2/2\right)
\]
with $W',Z'$ independent standard normals. The score estimate
$|G_r|\ge p_x H(|u|)$ gives the same joint cost $\mathcal C_e\le
2\Lambda_e$ with $p_x$ replacing the endpoint weight $p_1$.

\begin{lemma}\label{N4:lem:blend}
For $0\le L\le x\le U\le1$, $L<U$, fix any $c\in[L,U]$. Define
\[
 a_c(x)=\frac{U(1-xc/9)/\sigma_c-x\sigma_U}{U\sigma_L-L\sigma_U},
 \qquad b_c(x)=\frac{x-L}{U-L}.
\]
Both functions are nonnegative on $[L,U]$, and
\[
 \frac1{p_x}\le\frac{a_c(x)}{p_L}+\frac{b_c(x)}{p_U}.
\]
\end{lemma}
\begin{proof}
$T$ is nonnegative and convex, so $T^2$ is convex.
The Gaussian integral defining $\sigma_x p_x$ is log-concave as a
function of the scalar shift $a=x/(3\sigma_x)$ by Pr\'ekopa's
theorem on marginals of log-concave functions. Hence its reciprocal
is convex. Linear interpolation in $a$ and multiplication by
$\sigma_x$ give the coefficients
\[
 \frac{U\sigma_x-x\sigma_U}{U\sigma_L-L\sigma_U},\qquad
 \frac{x\sigma_L-L\sigma_x}{U\sigma_L-L\sigma_U}.
\]
These are nonnegative. In the first coefficient upper bound $\sigma_x$
by its tangent at $c$ and in the second lower bound $\sigma_x$ by its
chord from $L$ to $U$. This gives the stated affine majorants.
\end{proof}

\paragraph{Plane integration at the four nodes}\label{at:N4:4.1}

Use nodes $x=0,.6,.85,1$. The endpoint table gives $p_1$, and
$p_0=c_*/\phi(0)$ by the linear term of \eqref{N4:eq:change}.
At the interior nodes
$p_x(w,z)=(\sigma_1/\sigma_x)p_1(\theta w,\theta z)$, so logarithmic
derivatives gain a factor $\theta$ and the CDF correlation stays
$1/3$. Scale the plane coordinates $(|z|-\sqrt2w,|z|)$ only for
evaluating $p_1$. The capacity bins still use the original $T(w,z)$.

The estimates in Section~\ref{at:T:6} remain valid. Indeed
$\log p_x+a^2(w^2+z^2)/2$ is convex by Gaussian integration, and
$(1-a^2)/4\ge7/32$ in the quadratic envelope. For the exterior, scaling
the lower bound of Section~\ref{at:T:5} gives
\begin{equation}\label{N4:eq:plane}
 p_x(w,z)\ge\frac{\sigma_1}{\sigma_x}K_1
       \exp\big(-3\theta^2(w^2+z^2)/64\big),\qquad
 K_1=\frac{\exp((1-2/\pi)/3)}{\sqrt3\,\sigma_1}.
\end{equation}
Since $\sigma_x/\sigma_1=3/\sqrt{8+\theta^2}$,
$\log(\sigma_x/\sigma_1)\le(1-\theta^2)/16$.
When $w^2+z^2\ge192$ the right side of \eqref{N4:eq:plane} therefore
dominates the original exterior bound. The same exterior measure and
positive semidefinite rounding corrections apply to all four tables.
These steps are implemented by \file{plane_verify.py}, \file{genzero.py}
and \file{genmid.py}. The normal polynomial tables in \file{tgram.py}
are unchanged.

\paragraph{Affine lower forms}\label{at:N4:4.2}

The active metric of Section~\ref{at:T:7} is a sum of forms
$\lambda(Tv)^TW(x)^{-1}(Tv)$ on the degree-13 moment vector $v$
in each parity. The fixed maps $T$ extract the mass, the positive
normal orders and the anchored differences with respective weights
$1,.7s^{a'},.3$, where $s=.6$ and $a'$ is the normal order.
Only $1/p_x$ varies in each Gram density. For the certified
node bounds $W_L,W_U$, Lemma~\ref{N4:lem:blend} gives
$W(x)\preceq\bar W(x)=a_c(x)W_L+b_c(x)W_U$.
For the anchored term apply this on each of the 33 bins before
tensoring with the fixed positive normal Gram and summing.
Use the fixed test $Z=\bar W(c)^{-1}T$ to obtain the affine lower form
\begin{equation}\label{N4:eq:dual}
 \lambda v^T\big(Z^TT+T^TZ-Z^T\bar W(x)Z\big)v .
\end{equation}
Indeed, complete the square with vector $Zv$. Denote the weighted sum
in character $\chi$ by $M_\chi(x;\kappa)$. The true cost is
nonnegative even if an affine lower form is indefinite away from $c$.

\subsubsection{Matrix comparison and conclusion}\label{at:N4:5}

\paragraph{The finite active degrees}\label{at:N4:5.1}

In the four character spaces of Section~\ref{at:T:7}, use these
ranges of $x$, plane nodes and common tangent and dual centers $c$.
\[
\begin{array}{cccc}
\toprule
 {[l,u]}&[L,U]&c&\text{price table}\\
\midrule
 {[0,.6]}&[0,.6]&.3&1/32\\
 {[.6,.85]}&[.6,.85]&.725&1/64\\
 {[.85,.95]}&[.85,1]&.9&1/64\\
 {[.95,1]}&[.85,1]&1&1/64\\
\bottomrule
\end{array}
\]
Let $H_{\chi,d}$ be the degree-$d$ block of the matrix $H_\chi$ from
Section~\ref{at:T:7}. It includes the scalar
$-3(-1/3)^d$ multiplying the degree-$d$ output Gram.
For auxiliary order $n$ with $d+n\ge1$ the actual noise block in $\mathcal A_r$ is
\[
 (-1/3)^n x^{d+n-1} H_{\chi,d}.
\]
This is positive semidefinite for $m=d+n-1$ even, negative
semidefinite for $m$ odd. For an affine upper bound
$\widehat H_{\chi,n}(x)$ on $[l,u]$, replace $x^m$ by its chord
for even $m$ and its tangent $u^m(1+m(x/u-1))$ for odd $m$.
Convexity gives both comparisons. For $d=n=0$ use $(2-x)H_{\chi,0}$
exactly since adjusting for $J$ replaces $1/x$ by
$(1-(1-x)^2)/x=2-x$. All bounds extend to zero.

For $n=0$ number the operator choices $0,1,2$. On intervals 2--4
take $\kappa$ and the covariance correction $\mathcal V$ from the
three rows of Section~\ref{at:T:7} in order, with factor $b=1$.
On interval 1 take respectively
\[
 (.88,.88,.88),\qquad (.83,.90,.985),\qquad (.83,.985,.985)
\]
and use the columns \file{L} of \file{T700.json} with $b=1/2$ for
each choice. In either case $\sum_\chi b\mathcal V_\chi\ge0$
on the actual moments.

Let $N_\chi$ extract the normal first moments in a character.
At each endpoint $y=l,u$ for each choice, the test on the active
polar subspace is
\begin{equation}\label{N4:eq:operator}
 M_\chi(y;\kappa)-\widehat H_{\chi,0}(y)-b\mathcal V_\chi+
           N_\chi^T R_{\chi,y} N_\chi \succ0 .
\end{equation}
After eliminating the polar constraint, let $A$ denote the matrix of
the first three terms, split into normal coordinates $I$ and remaining
coordinates $J'$. At each endpoint \file{op_ext.py} proposes
\[
 R_{\chi,y}\ \simeq\
 A_{IJ'} A_{J'J'}^{-1} A_{J'I}-A_{II}+.001 I_{\rm normal}
\]
by numerical linear algebra and rounding to $10^{-7}$. The checker
uses the resulting exact rationals in \eqref{N4:eq:operator}.
For $n=1,2,3$ it also tests
\begin{equation}\label{N4:eq:aux}
 M_\chi(y;(.755,.755,.755))-\widehat H_{\chi,n}(y)\succ0 ,
\end{equation}
using the auxiliary polar constraint when $n=1$.
This single weight vector suffices since every choice has $\kappa_i\ge.755$ and the actual joint cost is nonnegative.
For $n\ge4$ the true noise block is the one for $n=2$ or $3$ of
matching parity times $r^{n-2}$ or $r^{n-3}$, respectively. The
true positive cost therefore dominates every higher auxiliary order.

The $4\cdot2\cdot4\cdot6=192$ tests of size 840 use the same
substitutions and row diagonal dominance check on the residual
$A'-B_0B_0^T$ as Section~\ref{sec:T}, now at 256 bits. The dyadic product in
\file{exact_pd.py} uses exact integers with a ball arithmetic fallback.
Interpolate $R_{\chi,y}$ affinely to certify \eqref{N4:eq:operator}
and \eqref{N4:eq:aux} throughout each interval.

\paragraph{Omitted degrees and scalar comparison}\label{at:N4:5.2}

By \eqref{N4:eq:plane} the relative cost of the plane Schur estimate
in Section~\ref{at:T:5} increases by at most $\sigma_x/\sigma_1$.
For omitted degrees $d>13$ only odd $d+n$ contribute adversely,
with relative factor $x^{d+n-1}\le x^{14}$. Since $x^{14}\sigma_x$
increases on $[0,1]$, the endpoint bound $\tau=.0055/.7$ of
Section~\ref{at:T:7} suffices throughout
(\file{verify_tail} in \file{certify.py}).

Return to edge coordinates by the orthogonal sum and difference map
of Section~\ref{at:T:7}. With $\overline R$ interpolating the two
endpoint charge matrices, summing gives for each choice
\[
 \mathcal A_r(h)\le2\sum_e(\kappa_e+\tau)\Lambda_e+j^T\overline Rj .
\]
Since $j_e=Dy_e/c_*$, \eqref{N4:eq:local} and \eqref{N4:eq:scaled} yield
\[
 \frac{2\alpha^2}{D^2}\delta_r
 \ge \frac{.470939}{D_0^2}\sum_e(1-\kappa_e-\tau)P(D_0y_e)
       -y^T\overline R y .
\]
Use the ordered pair totals and exact rational subdivision of
Section~\ref{at:T:8}. On each rectangle \file{reduce_seg.py}
finds one common choice giving more than $10^{-4}$ at both ends.
This suffices for the affine interpolation. Thus the local estimate
holds through $D_0$. Together with Section~\ref{at:N4:2} and the equality case
$D=0$ of Section~\ref{sec:T}, this proves Theorem~\ref{N4:thm}.\hfill$\square$

\Needspace{9\baselineskip}
\subsection{Four balanced cells at positive correlations}\label{sec:P4}

\subsubsection{Statement}\label{at:P4:1}
With $V,\Phi,B,\alpha,D$ as in Section~\ref{sec:T}, assume $J=0$, that is,
$\E f_i=1/4$ for every cell. For the replay commands see Section~\ref{at:T:10}.
\begin{theorem}\label{P4:thm}
For every balanced fuzzy partition in any finite dimension and
$0<r\le r_0=2/25$,
\[
 \delta_r^+\colonequals\frac{S_r(\Phi)-S_r(f)}{r}\ge
 \min\left\{\frac{D^2}{20000\alpha^2},\, .000017\right\}.
\]
Equality of the two stabilities is possible only for the tetrahedral
partition up to isometric embedding, permutation of labels and null
sets.
\end{theorem}

\subsubsection{A first-moment bound suffices at large displacement}\label{at:P4:2}

Set $D_+=.0118$. We first prove
\begin{equation}\label{P4:eq:gap}
 D\ge D_+\quad\Longrightarrow\quad e_1-W>g=.00975.
\end{equation}
If $\lambda_{\min}(B)\le.156$, the first Bernstein comparison of
Section~\ref{at:N4:2} gives $F_1=a_*(e_1-W)>.009>a_*g$
by \file{rank_ext.py}. Indeed only the terms linear in $x$ enter
that coefficient and $J=0$.

Otherwise apply the box test of Sections~\ref{at:T:2}--\ref{at:T:3} to
$e_1-W$ with the trace row $\tr B+D_+/\alpha-3\alpha\le0$.
Use its affine rows at $\eta=0$ and the affine parts of the fields,
which give the further valid rows
\[
 2\tr(Z_jB)-\E\max_i v_i\cdot(2Z_jX'+\xi_j)\le0 .
\]
For a combined row $b+\sum_i a_i y_i\le0$ on a leaf
$\prod_i[l_i,u_i]$ in the same six coordinates of $B$, concavity gives
\[
 e_1-W\ge e_1+b+\sum_{i=1}^6
 \min_{z\in\{l_i,u_i\}}(a_i z-w_i z^2),\qquad w=(1,1,1,2,2,2).
\]
The program \file{pos_far.py} checks the affine bounds by integration
on tie planes and verifies \eqref{P4:eq:gap} on all 2,777 leaves of
\file{positive_tree.txt} with the supplied nonnegative multipliers.

To transfer this bound to positive noise let $t=.65$ and
$z=\Ncdf^{-1}(1/4)$. By Borell's inequality applied to each cell,
\[
 S_t(f)-1/4\ \le\
 U=\frac{2}{\pi}\int_0^{\arcsin t}
       \exp\left(-\frac{z^2}{1+\sin s}\right)\dd s .
\]
The integral sums the four halfspace increments from zero correlation,
using the independent threshold coordinates of Section~\ref{at:T:2}. For $0<r\le r_0$ all degree-$d$ contributions with
$d\ge2$ satisfy $r^d\le(r/t)^2t^d$. Hence
\[
 S_r(f)-1/4\le rW+(r/t)^2(U-tW).
\]
This is increasing in $W$. Keeping just degrees one through four
of the reference expansion therefore yields
\[
 \delta_r^+\ge
 g+r\left(e_2-\frac{U-t(e_1-g)}{t^2}\right)+r^2e_3+r^3 e_4.
\]
The cubic has increasing derivative. At $r_0$, \file{pos_far.py}
checks with ball arithmetic that the derivative is negative and
the cubic exceeds $.000017$.

\subsubsection{A one-variable estimate for transfers}\label{at:P4:3}

Use the transfers of Section~\ref{at:T:4} with $\rho=r$.
For $h=f-\Phi$ we have
$\delta_r^+=2\sum_e\Lambda_e-\mathcal A_r^+(h)$, where
$\mathcal A_r^+(h)=r^{-1}\sum_i\langle h_i,T_r h_i\rangle$.
With $a=r/\sqrt{1-r^2}$ and $s=(u^2+w^2+z^2)/2$, the reflected
score satisfies
\[
 |G_{r,e}|\ge c_*|u|\exp(-a^2s+\sqrt8\,aAw),
 \qquad A=\frac{\E[uw\ind_{C_i}]}{2\alpha}.
\]
We have $0\le A<.19$. Indeed the $w$-sections of $C_i$ are upper
rays when nonempty, so $\E[uw\ind_{C_i}]\ge0$. For $i=1,j=2$
the three off-diagonal quadratic coefficients of $\ind_{C_1}$ coincide
by permutation symmetry. If their value is $c$, then $12c^2\le e_2$
by label symmetry and orthonormality. As
$w=X'_1$, $u=(X'_2+X'_3)/\sqrt2$, this gives
$A\le\sqrt{e_2/6}/(2\alpha)<.19$.

Let $d=r_0/\sqrt{1-r_0^2}$. On $w\ge0$ we may use the smaller
exponential $C(s)=\exp(-d^2s)$. On $w<0$, the support restriction
$|u|\ge |z|-\sqrt2w$ implies both $3w^2\le2s$ and
$u^2\ge w^2+z^2$. We may use
$B(s)=\exp(-d^2s-.76d\sqrt{s/3})$ there.

Under the probability measure proportional to $|u|\,d\ga_3$,
$u^2/2$ and $(w^2+z^2)/2$ are independent standard exponentials.
Thus $s$ has density $se^{-s}$, their first fraction $u^2/(2s)$
is uniform on $[0,1]$ independent of $s$, and the sign of $w$ is
independent of both. Conditional on $s$ the admissible part of
$w<0$ consequently has probability at most $1/4$. It follows that
$\Lambda_e\ge\lambda D_e-b_\lambda$ with
\[
 b_\lambda=\frac{2\alpha}{\sqrt\pi}
       \int_0^\infty se^{-s}
       \left(\tfrac14(\lambda-B(s))_+
              +\tfrac12(\lambda-C(s))_+\right)\dd s .
\]
For $\lambda=j/100$, $1\le j\le95$, \file{pscore2.py} bounds the
increasing bracket by its right-end value on 1,024 equal parts of
$[0,36]$ and by $\lambda$ thereafter. Integrate using $(1+s)e^{-s}$
and round up to multiples of $10^{-12}$. The rescaling test of Section~\ref{sec:N4} applies with $D_+$ replacing $D_0$ and the hull inequalities rechecked.

\subsubsection{A reduced local matrix test}\label{at:P4:4}
With $x=3r\le.24$, use the reflected plane weight $p_x(-w,-z)$
in the reciprocal interpolation of Section~\ref{at:N4:4}.
Use plane nodes $0,.30$ and center $.12$ for the affine lower
forms. The error estimates are radial. In the CDF formula of
Section~\ref{at:T:6}, reversing signed $z$ at fixed $w$ exchanges
the two arguments. Thus with $t=z-\sqrt2w$, the substitution
$(t,z)\mapsto(-\theta t,-\theta z)$ evaluates the reflected weight,
implemented by \file{genmid.py} at $-30$. The support bins still use
the original $|z|-\sqrt2w$.

\paragraph{Paying for all active orders above seven}\label{at:P4:4.1}

All positive degrees contribute adversely. Retain active degrees
through seven and apply the Schur estimate of Section~\ref{at:T:5}
with $s=.6$ and $K$ there replaced by
$K_0=\exp((1-2/\pi)/3)/\sqrt3$. Indeed the reflected weight is at
least $K_0\exp(-3(w^2+z^2)/64)$ by Section~\ref{at:N4:4}. Use
$r^{d'+n-1}\le r_0^7s^{d'}/s^8$ for active degree $d'\ge8$ and
auxiliary order $n$. With the incidence norm squared four, the
omitted cost is at most $\tau\sum_e\mathcal C_e$, since
\[
 \frac{4L_s r_0^7}{s^8\cdot .7\cdot .65\cdot .8}
 <.000024<\tau=.0001 .
\]
The program tests the comparison with $\tau$ directly.

\paragraph{Compression and noise}\label{at:P4:4.2}

At each of the two test endpoints $x=0,.24$ and in each single-edge
parity, take the affine lower matrix of size 280 from the dual Gram
forms in Section~\ref{sec:N4}. Partition it as
$\left(\begin{smallmatrix}A&B\\B^T&C\end{smallmatrix}\right)$
with $A$ on the 60 coordinates through degree seven. The program
checks $C\succ0$ directly and uses the Schur complement
$A-BC^{-1}B^T$ as the reduced lower bound. Indeed the full form at a
fixed low-degree vector is at least this value for all high-degree
vectors. For intermediate $x$ use the chord of the two reduced forms.
The full form is affine, so the chord is still a valid lower bound.
All covariance polynomials and their required products in the
operator test have degree at most seven.

In the notation of Section~\ref{at:N4:5}, on the retained active
degree $d'$ and auxiliary order $n$, the noise block is
\[
 (-1)^{d'+1}(1/3)^n x^{d'+n-1} H_{\chi,d'} .
\]
The apparent exception $n=d'=0$ vanishes by the equal masses. At
$n=0$ we impose both the mass constraint and the polar symmetry
constraint. The mass constraint is exactly the output order-zero
equation used for the auxiliary first moments in Section~\ref{sec:T}.
For $n=1$ impose just that equation. The nonzero blocks are positive
semidefinite times nonnegative integral powers of $x$, so their chords
are upper bounds. At $n=2$ test all retained coordinates without a
constraint. This suffices for $n>2$ since the true block decreases
by the factor $r^{n-2}$ and the actual cost is nonnegative.

\paragraph{Charges and scalar comparison}\label{at:P4:4.3}

Use the covariance correction from \file{T700.json} multiplied by
$1/2$. The four choices of pair weights are
\[
 \begin{array}{cc}
 (.88,.88,.88)&(.83,.985,.985)\\
 (.90,.90,.90)&(.84,.97,.985).
 \end{array}
\]
For the auxiliary tests use the common minimum $.83$. For each of
the four characters and both endpoints the program \file{pos_operator.py}
checks four active and two auxiliary matrix inequalities of size 180,
using the same substitution, rational charge nomination and directed
positivity check as in Section~\ref{sec:N4}. These are 48 tests in addition to
the four tests of $C$ in the compression step. Interpolation gives
the required inequalities on the whole interval.

In the scalar test of Section~\ref{sec:N4} the same choice must work at both
endpoints. With the uniform prices above, \file{reduce_seg.py} checks
55 rectangles and gives $2\alpha^2\delta_r^+/D^2>10^{-4}$
for $0<D\le D_+$. The far estimate and the characterization of
$D=0$ in Section~\ref{sec:T} prove Theorem~\ref{P4:thm}.\hfill$\square$

\clearpage
\section{The negative interval and continuation}\label{sec:topic:N56}
\subsection{The common reduction and the first two cases}\label{sec:N56}

\subsubsection{The common hypothesis}\label{at:N56:1}
For $5\le k\le15$ use the fractional assignment and polar frame
of pages~\pageref{intro:gaussian} and~\pageref{intro:map}. Set $r=1/n$, $s=\sqrt{k/n}$. Sections~\ref{sec:N56}, \ref{sec:N79}
and \ref{sec:N10} assume the endpoint comparison and test the same hypothesis
for $0<x<1$,
\begin{equation}\label{N56:test}
 S_{-rx}(f)-S_{-rx}(C)\le (1-x)^2\zeta+10^{-20}x(1-x).
\end{equation}
It suffices to bound $D$ and, where needed, $N$ tightly enough for
Section~\ref{sec:NL}. Section~\ref{sec:NG} then converts the allowance into a distance
estimate.
\begin{theorem}\label{N56:main}
Assuming the endpoint comparison and \eqref{N56:test}, $D<.0104$ for $k=5$ and $D<.0044$ for $k=6$.
\end{theorem}

\subparagraph*{Chosen score.}
Write $L_{i\cdot}=\ell_i u_i^\top$ with $\ell_i\ge0$. The unit
vectors $u_i$ lie in an $n$-space since the rows sum to zero. Pad
as needed, choosing directions for zero rows in that space. Given
the Gaussian input $G$, draw $I$ with probabilities $f_i(G)$. Set
$y_i=\la u_i,G\ra$, $y=y_I$. For independent standard normals
$Z_i$, write $M=\max_i Z_i$, $\mu=\EE M$, $\nu=\EE M^2$.
Since $y\le\max_i y_i$, the maximum theorem of Mulgund
\cite[Theorem 1.1]{max}
gives $y\le_{\rm st}y_*=s(M-\bar Z)$. Thus
\begin{align*}
 m&=\EE y_*=s\mu,\quad m_2=\EE y_*^2=s^2(\nu-1/k),
 &Y&=\EE(y_*-y)=m-\sum_i\ell_i\ge0,\\
 p_i&=\EE f_i,\quad v=m/k,\quad F=kv^2=\mu^2/n,
 &V&=\sum_i(\ell_i-v)^2 .
\end{align*}
For Hermite energies $E_j=\|\Pi_j f\|_2^2$, $A_j=\|\Pi_j C\|_2^2$,
we have $E_0-A_0=\zeta$, $E_1=W=\sum_i\ell_i^2$, $A_1=F$
and $F-W=2vY-V$.

\subsubsection{Reduction to two moment inequalities}\label{at:N56:2}
In the subtraction on page~\pageref{intro:interior} take $b=2$ and divide by $n^2$.
The result is at most $10^{-20}n/(1+x)$, hence at most
$\varepsilon/n^2$ for $\varepsilon=10^{-16}$.
The terms of degrees zero and one contribute at least
$U=F-W+B_0\zeta$ with $B_0=3n/2$. Degree three cancels.
The coefficients of $E_j-A_j$ are $c_x=rx/(1+x)$ at two and
$(-1)^{j+1}c_x x r^{j-2}(1+x+\cdots+x^{j-4})$ at $j\ge4$.

Since $C$ assigns opposite inputs distinct labels, its even and
odd energies each equal $1/2$. For $f$ the even energy is
$(\EE\|f(G)\|^2+\EE\la f(G),f(-G)\ra)/2\le1/2+P_-$ with
$P_-=\PP(y\le0)$. Indeed $f_i(G) f_i(-G)$ is bounded by
$f_i(G)$ on $y_i\le0$ and by $f_i(-G)$ elsewhere.
As $(j-3)r^{j-2}$ decreases for $j\ge4$, charge all even competitor
terms from four at $c_x x r^2$, retaining the reference credit at
four. Drop the odd competitor terms from five and charge the odd
reference at five and then at seven. This gives
\begin{align*}
 K&=r^2(1/2-1/k-A_2-A_4)+2r^3 A_5+4r^5(1/2-F-A_3-A_5)\ge0,\\
 \varepsilon/n^2&\ge U+c_x\big[(1+xr^2)(E_2-A_2)-x(K+r^2P_-)\big].
\end{align*}
If $U>\varepsilon$ the bracket is negative. Using
$x\le(1+xr^2)/(1+r^2)\le1$ and $c_x\le c=r/2$ gives the alternatives
\begin{align}
 U&\le\varepsilon, \label{N56:base}\\
 U+c\big[(1+r^2)(E_2-A_2)-K-r^2P_-\big]&\le\varepsilon. \label{N56:res}
\end{align}

\subparagraph*{A family of second degree tests.}
Let $R$ be the length of the projection of $G$ onto the chosen
$n$-space and $C_u=(\la u_i,u_j\ra)_{ij}$. The rank bound gives
$Z=\tr C_u^2-k^2/n\ge0$. Put
\[
 \lambda=\frac{n(m_2-1)}{k(n-1)}=\frac{\nu-1}{n-1},\qquad
 H_i=\frac\lambda2(y_i^2-R^2/n),\qquad
 A_2=\frac{n(m_2-1)^2}{2k(n-1)}.
\]
For the regular assignment and its own centroid directions the
degree-two components are exactly $H_i$. Indeed on the $n$-space the stabilizer of one label fixes
its axis and acts by the standard permutation representation on the
orthogonal complement. The quadratic is traceless by radial
independence, and pairing against $y_i^2-R^2/n$ fixes the coefficient.
In particular $\sum_i\|H_i\|_2^2=A_2$ also for arbitrary directions.
The Gaussian fourth moment identity gives
$\|\sum_i H_i\|_2^2=\lambda^2 Z/2$.
For $0<d\le1$ test the second degree against
$d(H_i-\sum_j H_j/k)$. Subtracting the common average leaves the
pairing unchanged since $\sum_i f_i=1$.
Completing the square yields
\[
 E_2-A_2\ge d\lambda(\EE y^2-m_2)
          -(1-d)^2 A_2+\frac{d^2\lambda^2}{2k}Z.
\]

For $0\le H<h$ put $U_h(t)=(H-t)_+^2+(t-h)_+^2$.
Since $2ht-t^2+U_h(t)$ is nondecreasing, stochastic comparison gives
\[
 \EE y^2-m_2\ge-2hY+\EE U_h(y)-\EE U_h(y_*).
\]
Summing over the $k$ unit normals bounds the upper excess by
$L_h=k[(1+h^2)\Phi(-h)-h\ph(h)]$, with $\Phi,\ph$ the normal
cdf and density. For the lower excess, the regular event
$y_*\le t$ for $t\ge0$ is a simplex with vertices $-nt u_i^*$ in
the regular directions. Its volume is $(nst)^n\sqrt{k}/n!$ by
the edge Gram determinant. Multiply by the maximum Gaussian density
and integrate against $2(H-t)$ on $[0,H]$ to get the upper bound
$L_H=2(ns)^n\sqrt{k}\,H^{n+2}/[(2\pi)^{n/2}(n+2)!]$.

\subparagraph*{Specialization to five and six labels.}
Set $T=c(1+r^2)d\lambda$, choosing $TH^2\ge cr^2$.
Since $\EE U_h(y)\ge H^2P_-$, \eqref{N56:res} yields simultaneously
\begin{align}
 aY-V+B_0\zeta+eZ&\le E,\qquad a=2(v-Th),\quad e=Td\lambda/(2k),
 \label{N56:prof}\\
 E&=\varepsilon+c[K+(1+r^2)(1-d)^2 A_2]+T(L_H+L_h).\notag
\end{align}
For \eqref{N56:base} use \eqref{N56:prof} with $a=2v$, $E=\varepsilon$ and $e=0$.

\subsubsection{Width estimates and the polar objective}\label{at:N56:3}
In the tilted rectangle
estimate of Section~\ref{at:F67:6} use
\[
 l(t)=\ph(t)/\Phi(t),\qquad w(t)=t+l(t),\qquad
 \Lambda(w(t))=\log\Phi(t)+l(t)^2/2.
\]
For $b\ge0$ and price $\pi$ put $\sigma_b^2=b^2/s^2+1/k$ and
\begin{align*}
 J_{b,\pi}={}&-\mu/k-\pi/k-k^{-1}\!\int_{-\infty}^{-.55}\Phi^k
               -10^{-9}\\
 &+\int_{-.55}^{10}\!\Phi(t)^k
 \left[\Lambda\big((w(t)+\pi)/\sigma_b\big)-\Lambda(w(t))\right]dt.
\end{align*}
Our grid uses $b=j/100$, $j=0,2,\ldots,150$. For $j<46$ use
$\pi=-.525$, otherwise take $\pi=13(b-1)/15+i/50$ for
$i=-4,\ldots,4$, retaining only $|\pi|\le.53$. For any independent
choices on this grid,
\begin{equation}\label{N56:width}
 \sum_i\big[(b_i/s)\ell_i+J_{b_i,\pi_i}-\pi_i(p_i-1/k)\big]\le0.
\end{equation}
Also
\begin{equation}\label{N56:linear}
 Y\ge s\gamma\min(s^{-4}Z,.538^2),\qquad
 \gamma=\begin{cases}.0124&k=5,\\.0096&k=6.\end{cases}
\end{equation}

For \eqref{N56:width}, compare the selected priced score with the
maximum for $b_i y_i/s+G_0/\sqrt k-\pi_i$, where $G_0$ is independent
standard normal. Use Section~\ref{at:F67:6.1} with the covariance gain
discarded. The grid satisfies the required threshold and tail
conditions $w(-.55)+\pi>0$, $|\pi|\le.53$, $\sigma_b<1.5$.
For \eqref{N56:linear} take $b_i=1,\pi_i=0$ and the increasing score
$Q(t)=st$. Its selected expectation is $m-Y$.
The normalized covariance $R_b=C_u/s^2+\1\1^\top/k$ satisfies
\[
 \|R_b-I\|_F^2=s^{-4} Z+2\1^\top C_u\1/(ks^2)\ge s^{-4} Z.
\]
Use the common threshold centered correction of Section~\ref{at:F67:6.1}
with $h_0=.538$. The integral of its nonnegative retained bracket
against $\Phi^k$ is at least $\gamma$, as verified below.
The attenuation, regularization and power series arguments of
Section~\ref{at:F8:3.1} apply
for both values of $k$. In the graph sums the injection counts use
the actual $k$, as do the moment tails. The entry sum estimates
from eight labels hold by padding the normalized zero-diagonal
matrix with zero rows and columns. The marked graph bounds in
Section~\ref{sec:F8} use $(k-1)!/(k-m)!$ and $(k-2)!/(k-m)!$ for one and two
distinguished positions of an $m$-vertex graph. These counts apply
unchanged for $m\le k$, and larger graphs have no injections.

\subparagraph*{Separable constraints.}
For any $\eta>0$, use lower bounds for $J$ in
\[
 Q_\eta(t)=\max_{b,\pi}
 \left[\eta b t+\eta sJ_{b,\pi}-\frac{(\eta s\pi)^2}{4B_0}\right],
 \qquad
 P_{a,\eta}(t)=-(t-v)^2-a(t-v)+Q_\eta(t).
\]
Add $\eta s$ times the left side of \eqref{N56:width} to the left
of \eqref{N56:prof}, then minimize separately over $p_i-1/k$.
The result is
\begin{equation}\label{N56:cell}
 \sum_i P_{a,\eta}(\ell_i)\le E-eZ,\qquad
 \sum_i P_{\eta,\eta}(\ell_i)+(a-\eta)Y\le E-eZ.
\end{equation}
These are equivalent, since $\sum_i(\ell_i-v)=-Y$.

\subparagraph*{Polar bound.}
For $0\le t<n s^4/(n-1)$ let
\[
 g(t)=ns-\sqrt{s^2-\sqrt{(n-1)t/n}}
            -(n-1)\sqrt{s^2+\sqrt{t/(n(n-1))}} .
\]
Suppose $Z\le z$ in this range, $Y\le Y_0<m$ and
$\ell_i\le u$. With $W_0=(m-Y_0)^2/k$, if
$C_0\ge s^2(v+u+Y_0/k)/(2W_0)$ then
\begin{equation}\label{N56:polar}
 D\le v\big[Y+C_0 V+s g(Z)\max_i\ell_i\big].
\end{equation}
The interpolation in Section~\ref{at:F67:6.2} applies to both label
counts since $s^2-\sqrt{(n-1)z/n}>0$. Its trace bound with
$\alpha=sv$, $x_i=\ell_i-v$
and $W\ge W_0$ bounds the coefficient on $(\ell_i-v)^2$ by
$vs^2(v+u+Y_0/k)/(2W_0)\le v C_0$.

Furthermore $g$ is convex. Its convergent binomial series in
$\sqrt{t}$ has zero constant and linear coefficients and nonnegative
remaining coefficients, since for $j\ge2$ one has
$-\binom{1/2}j[(-1)^j+(n-1)^{1-j}]\ge0$.

\subsubsection{Certificate and conclusion}\label{at:N56:4}
From \path{negative/k56/} in the \hyperref[intro:code]{computational supplement},
run \texttt{python3 verify.py} with assertions enabled, NumPy and python-flint. The file \texttt{width.py}
regenerates both width bounds. There are no saved input tables.

\subparagraph*{Gaussian coefficients.}
Use density $k\ph\Phi^n$ for the moments of $M$. For $A_j$,
$j\le5$, let $d$ be the degree on the winning coordinate and
$b_1\le\cdots\le b_q$ the positive degrees on competitors,
with $d+\sum_i b_i=j$ and $q\le n$. For fixed coordinates
the squared coefficient is
\[
 \frac{1}{d!\prod b_i!}
 \left[\int_{\mathbb R}\!{\rm He}_d(t)\ph(t)^{q+1}\Phi(t)^{n-q}
          \prod_i {\rm He}_{b_i-1}(t)\,dt\right]^2 .
\]
This follows by integrating the probabilists' Hermite polynomials
on the losing half-lines. Weight each term by
$k n!/[(n-q)!\prod_\ell m_\ell!]$, where $m_\ell$ counts parts equal
to $\ell$. Enclose the integrals by complex ball quadrature on
$[-14,14]$ with absolute and relative targets $10^{-22}$ and add
radius $10^{-26}$ for the tails. For $|t|\ge14$ and $j\le5$,
$|{\rm He}_j(t)|\le(2|t|)^j$, so this allowance follows by
integrating $k(2|t|)^5\ph(t)$ there, even for $k\le9$.

\subparagraph*{Width arithmetic.}
For $J$ use the weighted midpoint and lower secant procedure
of Section~\ref{at:F67:6.3} with the current $k$ in the variance
and weight. The panel width is $.001$. The table for
$(w,\Lambda\circ w)$ uses $[-12,29]$ in steps $.0005$.
Both endpoint inequalities for each bracketing pair are checked.
The scales $10^8,10^9$ for coordinates and weights, including
the signed 64-bit bounds, are as in Section~\ref{sec:F67}. In particular the secant
product is bounded by $(4\cdot10^8)(30\cdot10^8)$ and the weighted
ordinate product by $(2\cdot10^9)(4\cdot10^8)$.
The integral to $-.55$ is bounded by quadrature from $-14$ plus
$10^{-20}$. Price constants are rounded down to multiples of
$10^{-12}$. For \eqref{N56:linear}, use Hermite orders through $14$
and panels of length $1/160$ on $[-.5,3]$. Enclose the entire panel
by the centered recurrences of Section~\ref{sec:F8}, keeping only strictly positive
gains with all positivity checks verified. Use the left endpoint for
$\Phi^k$. These are the steps of the common score calculation
in Section~\ref{sec:F67} with $Q'/s=1$.

\subparagraph*{Length panels.}
Since $\ell_i\le\EE(y_i)_+=\ph(0)<.4$, use closed panels
$[j/N,(j+1)/N]$, $N=10^4$, $0\le j<4000$.
For $P_{a,\eta}(t)-d_0(t-v)^2$, $d_0\ge0$, fix a price line
proposed at the midpoint. Concavity allows a lower bound using
the two endpoints with directed balls. Round down in units of
$10^{-11}$ and the allowed sum up in those units. Discard a panel
if its lower bound plus $n$ times the least remaining bound exceeds
the allowed sum. This test includes shared endpoints.

For \eqref{N56:res}, apply the first constraint of \eqref{N56:cell}
dropping the nonnegative $eZ$ with the following rows, in order,
for four passes.
\[
\begin{array}{c|ccc}
 d&H&h&\eta-a\\\hline
 .60&.61&1.85&-.02\\
 .85&.51&2&.02\\
 1&.50&2.4&-.02\\
 1&.50&2.7&.02
\end{array}
\]
This confines all lengths to $[.205,.295]$ for $k=5$ and
$[.19,.26]$ for $k=6$. For \eqref{N56:base} keep $[0,.4]$.

\subparagraph*{Excluding large $Z$.}
Assume $Z\ge z$ with the following values and use
$Y\ge s\gamma\min(s^{-4}z,.538^2)$ in the second constraint
of \eqref{N56:cell}. In rows using \eqref{N56:res} take $d=1,H=.5$.
All tested $\eta$ are less than $a$.
\[
\begin{array}{c|rccc}
 &k&z&h&\eta\text{ in order}\\\hline
 \eqref{N56:base}&5&.30&-&2v-.075\\
 \eqref{N56:base}&6&.15&-&2v-.075\\
 \eqref{N56:res}&5&.85&2.8&.25,\ .21,\ .12\\
 \eqref{N56:res}&6&.425&3&.19,\ .15
\end{array}
\]
In the first two cases even $k$ times the smallest panel value
exceeds the permitted sum. In the last two discard panels successively
using these tests. No panel remains. Thus $Z<z$.

\subparagraph*{Final bounds.}
Return to all length panels in the intervals obtained before
assuming $Z\ge z$. For \eqref{N56:base} take $\eta=2v-.04$, $C_0=1.30$.
For \eqref{N56:res} take $d=1,H=.5,h=2.8$, $C_0=1.15$ and
$\eta=.25,.21$ respectively. Write $w_0=a-\eta>0$.
Let $J_j$ lower bound $P_{\eta,\eta}(t)-w_0 C_0(t-v)^2$
on panel $j$, and $J=\min J_j$. By \eqref{N56:cell},
\[
 w_0(Y+C_0 V)\le E-eZ-\sum_i J_{j_i}.
\]
Use $Y_0=(E-kJ)/w_0$ to check the conditions in \eqref{N56:polar}.
Keeping the panel of the largest length separately then gives
\[
 D\le\frac v{w_0}\left[E-eZ-nJ+
   \max_j\left(w_0 s g(Z)\frac{j+1}N-J_j\right)\right].
\]
This bound is convex in $Z$, so it suffices to evaluate it at
$0,z$. The computed upper bounds, rounded up, are
\[
\begin{array}{c|rcc}\toprule
 &k&0&z\\\midrule
 \eqref{N56:base}&5&.00120&.00360\\
 \eqref{N56:base}&6&.00026&.00121\\
 \eqref{N56:res}&5&.00484&.01012\\
 \eqref{N56:res}&6&.00149&.00402\\\bottomrule
\end{array}
\]
In the first alternative the zero column also bounds $-vkJ/.04$,
an input to the first-moment estimate. The checker tests all eight
entries separately. Taking the larger of the two columns proves
Theorem~\ref{N56:main}.

\Needspace{9\baselineskip}
\subsection{Seven through nine labels}\label{sec:N79}

\subsubsection{The reduction}\label{at:N79:1}
For $7\le k\le9$ use the common hypothesis of Section~\ref{sec:N56},
including the endpoint comparison.
Use the polar frame of page~\pageref{intro:map} and put
$T=\|nB^2/\tr B^2-P\|_F^2$ when $B\ne0$.

\begin{theorem}\label{N79:thm}
Under these hypotheses and the width estimates below,
$B\ne0$ and the following strict upper bounds hold.
\[
\begin{array}{c|ccc}\toprule
 k&T&D&N\\\midrule
 7&.22&.00213&.059\\
 8&.135&.00104&.041\\
 9&.115&.000715&.0341\\\bottomrule
\end{array}
\]
\end{theorem}

\subparagraph*{Rescaling for seven through fifteen labels.}
Keep $M,\mu,\nu,m,m_2,F,E_j,A_j$ from Section~\ref{sec:N56}. Denote its chosen
and regular scores by $Y,Y_*$ and their mean difference by
$\Delta=\EE(Y_*-Y)$. Put $p=n/k$ and normalize masses and lengths by
\[
 z_i=k\EE f_i-1,\quad z^2=\sum_i z_i^2,\quad
 r_i=k\ell_i/m,\quad v=k^{-1}\sum_i(r_i-1)^2,\quad
 \xi=1-E_1/F .
\]
Then $m=\mu/\sqrt p$, $\sum_i r_i^2=k(1-\xi)$, and summing
the lengths gives
\begin{equation}\label{N79:deficit}
 \Delta=m-\EE Y=m(\xi+v)/2\ge0 .
\end{equation}

\subsubsection{A comparison with no third level}\label{at:N79:2}
Multiply the parity bound in Section~\ref{at:N56:2} by $n^2$.
With $\varepsilon=10^{-16}$, $c=x/(1+x)$, $M_0=n^3 z^2/k^2$,
$L=n^2 F\xi$ and $\mathcal B=nK$ from that bound,
\begin{equation}\label{N79:residual}
 \varepsilon\ge \tfrac32 M_0+L+
 c\left[(1+x/n^2)n(E_2-A_2)
       -x\mathcal B-\frac{x}{n}\PP(Y\le0)\right].
\end{equation}
\subparagraph*{Second degree.}
Take the quadratic test of Section~\ref{sec:N56} at $d=1$, dropping
the nonnegative Gram term. With $\lambda=n(\nu-1)/(n-1)>0$
($n$ times the coefficient in Section~\ref{sec:N56}), the clipping inequality gives
\[
 n(E_2-A_2)\ge\lambda(\EE Y^2-m_2)
 \ge\lambda[-2h\Delta-T_*+\EE U(Y)] .
\]
Here $0<H<h$, $\lambda H^2>1/n$,
$U(y)=(H-y)_+^2+(y-h)_+^2$, $T_*\ge\EE U(Y_*)$ and
$b_*=\sqrt{H^2-1/(n\lambda)}$.
Pointwise $\lambda U(y)-\1_{y\le0}/n\ge\lambda(b_*-y)_+^2$.
Put $\beta=1+1/n^2$. By \eqref{N79:deficit} the bracket in
\eqref{N79:residual} is at least
\[
 -\beta\lambda [hm(\xi+v)+T_*]-\mathcal B
 +\lambda\EE(b_*-Y)_+^2.
\]
Since $0<c<1/2$, the minimum of the affine lower bound in $c$
occurs at an endpoint of $[0,1/2]$. Consequently at least one of
the inequalities
\begin{align}
 n^2F\xi+B_0z^2&\le\varepsilon,\label{N79:zero}\\
 A\xi+B_0 z^2-C_0v+\tfrac12\lambda\EE(b_*-Y)_+^2&\le E
 \label{N79:charged}
\end{align}
holds, with
\[
 C_0=\tfrac12\beta\lambda hm,\qquad A=n^2F-C_0,\qquad
 B_0=\frac{3n^3}{2k^2},\qquad E=\varepsilon+\tfrac12(\beta\lambda T_*+\mathcal B).
\]
Both alternatives imply
\begin{equation}\label{N79:profile}
 A\xi+B_0 z^2-C_0v\le E
\end{equation}
since $\xi+v\ge0$ and $E\ge\varepsilon$. Only the first seven-label estimate needs the
extra term in \eqref{N79:charged}. On a selected label $i$ its lower
bound, multiplied by $k$, is
\[
 y_0+y_1 z_i+y_2 r_i,\qquad
 y_0=y_1=\lambda b_*^2/2,\quad y_2=-\lambda b_*m .
\]
This follows by retaining just label $i$ and using the tangent to
$(b_*-y)_+^2$ at $0$. We also allow the lower bound zero.

\subparagraph*{One-dimensional enclosures.}
Use $L_h$ of Section~\ref{sec:N56} for the upper tail in $T_*$. For the lower tail
use the
distribution recursion of Section~\ref{sec:F8} with $L_0=2000$,
$s_j=(H/L_0)\sqrt{kn/[j(j-1)]}$ and $B_{1,i}=1$.
For $2\le j\le k$, $1\le i\le L_0$ set
\[
 B_{j,i}=\min\left\{1,j s_j\sum_{l=1}^i
                  \ph((l-1)s_j) B_{j-1,l}\right\}.
\]
This bounds the distribution function at $i s_j$ of the regular
maximum with $j$ labels. Indeed conditioning on the winning coordinate
at $y\ge0$ gives the distribution function for $j-1$ labels at
$y\sqrt{j/(j-2)}$ when $j>2$. At $j=2$ the density is $2\ph(y)$.
On each panel bound the distribution function at its right
endpoint and $\ph$ at its left endpoint. Thus the lower-tail contribution to $T_*$ is at most
$s_k^2\sum_{i=1}^{L_0}[2(L_0-i)+1]B_{k,i}$.

For $\mu,\nu$ and $A_j$ with $2\le j\le5$, use the Hermite
coefficient formula, multiplicities and quadrature of Section~\ref{at:N56:4}.
The tail bound there covers all three present values of $k$.

\subsubsection{Length and mass estimates}\label{at:N79:3}
\subparagraph*{Initial interval.}
Use the odd-energy inequality in Section~\ref{sec:B} at $\theta=1/n$.
For $u=1/k$, $a=\Phi^{-1}(u)$ and $\eta=\sqrt{(1-\theta)/(1+\theta)}$,
its constants are
\[
 H_o=\frac{k}{4\pi}\int_{-\arcsin\theta}^{\arcsin\theta}
       e^{-a^2/(1+\sin t)}\,dt,\quad
 K_o=k\big(\Phi(\eta a)-\Phi(a/\eta)-H_o\big).
\]
The required sign $\Phi(\eta a)-\Phi(a/\eta)+K_o(1-2u)>0$
and $0<K_o<1$ are checked. Since $x^j\le x$ for $j\ge1$,
the inequality gives
$S_{-x/n}(f)\ge 1/k+z^2/k^2-x(H_o+K_o z^2/k^2)$.
For $C$ retain the constant and first degree and bound the even
terms above by $x^2[A_2+(1/2-1/k-A_2)/n^2]/n^2$. Subtract the permitted $(1-x)^2\zeta$ and divide by $x$.
Replacing $2-x-K_o$ by $1-K_o$ on the left and $10^{-20}(1-x)$
by $\varepsilon$ on the right gives
\[
 (1-K_o) z^2/k^2\le H_o-F/n+[A_2+(1/2-1/k-A_2)/n^2]/n^2
 +\varepsilon .
\]
The resulting $z<.94$ gives $r_i<1.70$ by the upper half-line bound
$r_i\le k\ph(\Phi^{-1}((1+z)/k))/m$.

\subparagraph*{Length panels.}
In the entry estimate of Section~\ref{sec:F9} with the tables of Sections~\ref{sec:F67}, \ref{sec:F8} and \ref{sec:F9}, put $d_i=r_i-1$, $w_i=d_i/\sqrt k$.
On each panel of length $.001$ for $r_i$ select a multiplier $j_i$
with $20j_i$ an integer satisfying
\[
 j_0\le20j_i\le80\quad(d_i<0),\qquad
 10\le20j_i\le j_0+f_0\quad(d_i\ge0).
\]
The trial lengths
$r_i'=1+j_i d_i$ must stay in the table. Use prices $p a_i j_i d_i$,
with slope $a_1$ from the table unless the negative price cap
$-p a_0$ binds in an initial row, in which case use the effective
slope. For a panel take the smallest tabulated $\beta_i$ and the
interval of slopes covering the trial lengths. The inequality is
\begin{equation}\label{N79:length}
 \xi\ge \sum_i\left[
 ((\beta_i-\epsilon_1)j_i^2-(j_i-1)^2)w_i^2
 -\frac{2p a_i j_i}{\mu\sqrt k} w_i z_i\right]-\epsilon_0.
\end{equation}
For cutoff $x_0$ in the table, put $u_0=2\Phi(x_0)^k/\mu$,
$\epsilon_0=u_0/[k\ph(x_0)]+10^{-20}$. In the capped rows take
$\epsilon_1=u_0 p a_1$ and $f_0=0$. Otherwise take
$\epsilon_1=0$ and add $u_0 p a_1(f_0/20)\min(1-l,u-1)$ to
$\epsilon_0$ when $r_i\in[l,u]$ for all labels. This last correction
uses $\sum_i d_i\le0$ by \eqref{N79:deficit}, exactly as in Section~\ref{sec:F9}.
The capped rows are \texttt{x7}, \texttt{x8}, \texttt{x9}.
All trial restrictions apply to the entire panel.

For either \eqref{N79:profile} or \eqref{N79:charged}, substituting
\eqref{N79:length} gives a sum of forms
\[
 Q_i=a_i' w_i^2-2b_i'w_i z_i+B_0 z_i^2,\qquad
 a_i'=A[(\beta_i-\epsilon_1)j_i^2-(j_i-1)^2]-C_0,\quad
 b_i'=\frac{A p a_i j_i}{\mu\sqrt k}.
\]
The sum, plus the extra term when retained, is at most
$E'=E+A\epsilon_0$. For \eqref{N79:zero} use $A=n^2F,C_0=0,E=\varepsilon$.
The verifier checks $A>0$ and selects a multiplier on every panel
giving a positive lower bound on $t_i=a_i'-(b_i')^2/B_0$,
favoring the largest such bound. Thus $Q_i\ge t_i w_i^2$ and also
$Q_i\ge D_i z_i^2$ with $D_i=B_0-(b_i')^2/a_i'>0$.
To isolate one label use $\sum_i z_i=0$ to replace $B_0$
on that label by $B'=B_0+\min_i D_i/n$, where the minimum covers
all panels. Multiplying by $k$ and minimizing in $z_i$ gives the
following lower bound on the total left side when using \eqref{N79:charged}.
\[
 \left(a_i'-(b_i')^2/B'\right)d_i^2+
 \max\left\{0,y_0+y_2-\frac{y_1^2}{4kB'}
      +\left(y_2+\frac{b_i'y_1}{\sqrt k B'}\right)d_i\right\}.
\]
Omit the maximum in the other cases.
Minimize the quadratic and linear parts separately. A panel whose
bound exceeds $kE'$ is excluded. On the surviving panels take
$v\le E'/\min_i t_i$ and $z^2\le E'/\min_i D_i$, and reuse the
half-line bound if $z<1$. Finally $-v\le\xi\le(E'+C_0v)/A$.

\subparagraph*{Parameters and output.}
For \texttt{x7} use $(h,H)=(1.8,.8)$ and $(j_0,f_0)=(20,0)$. For \eqref{N79:zero}
the check gives $r_i\in[.873,1.142]$, and for \eqref{N79:charged}
$r_i\in[.698,1.181]$. Use $[.688,1.190]$ for the next step.
All other steps use \eqref{N79:profile} with $H=.4$ and the indicated $h$.
The starting interval for $k=8,9$ is $[0,1.70]$.
\[
\begin{array}{cclrrcc}\toprule
 k&h&\text{table}&j_0&f_0&l_{\rm out}&u_{\rm out}\\\midrule
7&2.8&\texttt{z7}&24&2&.897&1.123\\
 &3.2&\texttt{z7}&30&8&.898&1.101\\
 &3.2&\texttt{z7}&40&8&.898&1.089\\\midrule
8&2.2&\texttt{x8}&20&0&.839&1.148\\
 &3.0&\texttt{c108}&23&4&.921&1.109\\
 &3.2&\texttt{c108}&30&8&.922&1.082\\
 &3.2&\texttt{c108}&40&8&.922&1.072\\\midrule
9&2.7&\texttt{x9}&20&0&.901&1.125\\
 &3.1&\texttt{c115}&30&8&.934&1.071\\
 &3.2&\texttt{c115}&40&8&.935&1.063\\
\bottomrule\end{array}
\]
In particular $B\ne0$. Write $H_f=n B^2/\tr B^2-P$,
$\delta=\operatorname{diag} H_f$, $e=\|\delta\|$.
Then $\delta_i=p(r_i^2/(1-\xi)-1)$. Centering the vector of
$r_i^2-1$ decreases its norm, so
\[
 e\le p(1+u_{\rm out})\sqrt{k v}/(1-\xi).
\]
The final bounds used below are
\[
\begin{array}{c|cccc}\toprule
 k&v_{\max}&z_{\max}&\lambda_0\text{ for }|\xi|&e_{\max}\\\midrule
 7&.00153&.05354&.00255&.186\\
 8&.00078&.04490&.00146&.144\\
 9&.00048&.03954&.00097&.121\\\bottomrule
\end{array}
\]

\subsubsection{Gram matrix and polar bounds}\label{at:N79:4}
The width calculation below also applies in Section~\ref{sec:N10} with
the rows and price radius specified there. Use Part VI of Section~\ref{sec:B}
with $\theta=\sigma=0$. The rows $(h_0,d_0,b_0,K,G)$ are
\texttt{a3} from Section~\ref{sec:F67}, \texttt{e2} from Section~\ref{sec:F8}, \texttt{y2} from Section~\ref{sec:F9}.
Each row has $G p^2>rK/k$, $r=k/(k-2)$.
Define
\[
 Z_i=nz_i/\mu,\qquad Y_0=2n^2(1-\sqrt{1-\xi}),\qquad
 U_0=\exp(\sqrt2\,b_*'r(\nu-1)/\mu+(b_*')^2/2),\quad b_*'=.05 .
\]
Check $p z_{\max}U_0<\mu b_*'$. For $0<t<1$ with
$t e\le d_0$ and $t^2(T-e^2)\le h_0^2$, the cited inequality is
\begin{align}
 Y_0&\ge tKT+\beta_1 k e^2-\ell\la\delta,Z\ra-\epsilon\|Z\|^2,
 \label{N79:width}\\
 \beta_1&=t(Gp^2-rK/k),\quad\ell=2b_0p,\quad
 \epsilon=\frac{(1-t)U_0p}{tk}.\nonumber
\end{align}
Take \eqref{N79:profile} with $h=3.2$, $H=.4$, and set
\[
 a=A/(n^2F),\quad b=B_0/n,\quad c_0=C_0/(n^2F),\qquad
 d_1=E/F+c_0n^2v_{\max}.
\]
Thus $JY_0+b\|Z\|^2\le d_1$, where
$J=a(1+\sqrt{1-\xi})/2\in a[1-\lambda_0,1+\lambda_0]$.
Use the whole interval for $J$.

First exclude $T\ge s^2$ by taking $t=h_0/\sqrt T$.
Check $h_0<s$ and $h_0 e_{\max}\le sd_0$. With
$\bar Z=nz_{\max}/\mu$ one has
\[
 Y_0\ge
 \left(h_0 K-\frac{pU_0\bar Z^2}{kh_0}\right)\sqrt T
 -2b_0p e_{\max}\bar Z .
\]
The coefficient of $\sqrt T$ is positive, and the right side at
$s$ times $J$ exceeds $d_1$.
For each subsequent step, if $T<T_0$ check $t^2 T_0\le h_0^2$,
$t e_{\max}\le d_0$ and
\[
 b>J\epsilon,\qquad J\beta_1 k-\frac{(J\ell)^2}{4(b-J\epsilon)}>0 .
\]
Inserting \eqref{N79:width} and completing the square in $Z$ now yields
$JtKT\le d_1$. The test $JtKT_1>d_1$ gives the next bound $T<T_1$.
Use $T_0=s^2$ initially, then the preceding value of $T_1$.
\[
\begin{array}{c|c|cc}\toprule
 k&s&(t,T_1)&(t,T_1)\\\midrule
 7&.70&(.65,.29)&(.83,.22)\\
 8&.50&(.87,.16)&(.99,.135)\\
 9&.46&(.99,.115)&\\\bottomrule
\end{array}
\]
For example, in the last row the displayed bounds on $v$ and
$|\xi|$ give $e\le(8/9)(1+1.063)\sqrt{9\cdot.00048}/(1-.00097)<.121$.
With this upper bound the two lower bounds compared with $d_1$
exceed $.06369$ and $.04655$, respectively, while $d_1<.04592$.

The $n$ eigenvalues of $P+H_f$ on $\1^\perp$ have mean one
and squared deviations summing to $T<T_1$. Put
$q=\sqrt{T_1(n-1)/n}<1$. The spectral estimate of Section~\ref{at:F67:6.2}
using interpolation nodes $1-q$ and $1+q/(n-1)$, gives
\[
 R=\tr\sqrt{P+H_f}/n\ge
 R_0=\frac{\sqrt{1-q}+(n-1)\sqrt{1+q/(n-1)}}n.
\]
Finally
\[
 D=F(1-\sqrt{1-\xi}\,R)\le F(1-\sqrt{1-\lambda_0}\,R_0),\qquad
 N^2=F(1-\xi)(1-R^2)\le F(1+\lambda_0)(1-R_0^2).
\]
These inequalities give the table in Theorem~\ref{N79:thm}.

\subparagraph*{Reproduction.}
In \path{negative/k789/}, run \texttt{python3 verify.py ../../endpoints}
with assertions enabled and \texttt{python-flint} 0.9.0 at 128 bits.
The optional argument \path{../../endpoints} enables a byte comparison
of the six length tables and three width rows in \texttt{data}.
To regenerate the inputs, use the \texttt{replay.sh} scripts in
\path{endpoints/seven/}, \path{endpoints/eight/} and \path{endpoints/nine/}.

\Needspace{9\baselineskip}
\subsection{Ten through fifteen labels}\label{sec:N10}

\subsubsection{Statement and inputs}\label{at:N10:1}
For $10\le k\le15$ write $s$ for the parameter $x\in(0,1)$ in
the common hypothesis of Section~\ref{sec:N56}.
The width rows in Section~\ref{sec:E} are \texttt{w8,w11,z1} for $10,11$
and \texttt{f8,f10} for $12$ through $15$. In \path{negative/k1015}
run \texttt{python3 verify.py ../../endpoints/prior/proofs}.

\begin{theorem}
Under this hypothesis and the endpoint and width estimates in Section~\ref{sec:E}, $D$ lies
strictly below the local radius $D_0$ in the final table.
\end{theorem}

Use the polar coordinates of page~\pageref{intro:map} and the rescaling in Section~\ref{at:N79:1}. Write $\chi,\omega$ for the third and fourth moments of $M$,
$L_f$ for the centroid matrix and $\alpha=\mu/n$. Then
$\delta=\mu-\tr B=\E\sum_i f_i(G)(X_w-X_i)=D/\alpha$.
With $E_j(g)=\|\Pi_j g\|_2^2$ and $d_j=E_j(f)-A_j$, put
\[
 w_i'=(r_i-1)/\sqrt k,\quad W=nw',\quad V=n^2 v,\quad
 X_0=n^2\xi,\quad Z=n z/\mu,\quad M_0=Fp^2\|Z\|^2 .
\]
Here $z$ denotes the vector $(z_i)$.

\subsubsection{A pair of necessary inequalities}\label{at:N10:2}
Write $R_b=(H_s-s^bH_1)/(1-s^b)$ as on page~\pageref{intro:interior}. For $b=2,3$,
$R_b\le10^{-20}n^3<\varepsilon=10^{-16}$, the mass term is
at least $(1+1/b)M_0$ and the first degree contributes $FX_0$.

\subparagraph*{Common estimates.}
By Section~\ref{at:N56:2}, with $d=1$, $\lambda_2=n(\nu-1)/(n-1)$,
$A_2=\lambda_2^2k(n-1)/(2n^3)$ and $0\le H<h$,
\begin{equation}\label{N10:clip}
 n d_2\ge\lambda_2(\E Y^2-m_2)
 \ge\lambda_2[-hm(\xi+v)-T_h-T_H^-+H^2\Prob(Y\le0)] .
\end{equation}
Here $T_h=k[(1+h^2)\Phi(-h)-h\varphi(h)]$. To use the lower
excess bound $T_H^-=2H^2\Phi(\sqrt p\,H)^k$, observe $Y_*\ge0$
and $\Prob(Y_*<H)/2\le\Prob(M<\sqrt p\,H)$ by adding the
independent mean on its negative half-line.

\subparagraph*{Canceling degree three.}
Set $O=1/2-F-A_3$ and $J=1/2-1/k-A_2$. Apply the even-energy
and cubic cancellation calculation of Section~\ref{at:N79:2}
with $q=s/(1+s)$. We need only the coarser bound $2qs/n^2$
on all odd coefficients from degree five onwards. This gives
\[
 R_2\ge\tfrac32 M_0+FX_0+
 q\left[(1+s/n^2)n d_2-\tfrac{s}{n}\Prob(Y\le0)
              -s(J-A_4)/n-2sO/n^2\right].
\]
Take $\ell=\lambda_2(1+1/n^2)$, $H=(n\ell)^{-1/2}$. As
$\lambda_2(1+s/n^2)H^2\ge s/n$, \eqref{N10:clip} and $\xi+v\ge0$ give
\begin{equation}\label{N10:profile}
 aX_0+b\|Z\|^2-cV\le d+L\delta/F
\end{equation}
with
\begin{align*}
 c&=\ell hm/(2n\mu^2),\qquad a=1-c,\qquad b=3p^2/2,\qquad L=0,\\
 d&=\big[\ell(T_h+T_H^-)+(J-A_4)/n+2O/n^2+2\varepsilon\big]/(2F).
\end{align*}
The last replacement uses $q\le1/2$ only on nonpositive terms.

\subparagraph*{Canceling degree four.}
In $R_3$ the coefficients of $n d_2$ and $-d_3$ are $s(1+s)/(1+s+s^2)\le2/3$,
$s^2/(1+s+s^2)\le1/3$. The coefficient of $d_j$
for $j\ge5$ has sign $(-1)^{j+1}$ and magnitude at most
$a_j=(j-4)/(3n^{j-3})$.

Let $g=f-C$, $S=\|X\|^2$. In the polar frame
\[
 (\Pi_3 C)_i=A\left(X_i^3-\tfrac1k\sum_j X_j^3\right)
       +B_3 SX_i+\alpha X_i/2,
\]
\[
 A=\frac{k(n+2)\chi-3(n^2+2n+2)\mu}{6n(n-2)(n-1)}>0,\qquad
 B_3=\frac{(2n^2+4n-1)\mu-nk\chi}{2n(n-2)(n-1)k}<0.
\]
This follows by solving the two-dimensional Wick Gram system in
Section~\ref{sec:B} for degree three. In particular $A_3=A(\chi-3\mu)-B_3\mu$.
The corresponding fourth-degree formula $A_4=b_4^TG_4^{-1}b_4$
there is used unchanged. For $q_0=52$,
\[
 2\la g,\Pi_3 C\ra
 \le(-2B_3q_0-\alpha)\delta+\epsilon,\qquad
 \epsilon=-2B_3\E[(S-q_0)_+\sqrt{2S}].
\]
Indeed $X_i^3-X_w^3\le0$ and $X_w-X_i\le\sqrt{2S}$.

We have the conditional estimates
\begin{equation}\label{N10:uni}
 E_3(g)\le 3.22\sqrt p\,\delta,\qquad
 \sum_{j\ge0}u^jE_j(g)\le V_u\delta,\qquad
 V_u=\frac{4\varphi(0)\sqrt p}{\sqrt{1-u^2}},\quad 0<u<1.
\end{equation}
Condition separately for each $i$ on the complement of the unit
coordinate $t=X_i/\sqrt p$. All the differences $X_i-X_j$,
$j\ne i$, have slope $1/\sqrt p$ in $t$. Thus
$C_i=\one_{t>c_i}$ for the resulting threshold, and
$\sum_i\E|t-c_i||g_i|\le2\sqrt p\,\delta$, charging the winner
by its gap to second place. Apply the one-dimensional four-moment
lemma of Section~\ref{sec:B} with constant $1.61$, then Bessel in the remaining
coordinates. For the second inequality, noise in $t$ alone bounds
the full noise energy from above. Opposite-side pairs contribute
nonpositively. Ordering same-side pairs by distance to $c_i$, bound
the nearer factor by one and integrate over an interval of length
$|t-c_i|$ at density at most $\varphi(0)/\sqrt{1-u^2}$. Both
orderings together give \eqref{N10:uni}. Consequently
$d_3\le C_0\delta+\epsilon$ with $C_0=3.22\sqrt p-2B_3q_0-\alpha>0$.

Set $u=.91$. For $j\ge5$ use $d_j=E_j(g)+2\la g,\Pi_j C\ra$.
Only even indices can charge $E_j(g)$, by at most
$a_6 u^{-6}V_u\delta$ in total. The absolute cost for cross terms is
at most
\[
 2\sqrt{V_u\delta\,(a_5^2 u^{-5}O+a_6^2 u^{-6}J)}
 \le\kappa\delta+\frac{V_u}{\kappa}(a_5^2 u^{-5}O+a_6^2 u^{-6}J)
\]
by Cauchy--Schwarz, since $a_j u^{-j}$ decreases for $j\ge5$.
Using \eqref{N10:clip} at $H=0$ gives \eqref{N10:profile} again with
\begin{align*}
 c&=2\lambda_2hm/(3n\mu^2),\qquad a=1-c,\quad b=4p^2/3,\\
 L&=C_0/3+\kappa+a_6u^{-6}V_u,\\
 d&=\big[2\lambda_2 T_h/3+\epsilon/3+
       V_u(a_5^2 u^{-5}O+a_6^2 u^{-6}J)/\kappa+\varepsilon\big]/F .
\end{align*}
Both inequalities hold simultaneously, for each choice of their parameters.

We evaluate the moments by 150-bit complex ball quadrature of
$kt^j\varphi(t)\Phi(t)^n$ on $[-14,14]$. Integration by parts of
$t^4\varphi(t)$ above $14$ shows that a radius of $10^{-27}$ covers
both tails for $k\le15$. Truncated moments of $S\sim\chi_n^2$ use
the upper incomplete gamma function.

\subsubsection{Length estimates}\label{at:N10:3}
We specify the computation using Section~\ref{sec:E} and Part VI of Section~\ref{sec:B}.
For $\eta_i=j_i(r_i-1)$ use trial length $1+\eta_i$. The
paragraph \emph{Prices and panel tests} in Section~\ref{sec:E} gives
\begin{equation}\label{N10:length}
 \xi\ge\sum_i
 \left(\big[(\beta_i-\epsilon_1)j_i^2-(j_i-1)^2\big](w_i')^2
    -2j_i\frac{p a_i}{\mu\sqrt k}w_i'z_i\right)-\epsilon_0 .
\end{equation}
Here $\beta_i$ is the tabulated lower bound on the trial panel,
and $a_i=\min(a_1,a_0/|\eta_i|)$ below trial length $.5$,
$a_i=a_1$ otherwise. Use the original coarse table, with
$x_0=.35$, $a_0=.97$ for level zero, and the level two table
on $[.66,1.34]$ with $x_0=-.35$. For $U_0=2\Phi(x_0)^k/\mu$,
\[
 \epsilon_0=U_0/(k\varphi(x_0))+10^{-20}
                +\one_{\{\text{level two}\}}U_0(a_1+1),
 \qquad \epsilon_1=\one_{\{\text{level zero}\}}U_0 p a_1 .
\]
The slopes $a_1$ belong to the corresponding tables. On level zero
choose $j_i=1$ on positive deviations, and $j_i\ge1$ otherwise.
Then $\sum_i\eta_i\le0$ as required for that truncation,
since $\sum_i(r_i-1)=-k(\xi+v)/2$. On level two both signs allow
any trial in range.

Initially $r_i<6$ by $\|(L_f)_i\|\le\varphi(0)$.
Apply the first profile at $h=2.4$ and level zero, then at $h=3.4$
and level two. Multiplying \eqref{N10:profile} by $F$ gives
$A'\xi+B'\|z\|^2-C'v\le E'$ with
$(A',B',C',E')=(an\mu^2,bn,cn\mu^2,dF)$.
Insert \eqref{N10:length}. For each length panel of one label, consider
$j_i\in\{1,1.1,\ldots,2.8\}$ respecting the stated rules, enclosing
the price and taking the minimum of $\beta_i$ over the intersected
trial panels. Use the square completion in Section~\ref{at:N79:3} with
$w_i'$ replacing $w_i$ and $(A',B',C',E')$ replacing
$(A,B_0,C_0,E)$. The label forms
$u_0(w_i')^2-2u_1 w_i'z_i+B' z_i^2$ sum to at most
$E''=E'+A'\epsilon_0$. Select a trial on each panel with
$P_i=u_0-u_1^2/B'>0$, $Q_i=B'-u_1^2/u_0>0$, favoring larger $P_i$.
Without the centering improvement of Section~\ref{sec:N79} this excludes panels
farther than $\sqrt{k E''/P_i}$ from one. The surviving maxima
of $E''/P_i$ and $E''/Q_i$ bound $v,\|z\|^2$ and
$-v\le\xi\le(E'+C'\bar v)/A'$. The table rounds the bounds
$\bar v,\bar z,\lambda$ on $v,\|z\|,|\xi|$ outwards.
The checker uses tighter internal values.
\begin{center}
\begin{tabular}{cccccc}
\toprule
$k$&first&second&$\bar v$&$\bar z$&$\lambda$\\\midrule
10&$[.75,1.34]$&$[.92,1.07]$&.000555&.041483&.000915\\
11&$[.81,1.28]$&$[.93,1.06]$&.000344&.035230&.000644\\
12&$[.85,1.24]$&$[.94,1.05]$&.000236&.030893&.000484\\
13&$[.87,1.21]$&$[.95,1.05]$&.000173&.027788&.000380\\
14&$[.88,1.19]$&$[.95,1.05]$&.000137&.025516&.000309\\
15&$[.89,1.18]$&$[.95,1.04]$&.000111&.023672&.000257\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection{Controlling the shape}\label{at:N10:4}
Define
\[
 \mathcal H=\frac{n B^2}{\tr B^2}-P,\quad
 T=\|\mathcal H\|_F^2,\quad y=\operatorname{diag}\mathcal H,\quad
 e=\|y\|,\quad r=k/(k-2),\quad Y_0=2n^2(1-\sqrt{1-\xi}).
\]
The denominator is positive by the entry estimate. We have
$T\ge r e^2$ by orthogonal projection onto matrices
$P\operatorname{diag}(q)P$, $\sum_i q_i=0$.
From $r_i^2=(1-\xi)(1+y_i/p)$, centering the squares gives
\[
 e\le e_*=\frac{n\sqrt{\bar v/k}(2+\sqrt{k\bar v})}{1-\lambda}.
\]
For $e\le e_1<p$ let
\[
 v_-=\frac{1-\lambda}{(1+\sqrt{1+e_1/p})^2},\quad
 v_+=\frac{(1+\lambda)^2}{(1+\sqrt{(1-\lambda)(1-e_1/p)})^2},
 \quad \tau=\max(1-2\sqrt{v_-},2\sqrt{v_+}-1).
\]
As in Section~\ref{sec:B},
\begin{align*}
 v_- k e^2\le V &\le v_+(k e^2+n^2\xi^2),\\
 |2\la W,Z\ra-\sqrt k\la y,Z\ra|&\le\sqrt k\,\tau e\|Z\|.
\end{align*}
For the first upper bound divide $r_i^2-1$ by $r_i+1$ before
squaring. For the lower bound and cross term write $W_i$ as a
constant plus $\sqrt k\, y_i\sqrt{1-\xi}/(1+\sqrt{1+y_i/p})$
and pair with the centered vectors $y,Z$.

For $T\le T_1<1$ let $\eta=(n-1)/n$ and
\[
 \mathcal P(T_1)=\frac{\sqrt{1+\lambda}}{2\mu}
 \left(\frac{\eta}{(1+\sqrt{1-\sqrt{\eta T_1}})^2}
                   +\frac{1-\eta}4\right).
\]
Then
\begin{equation}\label{N10:polar}
 \delta/F\le Y_0/(2n\mu)+\mathcal P(T_1) T .
\end{equation}
Indeed on $\one^\perp$ the eigenvalues $x_i$ of $\mathcal H$ sum
to zero. The sum of squares of the negative ones is at most
$\eta T$ by Cauchy--Schwarz on the positive ones. In
$\tr B=\mu\sqrt{1-\xi}\sum_i\sqrt{1+x_i}/n$ use
$2(n-\sum_i\sqrt{1+x_i})=\sum_i x_i^2/(1+\sqrt{1+x_i})^2$.

\subparagraph*{Width estimate.}
Use the signed width bound of Section~\ref{at:N79:4}
with $\delta$ there replaced by $y$. For each row
$(h_0,d_0,b_0,K,G)$ of Section~\ref{sec:E} take the price radius $B_0$ by
rounding $1.25\bar z p/\mu$ upwards as in the checker.
Verify $\bar z p U<\mu B_0$ for
$U=\exp(\sqrt2 B_0 r(\nu-1)/\mu+B_0^2/2)$.
For $0<t<1$, $te\le d_0$, $t^2(T-e^2)\le h_0^2$ this gives
\begin{equation}\label{N10:width}
 Y_0 \ge tK T+\beta k e^2-\ell_0\la y,Z\ra-\epsilon_2\|Z\|^2,
\end{equation}
where $\beta=t(Gp^2-Kr/k)$, $\ell_0=2b_0p$,
$\epsilon_2=(1-t)Up/(tk)$.
For $T\ge4$ take $t=t_*/\sqrt T$, $t_*=.9999h_0$, checking
$t_*<2$, $t_*e_*<2d_0$, $\beta>0$. With $Z_*=n\bar z/\mu$,
\[
 Y_0\ge (t_*K-pUZ_*^2/(kt_*))\sqrt T-2b_0p e_* Z_*.
\]
A row gives positive slope and, at $\sqrt T=2$, a lower bound for
$Y_0$ greater than $(d+cn^2\bar v)/(a(1-\lambda))$. This contradicts
the first profile at $h=3.4$. Here $X_0=Y_0-Y_0^2/(4n^2)$.

\subparagraph*{Finite comparison below four.}
Use the same profile and, for $T_1<1$, also the second profiles with
$(h,\kappa)=(4,.25),(4.5,.35),(4.25,.35)$. Optionally apply
\eqref{N10:length} on level two to $x X_0$, where
$x/a\in\{.10,.20,.30,.40,.55,.75\}$ and all $j_i$ equal
$j\in\{1.6,2,2.4,2.8,3.2,3.6\}$. Take the smallest
$R\in\{.20,.27,.30,.34\}$ with $j\sqrt{k\bar v}<R$, skipping
the choice if none exists. Denote the minimum tabulated coefficient
on $[1-R,1+R]$ by $\beta_*$. With $D_j=\beta_*j^2-(j-1)^2>0$
this replaces $(a,c,d)$ by $(a-x,c-xD_j,d+xn^2\epsilon_0)$ and
adds $2u_0\la W,Z\ra$ on the left with
$u_0=-x j p a_1/\sqrt k$. Without the substitution set $u_0=0$.

With these new coefficients, write $c_+=\max(c,0)$,
$v_c=c_+ v_++(c-c_+)v_-$ and take the whole interval
\[
 J_0=a-\frac{L}{2n\mu}\ \pm\
             1.02\lambda(a/4+1.03c_+v_+).
\]
For some member of this interval
$aX_0-LY_0/(2n\mu)-cV\ge J_0Y_0-kv_c e^2$.
This follows from the bounds on $V$, $|Y_0|\le1.02 n^2\lambda$
and $|\xi|\le1.01|Y_0|/n^2$.
Require $J_0>0$ and $b>J_0\epsilon_2$. By \eqref{N10:polar} and
\eqref{N10:width}, completing the square in $\|Z\|$ gives
$C_1 T+C_2 e^2\le d$, where
\begin{align*}
 C_1&=J_0 tK-L\mathcal P(T_1),\\
 C_2&=k(J_0\beta-v_c)
   -\frac{(|J_0\ell_0-u_0\sqrt k|+\tau |u_0|\sqrt k)^2}
          {4(b-J_0\epsilon_2)} .
\end{align*}
For $L=0$ the product with $\mathcal P$ is omitted, including when
$T_1\ge1$. The checker uses lower endpoints for both coefficients
and finds a strict contradiction on each polygon
\[
 T_0\le T\le T_1,\qquad e_0^2\le e^2\le\min(e_1^2,T/r).
\]
It checks the minimum at the ends of the feasible $T$ interval and,
if needed, at $r e_1^2$. Parameter $t$ is proposed using floating
point, then all hypotheses are retested by interval arithmetic.

\begin{center}
\begin{tabular}{ccrrr}
\toprule
$k$&$T$ below&leaves&$10^8D$ below&$10^8D_0$\\\midrule
10&.010&22&15857&19600\\
11&.007&13&10391&13600\\
12&.005&14&7254&9900\\
13&.003&15&5148&6900\\
14&.002&16&3886&4600\\
15&.001&17&2962&3300\\\bottomrule
\end{tabular}
\end{center}
At the resulting cap $T_b$, \eqref{N10:polar} yields
\[
 D\le F\left[1-\sqrt{1-\lambda}+(F/\mu)\mathcal P(T_b) T_b\right].
\]
Each upper bound is strictly below the corresponding $D_0$ in Section~\ref{sec:NL}. \hfill$\square$

\Needspace{9\baselineskip}
\subsection{Local comparison for five through fifteen labels}\label{sec:NL}

\subsubsection{Estimates for five through fifteen labels}\label{at:NL:1}
\label{NL:sec:localuniform}
Use the polar frame of page~\pageref{intro:map}. For $5\le k\le15$ set
$m=k-2$, $R=1/n$, $0<x\le1$, $r=xR$, $\alpha=\mu/n$
and $\delta=\mu-\operatorname{tr}B$. For $h=f-C$ let
$E_j=\|\Pi_j h\|_2^2$, so $E_0=\zeta$, and put
$\Lambda_r=\langle h,T_{-r}C\rangle/r$ for the noise operator $T_{-r}$.
We prove
\[
 \mathcal G_x=\frac{S_{-r}(f)-S_{-r}(C)-(1-x)^2E_0}{r}
 \ \ge\
 \begin{cases}
 2\cdot10^{-6}\Lambda_r & D\le D_0,\\
 10^{-16}(1-x)& D_0\le D\le D_1,\ N\le N_1.
 \end{cases}
\]
The second case applies to the first five rows only. There is no
restriction on $N$ when $N_1$ is blank. Both lower estimates give
strict comparison of stabilities unless $f=C$ almost everywhere,
including at $x=1$ by positivity of the endpoint tests below.
\[
\begin{array}{c|r|cc|cc}
 k&10^6D_0 &D_1&N_1 &H& b\\\hline
 5&1300&.01654& &.429&.05\\
 6&975&.01270& &.2871&.04094\\
 7&616&.0032&.072&.2117&.02814\\
 8&397&.0016&.050&.1705&.02453\\
 9&274&.0010&.038&.1446&0\\
 10&196&&&.12659&0\\
 11&136&&&.11339&0\\
 12&99&&&.10322&0\\
 13&69&&&.096&0\\
 14&46&&&.090&0\\
 15&33&&&.084&0
\end{array}
\]

\paragraph{Variation of the high-degree bound}\label{at:NL:1.1}

Hermite expansion gives
\[
 \mathcal G_x\ge
 2\Lambda_r+n(2-x)E_0-E_1+rE_2
     -\sum_{j\ge3,\ j\ {\rm odd}} r^{j-1}E_j,\qquad
 E_1=N^2+\delta^2/n.
\]
Here $n(2-x)=(1-(1-x)^2)/r$ is the mass coefficient left
after subtraction of the penalty.
Put $\sigma_r=\sqrt{1-r^2}$, $a_r=r/\sigma_r$, $\theta_r=a_r^2$,
$s=\sqrt{k/n}$ and $\nu=\mathbb E(\max_i Z_i)^2$ for independent
standard normal $Z_i$. In the normal and tangential coordinates
of Section~\ref{sec:L} at cell $i$, let
\[
 y=sX_i,\quad Y_j=X_j+X_i/n\ (j\ne i),\quad
 t=\max_{j\ne i}Y_j/s,
\]
\[
 \gamma_r=\frac{k(\nu-1)a_r}{m\mu},\quad
 \lambda_r=\frac{n-1}{2ns}\gamma_r,\quad \eta_r=\frac{s}{2}\gamma_r .
\]
Here $X=PZ$ and $t\ge0$. The single-cell cost of Section~\ref{sec:L} including
its front factor is
\[
 U_r=\sum_i\mathbb E |h_i|\,|y-t|W_r,\qquad
 W_r=\frac{\alpha s}{\sigma_r}
     \exp\left(-\frac{\theta_r}{2}(y^2+|Y|^2)-\lambda_r y-\eta_r t\right).
\]
The transfer lower bound of Section~\ref{sec:L} gives $U_r\le2\Lambda_r$ at
every $r$ considered. Indeed, its reflection and Jensen argument
uses only $0<r<1$ and $\gamma_r>0$. In particular $\Lambda_r>0$
unless $f=C$ almost everywhere.

Use the odd-degree estimates of Sections~\ref{at:L:2}--\ref{at:L:3} before
substituting $U_R\le2\Lambda_R$. They give
\begin{equation}\label{NL:eq:localendpointodd}
 \sum_{j\ge3,\ j\ {\rm odd}}R^{j-1}E_j+bE_1\le H U_R .
\end{equation}
Indeed $U_R=K\mathcal D$ there, where $K=\alpha s/\sigma_R$.
For $k\ge6$ put $u_0=1-R^2/v^2$ and use
\[
 H\ge u_0 C_3+4 L_0 S_0 R^4/(Kv^5),\qquad
 b\le u_0\gamma_* R^2+R^4/v^4 .
\]
Take the mixed cubic table of Section~\ref{sec:L} for $6\le k\le8$ and its
ordinary table with $\gamma_*=0$ thereafter.
At five labels use the tail $.084 U_R$ from Section~\ref{sec:A} before the same
substitution, plus $.345 U_R$ for the cubic with $.05E_1$ retained.

Since $r\partial_r a_r=(1+\theta_r)a_r$, completing the square
in $y$ gives
\[
 r\partial_r\log W_r
 =\theta_r-(1+\theta_r)
   [\theta_r(y^2+|Y|^2)+\lambda_r y+\eta_r t]
 \le \theta_R+(1+\theta_R)\lambda_R^2/(4\theta_R)<1/8 .
\]
The last comparison is checked with the moments of Section~\ref{sec:L}.
Integration yields $W_r\ge x^{1/8}W_R$, and hence
\begin{equation}\label{NL:eq:localuniformodd}
 \sum_{j\ge3,\ j\ {\rm odd}} r^{j-1}E_j+b x^2 E_1
 \le 2 H x^{15/8}\Lambda_r .
\end{equation}

\paragraph{The small-loss range}\label{at:NL:1.2}

In the coordinates of an unordered edge $i<j$ define
\[
 u=(X_i-X_j)/\sqrt2,\quad w=(X_i+X_j)/2,\quad
 B_e=\left(\sum_{\ell\ne i,j}(X_\ell+2w/m)^2\right)^{1/2},
\]
\[
 g_e=C_i f_j-C_j f_i,\quad G_{r,e}=T_{-r}(C_j-C_i)/r .
\]
Thus $\Lambda_r=\sum_e\mathbb E g_e G_{r,e}$, and $ug_e\ge0$.
Write $H_\theta(u)=\int_0^u e^{-\theta v^2/2}\,dv$.
For $u\ge0$, the argument of Section~\ref{sec:L} gives
\[
 G_{r,e}\ge g_r(w,B_e)H_{\theta_R}(u).
\]
Indeed $H_{\theta_r}\ge H_{\theta_R}$ here, and the lower envelope
for the derivative at zero from Section~\ref{at:L:A} has the scaling
\[
 g_r(w,B_e)=(\sigma_R/\sigma_r)g_R(\omega w,\omega B_e),
 \qquad \omega=a_r/a_R .
\]
The two shifted normal arguments depend linearly on $a_r w$
and $a_r B_e$ and the prefactor is $\sqrt2/\sigma_r$.
The bound reverses for $u<0$.

For a strip $p\le x\le q$ use monotonicity in both arguments on each rectangle
of the derivative table in Section~\ref{sec:L}, rounding the scaled upper
coordinates up to table endpoints. Use $\omega(p)$ for a negative
upper $w$ and $\omega(q)$ otherwise, and $\omega(q)$ for $B_e$.
Use $\sigma_R/\sigma_{pR}$ as the front factor.
On the exterior the original exponential bound applies with
$\theta_r\le\theta_R$, $0<\gamma_r\le\gamma_R$, so the absolute
bounds of Section~\ref{sec:L} are unchanged.

Here are all changes in the small-range calculation. The bound
$J$ in the trace estimate of Section~\ref{sec:L} is nondecreasing in $\theta$ and
$\gamma$, so use its endpoint upper bound. Take $c$ greater by at least $10^{-6}$ than
\[
 H q(1+7q)/8+(J D_0^3)^{1/4}/(2n\alpha^2).
\]
This uses $x^{7/8}\le (1+7x)/8$ and \eqref{NL:eq:localuniformodd}.
In the score difference the term $-E_1$ and the odd tail
together cost at most $(1-bx^2)E_1+2H x^{15/8}\Lambda_r$.
Since $(1-bx^2)E_1\le(1-bp^2)N^2+\delta^2/n$, it suffices to check
\[
 (1-b p^2)N^2-n(2-x)E_0-rE_2-2(1-c)\Lambda_r\le0 .
\]
For the mass term use $n(2-q)$ and for the quadratic term use $p/n$.
With $\lambda,\beta,\tau,l,h_*$ denoting the parameters in the
fixed field of Section~\ref{sec:L}, the two costs are therefore
\[
 \begin{split}
 P_O&=2(1-h_*)+\frac n p
 [\lambda^2(1-3/k)+\beta^2(2-4/k)+4\lambda\beta/k],\\
 P_R&=2(1-l)+l^2\tau^2 k/[mn(2-q)].
 \end{split}
\]
For $p=0$ set $\lambda=\beta=0$ and omit the bracketed cost.
In the field bound of Section~\ref{sec:L} the term $-1$ becomes $-1-b p^2$.
Thus the dual upper bound including the exterior must be below
$1+b p^2$.
The preliminary bound $N\le N_*$ in Section~\ref{sec:L} uses only $D$ and the
first moment and is unaffected.

The script \texttt{cert/grid.py} uses the consecutive strips cut
at $0,.35,.65,.84,.93,.97,1$. It takes the parameters in Section~\ref{sec:L} or
the five-label addendum with $\lambda,\beta$ multiplied by $p$
and rounded to six decimal places, and with $c$ chosen by
\texttt{cert/unif.py}. All parameters in each verification are
the decimal rationals in the output. The original upper bounds on
the arithmetic errors apply in their stated parameter ranges.
For the scaled table, directed integer rounding encloses $\omega$
at denominator $10^9$. The index is then obtained by integer
ceiling, and the front factor and its product with the lower
entry are rounded down. The optimizer proposes a rational dual
vector on the $10^{-8}$ grid. The code adds any positive maximum
panel violation to the constant coefficient and charges it
$\binom k2$ times in the two final tests. All these inequalities
are checked with rationals or real balls. The 66 strips pass both
the preliminary and the dual tests. The excess of $10^{-6}$ in $c$ leaves at least
$2\cdot10^{-6}\Lambda_r$ in $\mathcal G_x$.

\paragraph{Interpolation of the intermediate comparisons}\label{at:NL:1.3}

For this part $5\le k\le9$. Let $g$ be the dyadic lower bound
on $g_R$ used in the endpoint table, on the rectangle
$\mathcal R=\{-3\le w\le5,\ 0\le B_e\le8\}$.
For a nonnegative panel array $V$, set
\[
 L(V)=\sum_e\mathbb E \,g_e H_{\theta_R}(u)
           V(w,B_e)\mathbf 1_{\mathcal R}.
\]
Within a panel the array is constant. We next give a common lower
bound for the part of the linear score left after taking out $x$
times the endpoint score.

Define $d=\log(\sqrt2\alpha/g)$, $\Theta=\theta_R$ and
\[
 L_0'=d+\Theta\min(d,0)-\Theta(1+\Theta)/2,\qquad
 V_*=g\left[1+L_0'-H(L_0'-7/8)_+\right].
\]
The script checks $V_*>0$ on every panel. Then
\begin{align}
 \Lambda_r&\ge xL(g)+(1-x)L(V_*),\label{NL:eq:linearinterpol}\\
 (1-Hx^{15/8})\Lambda_r
  &\ge x(1-H)L(g)+(1-x)L(V_*).\label{NL:eq:highinterpol}
\end{align}
To prove these claims, $\sigma_r g_r$ is log-concave as a function
of $a_r$ with $w,B_e$ fixed. In the integral for $g_r$ the normal
density and normal distribution function are log-concave, as is
\[
 \varphi(v)+v\Phi(v)=\int_0^\infty t\varphi(v-t)\,dt .
\]
Apply the Pr\'ekopa marginal theorem first to this last expression,
then to the integral defining $\sigma_r g_r$. At zero the envelope
is $\sqrt2\alpha$, also seen from the linear chaos of $C$.
Since the second derivative of $\frac12\log(1+a^2)$ is at most one,
the chord from zero to $a_R$ gives
\[
 \log(g_r/g)\ge (1-\omega)d-\Theta\omega(1-\omega)/2,\qquad
 \omega=a_r/a_R .
\]
Here $1-x\le 1-\omega\le (1+\Theta)(1-x)$ by the formula for $a_r$.
Consequently $g_r\ge g[1+(1-x)L_0']$.
This proves \eqref{NL:eq:linearinterpol}. For the second inequality
multiply the last lower bound by $1-Hx^{15/8}$ and use
\[
 x-x^{15/8}\ge (7/8)(1-x)x^{15/8},
\]
which follows from the tangent of $x^{-7/8}$ at one.
The loss in the coefficient of $1-x$ is at most
$H(L_0'-7/8)_+$. Outside the rectangle only nonnegativity of
$g_eG_{r,e}$ is needed.

\subparagraph*{Two possible endpoint tests.}
Use $b_0=b$ except that $b_0=0$ at six labels. Define
\[
 P_0=2(1-H)L(g)+nE_0+R E_2-(1-b_0)E_1 .
\]
For $k=5,6,7$ also take $t=.88$,
$\Delta_t=(T_t-T_{-t})(C_i-C_j)/2$ on edge $e$, and put
\[
 \begin{split}
 P_1={}&2L(g)-2(R^2/t^3)\sum_e\mathbb E g_e\Delta_t\\
       &+(n-.05)E_0+R E_2-(1-b_1)E_1-\epsilon_B .
 \end{split}
\]
Here $b_1=.0807$ for $k=5$, and $b_1=(R/t)^2$ for $k=6,7$.
The values of $\epsilon_B$ are $.001545$, $.001043$ and $.000775$, respectively.
We claim that throughout the indicated intermediate ranges at least
one available $P_i$ is positive.

For $k=5,6,7$ use Sections~\ref{sec:F5} and \ref{sec:F67}. If both $P_i\le0$,
the initial lower bounds on $N^2$ follow from $P_0\le0$ since the support
bounds $L(g)\ge aD-d'$ use the panel derivative only. For $k=7$
one may weaken $1-b_0$ to one in this initial step. The upper
bounds on $N^2$ are independent of the score. In each fixed
test, the positive-part integral is estimated using $gH_{\theta_R}$
inside the integration panels and the zero lower bound on the
exterior. Thus the very same tests contradict simultaneous
nonpositivity. In particular this uses only the bounds on the
score in the intermediate calculations, with no requirement
that $\mathcal G_1\le0$. The relevant endpoint verifiers are
\texttt{bridge5}, \texttt{bridge6} and \texttt{bridge7}
in the local package.
For $k=8,9$ we check $P_0>0$ by the angular calculation below.

\subparagraph*{The part remaining after interpolation.}
For $i=0$ use $\epsilon_0=0$, and for $i=1$ use
$\epsilon_1=\epsilon_B$. For either available test,
\begin{equation}\label{NL:eq:intermediateconvex}
 \mathcal G_x\ge xP_i+(1-x)
 \left[2L(V_*)+2nE_0-(1+b_i x)E_1+x\epsilon_i\right].
\end{equation}
For $i=0$ use \eqref{NL:eq:localuniformodd} and
\eqref{NL:eq:highinterpol}, observing that $n(2-x)-nx=2n(1-x)$.
For $i=1$ bound the odd tail by $x^2$ times its endpoint bound
from the odd-part Borell inequality of Sections~\ref{sec:F5} and \ref{sec:F67}. This gives
\[
 \mathcal G_x\ge 2\Lambda_r
 -2x^2(R^2/t^3)\sum_e\mathbb E g_e\Delta_t
 +(n(2-x)-.05 x^2)E_0+rE_2-(1-b_1 x^2)E_1-x^2\epsilon_B .
\]
Use \eqref{NL:eq:linearinterpol} and $g_e\Delta_t\ge0$, the latter
by the sign property for the simplex at either sign of $t$.
The residual mass coefficient is now $2n(1-x)+.05x(1-x)$,
so dropping its last term proves \eqref{NL:eq:intermediateconvex}.

It remains to verify
\begin{equation}\label{NL:eq:residtest}
 2L(V_*)+2nE_0-(1+b_i)E_1+\epsilon_i>10^{-16}
\end{equation}
for every available $i$. These tests at $x=1$ also suffice for
$x=0$ by using $i=0$ and $b_0\ge0$. If $b_1\le b_0$, the test
with $i=0$ suffices for both. The bracket of
\eqref{NL:eq:intermediateconvex} is affine in $x$, so the claim
about the $P_i$ and these checks give
$\mathcal G_x>10^{-16}(1-x)$ on the intermediate range.

\paragraph{Angular verification}\label{at:NL:1.4}

The inequalities to check all have the form
\[
 2L(V)+B_0 E_0+r_0 E_2-A E_1+\epsilon>\varepsilon .
\]
For $P_0$ at eight and nine labels use
$V=(1-H)g$, $B_0=n$, $r_0=R$, $A=1-b_0$ and $\epsilon=\varepsilon=0$.
For \eqref{NL:eq:residtest} use $V=V_*$, $B_0=2n$, $r_0=0$,
$A=1+b_i$, $\epsilon=\epsilon_i$ and $\varepsilon=10^{-16}$. A smaller positive dyadic
array is used throughout. In the first case the factor and then
the product are rounded down. In the second case real balls
verify each lower entry in \texttt{angular/proof.py}.

For the initial range, integrate the support bound of Section~\ref{sec:F67} with $a=.38$. More explicitly for $z=\sqrt2\,a\alpha_{\rm upper}$
and $c=3km$, the penalty $d'$ is bounded by the sum over panels
of their upper masses times
\[
 kn\varphi(0)\left[(z-V)_++(V/c)\exp\{-c(1-z/V)_+\}\right]
\]
plus $kn\varphi(0)z$ times
$\Pr(B_e>8)+\Pr(w>5)+e^{-9k^2/m^2}\Pr(w<-3)$.
This follows by integrating $H_{\theta_R}(u)\ge u-u^3/(6km)$
as in Section~\ref{sec:F67}. If an inequality fails, then
\[
 \frac{2(aD-d')-\varepsilon}{A_{\max}}-\frac{\delta^2}{n}
 \le N^2\le .407-n\alpha^2+2D,
\]
using $A_{\max}=A$ for the first test and the larger applicable $A$
for the remaining tests. The lower bound is checked positive
on every strip. Apply also $N\le N_1$ where relevant.
For five and six labels the script uses $N\le.36$, which follows
already from the displayed upper bound.

Use the fixed-field calculation with direction grid and grouped
angular masses from Section~\ref{sec:F67}, mode zero. To specify
the substitutions, decompose $H_c/N=O+P\operatorname{diag}(d)P$,
where $H_c=B-(\operatorname{tr}B)P/n$, $O$ has zero diagonal,
and $d$ is centered. The test uses
\[
 F_i=h_*(OX)_i+d_i(lX_i-\tau)
     -\lambda X_i(OX)_i+\beta(O X^{[2]})_i.
\]
Its constant cost is $\tau^2 k/(mB_0)$ and its quadratic cost
is $n[\lambda^2(1-3/k)+\beta^2(2-4/k)+4\lambda\beta/k]$
for $r_0=R$, with $\lambda=\beta=0$ and zero quadratic cost for
$r_0=0$. The positive-part integral uses the score
$V H_{\theta_R}$ and the same trace multiplier $z$ as the fixed
test argument. No odd-score correction is used. The two resulting
inequalities to verify on the $N$ interval are
\[
 A N^2-2q b'_j N+q^2 L_j+
 A\delta^2/n+2z\delta+.000006-\epsilon+\varepsilon<0,\qquad
 b'_O=h_*,\quad b'_R=l,
\]
with the angular envelope costs $L_O,L_R$ of Section~\ref{sec:F67}
including the indicated constant and quadratic costs.
Here $q$ is the fixed test magnitude and $z$ is a free signed
parameter, independent of the support slope.

All rows with $k\ge6$ use the same arithmetic bounds as that
proof. The lower limit on $\lambda$ there is only needed for a
lower bound on the norm in the slope secant. We check that norm
is at least $.001$ directly in every panel. The code enforces
$0\le\lambda\le.25$, $0\le\beta\le.02$. For $k=5$ use
$\lambda=\beta=0$, $l,h_*\le1.6$ and $\tau\le1$. The dimension
formulas for the direction decomposition and the grouped
threshold apply for $m=3$ as in Section~\ref{sec:F5}. Use
\texttt{fresh.py 5} for the same 400 angular bins, whose upper
masses use the base case of the angular recursion in Section~\ref{sec:L}.
For the mean of $w$ on a panel the increasing log derivative
can now reach 10. Its displacement from the center on this
side is at most $10(.01)^2 e^{.10}/12<.00010$, which still
permits the shift $.00510$. The bound for the radial mean
is unchanged. For the exterior, the bounds of Section~\ref{sec:F67} still apply since
\[
 \sqrt{10/3}(1.6|w|+1)\le1.74(1.8|w|+1.4),
 \qquad 3k\sqrt2/m>5.45 .
\]
The factor $k/m\le5/3$ in threshold computations keeps their
uncredited absolute error below $5\cdot10^{-12}$, using fewer
than 30 rounding factors on terms of absolute sum below 24
and input errors below $10^{-14}$. With zero quadratic
coefficients all the other absolute sums lie within the bounds
there, including the normal table and slope interpolation.
The bound on the exterior is checked by \texttt{support.py}.
Thus the same $.000006$ total allowance applies.

The verifier partitions the $D$ range at multiples of $1/50000$.
On each strip $\delta$ is bounded by the two endpoints divided
by the opposite bounds on $\alpha$. The trace quadratic is
convex, so its maximum occurs at an endpoint. For each fixed
field replace each square root in the quadratic formula by a
strictly smaller positive rational, checked by squaring. This
places both endpoints strictly inside the open interval between
the roots, so the shortened intervals can be treated as closed.
Intersect these intervals for all tests required of the field. The union covers the entire
required interval of $N$ on every strip. The checks for
$P_0$ at eight and nine labels use negative program arguments
$-8,-9$. Positive arguments $5,\ldots,9$ verify the remaining
inequalities. From the \hyperref[intro:code]{supplement directory} run
\texttt{bash negative/local/verify.sh endpoints}.

\Needspace{9\baselineskip}
\subsection{A quantitative gap and unequal masses}\label{sec:NG}

\subsubsection{Statement}\label{at:NG:1}
For $5\le k\le15$ use the polar frame of page~\pageref{intro:map}. The disagreement
$a=\E[1-f_w]=\tfrac12\E\|f-C\|_1$ bounds the least disagreement
with any regular partition from above.
\begin{theorem}\label{NG:thm}
Under the endpoint and interval estimates above, for $0\le x\le1$,
\begin{equation}\label{NG:main}
 S_{-x/n}(f)-S_{-x/n}(C)\ge
 (1-x)^2\zeta+10^{-20}x(1-x)a^2.
\end{equation}
In particular we obtain the first moment bound
\begin{equation}\label{NG:first}
 \frac{\mu^2}{n}-\|L\|_F^2+2n\zeta\ge 10^{-20}n a^2 .
\end{equation}
\end{theorem}

At $x=0$ equality holds in \eqref{NG:main}, and at $x=1$ we have the
endpoint theorem. Subtracting $\zeta$, dividing by $x/n$ and
letting $x\downarrow0$ gives \eqref{NG:first} by Hermite expansion
with the frame fixed.

\subsubsection{Matching the global and local estimates}\label{at:NG:2}
Since $a\le1$, for $0<x<1$ we need only treat the common
hypothesis of Section~\ref{sec:N56},
\begin{equation}\label{NG:test}
 \Delta_x\colonequals S_{-x/n}(f)-S_{-x/n}(C)\le(1-x)^2\zeta+10^{-20}x(1-x).
\end{equation}
Here are the bounds from Sections~\ref{sec:N56} and \ref{sec:N79} beside the ranges
in Section~\ref{sec:NL}.
\begin{center}
\begin{tabular}{ccccc}
\toprule
&\multicolumn{2}{c}{Global bounds}&\multicolumn{2}{c}{Local comparison}\\
$k$&$D$ below&$N$ below&$D$ at most&$N$ at most\\\midrule
5&.0104& &.01654&\\
6&.0044& &.01270&\\
7&.00213&.059&.00320&.072\\
8&.00104&.041&.00160&.050\\
9&.000715&.0341&.00100&.038\\\bottomrule
\end{tabular}
\end{center}
For $10\le k\le15$ Section~\ref{sec:N10} gives $D<D_0$.
Thus in all cases Section~\ref{sec:NL} gives, with $r=x/n$,
\begin{equation}\label{NG:local}
 \frac{\Delta_x-(1-x)^2\zeta}{r}\ge
 \begin{cases}
  2\cdot10^{-6}\Lambda_r,&D\le D_0,\\
  10^{-16}(1-x),&D>D_0 .
 \end{cases}
\end{equation}

\subsubsection{Converting the score to probability}\label{at:NG:3}
We give a weighted estimate also used in Section~\ref{sec:NC}.
For any $k\ge2$ and $\lambda,b\ge0$ with $d=1-4\lambda-2b>0$ set
\[
 d\nu=e^{\lambda\|X\|^2}d\gamma,\qquad
 H=e^{-(\lambda+b)\|X\|^2}
       \min_{i<j}|X_i-X_j|/\sqrt2 ,
\]
where $\gamma$ is standard Gaussian measure on the centered $n$-plane.
For $q>0$,
\[
 \nu\{H\le q\}\le Kq,\qquad
 K=\binom k2[2\varphi(0)e^{\lambda+b} d^{-(n-1)/2}+d^{-n/2}].
\]
Indeed for one pair take $U=(X_i-X_j)/\sqrt2$ independent of the
orthogonal remainder $X'$. On $|U|\le1$ the pair event implies
$|U|\le q e^{(\lambda+b)(1+\|X'\|^2)}$. Integrate first in $U$,
whose tilted density is at most $\varphi(0)$. On $|U|>1$ the event
indicator is at most $q e^{(\lambda+b)\|X\|^2}$. The two Gaussian
integrals give the stated sum. For $0\le h\le1$, taking
$q=(\int h\,d\nu)/(2K)$ leaves at least half the integral on
$H\ge q$. Hence
\[
 \left(\int h\,d\nu\right)^2\le4K\int h H\,d\nu .
\]

Take $\lambda=0$, $b=1/4$ so $K\le50000$ for $5\le k\le15$.
In the single-cell bound $2\Lambda_r\ge U_r$ of Section~\ref{sec:NL},
$\theta_r\le1/15$, $\alpha\ge1/20$ and
$0\le\lambda_r,\eta_r\le k\sqrt{k-1}/(2(k-2)^{3/2})\le1$.
Indeed $\mu\ge\mu_4=3\arccos(-1/3)/\pi^{3/2}>1$ and
$\E M^2\le k$ for the maximum $M$ of the independent scores.
Since $|y|+|t|\le\sqrt2\|X\|\le\|X\|^2/5+5/2$,
$W_r\ge e^{-\|X\|^2/4}/500$. For $i\ne w$ the gap is
$|y-t|=(X_w-X_i)/s$ with $s=\sqrt{k/n}<\sqrt2$.
Using $h=\E[1-f_w\mid X]$ above yields
\[
 \Lambda_r\ge\E[(1-f_w)H]/1000\ge a^2/(2\cdot10^8).
\]
After multiplying \eqref{NG:local} by $x/n$, the respective lower
bounds are at least $10^{-14}x a^2/14$ and
$10^{-16}x(1-x)/14$, proving \eqref{NG:main}. \hfill$\square$

\Needspace{9\baselineskip}
\subsection{A sharper first moment estimate}\label{sec:NM}

\subsubsection{Statement}\label{at:NM:1}
The following strengthens the first-moment conclusion of
Section~\ref{sec:NG} independently of the endpoint noise comparisons.
For $5\le k\le15$ use the polar frame of page~\pageref{intro:map} and set
\[
 p=\EE f,\quad u=\mathbf1/k,\quad s=\sqrt{k/n},\quad \alpha=\mu/n,
 \quad U=F-W+\tfrac32 n\zeta,\quad F=\mu^2/n,\quad W=\|L\|_F^2 .
\]
\begin{theorem}
Under the assignment concavity theorem of Section~\ref{sec:B} and the price
estimates below, with $a=\EE[1-f_w]$,
\[
 U\ge\max\{.00010\,a^2,\ .00025\,D\}.
\]
For $\|p-u\|\le q$ as in the next table, $D\le200\,U$.
In particular $F-W\ge a^2/(400n)$ at equal masses.
\end{theorem}
We use Part II of Section~\ref{sec:B} throughout.

\subsubsection{How the interface areas change}\label{at:NM:2}
Suppose for now that $\|p-u\|\le q$, with parameters as follows.
\[
\begin{array}{c|cc}
 k&q&R\\\hline
 5&.032&.135\\
 6&.021&.115\\
 7\le k\le15&.12/k&.10
\end{array}
\]
All $p_i$ are positive. For independent standard normals $Z_i$ set
$g(z)=\EE\max_i(Z_i+z_i)$ and minimize $g(z)-p\cdot z$ over
$\mathbf1^\perp$. Write $z$ for its minimizer and $C_p$ for the
minimum. This is the regular covariance case of Section~\ref{sec:B}, since the
common Gaussian component has mean zero. Thus $\nabla g(z)=p$.
Put $\lambda=\ph/\Phi$ for the standard normal density and cdf,
$r(t)=-\lambda'(t)=\lambda(t)(t+\lambda(t))$,
$\lambda_i(t)=\lambda(t-z_i)$ and $A_z(t)=\prod_i\Phi(t-z_i)$.
Write
\[
 p_i=\int A_z\lambda_i,\qquad
 w_{ij}=\int A_z\lambda_i\lambda_j \quad(i\ne j),
\]
with all integrals over $\mathbb R$ in $t$.
The first identity follows by conditioning on the winning score.
Differentiating with respect to $z_j$ gives
$w_{ij}=-\partial_{ij}g(z)$. Hence the interface area of Section~\ref{sec:B}
is $\sqrt2 w_{ij}$ and $C_p=2\sum_{i<j}w_{ij}$.

By Section~\ref{at:B:2}, $r$ is decreasing and belongs to $(0,1)$ since $1-r$ is the
conditional variance of a standard normal below $t$.

Define
\[
 I=e^{-R^2/2}\int \Phi(t)^k r(t+R)\,dt,\qquad
 J=\int\Phi(t)^k\lambda(t-R)r(t-R)\,dt .
\]
Set $M=J/I$. The scalar checks below give $RI>q$. On $\|z\|\le R$,
Taylor expansion with $-1\le(\log\Phi)''\le0$ gives
\[
 e^{-R^2/2}\Phi(t)^k\le A_z(t)\le\Phi(t)^k .
\]
Consequently for $z_i\ge z_j$ one has
$p_i-p_j\ge I(z_i-z_j)$. This applies to $\nabla g(z)$ at any
centered price in that ball. Summing against $z_i-z_j$ gives
$\la \nabla g(z)-u,z\ra\ge I\|z\|^2$ there. If the minimizing
price were outside, convexity along its ray and the estimate at
radius $R$ would give $\|p-u\|\ge IR>q$. Thus $\|z\|\le R$.
For distinct $i,j,l$, monotonicity of $r$ now gives
\[
 |w_{ij}-w_{il}|\le J|z_j-z_l|\le M|p_j-p_l|.
\]

Let $\bar w$ denote the average over unordered pairs and
$b_{ij}=w_{ij}-\bar w$. With $c_i=\sum_{j\ne i}b_{ij}$ we have
$\sum_i c_i=0$ and
\[
 \sum_i c_i^2=\sum_{i<j}b_{ij}(c_i+c_j)
 \le\left(\sum_{i<j}b_{ij}^2\right)^{1/2}
       \left((k-2)\sum_i c_i^2\right)^{1/2}.
\]
Thus
\begin{align*}
 k\sum_{i<j}b_{ij}^2
 &\le 2n\sum_{i<j}b_{ij}^2-\sum_i c_i^2
 =\sum_i\sum_{\substack{j<l\\j,l\ne i}}(w_{ij}-w_{il})^2\\
 &\le k(k-2)M^2\zeta .
\end{align*}

\subsubsection{From the width bound to the polar frame}\label{at:NM:3}
Let $d_{ij}$ be the distance between rows $i,j$ of $L$. Comparing
the chosen score to the maximum after pricing gives
\[
 W=\EE\la f(G),LG\ra
 \le \inf_{y\perp\mathbf1}\{\EE\max_i((LG)_i+y_i)-p\cdot y\}
 \le \sqrt2\sum_{i<j} w_{ij} d_{ij}.
\]
The second inequality is the global supporting inequality of Section~\ref{sec:B}
from regular to arbitrary centered Gram matrices. Since
$\sum d_{ij}^2=kW$ by centering, we obtain
\[
 \frac1k\sum_{i<j}(d_{ij}-\sqrt2 k w_{ij})^2
 \le 2k\sum_{i<j}w_{ij}^2-W\le F-W+C\zeta,
 \qquad C=2k(k-2)M^2.
\]
Indeed $2k\sum w_{ij}^2=C_p^2/n+2k\sum b_{ij}^2$ and $0\le C_p\le\mu$
by the regular price formula. Also
$0\le\mu-C_p\le (p-u)\cdot z\le R\sqrt\zeta$, since $g(z)\ge g(0)$.
Replacing $d_{ij}$ in the square by $d_*=\sqrt2\alpha$ thus gives
the upper bound $(C+R^2/n)\zeta$ on its left side.
By the triangle and Cauchy--Schwarz inequalities,
\[
 \frac1k\sum_{i<j}(d_{ij}-d_*)^2
 \le \big(\sqrt{F-W+C\zeta}+\sqrt{(C+R^2/n)\zeta}\big)^2
 \le \left(1+\frac{C+R^2/n}{3n/2-C}\right)U\le3U .
\]

Let $T=B^2-\alpha^2 P$. The zero row sums give
\[
 2\|T\|_F^2+k\|\operatorname{diag}T\|^2+(\tr T)^2
 =\sum_{i<j}(d_{ij}^2-d_*^2)^2 .
\]
Every row length is at most
$\ph(\Phi^{-1}(1/k+q))$ by the one-dimensional upper half-line
estimate, as $p_i\le 1/k+q<1/2$. Thus
$d_{ij}+d_*\le d_0=2\ph(\Phi^{-1}(1/k+q))+\sqrt2\alpha$.
Diagonalizing on $\mathbf1^\perp$ gives
$\|B-\alpha P\|_F\le\|T\|_F/\alpha$. We conclude that
\[
 2D=F-W+\|B-\alpha P\|_F^2
 \le \left(1+\frac{3kd_0^2}{2\alpha^2}\right)U\le400\,U .
\]
Both this numerical factor and the preceding factor of three are
checked below.

\subsubsection{Entry into the nearly balanced regime}\label{at:NM:4}
Suppose $U\le\delta_0=.0001$. We show $\|p-u\|\le q$.

\subparagraph*{Five and six labels.} The broad price estimate in Section~\ref{sec:N56},
applied at $\eta=2v-.04$, $v=\alpha/s$, gives
\[
 Y+1.30\,V\le (U-kJ_*)/.04,\qquad
 Y=s\mu-\sum_i\|L_{i\cdot}\|\ge0,\quad
 V=\sum_i(\|L_{i\cdot}\|-v)^2 .
\]
Here $J_*$ is the minimum panel bound in the first alternative
of Section~\ref{sec:N56}. Apply the separable price constraint with
$a=2v$, $e=0$, $E=U$,
since $2vY-V+\tfrac32n\zeta=U$ identically. No estimate on the
Gram matrix is used. The intercept cells of the final table in
Section~\ref{sec:N56} give $-vkJ_*/.04<q_0$ with $q_0=.00120,.00026$ respectively.
Consequently
\[
 \zeta\le \frac{U+V}{3n/2}
 \le \frac{.0001+(.0001/.04+q_0/v)/1.30}{3n/2}<q^2.
\]

\subparagraph*{Seven through nine labels.}
Use the notation of Section~\ref{sec:N79}, in particular
$z_i=kp_i-1$, $\xi=1-W/F$, $m=s\mu$,
$r_i=k\|L_{i\cdot}\|/m$.
To use the initial cutoff of Section~\ref{sec:N79} we apply its odd-energy estimate
at $\theta=1/n$ directly to the first energy, which gives
$W/n\le H_o+K_o\zeta$. Hence
\[
 (3/2-K_o)\zeta\le H_o-F/n+\delta_0/n .
\]
Since $n\delta_0<A_2$, the bound on $\zeta$ used in the initial
cutoff of Section~\ref{sec:N79} still applies. In particular $r_i<1.70$.
Use the length-panel argument of Section~\ref{sec:N79}, with the corresponding
\texttt{x7}, \texttt{x8} or \texttt{x9} table and
$(j_0,f_0)=(20,0)$. The profile is simply
\[
 n^2 F \xi+\frac{3n^3}{2k^2}\|z\|^2\le n^2\delta_0 ,
\]
which is $n^2 U\le n^2\delta_0$. The upper bounds on $\|z\|/k$
are $.01272,.00779,.00523$ respectively, all below $q$.

\subparagraph*{Ten through fifteen labels.}
Use the notation of Section~\ref{sec:N10} and the first length step there, at
$h=2.4$ and level zero. Its hypothesis follows from $U\le\delta_0$
alone. Indeed in the notation of its first profile,
$a=1-c$, $b=3(n/k)^2/2$ and $c>0$, so
\[
 aX_0+b\|Z\|^2-cV
 =n^2U/F-cn^2(\xi+v)\le n^2\delta_0/F\le d.
\]
The penultimate inequality uses $\xi+v\ge0$ by the Gaussian maximum
comparison in Section~\ref{sec:N10}. The last one is checked numerically.
The resulting bounds on $\|z\|/k$ are respectively below
$.01098,.00825,.00641,.00524,.00444,.00388$, so again below $q$.
This establishes $D\le200U$ in the entire range $U\le\delta_0$.

\subsubsection{Converting the polar score to disagreement}\label{at:NM:5}
The next bound is valid for every $k\ge2$. Let $H$ be the gap
between the two largest $X_i$. This has the
same law as the gap for independent standard normals. Its density
at $t\ge0$ is
\[
 h(t)=kn\int\ph(y+t)\ph(y)\Phi(y)^{k-2}\,dy
     =kn e^{-t^2/4}\int\ph(z)^2\Phi(z-t/2)^{k-2}\,dz .
\]
This follows by conditioning on the two highest scores and
substituting $z=y+t/2$. Thus $h(t)\le h(0)=\mu$, using integration
by parts for the last identity. Since
\[
 D=\alpha\EE\sum_i f_i(X_w-X_i)\ge\alpha\EE[(1-f_w)H],
\]
integrating $(a-\mu t)_+$ gives $D\ge\alpha a^2/(2\mu)=a^2/(2n)$.
Together with $D\le200U$ this proves the claims for
$\|p-u\|\le q$, hence also for $U\le\delta_0$, since $400n<10000$.
For $U>\delta_0$ the first claim follows from $a\le1$ and $D\le F<.40$.

\subparagraph*{Scalar checks.}
From the \hyperref[intro:code]{supplement directory} run
\texttt{python3 negative/moments/first\_moment.py negative endpoints}
with python-flint and assertions enabled. The script uses the two
intercepts of Section~\ref{sec:N56}, calls the length routines of Sections~\ref{sec:N79} and \ref{sec:N10} and
checks the remaining bounds by ball arithmetic.
For $I,J$ use panels on $[-8,8]$ of length $.002$. For $I$ take
the left endpoint of $\Phi^k$ and the right endpoint of $r$,
dropping both tails. For $J$ reverse the choices and use the
left endpoint for $\lambda$. Add $10^{-10}$ for the two tails
of $J$. On the left, since $\lambda(t-R)<1+R-t$ by
$\lambda(0)<1$ and $r<1$, the integrand is at most $2\ph(t)$
by Mills' inequality. On the right it is at most $2\ph(t-R)$.
The mean uses integration of $kt\ph(t)\Phi(t)^n$ on $[-12,12]$
with both tails covered by $10^{-28}$, as $2k\ph(12)<10^{-28}$.

\Needspace{9\baselineskip}
\subsection{Compactness and continuation past the endpoint}\label{sec:NC}

\subsubsection{Statement}\label{at:NC:1}
Use the polar frame of page~\pageref{intro:map} with $k\ge4$, $r=1/n$, $E=P\R^k$,
$X=UG$ and $C_U=C(X)$. Write
$\alpha=\mu/n$, $\delta=\mu-\tr B=D/\alpha$,
$m(G)=1-f_w(G)$ and $a=\EE m$.
For $0<s<1$ and any frame $VV^\top=P$, define
\[
 \Lambda_s(f,V)=s^{-1}\la f-C_V,T_{-s}C_V\ra,\quad
 \mathcal E_s(f)=s^{-1}\big(S_{-s}(f)-S_{-s}(C)\big).
\]
Here $T_\rho$ averages over the second input conditional on the
first, and inner products include expectation and summation over labels.

\begin{theorem}\label{NC:thm}
For each $4\le k\le15$, under the endpoint inputs of
Section~\ref{NC:inputs}, there are $\varepsilon_k>0$ and $b_k>0$
such that for every finite dimension and every such $f$,
\[
 |s-r|\le\varepsilon_k\quad\Longrightarrow\quad
 \mathcal E_s(f)\ \ge\ b_k\Lambda_s(f,U)\
                       \ge\ b_k^2(\EE m)^2 .
\]
In particular equality in the simplex comparison at correlation
$-s$ requires $f=C_U$ almost surely. Neither constant depends on the
assignment or on the choice of polar frame.
\end{theorem}

For any fixed $k\ge4$ the proof needs just two endpoint inputs.
\begin{enumerate}
\item[(i)] On a finite or countable product of standard Gaussian
coordinates, $\mathcal E_r(f)\ge0$, and equality requires a
regular simplex in an orthonormal Gaussian frame.
\item[(ii)] There are $c_0\in(0,1)$ and $D_0>0$ such that on every
finite-dimensional Gaussian space, $D\le D_0$ implies
$\mathcal E_r(f)\ge c_0\Lambda_r(f,U)$.
\end{enumerate}
On a countable product the input pairs have coordinatewise correlation
$-r$ and a frame consists of square-summable linear forms with
covariance $P$. The comparisons include fractional assignments.

\subsubsection{Compactness at the endpoint}\label{at:NC:2}\label{NC:compact}
We treat both signs here for use also in Section~\ref{sec:K}.
For related compactness results on Gaussian polynomials of bounded
degree see \cite{HMP,Assaad}. Jones \cite[Theorem~3.8 and Lemma~4.2]{Jones}
uses graded Gaussian variables to take limits of noise stabilities
of sets. We give the argument for fractional assignments and both
signs of the correlation.
\begin{lemma}\label{NC:compactlemma}
Fix $k\ge2$, $0<t<1$. For finite-dimensional assignments $f_j$
of possibly varying dimensions, $D(f_j)\to0$ in either case below.
In each case assume the indicated comparison on countable
Gaussian products with equality only for regular simplices.
\begin{itemize}
\item For some $\beta\ge0$,
$S_{-t}(f)-S_{-t}(C)\ge\beta\zeta(f)$ for every $f$,
and the difference of the two sides tends to zero for $f_j$.
\item $S_t(f)\le S_t(C)$ for all balanced $f$,
$\zeta(f_j)\to0$ and $\liminf_j S_t(f_j)\ge S_t(C)$.
\end{itemize}
In particular (i) gives the conclusion for $\mathcal E_r(f_j)\to0$
by taking $t=r$, $\beta=0$.
\end{lemma}

\begin{proof}
If the claim fails, pass to a subsequence with $D$ bounded away from zero. We take
limits along a free ultrafilter $\cU$ extending the cofinite
filter on the positive integers. For a bounded real sequence this
is the unique point whose every neighborhood contains the sequence
on a set in $\cU$. Existence follows by nested closed intervals.
These limits respect sums, products and weak inequalities.

\subparagraph*{The homogeneous spaces.}
Form $\cH$ from sequences of uniformly bounded $L^2$ norm on
the input spaces, factoring out sequences of norm tending to zero
along $\cU$. Its inner product is the ultralimit of inner products.
For completeness, pass in any Cauchy sequence to a subsequence
with successive differences of norm $<2^{-a}$, $a=1,2,\ldots$.
Represent each difference by a sequence with this bound everywhere,
zeroing it on a set outside $\cU$. Summing at each index gives the
limit. Coordinatewise projection onto homogeneous Hermite degree $d$
has closed range $\cV_d$. These subspaces are mutually orthogonal
but need not exhaust $\cH$.

At a single index, identify degree $d$ with symmetric $d$-tensors
on the Euclidean input space by
\[
 A\longmapsto I_d(A)=
  \sum_{i_1,\dots,i_d} A_{i_1\cdots i_d}
                    :G_{i_1}\cdots G_{i_d}: .
\]
The colons denote the derivative at zero in the indicated variables
of $\exp(\la t,G\ra-\|t\|^2/2)$. Taking the expectation of a
product of these generating functions gives
$\exp(\sum_{a<b}\la t_a,t_b\ra)$. Consequently the expectation of
a product of the $I_d$ is computed by pairing tensor indices of
distinct factors, summing over the common index on each pair.
In particular $\|I_d(A)\|_2^2=d!\|A\|_{\rm HS}^2$, where
$\|\cdot\|_{\rm HS}$ is the Euclidean norm of the full coefficient
array. The highest homogeneous part of $I_d(A)I_e(B)$ is the
Wick product
\[
 I_d(A)\diamond I_e(B)=I_{d+e}(\operatorname{sym}(A\otimes B)).
\]
This also follows from the leading ordinary monomials.
Symmetrization is an orthogonal projection, so the Wick product
induces a bounded bilinear map
$\cV_d\times\cV_e\to\cV_{d+e}$ and is associative.

A complete contraction is bounded by the product of tensor norms.
Merge adjacent vertices, contracting all edges between them.
Flattening the contracted indices into one, matrix Cauchy--Schwarz
bounds the new tensor norm by the product of the two norms. No loops
arise, so repeat in each component. In particular at fixed degree
the $L^2$ norm controls all fixed even moments. Thus polynomials
in finitely many fixed-degree vectors can be evaluated in $\cH$
using representatives of the indicated degrees at each index.
Independence of the representatives follows by applying the same
moment bound to differences and using H\"older's inequality.

\subparagraph*{Independent Gaussian generators.}
For $d\ge1$ let $\cW_d$ be the orthogonal complement in $\cV_d$
of the closed span of all products
$\cV_a\diamond\cV_{d-a}$ with $0<a<d$. Thus $\cW_1=\cV_1$.
If $I_d(A_j)$ represents a vector of $\cW_d$, every matrix
flattening of $A_j$ into $a$ and $d-a$ indices, $0<a<d$,
has operator norm tending to zero along $\cU$. Otherwise choose
at each index unit left and right singular vectors attaining
that norm. They can be taken symmetric in the two groups of
indices by symmetry of $A_j$. They give elements of
$\cV_a,\cV_{d-a}$ whose Wick product has inner product with
the given vector equal to $d!$ times the ultralimit of that norm.
Orthogonality forces it to be zero.

Choose an orthonormal basis of each $\cW_d$ and denote the combined
family by $Z_b$, with degree $d_b$. For any finite list from this
family, all joint moments are those of independent standard normals
with repetitions as dictated by the indices. Indeed in a pairing
diagram any connected component of more than two vertices has a
vertex joined to at least two distinct neighbors. Merge it first
with one such neighbor. The bound for this merger can be taken as
the operator norm of the nontrivial flattening of that vertex
times the tensor norm of its neighbor. The resulting contraction
tends to zero along $\cU$. Components of just two vertices give,
after summing their pairings, the corresponding covariances, which
are Kronecker deltas. This proves the moment assertion.

For a finite multi-index $\beta$ let
$H_\beta=\prod_b\mathrm{He}_{\beta_b}(Z_b)$ for the probabilists'
Hermite polynomials. Its norm squared is $\beta!=\prod_b\beta_b!$.
In fact
\begin{equation}\label{NC:graded}
 H_\beta\in\cV_{\sum_b d_b\beta_b},
 \qquad H_\beta=\mathop{\diamond}_{b} Z_b^{\diamond\beta_b}.
\end{equation}
The projection onto that top degree is the displayed Wick product.
Its squared norm is given by the same pairing rule between two
copies, allowing edges only from one copy to the other, because
it is the factorial times the squared norm of the symmetrized
tensor product. Again only two-vertex components survive in the
limit. Their sum is exactly $\beta!$, counting the bijections
of equal factors. Equality of the two norms proves \eqref{NC:graded}.
By induction on degree these products span densely each $\cV_d$.
They include the basis of $\cW_d$ and, by continuity of the Wick
product, their closed span includes every product of lower degrees.
At degree zero the space consists of constants, by the scalar
ultralimit.

\subparagraph*{The limiting assignment.}
Project the vector represented by $f_j$ onto the closed orthogonal
sum of the $\cV_d$, component by component. By \eqref{NC:graded} it is
represented isometrically by a vector function $F$ of independent
standard normals, using the basis $H_\beta/\sqrt{\beta!}$.
Only countably many $b$ occur since each vector has at most
countably many nonzero coefficients. We use $Z_b$ also for these
ordinary countably many Gaussian variables.

The components of $F$ sum to one. For each component and each
polynomial $Q$ of finitely many $Z_b$ we have
$\EE F_i Q^2\ge0$. Indeed $Q^2$ belongs to the orthogonal sum
and the original inner products are nonnegative at each index.
Polynomials in finitely many coordinates are dense in $L^4$ on
this countable product. To see this, first approximate by
conditional expectations on finite sets of coordinates. In finite
dimension, any $L^{4/3}$ function annihilating all polynomials
also annihilates the exponentials $e^{i\la t,x\ra}$ by the power
series and Gaussian exponential integrability. Uniqueness of the
Fourier transform and duality give density. Approximating indicators
in $L^4$ and taking their squares in $L^2$ proves $F_i\ge0$.
Thus $F$ is a fractional assignment.

Put $\rho=-t$ or $t$, respectively, and let $S_\Sigma$ use
coordinate correlations $\Sigma_b=\rho^{d_b}$. Then
\[
 S_\Sigma(F)=\lim_{\cU} S_\rho(f_j),\qquad
 \EE F=\lim_{\cU}\EE f_j.
\]
Indeed \eqref{NC:graded} preserves the squared norm in each weighted
degree and degrees above $d$ cost at most $t^{d+1}$ on either side.
Since $\cW_1=\cV_1$, the Gram matrix of the coefficients of $F$
with $d_b=1$ is the ultralimit of the centroid Gram matrices.
These statements hold jointly for finitely many sequences by using
the same basis, taking the union of their countable supports and
polarizing the inner products.

\subparagraph*{Removing the extra degrees.}
For $\rho<0$ let $V$ collect the even-degree variables and use them
identically at both inputs. For $\rho>0$ let $V$ be empty.
Give all remaining pairs correlation $\rho$. Smooth $F$
coordinatewise to $J$ by replacing $Z_b$ by
$a_b Z_b+\sqrt{1-a_b^2}Z'_b$ and averaging over independent
fresh normals $Z'_b$, where, denoting the corresponding index set also by $V$,
\[
 a_b=t^{d_b/2}\quad(b\in V),\qquad
 a_b=t^{(d_b-1)/2}\quad(b\notin V).
\]
Thus $\EE J=\EE F$, and independent smoothing at both inputs
gives exactly $\Sigma_b$. In the negative case the hypothesis and
Jensen's inequality give
\[
 S_{-t}(C)+\beta\zeta(F)
 =S_\Sigma(F)=\EE_V S_{-t}(J(\cdot,V))
 \ge S_{-t}(C)+\beta\EE_V\zeta(J(\cdot,V))
 \ge S_{-t}(C)+\beta\zeta(F).
\]
Hence the conditional assignment is regular almost surely.
In the positive case $J$ is balanced and
$S_t(C)\le S_\Sigma(F)=S_t(J)\le S_t(C)$, again giving regularity.
In both cases $1=\|J\|_2^2\le\|F\|_2^2\le1$. By Parseval,
$F$ ignores all coordinates with $a_b<1$, precisely those with
$d_b>1$. Thus $F$ itself is regular on the degree-one coordinates.
The limiting centroid Gram matrix is $\alpha^2P$. Continuity of
the matrix square root gives $\lim_{\cU}D(f_j)=0$, a contradiction.
\end{proof}
\subsubsection{A weighted estimate for Gaussian tails}\label{at:NC:3}
Write $X=UG$ and let $Z$ denote the independent complementary
coordinates. Fix $u=.38$ and $\lambda=.15$. The estimates below
hold uniformly for $0<s\le11/30<u$, with constants depending
only on $k$. For continuation take $s\in I=[r/2,11r/10]$.

\subparagraph*{The linear term.}
For $x\in E$, let $w$ be a maximizing label,
$g(x)=\min_{i<j}|x_i-x_j|$ and
\[
 A_{s,i}(x)=\frac{(T_{-s}C)_i(x)-(T_{-s}C)_w(x)}s .
\]
For $i\ne w$ the quotient $A_{s,i}(x)/(x_w-x_i)$ on the closed
winning cone for $w$ extends continuously through ties to a
strictly positive function of $s,x$. Uniformly in this range it is
bounded below by $c\exp(-\|x\|^2/8)$ for some $c>0$.
To see this put $t=s/\sqrt{1-s^2}$, and let $x'$ be $x$ with
entries $i,w$ exchanged. Since the cones are homogeneous,
$(T_{-s}C)_i(x)$ is the probability of cone $i$ after shifting
a standard normal $Y$ on $E$ by $-t x$. Reflect the other cone
by the coordinate exchange. The quotient equals
\[
 \frac{t}{s} e^{-t^2\|x\|^2/2}\,
 \EE\left[
 C_i(Y)(Y_i-Y_w)
 \int_0^1 e^{-t\la(1-v)x+v x',Y\ra}\,dv\right].
\]
This uses the difference of the two shifted densities and is
continuous by dominated convergence on compact sets. The integrand
inside the expectation is nonnegative. Restricting to $\|Y\|\le1$
gives a positive constant times $\exp(-t\|x\|)$, and
$\sup_{0<s\le11/30}t^2/2<1/8$. In particular
\begin{equation}\label{NC:lower}
 \Lambda_s(f,U)=\EE\sum_i f_i A_{s,i}(X)
 \ \ge\ c\,\EE[m(G)g(X)e^{-\|X\|^2/8}].
\end{equation}

\begin{lemma}\label{NC:tail}
Write $h=f-C_U$ and let
$h_R=h\1_{\{\|X\|\le R\}}$, $h^R=h-h_R$.
There are $K<\infty$ and $\kappa>0$ independent of the ambient dimension
and of $0<s\le11/30$ such that
\begin{align}
 (\EE m)^2&\le K\Lambda_s(f,U),\label{NC:mass}\\
 \|T_{\sqrt u} h\|_2^2+\|T_{\sqrt u} h_R\|_2^2+
 e^{2\kappa R^2}\|T_{\sqrt u} h^R\|_2^2
 &\le K\Lambda_s(f,U) \qquad(R\ge0).\label{NC:smoothed}
\end{align}
Both estimates hold also with $\Lambda_s$ replaced by
$-s^{-1}\la f-C_U,T_s C_U\ra$. Indeed swapping the order of
the two probabilities when the shift is $+tx$ merely reverses
the sign in the integral's exponential, preserving \eqref{NC:lower}.
\end{lemma}
\begin{proof}
Use the weighted estimate of Section~\ref{at:NG:3} with
$b=1/8$ and $\lambda=.15$, so $4\lambda+2b<1$.
For fixed $Z$ take the function there to be $x\mapsto m(x,Z)$.
Averaging and applying \eqref{NC:lower} gives, with
$d\nu(x)=e^{\lambda\|x\|^2}d\gamma_E(x)$,
\[
 (\EE m)^2\le\EE_Z\left(\int m(x,Z)\,d\nu(x)\right)^2
 \le K_1\Lambda_s(f,U).
\]

For the quadratic estimate, the joint density of the two $E$
coordinates at correlation $u$, relative to independent standard
normals, is at most
\[
 (1-u^2)^{-n/2}
 \exp\!\left(\lambda_0(\|x\|^2+\|y\|^2)\right),
 \qquad \lambda_0=\frac{u}{2(1+u)}<\lambda.
\]
This follows from the Gaussian density and $2\la x,y\ra\le
\|x\|^2+\|y\|^2$. Each absolute component of $h$ is bounded
by $m$. Compute $\|T_{\sqrt u} h\|_2^2=\la h,T_u h\ra$ by
conditioning on the pair of complementary coordinates. By
Cauchy--Schwarz on that pair it is at most a constant times
$\EE_Z(\int m(x,Z)\,d\nu(x))^2$. The identical argument works
for $h_R$. For $h^R$ each of the two factors gains
$\exp(-(\lambda-\lambda_0)R^2)$, giving \eqref{NC:smoothed} with
$\kappa=\lambda-\lambda_0$.
\end{proof}

\subsubsection{Continuing the inequality}\label{at:NC:4}
\begin{proof}[Proof of Theorem~\ref{NC:thm} from (i) and (ii)]
It suffices by \eqref{NC:mass} to prove
$\mathcal E_s(f)\ge b\Lambda_s(f,U)$ for some $b>0$ in a
neighborhood of $r$. Otherwise take a sequence $s_j\to r$ in
$I$, assignments and polar frames with
\begin{equation}\label{NC:sequence}
 \mathcal E_{s_j}(f_j)<j^{-1}\Lambda_{s_j}(f_j,U_j).
\end{equation}
Suppress the index on $s,f,U$ and put $A=\Lambda_s(f,U)$.
By \eqref{NC:mass}, $A=0$ would imply $f=C_U$ almost surely, so
$A>0$. Also $A\le2/r$. The functions $S_{-s}(f)$ are uniformly
Lipschitz on $I$ by the Hermite expansion and
$\sup_{d\ge1} d(11/30)^{d-1}<\infty$. Thus condition (i) and
\eqref{NC:sequence} give $\mathcal E_r(f)\to0$.
By Lemma~\ref{NC:compactlemma}, $\delta\to0$.
By the gap-density argument in Section~\ref{sec:NM}, valid for every $k$,
$(\EE m)^2\le2nD$. Thus $\|h\|_2^2\le2\EE m\to0$. Projecting
onto degree one gives $\|B-\alpha P\|_F\to0$, so eventually
$B\succeq(\alpha/2)P$.

\subparagraph*{The truncated assignment and its orientation.}
Fix $R>0$ and put $f_R=C_U+h_R$. This is still an assignment
to the probability simplex. Let $U_R$ be a polar frame for its
centroid matrix $L_R$ and let $L^R=L-L_R$.
By \eqref{NC:smoothed}, with $\eta_R=e^{-\kappa R^2}$,
\[
 \|L^R\|_F\le u^{-1/2}\|T_{\sqrt u}h^R\|_2\le K_2\eta_R\sqrt A .
\]
Polar frames maximize the matrix inner product with the centroid
matrix among frames. This follows directly by singular value
decomposition. Also
\[
 \la L,U-U_R\ra_F=\tfrac12\tr\!\big(B(U-U_R)(U-U_R)^\top\big)
 \ge\frac\alpha4\|U-U_R\|_F^2 .
\]
As $\la L_R,U-U_R\ra_F\le0$, subtraction gives
$\|U-U_R\|_F\le K_3\eta_R\sqrt A$.

Put $J=C_U-C_{U_R}$. For any fixed $0<v<1$ one has
$\|T_v J\|_2\le K(v)\|U-U_R\|_F$. Indeed these conditional
probabilities use Gaussian means $vUG,vU_RG$ and the common
covariance $(1-v^2)I_E$. Each probability changes by at most a
constant times the distance between the means, by integrating the
first derivative of the translated Gaussian density. Squaring and
averaging proves the assertion. Since the two regular partitions
have the same stability,
\[
 r\big(\Lambda_r(f_R,U)-\Lambda_r(f_R,U_R)\big)
   =\tfrac12\la J,T_{-r}J\ra+\la h_R,T_{-r}J\ra .
\]
By Hermite expansion,
$|\la b,T_{-r}d\ra|\le\|T_{\sqrt r}b\|_2\|T_{\sqrt r}d\|_2$.
Applying \eqref{NC:smoothed} and the orientation estimate therefore
gives
\begin{equation}\label{NC:orientation}
 |\Lambda_r(f_R,U)-\Lambda_r(f_R,U_R)|\le K_4\eta_R A .
\end{equation}
All constants $K_i$ here can be taken independently of $R$.
Moreover $D(f_R)\to0$ since $\|f_R-C_U\|_2\le\|h\|_2\to0$,
or by the trace maximizing property and the nonnegative gaps.
Condition (ii) now applies to $f_R$.

\subparagraph*{Changing the correlation.}
For fixed $R$, strict positivity and continuity of the score
quotients on the compact winning cones cut off at $R$ give
\begin{equation}\label{NC:change}
 |\Lambda_r(f_R,U)-\Lambda_s(f_R,U)|\le o_R(1)A,
 \qquad 0\le\Lambda_s(f_R,U)\le A .
\end{equation}
Here $o_R(1)\to0$ as $j\to\infty$ with $R$ fixed. On the
quadratic term $Q_s(b)=s^{-1}\la b,T_{-s}b\ra$ we have
\begin{equation}\label{NC:quad}
 |Q_s(h)-Q_r(h_R)|\le K_5(\eta_R+|s-r|)A .
\end{equation}
For removing the tail use \eqref{NC:smoothed} and the preceding
bilinear bound at $s\le u$. For changing $s$ to $r$ on $h_R$,
the derivatives of $(-s)^d/s$ on $I$ are bounded by a constant
times $u^d$ uniformly in all $d\ge0$, since $\max I<u$ and
$\min I>0$. Apply the Hermite expansion and \eqref{NC:smoothed}.

Finally write $A_R=\Lambda_s(f_R,U)$. By
\eqref{NC:orientation}--\eqref{NC:quad} and condition (ii), eventually
\begin{align*}
 \mathcal E_s(f)
 &=2A+Q_s(h)\\
 &\ge 2(A-A_R)+\mathcal E_r(f_R)
                   -(K_6\eta_R+o_R(1))A\\
 &\ge 2(A-A_R)+c_0 A_R-(K_7\eta_R+o_R(1))A\\
 &\ge(c_0-K_7\eta_R-o_R(1))A .
\end{align*}
Choose $R$ large and then $j$ large. This contradicts
\eqref{NC:sequence} since $A>0$. Decreasing $b$ if needed gives
both inequalities of Theorem~\ref{NC:thm}.
\end{proof}

\subsubsection{Endpoint inputs on a countable product}\label{at:NC:5}\label{NC:inputs}

The following passage to countably many variables applies also to
the subsequent larger label counts.

\subparagraph*{Fixed coordinates.}
By Bessel the centroid rows are in $\ell^2$. Include them, the
padded polar plane and any further fixed test directions in a
finite-dimensional space. For a localization $g=M(X)f$ given by
a bounded matrix function of the scores, include the centroid
plane of $g$ too. Extend an orthonormal basis of this space to
one of $\ell^2$. The new Gaussian coordinates generate the same
completed sigma algebra and preserve coordinatewise correlation.
Conditioning on their first $j$ terms gives
\[
 f^{(j)}=\EE[f\mid\cF_j]\to f\ \text{in } L^2,\qquad
 g^{(j)}=M(X)f^{(j)}\to g\ \text{in } L^2
\]
for $j$ beyond the fixed space. The masses, first moments,
frames, $D,N$ and pairings with integrable tests of these fixed
coordinates are unchanged. Use the same permitted directions for
zero rows. In particular score cutoffs commute with conditioning.

Bounded Hermite multipliers give convergent energies and
stabilities. Integration against a normalized Hermite polynomial
in a fixed direction is a contraction into $L^2$ of the
complement, so its projections and finite quadratic tests pass
as well. Polynomial tests on the complement pass by finite-coordinate
approximation and fixed-degree moment bounds. For nonnegative
series take finite partial sums. This gives the non-strict
comparison and passes (ii) from finite dimensions. To prove rigidity
one must first pass the analytic lower bounds to the limit,
\emph{then} impose $\mathcal E_r(f)=0$. Conditional approximations
may have positive deficit. Any resulting scalar restriction on
the fixed data holds also for the approximations and can thus
be used in the next estimate.

\subparagraph*{Four labels.}
The tetrahedral matrix $V$ there satisfies $V^\top V=I_3$,
$VV^\top=P$. Thus taking $V^\top$ of our active coordinates
changes their representation to the three coordinates of Section~\ref{sec:N4}.
The sum $\tr B$ of the singular values of $L$, as well as $\alpha$
and $D$, is the same in both conventions. Indeed the four-label centroid matrix there
is $L^\top V$, with the nonzero singular values of $L$,
and the regular centroid in that frame is $\alpha I_3$.
For $0<s\le 1/3$, the main theorem of Section~\ref{sec:N4} gives
\[
 G_s\colonequals\mathcal E_s(f)-(1-ns)^2\zeta/s\ge \min\left(\frac{D^2}{20000\alpha^2},\frac1{250000}\right).
\]
At $s=r$ this proves (i), also on the countable product. Vanishing $D$ forces the
maximizer at almost every input.

For $D\le .0097$, retain operator choice zero in the comparison
of omitted degrees in Section~\ref{sec:N4}. The sum of edge pairings is
$\Lambda_s(f,U)$ by the transfer formula there. The vector $j$
of edge first moments has nonnegative entries of sum
$D/(\sqrt2\alpha)$. The scalar charge matrices are affine
interpolations of finitely many fixed matrices, hence their
operator norms are bounded by a common finite $K_0$. Choice zero
uses $\kappa_e\le .88$ throughout. With $\tau=.0055/.7$,
the bound for the noise term $\mathcal A_s$ in Section~\ref{sec:N4} gives
\[
 G_s\ \ge\
 2(1-.88-\tau)\Lambda_s(f,U)-K_0D^2/(2\alpha^2).
\]
Since $D\le3\alpha^2$, the main theorem bounds $D^2\le K_1 G_s$
with $K_1=\max(20000\alpha^2,250000(3\alpha^2)^2)$.
Absorbing the quadratic term yields $G_s\ge c_4\Lambda_s(f,U)$
for a constant $c_4>0$. This proves (ii) at $s=r$.

\subparagraph*{Local remainder for five through fifteen labels.}
Section~\ref{sec:NL} has $\mathcal G_1=\mathcal E_r$, so its small-loss estimate gives (ii) with $c_0=2\cdot10^{-6}$
and the corresponding radius $D_0$. For the width bounds use Part VI of Section~\ref{sec:B}.

\subparagraph*{Five through seven labels.}
For five labels, Section~\ref{at:F:1} bounds
$4(S_{-r}(f)-S_{-r}(C))$ below using Hermite energies and a mass
penalty. Its odd-energy estimate passes by noise contraction, and
the zonal tests, separate prices and spherical maximum use only
the padded four-space. The scalar verification at $\varepsilon=0$
gives $D<.01654$. For six labels $S_{-r}(C)<1-.89153415$ by
the endpoint enclosure. Hence the relaxed hypothesis of Section~\ref{at:F67:6} holds eventually for $f^{(j)}$ and gives $D<.01270$.

For seven labels Section~\ref{at:F67:7} uses conditional projections
as above and a change of score, centered tilt and quadratic tests
in the padded six-space. The signed objective bounds give the
global restrictions as detailed for the larger cases below. Once
the nonzero centroid norm is established, write
\[
 T_f=\left\|\,n LL^\top/\|L\|_F^2-P\,\right\|_F^2 .
\]
The verified $T_f<.58$ and the trace bound give $N<.1067<.10735$.

In these three ranges Sections~\ref{at:F5:2}--\ref{at:F5:6} and Sections~\ref{at:F67:2}--\ref{at:F67:5}
exclude $D\ge D_0$ (using $D_0=.001300$ at
five). Indeed the edge transfer $C_i f_j-C_j f_i$ commutes with
conditional expectation and the score tests use the polar
coordinates. The first three energies of $f-C_U$, including the
first-degree term retained in the cubic estimate, pass by projection.
The fourth-moment calculation at seven uses only the traceless
part of $B$. Thus the support and strip tests apply to the
limiting inequalities. Below $D_0$, (ii) and \eqref{NC:mass} force
$f=C_U$ almost surely.

\subparagraph*{Eight through fifteen labels.}
In Sections~\ref{at:E:2}--\ref{at:E:3}, the three conditional projections
along each centroid direction pass as above. The triangle bound
is fiberwise for $0\le f_i\le1$. The axial and radial tests pair
with fixed score functions and the quadratic corrections use
these same projections. The initial odd-energy estimate passes by
noise contraction. Stochastic comparison, tilted integrals,
widths and price optimizations concern the fixed Gaussian scores.
The same reasoning applies to Section~\ref{at:F67:7}, Sections~\ref{at:F8:2}--\ref{at:F8:3},
and Section~\ref{at:F9:2}. Thus the signed entry and length tests give
the accompanying mass and length bounds and the following strict
upper bounds on $T_f$ for $k=8,\ldots,15$ respectively,
\[
 .40,\quad .46,\quad .37,\quad .345,\quad .35,\quad
 .35,\quad .40,\quad .40 .
\]

In Section~\ref{sec:B} the localization returns removed transfers to the winner
using only cutoffs on the extreme scores, squared norm and pair
sum. It has exactly the form $g=M(X)f$ above, so the polar
bounds and the score pairing $n^3\la f-g,T_{-r} C_U\ra$
are preserved together. In Sections~\ref{at:E:4}--\ref{at:E:7}, the weighted cubic,
transfer and exceptional-set tests use the original frame, while
the quadratic residual and slope tests use the centroid directions
of $g$. Both frames are fixed. Mixed noise terms pass by contraction,
and randomized finite prices by integration over their fixed law.

For $k=8,9$ use Section~\ref{at:F8:4} and Section~\ref{at:F9:3}, including
their versions of these transfer and slope estimates. The scalar
test gives $T_g<.022$, and the final trace bounds are
$D_f<.000227942,.000152375$ respectively. These are within the radii
of Section~\ref{sec:NL}, so (ii) gives rigidity as above. For $10\le k\le15$ use Sections~\ref{at:E:8} and \ref{at:E:9}.
The local scalar exclusions there force $T_g=0$, zero exceptional
score loss, uniform masses of $g$ and zero loss in the polar
winner score. This forces $g=C_U$ and $f=g$ off the ties.
All these last implications use inequalities in the fixed data
or almost sure positivity of a nontrivial score difference.
This establishes (i) in every stated case and finishes the
application of the theorem.

\subsubsection{A single bound from zero to beyond the endpoint}\label{at:NC:6}

\begin{proposition}
Assume the inputs of Theorem~\ref{NC:thm} and the accompanying
interior estimates. There exist $\varepsilon>0$ and $c>0$ such
that for every $4\le k\le15$, every assignment on finitely or
countably many Gaussian coordinates and every $0\le x\le1+\varepsilon$,
\[
 S_{-x/n}(f)-S_{-x/n}(C)\ge (1-x)^2\zeta+c x a^2 .
\]
\end{proposition}
\begin{proof}
For finite dimensions observe first that $\zeta\le 2a^2$, since
$\|f-C_U\|\le\sqrt2\,m$ pointwise and $C_U$ has uniform masses.
Theorem~\ref{NC:thm} gives a lower bound $(b_k^2/n)x a^2$ on the
stability difference for $x$ near one. Choosing $\varepsilon$
small ensures that on $[1-\varepsilon,1+\varepsilon]$ we have
$2(1-x)^2\le(b_k^2/(2n))x$ and the theorem applies, simultaneously
for all twelve choices of $k$.

For $0\le x\le1-\varepsilon$ and $5\le k\le15$ use
Section~\ref{sec:NG}, which gives the mass term
plus $10^{-20}x(1-x)a^2$. For $k=4$ and $0<x\le1$ set $s=x/3$.
When $D>.0097$ the displayed lower bound for $G_s$ from Section~\ref{sec:N4}
is bounded away from zero, and $a\le1$. Otherwise use the
bound $G_s\ge c_4\Lambda_s(f,U)$ above. Apply \eqref{NC:mass} uniformly down to zero.
In either case
$sG_s$ is bounded below by a fixed positive constant times
$x a^2$. At $x=0$ the difference equals $\zeta$. Taking a
common positive minimum proves the assertion. Finally the
conditional expectations in Section~\ref{NC:inputs} preserve $a$
and $\zeta$ exactly and give convergence of each stability,
which proves the countable version.
\end{proof}

\clearpage
\section{Three labels and the balanced positive comparison}\label{sec:topic:C3}
\subsection{Three labels at both signs of correlation}\label{sec:C3}

\noindent
We first prove the sector comparison, then use translations to obtain
dimension-free stability. For the negative bilinear problem, tests
on finitely many coordinates allow us to identify limiting pairs even
in growing dimension.

\begin{theorem}\label{C3:thm}
Let $0<\rho\le4/5$ and let $X,Y$ be jointly standard Gaussian
vectors in $\R^d$ with $\E XY^\top=\rho I$. Let $f_i\ge0$ be
measurable with $\sum_{i=1}^3 f_i=1$ and $\E f_i(X)=1/3$.
Write $C$ for the indicator vector of three planar sectors of angle
$2\pi/3$ with common vertex at zero, evaluated on the first two coordinates
after adding unused coordinates if needed. Then
\[
 S_\rho(f)\colonequals\sum_{i=1}^3\E f_i(X)f_i(Y)\le S_\rho(C).
\]
Equality holds only for the sectors up to orthogonal changes of
coordinates, relabelling and null sets.
\end{theorem}
The circular reduction of Heilman and Tarter \cite{HT} and Heilman
\cite{H0,H} gives the comparison to $2/5$ in \cite{H}.
Mergen \cite{M} reports it through $29/50$ and identifies a barrier
near $.5858$ for symmetric quadratic estimates on concentric arcs.
We combine sharp angular coefficients from Hermite interpolation
with the variation of first Fourier coefficients across circles.

In fixed dimension a maximizer exists by weak compactness in $L^2$
and compactness of the noise operator by its Hermite expansion.
All eigenvalues are positive, so strict convexity forces indicators.
Indeed, where two fractions are bounded away from zero on a set
of positive mass, they admit opposite perturbations by a small
nonzero mean-zero function in either sign. Every maximizer thus
reduces to two dimensions after rotation by
\cite[Theorem 1.9]{HT} or Lemma~\ref{C3:penalty} below.

\subsubsection{A joint estimate on the circle}\label{at:C3:1}
Write $c=1/3$, $K_t(z)=\exp(t\cos(2\pi z))$ and for
$0\le x\le1$ set
\[
 H_t(x)=2\int_0^x (x-z)K_t(z)\,dz .
\]
We use the unnormalized angular kernel, with the uniform measure
on the circle parametrized by $\R/\mathbb Z$. Two arcs of lengths
$p,q$ and the same center have joint integral against $K_t(x-y)$
equal to
\[
 H_t((p+q)/2)-H_t(|p-q|/2).
\]
This follows by integration, or by taking a second primitive of the
even periodic kernel. By the circular rearrangement inequality
\cite{BT}, this bounds the integral from above for arbitrary
measurable sets of these lengths whenever $t>0$.

\begin{lemma}\label{C3:arc}
Suppress $t>0$ from the notation. Set
\[
 a=12H(1/2)-18H(c),\qquad b=4H(1/2).
\]
For $m_i\ge0$, $\sum_{i=1}^3m_i=1$, and $|d_i|\le1/2$,
\[
 \sum_i\big[H(m_i)-H(|d_i|)\big]-3H(c)
 \le a\sum_i(m_i-c)^2-b\sum_i d_i^2.
\]
Both coefficients are sharp in this form even when $m+d$ and
$m-d$ are probability vectors.
\end{lemma}

\begin{proof}
Since $K$ decreases on $[0,1/2]$, the representation
$H(z)/z^2=2\int_0^1 (1-x)K(zx)\,dx$ proves the bound involving
$d$. For $m$, set $F(x)=H(x)-a x^2$. We prove
$\sum F(m_i)\le 3F(c)$. The values at $(0,1/2,1/2)$ and
$(c,c,c)$ are equal by choice of $a$.
At $(1,0,0)$ the claimed inequality amounts to
$8H(1/2)-9H(c)\ge H(1)$.
Indeed $H(1)=2\int_0^{1/2} K(z)\,dz$ by symmetry, and the
difference is the integral against $2K(z)$ of the function
equal to $z$ on $[0,c]$ and $3-8z$ on $[c,1/2]$.
This has mean zero and changes sign from positive to negative.

On the boundary it suffices to maximize $F(x)+F(1-x)$ for
$x\in[0,1/2]$. This function has negative third derivative in
the interior and zero first derivative at $1/2$, so its maximum
is at an endpoint. Indeed its first derivative is concave and
cannot change sign from positive to negative before that zero.
At an interior maximum of $\sum F(m_i)$, all $F'(m_i)$ agree,
and at least two $F''(m_i)$ are nonpositive by second variation
in pairwise difference directions. Since $F''=2(K-a)$, the set
on which $F''\le0$ is an interval if nonempty, and $F'$ is strictly
decreasing on it if it has positive length. Thus two coordinates
coincide.

It remains to bound $g(x)=F(x)+2F((1-x)/2)$. We have
$g(0)=g(c)$, $g'(c)=0$ and
\[
 g'''(x)=\pi t\sin(\pi x)e^{-t\cos(\pi x)}
 \big[1-8\cos(\pi x)e^{t(\cos(2\pi x)+\cos(\pi x))}\big].
\]
The bracket is negative up to $c$, increases strictly from a
negative to a positive value on $[c,1/2]$, and is positive thereafter.
On $[0,c]$ quadratic Hermite interpolation at zero and at the
double node $c$ gives $g(x)\le g(c)$ since the error has sign
$-x(x-c)^2$. Also $g''(c)<0$, since otherwise $g''$ would be
positive on $(0,c)$, contradicting $g(0)=g(c)$ and $g'(c)=0$.
After $c$, the second derivative first decreases then increases,
so the maximum on $[c,1]$ is at an endpoint. This proves the
claimed inequality. For sharpness, use $m=(0,1/2,1/2)$, first
with $d=0$ and then with $d=(0,1/2,-1/2)$.
\end{proof}

\paragraph{A quantitative one-circle estimate}\label{at:C3:1.1}
Write $\bar c=(c,c,c)$ and define
\[
 \Delta_t(p)=a\|p-\bar c\|^2+3H_t(c)-\sum_i H_t(p_i).
\]
To use the full dependence of this nonnegative deficit on $p$,
sort its coordinates and write
\begin{equation}\label{C3:eq:triangle}
 u=p-\bar c=R(-1/3,1/6-v/2,1/6+v/2),\qquad 0\le R,v\le1.
\end{equation}
Use the expansion
$K_t(z)=e^{-t}\sum_{j\ge0}t^j(1+\cos(2\pi z))^j/j!$.
For a single kernel $K=(1+\cos(2\pi z))^j$ with $j\ge1$,
write $H,a$ for its corresponding integral and coefficient,
and put
\[
 L_j(y)=\tfrac32a(y-c)^2+3H(c)-H(y)-2H((1-y)/2).
\]
Lemma~\ref{C3:arc} and its proof apply to every such kernel.
Indeed the sign of $g'''$ in that proof is now the sign of
\[
 1-8\cos(\pi y)
 \left(\frac{1+\cos(2\pi y)}{1-\cos(\pi y)}\right)^{j-1}
 \quad (0<y<1),
\]
using the value one for the power when $j=1$. This still changes
sign exactly once, from negative to positive, between $c$ and $1/2$.

At fixed $R$, the deficit for this kernel is concave in $v^2$.
Indeed, ordering $p=(x,y-r,y+r)$, we have
$x=(1-R)/3$, $y=(1-x)/2$, and $r=Rv/2$. Then
$H(y-r)+H(y+r)$ is convex in $r^2$. Its second derivative in $r$
is $2[K(y-r)+K(y+r)]$, increasing in $r$. If $y+r\ge1/2$ this
follows by monotonicity on each side of $1/2$.
Otherwise $y-r\ge1/4$ since $r\le\min(x/2,(1-3x)/2)$,
and $K$ is convex on $[1/4,1/2]$.
Its first derivative in $r$ divided by $r$ is therefore increasing,
as needed. Consequently the deficit is at least
\[
 (1-v^2)L_j((1-R)/3)+v^2 L_j((1+2R)/3).
\]

Define continuous functions on $[0,1]$ by
\[
 P_j(R)=6L_j((1-R)/3)/R^2,\qquad
 Q_j(R)=6L_j((1+2R)/3)/R^2
\]
with respective limits $a-2^{-j}$ and $4(a-2^{-j})$ at zero.
On any interval $[A,B]\subset[0,1]$,
\[
 P_j(R)\ge P_j(B),\qquad
 Q_j(R)\ge\min\{Q_j(A),Q_j(B)\}.
\]
In fact $L_j(c)=L_j'(c)=0$ and $L_j'''=-g'''$.
Thus $P_j$ decreases by the integral Taylor formula, since
$L_j'''(y)>0$ for $0<y<c$.
For $y>c$, the numerator $(y-c)L_j'-2L_j$ in the derivative of
$L_j(y)/(y-c)^2$ and its first derivative vanish at $c$.
Its second derivative $(y-c)L_j'''(y)$ changes sign from positive
to negative once. The quotient can therefore only increase and
then decrease. This proves the two bounds.

Use as radial strips $[0,1/16]$ and the eight equal subdivisions
of each $[2^{-h-1},2^{-h}]$, $h=0,1,2,3$. On a strip $[A,B]$,
put
\[
 \alpha_j=P_j(B),\qquad \beta_j=\min\{Q_j(A),Q_j(B)\},\qquad
 X(p)=R^2(1-v^2)/6,\qquad Y(p)=R^2v^2/6 .
\]
The constant kernel contributes zero to the deficit. Dropping all
terms beyond degree 124 gives
\begin{equation}\label{C3:eq:angular}
 \Delta_t(p)\ge
   \sum_{j=1}^{124}e^{-t}\frac{t^j}{j!}
       (\alpha_j X(p)+\beta_j Y(p)).
\end{equation}
The code in \texttt{angular.py} computes each $H$ using the Fourier
coefficients $2^{-j}\binom{2j}{j+k}$ for $-j\le k\le j$ and
the cosine integrals below. It sets $P_j(1)=0$, which holds by
the choice of $a$.

\subsubsection{The radial form and the first harmonic}\label{at:C3:2}
Let $I_j(t)$ be the Fourier coefficient of the angular kernel at
frequency $j$. For $j\ge0$ we have
\[
 I_j(t)=\sum_{n\ge0}\frac{(t/2)^{2n+j}}{n!(n+j)!}.
\]
For $j\ge1$ put $\varphi_j(x)=\sin(\pi j x)/(\pi j)$ and
write $\varphi=\varphi_1$. These are the coefficients of a centered
arc of length $x$. Apply them coordinatewise to vectors.
The joint integral for aligned arcs with length vectors $p,q$
is
\[
 I_0(t)\,p\cdot q+2\sum_{j\ge1} I_j(t)\,
                       \varphi_j(p)\cdot\varphi_j(q).
\]
Using $2u\cdot v=\|u\|^2+\|v\|^2-\|u-v\|^2$ in the sum expresses it
in terms of the two diagonal integrals and a loss. Subtract the
sectors' value $3H_t(c)$ and retain just the first harmonic of the
loss. The result is bounded above by
\begin{align*}
 & I_0(t)(p-\bar c)\cdot(q-\bar c)
 -\tfrac12 D(t)\left(\|p-\bar c\|^2+\|q-\bar c\|^2\right)\\
 &\qquad
 -\tfrac12\left(\Delta_t(p)+\Delta_t(q)\right)
 - I_1(t)\|\varphi(p)-\varphi(q)\|^2,\qquad D(t)=I_0(t)-a .
\end{align*}

Set $\sigma=\sqrt{1-\rho^2}$ and let $z,z'$ be the two Gaussian
radii multiplied by $\sqrt\rho/\sigma$. In polar coordinates the
joint distribution is
\[
 \sigma^2 K_{zz'}(\theta-\psi)\,d\theta\,d\psi\,d\mu(z)\,d\mu(z'),
 \qquad d\mu(z)=(z/\rho)e^{-z^2/(2\rho)}dz.
\]
Let $p_i(z)$ denote the angular length of cell $i$ at this radius
and put $u=p-\bar c$. With $h(z)=e^{\rho z^2/2}$, balance gives
$\int h u\,d\mu=0$. Define
\[
 d_\rho(z)=\int D(zz')d\mu(z'),\qquad
 \mathcal R=\iint \left(\Delta_{zz'}(p(z))+
 I_1(zz')\|\varphi(p(z))-\varphi(p(z'))\|^2\right)d\mu(z)d\mu(z').
\]
By circular rearrangement and the last angular estimate,
\begin{equation}\label{C3:eq:R}
 \frac{S_\rho(f)-S_\rho(C)}{\sigma^2}
 \le \iint I_0(zz')u(z)\cdot u(z')d\mu(z)d\mu(z')
       -\int d_\rho\|u\|^2d\mu-\mathcal R .
\end{equation}
The series and integrals for bounded inputs are justified by
domination by a constant times $e^{zz'}$, integrable since
$\rho<1$.

\subsubsection{A majorant for the inverse radial weight}\label{at:C3:3}
In the expansion $D(t)=\sum d_jt^j/j!$, the coefficients $d_j$ are
moments of $\cos(2\pi z)$ against the signed density $2\beta_0(z)$ on $[0,1/2]$,
where $\beta_0(z)=1-6z$ up to $c$ and $12z-5$ thereafter.
Here $d_0=0$ and $0<d_j\le1$ for positive $j$. Indeed pair $z$ with
$1/2-z$ on $[0,1/4]$. The paired sum of $\beta_0$ is
$2-18z$ up to $1/6$ and $-1$ thereafter, with integral zero.
The paired difference is $6z$ up to $1/6$, then $3-12z$.
These sign properties imply the claims for even and odd powers
respectively. In particular $d_1=3/(2\pi^2)$.
Define
\[
 M_j=2^{j/2}\Gamma(1+j/2),\qquad
 d(y)=\sum_{j\ge1}\frac{d_j M_j}{j!}y^j .
\]
Then $d_\rho(z)=d(\sqrt\rho z)$. We use a majorant
$P(y)=\sum_{(q,l,m)}(l+my)e^{-qy^2}$, with triples
\[
\begin{array}{r|rr}
 q&l&m\\\hline
 0&.905&1\\
 .0125&1.437233&-.146713\\
 .035&.296833&-.230959\\
 .1&1.457754&-.619603\\
 .26&1.948673&-1.470905\\
 .65&.563039&-1.783089\\
 1.6&-.481106&-1.407525\\
 4&-.683784&-.283642\\
 10&-.188673&.291740
\end{array}
\]
We verify
\begin{equation}\label{C3:eq:profile}
 \frac{y e^{y^2/2}}{d(y)}\le P(y)\le y+6\qquad(y>0).
\end{equation}

\subparagraph*{Compact interval.}
Replace $d(y)/y$ by its lower sum $V(y)$ through $j=240$.
The coefficients follow by expanding cosine powers into complex
exponentials. For frequency $h>0$ the cosine moment
$2\int_0^v(v-z)\cos(2\pi h z)dz$ equals
$(1-\cos(2\pi h v))/(2\pi^2h^2)$, with value $v^2$ for $h=0$.

On $[0,9.5]$ take intervals of length $1/32$ and subdivide by
bisection. With $a$ the midpoint of an interval $J$, enclose the
logarithm of $V(y)P(y)e^{-y^2/2}$ by
\[
 \log(V(a)P(a)e^{-a^2/2})
 +(J-a)\big(V'(J)/V(J)+P'(J)/P(J)-J\big).
\]
The check requires a positive lower bound, finite quotients
and $P(J)<J+6$. It uses 1831 terminal intervals in \texttt{spec.py}
with Arb real balls at 168 bits.

\subparagraph*{Tail.}
For independent standard normals $G_1,G_2$ let
$\Theta\in[0,\pi]$ be the unsigned angle between $(y+G_1,G_2)$ and
the positive first axis. Polar integration gives
\[
 d(y)e^{-y^2/2}=\E\beta_0(\Theta/(2\pi))
 \ge 1-\frac{3}{\pi}\E\Theta .
\]
The chance that a uniformly oriented line through zero separates
two vectors is their angle divided by $\pi$. Conditioning instead on
that line, and writing $\Phi,\phi$ for the normal cdf and density,
\[
 \E\Theta=2\int_0^{\pi/2}\Phi(-y\sin s)\,ds
 \le\frac{2\phi(0)}{y}\left(1+\frac{2}{3y^2}\right)
                      +\pi\Phi(-.6y).
\]
Indeed put $v=\sin s$ up to $v=.6$, use
$(1-v^2)^{-1/2}\le1+v^2$ there and integrate the upper bound to
infinity. By $\Phi(-t)\le\phi(t)/t$ the right side times
$3y/\pi$ is at most $.7692$ for $y\ge9.5$. Hence it suffices to
check $.7692/(1-.7692/y)\le P(y)-y\le6$. On intervals of length $1/128$
up to 14 the code first cancels the unit linear term in $P(y)-y$.
The lower bound then has slack greater than $.00049$. On $[14,\infty)$ each term with
$q>0$ decreases in absolute value since $l+my$ and $m$ have the same
sign and $2qy|l+my|>|m|$ at 14. Their total absolute value there is
below $.07$, which suffices.

\subsubsection{The mass constraint and the Gram matrix}\label{at:C3:4}
For $0<\rho\le1/20$ we can drop $\mathcal R$ and use just
$d_\rho(z)\ge d_1M_1\sqrt\rho z$. For one coordinate of $u$ put
$x=z/\sqrt\rho$, so $d\mu=xe^{-x^2/2}dx$.
For the constant term in $I_0$ use
$\int u\,d\mu=\int(1-h)u\,d\mu$. Since $h-1\le\rho^2 x^2h/2$,
weighted Cauchy--Schwarz gives the coefficient
$3\rho^3/[4d_1(1-2\rho^2)^{5/2}]\le\rho^3/d_1$
times $\int d_\rho u^2 d\mu$.
For degrees $j\ge2$ use the same Cauchy--Schwarz inequality with
$M_{2j-1}\le2^j j! M_1$ and the bound $1/(2j!)$ for the coefficient
of $t^j$ in $I_0(t)$. The total coefficient is at most
$(\rho^3+2\rho/(1-2\rho))/d_1<1$.

For $\rho\ge1/20$ set
\[
 \omega(z)=\sqrt\rho z h(z)/P(\sqrt\rho z)\le d_\rho(z),
 \quad d\lambda=d\mu/\omega,\quad w_j=1/(2^j j!).
\]
For each coordinate $\omega u_i\perp h$ in $L^2(\lambda)$.
Let $T$ have as columns $w_jz^{2j}$ projected onto $h^\perp$,
$0\le j\le N$. The double integral in \eqref{C3:eq:R} through
degree $2N$ equals $\sum_i\|T^*(\omega u_i)\|^2$.

Put $q=1+\rho^2$, $\zeta=2\rho/q$ and $n=2N+2$. The remaining
terms have operator norm at most
\[
 \epsilon=\frac{6}{5\sqrt n}\frac{\zeta^n}{q(1-\zeta)}
   \left(1+\frac{5\sqrt q}{\rho\sqrt{2n}}\right).
\]
Indeed for degrees $j\ge n$ the cosine moments of $I_0$ are zero for
odd $j$ and at most $1/\sqrt n$ for even $j$, by induction for
$2^{-j}\binom{j}{j/2}$. Apply Cauchy--Schwarz to each term,
bounding the tail by
$\sum_{j\ge n}(j!\sqrt n)^{-1}\int z^{2j}d\lambda$.
With $J_j(q)=\int_0^\infty x^j e^{-q x^2/2}dx$,
substitute $z=\sqrt\rho x$ and use $P(\rho x)\le\rho x+6$.
Now $J_{2j+1}(q)=2^j j!/q^{j+1}$ and
$J_{2j}(q)\le\sqrt{J_{2j-1}(q)J_{2j+1}(q)}$.
Summing the resulting geometric bound proves the stated estimate.

Write $R_j,S_j,U$ for the moments of $z^{2j},z^{2j}h,h^2$
against $\lambda$. They are $E_j(1),E_j(0),E_0(-1)$ with
\[
 E_j(a)=\rho^{-3/2}\sum_{(q,l,m)}
 \big[l J_{2j}(t_q)+m\sqrt\rho J_{2j+1}(t_q)\big],
 \qquad t_q=1/\rho+(2q+a)\rho .
\]
Then $G=T^*T$ has entries
$G_{ij}=w_iw_j(R_{i+j}-S_iS_j/U)$. The code uses
$J_0(t)=\sqrt{\pi/(2t)}$, $J_1(t)=1/t$ and
$tJ_j(t)=(j-1)J_{j-2}(t)$.
On a correlation interval $[l,r]$ of midpoint $a$, let $G_0=G(a)$
and $\nu=(r-l)\sup\|G'\|_{\mathrm{HS}}/2$, using upper bounds
throughout. The derivative is evaluated by interval arithmetic
using $J_j'(t)=-(j+1)J_j(t)/(2t)$. Thus $\|G-G_0\|\le\nu$.

For $1/20\le\rho\le23/50$, \texttt{sm2.py} uses $N=23$ and
checks $\|G_0^2\|_{\mathrm{HS}}^{1/2}+\nu+\epsilon<1$ by bisection.
The numbers of final intervals on the successive ranges with endpoints
$.05,.1,.2,.3,.4,.44,.46$ are $40,33,16,16,8,6$. Hence
\eqref{C3:eq:R} is strictly negative for nonzero $u$.

\subsubsection{Isolating one radial mode}\label{at:C3:5}
For both remaining ranges put $y=\sqrt\rho z$ and use
\[
\begin{array}{c|rcc}
 \rho&N&\chi(y)&\kappa\\\hline
 [23/50,3/4]&120&1&.65\\
 {[3/4,4/5]}&168&1+.8e^{-.16y^2}&.69
\end{array}
\]
Only in the finite Gram estimate replace $P$ by $P\chi$, still
a sum of the same form. Thus in $T,G$ and their moments use
$d\lambda_\chi=\chi\,d\lambda$ and $\omega_\chi=\omega/\chi$,
so $\omega_\chi u_i\perp h$ as before. Keep $\omega$ for the
diagonal bound and the tail $\epsilon$. We seek a real unit $V$
and $0<\tau<\Lambda$ with
\[
 G\preceq\tau I+(\Lambda-\tau)VV^\top,\qquad
 \delta=1-\tau-\epsilon>0 .
\]
Take the midpoints of the components of $G_0^{16}e_0$ and normalize
this vector to obtain $V$, with $e_0$ the first coordinate vector.
For
\[
 \alpha=V^\top G_0V,\quad Q=G_0-\alpha VV^\top,\quad
 s=\|QV\|,\quad \Lambda=\alpha+\nu+s,\quad
 \tau=\|Q^4\|_{\mathrm{HS}}^{1/4}+\nu+s,
\]
the estimate follows by splitting along $V$ and its orthogonal
complement. The off-diagonal block and its transpose together have
norm $s$. The code rounds the spectral bounds upwards before use.

Set $\eta=1-\tau/\Lambda$. The matrix majorant above is
$\tau(I-\eta VV^\top)^{-1}$, giving
$\|T(I-\eta VV^\top)^{1/2}\|^2\le\tau$ and hence
$TT^*\preceq\tau I+\eta(TV)(TV)^*$. Put
\[
 b_*(\rho)=\sum_j V_j w_j S_j/U,\qquad
 H_0=b_*(a)-\kappa\sqrt{\alpha/U(a)},\qquad
 g(z)=\sum_{j=0}^N V_j w_j z^{2j}-H_0 h(z).
\]
The shift by $H_0h$ is free by orthogonality. The spectral
remainder costs at most $\tau\int\omega_\chi\|u\|^2d\mu$, so
\eqref{C3:eq:R} is bounded above by
\[
 \eta\left\|\int g u\,d\mu\right\|^2
 -\int d_\chi(z)\|u\|^2\,d\mu -\mathcal R,\qquad
 d_\chi(z)=[\delta+\tau(1-1/\chi(y))]\omega(z).
\]
Put $Z=(\eta/\delta)\int g u\,d\mu$. For nonzero $u$, $Z=0$
gives strict negativity. Otherwise let $w=1/\|Z\|$, $e=Z/\|Z\|$,
so $e\cdot\1=0$.

Use the first row through Section~\ref{at:C3:7}. Then $d_\chi=\delta\omega$.
With $F=g/\omega$, completing a square gives
\begin{equation}\label{C3:eq:dual}
 C_*\|Z\|^2-\delta\int\omega\|u-F Z\|^2\,d\mu
 -\mathcal R,\qquad
 C_*=\delta\int g^2\,d\lambda-\frac{\delta^2}{\eta}.
\end{equation}
We therefore need
\begin{equation}\label{C3:eq:goal}
 \delta\int\omega\|w u-F e\|^2\,d\mu +w^2\mathcal R > C_* .
\end{equation}

By orthogonality $\int g^2\,d\lambda\le
\alpha+\nu+U(\rho)(b_*(\rho)-H_0)^2$. Enclose $U,b_*$ by
their midpoint values and interval first derivatives.

\subsubsection{Reduction to finitely many one-circle tests}\label{at:C3:6}
For a positive integer $M$ take $8M$ intervals $I_i=[z_{i+1},z_i]$
with $z_i=6e^{-i/M}$, indexed from zero. Drop the nonnegative
penalties outside the retained intervals and use
$\mu\ge(l/r)\mu_l$ where $\mu_l$ denotes the radial probability at
correlation $l$. Write $m_i$ for a lower bound on
$(l/r)\mu_l(I_i)$, obtained by rounding down
\[
 (l/r)\left(e^{-z_{i+1}^2/(2l)}-e^{-z_i^2/(2l)}\right).
\]
Let $\E_i$ indicate expectation for $\mu_l$ conditioned on $I_i$.
On $I_i$ take $d_i^*\le\inf\omega$, and bound $|F-F_i|\le h_i$.
In \texttt{make.py} the expression
$e^{-\rho z^2/2}\sum V_jw_j z^{2j}$ is enclosed by the value at a
center and interval first partial derivatives. We use the same
method for $P(\sqrt\rho z)$ as a function of its argument and
then interval arithmetic for the quotient. Take the midpoint of the
enclosure for $F$, rounded down at scale $2^{24}$, for $F_i$.
With $\xi=.01$ choose $D_i\le (1-\xi)\delta m_i d_i^*$ and define
\[
 C=C_*+\sum_i \delta m_i d_i^*\, h_i^2(1-\xi)/\xi .
\]
Young's inequality bounds the first term in \eqref{C3:eq:goal} below
by $\sum_i D_i\E_i\|wu-F_i e\|^2 -(C-C_*)$.

At indices $i,j$ take $t_-=z_{i+1}z_{j+1}$ and $t_+=z_i z_j$.
For each radial strip of \eqref{C3:eq:angular} use
\[
 J_{ij,n}=\min_{t\in\{t_-,t_+\}} e^{-t}(2t)^n/n!,
 \qquad W_{ij}=m_i m_j I_1(t_-),
\]
\[
 K_i=m_i\sum_j m_j\sum_{n=1}^{124}J_{ij,n}\alpha_n/2^n,
 \qquad
 T_i=m_i\sum_j m_j\sum_{n=1}^{124}J_{ij,n}\beta_n/2^n,
\]
with downward rounding of the nonnegative kernels. The endpoint
minimum suffices by log-concavity, and $I_1$ increases. For $I_1$
use only the first 56 terms. Define the piecewise function
$U_i(p)=K_iX(p)+T_iY(p)$ on each strip, choosing the smaller
bound at shared endpoints. By \eqref{C3:eq:angular} it now suffices
to prove
\begin{align}
 &\sum_i \E_i\big[D_i\|w u-F_i e\|^2+w^2U_i(p)\big]\notag\\
 &\quad+\sum_{i,j} W_{ij}\E_i\E_j
        \|w\varphi(p)-w\varphi(p')\|^2 > C
 \label{C3:eq:discrete}
\end{align}
where $p,p'$ use independent radii in their respective intervals.

\paragraph{A tangent to the first harmonic}\label{at:C3:6.1}
Fix $w$. Choose any two real sequences $a_i,b_i$ and write
$Y_i=a_i e+b_i\1/\sqrt3$,
\[
 q_i=\sum_j W_{ij}(a_i-a_j),\qquad
 r_i=\sum_j W_{ij}(b_i-b_j).
\]
Apply $\|v\|^2\ge 2v\cdot(Y_i-Y_j)-\|Y_i-Y_j\|^2$ to the
last sum in \eqref{C3:eq:discrete}. The resulting lower bound is
\[
 4w\sum_i\E_i\big[q_i e\cdot V(p)-r_i m(p)\big]
 -2\sum_i(a_iq_i+b_i r_i),
\]
where $V(p)$ is the projection of $\varphi(p)$ onto $\1^\perp$
and $m(p)=(3\varphi(c)-\sum_j\varphi(p_j))/\sqrt3\ge0$.
Here the constant term of $m$ is allowed because $\sum_i r_i=0$.

Put $E_i=D_i F_i$ and
$G_* = \sum_i D_i F_i^2 - C$. Expand the first squared norm in
\eqref{C3:eq:discrete}. Maximizing the part linear in $e$ separately
at each radius gives the following sufficient scalar test,
valid uniformly for all directions
\begin{equation}\label{C3:eq:gain}
 \sum_i \sup_{p\in\Delta_3} \big[A_i(p) w^2 + 2 B_i(p) w\big]
 < G_*-2\sum_i(a_iq_i+b_i r_i),
\end{equation}
where $\Delta_3$ is the triangle of probability vectors, $u=p-\bar c$,
and
\begin{align*}
 A_i(p)&=-D_i\|u\|^2-U_i(p),\\
 B_i(p)&=\|E_i u-2q_i V(p)\|+2r_i m(p).
\end{align*}
The maximization uses Cauchy--Schwarz on
$e\cdot(E_i u-2q_i V(p))$. The sequences are proposed numerically,
then rounded to dyadic rationals. Validity of the test does not
depend on the quality or convergence of the proposal method.

\paragraph{Covering the scale parameter}\label{at:C3:6.2}
For $0<w\le w_0=1/4$ use only the first squared term of
\eqref{C3:eq:discrete}. Since $\|u\|\le\sqrt{2/3}$, the code verifies
$\sum_i D_i (|F_i|-w_0\sqrt{2/3})_+^2>C$.
For $w\ge256$ we use a single pair of sequences and check
\eqref{C3:eq:gain} uniformly on this half-line.

In between, the program chooses increasing dyadic nodes
approximating $2^{4j/k}$, $-k/2\le j\le 2k$, for an even integer
$k$. It checks \eqref{C3:eq:gain} at each node, reducing its right
side by
\[
 H=G_*\frac{(L-1)^2}{4L},\qquad
 L=\max\frac{w_{j+1}}{w_j}.
\]
This suffices by interpolation. For fixed data $p,e$, subtract $C$
from the left side of \eqref{C3:eq:discrete} and divide by $w^2$.
As a function of $v=1/w$ the result is a quadratic with leading
coefficient $G_*>0$. On an interval between consecutive reciprocal
nodes $a<b$ the chord error is $G_*(v-a)(b-v)$. The margin
$Hv^2$ at each endpoint contributes a chord at least $Hv^2$
throughout by convexity. This dominates the error since
$(v-a)(b-v)/v^2\le(b-a)^2/(4ab)$. Thus the sequences can change
from one node to the next.

\subsubsection{Checking the triangle}\label{at:C3:7}
Use the sorted parametrization \eqref{C3:eq:triangle}. In the
orthonormal basis $(-2,1,1)/\sqrt6,(0,-1,1)/\sqrt2$ of
$\1^\perp$, the coordinates of $u$ are $x=R/\sqrt6$ and
$y=Rv/\sqrt2$. Hence $U_i=K_i x^2+(T_i-K_i)y^2/3$.

\subparagraph*{Two direction classes.}
At nodes $1/2\le w\le3.2$ we sharpen \eqref{C3:eq:gain} by keeping
the sign of $e_1e_2e_3$ fixed across all radial intervals.
For each of the two signs, the norm in $B_i$ may be replaced by
the maximum dot product of $E_i u-2q_iV(p)$ with a unit vector
in $\1^\perp$ having that weak product sign. Coordinate permutations
preserve each class. Check the inequality for each class separately.
For a vector with coordinates $(a,b)$ in the plane basis, the
product sign is the sign of $a(3b^2-a^2)$. If incompatible, the
maximum occurs at the boundary where one of the three original
coordinates vanishes. The support value there is
$\max(|b|,(\sqrt3|a|+|b|)/2)$ by the six boundary directions.
Whenever the sign test is inconclusive the full norm still gives an
upper bound. The code uses $1.73206>\sqrt3$ and
$.57736>1/\sqrt3$ to certify strict comparisons with $|a|,|b|$.

\subparagraph*{Outer rectangles.}
For each $j=0,1,2,3$, divide the radial interval
$[2^{-j-1},2^{-j}]$ into $s$ equal pieces and $[0,1]$ in the
$v$ variable into $2s$ equal pieces. Represent each point in such a
rectangle by the random corners obtained by rounding the two variables
independently to their endpoints with unchanged means.
The mean of the resulting $u'$ is $u$, and
\[
 \E\|u'-u\|^2\le \varepsilon_j=\frac{7\cdot 2^{-2j}}{96s^2}.
\]
Indeed the variance from changing $R$ at fixed $v$ is at most
$(2/3)2^{-2j}/(16s^2)$, and the conditional variance from changing
$v$ is at most $2^{-2j}/(32s^2)$.
For $A_i$ this gives an interpolation error at most
$(D_i+K_i+T_i/3)\varepsilon_j$, from the diagonal quadratic form.
There is no change of strip inside a rectangle since $s$ is
divisible by eight. Boundary points are tested with both choices.
For $B_i$ both the norm and each restricted support function are suprema of linear forms
with coefficient $e\perp\1$, $\|e\|=1$. Since
$\|e\|_\infty\le\sqrt{2/3}$ and $|\varphi''|\le\pi$,
Taylor's theorem gives error at most
$\pi(\sqrt{2/3}|q_i|+|r_i|/\sqrt3)\varepsilon_j$.
Thus on each level we check the corners using $A_i,B_i$ with
these positive errors added. The same bound works on the tail
$w\ge256$ by maximizing the resulting quadratic in $w$ for each
corner. The corrected leading coefficient is checked to be strictly
negative there.

\subparagraph*{Central triangle.}
For $R\le1/16$ put $d=\|u\|\le s_0=.817/16$ and
$K_* = \min(K_i,T_i/4)$ in that strip. Then $U_i\ge K_*d^2$
because $\|u\|^2=X(p)+4Y(p)$. Taylor's theorem gives
\[
 B_i\le (b_0+b_1 d)d,
 \qquad
 b_0=|E_i-q_i|,\quad
 b_1=\frac{\pi}{\sqrt2}|q_i|+\frac{\pi}{\sqrt3}(r_i)_+.
\]

Indeed $\varphi'(c)=1/2$ and the vector of quadratic remainders
has norm at most $\pi d^2/(2\sqrt2)$ since
$\sum u_i^4=\|u\|^4/2$ when $\sum u_i=0$.
Also $0\le m(p)\le\pi d^2/(2\sqrt3)$.
The checker therefore maximizes
\[
 \left(-D_i-K_*+2b_1/w\right)x^2+2b_0 x
 \quad\text{over }0\le x\le w s_0.
\]
On the unbounded tail it uses the upper bound
$(b_0+b_1s_0)^2/(D_i+K_*)$ instead.

\subparagraph*{Arithmetic and reproduction.}
From \path{positive/k3/} in the \hyperref[intro:code]{computational supplement},
run \texttt{sh verify.sh} with Python 3, python-flint, NumPy and
GNU C++17 on an IEEE 754 binary64 machine supporting upward rounding.
Our run used python-flint 0.9.0. The Python code uses real balls with
168 bits of precision and exact integer polynomial products.
Only the search for useful sequences $a_i,b_i$ and the choice of
dyadic scale nodes use ordinary floating point in Python. The search
groups neighboring radii, approximately minimizes the scalar test
by averaging proposed first harmonic values from the worst grid
points, and uses a linear solve to propose values on the unbounded
tail. Every proposal is rounded at scale $2^{22}$ and verified on
all radial intervals. The checker uses the actual scale nodes for
the interpolation margin.

A scale $2^j$ means that an integer represents its value divided
by $2^j$. The program rounds the radial masses down at scale $2^{56}$
and $I_1(t_-)$ down at scale $2^{48}$. It rounds
$J_{ij,n},\alpha_n/2^n,\beta_n/2^n$ down at scale $2^{42}$.
An exact integer matrix product gives the two angular kernels
at scale $2^{84}$, then rounded down at scale $2^{48}$. Products with these matrices are convolutions since the
kernel tables depend on $i+j$. The factors $D_i$ are rounded down
at scale $2^{62}$, and the $F_i$ were rounded at scale $2^{24}$
before bounding the errors $h_i$. Thus $K_i,T_i,W_{ij}$ use scale
$2^{160}$ and $q_i,r_i$ use $2^{182}$. We subtract the exact cost
$2\sum_i(a_i q_i+b_i r_i)$ and any interpolation margin from a
lower bound for $G_*$, rounding the target down at scale $2^{48}$.

For the triangle check, $D_i,K_i,T_i,E_i,q_i,r_i$ are enclosed between
adjacent values at scale $2^{52}$ and the corner values between
adjacent values at scale $2^{48}$. The coordinates of $u,V(p)$
are evaluated in the orthonormal basis
$(-2,1,1)/\sqrt6,(0,-1,1)/\sqrt2$. They are nonnegative, since
the order of $p_i$ agrees weakly with that of $\varphi(p_i)$ by
$p_i+p_j\le1$. The code bounds each absolute component of
$E_i u-2q_i V(p)$ by sign-aware interval arithmetic. It uses
upward rounding throughout the C++ comparisons, including additions
of upper bounds for negative quantities. It checks rounding mode,
input sizes and finiteness. In the interpolation errors, $2.566$,
$1.814$ and $2.222$ bound $\pi\sqrt{2/3}$, $\pi/\sqrt3$ and
$\pi/\sqrt2$ respectively.

The table gives the correlation subdivision, radial resolution,
scale parameter and triangle resolution used in \texttt{full.py}.
\[
\begin{array}{r|r|r|r|r}
 10^4\rho&10^4(r-l)&M&k&s\\\hline
 {}[4600,5300]&100&80&8&8\\
 {}[5300,6500]&50&80&8&8\\
 {}[6500,6780]&40&80&8&8\\
 {}[6780,7000]&20&110&8&8\\
 {}[7000,7280]&20&110&10&16\\
 {}[7280,7420]&10&150&12&16\\
 {}[7420,7500]&10&190&12&16
\end{array}
\]
All 85 intervals pass. This proves \eqref{C3:eq:goal} and hence
strict negativity of \eqref{C3:eq:R} whenever $u$ is nonzero.

\subsubsection{A refined estimate from \texorpdfstring{$3/4$ to $4/5$}{3/4 to 4/5}}\label{at:C3:8}
We improve the radial remainder with the second row of Section~\ref{at:C3:5}
and evaluate the angular deficit on a finer triangular grid to
reduce interpolation losses. The files are under \texttt{upper/}.

\paragraph{A weighted spectral remainder}\label{at:C3:8.1}
With $\delta>0$ checked in \texttt{spec.py}, use the same $Z,w,e$
as in Section~\ref{at:C3:5}. Multiplying the required strict bound by $w^2$
reduces it to
\begin{equation}\label{C3:eq:high}
 \frac{\delta^2}{\eta}
 +\int\left[d_\chi(z)w^2\|u\|^2-2w\delta g e\cdot u\right]d\mu
 + w^2\mathcal R>0 .
\end{equation}
Indeed with this choice of $Z$, the integral of the linear term
is $-2\delta^2/\eta$.

Take the same mesh $z_i=6e^{-i/M}$ now with $10M$ intervals.
On the omitted range $z<z_{10M}$ or $z>6$ the integrand
is at least $-\delta g^2/\omega$, since $d_\chi\ge\delta\omega$.
Use
\[
 G_* = \delta^2/\eta-\delta R_*,\qquad
 R_*\ge\int_{\text{omitted}}g^2\,d\lambda.
\]
Here and below $\lambda$ is the original measure.
Explicitly, on $[l,r]$ in correlation let
$A(z)=\sum |V_j|w_j z^{2j}$, $B=|H_0|$, $b=6e^{-10}$.
The bound $P(y)\le6+y$ gives for the lower omitted tail
\[
 b(6+\sqrt r b)l^{-3/2}(A(b)+B e^{r b^2/2})^2.
\]
For the upper tail integrate over $[6,\infty)$ the function
\[
 (6+\sqrt r z)l^{-3/2}
 \left[A(z)^2e^{-(1/r+r)z^2/2}
 +2B A(z)e^{-z^2/(2r)}
 +B^2 e^{-(1/r-r)z^2/2}\right].
\]
These estimates use the density
$\rho^{-3/2}P(y)\exp(-(1/\rho+\rho)z^2/2)$ of $\lambda$
and monotonicity of $1/\rho+\rho$.
For the tail moments $J_j(t;6)$ use the Gaussian complementary
error function at $j=0$, and integration by parts
$tJ_j(t;6)=6^{j-1}e^{-18t}+(j-1)J_{j-2}(t;6)$ for $j\ge1$,
omitting the second term when $j=1$.
The sum of both tail bounds is rounded up for $R_*$.

\paragraph{Direct radial bounds}\label{at:C3:8.2}
Use $m_i,\E_i,W_{ij},J_{ij,n}$ as before. Take
\[
 0<D_i\le m_i\inf_{I_i}d_\chi(z),\qquad
 E_i(z)=\delta g(z)\,\mu_l(I_i)\frac{l}{\rho}
   e^{(1/l-1/\rho)z^2/2} .
\]
Then, on the retained range, the integral in \eqref{C3:eq:high}
is bounded below by
\[
 \sum_i\E_i\left[D_i w^2\|u\|^2-2w E_i(z)e\cdot u\right].
\]
The expression for $E_i$ uses the exact density ratio to $\mu_l$.
Interval arithmetic bounds its full range $[E_i^-,E_i^+]$.
For $P(y)$ we use the same value and interval derivative enclosure
as in the previous radial discretization.

For $R\le1/16$ keep the central bound $U_i$ of the earlier test.
For $R\ge1/16$ write $\Delta_n^\circ,a_n^\circ,H_n^\circ$
for the angular deficit, quadratic coefficient and primitive
associated with $K=(1+\cos(2\pi z))^n$. Now use
\[
 L_{in}\le m_i\sum_j m_j J_{ij,n},\qquad
 U_i(p)=\sum_{n=1}^{124} L_{in}\frac{\Delta_n^\circ(p)}{2^n},
 \qquad \bar a_i=\sum_{n=1}^{124}L_{in}\frac{a_n^\circ}{2^n}
\]
with nonnegative $L_{in}$. The individual deficits are nonnegative
by the proof of \eqref{C3:eq:angular}, justifying all downward
rounding of the weights. The interface at $R=1/16$ can use either
formula. As in \eqref{C3:eq:discrete}, $\mathcal R$ is at least
\[
 \sum_i\E_i U_i(p)+\sum_{i,j}W_{ij}\E_i\E_j
       \|\varphi(p)-\varphi(p')\|^2.
\]
It therefore suffices to check \eqref{C3:eq:gain} with the present
$G_*,D_i,U_i$ and all $E_i\in[E_i^-,E_i^+]$.

\paragraph{Triangle and scale tests}\label{at:C3:8.3}
For $w\le1/8$ check
$G_*>\tfrac14\sqrt{2/3}\sum_i\max(|E_i^-|,|E_i^+|)$,
which dominates the possibly negative linear contribution.
Use the scale nodes of the previous test divided by two, so the
unbounded tail starts at $128$. The same interpolation error
applies, since dividing the lower estimate for \eqref{C3:eq:high}
by $w^2$ again gives a quadratic in $1/w$ with leading coefficient
$G_*$. For nodes in $[.26,1.26]$ we use the two product signs
separately, now allowing separate tangent sequences for each sign.
At all other nodes the unrestricted norm suffices.
The central triangle test uses
$b_0=\max(|E_i^- -q_i|,|E_i^+-q_i|)$.

For $j=0,1,2,3$ take the following vertices in $(R,Rv)$ coordinates,
with step $h_j=2^{-j-1}/s$,
\[
 (R,Rv)=(b h_j,d h_j),\qquad s\le b\le 2s,\quad 0\le d\le b,
 \quad b,d\text{ integers}.
\]
Each mesh square intersects $0\le Rv\le R$ in the convex hull
of its allowed vertices, or is disjoint. For any point use a random
vertex with that mean. Since $u$ depends linearly on $R,Rv$
with orthogonal coefficient vectors of squared lengths $1/6$ and
$1/2$, we get
\[
 \E\|u'-u\|^2\le(1/6+1/2)h_j^2/4=2^{-2j}/(24s^2)=:\varepsilon_j .
\]
The earlier $B_i$ interpolation bound applies with this variance
and uniformly in the interval for $E_i$. For $A_i$ the error is
at most $(D_i+\bar a_i)\varepsilon_j$. Indeed
$A_i(p)+(D_i+\bar a_i)\|u\|^2$ is a constant plus a nonnegative
linear combination of convex functions $H_n^\circ(p_k)$.
This gives the required upper bound by Jensen's inequality.
In the support computation for $E_i u-2q_iV(p)$ the two
nonnegative coordinates of $u$ use $E_i^+$ for the upper bound
and $E_i^-$ for the lower bound. A product sign is excluded
only when the entire interval enclosure excludes it.

\subparagraph*{Replay details.}
All changes are implemented under \texttt{upper/}.
The radial masses, angular kernels, first harmonic and tangent
fields use the previous scales. We round $D_i$ down and enclose
$E_i$ outward at scale $2^{52}$. The integer convolutions for
$L_{in}$ use scale $2^{154}$, rounded down to $2^{52}$.
The program computes the angular values at the new vertices
using the same Fourier sums. It rounds
$\Delta_n^\circ/2^n$ down to nonnegative multiples of $2^{-44}$
and $a_n^\circ/2^n$ up at that scale. An integer matrix product
gives the vertex values of $U_i$ and $-\bar a_i$, rounded down
at scale $2^{52}$. The outer triangle test now reads these arrays
directly. The remaining arithmetic uses the same directed rounding.
The parameters in \texttt{upper/full.py} are
\[
 \begin{array}{r|r|r|r|r}
 10^4\rho&10^4(r-l)&M&k&s\\\hline
 {}[7500,7660]&20&110&10&8\\
 {}[7660,7800]&20&140&10&9\\
 {}[7800,7900]&10&160&12&10\\
 {}[7900,7960]&10&190&14&11\\
 {}[7960,8000]&8&220&14&11
 \end{array}
\]
All 36 intervals pass, giving strict negativity of \eqref{C3:eq:R}
for nonzero $u$ also in this range.

\subparagraph*{Equality.}
For equality, $p_i=c$ almost everywhere and each cell on almost
every pair of radii must give equality in circular rearrangement.
For fixed $t>0$ subtract $\epsilon\cos(2\pi z)$ from $K_t(z)$,
with $0<\epsilon<te^{-t}$. The remainder is still decreasing on
the half circle, so equality is required for the cosine integral
itself. The integral is the real part of the product of the first
Fourier coefficients, one conjugated. Equality forces both moduli
to be maximal and their arguments equal. At length $c$ the maximal
modulus is $\sin(\pi c)/\pi$ and is attained only by arcs, by
optimizing the real part after a rotation. Their centers are
therefore independent of radius by Fubini's theorem. The three arcs
partition the circle, giving exactly the sectors.
This proves Theorem~\ref{C3:thm}.
\subsubsection{Dimension-free local stability}\label{at:C3:9}
We extend to every positive correlation a localization approach
used at small correlations by van Rijn \cite{vR}. We keep the full
kernel on the three interfaces. Comparison with the even and odd
parts of the one-dimensional Gaussian operator gives a strict
inequality except for rotations. We localize in the first two
variables conditionally on the others.

Let $\gamma_d$ denote Gaussian probability measure and $\mathcal C$
the orbit of the three-sector partition under orthogonal maps
and relabellings. For a fuzzy partition $f$ define
\[
 d_1(f,\mathcal C)=\inf_{C\in\mathcal C}
          \int\sum_i|f_i-C_i|\,d\gamma_d .
\]
\begin{theorem}\label{C3:local}
For every $r_*\in(0,1)$ there are constants $c,\delta>0$
independent of $d\ge2$ such that for $0<\rho\le r_*$ and balanced
$f$ with $d_1(f,\mathcal C)\le\delta$,
\[
 S_\rho(C)-S_\rho(f)\ge c\rho\,d_1(f,\mathcal C)^2 .
\]
\end{theorem}

Write $T_\rho$ for conditional Gaussian expectation, with $T_0$
the projection on constants. We use
$U_\rho=(T_\rho-T_0)/\rho$, extended continuously at zero by
projection onto the first Hermite level. Let $K_\rho,W_\rho$
denote the respective kernels of $T_\rho,U_\rho$ against Gaussian
measure. In particular, $W_0(x,y)=x\cdot y$.

\paragraph{Alignment and the planar cost}\label{at:C3:9.1}
Suppose the theorem fails. Choose a sequence in possibly varying
dimensions with
\[
 0<d_1(f,\mathcal C)\to0,\qquad
 \limsup\frac{S_{\rho'}(C)-S_{\rho'}(f)}
  {\rho' d_1(f,\mathcal C)^2}\le0,\qquad
 \rho'\to\rho\in[0,r_*].
\]
Let $v_i$ be the three unit vertices of a centered equilateral triangle,
ordered counterclockwise in the first plane. Choose a rotated triangle
maximizing
\[
 \int \sum_i f_i(x)\langle v_i,x\rangle d\gamma_d(x).
\]
Use coordinates in which the chosen vectors are fixed and denote by
$C$ the corresponding winner partition. Then $\|f-C\|_1\to0$.
Indeed, rotate a closest sector partition and the chosen triangle
jointly into four dimensions, padding with unused coordinates if needed.
The linear objective changes uniformly by $o(1)$ when $f$ is replaced
by that closest partition, by Cauchy--Schwarz. For a sector partition
any maximizing triangle gives that same partition by pointwise
optimality. Compactness of the pairs of triangles in four dimensions
and continuity of the sector indicators in $L^1$ prove the assertion.
For every skew-symmetric matrix $R$ the choice implies
\begin{equation}\label{C3:gauge}
 \int\sum_i(f_i-C_i)\langle v_i,Rx\rangle d\gamma_d=0 .
\end{equation}
Indeed the same triangle also maximizes the objective for $C$.

Write $x=(y,z)\in\R^2\times\R^{d-2}$ and $\gamma=\gamma_{d-2}$.
In the first plane let $P_i=U_{\rho'} C_i$ and
$b_{ij}=C_i f_j$ for $i\ne j$. For each $z$ put
\[
 L_z=\sum_{i\ne j}\int (P_i-P_j)b_{ij}\,d\gamma_2,\qquad
 L=\int L_z\,d\gamma .
\]
For $y$ in cell $i$ and $u=\langle y,(v_i-v_j)/\sqrt3\rangle$
we have uniformly in $\rho'$
\begin{equation}\label{C3:margin}
 c\min(1,u)\le P_i(y)-P_j(y)\le Cu .
\end{equation}
To see this, put $r=\langle y,v_i+v_j\rangle$. Then
$u\ge\sqrt3(-r)_+$ and $u\ge0$.
Condition the noisy point on the coordinate
$r'=\rho' r+\sigma' G$, $G$ standard normal,
$\sigma'=\sqrt{1-(\rho')^2}$.
The two winning conditions on the other coordinate
$u'\sim N(\rho' u,(\sigma')^2)$ are $u'\ge T$ and $u'\le-T$,
where $T=\sqrt3(-r')_+$. The difference of these probabilities
is nonnegative and decreasing in $T$. At $T=0$ it is
$O(\rho' u)$. For $G\ge0$ it is at least
$\Phi(2\rho' u/\sigma')-1/2$ since $T\le\rho' u$. Dividing by
$\rho'$ proves \eqref{C3:margin}. By the bounds and Cauchy--Schwarz
we have $0<L\to0$. Set $\epsilon=\sqrt L$ and
$B(z)=\sqrt{L_z}/\epsilon$, so $\int B^2 d\gamma=1$.

For $L_z>0$ write $d\mu_{ij,z}=b_{ij}\,d\gamma_2/\sqrt{L_z}$
and take all these measures zero if $L_z=0$. For $0\le a<1/4$ we have
\begin{equation}\label{C3:weight}
 \sup_{z,i\ne j}\int e^{a|y|^2}d\mu_{ij,z}(y)\le C_a
\end{equation}
uniformly along the sequence. At fixed $r,z$ write
$A=\int b_{ij}\min(1,u_+)d\gamma_1(u)$. On $[0,1]$ split at
$\sqrt A$ to obtain $\int_0^1 b_{ij}e^{au^2}d\gamma_1\le C_a\sqrt A$,
with the zero case immediate. On $[1,\infty)$ use Cauchy--Schwarz
and $0\le b_{ij}\le1$ to obtain the same estimate.
Integrating in $r$ and applying Cauchy--Schwarz again gives
\eqref{C3:weight} by \eqref{C3:margin}. In particular
$d_1(f,\mathcal C)\le C\epsilon\int B\,d\gamma\le C\epsilon$.
Expanding stability and using balance therefore gives
\begin{equation}\label{C3:limitform0}
 \liminf\epsilon^{-2}\langle f-C,U_{\rho'}(f-C)\rangle\ge2 .
\end{equation}

\paragraph{Approximation on planar interfaces}\label{at:C3:9.2}
Write $\Sigma_{ij}^{(2)}$ for the ray separating cells $i,j$,
and $d\Sigma^{(2)}$ for length on it weighted by the ambient
Gaussian density. Let $D$ denote the inward normal derivative
of $U_\rho(C_i-C_j)$ there, at the limiting correlation.
By reflection the same value is obtained by interchanging $i,j$
and reversing the normal.
It is bounded above and below by positive constants by
\eqref{C3:margin} and Gaussian smoothing. In applying this also at
zero we use that $U_{\rho'}C_i$ and its first derivatives converge
on compact sets by differentiating the Gaussian kernel.

Consider the set of six-tuples of measures
\begin{equation}\label{C3:costlimit}
 \mathcal A=\left\{(g_{ij}\,d\Sigma^{(2)})_{i\ne j}\,\colon\,
 g_{ij}\ge0,\quad
 \sum_{i\ne j}\int_{\Sigma_{ij}^{(2)}}D g_{ij}^2\,d\Sigma^{(2)}\le2
 \right\}.
\end{equation}
This set is compact for weak convergence of finite measures by weak
compactness of the Hilbert ball. Its elements also satisfy
\eqref{C3:weight} by Cauchy--Schwarz. Call $z$ good if
$B(z)\le\epsilon^{-1/2}$. For all good $z$ the tuple $\mu_z$
is within $o(1)$ of $\mathcal A$ in a metric for weak convergence,
uniformly as $\epsilon\to0$.

To prove this, consider any sequence of good $z$ with positive
$L_z$, so $\eta=\sqrt{L_z}\to0$. Pass to weakly convergent
subsequences by \eqref{C3:weight}. For nonnegative continuous
compactly supported planar tests $a_{ij}$,
\[
 \sum_{i\ne j}\int a_{ij}\,d\mu_{ij,z}
 \le1+\eta^{-2}\sum_{i\ne j}
  \int C_i\big(\eta a_{ij}-(P_i-P_j)\big)_+\,d\gamma_2 .
\]
In the normal coordinate put $u=\eta t$.
By \eqref{C3:margin} the integrands vanish for $t$ above a common
bound once $\eta$ is small. On almost every normal line the
rescaled integrand converges after dividing by $\eta$ to
$(a_{ij}-D t)_+$ on the interface, and to zero outside it.
The triple junction has length zero on the supporting line.
Dominated convergence thus gives the upper bound
$1+\tfrac12\sum\int a_{ij}^2/D\,d\Sigma^{(2)}$ in the limit.
Optimizing over a common multiplier and taking absolute values
for signed tests gives bounded functionals on the direct sum
of the $L^2(d\Sigma^{(2)}/D)$ spaces with norm at most $\sqrt2$.
By duality all weak limits belong to $\mathcal A$, proving the claim.

For good $z$ choose measurable approximants
$\nu_z=(g_{ij,z}\,d\Sigma^{(2)})\in\mathcal A$
within $o(1)$ of $\mu_z$ uniformly. For instance, choose the first
element of a fixed countable dense subset within $\epsilon$ of the
infimal distance. For other $z$ take $\nu_z=0$.
Use cyclic indices and write
\[
 \ell_i=e_{i+1}-e_i,\quad
 n_i=(v_{i+1}-v_i)/\sqrt3,\quad
 h_i(y,z)=B(z)(g_{i,i+1,z}(y)-g_{i+1,i,z}(y)).
\]
Write $d\Sigma=d\Sigma^{(2)}d\gamma$ on
$\Sigma_i=\Sigma_{i,i+1}^{(2)}\times\R^{d-2}$.
By nonnegativity in \eqref{C3:costlimit},
\begin{equation}\label{C3:hcost}
 \|h\|_D^2\colonequals\sum_i\int_{\Sigma_i}D h_i^2\,d\Sigma\le2 .
\end{equation}
The signed measure $\xi=(f-C)d\gamma_d/\epsilon$
equals $\sum_{i\ne j}(e_j-e_i)B(z)d\mu_{ij,z}d\gamma$.
Its approximant obtained by replacing $\mu$ by $\nu$ is
$\xi^*=\sum_i\ell_i h_i d\Sigma_i$.

\paragraph{Passing the constraints and the energy}\label{at:C3:9.3}
The zeroth and first moments of $\xi^*-\xi$ are $o(1)$ in Euclidean
norm. Indeed planar moments of orders zero and one of the conditional
measures differ by $o(1)$ uniformly on good $z$ by \eqref{C3:weight}
and weak approximation. In the transverse variables test against
$\langle a,z\rangle$ for any $|a|\le1$ and use Cauchy--Schwarz.
The contribution from bad $z$ is bounded by
$C\int_{\rm bad} B(z)(1+|\langle a,z\rangle|)d\gamma=o(1)$
by H\"older with exponents $2,4,4$ since
$\gamma(\mathrm{bad})\le\epsilon$. By balance and \eqref{C3:gauge}
we conclude
\begin{align}
 &\int_{\Sigma_i} h_i\,d\Sigma-
   \int_{\Sigma_j} h_j\,d\Sigma=o(1),\label{C3:edgevol}\\
 &\sup_{R^\top=-R,\ \|R\|_{\rm HS}\le1}
 \left|\sum_i\int_{\Sigma_i}h_i(x)\langle n_i,Rx\rangle d\Sigma(x)\right|
 =o(1).\label{C3:interfacegauge}
\end{align}

We also claim
\begin{equation}\label{C3:limitform}
 \liminf\sum_{i,j}\ell_i\cdot\ell_j\!
 \iint_{\Sigma_i\times\Sigma_j}
 W_\rho(x,x')h_i(x)h_j(x')\,d\Sigma(x)d\Sigma(x')\ge2 .
\end{equation}
Indeed, split the kernel in \eqref{C3:limitform0} as
\[
 W_{\rho'}^{(2)}(y,y')K_{\rho'}^{(d-2)}(z,z')
       + W_{\rho'}^{(d-2)}(z,z') .
\]
For the first term the planar kernel is uniformly bounded by
$C\exp(a(|y|^2+|y'|^2))$ for any
$r_*/(2(1+r_*))<a<1/4$, by the Gaussian formula and its derivative
in the correlation. Its convergence on compact sets to $W_\rho^{(2)}$
and \eqref{C3:weight} with a slightly larger exponent show that
for each pair of good $z,z'$ the integrals against conditional
measures change by $o(1)$ uniformly when replacing both measures
by their approximants and the planar kernel by its limit. This
follows by truncation and weak compactness of the pairs. Integrating
the error against $B(z)B(z')K_{\rho'}^{(d-2)}$ costs $o(1)$ by
$L^2$ contraction. The contribution for at least one bad argument
is at most
\[
 C\langle B\mathbf1_{\rm bad},T_{\rho'}B\rangle=o(1).
\]
Here Gaussian hypercontractivity \cite{HC} gives a uniform
$L^2\to L^q$ bound for $T_{\rho'}$ and $U_{\rho'}$ with
$q=1+1/r_*>2$. Indeed factor out $T_{\sqrt{r_*}}$, leaving a
bounded operator on $L^2$ by the Hermite eigenvalues.
The $L^{q/(q-1)}$ norm of $B\mathbf1_{\rm bad}$ tends to zero.
The second kernel term involves only the conditional masses.
The corresponding functions of $z$, including the factor $B(z)$,
differ from their approximants by $o(1)$ in $L^{q/(q-1)}$ and are
bounded in $L^2$. The same hypercontractivity thus controls the error.

Finally the transverse operators can be replaced by $T_\rho,U_\rho$
in their respective terms by continuity in $L^2$ operator norm,
uniform in dimension by the Hermite expansion. For the first term,
the planar kernel on the rays is Hilbert--Schmidt on
$L^2(D\,d\Sigma^{(2)})$ when expressed against that measure, by
the same exponential bound. Thus the tensor product error is
$o(1)\|h\|_D^2$. This proves \eqref{C3:limitform}.
Subtract constants of size $o(1)$ from the $h_i$ so that
\eqref{C3:edgevol} holds with zero on the right. This preserves
\eqref{C3:interfacegauge} and \eqref{C3:limitform} by boundedness of
the forms, and leaves $\|h\|_D^2\le2+o(1)$.

\paragraph{The interface operator}\label{at:C3:9.4}
We show that the form in \eqref{C3:limitform}, denoted by $Q(h)$,
is at most $\|h\|_D^2$ under the exact volume condition.
Moreover it has a gap independent of dimension off the rotation
fields. Let $\sigma=\sqrt{1-\rho^2}$.
Use coordinates $x=(\sigma t\tau_i,z)$ on $\Sigma_i$,
with $\tau_i=v_i+v_{i+1}$, $t>0$, $z\in\R^{d-2}$. Write
$dG(t)=e^{-t^2/2}dt$ and $h_i(t,z)=h_i(x)$. For $a=\rho ts$ put
\[
 M(t,s)=2e^a+e^{-a/2},\qquad
 N(t,s)=2(e^a-e^{-a/2}),\qquad
 m(t)=\int M(t,s)dG(s).
\]
Gaussian differentiation at the interfaces gives
\[
 D(x)=\frac{1}{2\pi\sigma}e^{-\rho^2t^2/2}\,m(t).
\]
Indeed the distributional derivative of the vector $C$ across
$\Sigma_j$ is $\ell_j n_j^\top$ times ordinary surface measure.
The factor $\rho$ from differentiating the shifted Gaussian cancels
the normalization of $U_\rho$, leaving for interface $j$ the coefficient
$(\ell_i\cdot\ell_j)(n_i\cdot n_j)$.
This is $2$ for $i=j$ and $1/2$ otherwise. Substituting the
rays and integrating the transverse Gaussian gives the formula,
including $\rho=0$ by continuity. Thus
\[
 (2\pi)^2\|h\|_D^2=\int m(t)\sum_i\|h_i(t,\cdot)\|_{L^2(\gamma)}^2\,dG(t).
\]

First suppose $\rho>0$. By the exact volume condition, $W_\rho$
in the form can be replaced by $K_\rho/\rho$.
The form $(2\pi)^2\rho Q(h)$ uses $dG(t)dG(s)$ and
the transverse operator $T_\rho$ on $L^2(\gamma)$, with an
edge-index matrix whose entries are $2e^a$ on the diagonal and
$-e^{-a/2}$ elsewhere. This follows by inserting the
same ray coordinates in the Gaussian kernel. An orthonormal change
in edge-index space diagonalizes the matrix. The constant direction
has kernel $N$, and the two perpendicular directions have kernel
$M$.
For the constant direction write $b(t,z)$ for its component.
By integration by parts
\[
 \int N(t,s)s\,dG(s)=\rho t\,m(t).
\]
Thus the quadratic form with kernel $N$ is at most
$\rho\int m(t)\|b(t,\cdot)\|^2dG(t)$ by
$2bb'\le (s/t)b^2+(t/s)(b')^2$.
Equality requires $b(t,z)/t$ to be constant since the kernel
is strictly positive for positive radii. The same argument includes
the case $d=2$ by omitting $z$.

In either perpendicular direction split its component into the
transverse mean $b(t)$ and a function with transverse mean zero.
For the mean-zero part use the transverse operator norm $\rho$
on functions orthogonal to constants and
$2ab\le a^2+b^2$. Since $M>0$, the corresponding bound is the
same as for the constant direction. Equality requires a single linear
function of $z$ independent of $t$, by the Hermite eigenvalues
and equality in Cauchy--Schwarz.

It remains to treat $b(t)$. The volume conditions give
$\int b(t)e^{\rho^2t^2/2}dG(t)=0$.
Set $F(t,s)=e^a+e^{-a}$ and
$f(t)=\int F(t,s)dG(s)=\sqrt{2\pi}e^{\rho^2t^2/2}$.
Then
\[
 \tfrac32 F\le M,\qquad \tfrac32 f\le m\le2 f .
\]
For the last inequality use
$\int_0^\infty e^{-\rho t s/2}dG(s)\le
2\int_0^\infty e^{-\rho t s}dG(s)$ by substitution.
The kernel $F$ is the even part on the half-line, with row sum
$f$. In particular
\[
 \iint F(t,s)b(t)b(s)dG(t)dG(s)
 \le\rho^2\int f b^2dG .
\]
Indeed extend $b$ evenly to the line and rescale by $\sigma$.
The joint Gaussian of correlation $\rho$ then has density
proportional to $e^{\rho ts}$ against the two full-line $G$
measures, and the mean-zero even spectrum starts at $\rho^2$.
The odd extension gives the analogous estimate with
$e^a-e^{-a}$, constant $\rho$, and no mean condition.

For $\rho>1/3$ apply the even estimate to obtain
\begin{align*}
 \tfrac12\iint M(t,s)(b(t)-b(s))^2dG(t)dG(s)
 &\ge\tfrac32(1-\rho^2)\int f b^2dG\\
 &>(1-\rho)\int m b^2dG
\end{align*}
if $b\ne0$. For $0<\rho\le1/3$ use
\[
 0\le M-\tfrac32 F
 =\sinh a+e^{-a/2}-e^{-a}\le\tfrac32\sinh a,
\]
since $e^{-a/2}-e^{-a}\le a/2$. Apply the odd estimate to $|b|$
on the half-line to bound the excess. This gives
\[
 \iint M(t,s)b(t)b(s)dG(t)dG(s)
 \le (\tfrac32\rho^2+\tfrac34\rho)\int f b^2dG
 <\rho\int m b^2dG
\]
for $b\ne0$. We have therefore proved the strict bound in the
transverse-mean part of both perpendicular directions for all
$\rho\in(0,1)$.

These bounds have a gap off the specified equality subspaces
for fixed $\rho$ independent of transverse dimension.
Indeed the radial operators with forms given by $M,N$ are compact
on $L^2(m\,dG)$. Their squared Hilbert--Schmidt norms use integrands
bounded against $dt\,ds$ by a constant times
\[
 \exp(2\rho ts-(1+\rho^2)(t^2+s^2)/2),
\]
which is integrable. Both have operator norm at most $1$, by
$0\le N\le M$ and the row sum test.
In any fixed transverse Hermite degree $j$ the radial form is
multiplied by $\rho^j$. The degree-zero volume restriction is a
closed linear condition, and all multiplicities are orthogonal
copies of the same radial estimates. Compactness and the equality
conditions just proved give the gap in degrees zero and one.
All degrees at least two have the strict uniform bound $\rho^2<\rho$.

At $\rho=0$, $m(t)=3\sqrt{\pi/2}$, $\sigma=1$ and
$W_0(x,x')=x\cdot x'$. In $(2\pi)^2Q(h)$ the part from $ts$ then
has edge matrix with diagonal $2$ and off-diagonal $1/2$, with
eigenvalues $3$ on constants and $3/2$ on perpendicular directions.
It acts only on transverse means. The part from $z\cdot z'$ has
edge matrix with diagonal $2$ and off-diagonal $-1$, with
eigenvalues $0$ and $3$ respectively, and acts only on transverse
linear functions. Since $\int t^2dG=\int dG=\sqrt{\pi/2}$,
the same bound and equality subspaces follow from Cauchy--Schwarz,
with gap at least $1/2$.

Thus \eqref{C3:limitform} and $\|h\|_D^2\le2+o(1)$ imply that
$h$ has distance $o(1)$ in $\|\cdot\|_D$ to the space
\[
 h_i^R(x)=\langle n_i,Rx\rangle=c t+\langle a_i,z\rangle,
 \qquad \sum_i a_i=0 .
\]
Here $R$ can be taken skew-symmetric with zero transverse diagonal
block. A rotation generator in the first plane produces $ct$,
and its mixed block can give any $a_i$ of sum zero since the
$n_i$ span the plane with only the relation $\sum_i n_i=0$.
Such $R$ have $\|R\|_{\rm HS}\le C\|h^R\|_D$ independent of
dimension, using $\sum_i n_i n_i^\top=\tfrac32 I$ in the plane
and the positive lower bound on $D$.
Choose approximating fields, so $\|R\|_{\rm HS}=O(1)$.
Equation~\eqref{C3:interfacegauge} gives
$\sum_i\int (h_i^R)^2d\Sigma=o(1)$ by Cauchy--Schwarz. This
contradicts \eqref{C3:limitform} since $D$ is bounded above.
This proves Theorem~\ref{C3:local}.

\paragraph{An open extension of the global range}\label{at:C3:9.5}
There exists $\epsilon>0$ for which the conclusion of
Theorem~\ref{C3:thm} holds for every $0<\rho<4/5+\epsilon$.
Indeed otherwise a sequence of nonsector maximizers at correlations
decreasing to $4/5$ could be represented as planar partitions by
\cite[Theorem 1.9]{HT}. Take a weakly convergent subsequence in
$L^2(\gamma_2)$. The noise operator is compact and continuous in
operator norm near $4/5$ by the Hermite spectrum, so the limit
is a maximizer at $4/5$ among balanced fuzzy partitions.
By Theorem~\ref{C3:thm} it is a sector partition. Convergence is then
strong since the norms converge. Applying Theorem~\ref{C3:local} in
dimension two with $r_*=7/8$ is a contradiction.
This last extension gives no numerical lower bound on $\epsilon$.

\subsubsection{Dimension-free global stability}\label{at:C3:10}
We give a reduction with a small penalty on the first Hermite
level, using the translation method of Heilman and Tarter
\cite{HT}. The proof below uses translations of measurable cells
and corrections to their masses.

For this lemma allow $k$ cells of prescribed positive Gaussian
masses summing to one. Write
\[
 m_i=\int x f_i(x)\,d\gamma_d(x),\qquad
 \mathcal B(f)=\sum_i |m_i|^2.
\]
\begin{lemma}\label{C3:penalty}
For $0<\rho<1$ and $0\le\lambda<\rho(1-\rho)$ every maximizer of
\[
 S_\rho(f)-\lambda\mathcal B(f)
\]
among fuzzy partitions of the prescribed masses is an indicator
partition depending only on its projection to the span of the $m_i$.
In particular the maximum, attained in every fixed dimension, is
independent of dimension for $d\ge k-1$.
\end{lemma}
\begin{proof}
Existence and the indicator assertion follow as at the start of
this part, since the first-level multiplier $\rho-\lambda$
is positive. A maximizer $f$ maximizes the first variation, a
linear assignment with scores $T_\rho f_i-\lambda m_i\cdot x$.
There are constants $b_i$ such that $f_i$ is supported where
\[
 A_i(x)=T_\rho f_i(x)-\lambda m_i\cdot x-b_i
\]
is pointwise maximal. Indeed the supremum of the linear assignment
as a function of the prescribed masses is finite and concave on
their simplex. Take a supporting affine majorant at the interior
mass vector with slopes $b_i$. Then $f$ maximizes the adjusted
assignment over all masses, proving the assertion.

Let $v$ be a unit vector perpendicular to every $m_i$, and choose
axes with $v=e_1$. Translate to $f_t(x)=f(x-tv)$ for real $t$.
Every mass changes by $O(t^2)$ since the first derivative
equals $-v\cdot m_i$. Set $L=\partial_1-x_1$.
Changing variables gives
\[
 \frac{d^j}{dt^j}\bigg|_{t=0}\langle f_t,A\rangle
    =\langle f,L^j A\rangle\qquad(j=1,2)
\]
by the Gaussian density, with differentiation justified by the
bounded first and second derivatives of $T_\rho f_i$ and linear
growth of $A_i$. We have $\langle f,LA\rangle=0$ and
$\langle f,L(x_1 A)\rangle=0$. Indeed for $A_{\max}=\max_i A_i$
the corresponding scalar integrands after summation are
$L A_{\max}$ and $L(x_1 A_{\max})$ almost everywhere. This follows
by differentiating the Lipschitz maximum at points of
differentiability, and both integrate to zero. Hence
\[
 \langle f,L^2 A\rangle
 =\langle f,L\partial_1 A\rangle
 =-\sum_{i,\alpha}\alpha_1\rho^{|\alpha|}\widehat f_i(\alpha)^2
 =:-\rho H ,
\]
where hats use the orthonormal Hermite basis. The middle equality
uses $\partial_1 A_i=\partial_1 T_\rho f_i$ and the Hermite
eigenvalues of $L\partial_1$. The series converges by smoothing.

For any fixed $\eta>0$ we can correct $f_t$ to the exact masses
by relabelling $O(t^2)$ mass in a fixed bounded set with loss at
most $C\eta t^2$ in the adjusted linear assignment, where $C$
is independent of $\eta$. To see this, the closed supports of
$f_i\,d\gamma_d$ form a finite cover of $\R^d$. Their intersection
graph is connected, since a disconnection would separate the space
into two disjoint nonempty closed sets. Choose a spanning tree
and an intersection point for each edge. The corresponding scores
$A_i,A_j$ agree there by continuity. On a sufficiently small fixed
ball around it the gap has magnitude below $\eta$ and both original
labels have positive mass. This remains true of their masses for
all small $t$ by continuity of translation in local $L^1$.
Route the imbalances along the tree, each edge carrying at most
the sum of absolute imbalances. The needed subsets of the translated
source cells inside the balls may be chosen disjointly in order,
as they have total mass $O(t^2)$ and Gaussian measure is atomless.

Call the corrected partition $f+g_t$. Testing the translated
derivative against Hermite polynomials gives
$t^{-1}\widehat g_{t,i}(\alpha)\to
-\sqrt{\alpha_1+1}\,\widehat f_i(\alpha+e_1)$.
The corrections contribute $O_\eta(t^2)$ to each coefficient.
For later use let $g'_t$ denote the analogous change in another
partition $f'$ translated along $v$, with or without such corrections.
Then
\begin{equation}\label{C3:transcross}
 \lim_{t\to0}t^{-2}\langle g_t,T_\rho g'_t\rangle
 =H(f,f')\colonequals\sum_{i,\alpha}\alpha_1\rho^{|\alpha|-1}
 \widehat f_i(\alpha)\widehat f'_i(\alpha).
\end{equation}
Indeed $T_{\sqrt\rho} f_t$ translates $T_{\sqrt\rho} f$ by
$tv/\sqrt\rho$ and is differentiable in $L^2$ by bounded
derivatives. Smoothed corrections have $L^2$ norm $O_\eta(t^2)$
by boundedness of the kernel of $T_\rho$ on the compact product.
Taking the inner product of the two smoothed derivatives gives
\eqref{C3:transcross}. Thus $t^{-2} S_\rho(g_t)\to H(f,f)=H$ and
$t^{-2}\mathcal B(g_t)\to
\sum_{i,|\alpha|=2}\alpha_1\widehat f_i(\alpha)^2\le H/\rho$.
Since $g_t$ has zero masses the linear variation is
$2\langle g_t,A\rangle$. Maximality implies after division by $t^2$
and passage to the limit
\[
 0\ge (1-\rho-\lambda/\rho)H-2C\eta .
\]
Letting $\eta\downarrow0$ gives $H=0$, so $f$ has no dependence
on $v$. This holds along an orthonormal basis of the orthogonal
complement. Since $\sum_i m_i=0$, the dimension assertion follows.
\end{proof}

\begin{lemma}[First moments of near maximizers]\label{C3:nearmax}
For $k$ equal masses put $n=k-1$ and let $C$ denote the
regular simplex partition, given by the largest of $k$
independent normal scores after removing their common mean.
Write $F_\rho=(S_\rho-1/k)/\rho$ with $F_0=\mathcal B$.
Suppose that in dimension $n$ the regular simplex partitions are
the only maximizers of $F_\rho$ for every $\rho\in[0,r_0]$,
where $r_0<1$. Then $F_\rho(f)\le F_\rho(C)$ in every finite
dimension. Moreover, for varying dimensions and $\rho_j\in[0,r_0]$,
\[
 F_{\rho_j}(C)-F_{\rho_j}(f_j)\to0
 \quad\Longrightarrow\quad \mathcal B(f_j)\to\mathcal B(C).
\]
\end{lemma}
\begin{proof}
For $0\le\theta<1-r_0$, the maximum of
$F_\rho-\theta\mathcal B$ in dimension $n$ bounds the functional
in all dimensions. For $\rho>0$ use Lemma~\ref{C3:penalty} with
$\lambda=\theta\rho$. At zero condition on the span of the $m_i$,
preserving the first moments. Unused coordinates may be added.

As $\theta\downarrow0$ this maximum is
\[
 F_\rho(C)-\theta\mathcal B(C)+o(\theta)
\]
uniformly in $\rho$. Indeed from any sequence of maximizers in
dimension $n$ extract a weakly convergent subsequence in $L^2$
with convergent correlations. The quadratic forms $F_\rho$ are
weakly continuous on this bounded set, jointly with $\rho$, since
their multipliers on degrees $j\ge1$ are $\rho^{j-1}$ with
uniformly vanishing tails. The limit therefore maximizes $F$
at the limiting correlation and is a simplex. Thus the first
moments of these maximizers have energy tending uniformly to
$\mathcal B(C)$. Bounding their $F_\rho$ by $F_\rho(C)$ and
testing the penalized functional at $C$ gives the expansion.
For the stated sequence this implies
$\theta\limsup_j(\mathcal B(C)-\mathcal B(f_j))\le o(\theta)$.
Divide by $\theta$ and let it decrease to zero, using
$\mathcal B(f_j)\le\mathcal B(C)$.
\end{proof}

\begin{theorem}\label{C3:quant}
There exist $c,\epsilon_0>0$ such that for $d\ge2$,
$0<\rho\le 4/5+\epsilon_0$ and every balanced three-cell
fuzzy partition,
\[
 S_\rho(C)-S_\rho(f)\ge c\rho\,d_1(f,\mathcal C)^2 .
\]
No numerical values of the two constants are asserted.
\end{theorem}
\begin{proof}
Choose $r_0=4/5+\epsilon_0<1$ strictly inside the open extension
above. We need the elementary rigidity of the first moment bound.
For three cells, even with unequal masses,
\[
 \mathcal B(f)\le\int \max_i\langle m_i,x\rangle\,d\gamma_d
 =\frac{\sum_{i<j}|m_i-m_j|}{2\sqrt{2\pi}}
 \le\frac{3\sqrt{\mathcal B(f)}}{2\sqrt{2\pi}} .
\]
Use symmetry between the maximum and minimum, the identity that
the sum of the three absolute pair differences equals twice the
range, and $\sum_{i<j}|m_i-m_j|^2=3\mathcal B(f)$.
Equality throughout with nonzero moments requires an equilateral
triangle and its winner assignment. Conversely sectors attain it,
so the maximum is $\mathcal B(C)=9/(8\pi)$.
If $\mathcal B(f)\to\mathcal B(C)$ in varying dimensions, then
$d_1(f,\mathcal C)\to0$. Indeed rotate each triple of moments
into the first plane and take subsequences converging to equilateral
triples. The loss against the limiting linear scores tends to zero
by the displayed inequalities and moment convergence. The winning
gap is positive except on a planar Gaussian null set, so the total
misassigned mass tends to zero by splitting at any fixed positive
gap and then decreasing it to zero.

By this rigidity at zero and Theorem~\ref{C3:thm} with its open
extension at positive correlations, Lemma~\ref{C3:nearmax} applies.
If the claimed bound fails, take a sequence with positive
$d_1$ and $(S_\rho(C)-S_\rho(f))/(\rho\,d_1^2)\to0$.
Since $d_1\le2$, the lemma gives
$\mathcal B(f)\to\mathcal B(C)$ and hence $d_1\to0$.
This contradicts Theorem~\ref{C3:local}.
\end{proof}

\subsubsection{A negative-correlation consequence}\label{at:C3:11}
Write $Q_s(f,g)=\langle f,T_s g\rangle$. Allow two fractional
three-label partitions $f,g$ whose masses agree label by label,
with no prescribed common mass vector. Let
\[
 \zeta=\|\E f-\bar c\|^2,\qquad
 d_2(f,g)=\inf_{C\in\mathcal C}
      (\|f-C\|_{L^1}+\|g-C\|_{L^1}),
\]
using sums of absolute values in label space. Add unused coordinates
if needed.
\begin{theorem}\label{C3:neg}
There exist $c_0,\epsilon_1>0$ such that for $0<r\le1/2+\epsilon_1$,
uniformly in dimension,
\[
 Q_{-r}(f,g)-S_{-r}(C)\ge c_0\big(\zeta+r\,d_2(f,g)^2\big).
\]
In particular this holds for $g=f$ with arbitrary cell masses.
\end{theorem}

\paragraph{Local estimate}\label{at:C3:11.1}
We first prove the assertion for $0<r\le.51$ under the additional
condition that $d_2(f,g)$ is sufficiently small, with both constants
independent of dimension. Use the proof of Theorem~\ref{C3:local},
now aligning the triangle to the linear objective for $(f+g)/2$.
Then both partitions approach $C$ if $d_2(f,g)\to0$ by the same
four-dimensional compactness argument. The gauge \eqref{C3:gauge}
holds for the average. In a putative counterexample sequence assume
the ratio of the deficit to $\zeta+r d_2^2$ has nonpositive
upper limit and let $r\to r_0\in[0,.51]$.

Set $P_i=U_{-r}C_i$, so $P_i-P_j=T_{-r}(C_j-C_i)/r$.
In the coordinates $s=\langle y,v_i+v_j\rangle$ and
$u=\langle y,(v_i-v_j)/\sqrt3\rangle$, for $y$ in cell $i$ we have
\begin{equation}\label{C3:nmargin}
 c e^{-.14|y|^2}\min(1,u)\le P_i(y)-P_j(y)\le Cu .
\end{equation}
Indeed put $s'=-rs+\sigma G$, $\sigma=\sqrt{1-r^2}$, and condition
on $s'$. The relevant probability difference is
$\Phi((ru-T)/\sigma)-\Phi((-ru-T)/\sigma)$ with
$T=\sqrt3(-s')_+$. This gives the upper bound after division by
$r$. For $s<0$ the event $G\ge0$ gives $T=0$. For $s\ge0$ take
$-rs/4\le s'\le1-rs/4$, an event of probability at least
$c\exp(-(3rs/4+1)^2/(2\sigma^2))$. On this event $T\le\sqrt3 rs/4$.
In the normal integral use the central interval of length
$2r\min(1,u)/\sigma$ about $-T/\sigma$. The resulting lower bound
after division by $r$ is
\[
 c\min(1,u)\exp\left(-\frac{(3rs/4+1)^2+(\sqrt3 rs/4+r)^2}{2\sigma^2}\right).
\]
The coefficient of $s^2$ in the exponent's magnitude is at most
$3(.51)^2/(8(1-.51^2))<.14$, which proves \eqref{C3:nmargin}.

Let $L_f,L_g$ denote the two linear costs defined as for
Theorem~\ref{C3:local}. Take $L=(L_f+L_g)/2$, $\epsilon=\sqrt L$.
By \eqref{C3:nmargin}, $0<L\to0$. The exact expansion is
\begin{equation}\label{C3:nexp}
 \frac{Q_{-r}(f,g)-S_{-r}(C)}{r}
 =2L-\langle f-C,U_{-r}(g-C)\rangle+\zeta/r.
\end{equation}
In the conditional planar construction use separate $B_f,B_g$
with $B_f(z)=\sqrt{L_{f,z}}/\epsilon$ and similarly for $g$.
The sum of their squared norms is 2. Estimate~\eqref{C3:weight}
holds for $2a+.14<1/2$. On $0\le u\le1$ use the same split on
each normal line and absorb $e^{.14s^2/2}$ before Cauchy--Schwarz
in $s$. On $u\ge1$ apply Cauchy--Schwarz directly with the weight
$e^{-.14|y|^2}$ in the cost. Thus $d_2\le C\epsilon$.
The bound for the kernel uses only
$a>.51/(2(1+.51))$, so we may take $.17$ and use $.175$ for
the stronger moment bound. The normal derivative $D$ at $-r_0$
now has lower bound $c e^{-.14|y|^2}$ and constant upper bound.
Consequently the Hilbert balls in \eqref{C3:costlimit} still have
the stated moment bound for these exponents. On compact test
supports the lower bound on $D$ and the margin are uniform,
so the dual proof of \eqref{C3:costlimit} is unchanged.

Apply the conditional approximation separately to both partitions.
The total mass and first moment estimates, and the tensor product
passage to the energy, hold with these exponents by the same
proof. For negative correlations the transverse hypercontractive
bounds follow by reflection. In particular, if $h^f,h^g$ are the
two interface fields and
$h^+=(h^f+h^g)/2$, $h^-=(h^f-h^g)/2$, then
\[
 \|h^+\|_D^2+\|h^-\|_D^2\le2 .
\]
The average $h^+$ satisfies \eqref{C3:interfacegauge}, and $h^-$
satisfies \eqref{C3:edgevol} since the masses agree. All mass and
first moment tests are bounded in this norm by
$\int(1+|y|^2)D^{-1}d\Sigma^{(2)}<\infty$ and the unit transverse
Gaussian variances. As before correct $h^-$ by constants of size
$o(1)$ to make the volume equation exact, at a cost $o(1)$ in
these estimates.

If $r_0>0$ combine the final two terms of \eqref{C3:nexp} using the
raw kernel $-K_{-r}/r$ in place of $W_{-r}$, since the masses agree.
Then $\zeta/r=O(L)$ by $d_2=O(\epsilon)$, and passage to the limit
as in \eqref{C3:limitform} yields
\begin{equation}\label{C3:nlimit}
 \liminf\big[Q(h^+)-Q(h^-)\big]\ge 2 ,
\end{equation}
where $Q$ here uses $-K_{-r_0}/r_0$ on the interfaces. If $r_0=0$
keep the centered kernel $W_{-r}$ and discard the nonnegative
$\zeta/r$ after subtracting the assumed upper bound
$o(1)(\zeta/r+d_2^2)$ from \eqref{C3:nexp}. This gives
\eqref{C3:nlimit} with $W_0$. At zero the preceding spectral
calculation does not require a volume condition and $Q$ is positive
semidefinite. It forces $h^-$ to tend to zero and $h^+$ to be
within $o(1)$ of rotation fields, impossible by the gauge.

For $r_0>0$ put $a=r_0ts$ in the interface coordinates and define
\[
 M=2e^{-a}+e^{a/2},\qquad N=2(e^{a/2}-e^{-a}),\qquad
 m(t)=\int M(t,s)dG(s).
\]
The formula for $D$ and the cost norm is unchanged with this $m$.
In $(2\pi)^2r_0 Q$ the constant edge direction now has kernel $N$,
the perpendicular directions have kernel $-M$, and the transverse
factor is $T_{-r_0}$. Integration by parts gives
$\int N(t,s)s\,dG(s)=r_0 t m(t)$ again.
Thus the constant edge block has norm at most $r_0$ against
$m\,dG$, with equality at the positive top eigenvalue only for
multiples of $t$ independent of the transverse variables.
The negative endpoint $-r_0$ cannot occur because equality in the
absolute-value bound would require opposite signs on almost all
pairs against a strictly positive kernel. The perpendicular
blocks in positive transverse degrees have norm at most $r_0$,
with equality only at positive eigenvalue $r_0$ for linear
transverse functions independent of $t$, since $M$ is strictly
positive with row sum $m$ and the first transverse multiplier is
$-r_0$.

For transverse degree zero in a perpendicular block we give both
needed strict estimates. Normalize $G$ to probability $\nu$, so
$T,S\sim\nu$ are independent half-normals here. The row sum
against $\nu$ is at least $3\cdot2^{-1/3}>2.38$ by pointwise
minimization of $M$. Ratios of energy to cost are unchanged by
normalization. For the $h^+$ bound, $e^{a/2}$ is positive
semidefinite by expansion in powers and $1-e^{-a}\le a$.
Consequently for every $b$
\[
 -\E M(T,S)b(T)b(S)\le
 2r_0 (\E T|b(T)|)^2\le2r_0\E b(T)^2 .
\]
For $h^-$ the constraint is $\E b(T)e^{r_0^2T^2/2}=0$.
Cauchy--Schwarz after projecting off this exponential gives
\[
 (\E b(T))^2\le
 \left(1-\frac{\sqrt{1-2r_0^2}}{1-r_0^2}\right)\E b(T)^2
 \le .14 r_0\E b(T)^2 .
\]
For the last step rationalize the parentheses to obtain
$r_0^4/[(1-r_0^2)(1-r_0^2+\sqrt{1-2r_0^2})]$ and use
$r_0\le.51$. Also
$-3a/2\le M-3\le e^{a/2}-1$ by convexity and $e^{-a}\le1$.
We have $\E(e^{r_0 T S/2}-1)^2\le r_0^2$ since the quotient by
$r_0^2$ increases and at $.51$
\[
 \E e^{.51TS}
 =\frac{1+2\arcsin(.51)/\pi}{\sqrt{1-.51^2}}<1.58,
 \qquad
 \E e^{.51TS/2}\ge 1+.51/\pi .
\]
The first identity follows by a polar integral over a quadrant,
or the centered bivariate Gaussian quadrant probability.
Therefore
\[
 \E M(T,S)b(T)b(S)\le
 (.42+\sqrt{3.25})r_0\E b(T)^2 .
\]
Since $.42+\sqrt{3.25}<2.38$, this proves the strict inequality.

The planar radial operators are again compact on $L^2(m\,dG)$
since $m$ is bounded below and their squared kernels grow at most
as $C e^{r_0ts}$. The same transverse-degree argument gives a
gap independent of dimension for fixed $r_0$, off precisely the
rotations in $h^+$. Hence \eqref{C3:nlimit} forces $h^-$ to vanish
in norm asymptotically and $h^+$ to approach rotation fields.
The final gauge argument still applies because $D$ is bounded
below on $0\le t\le1$ and bounded above everywhere. This proves
the local assertion.

\paragraph{Ordinary comparison and continuation}\label{at:C3:11.2}
For $1/43\le r\le1/2$ the planar inequality \cite[eq.\ (53)]{H} gives
$Q_{-r}(f,g)\ge S_{-r}(C)$ for indicators by reflecting the
second partition. Its proof and Remark 10.1 give the equality
condition that both triples of radial fractions are almost
everywhere $(1/3,1/3,1/3)$. Equality then requires identical
sectors for $f$ and $g$. Indeed the angular minimization with
the negative kernel arranges arcs of the same label concentrically
in these coordinates. To see the strict conclusion, add
$\eta\cos(2\pi z)$ to $\exp(-t\cos(2\pi z))$ for
$0<\eta<te^{-t}$. The sum still increases on the half-circle,
so by rearrangement the cosine integral must itself be maximal.
The equality argument of Theorem~\ref{C3:thm} now applies to each
pair of radii, forcing arcs with shared fixed centers.

For $0<r<1/43$ the proof in \cite{H} invokes the earlier
negative result. See \cite[Section 9, beginning at (54)]{H0}
for the planar problem with the two mass vectors equal,
its comparison and the equality statement. The range there
extends to $.0234>1/43$.

By \cite[Lemma 7.3 and Theorem 7.9]{Hy}, minimizing $Q_r$ over pairs of indicator
partitions with masses agreeing label by label reduces to two
dimensions, including the structure of all minimizers. This
applies to $Q_{-r}$ by reflection for every $0<r<1$.
The value and equality statements transfer to fractional
partitions. In fact a minimizing pair exists in fixed dimension
by weak compactness and compactness of $T_{-r}$.
Freeze either side and fix the masses. The optimal face of the
linear assignment on the other side has indicator extreme points
by the opposite-perturbation argument at the start of this subsection.
One may thus replace each side in turn with an indicator.
Moreover if every optimal indicator pair consists of identical
sectors, the original pair must do so too. After replacing the
first side, every extreme optimizer for the second must equal
that first side, and the compact face is their closed convex hull.
Repeat with the original first side now that the second is known
to be an indicator.

There exists $r_1\in(1/2,.51)$ such that the same global comparison
and uniqueness hold for $0<r\le r_1$. Otherwise take nonsector
minimizing indicator pairs for a sequence $r\downarrow1/2$,
represented in the plane by dimension reduction. Weak compactness,
compactness of the noise operator and norm continuity in $r$
give a limiting minimizing fractional pair at $1/2$. By the
equality statement it is a pair of identical sectors. Thus
convergence is strong, which contradicts the local estimate.

\paragraph{Dimension reduction with finitely many test coordinates}\label{at:C3:11.3}
To handle near minimizers in varying dimensions, we first establish
rigidity on countable Gaussian products. Write $\check g(x)=g(-x)$
and $h=\check g$, so $Q_r(f,h)=Q_{-r}(f,g)$. Fix smooth, bounded
vector-valued tests $\phi,\psi$ of the first $m$ coordinates and set
$\ell(f,h)=\langle\phi,f\rangle+\langle\psi,h\rangle$.
For $0<r<1$, $\lambda>0$ and $\theta\ge0$ consider minimizing
\begin{equation}\label{C3:negpen}
 Q_r(f,h)-\lambda\big(S_r(f)+S_r(h)\big)-\theta\ell(f,h)
\end{equation}
over pairs with equal mass vectors. The minimum in dimension
$m+4$ bounds the objective from below in every finite dimension.

Indeed in each fixed dimension an optimal pair exists by compactness,
and each side must be an indicator by strict concavity when
the other side and the masses are fixed. Drop any labels of zero
mass. Take a unit vector $v$ perpendicular to the test coordinates
and to all first moments of both sides. Use axes with $v=e_1$
for the computation. With $H$ from \eqref{C3:transcross} at $\rho=r$
put $J=H(f,h)-\lambda H(f,f)-\lambda H(h,h)$.
Translate along $v$ as in Lemma~\ref{C3:penalty}. The linear scores
for minimizing on the two sides with fixed masses are
$T_r h-2\lambda T_r f-\theta\phi$ and
$T_r f-2\lambda T_r h-\theta\psi$, up to individual mass
multipliers. Each side minimizes its adjusted scores pointwise,
so the second derivative of its adjusted linear assignment under
translation is nonnegative. In Lemma~\ref{C3:penalty} the derivative
of the score enters through $L\partial_1$, and the tests have
zero derivative along $v$. Thus the second derivatives are
\[
 A_f=-r[H(f,h)-2\lambda H(f,f)],\qquad
 A_h=-r[H(f,h)-2\lambda H(h,h)] .
\]
In particular $A_f+A_h=-2rJ\ge0$.

Correct each mass vector separately by the tree procedure of
Lemma~\ref{C3:penalty}, with linear cost at most $C\eta t^2$.
By \eqref{C3:transcross} the quadratic terms divided by $t^2$
tend to $J$ when both sides move and to $-\lambda H(f,f)$
when only the first moves.
Minimality under simultaneous corrected translation, dividing by
$t^2$ and letting $t\to0$ and then $\eta\to0$, yields
\[
 0\le(A_f+A_h)/2+J=(1-r)J .
\]
Hence $J=A_f=A_h=0$. Translating only the first side now gives
$0\le A_f/2-\lambda H(f,f)$, forcing $H(f,f)=0$.
Likewise $H(h,h)=0$. The two functions therefore depend only
on the test coordinates and the combined span of the two moment
triples. Each triple sums to zero. A rotation fixing the test
coordinates puts this span inside the first $m+4$ coordinates,
proving the claim after padding if necessary.

\subparagraph*{Rigidity on a countable product.}
Condition both assignments on increasing finite initial segments.
This preserves the common mass constraint and gives convergence
in $L^2$. Thus the ordinary comparison for $0<r\le r_1$ and the
lower bound for \eqref{C3:negpen} pass to countably many inputs.

Suppose $Q_r(f,h)=S_{-r}(C)$. Put $\lambda=\theta^2$.
In dimension $m+4$ the minimum of \eqref{C3:negpen} as
$\theta\downarrow0$ is
\[
 S_{-r}(C)-\theta\max_{C'}\ell(C',\check C')+o(\theta),
\]
where $C'$ ranges over sectors in that dimension. Indeed weak
limits of minimizers are ordinary minimizing pairs by compactness
of $T_r$, hence reflected sector pairs. The self-interactions
are bounded, so bounding the unperturbed term from below and
testing at a maximizing sector gives the expansion. Comparing
with $(f,h)$, dividing by $\theta$ and passing to the limit gives
\[
 \ell(f,h)\le \sup_{C'}\ell(C',\check C'),
\]
now allowing sectors on arbitrary finite initial segments.
This holds for all $L^2$ tests by density, since the assignments
have norm at most one.

Choose $\psi=-\check\phi$ and use both signs of $\phi$. We obtain
$f=\check h$ for every minimizing pair. Thus $f$ must be an
indicator. Otherwise perturb it in opposite directions at fixed
masses, keeping $h$ fixed. Both perturbed pairs minimize by
linearity, contradicting this identity. Taking $\phi=f,\psi=0$ gives
$\sup_{C'}\langle f,C'\rangle=1$, so $f$ is an $L^2$ limit of
sectors. In particular $\mathcal B(f)=\mathcal B(C)$. The
first moment argument in Theorem~\ref{C3:quant} still applies,
since the three linear scores span at most a plane, and yields
that $f$ is itself a sector partition.

\paragraph{Global stability}\label{at:C3:11.4}
Suppose Theorem~\ref{C3:neg} fails for $0<r\le r_1$. Take pairs
with positive denominator and ratio tending to zero, passing
to a subsequence with converging $r$. The local estimate
forces $d_2$ to stay bounded away from zero.

If $r\to0$, the first-order Hermite expansion, uniform by
$\sum_i\|f_i\|_2^2,\sum_i\|g_i\|_2^2\le1$, gives
\[
 Q_{-r}(f,g)-S_{-r}(C)
 =\zeta+r\left(\mathcal B(C)
     -\sum_i m_i(f)\cdot m_i(g)\right)+O(r^2).
\]
The bracket is nonnegative by the first moment bound in
Theorem~\ref{C3:quant}. Since $d_2\le4$, division by $r$
gives $\zeta/r\le o(1)(\zeta/r+16)+O(r)$. Thus $\zeta/r\to0$
and the bracket tends to zero. Both first moment energies approach their maximum and
the moment triples approach each other by the squared distance
identity. Rotating both triples into four dimensions and
using the limiting winning gaps as in Theorem~\ref{C3:quant}
gives $d_2\to0$.

Otherwise let $r$ denote the positive limiting correlation.
The deficits tend to zero since the denominators are bounded.
We can fix the correlation at $r$ by dimension-free operator
norm continuity. Fix a free ultrafilter $\mathcal U$.
Use the construction through the paragraph
\emph{The limiting assignment} in Section~\ref{at:NC:2} simultaneously to
$f_j$ and $h_j=\check g_j$, using the same Gaussian generators.
This part of that construction works for arbitrary label counts
and does not use the endpoint comparison. It gives fractional assignments $F,H$ on countably many
independent normals with equal mass vectors. For coordinate
correlations $\Sigma_b=r^{d_b}$, where $d_b\ge1$ is the degree
of generator $b$, one has
\[
 \langle F,T_\Sigma H\rangle
   =\lim_{\mathcal U} Q_r(f_j,h_j)=S_{-r}(C).
\]
Indeed the construction preserves inner products in each degree
by polarization. The omitted terms above degree $D$ cost at
most $r^{D+1}$ by Cauchy--Schwarz. In particular the joint Gram
matrix of both moment triples has ultralimit given by the
coefficients of $F,H$ in the variables with $d_b=1$.

Smooth both assignments independently in coordinate $b$ at
correlation $r^{(d_b-1)/2}$. Their ordinary pairing at $r$
is the displayed value by composition, and the masses are
unchanged. By countable rigidity the results are reflected
sectors. Both have squared norm one, so Parseval forces $F,H$
to ignore the variables with $d_b>1$, since smoothing strictly
decreases every nonconstant component there. Thus the two
original moment energies tend to $\mathcal B(C)$ along the
ultrafilter, with opposite moment triples for $f_j,h_j$ in
the limit. Undoing reflection gives matching triples for
$f_j,g_j$. The same argument as at zero gives
$\lim_{\mathcal U}d_2(f_j,g_j)=0$, contradicting the local
estimate and proving Theorem~\ref{C3:neg}.

\Needspace{9\baselineskip}
\subsection{Conditional moments in degree two}\label{sec:P2}

\subsubsection{Two bounds for the first-degree loss}\label{at:P2:1}
For the positive comparison take $5\le k\le15$ and a balanced fractional
partition $f$ as on page~\pageref{intro:ranges}. Write $E_j,A_j$ for the degree-$j$
Hermite energies of $f,C$. With $G_i$ independent standard normals put
\[
 n=k-1,\quad p=n/k,\quad M_*=\max_i G_i,\quad \mu=\EE M_*,
 \quad m=\mu/\sqrt p,\quad F=A_1=\mu^2/n .
\]
The relevant quantities are the normalized centroid lengths $r_i$,
their mean squared deviation $v$ and the relative first-degree loss $\xi$,
\[
 b_i=\EE[f_i(X)X],\qquad
 r_i=k\|b_i\|/m,\quad v=k^{-1}\sum_i(r_i-1)^2,\quad
 \xi=1-E_1/F.
\]
Here $X$ is the full standard Gaussian input. We first give the
common calculation. The conditional estimates in Section~\ref{at:P2:2} also
hold for every $k\ge16$ and are used in Section~\ref{sec:K}. Section~\ref{sec:PR} improves it by removing radial
terms from two variances without changing the projections of interest.

\begin{theorem}\label{P2:positive}
Let $(A,B,I)$ be the output of \texttt{result(k,r)} in
\texttt{envelope.py}, with $r$ a rational string and any admissible
optional parameters. For $0<\rho\le r$, $S_\rho(f)\ge S_\rho(C)$ implies
\[
 F\xi\le\min\{I,A+Bv\}.
\]
Every admissible choice applies simultaneously. Use upper endpoints
of interval outputs.
\end{theorem}

\subsubsection{The conditional moments}\label{at:P2:2}
Let $u_i$ be unit vectors along $b_i$ in an $n$-space containing
the centroids (pad if necessary). Choose arbitrary directions there
for zero rows, with zero sum if all vanish. For $J$ drawn with
probabilities $f_i(X)$ put
\[
 y_i=\la u_i,X\ra,\quad Y=y_J,\quad T_0=\max_i y_i,\quad
 Y_*=(M_*-\bar G)/\sqrt p,\quad m_j=\EE Y_*^j.
\]
If some $r_i>0$, then $\sum_i r_i y_i=0$ implies $T_0\ge0$.
If all $r_i=0$, the same conclusion follows from our choice
$\sum_i u_i=0$. Mulgund's maximum comparison
\cite[Theorem 1.1]{max} gives
$Y\le T_0\le_{\rm st}Y_*$. As $\EE Y=m\sum_i r_i/k$ and
$E_1/F=\sum_i r_i^2/k$,
\[
 \Delta=m-\EE Y=m(\xi+v)/2\ge0.
\]

\subparagraph*{Transverse components.}
Fix a label $i$. Decompose $X=xu_i+Z$ with $x$ standard normal
independent of $Z$. Denote the normal density, distribution function
and upper tail by $\ph,\Phi,Q$. Define
\[
 U_i(Z)=\EE_x f_i(xu_i+Z),\quad
 V_i(Z)=\EE_x x f_i(xu_i+Z),\quad
 q_i=k\EE[f_i y_i^2]-m_2 .
\]
The linear projection of $U_i$ on the $Z$ variables vanishes
because the centroid is parallel to $u_i$. Thus, for any $t>0$,
\begin{equation}\label{P2:decomp}
 E_2\le\sum_i\left[
 \operatorname{Var}(U_i)+\operatorname{Var}(V_i-tU_i)
 +\frac{(m_2-1+q_i)^2}{2k^2}\right].
\end{equation}
Indeed the three pieces of degree two use respectively the transverse
quadratic projection, the transverse linear projection times $x$,
and the scalar coefficient of $(x^2-1)/\sqrt2$.

For $K(x,y)=1+(x-t)(y-t)$ put
\[
 T(x)=2\int_x^\infty K(x,y)_+\ph(y)\,dy
 =2[(1+t^2-tx)Q(x)+(x-t)\ph(x)]+R(x),
\]
where $R(x)=0$ for $x\ge t$ and otherwise
\[
 b=t+1/(t-x),\qquad R(x)=2(t-x)[\ph(b)-bQ(b)].
\]
For fixed $Z$, expand $U_i^2+(V_i-tU_i)^2$ as a double integral
and integrate over $x\le y$ with factor two. Use
$K(x,y)f_i(xu_i+Z)f_i(yu_i+Z)\le K(x,y)_+ f_i(xu_i+Z)$.
Averaging and summing gives an upper bound $\EE T(Y)$.
The squared means sum to $(1+t^2)/k+E_1-2t\EE Y/k$. Consequently
\begin{align}
 E_2\le{}&\EE T(Y)-(1+t^2)/k-F+F\xi+2t(m-\Delta)/k\notag\\
 &+\frac{(m_2-1)^2}{2k}
 +\frac{m_2-1}{k}(\EE Y^2-m_2)
 +\frac{1}{2k^2}\sum_i q_i^2 .
 \label{P2:triangle}
\end{align}

\subparagraph*{Axial components.}
Put $x_i=m(r_i-1)$, so $\sum_i x_i/k=-\Delta$ and
$\sum_i x_i^2/k=m^2v$. For $s>0$ set
$w_i=k\EE[f_i(y_i^2-s y_i)\1_{y_i<0}]$.
Both this subsection and Section~\ref{sec:PR} use bounds of the form
\begin{equation}\label{P2:range}
 p_0 x_i-D_0\le q_i\le A_0+s x_i+w_i,\qquad
 q_i+s x_i\le U_0,\qquad A_0=sm+kQ(s)-m_2 .
\end{equation}
The first upper bound follows by discarding $y^2-sy\le0$ on
$[0,s]$ and integrating against $\ph$ above $s$, which gives $Q(s)$.
For the present test take $\ph(s)=m/k$ and $p_0=2m$,
$D_0=m_2-m^2$, by Jensen under density $k f_i$, dropping $x_i^2$.
With $b_0=\Phi^{-1}(1-1/(2k))$, $b_1=\Phi^{-1}(1-1/k)$ take
\[
 U_0=1+2kb_0\ph(b_0)-m_2+s(k\ph(b_1)-m).
\]
Indeed the two tails and the upper half-line of mass $1/k$
maximize the second and first moments respectively.

Choose $\kappa,\beta$ real, $M>\max(p_0^2,s^2)$ and set
\begin{align*}
 2kc&=\max\left\{
 D_0^2+\kappa D_0+\frac{(p_0(2D_0+\kappa)+\beta)^2}{4(M-p_0^2)},
 A_0^2-\kappa A_0+\frac{(s(2A_0-\kappa)-\beta)^2}{4(M-s^2)}\right\},\\
 2k\tau&=U_0+A_0-\kappa,\qquad 2k\lambda=\kappa+2(m_2-1).
\end{align*}
Require $\tau,\lambda>0$. Then
\begin{equation}\label{P2:quad}
 q_i^2-\kappa q_i\le 2kc+\beta x_i+M x_i^2+2k\tau w_i .
\end{equation}
At $p_0x_i-D_0$ and $A_0+s x_i$ this holds without the last term
by completing squares, hence also between them by convexity. Above
$A_0+s x_i$ the increase is
$(q_i-A_0-s x_i)(q_i+A_0+s x_i-\kappa)\le2k\tau w_i$ by
\eqref{P2:range}, even if the two endpoints are reversed.

\subsubsection{A scalar majorant}\label{at:P2:3}
Define
\[
 g(y)=T(y)+\lambda y^2+\tau(y^2-s y)\1_{y<0}.
\]
We need $L,c_h$ such that
\begin{equation}\label{P2:mono}
 \EE g(Y)\le \EE g(Y_*)+L\Delta+c_h.
\end{equation}
For $y<t$ we have $R'(y)=-2(\ph(b)-tQ(b))\le0$.
The derivative of $T-R$ is $-2[tQ(y)+(y-t)^2\ph(y)]$.
Thus for $y\ge0$, $g'(y)\ge-L$ at differentiability points if
\[
 L\ge t+2(t^2+2/\exp(1))\ph(0)+2\ph(t+1/t).
\]
Indeed $b\ge t+1/t$ where needed and
$(y-t)^2\le y^2+t^2$ there.

Write $G(x)=g(-x)$ for $x\ge0$. This is increasing since
\[
 G'(x)=2[t\Phi(x)+(x+t)^2\ph(x)+\ph(b)-tQ(b)]
           +2\lambda x+\tau(2x+s),\quad b=t+1/(t+x).
\]
For $b\ge t$ the expression $\ph(b)-tQ(b)$ decreases in $b$.
Take $h>2$, $e=.1$. To ensure $G(x)\le G(0)+Lx$ on $[0,h]$,
include in $L$ the derivative upper bound on $[0,e]$
\[
 2[t\Phi(e)+(e+t)^2\ph(0)+\ph(t)-tQ(t)]+2\lambda e+\tau(2e+s)
\]
and the maximum of $(G(u)-G(0))/l$ over the 3000 equal subintervals
$[l,u]$ of $[e,h]$. For $x\ge h$ the function $(x+t)^2\ph(x)$
decreases. Hence, with
\[
 b_h=\big(2[t+(h+t)^2\ph(h)+\ph(t)-tQ(t)]
                  +2(\lambda+\tau)h+\tau s-L\big)_+ ,
\]
integration of the derivative gives
\[
 G(x)\le G(0)+Lx+b_h(x-h)_++(\lambda+\tau)(x-h)_+^2
 \quad(x\ge0).
\]
The function equal to $g(y)+Ly$ for $y\ge0$ and $g(0)$ for
$y<0$ is nondecreasing. Apply stochastic domination to it, use
$Y_*\ge0$ and bound both remaining tails of $-Y$ by summing over
the $k$ scores. This proves \eqref{P2:mono} with
\[
 c_h=k\{b_h[\ph(h)-hQ(h)]
        +(\lambda+\tau)[(1+h^2)Q(h)-h\ph(h)]\}.
\]

\subparagraph*{Second-degree estimate.}
Define
\begin{align*}
 D_t&=\EE T(Y_*)-(1+t^2)/k-F+2tm/k+(m_2-1)^2/(2k)-A_2,\\
 K_0&=L-2t/k-\beta/(2k),\qquad C_0=D_t+c+c_h,\\
 C_v&=M m^2/(2k)+K_0m/2,\qquad C_\xi=F+K_0m/2 .
\end{align*}
An upper bound for $D_t$ suffices. Summing \eqref{P2:quad} in
\eqref{P2:triangle} and using \eqref{P2:mono}, $Y_*\ge0$ and
$\Delta=m(\xi+v)/2$ gives
\begin{equation}\label{P2:second}
 E_2-A_2\le C_0+C_v v+C_\xi\xi .
\end{equation}

\subsubsection{Bounding the higher degrees}\label{at:P2:4}
For $0<|\theta|<1$ put
\[
 J(\theta)=\frac{k}{2\pi}\int_0^{\arcsin\theta}
 \exp\left(-\frac{b_1^2}{1+\sin y}\right)dy,\quad
 B_\theta=\frac{J(\theta)/\theta-F}{\theta}-A_2 .
\]
Borell's two-set inequality bounds $\sum_{j\ge1}\theta^j E_j$
above by $J(\theta)$ for $\theta>0$ and below for $\theta<0$
by reflection and complementation. The integral is $k$ times the
excess over independence for a half-line, obtained by integrating
the correlation derivative. For fractional cells, threshold each
using separate independent extra Gaussian coordinates.

For $0<r<.3$ under the comparison assumption, $F\xi\le\sum_{j\ge2}
\rho^{j-1}(E_j-A_j)$. Bounding the competitor's degrees $j\ge2$
by $\rho[J(.6)/.6-E_1]/.6$ and retaining $A_2$ gives
$I=rB_{.6}/(1-r/.6)$. Both sharper tests have the form
\[
 (1-u)F\xi\le w(E_2-A_2)+H.
\]
\begin{itemize}
\item For $0<r<\min(.3,\theta/2)$, $0<\theta<1$, use
$\sum_{j\ge3}\rho^{j-1}E_j\le(\rho/\theta)^2
[J(\theta)/\theta-E_1-\theta E_2]$ and retain $A_3$. Thus
\[
 u=\rho^2/\theta^2,\quad w=\rho(1-\rho/\theta),\quad
 H=\rho^2(B_\theta/\theta-A_3).
\]
\item With \texttt{odd=True} or in Section~\ref{sec:PR}, put $\theta_o=.82$,
\[
 B_o=\frac{(J(\theta_o)-J(-\theta_o))/(2\theta_o)-F}{\theta_o^2}-A_3,
 \qquad B_e=1-1/k-F-A_2-A_4 .
\]
Subtracting the Borell bounds controls the odd levels $j\ge3$
by $\rho^2(B_o+F\xi/\theta_o^2)$ after retaining $A_3$.
For even $j\ge4$, $\sum_{j\ge0} E_j\le1$ gives at most
$\rho^3[B_e+F\xi-(E_2-A_2)]$ after retaining $A_4$. Hence
\[
 u=\rho^2/\theta_o^2+\rho^3,\qquad
 w=\rho(1-\rho^2),\qquad H=\rho^2B_o+\rho^3B_e.
\]
\end{itemize}
Insert \eqref{P2:second}. At $\rho=r$ set
\[
 X_0=1-u-wC_\xi/F,\qquad A=(w C_0+H)/X_0,\qquad B=w C_v/X_0 .
\]
Check $C_0,C_v,C_\xi,X_0>0$, $B_{.6}>.6 A_3>0$ and either
$B_\theta>\theta A_3$ or $B_o,B_e>0$ as appropriate. Since
$u,w,H$ increase on $(0,r]$, the endpoint bounds apply
throughout. This proves Theorem~\ref{P2:positive}.

\subsubsection{Numerical details}\label{at:P2:5}
The reference moments $\mu,\nu=\EE M_*^2$, $m_2=(k\nu-1)/n$ and
$A_2,A_3,A_4$ are evaluated by the formulas for the regular
partition in Section~\ref{at:N56:4}. The same formulas
hold through fifteen labels. For the additional integrals, put
$b=\sqrt{1-1/n}$ and $W=M_*/\sqrt p$. Then
$W$ has the law of $Y_*+Z/\sqrt n$ for an independent standard
normal $Z$. Gaussian convolution and integration by parts give
\begin{align*}
 Q_*&=\EE Q(Y_*)=\EE Q(W/b),&
 f_*&=\EE\ph(Y_*)=\EE \ph(W/b)/b,\\
 Q_1&=\EE[Y_*Q(Y_*)]=\EE[WQ(W/b)]+f_*/n,&
 f_1&=\EE[Y_*\ph(Y_*)]=\EE[W\ph(W/b)]/b^3.
\end{align*}
Thus $\EE(T-R)(Y_*)=2[(1+t^2)Q_*-tQ_1+f_1-tf_*]$.
For $R$ use its monotonicity and $R(t)=0$.
On the grid $x_i=t i/200$, let $P_i$ bound
$\PP(Y_*\le x_i)$ from above by the distribution recursion of
Section~\ref{sec:N79} with cutoff $t$ and $200$ intervals. Summing
$P_i[R(x_{i-1})-R(x_i)]$ for $1\le i\le200$ gives an upper bound for
$\EE R(Y_*)$.

In \path{positive/degree/} run \texttt{python3 envelope.py} with assertions enabled and
\texttt{python-flint} 0.9.0. The computation uses real and complex
ball arithmetic with 128-bit precision. Integrate the one-dimensional
expectations over the independent maximum on $[-14,14]$ and add
$10^{-26}$ in radius per integral. As in Section~\ref{sec:N56}, all
integrands outside this interval have absolute value at most
$10^4|x|^5\ph(x)$ for $5\le k\le15$. The default values are
$\theta=.7$, $M=16$, $\kappa=A_0-D_0$, $h=4.2$.
\[
\begin{array}{c|rrrrrr}
 k&5&6&7&8&9&10\\\hline
 t&.75&.85&.93&1&1.06&1.11\\
 \beta&-.422&-.472&-.520&-.568&-.614&-.660\\\hline
 k&11&12&13&14&15&\\\hline
 t&1.15&1.20&1.23&1.27&1.30&\\
 \beta&-.706&-.753&-.801&-.849&-.899&
\end{array}
\]
The optional arguments \texttt{ts}, \texttt{Ms}, \texttt{bs},
\texttt{kap0}, \texttt{hs}, \texttt{theta} set, respectively,
$t,M,\beta,\kappa-(A_0-D_0),h,\theta$. The first three are supplied
together. The checks in the function implement the preceding
inequalities for any such parameters satisfying the sign and range
conditions.

\Needspace{9\baselineskip}
\subsection{Refinement using the radial coordinate}\label{sec:PR}

\subsubsection{The radial refinement}\label{at:PR:1}
Use Section~\ref{sec:P2} throughout. A radial polynomial orthogonal to the
degree being estimated can reduce the variance in the transverse
bound. For the winning label homogeneity then converts the
correction to a polynomial of one Gaussian maximum.

\begin{theorem}\label{PR:thm}
Under the assumptions of Theorem~\ref{P2:positive}, its bound
$F\xi\le\min(I,A+Bv)$ holds also with the outputs $(A,B,I)$
of \texttt{result(k,r,pars)} in \texttt{radial\_profile.py}
for every parameter tuple passing the checks below.
\end{theorem}

\subsubsection{Conditional variances}\label{at:PR:2}
Let $R$ be the projected Gaussian length in the $n$-space of the
$u_i$, and set $d=n-1$. For each fixed $i$, $q=R^2-y_i^2$ has law
$\chi^2_d$ and depends only on the transverse variable $Z$.
For $q\ge0$ set
\[
 H(q)=q^2-2(d+2)q+d(d+2),\qquad H_1(q)=q-d.
\]
By rotation invariance and chi-square moments, $H,H_1$ have pure
Hermite degrees four and two and squared norms $8d(d+2),2d$.
For $0<t<2$, $0<a<.005$, $0<b<.02$ replace the arguments
$U_i,V_i-tU_i$ of the two variances in Section~\ref{at:P2:2} by
\[
 U_i-aH(q),\qquad V_i-tU_i+bH_1(q).
\]
Their quadratic and linear projections, respectively, are unchanged.
Expanding adds $\EE P_R(Y)+K_*$ to the triangle bound, where
\begin{align*}
 K_*&=k\big(8d(d+2)a^2+2db^2\big),\quad q_R(y)=R^2-y^2,\\
 P_R(y)&=-2aH(q_R(y))+2b(y-t)H_1(q_R(y)).
\end{align*}

\subparagraph*{Axial terms.}
Use the axial bounds of Section~\ref{at:P2:2}
with $0<l<u$, $0<s<2$, $w>0$, $p_0=l+u$, $c_*=w(w+s)$ and
\begin{align*}
 D_0&=m_2-p_0m+lu+k\{u\ph(l)-l\ph(u)-(1+lu)(\Phi(u)-\Phi(l))\},\\
 U_0&=c_*+k\{(1-c_*)[Q(w)+Q(w+s)]+(w+s)\ph(w)+w\ph(w+s)\}
                  -m_2-sm .
\end{align*}
Indeed $q_i\ge p_0x_i-D_0$ by integrating the negative part
of $(y-l)(y-u)$ on $[l,u]$ with $0\le f_i\le1$.
For $q_i+s x_i\le U_0$ integrate the positive part of
$y^2+s y-c_*$ on $(-\infty,-w-s]\cup[w,\infty)$.
The bound with $A_0$ and the square completion are unchanged.
Require $M>\max(p_0^2,s^2)$ and $0<\lambda,\tau<1$.

\subsubsection{An assignment comparison}\label{at:PR:3}
Put
\[
 g(y)=T(y)+\lambda y^2+\tau(y^2-s y)\1_{y<0},\qquad
 F_R(y)=g(y)+Ly+P_R(y).
\]
Use the derivative bound of Section~\ref{sec:P2} on
$y\ge0$, namely $T'(y)\ge-P$ with
\[
 P=t+2(t^2+2/\exp(1))\ph(0)+2\ph(t+1/t).
\]
For $0\le y\le R$ we have
\[
 F_R'(y)\ge L-P-2bd+(2\lambda-8a(d+2)+4bt)y-4by^2 .
\]
This follows by discarding the term $(8ay+2b)q_R(y)\ge0$.
Require the displayed quadratic to be positive at $0,8$
and its linear coefficient positive. By concavity the derivative is
then nonnegative through $8$. Passing from $\max(Y,0)$ to $T_0$
costs at most
$4bk\int_8^\infty y^2 Q(y)\,dy\le4bk\ph(8)$ in expectation.

\subparagraph*{Negative assignments.}
For $y_i=-x<0$ let $W=R^2-y_i^2$, which conditionally has the
$\chi^2_d$ law. Direct expansion gives
\begin{align*}
 F_R(-x)-F_R(0)&=C(x)+D(x)(W-d),\\
 C(x)&=g(-x)-g(0)-Lx-8ax^2+2ax^4+2btx^2,\\
 D(x)&=4ax^2-2bx.
\end{align*}
Summing the positive part over labels bounds the cost of passing
from $Y$ to $\max(Y,0)$ by
\[
 k\int_0^\infty\ph(x)\EE[(C(x)+D(x)(W-d))_+]\,dx.
\]
The part on $[0,10]$ is bounded above by $E_-$ as detailed below.
For $x\ge10$, the integrand before multiplying by $k\ph(x)$
is bounded by $100x^4$ using $0<t,s<2$, the bounds on $a,b$,
$\lambda,\tau<1$, $L>0$ and $\EE|W-d|\le\sqrt{2d}$.
Thus the omitted tail and $4bk\ph(8)$ together cost less than
$10^{-11}$ for $k\le15$.

\subparagraph*{The maximizing label.}
Since $T_0$ is homogeneous of degree one in the projected Gaussian,
\[
 \EE[R^2 T_0^j]=(n+j)\EE T_0^j
\]
by the independence of the projected radius and direction.
Use this identity and $\EE R^4=n(n+2)$ to obtain
\[
 \EE F_R(T_0)=\EE[g(T_0)+LT_0+P_*(T_0)],\quad
 P_*(y)=-2a(y^4-2y^2-1)+2b(2y-y^3-t+ty^2).
\]
On $y\ge0$ the derivative of $g(y)+Ly+P_*(y)$ is at least
\[
 L-P+4b+(2\lambda+8a+4bt)y-6by^2-8ay^3.
\]
Require positivity at a chosen $h>2$. This cubic is positive at
zero and concave for $y\ge0$, so the derivative is nonnegative
up to $h$. Use stochastic domination $T_0\le_{\rm st}Y_*$
and an increasing coupling. The loss above $h$ is at most
\[
 k\int_h^\infty(8ay^3+6by^2)Q(y)\,dy
 \le E_+=k\{8a(h\ph(h)+Q(h))+6b\ph(h)\}.
\]
We have used $\PP(Y_*\ge y)\le k Q(y)$ since $Y_*$ is the
maximum of $k$ standard normal scores.

Combining these estimates yields
\[
 \EE[g(Y)+P_R(Y)]+K_*
 \le \EE g(Y_*)+L\Delta-J,
\quad
 J=-\EE P_*(Y_*)-K_*-E_--E_+-10^{-11}.
\]
The needed moments are
\[
 m_3=\EE[(\sqrt{k/n} M_*)^3]-3m/n,\qquad
 m_4=\EE[(\sqrt{k/n} M_*)^4]-6m_2/n-3/n^2,
\]
by independence of the centered scores and their mean.

\subsubsection{Conclusion and numerical details}\label{at:PR:4}
The last comparison replaces $c_h$ in Section~\ref{sec:P2} by $-J$,
so $C_0=D_t+c-J$, with $K_0,C_v,C_\xi$ given by the same
formulas. Use the odd-degree bound there. Check $K_0>0$,
$0<r<.1$ and all its positivity conditions. The initial bound
$I$ is unchanged. This proves Theorem~\ref{PR:thm}.

The file \path{positive/k56/radial_profile.py} imports \path{positive/degree/envelope.py}.
Its parameters, supplied as decimal strings, are $t,l,u,M,\beta,\kappa,s,L,a,b,w,h$.
The defaults are $h=4.2$, $w=.95$ for $k=5$ and $1.04$ otherwise.
The Section~\ref{sec:P2} quadrature on $[-14,14]$ with $10^{-26}$ tail
allowance also covers the factor $(\sqrt{k/n}\,x)^4$.

To compute $E_-$, use panels $[x,y]$ of length $1/1500$ through
10. Bound $\ph$ by the left endpoint. Bound $g(-\cdot)$ above
by $g(-y)$ by monotonicity (Section~\ref{sec:P2}) and use the appropriate
endpoint for each other monomial of $C$. Enclose $D$ by
$[4ax^2-2by,4ay^2-2bx]$. The expectation of the positive part is
increasing in $C$ and convex in $D$, so it suffices to use the upper
$C$ and each endpoint for $D$. For $D\ne0$ put
$z=\max(0,(d-C/D)/2)$, $\nu=d/2$. The integral of
$C+D(W-d)$ over $W>2z$ equals
\[
 B_0=C\frac{\Gamma(\nu,z)}{\Gamma(\nu)}
       +2D\frac{z^\nu e^{-z}}{\Gamma(\nu)} .
\]
Thus the positive part has expectation $B_0$ if $D>0$ and
$C-B_0$ if $D<0$. The code evaluates the ratio by the usual
incomplete gamma recurrence from $\nu=1$ or $1/2$.
When the sign is uncertain use $C_++|D|\sqrt{2d}$.
All quantities governing the comparisons use ball arithmetic.

\Needspace{9\baselineskip}
\subsection{Five and six balanced cells}\label{sec:P56}

\subsubsection{The global estimate}\label{at:P56:1}
Use Section~\ref{sec:N56}'s centroid notation for a balanced assignment,
writing $\ell_i u_i$ for its centroid vectors, $s=\sqrt{k/n}$,
$m=s\mu$, $v=m/k$, $F=kv^2$, $Y=m-\sum_i\ell_i$,
$V=\sum_i(\ell_i-v)^2$ and $Z=\tr C_u^2-k^2/n$ for the Gram
matrix $C_u$ of the unit directions. Use $D$ as on page~\pageref{intro:map}.
\begin{theorem}
If $0<\rho\le r$ and $S_\rho(f)\ge S_\rho(C)$, then
$D<.0105$ at $(k,r)=(5,.052)$ and $D<.0069$ at $(6,.039)$.
\end{theorem}
Since $F\xi=2vY-V$ and the length variance in Section~\ref{sec:PR} is
$V/F$, each output $(A,B,I)$ there gives
\begin{equation}\label{P56:profile}
 2vY-GV\le E .
\end{equation}
Use $(E,G)=(I,1)$ for row zero and $(A,1+B/F)$ for the following
parameter rows with default $w,h$. The letters in the table are
local to the radial test.
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{cc|rrrrrrrrrr}
 k&\text{row}&t&l&u&M&\beta&\kappa&s&L&a&b\\\hline
 5&1&.445&.719&1.76&7.285&-.189&-.202&.914&2.78&.00275&.01431\\
  &2&.487&.741&1.857&8.71&-.135&-.176&.909&2.93&.00303&.01422\\
  &3&.538&.787&2.09&13.95&-.099&-.126&.924&3.07&.00304&.01301\\
 6&1&.514&.822&1.744&7.75&-.11&-.238&1.019&2.9&.00211&.01279\\
  &2&.621&.861&1.946&10.23&-.147&-.159&1.031&3.17&.00213&.01027\\
  &3&.684&.903&2.121&15.43&-.276&-.092&1.033&3.34&.00218&.00875\\
  &4&.703&.916&2.203&28.79&.097&-.103&1.045&3.40&.00219&.00826
\end{array}
\]}

\subsubsection{Width bounds}\label{at:P56:2}
For the priced lines of Section~\ref{at:N56:3}, balance gives
\begin{equation}\label{P56:width}
 \sum_i(b_i\ell_i+sJ_{b_i,\pi_i})+s\Gamma_d\le0 .
\end{equation}
Use a common grid $d$ with independent choices of lines.
For $d=0$ use that subsection's full grid, cutoff $-.55$ and
$\Gamma_0=0$. For $d>0$ use $b=j/100$, $j=100-d,102-d,\ldots,100+d$,
$\pi=b-1$ and cutoff $-1.8$ in both integrals defining $J_{b,\pi}$.
Indeed $w(-1.8)+\pi>0$ for $w(x)=x+\ph(x)/\Phi(x)$, and the
upper tail allowance is unchanged.

Use $d>0$ only when $Z\ge z$, where $z=.70$ for five labels,
$.58$ for six. For $b_\pm=1\pm d/100$, the rescaled
covariance inequality of Section~\ref{at:F67:6.2} gives
\[
 \|R_b-I\|_F^2\ge
 \left(\frac{nb_-^2}{1+nb_-^2}\right)^2
 \left(z-\frac{k}{n^2}\max_{b\in\{b_-,b_+\}}
                  (b^{-2}-1)^2\right)>.59^2
\]
for every nonzero $d$ below. Here $R_b$ is the correlation matrix
of the priced scores with variances $\sigma_b^2=b^2/s^2+1/k$.

\subparagraph*{Integration of the correction.}
Use the centered Laplace estimate of Section~\ref{sec:F8} in the form
of Section~\ref{at:F67:6.1}, valid for both $k$ by Section~\ref{sec:N56}.
On each integration panel we may attenuate to
any $h$ in $\{.47,.49,\ldots,.59\}$. For the notation
$M_2,Z_d,P_*,\Delta_*,r_*$ there (the subscript of
$Z_d$ there is unrelated to the grid index), put
\[
 u(t)=\frac{\ph(t)}{\Phi(t)}w(t),\quad
 y_i=w^{-1}\big((w(x)+\pi_i)/\sigma_{b_i}\big).
\]
Let $u_*$ be a nonnegative lower bound for all $u(y_i)$ over the
panel and grid. The log probability bound permits the additive
correction
\begin{equation}\label{P56:cor}
 h^2\left[\frac{u_*^2/4-Z_d}{1+h^2 M_2^2/4}
       -\frac{h^2 P_*^2}{2\Delta_*(1-r_*)}\right]
\end{equation}
when the positivity checks of the centered estimate hold. The sum
of the squared entries of the normalized off-diagonal matrix is
one, which justifies the use of $u_*^2$. Keep the greatest certified
correction or zero on each panel and integrate against $\Phi(x)^k$
using the left endpoint for the weight. This defines $\Gamma_d$
in \eqref{P56:width}. The bound uses $e^a\ge1+a$ on the complete
log probability difference, as for the rescaled estimate of
Section~\ref{sec:F67}.

\subsubsection{Scalar certificate}\label{at:P56:3}
Put $J_d(t)=\max_{b,\pi}(bt+sJ_{b,\pi})$ over the specified
grid. By \eqref{P56:profile} and \eqref{P56:width}, for $\eta>0$,
\[
 \sum_i\left[-2v(\ell_i-v)-G(\ell_i-v)^2
             +\eta J_d(\ell_i)\right]\le E-\eta s\Gamma_d.
\]
By the half-line bound $\ell_i\le\ph(\Phi^{-1}(1/k))$, start with
$[0,.28]$ for five labels and $[0,.25]$ for six. On each closed
$.0001$ panel use one price line proposed numerically. Check both
endpoints by ball arithmetic and round the minimum down to units
of $10^{-11}$, valid by concavity. Discard the panel if this bound
plus $n$ times the least remaining bound exceeds the right side
rounded up in the same units.

Apply the following triples (moment row, $d$, $\eta-2v$)
in order, stopping if the panel set becomes empty.
\[
\begin{array}{c|ll}
 &k=5&k=6\\\hline
 \text{Initial}&(0,0,-.05),(1,0,-.03)&
   (0,0,-.05),(1,0,-.02),(2,0,.02)\\
 Z\ge z&(2,16,-.005),(1,16,-.045)&
   (2,12,-.01),(1,12,0),(3,12,-.01)\\
 &(3,6,0)&(1,12,-.02),(3,12,.005),(3,4,0)\\
 &&(1,0,-.05)
\end{array}
\]
The additional tests leave no panel, proving $Z<z$.

Return to the panels surviving the initial tests. Let $u$ be their
largest right endpoint. Take moment row 1, $\eta=.36$ for $k=5$
and $.275$ for $k=6$, $w_0=2v-\eta>0$ and $C_0=1.25$. If $J$
lower bounds
\[
 -\eta(t-v)-(G+C_0w_0)(t-v)^2+\eta J_0(t)
\]
on all these panels, then $Y+C_0 V\le U=(E-kJ)/w_0$.
Check $U<m$ and $C_0\ge s^2(v+u+U/k)/(2(m-U)^2/k)$.
The polar bound of Section~\ref{sec:N56} with its increasing function
$g$ now gives
\[
 D\le v(U+s g(z)u).
\]
The verifier checks the strict bounds in the theorem.

\subparagraph*{Reproduction.}
In \path{positive/k56} run
\texttt{python3 positive56.py ../degree/envelope.py} with
assertions enabled. The helper \texttt{positive\_width.py} uses
Section~\ref{sec:N56}'s price integration and rounding with the stated cutoffs.
For \eqref{P56:cor} use orders through
16, and integrate on $[-.5,3]$ in steps of $1/120$ for five labels
and $1/140$ for six. On $[-1,6]$ in steps of $1/2200$, tabulate
the moment bounds on each closed interval by the recurrences of
Section~\ref{sec:F8}. For each retained integration panel, enclose
the full range of the transformed thresholds $(w(x)+\pi)/\sigma_b$
over its grid and require it to be in $[.54,5.9]$. Enclose the inverse
images in the moment table, checking both inequalities against
the monotone $w$. Use the componentwise maxima of the moment bounds
on every intervening interval, including the bound on $-u(y_i)$
that supplies $u_*$. This single enclosure for all labels is used
for each candidate $h$. No saved numerical tables are needed.

\Needspace{9\baselineskip}
\subsection{Line estimates and ten through fifteen balanced cells}\label{sec:P10}

\subsubsection{Two weighted three-moment inequalities}\label{at:P10:1}
For seven through fifteen labels the gap from the second score to
the receiving label offsets part of the quadratic cross term. The
line estimate below has two versions. The first controls a fixed
fraction of the full linear energy. The second, used in Section~\ref{sec:P79},
gives a smaller constant by excluding the axial linear component.

Let $\gamma$ be the standard normal law with density $\ph$ and
upper tail $Q$. Put
$P_2(x)=(1,x,(x^2-1)/\sqrt2)^\top$, $|v|_W^2=v^\top Wv$, and take
\[
 W_1=\frac1{1000}\begin{pmatrix}
 1017&-131&67\\ -131&1099&-251\\ 67&-251&1160
 \end{pmatrix},\qquad
 W_2=\frac1{1000}\begin{pmatrix}
 1026&-62&170\\ -62&1153&-419\\ 170&-419&1153
 \end{pmatrix}.
\]
Use parameters from the corresponding row.
\[
 \begin{array}{c|rrrrrrrrr}
 W&L&\omega&\omega_0&a&b&C&m_*&m_0&r_*\\\hline
 W_1&1.22&.70&.70&.85&1.43&5&1.202&1.199&7\\
 W_2&1.17&1&0&.71&1.62&5.2&1.156&1.09&8
 \end{array}
\]
\begin{lemma}\label{P10:line}
Let $c\ge0$ and let $f$ on the line be measurable with values in
$[0,1]$. With $h=f-\one_{x>c}$ and $w=\int hP_2\,d\gamma$,
\[
 |w|_W^2\le L D',\qquad
 D'=\int |x-c|\,|h(x)|\,d\gamma(x)=cw_0-w_1 .
\]
\end{lemma}

\begin{proof}
The checkers \texttt{weighted.py} and \texttt{shifted.py}
verify the rows in order. With indices $0,1,2$ use leading
principal minors to check
\begin{equation}\label{P10:matrix}
 aI\prec W\prec bI,\quad W\succeq\operatorname{Diag}(1,0,0),\quad
 W\succeq\operatorname{Diag}(\omega,1,0),\quad
 W_{\{1,2\},\{1,2\}}\succeq\operatorname{Diag}(\omega_0,1).
\end{equation}
For $M(x)=\ph(x)|P_2(x)|_W^2$ we have $2M(x)<m_*$ on
$[0,3.5]$ by intervals of length $.0001$, with $2M(0)<m_0$ and
$2M(3.5)<.13$. Beyond $3.5$, $M$ decreases since
$2|P_2'(x)|_W/|P_2(x)|_W\le2\sqrt{6b/a}/x<x$.

For $c\ge C$ split the moments at $3.5,c$. On $x\le3.5$, Bessel
and $|h|\le1$ give $|w^{(1)}|_W^2\le bD'^{(1)}/(C-3.5)$.
On $[3.5,c]$ use ordered pairs $x\le y$.
In the double integral keep the factor $|h(x)|$ and use
\[
 2\ph(y)|P_2(x)|_W|P_2(y)|_W\le
 2\sqrt{M(x)M(y)}<.13 .
\]
Integrating in $y$ gives $|w^{(2)}|_W^2\le.13 D'^{(2)}$.
For $x\ge c$, ordered pairs give
$(\int_c^\infty |h|\,d\gamma)^2\le2\ph(c)D'^{(3)}$.
Subtract $P_2(c)$ in the remainder and use
$\|P_2'(x)\|\le1.3 x^2$ for $x\ge5$.
Cauchy--Schwarz gives
\[
 \|w^{(3)}\|\le\sqrt{D'^{(3)}}
 \left(\sqrt{2\ph(5)}\,\|P_2(5)\|+
 1.3\sqrt{\int_5^\infty x^5\,d\gamma}\right)
 \le.13\sqrt{D'^{(3)}} .
\]
Here $\ph(c)\|P_2(c)\|^2$ decreases for $c\ge5$.
Combining all three bounds by Cauchy--Schwarz gives
$b(1/(C-3.5)+.13^2)+.13<L$ as required.

If the lemma fails, maximize $J=d^2-LD'$ with $d=|w|_W$
over $c\in[0,C]$ and $0\le f\le1$ by weak compactness and moment
continuity. There $J>0$, $c<C$. Write $w=w_0P_2(c)+R$.
On $|x|\le8$ the difference quotient of $P_2$ in $W$-norm
is bounded by $\sqrt{b(1+(8+C)^2/2)}<12$, or by $r_*$ if $c=0$.
For $|x|>8$, $|x-c|\ge1$ and $|P_2(x)-P_2(c)|_W^2\le3x^4$.
Thus $|R|_W\le12D'+10^{-5}\sqrt{D'}$ by Cauchy--Schwarz and
the normal tail integral, with $r_*$ replacing $12$ at zero.
When $c>0$ the vanishing derivative in $c$ gives
$2\ph(c)P_2(c)^\top W w=Lw_0$, whence
$|w_0P_2(c)|_W\le(m_*/L)d$.
When $c=0$ the two half-lines give opposite signs to $w_0$.
The mass on each side has square at most $2\ph(0)$ times the
corresponding part of $D'$, by ordered pairs. Thus
$|w_0P_2(0)|_W\le\sqrt{m_0/L}\,d$.
Both estimates imply $d>.001$, since
\[
 \max\left\{(m_*+.012)/L,\ \sqrt{m_0/L}+.001 r_*/L\right\}
      +10^{-5}/\sqrt L <1.
\]

By the first variation in $f$ we have $f=\one_{q>0}$ almost surely
with $q(x)=2P_2(x)^\top W w+L(x-c)$.
The polynomial cannot vanish identically since a variation
changing the integral of $f$ would then increase $J$ by its
positive quadratic remainder. At any sign-changing root $z$ let
$\sigma$ be the jump of $f$ there. The second derivative test in
that jump's location gives
\[
 q(z)=0,\qquad \sigma q'(z)\ge2 M(z)
\]
since the derivative of $w$ is $-\sigma\ph(z)P_2(z)$.
Between two distinct such roots $q'$ vanishes somewhere.

Enclose $0\le c\le C$ and the ordered sign-changing roots in
$[-8,8]$, with count $j=0,1,2$, trying both starting values
$f_0=0,1$. Extend the end values unchanged into the tails.
With alternating jumps $\sigma_i$ starting at $1-2f_0$, put
\[
 w'=f_0(1,0,0)^\top+\sum_i\sigma_i U(z_i)-U(c),\qquad
 U(x)=(Q(x),\ph(x),x\ph(x)/\sqrt2)^\top.
\]
By Bessel, $\|w-w'\|\le\sqrt{2Q(8)}<5\cdot10^{-8}$, and
$|w-w'|_W<6\cdot10^{-8}$. In the case of one positive jump,
the extended function is $\one_{x>z}$. The interval between $c$
and $z$ lies in $[-8,8]$. If
\[
 2\ph(x)P_2(x)^\top W P_2(y)<L-.001
\]
throughout the square on that interval, integration of ordered
pairs toward $c$ gives $|w'|_W^2\le(L-.001)D'$. The extended step
agrees with $f$ on $[-8,8]$ and has zero cost outside it.
This contradicts $d>.001$, since
$L-.001<L(1-6\cdot10^{-5})^2$.

For $W_2$ and one positive jump the script also uses a Taylor
test when the hull of the $c,z$ intervals has length at most one.
Set
$m=(c+z)/2$, $h_0=z-c$, let $I$ be the hull of $c,z$ and
write $d_j=\ph^{(j)}$. For $j=0,1,2$ enclose
\[
 U_j'=d_j(m)+\frac{h_0^2}{24}d_{j+2}(m)
                    +\frac{h_0^4}{1920}d_{j+4}(I).
\]
Then $w'=-h_0(U_0',-U_1',U_2'/\sqrt2)^\top$ with the
components interpreted as intervals. The cost of the extended
step is enclosed by $h_0^2$ times
\[
 D''=\frac{d_0(m)}2+\frac{h_0d_1(m)}{12}
   +\frac{h_0^2d_2(m)}{48}+\frac{h_0^3d_3(m)}{480}
   +\frac{h_0^4d_4(I)}{3840}.
\]
These are the Taylor enclosures of order three with remainder,
integrated at $m+t h_0$ for $-.5\le t\le.5$ with weights one
and $t+.5$ respectively. Evaluate the derivatives by
$d_1(x)=-x d_0(x)$ and $d_{j+1}(x)=-x d_j(x)-j d_{j-1}(x)$.
The extended step cost is at most $D'$, so the same contradiction
follows if
$|(U_0',-U_1',U_2'/\sqrt2)^\top|_W^2<1.169D''$.

Each checker computes componentwise enclosures for $P_2,P_2',U$
using endpoints and enclosed critical points among
$0,\pm1,\pm\sqrt3$. It uses the preceding single-jump test on the
hull of the two intervals for $c,z$ when applicable. Otherwise
it discards a box if $d^2<10^{-6}$, $J<0$, or a necessary
condition above fails. The derivative in $c$ is tested only for
boxes with positive lower endpoint. Remaining boxes are bisected
in one variable with the order constraints imposed. Boxes of
zero width caused by the ordering can be omitted since jumps
are distinct and both closed children include the splitting point.
For $0,1,2$ roots the respective counts of resolved boxes,
paired by starting value $f_0=0,1$, are
$(407,19),(219285,251),(25443,9471)$ for $W_1$ and
$(589,23),(63853,391),(26513,170139)$ for $W_2$.
\end{proof}

\subsubsection{The gap to the second score}\label{at:P10:2}
The next lemma works for all $k\ge3$.
Use the balanced notation of Section~\ref{sec:P2} and the polar
coordinates of page~\pageref{intro:map}. Here $X\sim N(0,P)$ denotes the centered
scores, $w$ the winner and $X_{(2)}$ the second score.
With $g=f-C$, $E_j(g)=\|\Pi_jg\|_2^2$ put
\begin{align*}
 \delta&=\mu-\tr B=\E\sum_{i\ne w} f_i\,(X_w-X_i),&
 B_*&=\E\sum_{i\ne w} f_i\,(X_{(2)}-X_i),\\
 E_1(g)&=\|B-\alpha P\|_F^2=2\alpha\delta-F\xi,&
 E_{\parallel}&=\sum_i(B_{ii}-\alpha p)^2/p .
\end{align*}
Here $\alpha=\mu/n$, $D=\alpha\delta$, $\nu=\E M_*^2$,
$c_*=(\nu-1)/((n-1)p)$ and $\theta=L\sqrt p/c_*$.
\begin{lemma}\label{P10:gap}
For either row and $0\le u\le1$,
\begin{align}
 \omega E_1(g)+E_2(g)+u E_3(g)
 &\le [L+(1.61-L)u]\sqrt p\,(2\delta-B_*)+
     (\omega-\omega_0)E_\parallel,\label{P10:part1}\\
 2\la g,\Pi_2 C\ra &\le L\sqrt p\, B_*+
                  c_*kp\,Q(\theta/\sqrt p).\label{P10:part2}
\end{align}
\end{lemma}
\begin{proof}
Condition on the Gaussian complement of $t=X_i/\sqrt p$.
Then $C_i=\one_{t>c_i}$ and
$t-c_i=\sqrt p(X_i-\max_{j\ne i}X_j)$, since every difference
$X_i-X_j$ has slope $1/\sqrt p$ in $t$. At $t=0$ the competing
scores sum to zero, so $c_i\ge0$. The losing labels contribute
$\sqrt p\,\delta$ to $\sum_i\E |t-c_i||g_i|$ and the winner
contributes $\sqrt p(\delta-B_*)$.

Apply Lemma~\ref{P10:line} and expand the three conditional moments
in Hermites of the complementary coordinates. For their constant
mode the zeroth moment vanishes by balance. Use the last matrix
bound in \eqref{P10:matrix} for this mode. Its first-order coefficient
is $(B_{ii}-\alpha p)/\sqrt p$, so summation gives weight
$\omega_0$ on $E_\parallel$. For modes of degrees one
and two use the bounds by $\operatorname{Diag}(\omega,1,0)$ and
$\operatorname{Diag}(1,0,0)$, respectively. Dropping higher modes
by positivity proves \eqref{P10:part1} at $u=0$. The four-moment
lemma of Section~\ref{sec:B} and Bessel in the complementary coordinates give
the bound at $u=1$, even with coefficient one on $E_1(g)$.
Interpolate and use
$(1-u)(\omega-\omega_0)\le\omega-\omega_0$.

The regular second-degree formula gives
\[
 (\Pi_2 C)_i=\tfrac12 c_*(X_i^2-\textstyle\sum_j X_j^2/k),
 \qquad
 2\la g,\Pi_2 C\ra=c_*\E\sum_{i\ne w} f_i\,(X_i^2-X_w^2).
\]
If $X_i^2>X_w^2$, then
$X_i<-X_w$ since $X_w\ge0$. As the coordinates sum to zero
and $k\ge3$, $X_{(2)}\ge0$ in this case. Thus
\[
 X_i^2-X_w^2\le\theta(X_{(2)}-X_i)+(-X_i)(-X_i-\theta)_+.
\]
This also holds when the left side is nonpositive. For
$X_i\sim N(0,p)$ the last summand has expectation $pQ(\theta/\sqrt p)$.
This proves \eqref{P10:part2}.
\end{proof}

\subparagraph*{Common bound for positive noise.}
For $7\le k\le15$ assume $S_\rho(f)\ge S_\rho(C)$ and
$0<\rho\le r_0<.1$.
Allow the last term of \eqref{P10:part2} to be replaced by
$E-s c_*\delta$ whenever proved. For $10\le k\le15$ use $W_1$, $s=0$,
$E=c_*kp Q(\theta/\sqrt p)$ and cubic cutoff $q_0=50$.
Section~\ref{sec:P79} uses $W_2$ with a choice of $s,E,q_0$.

Write $d_j=E_j-A_j=E_j(g)+2\la g,\Pi_j C\ra$. The cubic cross
estimate of Section~\ref{sec:N10} gives
\[
 2\la g,\Pi_3 C\ra\le(-2q_0 B_3-\alpha)\delta+\epsilon_3,\qquad
 \epsilon_3=-2B_3\E[(\|X\|^2-q_0)_+\sqrt{2\|X\|^2}]
\]
with $B_3$ as there. Use $u=.9$, $V_u=4\ph(0)\sqrt p/\sqrt{1-u^2}$,
$\epsilon=.02$, $R=1-1/k-F-A_2-A_3$. The conditional noise bound
of Section~\ref{sec:N10} and Cauchy--Schwarz give
\begin{align*}
 \sum_{j\ge4}\rho^{j-2} E_j(g)&\le r_0^2 u^{-4} V_u\delta,\\
 2\sum_{j\ge4}\rho^{j-2}|\la g,\Pi_j C\ra|
 &\le 2\sqrt{V_u\delta\,r_0^4 u^{-4}R}
 \le\epsilon\delta+V_u r_0^4 R/(\epsilon u^4).
\end{align*}
In $F\xi\le\rho\sum_{j\ge2}\rho^{j-2}d_j$ use \eqref{P10:part1}
with $u=\rho$ to absorb $L\sqrt p\,B_*$. Insert the formula for
$E_1(g)$ and increase inner powers of $\rho$ to $r_0$ in the
nonnegative costs (the checks include $-2q_0B_3>\alpha$). Thus
\begin{equation}\label{P10:main}
 F(1-\omega\rho)\xi\le
 \rho[K_0\delta+E_*+(\omega-\omega_0)E_\parallel],
\end{equation}
where
\begin{align*}
 K_0&=2[L+(1.61-L)r_0]\sqrt p-2\omega\alpha-s c_*+
    r_0(-2q_0B_3-\alpha)+r_0^2 u^{-4}V_u+\epsilon,\\
 E_*&=E+r_0\epsilon_3+V_u r_0^4 R/(\epsilon u^4).
\end{align*}

\subsubsection{The global calculation}\label{at:P10:3}
We now take $10\le k\le15$ and $r_0$ from the table below.
Use Section~\ref{sec:PR} with \texttt{params} of \texttt{balanced.py}
in the given order, $h=4.2$, obtaining $F\xi\le I_0$ and
$F\xi\le A+B_0v$. The half-line bound gives
$r_i\le k\ph(\Phi^{-1}(1/k))/m<1.15$.

\subparagraph*{Length elimination, also used in Section~\ref{sec:P79}.}
Use the length test of Section~\ref{sec:N10} with $Z=0$. On each panel take
the best certified
$b_i'=(\beta_i-\epsilon_1)j_i^2-(j_i-1)^2$ over multipliers
$j_i$ such that the whole trial interval $1+j_i(r_i-1)$ lies
in the table domain. Here $\beta_i$ is a lower bound on the
tabulated coefficient there. Comparing
$\xi\ge k^{-1}\sum_i b_i'(r_i-1)^2-\epsilon_0$ with each
$F\xi\le A+B_0v$ gives
\[
 \sum_i L_i(r_i-1)^2\le k(A+F\epsilon_0),
 \qquad L_i=Fb_i'-B_0 .
\]
Use a pair when $L_i>0$ throughout. Discard any panel whose
single term exceeds the bound, take $v\le(A+F\epsilon_0)/\min_i L_i$
on the survivors, and update $\xi$.

Here use $(I_0,0)$ initially and $(A,B_0)$ thereafter.
Use $j_i=1,1.2,\ldots,4$, with level zero initially, level one
inside $[.5,1.5]$ and level two inside $[.66,1.34]$. Level one
uses $x_0=.1$ and the level zero error formulas with its own
slope. At levels zero and one require $j_i=1$ for positive
deviations to keep the sum of trial deviations nonpositive.
Stop at unchanged panel bounds after the initial step or after
eight steps. Denote the resulting bounds by $\bar v,\bar\xi$.

\subparagraph*{Width test.}
For $H_0=nB^2/\tr(B^2)-P$ put
$T=\|H_0\|_F^2$, $e=\|\operatorname{diag}H_0\|$,
$Y_0=2n^2(1-\sqrt{1-\xi})$ and $r=k/(k-2)$.
The width estimates are from Section~\ref{sec:B}, Part VI with $Z=0$ and
tables from Section~\ref{sec:E}. For a row
$(h,d,b,K,G)$ with $M_0=kGp^2-rK>0$ they give
\begin{equation}\label{P10:cov}
 Y_0\ge t(KT+M_0 e^2),\qquad
 t=\min\{1,h/\sqrt{T-e^2},d/e\}.
\end{equation}
Zero denominators give $+\infty$, and $t=1$ is allowed by
continuity. The case $T=0$ also follows from the width bound
directly. Here the length bounds ensure $\tr B^2>0$.
It follows that $\xi\ge0$. With
$c=\min(hK,2d\sqrt{KM_0})$ we obtain
$Y_0\ge\min(KT,c\sqrt{T})$ by AM--GM. Thus
\[
 T\le\max\{\overline Y/K,(\overline Y/c)^2\},\qquad
 \overline Y=2n^2\bar\xi/(1+\sqrt{1-\bar\xi}).
\]
Take any one such bound, favoring the smallest.

We cover $L\le T\le H$, $e_0\le e\le e_1$, $r e^2\le T$
by bisection starting with the bounds just found and the diagonal
bound $e_*$ from Section~\ref{sec:N10}. In each box, improve $\bar\xi$
to the smaller of itself and
\[
 x'=\frac{A+B_0 v'}{F},\qquad
 v'=\frac{k e_1^2/n^2+\bar\xi^2}
           {(1+\sqrt{(1-\bar\xi)(1-e_1/p)})^2}.
\]
This follows by dividing $r_i^2-1$ by $1+r_i$ and using
$0\le\xi\le\bar\xi$. Call the improved bound $x$.
Find $W>0$ with $Y_0\ge W T$ by \eqref{P10:cov} and the estimate
from interpolation of lengths in Section~\ref{sec:B}, Part VI. More explicitly
take the maximum of the following available lower bounds.
\begin{itemize}
\item In \eqref{P10:cov} use
$\min\{1,h/\sqrt{H-e_0^2},d/e_1\}(K+M_0 e_0^2/H)$.
\item For $L>e_1^2$, use the rows $(t,\beta)$ of the edge-length
estimate there with $Z=0$, retaining only $\beta>0$. Its inequality
$Y_0\ge tT+\beta k e^2$ permits $t+\beta k e_0^2/H$.
The checker \texttt{perimeter.py} imposes the original row conditions.
\end{itemize}
Discard the box if $WL>2n^2x/(1+\sqrt{1-x})$. Otherwise for
$\eta=(n-1)/n$, $\eta H<1$, the eigenvalue estimate proving the
polar bound of Section~\ref{sec:N10}, now with $\sqrt{1-\xi}\le1$, gives
\[
 \delta\le q\xi,\qquad
 q=\frac{\mu}{1+\sqrt{1-x}}\left(1+\frac nW
     \left[\frac{\eta}{(1+\sqrt{1-\sqrt{\eta H}})^2}
              +\frac{1-\eta}{4}\right]\right).
\]
Use the box when $r_0K_0q/[F(1-\omega r_0)]<.993$ and bisect otherwise.
Let $q_*$ be the largest retained $q$ and
$\sigma=r_0 K_0 q_*/[F(1-\omega r_0)]$. Now \eqref{P10:main} gives
\[
 D\le\frac{\alpha q_*r_0 E_*}{F(1-\omega r_0)(1-\sigma)} .
\]

\begin{center}
\begin{tabular}{ccrrrrr}
\toprule
$k$&$r_0$&calls&$q_*$ below&$\sigma$ below&$10^6 D$ below&$10^6 D_0$\\
\midrule
10&.0165&101&7.315&.991&68&196\\
11&.0145&151&7.908&.993&45&136\\
12&.0125&83&8.715&.991&19&99\\
13&.0110&63&9.442&.989&10&69\\
14&.0100&139&9.971&.993&9&46\\
15&.0085&31&11.218&.989&3&33\\
\bottomrule
\end{tabular}
\end{center}
Since every bound lies below its local cutoff $D_0$, Section~\ref{sec:PL}
forces $f=C$ in the polar frame.

\subparagraph*{Reproduction.}
In \path{positive/k1015/}, run \texttt{python3 quadratic.py},
then \texttt{python3 weighted.py}, then
\texttt{python3 balanced.py ../../endpoints/prior/proofs ../degree}.
The arguments locate the endpoint data and \texttt{envelope.py}.
Keep \texttt{radial\_profile.py} in the sibling \texttt{k56}
directory. The script first runs a preliminary calculation with
weaker constants. The table here uses the second calculation.
The checker imports the negative ten through fifteen verifier
for its level tables and Gaussian moments. The width rows used
are \texttt{w8,w9,w10,w11,w12} from \texttt{lower/final/tables}
and \texttt{f10,peak} from \texttt{final/tables} where available.
All final bounds are checked by interval arithmetic.

\Needspace{9\baselineskip}
\subsection{Seven through nine balanced cells}\label{sec:P79}

\subsubsection{The reduction}\label{at:P79:1}
For a balanced $f$ use Sections~\ref{sec:P2} and \ref{sec:P10} with the polar frame
of page~\pageref{intro:map}. Write $H=nB^2/\tr(B^2)-P$ for $B\ne0$ and set
$T=\|H\|_F^2$, $\eta=\operatorname{diag}H$, $e=\|\eta\|$.

\begin{theorem}\label{P79:main}
For $k=7,8,9$ take $r=.035,.029,.024$ respectively.
If $S_\rho(f)\ge S_\rho(C)$ with $0<\rho\le r$, then
$B\ne0$, $T<.005$ and $D<.00015$.
\end{theorem}
In particular Section~\ref{sec:PL} applies.

\subsubsection{The axial term in the line estimate}\label{at:P79:2}
Write $w$ for the winning index and $X_{(2)}$ for the second
score. As in Section~\ref{sec:P10} put $g=f-C$, $\alpha=\mu/n$,
$\delta=\mu-\tr B$ and $B_*=\EE\sum_{i\ne w}f_i\,(X_{(2)}-X_i)$.
\begin{lemma}\label{P79:line}
With $L=1.17$,
\begin{align}
 E_1(g)-E_{\parallel}+E_2(g)&\le L\sqrt p\,(2\delta-B_*),\label{P79:short}\\
 E_1(g)+E_2(g)+E_3(g)&\le1.61\sqrt p\,(2\delta-B_*),\label{P79:four}\\
 E_1(g)&=2\alpha\delta-F\xi,\quad
 E_{\parallel}=\sum_i(B_{ii}-\alpha p)^2/p .\label{P79:first}
\end{align}
\end{lemma}
\begin{proof}
Use the endpoint estimates in the proof of Lemma~\ref{P10:gap}.
The second matrix there satisfies
\begin{equation}\label{P79:matrix}
 W_2\succeq\operatorname{Diag}(1,1,0),\qquad
 (W_2)_{\{1,2\},\{1,2\}}\succeq\operatorname{Diag}(0,1),
\end{equation}
so the only missing first moments in \eqref{P79:short} are the axial
ones. The script \texttt{shifted.py} verifies this row, including
its one-jump Taylor test.
\end{proof}

\subsubsection{Polar comparison and the runner-up}\label{at:P79:3}
\subparagraph*{The quadratic cross term.}
Keep $c_*=(\nu-1)/((n-1)p)$, $\theta=L\sqrt p/c_*$.
Since $2\la g,\Pi_2 C\ra=c_*\EE\sum_{i\ne w}f_i\,(X_i^2-X_w^2)$,
for $0\le s<\theta$ we prove
\begin{equation}\label{P79:cross}
 2\la g,\Pi_2 C\ra\le L\sqrt p\,B_* - c_* s\delta
                              +c_* (J_1+J_2)
\end{equation}
with constants below. Write $d=X_w-X_{(2)}$,
$b_i=X_{(2)}-X_i$ for $i\ne w$ and $z=\theta-s$.
Then
\begin{align*}
 X_i^2-X_w^2+s(X_w-X_i)-\theta b_i
 &=d(s-X_w-X_{(2)})+b_i(-X_i-X_{(2)}-z).
\end{align*}
Bound the positive parts of the two terms separately.

Put $q=k-2$, $\sigma=\sqrt{q/(2k)}$,
$A=\sqrt2 k s/(2q)$. For the first part take
\[
 J_1=\frac{kn\sqrt2\ph(0)^{k-1}}{\sigma}
       \frac{\sqrt q\,q^{q-1}}{(q-1)!}
       \frac{s^2 A^2}{2}
       \left(\frac{k s}{2q}\right)^{q-1}
       \frac{(q-1)!}{(q+3)!}.
\]
Indeed fix an ordered pair of prospective highest and second
highest scores. Before imposing the order, their average $v$ and
difference divided by $\sqrt2$, denoted by $u$, are independent
normals with variances $\sigma^2$ and $1$. Subtract the mean of
the other $q$ scores from those scores. This residual is a standard
Gaussian on $\1_q^\perp$ independent of $u,v$. For the chosen
ordering one needs $u\ge0$ and the maximum residual at most
$t=kv/q-u/\sqrt2$. Thus $t\ge0$. The conditional probability is
at most
\[
 \ph(0)^{q-1}\sqrt q\,(qt)^{q-1}/(q-1)!
\]
by the volume of the simplex obtained after subtracting the
residual from $t\1_q$. To see the factor $\sqrt q$, use the first
$q-1$ coordinates as a chart on the hyperplane of sum $qt$.
Also $2v\le s$ on the positive part. Bound the two univariate
densities by their maxima, integrate $\sqrt2 u(s-2v)$ and use
$\sum_{i\ne w} f_i\le1$. For $s>0$ substitute $v=s x/2,u=A y$.
The remaining integral is
\[
 \int_0^1\int_0^x y(1-x)(x-y)^{q-1}\,dy\,dx
     =(q-1)!/(q+3)! .
\]
Summing over all $kn$ ordered pairs gives $J_1$. The bound is zero
at $s=0$ as well.

For the second part one may take $J_2=2kpQ(z/\sqrt p)$.
If $X_{(2)}\ge0$ then, with $y=-X_i$, the positive part of
$(y+X_{(2)})(y-X_{(2)}-z)$ is at most $y(y-z)_+$.
If $X_{(2)}<0$ and $b_i>0$, the runner-up differs from $i$,
and $-X_i-X_{(2)}\le X_w$ by the zero sum of scores.
Also $b_i\le X_w$. Thus $X_w(X_w-z)_+$ bounds this second part
after summing with the $f_i$. Summation over the possible scores
of variance $p$ proves the bound. At $s=0$ one may halve $J_2$
by Section~\ref{sec:P10}'s unshifted bound.

An alternative upper bound for $J_2$ follows from
\[
 Z=\frac{X_w-(q-1)X_i}{q},\qquad -X_i-X_{(2)}\le Z .
\]
The latter inequality follows by summing all $q$ coordinates
other than $w,i$. On $-X_i-X_{(2)}>z$,
$b_i\le-2X_i-z\le 2qZ/(q-1)-z$ since $X_w\ge0$.
Thus for each fixed ordered pair $w,i$ one can integrate
$(2q Z/(q-1)-z)(Z-z)_+$ over the entire Gaussian space.
With $V=(1+(q-1)^2-(q-2)^2/k)/q^2$ and $t=z/\sqrt V$,
this gives the alternative
\[
 J_2=kn V\left(\frac{2q}{q-1}Q(t)-t(\ph(t)-tQ(t))\right).
\]

\subparagraph*{The remaining levels.}
Insert \eqref{P79:cross} in the common positive-noise estimate of
Section~\ref{at:P10:2} with $r_0=r$, $\omega=1$, $\omega_0=0$,
$E=c_*(J_1+J_2)$ and the indicated $s,q_0$. Use the cubic
coefficients of Section~\ref{sec:N10} with $\chi=\EE M_*^3$, checking both
signs. With $K'=K_0$, $E'=E_*$ as defined in Section~\ref{sec:P10},
\begin{equation}\label{P79:cubic}
 (1-r)F\xi\le r(K'\delta+E'+E_{\parallel}) .
\end{equation}
Here $K',E'>0$ by the checks and $\xi\ge0$ by the balanced
width bound below, justifying replacement of $\rho$ by $r$.

\subsubsection{Controlling the lengths}\label{at:P79:4}
Use Section~\ref{sec:PR} with \texttt{ROWS} of \texttt{shape.py}, obtaining
$F\xi\le\min(I,A+B_0v)$. We improve this estimate once
$r_i\ge.8$ for all labels.

\subparagraph*{Negative assigned scores.}
We use the notation of Section~\ref{sec:PR} throughout this paragraph. We have
$\sum_i r_i y_i=0$ since the centroids sum to zero, and
$\sum_i r_i\le k$ by the Gaussian maximum comparison used there.
Consequently, for an assigned $y_i=-x<0$,
\[
 T_0\ge\frac{r_i x}{k-r_i}\ge z,\qquad z=\frac{4x}{5k-4}.
\]
For $x\le10$ one has $z<8$. We can compare $F_R(-x)$ directly
to $F_R(z)$ instead of $F_R(0)$, since the same derivative
bound then applies from $z$ to $T_0$. Let $W=R^2-x^2$.
Writing $C(x),D(x)$ for the original coefficients in
$F_R(-x)-F_R(0)=C(x)+D(x)(W-d)$, put
\begin{align*}
 U&=4az^2+2bz,\\
 \widetilde C(x)
 &=C(x)-[g(z)-g(0)+Lz+U x^2-8az^2-2az^4-2b(z-t)z^2],\\
 \widetilde D(x)&=D(x)-U .
\end{align*}
Then $F_R(-x)-F_R(z)=\widetilde C(x)+\widetilde D(x)(W-d)$.
This follows by expanding the same transverse radial polynomials.
For $x>10$ keep the previous tail argument with $z=0$.

The verifier \texttt{maxgap.py} uses the three parameter rows
\texttt{DET} for each $k$, each in the original order
$t,l,u,M,\beta,\kappa,s,L,a,b,w$, with the default $h=4.2$.
In the negative-score cost $E_-$ use $10000$ equal panels
over $[0,10]$ and the new coefficients. Bound monomials by
their separate endpoints including those in $z$, and use the
decrease of $T$ to bound $T(-x)-T(z)$ above at the right
endpoint. This decrease follows from the derivative in
Section~\ref{sec:P2}. For the lower bound on $T(z)$ the
nonnegative correction can always be omitted if $z<t$ is
undecided. Use the same positive-part expectation for $W\sim
\chi^2_d$ as in Section~\ref{sec:PR}, taking both endpoints
for $\widetilde D$ by convexity. Thus, with $E_-$ replaced by
$\widetilde E_-$, change the numerator defining $A$ by
$r(1-r^2)(\widetilde E_--E_-)$ and leave $B_0$ unchanged.
This yields three simultaneous inequalities $F\xi\le A+B_0v$
whenever $r_i\ge.8$ for every label.

\subparagraph*{The length panels.}
Use Section~\ref{sec:P10}'s length elimination with the tables of
Section~\ref{sec:N79} and zero mass errors. Panels in $r_i$ have length
$.001$. Choose integer $20j_i$ in $[j_0,80]$ for $r_i\le1$
and $[10,j_0+f_0]$ for $r_i\ge1$, restricting the whole trial
panel to the domain of the chosen table. Compute
$\epsilon_0,\epsilon_1$ as in Section~\ref{sec:N79} with this table,
the current length range and $f_0$. Intersect the surviving
length ranges and upper bounds on $v$ over admissible pairs
$(A,B_0)$ and use all pairs to bound $\xi$.

The starting interval is
$[0,k\ph(\Phi^{-1}(1/k))/m]$ by the Gaussian half-line bound,
rounded outwards to the panel mesh. The first test uses
$(I,0)$ and \texttt{x7}, \texttt{x8} or \texttt{x9} with
$(j_0,f_0)=(20,0)$. Use the remaining table
\texttt{z7}, \texttt{c108} or \texttt{c115}, respectively, for all
later tests. With the original radial bound use $(24,4)$ then
$(48,15)$. Check the resulting lower endpoint is at least $.8$.
Use the refined bounds twice with $(48,15)$.

Denote the final bounds by $l\le r_i\le u$, $v\le \bar v$ and
$\xi\le \bar\xi<1$. In particular $B\ne0$. Since
$\eta_i=p(r_i^2/(1-\xi)-1)$,
\[
 e\le\frac{p(1+u)\sqrt{k\bar v}}{1-\bar\xi},\qquad
 e^2\le\frac{kp^2(A+F\epsilon_0)}{(1-\bar\xi)^2}
 \max_{\text{panels}}\frac{(1+r_i)^2}{L_i}.
\]
Indeed centering $(r_i^2-1)_i$ decreases its norm. For the second
estimate reapply the length inequality with $L_i=Fb_i'-B_0$ on the final interval.
Take the best upper bound $\bar e$ obtained this way.

\subsubsection{Width and polar bounds}\label{at:P79:5}
Write $C_\pi(Q)$ for the maximum assignment value of centered
Gaussian scores of covariance $Q$ at uniform prescribed masses
$\pi_i=1/k$. These are the Gaussian assignment values of Section~\ref{sec:B}.
Testing on the given assignment with scores in the directions
of the rows of $\sqrt n B/\sqrt{\tr B^2}$, we obtain
\[
 \mu\sqrt{1-\xi}\le C_\pi(P+H)\le C_\pi(P)=\mu .
\]
The upper bound follows by concavity in the covariance and
averaging over permutations, since $H$ has trace and row sums
zero. Thus $\xi\ge0$.

Put $Y=2n^2(1-\sqrt{1-\xi})$ and $R_0=k/(k-2)$.
Then $T\ge R_0 e^2$ by orthogonal projection of $H$ onto
$R_0 P\operatorname{Diag}(\eta)P$, which has diagonal $\eta$ and
squared norm $R_0e^2$. More explicitly, the difference has
zero diagonal and is orthogonal to that matrix since its row
sums vanish. For $(h,d,b,K,G)$ use the width rows
\texttt{a3}, \texttt{e2}, \texttt{y2} of Sections~\ref{sec:F67}, \ref{sec:F8}, \ref{sec:F9}, respectively.
By the covariance comparison of Section~\ref{sec:B}, Part VI,
for $0<t\le1$ with $t^2(T-e^2)\le h^2$ and $te\le d$,
\begin{equation}\label{P79:width}
 Y\ge t K T+t(Gp^2-K/k)k e^2 .
\end{equation}
Indeed apply the trial price estimate at $P+tH$, retaining the
entire off-diagonal squared norm $t^2(T-e^2)$. The diagonal
squared norm is $t^2 e^2$ and the price has zero sum, so the
prescribed mass term vanishes. Apply concavity between $P$ and
$P+H$ and divide by $t$. We check $Gp^2>K/k$.
Writing $\bar Y=2n^2(1-\sqrt{1-\bar\xi})$ and taking
$t=\min(1,h/\sqrt T,d/e)$ gives
\[
 T\le T_0=\max\left\{\frac{\bar Y}K,
 \left(\frac{\bar Y}{Kh}\right)^2,\frac{\bar Y\bar e}{Kd}\right\}.
\]
Terms with vanishing denominators in the minimum are ignored.

We also use the interpolated edge-length bound of Section~\ref{sec:B}, Part VI,
implemented in \texttt{perimeter.py}. Its hypothesis on
$C_\pi(P)$ holds with equality, and its mass error vector
vanishes. Thus any returned coefficients $a_0,\beta$ give
$Y\ge a_0 T+\beta k e^2$ on the specified box.
Use the same width rows, and also \texttt{a1} at seven labels.

\subparagraph*{Spectral and diagonal estimates.}
For $H_+\ge T$ put $q=\sqrt{(n-1)H_+/n}$ and define
\[
 \mathcal L(H_+)=1-\frac{\sqrt{1-q}+(n-1)\sqrt{1+q/(n-1)}}n
 \quad(q<1).
\]
For $q\ge1$ one may take $\mathcal L(H_+)=H_+/(2n)$.
Then $1-\tr\sqrt{P+H}/n\le\mathcal L(H_+)$ by the quadratic
minorant argument in Section~\ref{sec:N79}. For the second branch
use $1+x/2-\sqrt{1+x}=x^2/[2(1+\sqrt{1+x})^2]\le x^2/2$.
Consequently
\begin{equation}\label{P79:delta}
 \delta\le \mu\left(\mathcal L(H_+)
           +\frac{\xi}{1+\sqrt{1-\bar\xi}}\right).
\end{equation}

On $e_-\le e\le e_+$ set $w=e_+/\sqrt p<1$ and
\[
 v_0=(1-\sqrt{1-\bar\xi})^2,\qquad
 v_1=\frac1{k^2p^2}\left[\frac{k-1}{(1+\sqrt{1-w})^2}
       +\frac1{(1+\sqrt{1+w/(k-1)})^2}\right].
\]
We have
\begin{equation}\label{P79:diagonal}
 r_i\ge l_*=\sqrt{(1-\bar\xi)(1-w)},\qquad
 v\le v_0+v_1 e^2.
\end{equation}
Indeed $r_i=\sqrt{1-\xi}\sqrt{1+\eta_i/p}$ and
$|\eta_i|\le\sqrt p\,e$ by the zero sum.
Write $v$ as $(1-\sqrt{1-\xi})^2$ plus $\sqrt{1-\xi}$ times
$k^{-1}\sum_i(1-\sqrt{1+\eta_i/p})^2$. Apply the same quadratic
minorant argument to the $k$ diagonal ratios $1+\eta_i/p$,
with deviation sum of squares $e^2/p^2$. The extreme nodes are
$1-e/\sqrt p$ and $1+e/((k-1)\sqrt p)$ with multiplicities
$1,k-1$. At those nodes use
$(1-\sqrt{1+x})^2=x^2/(1+\sqrt{1+x})^2$.
The resulting coefficient of $e^2$ increases with $e$,
since the derivative of $(1+\sqrt{1+x})^{-2}$ is negative with
decreasing absolute value. Substituting $e_+$ gives \eqref{P79:diagonal}.

To control $E_{\parallel}$ let $d_i=\alpha p r_i-B_{ii}$.
These are nonnegative by Cauchy--Schwarz on the rows of $B$.
Their sum is
\[
 \delta-\mu(\xi+v)/2
 \le L_*=\mu(\mathcal L(H_+)+v_0/2),
\]
using $1-\sqrt{1-\xi}-\xi/2=(1-\sqrt{1-\xi})^2/2$.
Expand $(B_{ii}-\alpha p)^2=(\alpha p(r_i-1)-d_i)^2$.
Then
\begin{equation}\label{P79:axis}
 E_\parallel\le F(v_0+v_1 e_+^2)+2\alpha(1-l_*) L_*+L_*^2/p .
\end{equation}

\subparagraph*{Iteration on boxes.}
Divide $[0,\bar e]$ into twenty equal panels $[e_-,e_+]$.
Start each at $H_+=T_0$. In \eqref{P79:cubic} use \eqref{P79:delta}
and \eqref{P79:axis}. Check the resulting coefficient of $\xi$
after rearrangement is positive. Use the minimum $x$ of the
resulting upper bounds on $\xi$ and $\bar\xi$. Use
$s=0,.6,.8,1,1.1,1.2$ in \eqref{P79:cross}, with both bounds on
$J_2$, and $q_0=25,35$, $\epsilon=.02$ in \eqref{P79:cubic}.
Write $J=(1+\sqrt{1-\bar\xi})/2$. We have the upper bounds
$Y\le D_1+c_1 k e^2$ with
\[
 (D_1,c_1)=\left(\frac{2n^2 x}{1+\sqrt{1-x}},0\right)
 \quad\text{or}\quad
 \left(\frac{n^2(A+B_0v_0)}{FJ},\frac{n^2 B_0v_1}{kFJ}\right)
\]
for each refined radial bound.

Discard a box if $H_+<R_0 e_-^2$. Otherwise take
$t=\min(1,h/\sqrt{H_+-e_-^2},d/e_+)$ in \eqref{P79:width}.
For every resulting $Y\ge a_0 T+\beta k e^2$ with $a_0>0$ use
\[
 T\le \frac{D_1+k(c_1-\beta)_+ e_+^2+
                    k\min(0,c_1-\beta)e_-^2}{a_0}.
\]
Use the same rule from \texttt{perimeter.py} on the box with
$L\le T\le H_+$, for $L=.92H_+,.97H_+,.99H_+$, taking
the maximum of the bound and $L$. Replace $H_+$ by the best
upper bound, preserving the previous one if no improvement is
certified. The script uses up to 85 steps per panel.
If a stop uses a previous bound for $x$, it is still valid.
Take the maxima of the upper bounds for $T$ and $\xi$
over the retained panels, denoted by $T_1,\xi_1$.
Finally
\[
 D\le F\left(1-(1-\mathcal L(T_1))\sqrt{1-\xi_1}\right).
\]
This gives the estimates of Theorem~\ref{P79:main}.

Run \texttt{python3 shifted.py} followed by
\texttt{python3 shape.py ../../endpoints} in \path{positive/k789}.
The latter uses six entry logs, four width rows, 128-bit balls and
the moments in Section~\ref{sec:P2}. For $\epsilon_3$ it uses
$\EE[S^t\1_{S>q_0}]=2^t\Gamma(n/2+t,q_0/2)/\Gamma(n/2)$
for $S\sim\chi_n^2$.

\Needspace{9\baselineskip}
\subsection{Local comparison for five through fifteen labels}\label{sec:PL}

\subsubsection{Local ranges and notation}\label{at:PL:1}
\label{PL:sec:positive-local}
Keep Section~\ref{sec:NL}'s notation, in particular
$n=k-1$, $m=k-2$, $R=1/n$, $\alpha=\mu/n$, $s=\sqrt{k/n}$,
and $D,N$ from page~\pageref{intro:map}. We give the changes for positive noise.
\subparagraph*{Claim.}
For a fuzzy partition $f$ with all masses $1/k$ and
$0<r\le r_*$, we have $S_r(f)\le S_r(C)$ whenever $D\le D_0$,
with equality only if $f=C$ almost everywhere in the polar frame.
For $k=5,6$ this extends to $D\le D_1$.
\[
 \begin{array}{crrr@{\hspace{2.4em}}rrr}
 k&r_*&10^6 D_0&D_1&k&r_*&10^6 D_0\\ \hline
 5&.052&1300&.0105&11&.018&136\\
 6&.039&975&.0069&12&.016&99\\
 7&.040&616&&13&.014&69\\
 8&.032&397&&14&.012&46\\
 9&.026&274&&15&.010&33\\
 10&.022&196
 \end{array}
\]
\paragraph{Costs of the levels above one}\label{at:PL:1.1}

For $h=f-C$, $E_j=\|\Pi_j h\|_2^2$ we have $E_0=0$ by balance.
Now put $\Lambda_r=-\langle h,T_r C\rangle/r$, so
\[
 \frac{S_r(C)-S_r(f)}r =
 2\Lambda_r-E_1-\sum_{j\ge2}r^{j-1}E_j,\qquad
 E_1=N^2+(D/\alpha)^2/n .
\]
Use the single-cell coordinates $y,Y,t$ and coefficients
$\sigma_r,a_r,\theta_r,\gamma_r,\lambda_r,\eta_r$ of Section~\ref{sec:NL},
with an asterisk for evaluation at $r_*$. Reverse the linear signs
in the cost,
\[
 U_r=\sum_i\mathbb E |h_i|\,|y-t|\,
 \frac{\alpha s}{\sigma_r}
  e^{-\theta_r(y^2+|Y|^2)/2+\lambda_r y+\eta_r t}.
\]
To see that $U_r\le2\Lambda_r$, let $w$ win and let $j$ be the
runner-up. Write $p_i=(T_r C)_i$. These probabilities have the
same ordering as the $X_i$. Indeed the perturbed scores can be
written as $a_r X_i$ plus independent standard normals. Starting
with equal shifts for two labels and increasing one shift increases
its winning probability and decreases the other's. Thus among
$i\ne w$ the actual cost $(p_w-p_i)/r$ is least for $i=j$.

For incoming mass $f_i$ use the reflection argument of Section~\ref{sec:NL} on
$(w,i)$. For the outgoing mass $1-f_w$ first replace the cost
by $(p_w-p_j)/r$, then apply the same argument to $(w,j)$.
In either case the Jensen lower bound has linear exponent
$+\gamma_r(X_w+X_\ell)/2$ for the chosen pair $(w,\ell)$.
In the corresponding single-cell coordinates this is
$\lambda_r y+\eta_r t$, and the gap is $s|y-t|$.
The two charges give $U_r$, proving the bound and strict
positivity of $\Lambda_r$ unless $f=C$ almost everywhere.

We verify constants $C_2,C_s$ satisfying
\begin{equation}\label{PL:eq:posboth}
 E_2\le C_2 U_r,\qquad \sum_j v^j E_j\le C_s U_r,\qquad v=.82 .
\end{equation}
For the second bound repeat the smoothing estimate of Section~\ref{sec:NL}
with $\theta=\theta_*$, signed normal parameter $-\lambda_r$,
and zero tangential linear parameter. These substitutions are valid
since $t\ge0$. The normal linear parameter occurs squared in
the upper bound, so replace its square by $\lambda_*^2$.
Use $K=\alpha s$ for the lower bound on the front factor and set
\[
 \begin{aligned}
 p&=1/(1+v), & q&=vp+\theta,\\
 A&=(1+v^2)/(4(1-v^2))-\theta/4, & B'&=v/(1-v^2),\\
 L&=\varphi(0)(1-v^2)^{-1/2}\exp\{\lambda_*^2/(2(p-q))\},\\
 S&=\left[2(1-v^2)(A+\sqrt{A^2-(B')^2/4})\right]^{-m/2}.
 \end{aligned}
\]
Then $C_s=4LS/K$ since $p>q$ and $A>B'/2$.

\subparagraph*{Quadratic bound from the four-moment line inequality.}
Use the scalar line lemma in Section~\ref{sec:NL} with its original
$I=[-6,4.75]$, $T=4.35$ and
\[
 P_0(y)=.737(1.305-.0993 y-y^2/30),\quad
 A_0(t)=1+.167t+.019t^2,\quad Q(t)=\sum_{j=0}^4 Q_j(t-1.65)^j .
\]
On $I$ the normal weight is bounded below by
\[
 W(y)=\exp(-\theta y^2/2+\lambda_*\min(y,0))\ge f_0 P_0(y).
\]
The script selects $f_0$ using $e^z\ge1+z$ and verifies the
two positive quadratics obtained with the two choices $y,0$
inside the minimum. Also
\[
 A_0(t)^{-1}\le 1-.167t+.0112t^2=:p_2(t).
\]
Indeed multiplying by $A_0$ and subtracting one leaves $t^2$
times a positive quadratic, and $p_2$ itself is positive.

For a test $F$ of pure degree two expand in normalized Hermites of
$y$ with coefficient vector $b$ indexed by $0,1,2,3$ and $b_3=0$.
On $t\le T$, $y\in I$ the line lemma bounds the squared pairing
by the weighted cost times the Gram form with matrix
\[
 e^{\theta|Y|^2/2}\,p_2(t)Q(t)/f_0 .
\]
As in Section~\ref{sec:NL} we can integrate the Gram form over all $Y$ and all
auxiliary variables, since the certificate for $Q(t)$ also gives
positivity on $t\ge T$. Let $L_2$ bound this form on unit tests.
Use the orbit sums of Section~\ref{sec:NL}, now with remaining degrees $2,1,0$
after expansion in auxiliary Hermites. The moments up to power
six in $t$ suffice and each proposed eigenvalue upper bound
is checked by real-ball Cholesky elimination.

For clarity, use the following substitutions in the exterior part
of the same proof. Let $b_*=.4$, $h_*=\sqrt{m/k}$,
$d(y)=-y$ on $y<-6$ and $d(y)=y-T$ on $y>4.75$, and
\[
 D_2(y)=1+y^2+(y^2-1)^2/2,\qquad
 J_\ell=(1-\theta)^{-(\ell+6)/2}
         (1+\theta\sqrt{6\ell}/2)^2 .
\]
Then use
\begin{align*}
 A_1&=\int_{\mathbb R\setminus I}
       \frac{D_2(y)\varphi(y)}{W(y)d(y)}\,dy,&
 B_1&=\int_{\mathbb R}
       \frac{D_2(y)\varphi(y)}{W(y)\max(b_*,T-y)}\,dy,\\
 M_1&=\frac{4\varphi(T-b_*)\sqrt{D_2(T-b_*)D_2(T+b_*)}}
                {W(T+b_*)},&
 C_1&=n J_{m-1}\int_{T/h_*}^\infty
     D_2(y)\varphi(y)e^{\theta y^2/2}\,dy .
\end{align*}
Here $D_2$ is the sum of squares of the first three normalized
Hermites. The outer Cauchy--Schwarz bounds require no higher
degree, and $0<D_2'(y)/D_2(y)\le 4/y$ for $y>0$
gives the same decreasing majorant for the near-threshold bound
$M_1$. The dilation bound $J_\ell$ of Section~\ref{sec:NL} remains valid.
Use the same ball quadrature with the $10^{-35}$ allowance beyond
$|y|=18$. This proves the first inequality of \eqref{PL:eq:posboth}
with
\[
 C_2=(L_2+A_1 J_m+(B_1+M_1)C_1)/K.
\]

Since $r<v$, removing $v^2E_2$ from the smoothing bound gives
\[
 \sum_{j\ge2} r^{j-1}E_j\le
 \left[r(1-r/v)C_2+(r^2/v^3)C_s\right]U_r
 \le (r/r_*)\,C_*\,U_r .
\]
Here $C_*$ is the bracket at $r_*$ and $C_s>v^2 C_2$ is checked.
Thus we need only prove
\[
 2(1-(r/r_*)C_*)\Lambda_r>E_1
\]
unless $f=C$ almost everywhere.

\paragraph{One lower array for the full interval}\label{at:PL:1.2}

Write $u=(X_i-X_j)/\sqrt2$, $w=(X_i+X_j)/2$,
$B_e^2=\sum_{\ell\ne i,j}(X_\ell+2w/m)^2$ for an edge $e$.
Let $g_r$ denote the negative-correlation interface derivative
envelope in Section~\ref{sec:NL}. By reflection, the
positive-correlation score satisfies
\[
 T_r(C_i-C_j)/r\ge g_r(-w,B_e) H_{\theta_R}(u)
 \quad(u\ge0),\qquad
 H_\theta(u)=\int_0^u e^{-\theta v^2/2}\,dv .
\]
As there, $\sigma_r g_r(-w,B_e)$ is log-concave in $a_r$.
Writing $z=a_r/a_*$, we have
\[
 1-(r/r_*)C_*\ge 1-z C_*/\sigma_*
                 \ge(1-C_*/\sigma_*)^z ,
\]
where $C_*<\sigma_*$. Hence
\[
 (1-(r/r_*)C_*)g_r(-w,B_e)
 \ge\min\{\sqrt2\alpha,\ (\sigma_*-C_*)g_{r_*}(-w,B_e)\}.
\]
In this inequality we also used $\sigma_r\le1$.
On the rectangle of Section~\ref{sec:NL} we form a dyadic lower bound $V$ for the
minimum. The second term uses
\[
 g_{r_*}(-w,B_e)=
 (\sigma_R/\sigma_*)g_R(-a_* w/a_R,a_*B_e/a_R),
\]
with the scaled upper coordinates rounded upward to the tabular
endpoints as in Section~\ref{sec:NL}. For the reversed
$w$-coordinate take the negative of the left endpoint before
scaling. All factors come from directed bounds, using denominator
$10^{11}$ for this array.

\subparagraph*{Small losses.}
Let $T_0=(J D_0^3)^{1/4}/(2n\alpha^2)$ be the endpoint trace
allowance in Section~\ref{sec:NL}. The proof by H\"older gives
$(D/\alpha)^2/n\le2T_0\Lambda_r$ for $D\le D_0$, since the
integrated exponential bound is unchanged by changing the sign
of $\gamma_r$ and using $\theta_r\le\theta_R$,
$\gamma_r\le\gamma_R$. Choose a rational $c$ rounded strictly
above $T_0/(1-C_*)$. It suffices to check
\[
 N^2\le 2(1-c)(1-(r/r_*)C_*)\Lambda_r .
\]
As in Section~\ref{sec:NL}, the exterior estimates apply
since $(1-c)(1-C_*)>1/2$ and those bounds use the absolute
value of $w$. On the rectangle the script uses the array
$(1-c)V/.96$ rounded down, with parameter $.04$ in the normal
integration code, so that the factor $.96$ yields at
most $(1-c)V$.

Use the same $N_*$ and preliminary test magnitude as in the
negative comparison, and 90 subdivisions per half in the line
code. In the low-degree field of Section~\ref{sec:NL} set
\[
 h_*=1,\quad l=.90,\quad
 \tau=\min(1.20,.58+.07(k-5)),\qquad\lambda=\beta=0 .
\]
The constant part of the field has zero pairing by balance.
Thus the two costs are simply $2(1-h_*)$, $2(1-l)$.
Use the same rational dual verification as for the negative
interval, with upper threshold one in the final tests. Together the three bounds give, for $D\le D_0$,
\[
 (S_r(C)-S_r(f))/r\ge2[c(1-C_*)-T_0]\Lambda_r
\]
with strictly positive coefficient. Section~\ref{sec:PC} uses this margin.

\paragraph{Angular tests for the larger losses}\label{at:PL:1.3}

For $k=5,6$ write $L(V)$ as in the negative comparison.
It suffices to check
\[
 2L(V)>N^2+(D/\alpha)^2/n
 \qquad (D_0\le D\le D_1).
\]
Use the angular calculation of Section~\ref{sec:NL} with
$A=1$, $\epsilon=0$ and $\lambda=\beta=0$. The linear test
may still use a free constant, since every label mass is $1/k$.
The constant and quadratic costs both vanish. Use the same
initial support slope $.38$, the same exterior allowance, and
the same rational coverage test on strips cut at multiples
of $1/50000$.

The only refinement is the fourth moment test in Section~\ref{sec:F67}, now applied at five and six
labels. We give all changes to that proof. Use its
notation $o$, $a_R$, $v_e$, $d'_e$ and replace \eqref{amseq:F67:quartic} by
\[
 \sum_e\|v_e\|^4\le U o^2,\qquad
 \sum_e (d'_e)^4\le V_4 a_R^2,\qquad
 V_4=\frac{k^2}{4(k-1)},
\]
where the respective $U$ are $2.667$, $3.126$. The second inequality follows from the
same fourth-power formula for centered vectors. In \eqref{amseq:F67:weighted-quartic} require
$h_v\ge .80 h_d\ge0$, since $.80^2 U>V_4$ in each case.

For the first inequality form the incidence matrix, integer kernel
basis, and matrices of $K_j,M_j$ exactly as in that subsection,
with $k$ vertex rows, $\binom{k}{2}$ columns and
$d=\binom{k}{2}-k$ free coordinates. The determinant of the
first $k$ columns has magnitude two, checked in each case.
For the five integers $c_j$ in \texttt{angular/check.py} the
code verifies positive definiteness of the matrix
\[
 A_*=10^8 U K_0-10^8 M_1-\sum_{j=0}^4 c_j(K_j-M_j).
\]
Indeed its construction uses signed 64-bit integers. The initial
matrices have entries of absolute value below 100 and the lists
have at most 36 elements. An entry of $K_j$ or $M_j$ thus has
absolute value at most $4\cdot36\cdot100^2$, and the weights
$c_j$ have magnitude at most $15\cdot10^8$. These bounds suffice
also for the weighted sum. A numerical inverse Cholesky factor
proposes an integer matrix $W$ by scaling by $10^{16}$ and
rounding. Arbitrary-precision integer products verify that
$W A_* W^T$ is strictly diagonally dominant with positive diagonal.
Consequently this matrix is positive definite, $W$ has full
rank and $A_*$ is positive definite. Substitution of $X=xx^T$
in the two forms gives the required bound.

Use the interpolation and exterior estimates of Section~\ref{sec:NL},
including $s^4/\kappa^2$ in the vertex tests and the factor $1.6$.
To check coverage, run \texttt{bash positive/local/verify.sh endpoints}
from the \hyperref[intro:code]{supplement directory}.

\Needspace{9\baselineskip}
\subsection{Stability and continuation at positive correlations}\label{sec:PC}

\subsubsection{Statement}\label{at:PC:1}
For $4\le k\le15$ let $r_k$ be the positive cutoff on page~\pageref{intro:ranges}.
Use the polar frame $L=BU$, scores $X=UG$, winner $w$ and
$D$ from page~\pageref{intro:map}. For balanced $f$ put $C=C_U=e_w$,
$m=1-f_w(G)$, $a=\EE m$ and
\[
 \Lambda_s=s^{-1}\la C-f,T_s C\ra,\qquad
 \mathcal E_s(f)=s^{-1}(S_s(C)-S_s(f)).
\]
\begin{theorem}\label{PC:thm}
Assume the inputs of Section~\ref{PC:inputs} and their certificates.
There are constants $b,\varepsilon>0$ such that for every
$4\le k\le15$ and $0<s\le r_k+\varepsilon$,
\[
 \mathcal E_s(f)\ge b\Lambda_s\ge b^2 a^2 .
\]
The constants are independent of the input dimension. The same
inequality holds on countably many independent Gaussian coordinates.
\end{theorem}

\subsubsection{The linear term}\label{at:PC:2}
The estimates in this subsubsection apply for any $k\ge2$ and any
frame $U$ with $UU^\top=P$, even without balance.
Write $\ph,\Phi$ for the standard normal density and distribution
function. For fixed $x\in P\R^k$ let $w$ maximize $x_i$, and put
$p_i(s)=(T_s C)_i(x)$ using the maximum rule on that space.
Taking $t=s/\sqrt{1-s^2}$, these probabilities are obtained
by maximizing independent standard normals plus $t x_i$, since
subtracting a common mean does not change the rule. Fix $i\ne w$,
put $d=x_w-x_i$, $d_j=x_w-x_j$ and subtract $tx_w$ from all
scores. Conditioning on the winning score gives
\[
 p_w(s)-p_i(s)=
 \int_{\R}\left[\ph(z)\Phi(z+td)-\ph(z+td)\Phi(z)\right]
            \prod_{j\ne i,w}\Phi(z+t d_j)\,dz.
\]
The bracket starts at zero at $td=0$. Its derivative in $td$ is
\[
 \ph(z+td)[\ph(z)+(z+td)\Phi(z)]>0,
\]
since $\ph(z)+z\Phi(z)=\int_{-\infty}^z(z-y)\ph(y)\,dy>0$.
All $d_j\ge0$. Thus the difference is nonnegative and nondecreasing
in $s$. Averaging against the label probabilities gives
\begin{equation}\label{PC:mono}
 s\Lambda_s=\EE\sum_i f_i(G)(p_w(s)-p_i(s))
 \quad\text{nondecreasing on }(0,1).
\end{equation}
Also, restricting $z$ to $[0,1]$ and integrating the derivative
up to $\min(1,td)$ gives
$p_w(s)-p_i(s)\ge c_k\min(1,td)\ge c_k s\min(1,d)$.
Consequently, putting $g(x)=\min_{i<j}|x_i-x_j|$,
\begin{equation}\label{PC:gap}
 \Lambda_s\ge c_k\EE[m\min(1,g(X))].
\end{equation}

Fix $0<u<1$ and $u/(2(1+u))<\lambda<1/4$.
With $Z$ the independent complementary input, put
\[
 I_\lambda(Z)=\int m(x,Z)e^{\lambda\|x\|^2}\,d\gamma(x).
\]
For $h=f-C$ we claim that, with $K$ independent of $s$ and
the dimension,
\begin{equation}\label{PC:smooth}
 a^2+\|I_\lambda\|_2^2+\|T_{\sqrt u} h\|_2^2\le K\Lambda_s .
\end{equation}
Apply Section~\ref{at:NG:3} with $b=0$, $d\nu=e^{\lambda\|x\|^2}d\gamma$
and $H=\min(1,g(x))e^{-\lambda\|x\|^2}$. Here $\nu(H\le q)\le K_0q$
still holds. The extra event from the constant one costs at most
$q\int e^{2\lambda\|x\|^2}d\gamma<\infty$ for $\lambda<1/4$.
Applying that section's inequality to $m(\cdot,Z)$ and averaging gives
\[
 a^2\le\|I_\lambda\|_2^2\le4K_0\EE[m\min(1,g(X))].
\]
Finally $|h_i|\le m$ and the active density at $u$ has exponential
coefficient $u/(2(1+u))<\lambda$ as in Section~\ref{sec:NC}. Conditioning on
the complementary pair gives
$\|T_{\sqrt u}h\|_2^2\lesssim\la I_\lambda,T_u I_\lambda\ra
\le\|I_\lambda\|_2^2$, proving \eqref{PC:smooth}.

\subsubsection{Continuation}\label{at:PC:3}
For fixed $k$ put $r=r_k$ and extend $\mathcal E_s(f)$ at zero
by $\mathcal E_0(f)=\mu^2/n-\|L\|_F^2$. We use two inputs
verified in Section~\ref{PC:inputs}.
\begin{enumerate}
\item[(i)] In dimension $n$, $\mathcal E_s(f)\ge0$ for $0\le s\le r$
with equality only for regular simplex partitions.
\item[(ii)] For some $D_0,c_0>0$, if $D\le D_0$ then
$\mathcal E_s(f)\ge c_0\Lambda_s$ throughout $0<s\le r$ in all
finite dimensions.
\end{enumerate}

\subparagraph*{Approach to the simplex.}
The lemma on first moments of near maximizers in
Section~\ref{sec:C3} applies to every $k$ under
(i). Thus $\mathcal E_s\ge0$ in every finite dimension, and
$\mathcal E_s(f_j)\to0$ at any $s\in[0,r]$ implies
$\mathcal E_0(f_j)\to0$, even for varying dimensions.

For clarity, the last convergence forces $D(f_j)\to0$.
Set $W=\|L\|_F^2$. For $W>0$ put $\alpha=\mu/n$ and use scores $\sqrt{n/W}\,LG$
with covariance $P+H=nLL^\top/W$. Conditioning $f$ on these
scores preserves the masses and the expected score $\sqrt{nW}$.
The quantitative consequence at equal masses in Section~\ref{sec:B}, Part II therefore gives
\[
 \sqrt{nW}\le\mu(1-c_k\|H\|_F^2).
\]
Indeed that bound applies in all sizes, and its pairwise
variances are bounded by $2n$ by the trace normalization.
Hence $W\le\mu^2/n$ and convergence to this upper bound gives
$LL^\top\to\alpha^2P$, so $\tr B\to\mu$. This also verifies (i)
at zero. Equality gives $D=0$, and
$D=\alpha\EE[X_w-\sum_i f_i X_i]$ forces $f=C$ almost surely.

\subparagraph*{Continuing the local estimate.}
Take $u=1/5$ and $\lambda=1/10$ in \eqref{PC:smooth}.
For $D\le D_0$ and $r\le s\le1/10$ set
$Q_s(h)=s^{-1}\la h,T_s h\ra$. Balance gives
\[
 Q_s(h)=\sum_{d\ge1}s^{d-1}\|\Pi_d h\|_2^2,\qquad
 \mathcal E_s(f)=2\Lambda_s-Q_s(h).
\]
Since $(d-1)(1/10)^{d-2}\le K_2 u^d$ for $d\ge2$,
\eqref{PC:smooth} gives
$Q_s(h)-Q_r(h)\le K_3(s-r)\Lambda_s$.
Decrease $c_0$ below one if necessary. By (ii) and \eqref{PC:mono},
\[
 Q_r(h)\le(2-c_0)\Lambda_r
           \le(2-c_0)(s/r)\Lambda_s .
\]
Consequently $\mathcal E_s(f)\ge (c_0/2)\Lambda_s$ for all
$s$ sufficiently close to $r$ from above, with no change to
the allowed $D_0$.

\begin{proof}[Proof of Theorem~\ref{PC:thm}]
Suppose for fixed $k$ that there exist $s_j\in(0,r+1/j]$ and
balanced $f_j$ with
$\mathcal E_{s_j}(f_j)<j^{-1}\Lambda_{s_j}$.
Pass to a subsequence with $s_j\to s\in[0,r]$.
The quantities $\Lambda_{s_j}$ are uniformly bounded, since
$\|T_{s_j} C-\EE C\|_2\le s_j$ by Hermite expansion and
$\|f_j-C\|_2\le\sqrt2$. The function $\mathcal E_t(f)$
is uniformly Lipschitz in $t\in[0,1/10]$ by the same derivative
bound on its positive degrees. Thus $\mathcal E_s(f_j)\to0$,
using nonnegativity at $s$, and consequently $D(f_j)\to0$.
The continued local estimate and (ii) then give a contradiction.
This proves the first lower bound with positive constants for
each $k$. Use \eqref{PC:smooth} and take common smaller constants
for all $k$ to obtain both bounds. On a countable product, choose an
orthonormal Gaussian basis starting with the polar coordinates
and condition on increasing finite initial segments containing
them. The entire centroid matrix is unchanged, since all its
complementary coefficients vanish. The same holds for
$\Lambda_s$ and $a$, and stabilities converge by $L^2$ convergence.
\end{proof}

\subsubsection{Inputs from the positive comparisons}\label{at:PC:4}\label{PC:inputs}
We check (i) at positive correlations and (ii) using the
accompanying finite-dimensional proofs and their certificates.

\subparagraph*{Four labels.}
Use Section~\ref{sec:P4}, with the tetrahedral
coordinates of the negative comparison. As in
Section~\ref{sec:NC}, the matrix of the four vertices is an
isometry onto $P\R^4$, so $D$ is unchanged. The main inequality
is
\[
 \mathcal E_s(f)\ge\min\{D^2/(20000\alpha^2),.000017\}
 \qquad(0<s\le .08).
\]
This implies (i) and $\mathcal E_s(f)\ge c D^2$ uniformly since
$D\le3\alpha^2$. For $D\le .0118$ use the operator estimate
with all three pair weights $.88$. In its notation, the transfer scores sum to $\Lambda_s$, the omitted
degrees charge at most $.0001\sum_e2\Lambda_e$, and the
remaining charge is a quadratic form in $j=(j_e)$ with a
uniformly bounded matrix, by affine interpolation of fixed
matrices. The nonnegative entries of $j$ sum to
$D/(\sqrt2\alpha)$. Therefore
\[
 \mathcal E_s(f)\ge 2(1-.88-.0001)\Lambda_s-K_4D^2 .
\]
Absorbing the last term by the previous bound proves (ii).

\subparagraph*{Five through fifteen labels.}
For $s\le r_k$ the small-loss estimate of Section~\ref{sec:PL} gives (ii)
directly with $c_0=2[c(1-C_*)-T_0]>0$, since $r_k\le r_*$.
If $\mathcal E_s(f)\le0$, Section~\ref{sec:P56} puts five and six labels
inside the extended range $D\le D_1$ of Section~\ref{sec:PL}. Sections~\ref{sec:P79} and \ref{sec:P10}
put seven through fifteen inside $D\le D_0$. Thus the strict
comparison in Section~\ref{sec:PL} proves (i).

\Needspace{9\baselineskip}
\subsection{A penalty for unequal masses}\label{sec:PU}

Let $k\ge3$ and let $f$ be a fuzzy partition of arbitrary masses. For any frame
$VV^\top=P$ let $C_V$ select the largest score $X_w$ of $X=VG$.
With Section~\ref{sec:PC}'s notation write $a_V=\EE(1-f_w)$ and
$\Lambda_V=s^{-1}\la C_V-f,T_s C_V\ra$. Write $U$ for
a polar frame of $f$. For $0<s<1$ set
\[
 \zeta=\|\EE f-\1/k\|^2,\qquad
 J_s(f)=\frac{S_s(C_V)-S_s(f)+\zeta}{s},
\]
independent of $V$. We transfer a balanced estimate in distance
to the nearest simplex to one in the polar frame.
\begin{theorem}
Suppose \(s_0<1\) and for some \(b>0\), throughout \(0<s\le s_0\),
all balanced assignments satisfy
\[
                    J_s(f)\ge b\inf_V a_V^2 .
\]
Then there exist \(K,c>0\), depending only on \(k,s_0,b\), such
that throughout the same interval all assignments satisfy
\[
                  J_s(f)+K\zeta\ge c\Lambda_U\ge c^2 a_U^2 .
\]
\end{theorem}

For $k=3$ use Section~\ref{sec:C3}'s global positive stability theorem
through $4/5+\epsilon$ for some $\epsilon>0$. Its distance is
$2\inf_V a_V$. For $4\le k\le15$ use Section~\ref{sec:PC}'s extended ranges.

\begin{proof}
Let \(h=f-C_V\), \(m=1-f_w\), and let \(P_j\) denote orthogonal
projection to Hermite degree \(j\). Fix \(s_0<u<1\) and put
\[
 Q_s(h)=\sum_{j\ge1}s^{j-1}\|P_j h\|_2^2.
\]
For any frame \(V\),
\[
 J_s(f)=2\Lambda_V-Q_s(h),\qquad
 Q_s(h)\le u^{-1}\|T_{\sqrt u} h\|_2^2 .
\]
Indeed the mean of \(C_V\) is uniform and
\(\sum_i h_i=0\). Constants below may depend on \(k,s_0,u,b\).
We prove, for any \(\delta>0\),
\begin{equation}\label{PU:interp}
 a_V^2\lesssim \Lambda_V,\quad
 Q_s(h)\lesssim\Lambda_V,\quad
 Q_s(h)\le\delta\Lambda_V+C_\delta a_V^2 .
\end{equation}

\subparagraph*{Interpolation in the complementary variables.}
Choose $u/(2(1+u))<\lambda<\lambda'<1/4$ and take
$I_\lambda,I_{\lambda'}$ as in Section~\ref{at:PC:2}. Its
estimates for arbitrary frames and masses give the first two
bounds in \eqref{PU:interp} and $\|I_{\lambda'}\|_2^2\lesssim\Lambda_V$.
Keeping the correlation of the complementary pair there and
using Gaussian hypercontractivity gives
\[
 \|T_{\sqrt u} h\|_2^2
 \lesssim\la I_\lambda,T_u I_\lambda\ra\le\|I_\lambda\|_{1+u}^2 .
\]
Choose $0<\theta\le\min(1-\lambda/\lambda',(1-u)/(1+u))$.
H\"older first on the active space and then on its complement gives
\[
 I_\lambda\le I_0^\theta I_{\lambda'}^{1-\theta},\qquad
 \|I_\lambda\|_{1+u}\le
 \|I_\lambda\|_{2/(1+\theta)}
 \le a_V^\theta\|I_{\lambda'}\|_2^{1-\theta} .
\]
The weighted arithmetic-geometric mean inequality now proves
the last bound in \eqref{PU:interp} for any $\delta>0$.

\subparagraph*{Comparison of frames.}
Uniformly for any \(V\) we have
\begin{equation}\label{PU:frames}
                          \Lambda_U\lesssim\Lambda_V .
\end{equation}
Indeed the centroid of \(C_V\) is \(\mu V/n\), with \(\mu\)
the mean maximum of \(k\) independent standard normals.
The polar frame \(U\) minimizes the Frobenius distance of the
centroid of \(f\) to these matrices. Hence
\[
 (\mu/n)\|U-V\|_F\le2\|P_1(f-C_V)\|_2\lesssim\sqrt{\Lambda_V}.
\]
Also
\(\|T_{\sqrt u}(C_U-C_V)\|_2\lesssim\|U-V\|_F\), by integrating
the gradient of the Gaussian density in the translated mean
on the active subspace and averaging the squared difference.
Thus \(Q_s(f-C_U)\lesssim\Lambda_V\), since the same bound
holds in frame \(V\). Use
\(2\Lambda_U=J_s(f)+Q_s(f-C_U)\) and \(J_s(f)\le2\Lambda_V\).

\subparagraph*{Balancing inside strips.}
If the result fails, there are assignments and parameters with
\(J_s(f)+j\zeta<A/j\), \(A=\Lambda_U>0\), as \(j\to\infty\).
By \eqref{PU:interp},
\(J_s(f)\ge-C A\), so \(\zeta=o(A)\).
We have \(A\le\sqrt2\) by Hermite expansion and
\(\|f-C_U\|_2\le\sqrt2\). Pass to a subsequence on which
\(A\) has a limit. We construct balanced \(f'\) with
\[
 \EE\|f'-f\|=O(\sqrt\zeta),\qquad
                    |J_s(f')-J_s(f)|=o(A).
\]
If the limit of \(A\) is positive, move the surplus masses
to deficit cells in constant fractions of the donor functions.
This gives the first bound. The \(L^2\) change is \(o(1)\)
and \(J_s\) is uniformly Lipschitz in \(L^2\) on assignments
by its expansion in degrees \(j\ge1\), giving the second.

Otherwise \(A\to0\). Work in the polar coordinates \(X=UG\).
For each ordered pair \(i,j\), the set where \(i\) wins, \(j\)
is second, \(\|X\|\le R_0\), and \(0<X_i-X_j<t\) has Gaussian
measure at least \(c_0t\) for small \(t>0\), with fixed
\(R_0,c_0>0\). Indeed take a bounded neighborhood of a point
on the pair's open common face and integrate first in the
normal coordinate. These sets are disjoint and their union
has measure \(O(t)\) by the bounded densities of the gaps.
Take \(t=C_1\sqrt A\) with \(C_1\) large. The available
\(f_i\)-mass in the corresponding set is at least
\(c_0 t-a_U\ge\sqrt A\) by \eqref{PU:interp}.
Route the surplus to deficits by moving fractions of \(f_i\)
to \(j\) in these sets. The required total mass is
\(O(\sqrt\zeta)=o(\sqrt A)\).

Writing \(e=f'-f\), the linear cost satisfies
\(|\la e,T_s C_U\ra|/s\lesssim t\sqrt\zeta=o(A)\).
Indeed two winning probabilities agree at equal coordinates
and their difference is Lipschitz with constant \(O(s)\)
by Gaussian translation. The preceding joint density bound
on the bounded active region gives
\[
 Q_s(e)\lesssim
 \EE_Z\left(\int\|e(X,Z)\|\,d\gamma(X)\right)^2
 \lesssim t\sqrt\zeta=o(A).
\]
For the last step the inner integral is uniformly \(O(t)\)
by support. Since \(Q_s(f-C_U)\lesssim A\), Cauchy--Schwarz
for the mixed term gives the desired bound on \(J_s(f')\).

Now the balanced hypothesis gives
\(b\inf_V a_V(f')^2\le J_s(f')\le o(A)\).
By the first bound on the adjustment,
there is a frame \(V\) with \(a_V(f)=o(\sqrt A)\).
Apply \eqref{PU:interp} at this frame with \(\delta=1\).
Then \(J_s(f)\ge\Lambda_V-o(A)\), which by
\eqref{PU:frames} contradicts \(J_s(f)<A/j\).
This proves the theorem after decreasing \(c\) if necessary.
\end{proof}

Conditioning on increasing finite subspaces containing the
polar frame preserves \(\zeta,\Lambda_U,a_U\) and gives
convergence of the stabilities by \(L^2\) contraction.
Consequently the conclusion extends to countable Gaussian products.

\clearpage
\section{Positive and negative stability for large label counts}\label{sec:topic:K}
\subsection{Finite comparisons, asymptotics and uniform stability}\label{sec:K}

\subsubsection{The negative \texorpdfstring{MAX-$k$-CUT}{MAX-k-CUT} interval above fifty labels}\label{at:K:1}
\label{K:sec:fullneg51}

We use the assignment, width and transfer estimates of Section~\ref{sec:B}.
Here the Roman numerals refer to the divisions of Section~\ref{sec:B}. The symbol \(B_f\)
denotes the centroid matrix itself, called \(L\) on page~\pageref{intro:map}, and
\(Q_0\) is its polar frame. Write \(p=\mathbb E f\), \(u=\mathbf1/k\) and
\(\zeta_f=\|\mathbb E f-u\|^2\). For \(k\ge16\) we prove
\[
 S_{-\theta/n}(f)-S_{-\theta/n}(C)\ge (1-\theta)\zeta_f
 \quad(0<\theta\le1,\ n=k-1),
\]
with equality only for regular assignments. We first take \(k\ge51\)
and use Parts I--V. Section~\ref{K:sec:fullneg16} uses Part VI for
the smaller values. Section~\ref{K:sec:combined16} gives a common
stability bound for both signs.

\subparagraph*{Normalization.}
Set \(\rho=-\theta/n\). Use the Hermite energies \(E_j\) and \(A_j=E_j(C)\), and set
\(D_j=E_j(f)-A_j\). Use the notation of Part I, in particular
\(w=E_1(f)\), \(F=A_1=\mu^2/n\), \(z=k\|p-u\|\),
\(\xi=1-w/F\), \(m=\mu\sqrt{k/n}\),
\(v=k^{-1}\sum_i(k\|\mathbb E X f_i\|/m-1)^2\).
Denote the loss in expected unit score by
\(\Delta=m(\xi+v)/2\ge0\). We use
\begin{align*}
 {\mathcal D}_\theta(f)
 &=\frac{n^3}{\theta}
    \left(S_{-\theta/n}(f)-S_{-\theta/n}(C)
                -(1-\theta)\|p-u\|^2\right)\\
 &= \frac{n^3}{k^2}z^2+n\mu^2\xi
       +\theta n D_2-\theta^2D_3
       +\sum_{j\ge4}(-1)^j\theta^{j-1}n^{3-j}D_j .
\end{align*}
Thus degrees zero and one have exactly the original weights.
Assume \({\mathcal D}_\theta(f)\le0\).

\paragraph{Entry}\label{at:K:1.1}
For \(51\le k\le10^6\) use the stages of Parts I and IV.
For the entropy estimate, dropping favorable terms and bounding
all even reference energies and all odd assignment energies separately
by \(1/2\) gives
\[
 n^3z^2/k^2+n\mu^2\xi\le n/2+1/2 .
\]
This is the same preliminary bound as in Part IV. The even bound here
uses that the simplex winner for \(X\) differs from that for \(-X\)
almost surely. The entropy estimate there gives, with \(q=2\log k\),
\[
 w\le q(1/k+z^2/k^2)+2/(ek),\qquad
 z^2/k\le\frac{q+2/e-kF+k/(2n)+k/(2n^2)}{n-q}.
\]
For \(k\ge51\) one has \(q/k<.155\) and \(1/k<.020\). Dropping
\(-kF\) gives \(z^2/k<.219\) and \(w<.205\).

For \(51\le k\le1000\) the entry tables give \(A_3<.172\).
Hence
\[
 \theta^2 D_3\le \tfrac12-w-A_3
\]
since the right side is nonnegative. The unrestricted quadratic
test gives
\[
 -n D_2\le 2h\lambda_2\Delta+\lambda_2 T_2(h),\qquad
 T_2(h)=k\mathbb E(Z-h)_+^2,\quad Z\sim N(0,1).
\]
Its right side is nonnegative. Use precisely the same \(h\) as
in the original unrestricted stage. The adverse degrees \(j\ge4\)
cost at most \((1/2-1/k-A_2)/n+1/(2n^2)\), so the unrestricted
stage is unchanged. For \(1001\le k\le10^6\) it suffices to use
\(\theta^2D_3\le1/2\). With \(b=Q^{-1}(1/k)\), \(Q\) the normal
upper tail and \(h=1.5b\), the coefficient \(A\) in the unrestricted
stage is now \(n\mu^2-h\lambda_2m\). It still lies between
\(.98n\mu^2\) and \(n\mu^2\). The stated estimates on \(C_1,B_1,E,E'\)
there use only \(A\le n\mu^2\) and
\(E\le1/2+1/(2n)+1/(2n^2)+\lambda_2T_2(h)\) and so still apply.
Consequently the original mass restrictions hold.

\subparagraph*{Interpolation of the refined stages.}
Put \(R=L\Delta+C+T+B_\ell Fv+B_pz^2/k^2+\sum_i(a_i^-)^2\),
with the bounds used at the corresponding stage of the endpoint
proof. For both the original and the improved conditional test,
the estimate on \(D_3-n D_2\) is the same as \(R\) with
\(T\) and the quartic contribution to \(L\) omitted.
The adverse higher terms are bounded by
\[
 \sum_{j\ge4}(-1)^{j+1}\theta^{j-1} n^{3-j}D_j
 \le \theta^2(T+L_4\Delta),
\]
where \(L_4\) is the quartic contribution to \(L\). Indeed the
quartic test bounds \((A_4-E_4(f))/n\) by the quartic constant
plus \(L_4\Delta\). The constant is nonnegative, by using the same
test on \(C\). The remaining odd assignment and even reference
energies are bounded separately by nonnegative terms. Every
one of these estimates has a multiplier at most \(\theta^2\).

Choose an additional threshold \(H\) satisfying
\[
 H\lambda_2\le L,\qquad \lambda_2 T_2(H)\le 2(C+T).
\]
All bounds here may use the same outward roundings as the final
coefficients of the corresponding stage. Then \(-nD_2\le2R\).
Combining the estimates by
\[
 -\theta nD_2+\theta^2D_3
   =\theta^2(D_3-n D_2)+\theta(1-\theta)(-nD_2)
\]
gives total cost at most \((2\theta-\theta^2)R\le R\). This
recovers the original refined inequalities including the stages
where the negative cubic parts still occur.

For \(51\le k\le1000\) take \(H=6\). The rational checks in
\texttt{entry51.py} give
\(\lambda_2<10,\ L\ge6\lambda_2,\ C+T\ge1/2000\).
Here \(T_2(H)\le2k\varphi(H)/H^3\) by integration of
\(x^2\varphi(H+x)\le x^2\varphi(H)e^{-Hx}\) over \(x>0\).
Since \(\varphi(6)<10^{-8}\), this suffices.
For \(1001\le k\le10^6\) take \(H=2b\). The upper bounds
used for \(L,C+T\) in the block calculation of Part IV are
\(2.1b^4+1.6b^{5/2}k^{1/4}\) and a quantity at least \(1/k\),
respectively. Since \(b>3.09,\ \lambda_2\le1.14 b^2\),
the first condition follows. Also
\[
 \lambda_2 T_2(2b)\le .57e^{-3b^2/2}\le Q(b)=1/k
\]
using \(Q(b+x)\le Q(b)e^{-bx-x^2/2}\) for \(x\ge0\) and
\(Q(b)\ge b\varphi(b)/(1+b^2)\).
This proves all required entry bounds in the finite range.
For \(k\ge10^6\) the entry inequality of Part V follows directly
by dropping favorable degrees, since all absolute weights above
degree one are at most those used there. The remaining part of
the entry argument is independent of \(\theta\).

\paragraph{Localization}\label{at:K:1.2}
Let \(h=f-C=h_g+h_b\), \(g=C+h_g\), in the frame and on the
good and bad regions from Parts III and IV. Replace the bad cost by
\[
 \Lambda_b(\theta)=\frac{n^3}{\theta}
           \langle h_b,T_{-\theta/n} C\rangle .
\]
Put \(r=1/n\). The positive kernel estimate stays at \(r\), namely
\[
 n^3\langle h_b,T_r h_b\rangle\le\epsilon\Lambda_b(\theta)
\]
with \(\epsilon=2\cdot10^{-6}\) in Part III and \(\eta_n/n^2\)
in Part IV. To see this, in the reflection calculation for
the score use \(a=\theta/\sqrt{n^2-\theta^2}\), keeping
\(d_0,J,\beta\) as in the endpoint proof. On each incident
pair, with coordinate \(u_0\) along its unit normal, the lower
bound for the absolute conditional winning probability difference
divided by \(\theta\) is
\[
 \frac{2ad_0}{\theta}e^{-a^2J/(4\beta)}
   |u_0|e^{-(a^2/2+\beta)\|x\|^2}.
\]
It has the required sign. It is at least the lower bound used at
\(\theta=1\). Indeed the logarithmic derivative of
\((a/\theta)e^{-a^2J/(4\beta)}\) equals
\[
 \frac{\theta}{n^2-\theta^2}
  \left(1-\frac{n^2J}{2\beta(n^2-\theta^2)}\right)\le0 .
\]
Here \(d_0^2\le k^{-1}\sqrt{3/k}\) by Cauchy--Schwarz, so
\(J=2\log(\sqrt{3/k}/d_0^2)\ge2\log k\), and the estimate
continues to hold if a smaller lower bound for \(d_0\) is used.
Thus the tilted measure and all tail integrals controlling the
positive kernel remain unchanged.

\subparagraph*{Signed term on the good set.}
The needed bound is
\[
 2\sum_{j\ge3}(-\theta/n)^{j-3}\langle h_g,P_j C\rangle
         \le L_k\delta_g
\]
with the same \(L_k\) as in Parts III and IV.
For \(51\le k\le91\) apply the signed polynomial calculation of
Part III, with each term of degree \(d\) in the inner sum
multiplied by \(\theta^{d-3}\). That sum has nonnegative
coefficients, so its range on \([0,1]\) is enclosed by its
values at 0 and 1. This is the only modification of
\texttt{big/cross.py}. The tail beyond degree ten is bounded
in absolute value as before. The code \texttt{cross51.py}
certifies \(L_k=.56\) for all these integers, with 1711
accepted boxes in total.

For \(k\ge92\) apply the convexity calculation of Part IV with
\(s=\theta/n\) in place of \(r\) in the noise operator and
\(a=s/\sqrt{1-s^2}\). In its notation,
\((a-s)(I-(a+s)hJ)\ge0\) by the same bound on \(a+s\).
After cancelling the first two projections, multiply the remainder
by \(-2/s^3\), obtaining an upper bound on the ratio to the
coordinate gap of
\[
 3(a/s)^3\mathbb E G_{aM}(X_k).
\]
Both \(a/s\) and \(aM\) are at most their endpoint values,
and \(G_b\) increases with \(b\). Hence every row of the
uniform table holds. These signed estimates cost at most
\(\theta^2 L_k\delta_g\le L_k\delta_g\) in the normalized energy.

\subparagraph*{Collection and equality.}
The symmetric operator for the normalized quadratic form has
Hermite weights \(w_0=n^3,\ w_j=(-1)^j n^{3-j}\theta^{j-1}\)
for \(j\ge1\). Its cross term between \(h_b\) and \(C\) is
exactly \(2\Lambda_b(\theta)\), since the mass vector of \(C\)
is uniform. The absolute weights satisfy
\(|w_j|\le n^3r^j\). Thus the cost of the bad square is at most
\(\epsilon\Lambda_b(\theta)\), and that of the mixed term is at most
\[
 \tfrac12\Lambda_b(\theta)+2\epsilon\sum_{j\ge0}|w_j|E_j(h_g).
\]
In particular the debit at degree four is absorbed by the favorable
term \(w_4 E_4(h_g)\) even for arbitrarily small \(\theta\).
All other debits are no larger than before. The moment estimates,
comparison of centroid matrices and polar correction used only
the positive kernel bound, the fixed regions, and the first two
weights. Accordingly the local energy comparisons of Parts III
and IV are valid with \({\mathcal D}_\theta(f)\) on the left,
\(\Lambda_b(\theta)\) in place of \(\Lambda_b\), and
\(\theta n(E_2(g)-A_2)\) in place of \(n(E_2(g)-A_2)\).

In the final applications of those comparisons, the latter
unweighted term is bounded below by
\(-\lambda_2x_0m(\xi_g+v_g)\) minus a nonnegative error,
either a fixed tail or a multiple of \(\delta_g\).
Since \(\xi_g+v_g\ge0\), that same lower bound applies with the
factor \(\theta\). Thus each of the width and distortion estimates
and all the final scalar contradictions apply with exactly the
same coefficients. The remaining equality case has zero bad cost
and zero expected score loss in the simplex frame, forcing \(f=C\)
almost everywhere as in Part III. Conversely \(f=C\) gives equality.

\subparagraph*{Verification.}
The five checks in this section use \path{negative/k16plus/} in the
\hyperref[intro:code]{computational supplement}. The command
\texttt{bash verify.sh summary} in the supplement directory runs
them on saved tables staged in a temporary copy of \path{base/}.
For individual runs with regenerated inputs, first produce
\texttt{slices.csv} in \path{base/big/entry/} and \path{base/above/entry/}.
Then, in \path{negative/k16plus/}, run \texttt{python3 entry51.py ../../base}
and \texttt{python3 cross51.py ../../base} with assertions enabled and
\texttt{python-flint} 0.9.0.
The first check uses exact rational arithmetic
on the outward bounds, and the second imports the original
272-bit ball arithmetic routine. Neither modification samples
the correlation parameter.

\subsubsection{The negative \texorpdfstring{MAX-$k$-CUT}{MAX-k-CUT} interval from sixteen to fifty labels}\label{at:K:2}
\label{K:sec:fullneg16}

Retain \({\mathcal D}_\theta,D_j,\Delta\) from Section~\ref{K:sec:fullneg51}.
For \(16\le k\le50\) we also use the endpoint theorem itself.

\subparagraph*{An interpolation that eliminates degree three.}
We may assume \(0<\theta<1\) and \({\mathcal D}_\theta(f)\le0\).
Define
\[
 {\mathcal Q}_\theta=\frac{{\mathcal D}_\theta-\theta^2{\mathcal D}_1}{1-\theta^2},
 \quad \alpha=\frac{\theta}{1+\theta},
 \quad \beta_j=\frac{\theta^2(1-\theta^{j-3})}{1-\theta^2}\quad(j\ge4).
\]
Then \(0\le\alpha\le1/2\) and \(0\le\beta_j\le(j-3)/2\).
The endpoint theorem gives \({\mathcal Q}_\theta(f)\le0\), where
\[
 {\mathcal Q}_\theta(f)=n^3z^2/k^2+n\mu^2\xi+\alpha nD_2+
       \sum_{j\ge4}(-1)^{j+1}\beta_j n^{3-j}D_j .
\]
This formula is used for entry, and later on the good region.
We do not need a global lower bound on \({\mathcal Q}_\theta\).

\paragraph{A new entry profile}\label{at:K:2.1}
As in the previous section the entropy bound applies directly
to \({\mathcal D}_\theta(f)\le0\), and gives \(r_i<6\) by the
integer checks. For \(h>0\) define
\[
 C_h=h\lambda_2m/2,\quad
 R_h=\lambda_2 T_2(h)/2,\quad
 T_2(h)=k\big[(1+h^2)Q(h)-h\varphi(h)\big],
 \qquad \lambda_2=n(\nu-1)/(n-1).
\]
Here \(\nu\) is the second raw moment of the independent maximum.
The quadratic tangent estimate used previously gives
\(\alpha n D_2\ge-C_h(\xi+v)-R_h\), using \(\xi+v\ge0\).
The sequence \((j-3)n^{3-j}\) decreases for \(j\ge4\).
Bound the even assignment energies beginning at four by
\(1-1/k\) and the odd reference energies beginning at five by
\(1/2\). With \(h=3.20\) the initial estimate is
\[
 (n\mu^2-C_h)\xi+n^3z^2/k^2-C_hv
       \le (1-1/k)/(2n)+1/(2n^2)+R_h.
\]
Use the level-zero panels in Part VI and the two Schur complements
there, without any lower tail addition. The output gives upper
bounds \(\bar v,\bar z,\bar \xi\). Put
\(\lambda=\max(\bar v,\bar \xi)\) and
\(\Delta_0=m(\lambda+\bar v)/2\). Thus \(|\xi|\le\lambda\)
and \(\Delta\le\Delta_0\).

\subparagraph*{Restricting the even energies.}
For \(a>0\) put
\[
 M_a=1-\frac{m-\Delta_0-k(\varphi(a)-aQ(a))}{a}.
\]
The overlap \(\mathbb E\sum_i f_i(X)f_i(-X)\) is at most \(M_a\).
Indeed put \(g_i(X)=\min(f_i(X),f_i(-X))\). These even functions
have zero centroids and dominate the products. For each unit
centroid direction \(u_i\), using any unit direction if its centroid
vanishes, bound the score on \(f_i-g_i\) by
\(a(f_i-g_i)+(\langle u_i,X\rangle-a)_+\). Summing and integrating
gives
\[
 m-\Delta_0\le a\Big(1-\sum_i\mathbb E g_i(X)\Big)
                           +k(\varphi(a)-aQ(a)).
\]
The even Hermite energy is therefore at most \((1+M_a)/2\).
Use \(h=4\) and put
\[
 B_{\rm ev}=\frac{1+M_a}2-\frac1k-A_2+
           \frac{\lambda_2}{n}(2h\Delta_0+T_2(h)),\qquad
 A_2=\frac{\lambda_2^2 k(n-1)}{2n^3}.
\]
The quadratic tangent test implies
\(\sum_{j\ge4,\ j\ {\rm even}}E_j(f)\le B_{\rm ev}\).
Choose \(a=1.6,1.75,1.9,2.1\) on the successive ranges
\(16\)--\(17\), \(18\)--\(23\), \(24\)--\(35\), \(36\)--\(50\).
Since the odd reference energy beginning at five is at most
\(1/2-F\), the result in the normalized variables
\(X=n^2\xi,\ V=n^2v,\ Z=nz/\mu,\ p=n/k\) of Part VI is
\[
 (1-c)X+p^2 Z^2-cV\le d,\qquad
 c=\frac{C_h}{n\mu^2},\qquad
 d=\frac{B_{\rm ev}/(2n)+(1/2-F)/n^2+R_h}{F}.
\]
This is our only refined entry profile. The algorithm of Part VI,
with the new input bounds and price radius, excludes \(T_f>T_b\),
where \(T_b\) is unchanged from the endpoint proof.
Here \(T_f\) measures the squared Frobenius distance of the normalized
centroid Gram matrix from the simplex projection.
The verifier below supplies these comparisons and the local
range checks. It uses none of the axial or shifted energy profiles.

\paragraph{Two local estimates}\label{at:K:2.2}
Use the exceptional transfers \(h_b\), the surviving transfers \(h\)
and the assignment \(g=C+h\) in the polar frame of Part VI.
Write \(\delta\) for the expected loss of the original linear score
on \(g\). Use \(\Lambda_b(\theta)\) from
Section~\ref{K:sec:fullneg51}. The same argument there for the score
lower bound preserves the endpoint estimate
\(n^3\langle h_b,T_{1/n}h_b\rangle\le\epsilon\Lambda_b(\theta)\).
The modified \(J=(k\lambda_2/(n\mu))^2(n-1)/(2k)\) of Part VI
satisfies \(J>2\cdot.14/n\), as checked by the verifier. This
suffices for both choices of the parameter \(\beta\) in that
argument.

Put \(\tau=1.88\) for \(k=16,17\) and \(1.6\) for \(k\ge18\),
and write \(\eta=\epsilon/\tau\). Weighted Cauchy--Schwarz
as in the preceding section gives
\begin{align*}
 {\mathcal D}_\theta(f)\ge{}&\theta^2 P+(1-\theta^2)Q'
                        +(2-\tau-\epsilon)\Lambda_b(\theta),\\
 P={}&{\mathcal D}_1(g)-\eta\sum_{j\ge0} n^{3-j}E_j(h),\\
 Q'={}&{\mathcal Q}_\theta(g)-\eta\sum_{0\le j\le2} n^{3-j}E_j(h).
\end{align*}
Indeed for \(j\ge3\) the absolute weight of degree \(j\) is at
most \(\theta^2 n^{3-j}\). For \(j\le2\) use \(n^{3-j}\).
The term \(P\) is the expression already bounded in Part VI
before the polar correction. Thus for \(P+(2-\tau-\epsilon)
\Lambda_b(\theta)\) we have exactly the original local lower
bound, with the new bad cost. In particular the positive quadratic
residual remains available in this term.

\subparagraph*{Signed interpolation error on the good region.}
For a surviving transfer from \(w\) to \(i\), put
\(u=X_w,\ v'=X_i,\ r=1/n\) using the original centered scores.
The additional pointwise estimate is
\[
 -2\sum_{j\ge4}\beta_j(-r)^{j-3}
        P_j(C_i-C_w)(X)\le1.85(u-v').
\]
This is the adverse linear term in \({\mathcal Q}_\theta(g)\).
To verify it divide by \(u-v'>0\), ties following by antisymmetry.
Use the Part III signed polynomial through \(N=10\), multiplying
the inner weight at degree \(j\) by an interval
\([-(j-3)/2,0]\) including the zero weight at \(j=3\).
Each original inner weight is nonnegative. Thus the script
\texttt{cross16.py} multiplies the original grouped coefficient
by the interval with endpoints zero and the negative half of the
weighted mean of \(j-3\). The original moment quadrature proof
applies since \(N+1\le k\le91\).

For \(k=16,17\) use the score range \([-6.13,5.62]\) and the
bound \(2k+39\) on the centered squared radius. For the other
integers use \([-7,6.10]\) and \(2k+36\). These radius bounds are
below \(5k\). In the Part III range calculation the upper bound
on the sum of squares off the two coordinates uses the specified
radius, and every other coordinate is between the negative cutoff
and \(u\). For the absolute tail beyond \(N\), use the Part III
first omitted term multiplied by \((N-2)/2\), and use the ratio
\(1.3r/\sqrt{s}\) with \(s=N/(5k)\). Indeed
\((j-2)\sqrt{(j+1)/j}/(j-3)<1.3\) for \(j\ge11\).
The check takes 38 accepted boxes over the entire range of integers.

\subparagraph*{The other terms of \(Q'\).}
For \(t=\sqrt{4/5}\), the threshold estimate in Part III gives
\[
 \sum_{j\ge4}\beta_j n^{3-j} E_j(h)
 \le\frac{4\varphi(0)}{2nt^4\sqrt{1-t^2}}\delta ,
\]
since \((j-3)/(nt)^{j-4}\le1\) for \(j\ge4\).
Set \(x=6.10/\sqrt p\), \(V_0=k^2/(.7m^2)\).
For the tangent remainder \((y-x)_+^2\), no surviving transfer
has winning unit score greater than \(x\). The zero-error
tangent argument of Part III therefore applies. The squared
change of unit directions is at most \(V_0 E_1(h)\) by the
length bounds on \(g\) and the vector inequality of Part VI.
As \(E_1(h)\le3.22\delta\), we obtain
\[
 \alpha n(E_2(g)-A_2)
 \ge-\frac{\lambda_2 x m}{2}(\xi_g+v_g)
       -\frac{3.22\lambda_2 V_0Q(x)}{2}\delta .
\]
The mixed-term charges at degrees one and two in \(Q'\) are at
most \(\eta(n^2-n)E_1(h)+3.22\eta n\delta\).
Use \(E_1(h)=2\mu\delta/n-F\xi_g\). We conclude that
\begin{align*}
 Q'&\ge b n^3z_g^2/k^2+A n\mu^2\xi_g
       -C_0(\xi_g+v_g)-L\delta ,\\
 b&=1-\eta,\quad A=1+\eta(1-1/n),\quad C_0=\lambda_2 x m/2,\\
 L&=1.85+\frac{4\varphi(0)}{2nt^4\sqrt{1-t^2}}
    +\frac{3.22\lambda_2 V_0 Q(x)}2+3.22\eta n+2n\mu(A-1).
\end{align*}
For this estimate one can increase \(\eta\) before the calculation
to one minus the downward-rounded value of \(b\) in the local table,
and correspondingly use \(\epsilon=\tau\eta\).
In the polar correction the coefficient of \(\Lambda_b(\theta)\)
consumed by \(L\delta\) is at most \(L\epsilon/(.1n\mu)\).
The verifier checks that \(2-\tau-\epsilon\) covers this with
at least \(.1\) left over.

\subparagraph*{Conclusion and replay.}
After the polar correction the lower bound for
\(Q'+(2-\tau-\epsilon)\Lambda_b(\theta)\) has exactly the local
form of Part VI with the coefficients just displayed and no
quadratic residual. Apply the two-variable box test separately to
this bound and to the original local bound for
\(P+(2-\tau-\epsilon)\Lambda_b(\theta)\). At least one bound must
be nonpositive. For each of the two possibilities the test gives
\(T_g=e_g=\Lambda_b(\theta)=0\) and then \(Z=Y=0\) in the
normalized notation of Part VI. Consequently \(\delta=0\),
so \(g=C\) almost everywhere and the positive bad score off ties
forces \(f=C\) as well. This proves the claim.

Run the baseline Part VI certificates, retaining the generated
\texttt{all.log} in both \path{base/mid/extra/} and
\path{base/mid/mid_entry/}. In \path{negative/k16plus/}, run
\texttt{python3 cross16.py ../../base} and
\texttt{python3 bridge16.py ../../base} with the same conventions
as in Section~\ref{K:sec:fullneg51}. In the second program, the
input bounds, price radius, and energy profiles are replaced
before calling the existing coverage tests. The radius is
rounded upward from \(1.2p(\bar z+\sqrt2\,k\Pr(\mathcal B)_{\rm up})/\mu\)
using the tabulated probability upper bound.
The recorded run took 210 global calls, 57 local calls with the
endpoint estimate, and 41 with the second estimate, counting
intermediate boxes.

\subsubsection{An explicit positive interval for \texorpdfstring{\(k\ge16\)}{sixteen or more labels}}\label{at:K:3}
\label{K:sec:pos-explicit}
\label{K:sec:pos-strong}

Write \(L=\log k\), \(R=\mu/(4n^2)\). We prove
\(S_\rho(f)\le S_\rho(C)\) for balanced \(f\), \(k\ge16\) and
\(0<\rho\le R\), with equality only for regular simplices.
After removing exceptional transfers, we compare the first-degree
loss to the expected score gap. For \(k\ge10^6\) the perimeter
bound suffices. Below that threshold a second-degree estimate
localizes the centroid matrix for use with the width tables.
In \path{negative/k16plus/}, run \texttt{python3 stronger.py ../../base}
with the generated tables in \path{base/big/}, \path{base/above/} and \path{base/mid/}.
Decimals are rational.

We use Parts II and III of the endpoint proof, in particular the
perimeter inequality for assignments of given masses, the polar
frame, and the one-coordinate moment estimates. We only need
\[
 .9\sqrt L\le\mu\le\sqrt{2L},\qquad\mu\ge1.76 .
\]
The upper bound is by exponential moments. For \(16\le k<512\)
use monotonicity of \(\mu\) and the lower bounds \(1.76,2.16,2.50\)
at \(k=16,40,100\), respectively, from the endpoint moment tables.
For \(k\ge512\), put \(t=\sqrt L\). Mills' bound gives
\(kQ(t)\ge\sqrt{k}\,t/(\sqrt{2\pi}(1+t^2))>3\), as checked
at 512 with the right side increasing. Thus
\(\mu\ge(1-e^{-3})t-2^{1-k}\varphi(0)\).

\paragraph{A small exceptional region}\label{at:K:3.1}
Suppose \(S_\rho(f)\ge S_\rho(C)\). Write \(F=\mu^2/n\).
The balanced width bound of Part II and the Hermite expansion give
\(0\le\xi_f=1-E_1(f)/F\le\rho/F\le R/F<.02\), and \(R<.005\).
Take the polar frame of \(B_f\) as in Part III, with \(X\)
the centered scores in the original \(n\)-plane.
Write \(M=6\sqrt L\) and use
\[
 {\mathcal B}=\{\max_i|X_i|>M\},\quad
 h_b=1_{\mathcal B}(f-C),\quad h=1_{{\mathcal B}^c}(f-C),\quad
 g=C+h,\qquad
 \Lambda=-\rho^{-1}\langle h_b,T_\rho C\rangle .
\]
Let \(r=1/n,\ \varepsilon=k^{-7}\). We claim
\begin{equation}\label{K:eq:explicit-bad}
 n\langle h_b,T_r h_b\rangle\le\varepsilon\Lambda .
\end{equation}
Both \(\Lambda\ge0\) and strict positivity for a nonzero
exceptional transfer off ties follow from reflection.

For the estimate use the reflection and tilted measure calculation
of Part III. The positive score difference on a pair is the
opposite of the one in the negative-correlation problem, with the
orthogonal shift reversed. Its absolute value divided by \(\rho\)
is bounded below by \(d |u|e^{-c\|X\|^2}\), where
\[
 a=\rho/\sqrt{1-\rho^2},\quad d_0=\mu/(\sqrt2 n),\quad
 J=2\log(\sqrt{3/k}/d_0^2),
\]
\[
 \beta=1/(8n),\quad
 c=a^2/2+\beta,\quad
 d=2(a/\rho)d_0 e^{-a^2J/(4\beta)} .
\]
Here \(u\) is the difference coordinate along the unit normal.
Since \(J\le4L,\ a\le1.001\rho\), we have
\(c\le .13/n,\ a^2J/(4\beta)\le1.001^2 L^2/n^3<.1\), and \(d\ge\mu/n\).
In the positive kernel bound put
\(t=1/k+c,\ R_t=1-2t,\ K=(1-r^2)^{-n/2}\).
Then \(t\le1.13/n,\ R_t>.849,\ K<1.04,\ R_t^{-n/2}<3.8\).
On \(|u|>1\) use the full tilted probability of the exceptional
event, bounded by \(P_F=2k e^{-R_t M^2/2}\le2k^{-14}\).
For fixed orthogonal component, an exceptional point with
\(|u|\le1\) requires some orthogonal coordinate of magnitude
above \(M-1/\sqrt2\). Thus we may use
\(P_N=2k e^{-R_t(M-1/\sqrt2)^2/2}\le2k^{-12}\), since
\(M-1/\sqrt2>5.57\sqrt L\).
The last bound of the tilted measure argument, with the factor
\(n\) of \eqref{K:eq:explicit-bad}, is at most
\[
 \frac{nk K R_t^{-n/2}}d
       \big(P_F+4\varphi(0)e^t P_N\big)
 \le 40 k^{-9}\le\varepsilon .
\]
This proves \eqref{K:eq:explicit-bad}.

For \(g\) write \(B=B_g,\ z=k\|\mathbb E g-\mathbf1/k\|\),
\(\xi=1-\|B\|_F^2/F,\ P=I-\mathbf1\mathbf1^\top/k\),
\(H=nBB^\top/\|B\|_F^2-P,\ T=\|H\|_F^2\), and
\(Y=2(1-\sqrt{1-\xi})\).
By \eqref{K:eq:explicit-bad} and balance,
\[
 z^2\le(k^2/n)\varepsilon\Lambda,\qquad
 \|B-B_f\|_F^2\le\varepsilon\Lambda .
\]
Since \(\Pr({\mathcal B})\le2 k^{-17}\), Bessel gives
\(\|B-B_f\|_F\le2k^{-8.5}\) and integration gives
\(z\le 2\sqrt2\,k^{-16}<10^{-5}\).
Put \(m=\mu\sqrt{k/n}\).
The centroid estimate
\(\|B_{i,\cdot}\|\le p_i\sqrt{2\log(1/p_i)}\),
\(p_i=\mathbb E g_i\), gives \(k\|B_{i,\cdot}\|/m\le1.58\)
by the bound on \(\mu\). The same estimate holds for \(B_f\).
Write \(\delta=\mu-\langle B,Q_0\rangle_F\), with \(Q_0\) the
original polar frame. Thus \(\delta\) is the expected gap from
the original winner to the label selected by \(g\).

\paragraph{The good-region contribution}\label{at:K:3.2}

Let \(\lambda=\varphi/\Phi,\ D=-\lambda'\),
\(I=\mathbb E\lambda(\max Z_j)=\mu/n\), and
\(J_1=\mathbb E D(\max Z_j)\), using independent standard normals.
By integration by parts and Gaussian Poincar\'e,
\(J_1=k(\nu-1)/(n(n-1))\le k\mu^2/(n(n-1))\), where
\(\nu=\mathbb E[(\max_j Z_j)^2]\).
For a surviving transfer from \(w\) to \(i\), write
\(u=X_w>v=X_i,\ s=(u+v)/2\).
The positive-correlation winner formula and Taylor expansion
of the logarithm of the product give
\begin{align*}
 \frac{T_\rho(C_w-C_i)}{u-v}
 &=\frac a{u-v}\int_v^u\int_{\mathbb R}
          \prod_j \Phi(y-aX_j)D(y-at)\,dy\,dt\\
 &\ge a(I+asJ_1)
       -\frac{a^3}2 \|X\|^2\int\Phi(y)^kD(y-aM)^2\,dy .
\end{align*}
Indeed \(D\) decreases, the linear terms in the logarithm sum to
zero, and \(\int\Phi(y)^kD(y+t)\,dy=\mathbb E\lambda(\max Z_j+t)\)
is convex. Its tangent at zero gives the first term, as in Part IV.
Since \(0<D\le1\), the last integral is at most \(I+aM\).
Thus \(s\ge-M/2\) and \(\|X\|^2\le kM^2\) give
\[
 -\frac{2}{\rho}\langle h,T_\rho C\rangle
    \ge (2\mu/n-\rho\,D_\rho)\delta,\qquad
 D_\rho=(a/\rho)^2 M J_1+(a/\rho)^3\rho k M^2(I+aM).
\]
The conditional four-moment and single-coordinate noise estimates
in Part III give
\[
 \sum_{j\ge1}r^{j-1} E_j(h)\le4\delta,\qquad
 \sum_{j\ge2}\rho^{j-1}E_j(h)\le(c_2+6\rho)\rho\delta ,
\]
where \(c_2=3.22\) or any sharper constant satisfying \(E_2(h)\le c_2\delta\).
Indeed \(\sum_{j=0}^3 E_j(h)\le3.22\delta\), and
\(\sum_{j\ge3}s^{j-3}E_j(h)\le6\delta\)
for \(0<s\le1/15\) by applying the threshold estimate at
\(\sqrt{3/4}\).

For later use define
\(J^+_\rho=(S_\rho(C)-S_\rho(f)+\zeta_f)/\rho\).
This has weight zero at degree zero and \(\rho^{j-1}\) at \(j\ge1\).
The next bound uses only the transfer estimates, so it holds
without balance. The exceptional linear term contributes
\(2\Lambda\). By \eqref{K:eq:explicit-bad} the exceptional
square costs at most \(\varepsilon\Lambda\), and Cauchy--Schwarz
bounds the mixed term by
\(\Lambda/2+2\varepsilon\sum_{j\ge1}r^{j-1} E_j(h)\).
Since \(2\mu\delta/n-E_1(h)=F\xi\), we obtain
\begin{equation}\label{K:eq:KpositiveLocal}
 J^+_\rho\ge F\xi-\big[\rho(D_\rho+c_2+6\rho)+8\varepsilon\big]\delta+\Lambda .
\end{equation}
For our balanced competitor \(J^+_\rho\le0\), so it suffices to show,
with the same \(\gamma\) in both tests,
\begin{equation}\label{K:eq:positive-tests}
 F\xi\ge \gamma\frac{\mu}{n^2}\delta-.001\Lambda,\qquad
 \frac{D_R+c_2+6R}{4}+\frac{8 n^2}{k^7\mu}<\gamma .
\end{equation}
Indeed \(D_\rho\) is increasing. These tests force
\(\delta=\Lambda=0\), whence \(f=C\) by uniqueness of the winner
almost surely and strict positivity off ties.

\paragraph{Prices and the direct perimeter estimate}\label{at:K:3.3}
Take centered prices for the masses of \(g\) at the regular covariance.
They have norm at most \(B_0=2z/\mu\). Indeed, with
\(a_0=(\nu-1)/\mu\le\mu\), the comparison of tie weights in Part II
uses
\[
 U=\exp\big(\sqrt2\,k a_0 B_0/(k-2)+B_0^2/2\big)\le e^{4z}.
\]
Here \(a_0\le\mu\) follows by Gaussian Poincar\'e. For \(z>0\),
\(\mu B_0/(nU)>z/k\) verifies the price condition, and for \(z=0\)
use zero prices. Thus the ratios \(w_{ij}\) of the tie weights
to their zero-price values are in \([e^{-4z},e^{4z}]\).
Their average is at most one by testing zero prices in the
regular assignment problem.

For \(k\ge10^6\), we have \(\xi_f\le R/F<.0007\) and hence
\(|\xi|<.001\) by the bound on \(\|B-B_f\|_F\). Set
\(h_{ij}=(H_{ii}+H_{jj})/2-H_{ij}\), and denote the average
over unordered pairs by a bar. We have
\[
 \overline h=0,\qquad \overline{h^2}\ge T/(kn),\qquad
 0\le1+h_{ij}\le 2(1.58)^2/.999 .
\]
The last inequality bounds the squared edge length by twice
the sum of the squared endpoint lengths.
The perimeter upper bound and the normalized centroid test give
\(\sqrt{1-\xi}\le\overline{w\sqrt{1+h}}\). Using
\[
 2\sqrt{1+h}=2+h-\frac{h^2}{(1+\sqrt{1+h})^2},
 \qquad
 \frac{e^{-4z}}{(1+\sqrt{2(1.58)^2/.999})^2}>.094
\]
and \(|\overline{(w-1)h}|\le5z\sqrt{\overline{h^2}}
 \le .009\overline{h^2}+700z^2\), we conclude
\[
 Y\ge .085\,T/(kn)-700z^2,\qquad
 T\le12kn(\xi+800z^2).
\]
For the last implication use \(\xi=Y-Y^2/4\) and
\(|\xi|<.001\), with the appropriate sign of \(Y\).

In the new polar frame this loss is at most
\(\mu(Y/2+\sqrt{1-\xi}\,T/(2n))\) by
\(\|\sqrt{P+H}-P\|_F^2\le T\).
If \(T\le1/4\), the difference of the two normalized centroid
Gram matrices has norm below \(.01\), using
\(4n\|B-B_f\|_F/\|B_f\|_F\). Thus the least singular value of
\(B_f\) on the centered space exceeds \(.6\mu/n\).
The polar correction in Part III costs at most
\(n\varepsilon\Lambda/\mu\). For \(T>1/4\) use instead
\(2\sqrt n\|B-B_f\|_F\le .005\mu T/n\).
Combining these estimates, with \(Y/2\le .501\max(\xi,0)\), yields
\[
 \delta\le 7\mu n(\xi+800z^2)+n\varepsilon\Lambda/\mu .
\]
Consequently
\begin{equation}\label{K:eq:explicit-width}
 F\xi\ge\frac{\mu}{7n^2}\delta-.001\Lambda ,
\end{equation}
since \(800 F k^2\varepsilon/n+\varepsilon/(7n)<.001\).

To prove the second inequality of \eqref{K:eq:positive-tests}
with \(\gamma=1/7\), we use
\[
                           E_2(h)\le .14\delta .
\]
We adapt the rare-support estimate of Part V.
Use the independent score \(x\), competing maximum \(c\), and
conditional Hermite vector \(p=(1,x,(x^2-1)/\sqrt2)\).
For a unit quadratic test, the coefficients multiplying the
conditional cost \(\int |h_i||x-c|\) in that proof are now as follows.
\begin{itemize}
\item For \(c<4.15\) use
\(1.61\cdot5^2(7\cdot10^{-8})^{2/3}<.0007\), since
\(\Phi(4.15)^{k-1}<7\cdot10^{-8}\).
\item For \(c\ge4.15,\ |x-c|\le.25\) use \(.05\).
Indeed \(\|p(x)\|^2\varphi(x)\) decreases above \(3.9\)
and is below \(.024\) at \(3.9\), below \(.012\) at \(4.15\).
The upper side factor is bounded by \(.012(1+.25/4.15)^4\),
and both sides take the same factor two for the two orders.
\item For \(c\ge4.15,\ |x-c|>.25\) use
\(4(2.071/k)^{3/4}7^2<.011\), since
\(\mathbb E|h_i|\le2/k+2k^{-17}\).
\end{itemize}
These sum to less than \(.07\), and the threshold costs sum to
at most \(2\delta\). For \(k\ge10^6\), substitution of
\(J_1\le k\mu^2/(n(n-1))\), \(a_R\le1.001R\) and \(\mu^2\le2L\)
gives \(D_R<.01\). Thus \eqref{K:eq:positive-tests} holds with
\(c_2=.14\), completing this range.

\paragraph{Controlling the second degree for \texorpdfstring{\(16\le k\le10^6\)}{sixteen to a million labels}}\label{at:K:3.4}
Let \(M_j\) be the maximum of \(j\) independent standard normals,
\(M_j^{(2)}\) the second largest, and
\(\mu_j,\nu_j\) the first two moments of \(M_j\).
Use
\[
 \mu=\mu_k,\qquad \nu=\nu_k,\qquad
 m=\mu\sqrt{k/n},\quad m_2=1+(\nu-1)k/n.
\]
Write \(b_i\) for the centroid rows of \(f\),
\(r_i=k\|b_i\|/m\), \(v=k^{-1}\sum_i(r_i-1)^2\).
Choose unit directions parallel to these rows, with arbitrary
unit directions for zero rows. Write \(y_i\) for their normal
scores, \(Y'\) for the score of the label chosen according to \(f\),
and \(Y_*\) for the maximum of the unit regular simplex scores.
Mulgund's maximum comparison, as used in Part I, gives
\(Y'\le_{\rm st} Y_*\), and also \(M_k\le_{\rm st} Y_*\).
In particular
\[
 \mathbb E Y_*=m,\qquad \mathbb E Y_*^2=m_2,\qquad
 \Delta=m-\mathbb E Y'=m(\xi_f+v)/2.
\]
The following argument estimates the difference from
\(A_2=E_2(C)=n(m_2-1)^2/(2k(n-1))\).

The conditional calculation in Section~\ref{at:P2:2}
applies to every balanced assignment here. In its notation take
\(Y=Y'\), \(x_i=m(r_i-1)\), \(q_i=k\mathbb E[y_i^2 f_i]-m_2\)
and denote its kernel bound by \(T_t\), its remainder by \(R_t\).
For \(t>0\), \eqref{P2:triangle} reads
\[
 E_2(f)\le \mathbb E T_t(Y')
 -\frac{1+(m-t)^2+2t\Delta}{k}+F\xi_f
 +\frac1{2k^2}\sum_i(m_2-1+q_i)^2 .
\]
Choose \(0<s<2m\), \(d'=m_2-m^2\), \(\alpha\ge sm+kQ(s)-m_2\)
and \(w_i=k\mathbb E[f_i(y_i^2-sy_i)1_{\{y_i<0\}}]\).
The Jensen and half-line bounds of \eqref{P2:range} yield
\(-d'+2mx_i\le q_i\le\alpha+s x_i+w_i\).
With \(B=Q^{-1}(1/k)\), \(B'=Q^{-1}(1/(2k))\), the same
tail bounds give
\[
 q_i\le q_{\max}=1+2k B'\varphi(B')-m_2,\qquad
 \alpha+s x_i\le u_{\max}=\alpha+s(k\varphi(B)-m).
\]
Take \(\tau\ge(q_{\max}+u_{\max})_+/(2k)\),
\(\lambda=(m_2-1)/k\). We have
\[
 q_i^2\le2\max(\alpha^2,(d')^2)+8m^2x_i^2+2k\tau w_i.
\]
Indeed the first two terms bound the squares of both endpoints
\(-d'+2mx_i,\alpha+s x_i\). When \(q_i>\alpha+s x_i\), factor
the difference of squares to bound the excess by \(2k\tau w_i\).

Put \(G(y)=T_t(y)+\lambda y^2+\tau(y^2-s y)1_{\{y<0\}}\).
For \(H_0>0\) the function
\(G(y)-(\lambda+\tau)(-H_0-y)_+^2\) has derivative bounded below
at smooth points by \(-D\), where
\[
 D=2t+2\varphi(0)(t+1)^2+2\varphi(t)+2H_0(\lambda+\tau)+s\tau .
\]
Use the derivative formulas of Section~\ref{at:P2:3}
with \(|y|e^{-y^2/4}\le1\). In particular \(T_t\) decreases. By the
two stochastic comparisons, \(Y_*\ge0\), and a union bound for
the negative tail of \(Y'\),
\[
 \mathbb E G(Y')\le \mathbb E T_t(M_k)+\lambda m_2+D\Delta+W,
\quad
 W=k(\lambda+\tau)[(1+H_0^2)Q(H_0)-H_0\varphi(H_0)] .
\]
Thus any upper bound \(E_T\) for \(\mathbb E T_t(M_k)\) gives
\begin{align*}
 E_2(f)-A_2&\le E+A\xi_f+C_0 v,\\
 E&=E_T-\frac{1+(m-t)^2}{k}
       -\frac{(m_2-1)^2}{2k(n-1)}
       +\frac{\max(\alpha^2,(d')^2)}k+W,\\
 A&=F+(D-2t/k)m/2,\qquad
 C_0=4m^4/k+(D-2t/k)m/2.
\end{align*}

\paragraph{Bounds on the first degree and shape}\label{at:K:3.5}
For \(16\le k\le999\) use
\(H_0=5,\ t=B-.12,\ \varphi(s)=m/k\), with the smallest
allowed \(\alpha,\tau\), and take
\[
 E_T=2\left[\frac{\nu_{k+1}+t^2}{k+1}
   -t\left(\mu_k-\frac{(k-1)\mu_{k+1}}{k+1}\right)\right]
 +2[\varphi(t)-tQ(t)]\frac{\Phi(t)^{k+1}}{k\varphi(t)} .
\]
The first term integrates \(T_t-R_t\) exactly, by the density of
\(M_k\) and integration by parts. In particular
\(\mathbb E\varphi(M_k)=\mu_{k+1}/(k+1)\) and
\(\mathbb E M_k\varphi(M_k)=(\nu_{k+1}-1)/(k+1)\).
For \(x<t\), put \(b=t+1/(t-x)>t\) as in Section~\ref{at:P2:2}.
Since \(b\mapsto\varphi(b)-bQ(b)\) has derivative \(-Q(b)\), we have
\(R_t(x)\le 2(t-x)_+[\varphi(t)-tQ(t)]\) for every \(x\).
For the remaining expectation use
\(\mathbb E(t-M_k)_+\le\Phi(t)^{k+1}/(k\varphi(t))\)
by concavity of \(\log\Phi\).

Write \(\mathcal X=n^2\xi_f,\ V=n^2v\). By competition and the degree
three and higher bound of one on the sum of energies,
\[
 F\xi_f\le\rho(E_2(f)-A_2)+\rho^2.
\]
Our bounds use \(E,A,C_0>0\), \(F>RA\), so
\[
 \mathcal X\le y+z' V,\qquad y=\frac{n^2(RE+R^2)}{F-RA},
 \quad z'=\frac{R C_0}{F-RA}.
\]
Any estimate \(\xi_f\ge\beta v-\epsilon\) with \(\beta>z'\)
then gives \(V\le(y+n^2\epsilon)/(\beta-z')\).

Here are the length estimates used in \texttt{stronger.py}.
In all cases \(r_i\le1.58\) by the centroid bound above.
\begin{itemize}
\item For \(16\le k\le50\) the level zero panels of Part VI
give \(\beta=.35\) after the lower truncation correction
\((n/k)a_1\Phi(x_0)^k/\mu\), with
\(\epsilon=2\Phi(x_0)^k/(\mu k\varphi(x_0))+10^{-20}\).
Use also the rescaled length test of that part. Whenever the
current bound on \(j\sqrt{kV}/n\) is below a certified radius,
the trial lengths \(1+j(r_i-1)\) give
\(\beta=\beta_{\rm tab}j^2-(j-1)^2\),
\(\epsilon=\epsilon_{\rm tab}\). The script uses
\(j=1,2,3\) in order, and radii \(.20,.27,.30,.34,.40,.50\).
\item For \(51\le k\le91\) the wide panels of Part I give
\(\beta=.21\) and their displayed truncation allowance
\(\epsilon=2\Phi(x_0)^k(1/(k\varphi(x_0))+2a_0+1)/\mu+10^{-10}\).
\item For \(k\ge92\) use \(v\le25\xi_f\).
Indeed let \(T_f\) be the squared Frobenius norm of the
normalized Gram deviation of \(f\) and \(e_f\) the norm of its diagonal
deviation. With equal tie weights the perimeter estimate there gives
\[
  1.01\xi_f\ge 2(1-\sqrt{1-\xi_f})
    \ge.092\left(\frac{T_f}{kn}+\frac{e_f^2}{2n}\right).
\]
Here the parenthesis is the exact average of the squared edge
deviations, and \((1+\sqrt{2}\cdot1.58/\sqrt{.98})^{-2}>.092\).
Also \(v\le k^{-1}\sum_i(r_i^2-1)^2
   =\xi_f^2+(1-\xi_f)^2 k e_f^2/n^2\), proving the claim.
\end{itemize}

For \(1000\le k\le10^6\), use \(t=s=B,\ H_0=2B,\ \alpha=1,\ \tau=3/k\).
We record the details allowing a single estimate throughout.
Part IV and the moments at 1000 give
\[
  3.09<B\le\mu\le m\le B+1/B,\qquad
  B^2/k\le.01,\quad m_2\le B^2+2.21 .
\]
Gaussian Poincar\'e gives \(d'\le1\).
The choice of \(\alpha\) follows from \(m_2\ge m^2\), and
\(u_{\max}\le2\) by Mills' inequality.
Since a standard normal \(N\) satisfies
\(\Pr(N^2>B^2+x)\le(2/k)e^{-x/2}\) for \(x\ge0\),
we have \(q_{\max}\le4\), justifying \(\tau\).
Thus \(\lambda\le1.13 B^2/k\) and direct substitution gives
\[
 D\le2.2B^2,\quad A,C_0\le1.25 B^3,\quad W<.001/k .
\]
For the last bound use
\(W\le(1.13 B^2+3)Q(2B)\), \(kQ(2B)\le e^{-3B^2/2}\).

One may take \(E_T=(2+6/B^2)/k\). Indeed
\(2[1+uv]_+\le2+u^2+v^2\) and the joint density of the top
two observations bound \((k+1)\mathbb E T_t(M_k)\) by
\[
 2+\mathbb E[(M_{k+1}-B)^2+(M_{k+1}^{(2)}-B)^2].
\]
For the two variables in parentheses before squaring, multiplied
by \(B\), the upper tails at \(x\ge0\) are bounded by
\(1.001 e^{-x},.502 e^{-2x}\) respectively, by a union bound
over singles or pairs. This contributes at most \(2.26\) to
the sum of the two scaled second moments. For \(0\le x\le B^2\)
put \(w=k Q(B-x/B)\ge e^{x/2}\) by Mills' inequality. The sum
of the lower tails at \(-x\) is at most
\[
 (2+1.001w)e^{-w}\le H(x)=(2+1.001e^{x/2})\exp(-e^{x/2}).
\]
Here \(\int_0^\infty 2x H(x)\,dx<3.4\). Use a left endpoint
bound on \(H\) with step \(1/64\) through 10, giving less than
\(3.35\) as checked in the script, then \(H(x)\le e^{-2x}\).
For \(x>B^2\), set \(u=x/B-B\). Each lower tail is at most
\((k+2)2^{1-k}Q(u)\), adding less than \(.01\)
after integration against \(2x\,dx\), since \(B<5.1\).
This proves the proposed \(E_T\). Consequently we may take
\(E=2.64/k\) as an upper bound, and
\[
 R(A+25C_0)/F<.082,\quad n^2(RE+R^2)/F<.214,\quad \mathcal X<.234.
\]

To convert these bounds to shape estimates, take a width row
\((h,d,b,K,G_0)\) of the endpoint proof. For the first two
ranges use the tables \texttt{f8.json} from Part VI for
\(16\le k\le50\) and \texttt{h.30-d.10.json} from Part II for
\(51\le k\le91\), with \(K\) evaluated at \(1/\sqrt2\)
in the latter. Starting at 92 use
the table of Part IV. Write
\[
 P_0=(n/k)^2G_0-K/(k-2)>0,\qquad
 J_0=\min(hK,2d\sqrt{kP_0K}).
\]
Apply the width comparison with prescribed masses in Part II,
\(\sigma=0,\ t_0=\min(1,h/\sqrt{T_f},d/e_f)\) as interpolation
fraction, interpreting division by zero as infinity. Then
\[
 2n^2(1-\sqrt{1-\xi_f})
 \ge t_0(KT_f+kP_0e_f^2)
 \ge \min(KT_f,J_0\sqrt{T_f}).
\]
The last case of the minimum uses the arithmetic-geometric mean
when \(t_0=d/e_f\). With \(\bar X\) our upper bound on \(\mathcal X\),
the bounds are
\[
 \xi_f<.00099,\qquad
 T_f\le R_*-10^{-5},\qquad
 R_*=\max\left(\frac{1.001\bar X}K,
         \left(\frac{1.001\bar X}{J_0}\right)^2\right)+10^{-5}<.90 .
\]
For \(k\ge1000\) here the rows give \(P_0>.17,\ K\ge2.11\),
\(J_0\ge.52\), and \(R_*<.21\). For the smaller values these
and the preceding finite comparisons use directed ball arithmetic
in \texttt{stronger.py}. The inputs \(\mu,m_2\) are enlarged by
\(10^{-12}\) on either side as in the endpoint verifiers.

\paragraph{Local width and conclusion up to a million labels}\label{at:K:3.6}
Return to \(g\) and set \(Z=nz/\mu\). Recall that
\(\|B_g-B_f\|_F\le2k^{-8.5}\). We have \(|\xi_g|<.001\),
\(T_g<R_*\), since the normalized Gram matrices differ by at
most \(4n\|B_g-B_f\|_F/\|B_f\|_F<5k^{-7}\).
Use the same width row for \(g\), now writing
\(Y_g=2n^2(1-\sqrt{1-\xi_g})\), and \(T,e,t_0\) for its shape,
diagonal norm, and interpolation fraction. With the price radius
\(2z/\mu\) and \(U\le1.001\) as before, Part II gives
\begin{align*}
 Y_g&\ge t_0(KT+kP_0e^2)-2b e Z-2 Z^2/(t_0 k)\\
 &\ge\min(KT,.98J_0\sqrt{T})-400Z^2\ge K_1T-400Z^2,\qquad
 K_1=\min(K,.98J_0/\sqrt{R_*}).
\end{align*}
Indeed \(t_0\ge d\), and using \(.025t_0 kP_0 e^2\) to pay the
mixed term costs \(b^2Z^2/(.025t_0kP_0)\).
The rows satisfy \(b^2/(.025 d kP_0)+2/(dk)<400\), and
\(\sqrt{.975}>.98\).

The polar correction costs at most \(4n\varepsilon\Lambda/\mu\)
since the least centered singular value of \(B_f\) exceeds \(.2\mu/n\).
Write \(C_*=(1+\sqrt{1-\sqrt{R_*}})^{-2}\). The squared Frobenius norm
of the square-root deviation is at most \(C_* T\), by the scalar identity for each
eigenvalue. Thus
\[
 \delta\le\frac{\mu}{2n^2}(Y_g+1.001 n C_* T)
                    +4n\varepsilon\Lambda/\mu .
\]
Since \(n^2\xi_g=Y_g-Y_g^2/(4n^2)\) and \(|\xi_g|<.001\),
\(n^2\xi_g+401 Z^2\ge.999(Y_g+400Z^2)\), including \(Y_g<0\).
Using \(z^2\le(k^2/n)\varepsilon\Lambda\), we obtain
\[
 F\xi_g\ge \gamma\frac{\mu}{n^2}\delta-.001\Lambda,\qquad
 \gamma=\frac{1.99 K_1}{K_1/n+C_*}.
\]
Indeed the exceptional loss is at most
\((4\gamma/n+401 k^2/n^2)\varepsilon\Lambda\), since
\(Z=nz/\mu\). Here \(4\gamma/n<8\).

With \(c_2=3.22\), the second inequality in \eqref{K:eq:positive-tests}
is the final test of \texttt{stronger.py} through 999. For
\(1000\le k\le10^6\) its left side is below one by
\(J_1\le k\mu^2/(n(n-1)),\ \mu^2\le2L\) and \(a_R\le1.001R\),
while \(\gamma>5\). This completes the proof.

\subsubsection{Stability for either sign on an inverse logarithmic interval}\label{at:K:4}
\label{K:sec:pos-asymptotic}
\label{K:sec:pos-power}
\label{K:sec:two-signs}
\label{K:sec:positive-log}

Put \(L=\log k\), \(b=\Phi^{-1}(1-1/k)\) and \(u=\mathbf1/k\).
Let \(w\) be the winner in the original polar frame of \(f\), and put
\(\alpha_f=\mathbb E[1-f_w]\), \(\zeta_f=\|\mathbb E f-u\|^2\).
For some absolute \(C_{\log},K,c>0\), all sufficiently large \(k\),
all \(0<|\rho|\le L^{-C_{\log}}\), and all fractional assignments,
\begin{equation}\label{K:eq:two}
 \frac{S_\rho(C)-S_\rho(f)+\zeta_f}{\rho}+K b^2\zeta_f
       \ \ge\ c\,\frac{\alpha_f^2}{k^2}.
\end{equation}
In particular the balanced comparison for positive correlations
and the unrestricted comparison for negative correlations hold
with rigidity throughout this range, since \(Kb^2L^{-C_{\log}}<1\).
For each fixed \(a>0\) the range includes \(0<|\rho|\le k^{-a}\)
for large \(k\). The constants and the starting \(k\) are existential.

\subparagraph*{Proof plan.}
Stop the Hermite expansion at \(d=\lceil L/\log L\rceil\).
The first-degree deficit with a mass penalty controls the loss
in centroid scores and the deviation of their Gram matrix.
A product inequality on blocks of two scores lets us discard
almost coincident directions. For the remaining labels we replace
separate thresholds by one common maximum. Two recursions then
compare the Hermite tensors under the linear map matching the
regular and actual directions. The second recursion uses symmetry
to cancel the term linear in the Gram perturbation. This is
essential even for deficits smaller than every inverse power of \(k\).

Constants in \(\lesssim\) and \(O(\cdot)\) are absolute, uniformly
in \(C_{\log}\ge50\) and \(0<c\le1\). We use Parts I--V,
\(Q=1-\Phi\), \(\mathfrak m=\sqrt{k/n}\,\mu\), \(F=\mu^2/n\), and
\[
 b\sim\sqrt{2\log k},\qquad b\le\mu\le \mathfrak m\le b+1/b,\qquad
 \varphi(b)\asymp b/k .
\]
For the lower bound on \(\mu\), one may use the elementary
expansion \(b(\mu-b)\to\gamma>0\), where \(\gamma\) is Euler's
constant. Here is a proof sufficient for the estimate. By the
two Mills bounds, \(kQ(b+t/b)\to e^{-t}\) for fixed \(t\).
Thus \(b(\max Z_i-b)\) converges in distribution to the negative
logarithm of a mean-one exponential variable. Its mean is positive
by strict Jensen. The upper tail is bounded by \(e^{-t}\) for
\(t>0\). The lower tail up to \(t=b^2\) is at most
\(\exp(-e^{t/2})\), by \(Q(b-t/b)\ge Q(b)e^{t-t^2/(2b^2)}\).
The integral of the remaining lower tail is at most
\(b\,2^{1-k}\varphi(0)\). This proves convergence of the means.
The upper bound on \(\mathfrak m\) uses the union bound over the \(k\)
regular unit scores and integration of \(kQ(b+x)\le e^{-bx}\).

\paragraph{Quadratic tolerance for changes of mass}\label{at:K:4.1}
We first give the width estimate needed in the proof. For an arbitrary
assignment with masses \(p\), centroid matrix \(B\), and
\(z=k\|p-u\|\), put \(\xi=1-\|B\|_F^2/F\),
\(r_i=k\|B_{i,\cdot}\|/\mathfrak m\) and \(v=k^{-1}\sum_i(r_i-1)^2\).
Take unit vectors \(a_i\) along its rows in a common
\(n\)-plane, with arbitrary directions for zero rows. Write \(\mathsf Q\) for their Gram
matrix and \(\mathsf Q_*=kP/n\), \(P=I-\mathbf1\mathbf1^\top/k\). Let \(\mathcal R\) be the set of all
regular centroid matrices, with product with their transpose
equal to \((\mu/n)^2P\). Padding by unused variables is allowed.
We claim that for absolute constants \(C_0,c_0>0\),
\begin{equation}\label{K:eq:tww}
 \xi+C_0 z^2/k\ \ge\
 c_0\left(|\xi|+v+\frac{\|\mathsf Q-\mathsf Q_*\|_F^2}{k^2}
       +\frac{\inf_{R\in\mathcal R}\|B-R\|_F^2}{kF}\right).
\end{equation}
The last two terms on the right are each \(O(1+\|B\|_F^2/F)\)
without any mass assumptions.

\subparagraph*{Prices near the uniform distribution.}
First assume \(|kp_i-1|\le\eta_0\) for a sufficiently small
absolute \(\eta_0>0\). Use regular independent scores with additive
prices \(\theta_i\). The Jacobian of their winning probabilities
is the Laplacian with weights
\[
 w_{ij}(\theta)=\int\varphi(t-\theta_i)\varphi(t-\theta_j)
              \prod_{l\ne i,j}\Phi(t-\theta_l)\,dt,
 \qquad w_0=w_{ij}(0)=\mu/(kn).
\]
On the cube \(\|\theta\|_\infty\le 1/b\), uniformly in the indices,
\[
 c w_0\le w_{ij}(\theta)\le C w_0,\quad
 |w_{ij}(\theta)-w_{lh}(\theta)|
 \le C b w_0 (|\theta_i|+|\theta_j|+|\theta_l|+|\theta_h|).
\]
Indeed restricting the integral to \([b,b+1/b]\) proves the lower
bound by the Mills estimates. For the upper bound one may insert
the factor \(1+|t|\) at a cost of \(O(b)\). Replace every
distribution function by \(\Phi(t+1/b)\), and put \(y=t+1/b\).
For \(|y|\le 2b\) both densities are bounded by a constant times
\(\varphi(y)\). The two tails contribute \(k^{-4+o(1)}\) or less
by integrating two shifted densities. For the difference bound
write the common product of all the distribution functions times
the two factors \(\lambda(t-\theta_j)\) corresponding to the pair,
where \(\lambda=\varphi/\Phi\). Interpolate only the two arguments
of \(\lambda\), leaving the common product fixed.
The logarithmic derivatives are bounded by \(C(1+|t|)\).
The intermediate products of the two factors are bounded above
by \(\lambda(t-1/b)^2\) by monotonicity. Multiplying this by
\(\Phi(t+1/b)^k\) gives the same integral estimate, since the
ratio \(\Phi(t+1/b)/\Phi(t-1/b)\) is \(O(1)\) for \(|t|\le3b\)
and at most \(\exp(C(1+|t|)/b)\) elsewhere by the Mills bounds.

Minimize the expectation of the largest adjusted score minus
\(p\cdot\theta\) on the centered cube. At a maximal coordinate
on the upper face, the gradient component is positive, since the
probability increase from zero prices is at least
\(c k w_0/b>\eta_0/k\), by integration of the Jacobian on the
segment. At a minimal coordinate on the lower face it is negative.
Thus the minimizer is interior. Indeed, if both faces are active
move one extreme towards the other, and if only one is active
use another component of opposite gradient sign, which exists
because the components sum to zero. Hence the probabilities
are \(p\). Integrating the Jacobian again gives
\[
 c k w_0\|\theta\|^2\le \theta\cdot(p-u),
 \qquad \|\theta\|\le C z/b .
\]
Consequently the variance of \(w_{ij}/w_0\) over unordered pairs
is \(O(z^2/k)\), by squaring the difference bound and averaging.

\subparagraph*{Applying the perimeter comparison.}
If \(\xi\ge1/2\), \eqref{K:eq:tww} follows directly, using
\(v\le2+2\|B\|_F^2/F\). Otherwise write
\(H=nBB^\top/\|B\|_F^2-P\), \(h_{ij}=(H_{ii}+H_{jj})/2-H_{ij}\).
The entropy bound on a single centroid gives \(r_i\le 2\), so
\(-1\le h_{ij}\le C\). The perimeter comparison at \(P\)
in \eqref{B:eq:width-global} gives
\[
 \sqrt{1-\xi}\le\overline{(w/w_0)\sqrt{1+h}},
 \qquad \overline{w/w_0}\le 1,\quad \bar h=0,\quad
 \overline{h^2}=\frac{\|H\|_F^2+k\|\operatorname{diag}H\|^2/2}{kn}.
\]
It is valid for these prices irrespective of their Euclidean norm.
Expanding \(\sqrt{1+h}\le1+h/2-c h^2\) on the indicated bounded
interval and using the variance estimate and the uniform positive
lower bound on the weights gives
\[
 \sqrt{1-\xi}\le1-c'\overline{h^2}+C'z^2/k .
\]
Since \(1-\xi\) is bounded, this implies
\(|\xi|+\overline{h^2}\lesssim \xi+C_0 z^2/k\)
with \(C_0\) enlarged. Use
\(r_i^2=(1-\xi)(1+kH_{ii}/n)\) to get the same bound for \(v\).
Replacing the factors \(r_i r_j\) in
\(r_i r_j \mathsf Q_{ij}=(1-\xi)(k/n)(P+H)_{ij}\) by one costs
\(O(k^2v)\) in squared Frobenius norm. Finally, singular value
decomposition and \(\|\sqrt{P+H}-P\|_F^2\le\|H\|_F^2\)
give
\[
 \inf_{R\in\mathcal R}\|B-R\|_F^2
 \lesssim F(\xi^2+\|H\|_F^2/n).
\]
This proves \eqref{K:eq:tww} for the indicated masses.

\subparagraph*{Removing the mass restriction.}
Transfer mass from surplus to deficit cells until
\(|kp_i'-1|\le\eta_0\), moving each mass monotonically towards
\(1/k\). To arrange this, first trim all surpluses exceeding
\(\eta_0/k\) down to that level and distribute the removed amounts
to deficits, then fill all remaining deficits larger than the
tolerance from the remaining surpluses. The total mass moved
is at most \(z^2/(\eta_0 k)\), by summing the original absolute
deviations larger than \(\eta_0/k\).
Use fixed fractions of each original donor function.
The norm of the centroid per unit mass sent is at most
\(\sqrt{2\log k}\), since a donor has mass at least \(1/k\).
Thus for the new centroid matrix \(B'\),
\[
 \|B'-B\|_F^2\lesssim b^2 z^2/k^2,\qquad
 |\|B'\|_F^2-\|B\|_F^2|\lesssim b^2 z^2/k^2 .
\]
For the first bound square the total mass change of each label
and sum. For the second expand about \(B'\), whose rows have
norm \(O(b/k)\), and use the bound on the total mass moved.
These estimates transfer the bounds on \(\xi,v\) and the distance
to \(\mathcal R\), by the triangle inequality and \(z'\le z\).
The unit directions satisfy
\(\sum_i\|a_i-a_i'\|^2\lesssim z^2+kv'\), since
\(\|a_i-a_i'\|\le |1-r_i|+|1-r_i'|+(k/\mathfrak m)\|B_i-B_i'\|\).
The change of Gram matrices has squared norm bounded by
\(4k\sum_i\|a_i-a_i'\|^2\). This proves \eqref{K:eq:tww} in full.

\paragraph{Localization and energy comparison}\label{at:K:4.2}
Write \(r=L^{-C_{\log}}\), \(r_0=L^{-50}\), so
\(0<|\rho|\le r\le r_0\) and \(nr_0\ge1\) for large \(k\).
For an assignment \(v\) use \(p_v=\mathbb E v\) and subscripts on the
parameters of \eqref{K:eq:tww} to indicate the assignment.
Let \(P_j\) denote orthogonal projection to degree \(j\) and
\(A_j=E_j(C)\). Choose \(K\) so that
\(K b^2/k^2\ge4(C_0+1)F/k\). Suppose that \eqref{K:eq:two}
fails for some \(0<c\le1\) to be fixed at the end.
By \eqref{K:eq:tww}, the first degree and the penalty together
bound a positive constant times \(F(|\xi_f|+z_f^2/k)\) from below.
For \(j\ge1\), testing against a unit polynomial of degree \(j\)
and using H\"older and hypercontractivity with moment order \(L\),
\[
 E_j(f)\le L^j\sum_i p_i^{2-2/L}
      \le e^2 L^j(1/k+\zeta_f),\qquad p_i=\mathbb E f_i .
\]
Indeed the sum is at most \(k^{1/L}(\sum p_i^2)^{1-1/L}\)
and \(\sum p_i^2\ge 1/k\). The same estimate applies to \(C\).
Bounding the tail by \(2r^d\le2k^{-C_{\log}}\) gives
\[
 F(|\xi_f|+z_f^2/k)\lesssim r L^2(1/k+\zeta_f)+k^{-2},
 \qquad |\xi_f|+z_f^2/k\lesssim r L^2+1/k ,
\]
where the last step absorbs \(rL^2\zeta_f\).

\subparagraph*{The exceptional set.}
Choose the original polar frame of the centroids of \(f\)
as in Part III. Write \(Z\) for the full Gaussian input and \(X\)
for the projection onto the original \(n\)-plane in centered
score coordinates. Use \(C\) for the corresponding winning rule.
Take
\[
 {\mathcal B}=\{\max_i|X_i|>20b\},\qquad
 h_b=1_{\mathcal B}(f-C),\quad h=1_{{\mathcal B}^c}(f-C),\quad g=C+h .
\]
Set
\[
 \Lambda=-\frac{n^2}{\rho}\langle h_b,T_{\rho}C\rangle,
 \qquad \delta=\mathbb E\sum_i g_i(\max_j X_j-X_i).
\]
We prove
\begin{equation}\label{K:eq:pos-power-bad}
 n^3\langle h_b,T_{r_0}h_b\rangle\le k^{-20}\Lambda .
\end{equation}
For a transfer from \(w\) to \(i\), write \(x=X_w>X_i=y\),
\(s=\rho/\sqrt{1-\rho^2}\), \(W=\max_j|X_j|\),
\(\lambda=\varphi/\Phi\) and \(\mathcal D=-\lambda'\).
The winner formula of Part IV, valid for either sign, gives
\[
 \frac{T_\rho(C_w-C_i)}{\rho(x-y)}
 =\frac{s}{\rho(x-y)}\int_y^x\int_{\mathbb R}
        \prod_j\Phi(t-s X_j)\mathcal D(t-su)\,dt\,du .
\]
The integrand is positive. Restrict \(t\) to
\([b+|s|W,b+|s|W+1/b]\), where the product is at least \(\Phi(b)^k\).
Since \(\mathcal D(v)=\lambda(v)(v+\lambda(v))\ge b\varphi(v)\)
for \(v\ge b\), the ratio is at least
\(c'\varphi(b+2|s|W+1/b)\ge k^{-3}\exp(-C r_0^2 W^2)\).
In particular \(\Lambda\ge0\), strictly if there is nonzero
exceptional transfer off ties.

For a pair of labels let \(q\) be its signed exceptional transfer,
\(u\) the normal coordinate along their difference and \(y'\)
the remaining coordinates including auxiliaries. Write \(z\)
for the remaining active component and \(m_z=\max_j|z_j|\).
Take \(C_0\) large enough that \(C W^2\le C_0(u^2+m_z^2)\),
and set
\[
 I(y')=\int |q| e^{r_0 u^2}\,d\gamma(u),\qquad
 D(y')=\int |q|\,|u| e^{-C_0 r_0^2(u^2+m_z^2)}\,d\gamma(u).
\]
Then \(\Lambda\gtrsim k^{-1}\sum_{\rm pairs}\mathbb E D\).
The one-dimensional Mehler bound gives
\(\langle q,T_{r_0} q\rangle\le2\langle I,T_{r_0} I\rangle
\le2\|I\|_{1+r_0}^2\) by hypercontractivity. Also \(I^2\le D V\)
with
\[
 V=C_1 e^{C_0r_0^2 m_z^2}
 \left[1_{\{m_z>20b-1\}}+
  \int 1_{\mathcal B}e^{(2r_0+C_0r_0^2)u^2}\,d\gamma(u)\right].
\]
Indeed for \(|u|\le1\) the square of the conditional mass of
\(|q|\) is bounded by \(4\varphi(0)\) times its absolute
first moment on that interval, by filling a centered interval
to the density bound. For \(|u|>1\) use Cauchy--Schwarz with
\(|u|^{-1}\le1\). Each exceptional event in this display has
probability \(O(k^{-300})\), and \(\mathbb E\exp(4C_0r_0^2m_z^2)
\le 2k\) by summing the individual exponential moments.
Thus \(\|V\|_2=O(k^{-60})\) by Jensen in \(u\) and Cauchy--Schwarz.
Since \(r_0\le1/3\) for large \(k\), H\"older gives
\(\|I\|_{1+r_0}^2\le\mathbb E D\,\|V\|_2\). The incidence matrix of
the complete graph has squared operator norm \(k\), so summing
over pairs proves \eqref{K:eq:pos-power-bad}.

In fact \(\Lambda\le n^3 k^{-20}\) by Cauchy--Schwarz on
Hermite coefficients with weights \(n^2|\rho|^{j-1}\) at degree
\(j\ge1\), bounded by \(n^3 r_0^j\). The zero degree of the bad
linear comparison vanishes.
Consequently, with \(\varepsilon=k^{-20}\),
\[
 \|B_f-B_g\|_F^2\le \varepsilon\Lambda/n^2,\qquad
 \|p_f-p_g\|^2\le\varepsilon\Lambda/n^3 .
\]
The first inequality uses \(nr_0\ge1\) for large \(k\).

Write \(z,\xi,v,\mathsf Q\) for the parameters of \(g\), and use the
control quantity
\[
 {\mathcal A}=n^2\xi+\frac{n}{4\mu^2}
       (\Lambda+2n^2K b^2\zeta_g).
\]
Applying \eqref{K:eq:tww} gives
\begin{align}
 n^2(|\xi|+v)+k z^2+\|\mathsf Q-\mathsf Q_*\|_F^2+n\Lambda/\mu^2
       &\lesssim {\mathcal A}\lesssim k^2r L^2+k,\label{K:eq:pos-control}\\
 \inf_{R\in\mathcal R}\|B_g-R\|_F^2&\lesssim F{\mathcal A}/k .\notag
\end{align}
The upper bound follows from the preliminary localization and
the perturbation estimates. As the original polar frame attains
the distance from \(B_f\) to \(\mathcal R\), the last bound
also holds with \(R=B_C\) by the triangle inequality.
Thus \(E_1(h)\lesssim F{\mathcal A}/k\).
Since \(E_1(h)=2\mu\delta/n-F\xi\), this implies
\begin{equation}\label{K:eq:pos-delta}
 \delta\lesssim b{\mathcal A}/k .
\end{equation}

\subparagraph*{Coordinates along the centroids.}
Take an \(n\)-plane containing the centroids of \(g\). Let \(a_i\)
be unit vectors in this plane along the centroids, with arbitrary
choices at zero. Write \(a_i^*\) for the original regular unit
directions, \(x_i=\langle a_i,Z\rangle,\ x_i^*=\langle a_i^*,Z\rangle\)
and \(d_i=\|a_i-a_i^*\|\). The two planes may differ. We have
\begin{equation}\label{K:eq:pos-orientation}
 \sum_i d_i^2\le 4(k/\mathfrak m)^2 E_1(h)\lesssim{\mathcal A},
\end{equation}
since \(\|a_i-a_i^*\|\le2\|r_i a_i-a_i^*\|\).
Choose a random label according to \(g\) and let \(Y\) be the
selected \(x_i\), \(Y_*=\max_i x_i^*\).
By Part I, \(Y\le_{\rm st}Y_*\) and
\[
 0\le\Delta=\mathfrak m-\mathbb E Y=\mathfrak m(\xi+v)/2\lesssim b{\mathcal A}/k^2.
\]

The regular unit directions have \(q_*=-1/n\) off the diagonal.
Put \(q_{ij}=a_i^\top a_j\), let \(\mathsf Q_*=(q^*_{ij})\) denote the
regular Gram matrix with diagonal one, and write \(D_{ij}=q_{ij}-q^*_{ij}\).
We will use
\begin{equation}\label{K:eq:pos-gram}
 \sum_{i,j}D_{ij}^2\lesssim{\mathcal A},\qquad
 \sum_{i,j}D_{ij}=\left\|\sum_i a_i\right\|^2\lesssim{\mathcal A}.
\end{equation}
The squared estimate is part of \eqref{K:eq:pos-control}.
The signed estimate follows by Cauchy--Schwarz from
\(\sum_i r_i a_i=0\) and \(k^2v\lesssim {\mathcal A}\).

\subparagraph*{A tail bound for the linear term.}
For a good transfer we have, for all \(j\ge1\),
\[
 |P_j(C_w-C_i)(X)|\le (C b^2)^j |X_w-X_i|.
\]
To see this continue \(T_z C_i\) analytically to
\(|z|\le(1000 b^2)^{-1}\), using
\[
 T_z C_i(X)=\int \varphi(t-sX_i)\prod_{l\ne i}\Phi(t-sX_l)\,dt,
 \qquad s=z/\sqrt{1-z^2}.
\]
Here \(|sX_l|\le1/(20b)\). For \(|t|\le2b\), each factor
\(\Phi(t+u)\), \(|u|\le1/(20b)\), has modulus at most one.
Indeed \(|\Phi(t+u)-\Phi(t)|\le 2|u|\varphi(t)\le Q(t)\)
by the Mills ratio bounds. For \(|t|>2b\) its modulus is at
most \(1+k^{-4+o(1)}\) by the same line integral with the
density bounded by \(\varphi(t)e^{|t|/(20b)+1}\).
Thus products are uniformly bounded. Subtracting the two
winning probabilities, only the factors for \(w,i\) differ,
and the derivative bound for their product is integrable
uniformly, by the shifted Gaussian density and its derivative.
The difference is \(O(|s|\,|X_w-X_i|)\). The coefficients agree
with the Hermite projections by Mehler's formula. Cauchy's
estimate proves the claim.

\subparagraph*{Energy comparison.}
In \(n^2\) times the left side of \eqref{K:eq:two} the degree-zero
term is \(n^2 K b^2\) times the squared mass deviation, and the
remaining degrees have weights \(n^2\rho^{j-1}\) on \(A_j-E_j(f)\).
The absolute weights are bounded by \(n^3 r_0^j\) at every degree.
The exceptional linear term contributes \(2\Lambda\), the
exceptional square costs at most \(\varepsilon\Lambda\) by
\eqref{K:eq:pos-power-bad}, and Cauchy--Schwarz bounds the mixed term by
\[
 \Lambda/2+2\varepsilon n^3\sum_{j\ge0} r_0^j E_j(h).
\]
The threshold estimate of Part III at a fixed correlation
\(t\in(0,1)\) gives \(\sum_{j\ge0} t^j E_j(h)\lesssim\delta\).
Thus the sum above is \(O(\delta)\), and the good square
above degree \(d\) costs \(O(n^2(r/t)^d)\delta=O(\delta)\).
The good linear tail costs \(O(n^2(C b^2)^{d+1}r^d)\delta=O(\delta)\)
by the preceding Cauchy estimate. Keeping the mass penalty on \(g\)
gives
\begin{equation}\label{K:eq:twoenergy}
 c(n/k)^2\alpha_f^2> n\mu^2\xi+n^2K b^2\zeta_g+\Lambda
       - n^2\sum_{j=2}^d\rho^{j-1}\big(E_j(g)-A_j\big)-O(\delta).
\end{equation}

Our main estimate is
\begin{equation}\label{K:eq:pos-log-target}
            |E_m(g)-A_m|\le L^{O(m)}{\mathcal A}/k^3
                     \qquad(1\le m\le d).
\end{equation}
Here \(m\) is an integer moment order.
We treat any one \(m\) and use estimates at orders through \(m\).
A fixed number of factors \(L^{O(m)}\) and a sum of
\(L^{O(m)}\) such bounds cost only \(L^{O(m)}\).
We will check the accumulation separately in the two recursions.

\paragraph{Discarding nearly coincident directions}\label{at:K:4.3}
Write \(M_{\rm all}=\max_i x_i,\ M_*=\max_i x_i^*\).
Define \(q_0=1-1/\log k\). We claim that the number \(N\)
of pairs in any matching with \(q_{ij}\ge q_0\) satisfies
\begin{equation}\label{K:eq:pos-pairs}
 \frac{N}{kb}
       \lesssim b(\mathbb E M_*-\mathbb E M_{\rm all})+b^4/k^2 .
\end{equation}
There is no restriction on the other inner products.

\subparagraph*{An inequality for blocks.}
For an intersection \(K\) of finitely many half-spaces containing
the origin in its interior, define
\[
 \Psi(K)=\inf_v\int_K e^{v^\top x}\,d\gamma(x).
\]
We use
\begin{equation}\label{K:eq:pos-block}
 \gamma(\cap_j K_j)\ge\prod_j\Psi(K_j).
\end{equation}
Here all sets are in a common finite-dimensional Gaussian space.
We include the argument to justify using blocks of two inequalities
at a time.

First recall the centered Gaussian product principle in the form
needed here. If \(h_j\) are bounded nonnegative log-concave
functions with \(\int h_j\,d\gamma=1,\ \int xh_j\,d\gamma=0\),
then \(\int\prod_j h_j\,d\gamma\ge1\).
Use Mulgund's doubling argument \cite[Appendix B]{product}
in several dimensions and Royen's Gaussian correlation theorem
\cite{Royen} for symmetric convex sets,
also in its layer-cake form for even nonnegative log-concave
functions. With
\[
 Dh(u)=\int h((u+v)/\sqrt2)\,h((u-v)/\sqrt2)\,d\gamma(v)
\]
we obtain
\((\int\prod h_j\,d\gamma)^2\ge\int\prod Dh_j\,d\gamma\).
Indeed rotate two independent inputs to their normalized sum
and difference, and apply the correlation theorem in the difference
variable. By the Pr\'ekopa theorem \(Dh\) is log-concave.
The measure \(Dh\,d\gamma\) is the law of the normalized sum of
two independent samples from \(h\,d\gamma\).
For fixed dimension and finitely many factors, the central limit
theorem implies that the product integrals after iteration are
bounded below by a fixed positive number for all sufficiently
large iteration indices. To see this, the limiting Gaussian of
each factor has positive definite covariance since the initial
law has a density. Fix small balls around vertices of a simplex
strictly enclosing a ball about zero. Each small ball gets positive
limiting mass. Thus in each small ball there is a point with
density relative to \(\gamma\) bounded below uniformly in the
iteration. Log-concavity gives a common positive lower bound
on a smaller central ball. Iterating the squared inequality
and taking \(2^l\)-th roots proves the principle.

Now maximize
\[
 -\|y\|^2/2+\sum_j\log\Psi(K_j+y)
\]
over \(y\) for which all translated sets contain zero in their
interiors. A maximum exists. At infinity use \(\Psi\le1\),
and at a finite boundary use a half-space whose distance from
zero tends to zero, for which the infimum tends to zero by a
tilt in its normal direction. For any such translated set the
infimum is attained uniquely by strict convexity and coercivity,
using an interior ball. Denote the minimizer by \(v_j\).
Then \(\nabla_y\log\Psi(K_j+y)=v_j\). Indeed translate the
integral back to \(K_j\) and differentiate, using the vanishing
first moment under the minimizing tilt. Differentiability of
the minimizer follows also from positive definite covariance
and the implicit function theorem. Consequently \(\sum_j v_j=y\)
at the maximum. The functions
\(e^{v_j^\top x}1_{K_j+y}(x)\) are bounded, since by integration
by parts their minimizing vectors are nonnegative combinations
of the outer normals of the faces. More explicitly the zero first
moment gives \(v_j\Psi(K_j+y)\) as the integral of the outer
unit normal against the tilted Gaussian surface measure.
Apply the centered product principle after normalization.
The integral of the product is
\(e^{\|y\|^2/2}\gamma(\cap_j K_j)\), by translation.
Using the value of the maximized expression at \(y=0\) proves
\eqref{K:eq:pos-block}.

\subparagraph*{Evaluation near the typical maximum.}
Uniformly for \(b\le t\le b+1/b\), let \(\Psi_{\rm s}\) be the value
for one half-space with threshold \(t\). Then
\[
 \Psi_{\rm s}=\Phi(t)-\frac{\varphi(t)^2}{2\Phi(t)}
                         +O(b\varphi(t)^3).
\]
Indeed minimize \(e^{v^2/2}\Phi(t-v)\) on the normal line.
The derivative at zero is \(-\varphi(t)\), the second
derivative there is \(\Phi(t)-t\varphi(t)\), and the third
derivative is bounded on \(|v|\le1\) by Gaussian integration.
This gives a minimizer at \(\varphi(t)/\Phi(t)+O(b\varphi(t)^2)\)
and the stated expansion. In particular \(\Psi_{\rm s}^k\gtrsim1\).
For the regular unit scores one has
\begin{equation}\label{K:eq:pos-regexp}
 \Pr(M_*\le t)=\Psi_{\rm s}^k+O(b^4/k^2).
\end{equation}
Indeed interpolate all pair correlations from zero to \(-1/n\).
Each bivariate boundary density is
\(\varphi(t)^2(1+O(b^2/k))\). Conditional on that boundary
pair the remaining standardized thresholds are \(t+O(b/k)\)
and their pair correlations are \(O(1/k)\). Interpolation of
their marginal thresholds and correlations gives probability
\(\Phi(t)^{k-2}+O(b^2/k)\) by the Gaussian rectangle derivative formula, using bounds \(O(b/k)\) and
\(O(b^2/k^2)\) on the marginal and bivariate densities.
Thus the original interpolation gives
\[
 \Phi(t)^k-\tfrac{k}{2}\varphi(t)^2\Phi(t)^{k-2}
                         +O(b^4/k^2),
\]
which agrees with the \(k\)-th power of the expansion of
\(\Psi_{\rm s}\).

For clarity we recall the
derivative formula. At a positive definite covariance, differentiating
a Gaussian rectangle probability in one off-diagonal entry, varying
the transposed entry with it, gives the bivariate boundary density
times the conditional probability of the remaining rectangle.
Indeed the corresponding derivative of the Gaussian density is the
mixed second spatial derivative, so one can integrate twice.
A threshold derivative is the marginal density times the analogous
conditional probability. Interpolations can end at a singular
covariance by continuity when the marginal variances stay positive.

For a pair with correlation \(q\ge q_0\), write \(\Psi_q\)
for the block value. We have, uniformly in \(q\),
\[
 \Psi_q\ge \Pr(x_i\le t,x_j\le t)-C\varphi(t)^2
                \ge \Psi_{\rm s}^2+c'/(kb) .
\]
For the first estimate the gradient of the tilted integral at zero
has norm at most \(2\varphi(t)\) by integration over the two faces.
On \(\|v\|\le1\) its Hessian dominates \(I/2\) for large \(k\).
Indeed the full Gaussian integral has Hessian at least \(I\),
and the omitted half-space tails in any unit direction are
\(o(1)\) by Cauchy--Schwarz and Gaussian exponential moments.
The minimum is therefore within \(O(\varphi(t))\) of zero,
giving the estimate. For the second bound use monotonicity
of the joint upper tail in \(q\), and at \(q=q_0\) integrate
the two-dimensional density on \([t,t+1/b]^2\). The exponent
from the difference coordinate costs only \(O(1)\), since
\((x-y)^2/(1-q_0)\le \log k/b^2=O(1)\) on that square.
This gives at least \(c b^{-2}e^{-t^2/(1+q_0)}
 \gtrsim1/(kb)\), since
\(b^2\asymp L\) and \(e^{-b^2/2}\asymp b/k\).
This dominates \(Q(t)^2+\varphi(t)^2\).

Apply \eqref{K:eq:pos-block} to the \(N\) pairs and all remaining
singletons. Since \(\Psi_{\rm s}^k\gtrsim1\), by \eqref{K:eq:pos-regexp}
\[
 \Pr(M_{\rm all}\le t)-\Pr(M_*\le t)
 \ge c'' N/(kb)-C b^4/k^2 .
\]
Outside this interval the difference is nonnegative by the
stochastic maximum comparison. Integration proves
\eqref{K:eq:pos-pairs}.

Take a maximal matching among the pairs with \(q_{ij}\ge q_0\).
If \(N\ge1\), then \({\mathcal A}\gtrsim1\)
by \eqref{K:eq:pos-gram}. As \(\mathbb E M_*-\mathbb E M_{\rm all}
\le\Delta\lesssim b{\mathcal A}/k^2\), we have
\(N\lesssim b^5{\mathcal A}/k\).
Delete both vertices of each pair and all labels with
\(p_i=\mathbb E g_i>2/k\), of which there are at most \(z^2\).
The remaining set \(G\) satisfies
\begin{equation}\label{K:eq:pos-G}
 B=k-|G|\lesssim b^5{\mathcal A}/k=o(k),\qquad
 q_{ij}<q_0\quad(i\ne j\in G)
\end{equation}
by \eqref{K:eq:pos-control}. The omitted set \(J\) satisfies
\[
 \sum_{i\in J}p_i\le (B+\sqrt B z)/k\lesssim b^5{\mathcal A}/k^2,\qquad
 \sum_{i\in J}p_i^2\le 2(B+z^2)/k^2\lesssim b^5{\mathcal A}/k^3 .
\]
Write \(M=\max_{i\in G} x_i\), and \(U_i\) for the indicator
that \(i\) wins among \(G\), zero if \(i\notin G\).
For \(i\in G\) let \(M_{-i}=\max_{j\in G\setminus\{i\}}x_j\),
\(P_i^\perp=I-a_i a_i^\top\) and
\[
 c_i=\max_{j\in G\setminus\{i\}}
                 \frac{x_j-q_{ij}x_i}{1-q_{ij}} .
\]
Then \(c_i\) is a function of \(P_i^\perp Z\), independent of
\(x_i\), and \(U_i=1_{\{x_i>c_i\}}\) almost surely.
Use stars for the corresponding regular quantities based on all
\(k\) labels. In particular \(U_i^*=C_i\).
By stochastic comparison \(M\le_{\rm st} M_*\), and
\begin{equation}\label{K:eq:pos-loss}
 \max\{\mathbb E(M_*-M),\mathbb E|Y-M|\}
            \le \Delta+2\mathbb E (Y-M)_+\le L^{O(1)}{\mathcal A}/k^2 .
\end{equation}
Indeed \(Y\le M\) except on selection of an omitted label,
where \(|Y-M|\le2\max_j |x_j|\). Truncate at \(10b\) and use the omitted mass bound. If \(B>0\),
then \({\mathcal A}\gtrsim k/b^5\), so the Gaussian tail is negligible.

\subparagraph*{Conventions for the estimates.}
Take \(t_0=b-8\log L/b\). Then \(\varphi(t_0)\le L^{10}/k\).
For a sufficiently small absolute \(\kappa>0\), we may discard
events of probability at most \(e^{-\kappa L^4}\)
when the error need not retain a deficit factor. Such errors
even after multiplication by \(k^{O(d)}\) are below
\(k^{-100d}\) for large \(k\). When the deficit may be arbitrarily small, we retain the needed
factor as detailed below. On the remaining typical events, normal scores have magnitude at most \(L^2\), and
\(|x_i-x_i^*|\le L^2 d_i\) for all \(i\).
Any single unit polynomial of degree at most \(m\) is bounded
by \(L^{4m}\) outside such an event, by hypercontractivity at
moment order \(L^4\). These bounds hold uniformly over the
polynomial used for testing. On discarded events use
Cauchy--Schwarz with fourth or eighth moments bounded by
\(L^{O(m)}\). The regular maxima \(M_*,M_{-i}^*,c_i^*\)
exceed \(t_0+1/b\) up to events of this size.
Indeed \(kQ(t_0+3/b)\ge L^7\) by the Mills bounds, and one
can use independent normals before centering, excluding deviations
of the common mean above \(1/(4b)\). The same comparison holds
for the maximum of the remaining independent coordinates when
up to \(m+1\) are omitted.

For \({\mathcal A}<L^{-40}\) take the original \(M,c_i,U_i\)
without modification. No label is omitted. By \eqref{K:eq:pos-orientation} and
\eqref{K:eq:pos-gram}, the scores are within \(O(L^{-18})\)
of the regular scores on the above events and every
\(|q_{ij}-q_*|=O(L^{-20})\) off the diagonal.
Thus \(M,M_{-i},c_i\) are above \(t_0\) on those events.
For \({\mathcal A}\ge L^{-40}\) define instead
\[
 M'=\max(M,t_0),\qquad c_i'=\max(c_i,t_0),\qquad
 U_i'=1_{\{x_i>c_i'\}}\quad (i\in G)
\]
and set \(U_i'=0\) for omitted labels. In the small-deficit
case primes denote the unmodified objects. The regular quantities
are never modified. In the case with cutoff, by
\eqref{K:eq:pos-loss} and integration of the distribution functions,
\[
 \Pr(M\le t_0)\le L^{O(1)}{\mathcal A}/k^2,\qquad
 \mathbb E(t_0-M)_+\le L^{O(1)}{\mathcal A}/k^2 .
\]
For the first inequality integrate between \(t_0\) and \(t_0+1/b\).
For the second compare to the regular maximum, whose contribution
is at most \(e^{-\kappa L^4}\) by Cauchy--Schwarz.

\subparagraph*{Comparison with the retained winner.}
We have \(\mathbb E U_i'\le L^{O(1)}/k\), since either the threshold
is above \(t_0\) or we are in a negligible tail. Moreover
\[
 \sum_{i\in G}\mathbb E[|g_i-U_i'|\,|x_i-c_i'|]
                    \le L^{O(1)}{\mathcal A}/k^2 .
\]
For a losing label the distance to its threshold is at most
\((M-x_i)\log k\), and for the winner at most
\((M-M^{(2)})\log k\), where \(M^{(2)}\) is the second
largest retained score. On selecting a different retained label,
both distances are bounded by the loss from \(M_{\rm all}\)
times \(\log k\). The expected loss from \(M_{\rm all}\)
is at most \(\Delta\). On selecting an omitted label, bound
the winner distance using \(2\log k\max_j |x_j|\) as in
\eqref{K:eq:pos-loss}.
These estimates use \(1-q_{ij}\ge1/L\).
Raising a losing threshold to \(t_0\) when \(M>t_0\) increases
the distance to at most the maximum of its old value and \(M-x_i\).
For \(M\le t_0\) in the cutoff case there is no winner,
and \(c_i'-x_i\le(t_0-M)+L(M-x_i)\).
The preceding bounds on the missing maximum and on
\(\mathbb E|Y-M|\) control these contributions.

For \(i\in G\), \(v=g_i-U_i'\) and a unit Gaussian polynomial
\(P\) of degree at most \(m\), we claim
\begin{equation}\label{K:eq:pos-line}
 |\mathbb E v P|^2\le (L^{O(m)}/k)\,\mathbb E[|v|\,|x_i-c_i'|].
\end{equation}
On \(|x_i-c_i'|>1/b\) the coefficient is at most
\(b\,\mathbb E[|v|P^2]\le L^{O(m)}/k\) by Cauchy--Schwarz,
H\"older with moment order \(L\), hypercontractivity and
\(\mathbb E|v|\le L^{O(1)}/k\).
On the complementary interval expand
\(P=\sum_{j=0}^m h_j(x_i)P_j'(y)\) in normalized Hermite
polynomials, with \(y=P_i^\perp Z\).
For fixed \(y\), the square of the integral of \(|v|\) over this
interval is bounded by
\[
 4\sup_{|x-c_i'|\le1/b}\varphi(x)\int |v|\,|x_i-c_i'|\,d\gamma(x_i).
\]
Indeed, for a given mass the absolute first moment is minimized
by filling a centered interval to the density bound.
Cauchy--Schwarz in \(y\) bounds the coefficient for each term by
\[
 4\mathbb E\left[(P_j'(y))^2
 \sup_{|x-c_i'|\le1/b}|h_j(x)|^2\sup_{|x-c_i'|\le1/b}\varphi(x)\right].
\]
For \(c_i'\ge t_0\) the density is at most \(L^{11}/k\) throughout
the interval and the product of suprema is at most \(L^{O(m)}/k\).
To verify the latter, on \(|c_i'|\le L^2\) use the Hermite
coefficients bounded by \(m!\), and beyond \(L^2\) the density
absorbs all these powers. The possible lower tail without
cutoff is handled by the same conditional first moment argument,
using the fourth moments of the coefficient polynomials and its
\(e^{-\kappa L^4}\) probability.
Summing the \(m+1\) estimates proves \eqref{K:eq:pos-line}.

Let \({\bf H}_j(Z)\) denote the symmetric Hermite tensor of order
\(j\) with generating function
\[
 e^{v^\top Z-\|v\|^2/2}
     =\sum_{j\ge0} \langle {\bf H}_j(Z), v^{\otimes j}\rangle/j! .
\]
Use \({\mathcal L}_j h'=\mathbb E[{\bf H}_j(Z) h']\) and the Euclidean
tensor norm. Thus \(\|{\mathcal L}_j h'\|^2=j!\,\|P_j h'\|_2^2\)
and the norm is bounded by \(\sqrt{j!}\) times the supremum
of the pairings with unit polynomials of degree \(j\).
Since \(m!\le L^{O(m)}\), \eqref{K:eq:pos-line} gives, for \(0\le j\le m\),
\begin{equation}\label{K:eq:pos-line-total}
 \sum_i\|{\mathcal L}_j(g_i-U_i')\|^2\le L^{O(m)}{\mathcal A}/k^3 .
\end{equation}
Here on \(J\) use H\"older at order \(L\) as before. If
\(p_i\ge k^{-10}\), then \(p_i^{2-2/L}\le e^{20}p_i^2\), and
otherwise Bessel gives a contribution at most \(j!\,k^{-10}\)
for each such label. Apply the bounds on \(B\) and the omitted
squared masses.

\paragraph{Replacing many thresholds by one maximum}\label{at:K:4.4}

Let \({\rm He}_h\) denote the probabilists' Hermite polynomial.
The recursion below starts with
\(V(t)=\int_t^\infty{\rm He}_h(x)\varphi(x)\,dx\)
and uses the transformations
\[
 V\mapsto V_h,\qquad
 V_h(t)=\int_t^\infty{\rm He}_h(x)V'(x)\varphi(x)\,dx .
\]
At each step of the recursion the remaining tensor order falls
by \(h+1\), following the initial choice of \(h\) which costs \(h\).
Thus \(V(\infty)=0\) and \(V'\) is up to sign a product of
univariate Hermites times \(\varphi^s\), with sum of Hermite
degrees at most \(m\) and \(1\le s\le m+1\).
Up through derivative order \(m+2\) the uniform bounds are
\(L^{O(m)}\) on the entire line and
\(L^{O(m)} k^{-s}\) above \(t_0-O(1/b)\).
Indeed the differentiated polynomials have degree \(O(m)\)
and coefficients \(L^{O(m)}\) by the product rule or the
recursion \(P\mapsto P'-s t P\). Use the bound on the density
near \(t_0\) up to \(L^2\), and Gaussian decay beyond.
Integration gives the same bounds at order zero.
Also \(|V'|/\varphi\le L^{O(m)}k^{1-s}\) on
\([t_0-O(1/b),L^4]\), which covers the needed threshold
segments by \(1-q_{ij}\ge1/L\).

For every \(0\le j\le m\) we claim
\begin{equation}\label{K:eq:pos-common}
 \sum_{i\in G}\|{\mathcal L}_j[V(c_i')-V(M')-V(c_i^*)+V(M_*)]\|^2
          \le L^{O(m)}k^{-2s-1}{\mathcal A}.
\end{equation}

Write \(R_i'=\sum_{j\in G\setminus\{i\}}|q_{ij}-q_*|\), so
\(\sum_i(R_i')^2\lesssim k{\mathcal A}\) on \(G\). First suppose
\({\mathcal A}\ge L^{-40}\). We have
\[
 \mathbb E(Q(c_i')-Q(M'))_+
                     \le L^{O(1)}(1+R_i')/k^2.
\]
This contribution vanishes if \(M\le t_0\).
If \(i\) wins, use \(Q(c_i')\le L^{O(1)}/k\) and
\(\mathbb E U_i'\le L^{O(1)}/k\).
Otherwise if \(j\) wins and \(c_i<M\), then \(q_{ij}<0\)
and \(M-c_i\le |q_{ij}|(M-x_i)\) by the threshold formula.
On typical events \(M-x_i\le 2L^2\),
and the derivative of \(Q\) above \(t_0\) is at most \(L^{10}/k\).
Use \(|q_{ij}|\le |q_{ij}-q_*|+1/n\) and sum over \(j\),
using the bounds on \(\mathbb E U_j'\).
The same estimate with \(R_i'=0\) for regular scores holds
also in absolute value, since in the losing case the other
inequality \(c_i^*\le M_*\) holds as well.

Since \(c_i'\) is independent of \(x_i\), \(\mathbb E Q(c_i')=\mathbb E U_i'\).
Using \eqref{K:eq:pos-line-total} at degree zero and
\(\sum(p_i-1/k)^2=z^2/k^2\lesssim{\mathcal A}/k^3\), we obtain
\[
 \sum_{i\in G}|\mathbb E Q(c_i')-1/k|^2\le L^{O(m)}{\mathcal A}/k^3 .
\]
Also
\[
 |\mathbb E Q(M')-1/k|\le L^{O(1)}(k^{-2}+k^{-3}{\mathcal A}).
\]
Indeed \(\mathbb E Q(c_i^*)=1/k\). To compare \(Q(M')\) with
\(Q(M_*)\), first clip the regular maximum as well, at cost
\(O(e^{-c'L^4})\), then apply the derivative bound above \(t_0\)
to the stochastically ordered maxima using \eqref{K:eq:pos-loss}.
Combining the positive part and the signed mean by
\(|x|=2x_+-x\) gives
\[
 \sum_{i\in G}(\mathbb E|Q(c_i')-Q(M')|)^2\le L^{O(m)}{\mathcal A}/k^3,
\]
using \(L^{-40}\le{\mathcal A}\le k^2\).
On typical events use \(|V'|/\varphi\le L^{O(m)}k^{1-s}\)
on both the segment from \(c_i'\) to \(M'\) and its regular counterpart.
Multiply by a unit test polynomial, bounded by \(L^{4m}\) there,
and use Cauchy--Schwarz off the typical event.
This proves \eqref{K:eq:pos-common} in the cutoff case.

If \({\mathcal A}<L^{-40}\), no labels are omitted and
\(\max_{i\ne j}|q_{ij}|=o(1)\). Put
\(c_i^0=M_{-i}+(x_i-M_{-i})/k\), the formula using the regular
correlation. If \(J,J'\) maximize in \(c_i,c_i^0\), then
\[
 |c_i-c_i^0|\lesssim
 \sum_{j\ne i}|q_{ij}-q_*|\,|x_i-x_j|
                         (1_{\{j=J\}}+1_{\{j=J'\}}).
\]
This follows by evaluating each maximum at the other index.
On the typical event an active index must have
\(x_j\ge t_0-1/b\) since \(|q_{ij}|\lesssim L^{-20}\) and
\(M_{-i}\ge t_0\). This costs at most \(L^{O(1)}/k\) for each \(j\).
Thus \(\|{\mathcal L}_j(V(c_i)-V(c_i^0))\|\le L^{O(m)} k^{-s-1}R_i'\).
The discarded event preserves \(R_i'\) by Cauchy--Schwarz
and the bound on the difference without indicators.

It remains to compare \(V(c_i^0)-V(M_{-i})\) and
\(V(M_{-i})-V(M)\) to their regular counterparts.
On typical events the scores and maxima differ by at most
\(O(L^2\sqrt{\mathcal A})\) from their regular counterparts by
\eqref{K:eq:pos-orientation}. For the first difference use
\[
 \frac{x_i-M_{-i}}k\int_0^1 V'(M_{-i}+t(x_i-M_{-i})/k)\,dt
\]
and the two derivative bounds. For the second use the mean
value theorem, noting that the difference of differences is
supported where \(i\) wins in at least one frame.
Both estimates cost \(L^{O(m)}k^{-s-1}\sqrt{\mathcal A}\) per pairing.
The discarded event costs at most \(k^{-100d}\sqrt{\mathcal A}\)
by Cauchy--Schwarz, the derivative bounds,
and \(\mathbb E\max_j|x_j-x_j^*|^4\lesssim b^4{\mathcal A}^2\)
from \eqref{K:eq:pos-orientation}. This proves \eqref{K:eq:pos-common} also for arbitrarily
small \({\mathcal A}\).

\paragraph{Transport of regular tensors}\label{at:K:4.5}

Let \(\bar a=k^{-1}\sum a_i\), and let \(L_0\) be the linear
map on the original plane with
\[
              L_0 a_i^*=a_i-\bar a .
\]
It exists since the only relation on the regular simplex is
the sum relation. Extend it by zero on the orthogonal complement.
We use \(L_0^{\otimes j}\) to transport a tensor of order \(j\).
We do not assume a bounded operator norm for \(L_0\).

\subparagraph*{Averaged tensor representations.}
Use tensors made by averaging elementary products of \(j\)
regular vectors \(a_l^*\) over at most \(j\)
independent uniform label indices, allowing repetitions of
an index in designated positions. In a family indexed by \(i\)
we may also use \(a_i^*\) in designated positions without
averaging that index. A tensor of order zero is a scalar.
We use sums of at most \(L^{O(m)}\) such averages with coefficients
independent of the free label. At orders \(0\le j\le m\) the bounds
on each coefficient are
\[
\begin{array}{c|c}
 \text{tensor}&\text{coefficient bound}\\ \hline
 {\mathcal L}_j C_i & L^{O(m)} k^{-1}\\
 {\mathcal L}_j V(M_*) & L^{O(m)} k^{-s}\\
 {\mathcal L}_j[V(c_i^*)-V(M_*)] & L^{O(m)} k^{-s-1} .
\end{array}
\]
In the second row no label is free.

Here is a proof including the factor \(1/k\) in the last row.
Adjoining a common normal if needed, write
\(x_l^*=\sqrt{k/n}(Z_l-\bar Z)\) with independent scores \(Z_l\).
These tensors are supported in the regular plane by independence.
Expand them first in the orthonormal coordinate vectors of these
independent scores, then project each vector onto the regular
plane, getting \(\sqrt{n/k}a_l^*\).
A coordinate involving \(p\) distinct indices other than the free
one, or \(p\) distinct indices in the second row, has absolute
value at most the stated bound times \(k^{-p}\).
To prove this, the relevant component of the Hermite tensor
is a product of centered univariate Hermite polynomials on the
distinct indices. In the tested function take successive finite
differences in those \(p\) variables, subtracting its value
with the variable set to zero. The expectation does not change,
by independence and centering.

Count a coordinate as high at \(t_0+2/b\). Each specified high
coordinate costs at most \(L^{10}/k\). Throughout, the maximum
outside the fixed set of at most \(j+1\) indices is at least
\(t_0+2/b\), the sample mean in absolute value is below \(1/(4b)\)
and every coordinate has absolute value at most \(L^2\), except
with probability at most \(e^{-\kappa L^4}\).
Changing at most \(m\) of these coordinates to zero alters the
mean by \(O(m L^2/k)\), so all relevant arguments stay above \(t_0\).
For \(C_i\) every differenced variable must be high, and
so must \(Z_i\), for a nonzero result. For \(V(M_*)\)
the variables that are not high affect the result only through
the common mean. Each difference in one such variable gains
\(O(L^2/k)\) by repeated integration of the corresponding derivative.
Every derivative used here costs at most \(L^{O(m)}k^{-s}\).
For the third row the same reasoning applies to both terms,
since \(c_i^*=M_{-i}^*+(x_i^*-M_{-i}^*)/k\).
If \(Z_i\) is high we have the extra probability factor.
Otherwise \(M_*=M_{-i}^*\) throughout. Then the two arguments
differ by \(O(L^2/k)\), unchanged by varying the low coordinates
other than \(i\), so the derivative comparison itself gains
this factor. The Hermite polynomials on these events cost only
\(L^{O(m)}\) by their total degree, and the discarded event
is negligible by Cauchy--Schwarz. This proves the coordinate bounds.

By permutation invariance the coefficients depend only on the
equality pattern and the occurrences of the free index. Summing
over each pattern gives the stated averaged representations.
Explicitly one can enforce distinctness and avoidance of the
free label by inclusion-exclusion. A sum with \(p'\le p\)
unconstrained indices contributes the factor \(k^{p'}\) when
written as an average.
For inclusion-exclusion
group the equalities by partitions of at most \(m+1\) slots.
There are at most \((m+1)^{m+1}\) partitions, with coefficients
bounded by \((m+1)!\). Indeed for a list of indices the
indicator of pairwise distinctness equals the sum of the signs
of all permutations preserving that list. This is one if
the indices are distinct and zero otherwise, and preservation
merely imposes equalities on cycles.

\subparagraph*{Commuting the perpendicular projections.}
Write \(P_i^*=I-a_i^*(a_i^*)^\top\). For one regular vector,
\[
 \|(P_i^\perp L_0-L_0 P_i^*)a_l^*\|
                      \le |D_{il}|+2\|\bar a\| .
\]
This follows by direct subtraction. When \(l=i\), \(D_{ii}=0\).
From \eqref{K:eq:pos-gram},
\(\|\bar a\|^2\lesssim {\mathcal A}/k^2\).
Thus on an averaged tensor family with coefficients bounded by
\(L^{O(m)} k^{-s}\), commuting the projections with the transport
costs at most
\[
                      L^{O(m)} k^{-2s-1}{\mathcal A}
\]
in summed squared norm over \(i\). Indeed telescope one factor
at a time, using the bound two on the norms of the transported
vectors (or a fixed larger bound after projection), and apply
Jensen to the label averages. Each free-index comparison costs
\(O(\|\bar a\|^2)\) per row before multiplying by coefficients.
Each comparison with a dummy index costs \(O(k^{-1}\sum_l
D_{il}^2+\|\bar a\|^2)\). The same bound applies to adjoining
up to \(m\) factors \(a_i\) in place of \(L_0a_i^*\).

\subparagraph*{A recursion.}
For each \(j\) and each \(V\) used at order \(j\) in the
recursion below, we prove
\begin{align}
 \|{\mathcal L}_j V(M')-L_0^{\otimes j}{\mathcal L}_j V(M_*)\|
           &\le L^{O(m)} k^{-s-1}\sqrt{\mathcal A},\label{K:eq:pos-rec1}\\
 \sum_{i\in G}\|{\mathcal L}_j V(c_i')-L_0^{\otimes j}{\mathcal L}_j V(c_i^*)\|^2
           &\le L^{O(m)} k^{-2s-1}{\mathcal A}.\label{K:eq:pos-rec2}
\end{align}
The second follows from the first and \eqref{K:eq:pos-common}.
Indeed transporting
\({\mathcal L}_j[V(c_i^*)-V(M_*)]\) changes it by at most
\(L^{O(m)} k^{-s-1}\sqrt{\mathcal A}\) per row, by its representation,
\eqref{K:eq:pos-orientation}, and \(\max_l\|L_0a_l^*-a_l^*\|\lesssim\sqrt{\mathcal A}\).

At order zero first clip both maxima from below at \(t_0\).
Using stochastic comparison, \eqref{K:eq:pos-loss} and the derivative
bound, the cost is at most \(L^{O(m)}k^{-s-2}{\mathcal A}\), sufficient
since \(\sqrt{\mathcal A}\le k\). Restoring the regular tail in the
cutoff case adds only \(O(e^{-\kappa L^4})\). Without cutoff use the
Lipschitz bound on the difference between the clipped and
unclipped functions and the coupling
\(|M-M_*|\le\max_j|x_j-x_j^*|\), which preserves the factor
\(\sqrt{\mathcal A}\) by Cauchy--Schwarz.

For \(j\ge1\), Gaussian integration by parts gives
\[
 {\mathcal L}_j V(M')=\sum_{i\in G} a_i\otimes
                  {\mathcal L}_{j-1}[V'(x_i)U_i'].
\]
Indeed \(V(M')\) is Lipschitz and the derivative has this form
away from ties and the cutoff. Use \(\operatorname{Sym}\) for averaging
over all tensor permutations. By conditioning on \(P_i^\perp Z\),
the last tensor in the sum is
\[
 \sum_{h+l=j-1}\binom{j-1}{h}\operatorname{Sym}
 \left(a_i^{\otimes h}\otimes
 (P_i^\perp)^{\otimes l}{\mathcal L}_l V_h(c_i')\right).
\]
The identity follows from the Hermite generating function and
independence. The functions \(V_h\) satisfy the same type of
bounds with \(s+1\) in place of \(s\).
Apply \eqref{K:eq:pos-rec2} at the lower orders, and commute
the projections and the extra \(a_i\)'s as above, using the
regular representations for \(V_h(c_i^*)\).
This compares each summand to the transport of the regular one
with summed squared norm of errors at most
\(L^{O(m)} k^{-2s-3}{\mathcal A}\). The same bound includes the omitted
summands of the regular expression, since each transported summand
has norm at most \(L^{O(m)} k^{-s-1}\) and
\(B\le L^{O(m)} k^{-1}{\mathcal A}\).
Summing by Cauchy--Schwarz proves \eqref{K:eq:pos-rec1} at the
next order, subject to checking the growth of constants.

To check the accumulation, divide the error norms in the first
estimate and the square roots of the second by
\(k^{-s-1}\sqrt{\mathcal A}\) and \(k^{-s-1/2}\sqrt{\mathcal A}\)
respectively. We may assume \({\mathcal A}>0\), since at zero \eqref{K:eq:pos-delta} and \eqref{K:eq:pos-control} force \(\delta=\Lambda=0\), hence \(f=C\).
Let \(e_j\) be a common bound for the resulting two ratios at
order \(j\), over all the functions at that order used for
the original moment of order at most \(m\). The projections,
symmetrizations and multiplication by unit directions have
norm at most one on the propagated errors. The other terms
from the projection comparisons and differences of regular
tensors are additive, each \(L^{O(m)}\) after normalization.
The factor \(\sqrt k\) for summation over labels is exactly
covered by passing from \(s+1\) to \(s\). Thus we may take
\[
 e_0=L^{O(m)},\qquad
 e_j=L^{O(m)}+\sum_{l=0}^{j-1}\binom{j-1}l e_l ,
\]
with a common bound on the additive terms for all \(j\le m\).
Dividing by \(j!\) gives \(e_j\le 4^j j!\,L^{O(m)}\).

\subparagraph*{Approximation of the assignment.}
Define
\[
 W_{ij}^*={\mathcal L}_j C_i,\qquad
 W_{ij}=L_0^{\otimes j} W_{ij}^* .
\]
The same conditioning formula for \({\mathcal L}_j U_i'\)
uses \(\int_t^\infty{\rm He}_h(x)\varphi(x)\,dx\) in place of
\(V_h\), with \(h+l=j\). These functions satisfy the bounds
for \(s=1\). Thus \eqref{K:eq:pos-rec2}, the projection comparison
and the estimate for omitted labels give
\begin{equation}\label{K:eq:pos-tensor}
 \sum_i\|{\mathcal L}_j v_i-W_{ij}\|^2
         \le L^{O(m)} k^{-3}{\mathcal A},\qquad v=U'\ \text{or}\ g .
\end{equation}
The comparison for \(g\) uses \eqref{K:eq:pos-line-total}.
The final conditioning has at most \(m+1\) terms with binomial
factors at most \(2^m\), already absorbed in \(L^{O(m)}\).

\paragraph{The linear term in the energy}\label{at:K:4.6}

The approximation \eqref{K:eq:pos-tensor} controls a squared error.
We need additional cancellation to control the linear error.
Use one of the averaged representations of \(W_{ij}^*\) above
and form a symmetric tensor \(V_{ij}\) by substituting
\(a_l\) for each \(a_l^*\), then symmetrizing.
This is a substitution in a fixed expression. We do not require
a linear map sending every \(a_l^*\) to \(a_l\).
As \(\|\bar a\|\lesssim\sqrt{\mathcal A}/k\), telescoping gives
\[
 \|V_{ij}-W_{ij}\|\le L^{O(m)} k^{-2}\sqrt{\mathcal A}.
\]
Thus \eqref{K:eq:pos-tensor} holds also with \(V_{ij}\) on the left.

\subparagraph*{An averaging rule.}
Consider a polynomial family \(R_i\) of degree at most \(m\),
written as a sum of at most \(L^{O(m)}\) averages over
independent uniform dummy label indices,
again allowing use of the free index \(i\). The formulas and
coefficients are independent of the values of all label indices,
including the free index. Each summand has
coefficient at most \(L^{O(m)}\) in absolute value and is a
product of \(O(m)\) factors
\[
          x_l,\qquad q_{lh},\qquad q^*_{lh},\qquad D_{lh}
\]
using these indices. Suppose at least one factor is \(D\) in
every summand. Then
\begin{equation}\label{K:eq:pos-rule}
 \sum_i\mathbb E R_i^2\le L^{O(m)} k^{-1}{\mathcal A},\qquad
 \left|\sum_i\mathbb E[v_i R_i]\right|
           \le L^{O(m)} k^{-2}{\mathcal A},\qquad v=g,U',U .
\end{equation}
For the first assertion apply Jensen to each average. The normal
moments are bounded by \(L^{O(m)}\) by H\"older. On also averaging \(i\),
a factor \(D^2\) averages to \(O({\mathcal A}/k^2)\) by
\eqref{K:eq:pos-gram}, or vanishes if both its index symbols coincide.
For \(v=g,U'\), expand \(R_i\) into Hermite degrees.
Replacing \({\mathcal L}_j v_i\) by \(V_{ij}\) costs
\(L^{O(m)} k^{-2}{\mathcal A}\) by the first estimate,
\eqref{K:eq:pos-tensor} and Cauchy--Schwarz.
In the remaining pairings
\(\sum_i \langle V_{ij},{\mathcal L}_j R_i\rangle/j!\)
the \(k^{-1}\) coefficient in the representation of \(V_{ij}\)
converts the sum over \(i\) to an average. Gaussian moments and
tensor contractions give only additional factors \(q_{lh}\).
This follows also by expanding the Hermite generating function.
Expand every \(q=q^*+D\).
All pairings of at most \(2m\) slots and these expansions have at
most \(L^{O(m)}\) terms.
A product with two or more \(D\)'s averages in absolute value
to \(L^{O(m)}{\mathcal A}/k^2\) by Cauchy--Schwarz on two of them.
With exactly one, say \(D_{lh}\), the conditional average of
the other factors given \(l,h\) is constant on \(l\ne h\)
by permutation invariance of \(q^*\). The diagonal term vanishes.
Now use the signed sum estimate in \eqref{K:eq:pos-gram}.
This proves the rule. The same argument without Gaussian factors
shows that in a scalar average over all indices, changing any
product of \(O(m)\) factors \(q^*\) into the corresponding
product of \(q\)'s costs \(L^{O(m)}{\mathcal A}/k^2\).
The second estimate in \eqref{K:eq:pos-rule} extends to the original \(U\).
The difference contributes at most
\[
 \mathbb E[1_{\{M\le t_0\}}\max_i |R_i|]
                          \le L^{O(m)}{\mathcal A}/k^2
\]
in the cutoff case by the bound on the event and the polynomial
bound on \(\max_l |x_l|\le L^2\). The complement of this latter
region has negligible cost by the moment bounds. In the small
deficit case \(U'=U\) everywhere.

\subparagraph*{Comparing symmetric moments.}
Use the original \(M,U\), without cutoff. For nonnegative integers
\(p,s_1,\ldots,s_t\) with \(p+\sum s_\alpha\le m\), discard
zero \(s_\alpha\) and put
\[
 H_s(x)=\frac1k\sum_{l=1}^k {\rm He}_s(x_l),\qquad
     T(p;s_1,\ldots,s_t)=\mathbb E\left[M^p
                                 \prod_{\alpha=1}^t H_{s_\alpha}(x)\right].
\]
Use \(T_*\) for the regular quantities with all \(k\) winners.
We claim
\begin{equation}\label{K:eq:pos-symmetric}
                      |T-T_*|\le L^{O(m)} k^{-2}{\mathcal A}.
\end{equation}

First consider the case without averages. Clip \(M^p\)
at arguments \(\pm R\), with \(R=L^2\). On the clipped function
use stochastic comparison, \eqref{K:eq:pos-loss} and the derivative
bound \(L^{O(m)}\). The discarded tails cost \(O(e^{-\kappa L^4})\)
by a union bound and Cauchy--Schwarz, sufficient if
\({\mathcal A}\ge L^{-40}\). When \({\mathcal A}<L^{-40}\) there
are no omissions.
In the positive tail expand in powers \((M-R)_+^l\), \(1\le l\le p\).
For \(J(t)=(t-R)_+^l\), convexity and the regular winning rule
give
\[
 0\le \mathbb E J(M_*)-\mathbb E J(M)
 \le\sum_i\mathbb E[C_i J'(M_*)(x_i^*-x_i)]
 =\frac{\mathbb E[M_* J'(M_*)]}{2k}\sum_i d_i^2 .
\]
Indeed the corresponding regular vector expectation is parallel
to \(a_i^*\) by symmetry. The coefficient is below \(k^{-10}\)
by normal tails. For the negative tail use \(M_*\ge0\) and
\(|M-M_*|\le\max_i|x_i-x_i^*|\). Since \(d_i\le2\), integrating
each normal tail beyond \(R\) gives cost at most
\(k^{-10}\sum_i d_i^2\), including the powers of \(R\) in
the expansion.
This proves the claim in this case.

Proceed by induction on \(p+\sum_\alpha s_\alpha\), discarding
factors \(H_0=1\). When \(s_1\ge1\), Gaussian integration by parts
on \({\rm He}_{s_1}(x_l)\) gives two types of terms. The derivative
falling on the maximum produces
\[
 \sum_i\mathbb E U_i\,\frac1k\sum_l q_{li}\,
 {\rm He}_{s_1-1}(x_l)\,p x_i^{p-1}\prod_{\alpha>1}H_{s_\alpha}(x),
\]
where the expression vanishes for \(p=0\).
The derivative falling on factor \(\beta>1\) gives
\[
 \sum_i\mathbb E U_i\,\frac{1}{k^2}\sum_{l,h}q_{lh}
  {\rm He}_{s_1-1}(x_l)\,s_\beta{\rm He}_{s_\beta-1}(x_h)
  \,x_i^p\prod_{\alpha>1,\ \alpha\ne\beta}H_{s_\alpha}(x).
\]
Expectations include every random factor to their right.
These formulas use the almost everywhere derivative of the maximum,
valid in integration by parts since ties in \(G\) are null and all
functions have polynomial growth.
In both expressions split \(q=q^*+D\). The terms with \(D\)
are bounded by \eqref{K:eq:pos-rule}. Since
\(q^*_{lh}=(k/n)1_{\{l=h\}}-1/n\), the other terms reduce
to linear combinations of the same symmetric moments
of smaller total degree. Indeed in the first expression the
equality term sets \(x_l=x_i=M\) on the winner. In the second
it creates the average of a product of two univariate Hermite
polynomials, a linear combination of the \(H_s\)'s.
The regular calculation gives exactly the same coefficients.

For the induction on total degree, the terms containing \(D\)
are bounded by \(L^{O(m)}{\mathcal A}/k^2\) at every step by the
averaging rule. In the other terms, the sum of absolute
coefficients for transitions decreasing total degree by \(2+2h\)
is bounded by \(L^{C_1(h+1)}\) for a fixed absolute \(C_1\).
In fact there are \(O(m)\) differentiated factors, with
multipliers at most \(m\), and the two terms of \(q^*\) have
bounded multipliers after identifying any equal indices.
Expanding \({\rm He}_l\) into powers or
\({\rm He}_l{\rm He}_j\) into single Hermites, the coefficient
for losing \(2h\) further degrees has magnitude at most
\((2m)^{2h}\), by the Hermite coefficients or the product
identity with coefficient \(h!\binom lh\binom jh\).
Dividing the error at total degree \(w\) by \(L^{(C_1+1)w}\)
therefore bounds the total multiplier on the normalized
lower-order errors by less than \(1/2\) for large \(k\).
The full recursion costs \(L^{O(m)}{\mathcal A}/k^2\) as claimed.

This proves \eqref{K:eq:pos-symmetric}.

The estimate holds also with \(Y\) in place of \(M\) on the
nonregular side. On \(\max_l |x_l|\le L^2\), the extra factors
and the derivative of the power cost at most \(L^{O(m)}\), so
apply \eqref{K:eq:pos-loss}. On the complement use normal tails
if \({\mathcal A}\ge L^{-40}\). Otherwise \(\max_i d_i\lesssim L^{-20}\),
so \(\Pr(\max_i|x_i-x_i^*|>b)\le e^{-\kappa L^4}\sum_i d_i^4\).
On that event Cauchy--Schwarz gives cost at most
\(k^{-10}\sum_i d_i^2\). Else \(\max_i|x_i^*|>L^2-b\),
so \(g=C\) by the exceptional region definition, since
\(X_i=\sqrt{n/k}\,x_i^*\). On selecting the regular winner,
the loss is bounded by
\[
       \sum_{i,j}(x_j-x_i)_+1_{\{x_j^*\le x_i^*\}} .
\]
The polynomial factors times the indicator of the complement
are bounded by \(k^{-20}\sum_l e^{x_l^2/4}\) with the cutoff
for large \(k\), since the polynomial degree is at most \(m\)
and \(\max_l |x_l|>L^2\). Tilting by a single exponential of this
form changes the covariance to \(I+a_l a_l^\top\), with
normalizing constant \(\sqrt2\). For two jointly Gaussian centered
variables \(J,J'\) with \(J'\) nondegenerate,
\[
 \mathbb E J_+1_{\{J'\le0\}}
 =\frac{\|J\|_2-\mathbb E[JJ']/\|J'\|_2}{2\sqrt{2\pi}}
 \le \frac{\|J-J'\|_2^2}{4\sqrt{2\pi}\,\|J'\|_2}.
\]
This follows by writing \(J_+=(|J|+J)/2\) and using symmetry
and linear regression. With \(J=x_j-x_i,\ J'=x_j^*-x_i^*\)
for \(i\ne j\), this bound is \(O(d_i^2+d_j^2)\) even under
the tilt. Summing gives a cost below \(k^{-10}\sum_i d_i^2\).
This proves the assertion with \(Y\) at all scales.

\subparagraph*{Evaluation of the energy.}
Take the averaged expression for \(W_{ij}^*\) and write
\[
 R_{ij}(x^*)=\langle W_{ij}^*,{\bf H}_j(Z)\rangle/j! =P_j C_i .
\]
More precisely, each product of \(j\) regular vectors in the
expression yields the Gaussian Wick product of its \(j\)
scores divided by \(j!\). This is the sum over partial pairings
of the scores, inserting \(-q^*_{lh}\) for each matched pair
and leaving the unpaired scalar scores as factors, by the
generating function. Let \(R_{ij}(x)\) be the polynomial obtained
by substituting \(x_l\) for \(x_l^*\) in this expression, leaving
the paired constants unchanged.

By \eqref{K:eq:pos-symmetric} with \(Y\), we have
\begin{equation}\label{K:eq:pos-cross-any}
 \left|\sum_i\mathbb E[g_i R_{ij}(x)]-A_j\right|
                                \le L^{O(m)} k^{-3}{\mathcal A}.
\end{equation}
Indeed the coefficient bound for \(W_{ij}^*\) is \(L^{O(m)} k^{-1}\).
Expanding \(q^*_{lh}=(k/n)1_{\{l=h\}}-1/n\)
first identifies any equal indices in the dummy averages.
An identification of two independent indices or of a dummy
index and the free index costs a factor \(1/k\), and imposing a
redundant equality costs nothing. Thus the remaining polynomials
are products of a power of \(x_i\) and averages of powers,
which are linear combinations of the \(H_s\)'s. Summation
against \(g_i\) gives exactly the selected score test, and the
regular sum is \(A_j\) by orthogonality.

Replacing the paired constants \(q^*_{lh}\) by \(q_{lh}\)
now costs at most \(L^{O(m)} k^{-3}{\mathcal A}\) in that sum by
\eqref{K:eq:pos-rule}, using again the coefficient bound.
With these replacements the polynomial is exactly
\(\langle V_{ij},{\bf H}_j(Z)\rangle/j!\). Therefore
\[
 \left|\frac1{j!}\sum_i\langle{\mathcal L}_j g_i,V_{ij}\rangle-A_j\right|
       \le L^{O(m)} k^{-3}{\mathcal A}.
\]
Also
\[
 \left|\frac1{j!}\sum_i\|V_{ij}\|^2-A_j\right|
       \le L^{O(m)} k^{-3}{\mathcal A}.
\]
For the last estimate compare with the regular norm by the scalar
averaging rule. Taking the square brings the coefficients
\(L^{O(m)} k^{-2}\), and summing over \(i\) contributes \(k\)
times a full label average. Expanding
\(\sum_i\|{\mathcal L}_j g_i-V_{ij}\|^2\)
and using \eqref{K:eq:pos-tensor} proves \eqref{K:eq:pos-log-target}.
Indeed all Wick polynomial and norm expansions here use at most
\(L^{O(m)}\) terms by the representation and pairing counts.

\paragraph{Finishing the stability estimate}\label{at:K:4.7}
Choose \(C_{\log}\) larger than twice the absolute exponent
implicit in \eqref{K:eq:pos-log-target}, plus 50. Then
\[
 n^2\sum_{j=2}^d |\rho|^{j-1}|E_j(g)-A_j|
       \le \frac{\mathcal A}{k}\sum_{j=2}^d L^{O(j)-C_{\log}(j-1)}
       =o({\mathcal A}/k).
\]
By \eqref{K:eq:pos-delta}, \(\delta=o(\mu^2{\mathcal A}/n)\).
The first three terms on the right of \eqref{K:eq:twoenergy}
sum to at least \(\mu^2{\mathcal A}/n\), so
\[
                        \frac{\mu^2{\mathcal A}}{2n}< c\alpha_f^2 .
\]

To bound \(\alpha_f\), write \(\alpha_g=\mathbb E[1-g_w]\), still using
the original winner for \(f\). By Section~\ref{at:NM:5}, the density
of the winning gap in this frame is at most \(\mu\). The same
integration gives \(\delta\ge\alpha_g^2/(2\mu)\), since it uses
only the winner and the assignment \(g\), without requiring
that the frame be polar for \(g\). Hence by \eqref{K:eq:pos-delta},
\(\alpha_g^2\lesssim b^2{\mathcal A}/k\).
For the exceptional contribution use the quantities \(I,D\)
of the proof of \eqref{K:eq:pos-power-bad}. In each pair the
expected transferred mass is at most
\(\mathbb E I\lesssim k^{-30}\sqrt{\mathbb E D}\).
Since \(\sum_{\rm pairs}\mathbb E D\lesssim k\Lambda\),
Cauchy--Schwarz gives
\[
     (\alpha_f-\alpha_g)^2\lesssim k^{-57}\Lambda .
\]
Consequently \(\alpha_f^2\lesssim\mu^2{\mathcal A}/n\).
Taking \(c\) sufficiently small yields a contradiction, proving
the asserted bound.

\subsubsection{Continuation for each fixed number of labels above fifteen}\label{at:K:5}
\label{K:sec:cont16}

For fixed \(k\ge16\) and \(r=1/n\), we prove that some
\(c_k,\epsilon_k>0\) satisfy
\[
 |s-r|\le\epsilon_k\quad\Longrightarrow\quad
 S_{-s}(f)-S_{-s}(C)\ge c_k s\,\alpha_f^2.
\]
We verify the two inputs of Section~\ref{at:NC:1}.

\subparagraph*{The countable input.}
Use the fixed-coordinate passage in Section~\ref{at:NC:5},
keeping the original and truncated centroid rows, the polar frame
and any chosen zero-row directions. Thus score cutoffs commute with
conditioning, conditional line and plane tests converge in \(L^2\),
and all width and covariance estimates use the same finite set of
scores. Apply the competitor hypothesis only after passing the
unconditional bounds to the limit. The strict scalar tests in
Parts III--VI then force zero good displacement and zero bad cost.
This proves (i). The same passage applies to the comparisons of
Sections~\ref{K:sec:fullneg51}--\ref{K:sec:pos-strong} with their mass
conditions and equality statements. In particular the comparison
for each interior negative correlation retains the linear mass
coefficient \(1-\theta\).

\subparagraph*{The local input.}
For the proof of (ii) write \(\Delta=S_{-r}(f)-S_{-r}(C)\),
and use the good assignment \(g\), bad difference \(h_b=f-g\),
bad cost \(\Lambda_b=n^3\langle h_b,T_{-r}C\rangle\), and
\(\delta_g=\mathbb E\sum_i g_i(X_w-X_i)\) in the original
polar frame \(X\) of Section~\ref{sec:B}. It suffices to show, for fixed \(k\),
\begin{equation}\label{K:eq:gambound}
                     \Delta\ \gtrsim_k\ \delta_g+\Lambda_b
\end{equation}
when the original polar loss is sufficiently small.
Indeed the map \(x\mapsto T_{-r} C_i(x)\) is Lipschitz by
differentiating the translated Gaussian density, and two scores
coincide where their coordinates coincide. Therefore
\(r^{-1}\langle g-C,T_{-r}C\rangle\lesssim_k\delta_g\).
The contribution of \(h_b\) is \(\Lambda_b/n^2\).

If the original polar loss tends to zero, then
\(f\to C\) in \(L^2\) in its own frame, uniformly in dimension.
This follows by splitting at a fixed positive winning gap and
then taking that gap to zero. The same holds for \(g\). All
upper bounds on perturbations required in the local estimates
are consequently valid for sufficiently small loss. In particular
we may enter the last row or the box containing the origin
directly. We only use their lower bounds for \(\Delta\), before
assuming \(\Delta\le0\).

We explain how to retain the strict margins in those estimates.
All constants below may depend on \(k\). Use the notation of the
indicated part of Section~\ref{sec:B} for \(T,e,\xi,z,Y_0\) or \(Y,Z\), now
evaluated on \(g\). The polar bounds there give
\[
 \delta_g\lesssim_k |Y_0|+T+\Lambda_b
\]
with \(Y_0\) replaced by \(Y\) in Part VI.
If a lower bound contains \(JY\), with \(J>0\),
and \(Y\ge W\) is inserted, it also retains the nonnegative
term \(J(Y-W)\). If after that substitution a square in \(Z\)
has been minimized with coefficient strictly positive, the
discarded term controls the squared distance to its minimizing
center. When the center is \(O_k(e)\) and the final estimate
controls \(T\gtrsim_k e^2\), it therefore controls \(Z^2\) as
well. In these applications \(W=O_k(T+Z^2)\), so the retained
terms control \(|Y|\) too. The same observation applies to a finite
minimum over positive slopes. One may always choose the slope
for the actual sign of \(Y\) before the substitution.

\begin{itemize}
\item For \(16\le k\le50\), use Part VI of Section~\ref{at:B:21.8}
(\emph{The final two-variable check}), on a box containing
\(T=e^2=0\). The test is the local one with \(d=u=0\), no
share of the rescaled test, and bad term \(.1\Lambda_b/F\).
The expression on the left of its final affine inequality is a
lower bound for \(n^3\Delta/F\). The strict tests
\(C_1>0,\ C_1+C_2/r'>0\), where \(e^2\le T/r'\) in that
notation, control \(T\). The slope \(J\) and quadratic
coefficient \(b-J\epsilon_1\) have strictly positive lower
bounds. The signed width substitution has other terms bounded
by a constant times \(T+e^2+eZ+Z^2\), and the quadratic
minimizer is \(O_k(e)\). Retaining the two remainders above
gives \eqref{K:eq:gambound}.
\item For \(51\le k\le91\) use the last row in Part III of Section~\ref{sec:B},
with \(x_0=7.6,\ T_*=.12,\ E_0=0\). The positive differences
\(a'tK/n^2-L_*\) for both slopes control \(T\), with
\(.99\Lambda_b\) retained. The strict quadratic coefficients
\(B_2-a'\epsilon_0\) and positive slopes \(a'\) allow the
same argument for \(z,Y_0\).
\item For \(92\le k<10^6\), use the final local test of
Part IV. The strict differences \(JtK-R_*\) control \(T\),
the bad term is \(.99\Lambda_b/(n\mu^2)\), and \(B'>0,\ J>0\)
give the two remainders for \(w=z/\mu\) and \(Y_0\).
\item For \(k\ge10^6\), in the closing estimate of Part V
take \(T\le.5\), so the additive error vanishes. There are
explicit positive coefficients on \(T,z^2,\Lambda_b\).
Retain the slack in the large-label width estimate with slope
at least \(.99n\mu^2\) to control \(|Y_0|\).
\end{itemize}
In every case the zero-error test yields \eqref{K:eq:gambound}.
This proves (ii), and Section~\ref{at:NC:4} now applies.

\subparagraph*{Uniform local control up to the endpoint.}
Write \(x=ns\). For small original polar loss,
\eqref{K:eq:gambound} holds uniformly for \(0<x\le1\) with
\(\Delta\) replaced by \({\mathcal D}_x(f)\) of
Section~\ref{K:sec:fullneg51} and with the corresponding
\(\Lambda_b(x)\). Indeed for \(k\ge51\) the final local
coefficients are unchanged, including the zero-error tangent.
For \(16\le k\le50\) use the convex combination of
Section~\ref{K:sec:fullneg16}. Each of its two local tests on the
origin box has exactly the strict properties used above. The
positive constants from these two tests have a positive minimum
independent of the interpolation weight.
Thus \({\mathcal D}_x/n^2\gtrsim_k\delta_g+\Lambda_b(x)\).
After division by \(s\) the Gaussian translation estimate above
is uniform since the shifted mean has a factor \(s\) and the
standard deviation is bounded below. Consequently the right side
controls \(\Lambda_s(f,U)\) of Section~\ref{sec:NC} and hence \(\alpha_f^2\)
by its Lemma~\ref{NC:tail}. The bound continues to zero
by continuity of the linear score quotient.

\subsubsection{A uniform two-sided formulation for \texorpdfstring{\(k\ge16\)}{sixteen or more labels}}\label{at:K:6}
\label{K:sec:combined16}

We can also retain the full linear mass coefficient in the
negative theorem, and give a distance estimate on the positive
side without imposing balance. There exist absolute constants
\(B,C_0,c,\eta>0\) such that, for every \(k\ge16\),
\(n=k-1,\ L=\log k\), with \(\zeta_f,\alpha_f\) as above,
\begin{align*}
 S_{-s}(f)-S_{-s}(C)
 &\ge [1-s\min(n,C_0L)]_+\,\zeta_f+
                       \frac{cs}{k^2}\alpha_f^2
 &&\left(0\le s\le\max\left\{L^{-B},\frac{1+\eta}{n}\right\}\right),\\
 S_s(C)-S_s(f)
 &\ge -(1+C_0Ls)\zeta_f+\frac{cs}{k^2}\alpha_f^2
 &&\left(0\le s\le\max\left\{L^{-B},\frac{(1+\eta)\mu}{4n^2}\right\}\right).
\end{align*}
Here \([a]_+=\max(0,a)\). The constants are existential.
In particular the positive statement with equal cell masses has
a uniform quadratic distance term throughout the explicit range
of Section~\ref{K:sec:pos-strong}.

\paragraph{The negative mass coefficient}\label{at:K:6.1}

Fix \(k\ge16\). For \(x=ns\in[0,1]\) define
\[
 J^-_x(f)=\frac{S_{-s}(f)-S_{-s}(C)-(1-x)\zeta_f}{s}
    ={\mathcal D}_x(f)/n^2,
 \qquad J^-_0(f)=F-E_1(f)+n\zeta_f
\]
using the second formula at zero. By Hermite expansion
the extension is uniformly continuous in \(x\), uniformly in
assignments and dimensions. The rigidity of
\(J^-_x\ge0\) holds also at zero. Indeed, the proofs of
Sections~\ref{K:sec:fullneg51} and~\ref{K:sec:fullneg16}
apply directly to the degree weights at \(x=0\). In the first,
all adverse terms of degree at least two vanish, the refined
interpolation factor \(2x-x^2\) is zero and the signed
good-region error is zero. In the second,
\({\mathcal Q}_0={\mathcal D}_0\) with \(\alpha=\beta_j=0\), so the
entry and local bounds for \({\mathcal Q}_x\) apply directly without
using the endpoint inequality. The score quotient defining
\(\Lambda_b(x)\) has limit
\(n\mu\,\mathbb E\sum_i (h_b)_i(X_w-X_i)\) by the first
projection of \(C\). This limit preserves the exceptional
estimate and strict positivity off ties. Thus the same final
tests prove the assertion. At zero only first moments and masses
occur in \(J^-_0\), so conditioning on the centroid plane
suffices also on countable products.

We claim that if \(J^-_{x_j}(f_j)\to0\) for \(x_j\to x_*\)
in \([0,1]\), then the original polar loss tends to zero.
At \(x_*=0\), rotate the centroid rows into a fixed \(n\)-plane
and condition the assignments on that plane. Every subsequence has
a further subsequence converging weakly in \(L^2\) there. The limit
is a fractional assignment with the limiting masses and centroid
entries. By rigidity at zero it is regular. The polar loss thus
tends to zero, since it depends continuously on the centroid
Gram matrix.

For \(x_*>0\) use the negative case of
Lemma~\ref{NC:compactlemma}, with \(t=x_*/n\)
and \(\beta=1-x_*\). The required countable comparison and rigidity
were verified in Section~\ref{K:sec:cont16}. Uniform continuity
allows us to fix the parameter at \(x_*\) before applying the lemma.

The local bound of Section~\ref{K:sec:cont16} already applies
to \({\mathcal D}_x\) itself. It yields \(J^-_x\gtrsim_k\alpha_f^2\)
for small original polar loss uniformly over \(0<x\le1\).
The claim proves this bound globally, since a sequence with
\(J^-_x/\alpha_f^2\to0\) would have \(J^-_x\to0\).
Above \(x=1\) use the continuation estimate with no mass term.

\paragraph{The positive estimate at a fixed number of labels}\label{at:K:6.2}

For \(R=\mu/(4n^2)\), recall that
\(J^+_s=\sum_{d\ge1}s^{d-1}(A_d-E_d(f))\), with \(J^+_0=F-E_1(f)\).
We claim that for some positive
\(c_k,K_k,\eta_k\) we have
\[
 J^+_s(f)+K_k\zeta_f\ge c_k\alpha_f^2
                       \quad(0<s\le(1+\eta_k)R).
\]
Otherwise choose \(0<s_j\le(1+1/j)R\) and assignments with
\(J^+_{s_j}(f_j)+j\zeta_{f_j}<\alpha_{f_j}^2/j\).
By boundedness and uniform continuity of the Hermite series,
after taking a subsequence we have \(s_j\to s_*\in[0,R]\),
\(\zeta_{f_j}\to0\) and \(\limsup J^+_{s_*}(f_j)\le0\).

Again the original polar loss must tend to zero.
For \(s_*=0\) apply the preceding compactness argument at zero,
using \(J^-_0=J^+_0+n\zeta_f\).
For \(s_*>0\), we have
\(\liminf_j S_{s_*}(f_j)\ge S_{s_*}(C)\).
Apply the positive case of Lemma~\ref{NC:compactlemma},
using the balanced countable comparison of Section~\ref{K:sec:cont16}.

\subparagraph*{Local estimates allowing unequal masses.}
Use the notation \({\mathcal B},g,h,h_b,
\delta,\Lambda,\varepsilon\) of Section~\ref{K:sec:pos-explicit}
at \(s=s_j\). This includes the same exceptional set and truncation.
The assignments converge in \(L^2\) to their own polar winners,
as do their truncations. Thus \(|\xi_g|<.001\),
\(T_g\to0,\ z_g\to0\), and the least centered singular value of
\(B_f\) tends to \(\mu/n\). We need only the local width and
good-region calculations of Section~\ref{K:sec:pos-strong}.
Their scalar input restrictions hold eventually since \(R_*>0\)
in the table range, and there is no global shape restriction
for \(k\ge10^6\). The exceptional estimate
\eqref{K:eq:explicit-bad} remains valid. All its numerical bounds
at \(R\) used to get \(k^{-7}\) have slack, and \(s_j\le R+o(1)\).
In particular the same proof gives
\[
 \|B_g-B_f\|_F^2\le\varepsilon\Lambda,\qquad
 z_g^2\le 2k^2\zeta_f+2(k^2/n)\varepsilon\Lambda .
\]
The second bound follows by taking degree zero in
\eqref{K:eq:explicit-bad}.

In the width calculation keep the \(2k^2\zeta_f\) error, which
costs \(O_k(\zeta_f)\). Doubling the previous exceptional
contribution from \(z_g^2\) costs at most another
\(.001\Lambda\). Thus in the notation of the local estimate
\[
 F\xi_g\ge \gamma\frac{\mu}{n^2}\delta
                   -.002\Lambda-O_k(\zeta_f),
\]
where for \(k\ge10^6\) we take \(\gamma=1/7\) by
\eqref{K:eq:explicit-width}. For clarity the doubled charges are
bounded by \((8+802 k^2/n^2)\varepsilon\Lambda\) in the table
range, and by
\((1600 F k^2/n+1/(7n))\varepsilon\Lambda\) in the other range.

Use \eqref{K:eq:KpositiveLocal} at \(s=s_j\). Its proof still applies
for \(s_j\le R+o(1)\), since \(R<1/n\) and the exceptional estimate
has slack.
In particular the rare-support argument for \(k\ge10^6\)
uses \(\mathbb E|h_i|\le2.071/k\), which holds eventually
because the masses approach \(1/k\). The final coefficient
test against \(\gamma\) is strict at \(R\), and its left side
is continuous and nondecreasing in the upper bound on \(s\).
Consequently for some \(a_k>0\),
\[
                  J^+_{s_j}(f_j)
           \ge a_k(\delta+\Lambda)-O_k(\zeta_{f_j}).
\]
Finally \(\alpha_{f_j}^2\lesssim_k\delta+\Lambda\).
Indeed the Gaussian translation estimate gives
\(-s^{-1}\langle h,T_s C\rangle\lesssim_k\delta\),
and the positive form of Lemma~\ref{NC:tail} gives
\(\alpha_f^2\lesssim_k-s^{-1}\langle f-C,T_s C\rangle
\lesssim_k\delta+\Lambda\) uniformly down to zero.
This proves the claimed control, contradicting the
choice of the sequence.

\paragraph{Taking common constants}\label{at:K:6.3}

For all sufficiently large \(k\), apply \eqref{K:eq:two}. Its penalty
\(K b^2\) is at most \(2K L\), is less than \(n\), and
\(K b^2L^{-C_{\log}}<1\). Its interval contains both fixed-label
ranges with \(\eta\le1\). For the remaining finitely many
\(k\ge16\) use the preceding fixed-label estimates.
Choose \(B\ge C_{\log}\) large enough to make \(L^{-B}\le R\)
on this finite set. Increase \(C_0\) from \(2K\) so that
\(C_0L\ge\max(n,K_k)\) there. Taking the appropriate positive
minima for \(c,\eta\) now proves both assertions. Conditioning
on increasing finite subspaces containing the original polar
frame preserves \(\alpha_f\) and \(\zeta_f\), so the same
bounds hold on countable Gaussian products.

\subparagraph*{A consequence for all \texorpdfstring{$k\ge4$}{k at least four}.}
Combining the preceding arguments gives absolute constants
\(\epsilon,c>0\) such that for every \(k\ge4\), every fractional
assignment, and \(0\le x\le1+\epsilon\),
\begin{equation}\label{K:eq:grand}
 S_{-x/n}(f)-S_{-x/n}(C)
   \ \ge\ (1-x)^2\zeta_f+c\,\frac{x}{k^3}
                    \big(\mathbb E[1-f_w]\big)^2 .
\end{equation}
Here \(w\) is the winner in the original polar frame.
For \(k\ge16\) and \(0\le x\le1\), use the first assertion
of this section and \(1-x\ge(1-x)^2\). For large enough
\(k\), \(C_0 L\le n/2\), so the mass coefficient is at least
\(1-x/2\ge(1-x)^2\) up to \(x=1+\min(\eta,1/4)\).
For the finitely many other \(k\ge16\), use
\(\zeta_f\le 2\alpha_f^2\) to pay for \((1-x)^2\zeta_f\)
with half the distance term by taking \(\epsilon\) small enough.
For \(4\le k\le15\), apply the last proposition of Section~\ref{sec:NC}. Taking minima proves \eqref{K:eq:grand}.

\par\Needspace{12\baselineskip}

\end{document}